\documentclass[11pt,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amssymb,mathrsfs,mathtools,booktabs,array,longtable}
\usepackage{needspace}
\usepackage[letterpaper,textwidth=6.1in,textheight=8.8in,centering]{geometry}
\usepackage[unicode,colorlinks=true,allcolors=blue,linktoc=page]{hyperref}
\hypersetup{pdftitle={Cluster Structures and Deformed W-Algebras II: Quantization and Current Realizations},pdfauthor={Anton M. Zeitlin},bookmarksdepth=2}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\newtheorem{introtheorem}{Theorem}

\newtheorem{introcorollary}[theorem]{Corollary}
\newtheorem*{introtheorem*}{Theorem}
\newtheorem*{introcorollary*}{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem*{definition*}{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\C}{\mathbb C}\newcommand{\Z}{\mathbb Z}
\newcommand{\g}{\mathfrak g}\newcommand{\W}{\mathcal W}\newcommand{\F}{\mathcal F}
\newcommand{\N}{\mathcal N}\newcommand{\nn}[1]{:\!#1\!:}
\newcommand{\SymbolChange}{\mathfrak D}\newcommand{\D}{z\partial_z}\newcommand{\eps}{\varepsilon}\newcommand{\Res}{\operatorname{Res}}\newcommand{\id}{\operatorname{id}}\newcommand{\End}{\operatorname{End}}\newcommand{\Fr}{\operatorname{Frac}}\newcommand{\dist}{\operatorname{dist}}\newcommand{\ch}{\operatorname{ch}}\newcommand{\supp}{\operatorname{supp}}
\allowdisplaybreaks[2]
\title[Cluster Structures and Deformed $W$-Algebras II]{Cluster Structures and Deformed $W$-Algebras II: Quantization and Current Realizations}
\author[A. M. Zeitlin]{Anton M. Zeitlin}
\address{School of Mathematics,\newline
  Georgia Institute of Technology,\newline
  686 Cherry Street,\newline
  Atlanta, GA 30332-0160, USA}

\email{\href{mailto:zeitlin@gatech.edu}{zeitlin@gatech.edu}}

\date{}
\begin{document}

\begin{abstract}
We construct deformed $W$-algebras from quantum cluster algebras
in every finite simple Lie type. Our starting point is
the space of discrete universal $q$-Wronskians arising in the study of
$q$-opers. Generalized minors provide cluster coordinates on this space.
We quantize the resulting cluster structure and construct a product of
currents that realizes quantum cluster multiplication and respects changes
of cluster coordinates.

For each fundamental representation of the corresponding quantum affine
algebra, we construct a current satisfying both families of screening
equations introduced by Frenkel and Reshetikhin. We give explicit
free-field expressions for these fundamental currents and a systematic
method for computing their operator products.

The Fourier modes of the fundamental currents topologically generate
the mode algebra of all fields in this realization satisfying the
screening equations. Ordered products of these modes form a
topological Poincar\'e--Birkhoff--Witt basis.

The modes of one suitably chosen fundamental current suffice for
topological generation in every type except $D_{2m}$, where two
fundamental currents are necessary and sufficient. We determine the
optimal lengths of products of the selected modes needed to recover each
remaining fundamental mode by linear combinations and limits. For generic
deformation parameters and momentum, the selected modes act
irreducibly on the algebraic Fock module.

We also construct a nondegenerate quantum vertex algebra over a field
of meromorphic functions of the deformation parameters. Its states
are precisely the fields in this realization that satisfy both families
of screening equations and can be written as finite sums of normally
ordered terms. We reconstruct this algebra from the currents assigned
to a single quantum cluster seed using spectral shifts and coefficients
of local products.
\end{abstract}
\maketitle
\begingroup\small\linespread{0.94}\selectfont\tableofcontents\endgroup

\section{Introduction}\label{sec:intro}

The principal $W$-algebra associated with a complex simple Lie
algebra $\mathfrak g$ arises in two-dimensional conformal field
theory as an algebra of chiral symmetries \cite{BS}. The modes
of its stress-energy tensor generate the Virasoro algebra with
central charge $c$. In rank one this tensor generates the entire $W$-algebra.
In higher rank, additional generating fields of conformal weight
greater than two extend this symmetry. For example, the
$W_3$-algebra associated with $\mathfrak{sl}_3$ is generated by
the stress-energy tensor and a field of weight three \cite{ZamW3}.

The deformed Virasoro algebra \cite{Shiraishi} was the first
example of a two-parameter deformation of a principal $W$-algebra.
Two independent constructions in type $A$ followed
\cite{lim-AKOS,FFell}. The construction of \cite{FR} associates
a deformed algebra $\mathcal W_{q,t}(\mathfrak g)$ to every
complex simple Lie algebra $\mathfrak g$.
One motivation for studying these deformed algebras comes from quantum
integrable systems. In the examples of \cite[\S6.1]{FR}, the
formulas for certain generators at $t=1$ reproduce the Bethe
ansatz expressions for eigenvalues of transfer matrices associated
with quantum affine algebras.

The parameters $q$ and $t$ give rise to a conformal limit and
two classical limits. In the conformal limit $q\to1$, with
$t=q^\beta$ and $\beta$ fixed and generic, suitably rescaled
generating fields recover the ordinary $W$-algebra with central charge
$c$ determined by $\beta$.
If either parameter tends to one with the other fixed, the deformed
algebra $\mathcal W_{q,t}(\mathfrak g)$ becomes commutative and the first-order term of the commutator defines
a Poisson bracket. What is the geometric origin of these two
Poisson algebras?

\Needspace{7\baselineskip}
The analogous question for the ordinary $W$-algebra has a
well-known geometric answer. In the semiclassical limit of large
central charge, the leading terms in the commutators of suitably
rescaled modes give the Poisson brackets of the classical
$W$-algebra \cite{FFIM}. Drinfeld--Sokolov reduction \cite{DS}
realizes the generators of this Poisson algebra as the coefficients
of a differential equation in a distinguished normal form.
The quantum reduction recovers the principal $W$-algebra \cite{FFDS}.

Replacing differentiation by a multiplicative shift leads to
difference Drinfeld--Sokolov reduction, first developed in rank one
\cite{FRSTS} and then for semisimple groups \cite{STSSev}.
The coefficients of the normalized difference equations inherit a
Poisson bracket from the reduction. According to
\cite[Conjecture~3]{FR}, the resulting Poisson algebra is the
limit of $\mathcal W_{q,t}(\mathfrak g)$ as $q\to1$ with $t$
fixed, and the difference Miura transformation gives its
free-field realization. In this realization
the generators are expressed in terms of oscillators whose
pairwise Poisson brackets are scalars.

The limit as $t\to1$ with $q$ fixed is related to the center of
the quantum affine algebra at the critical level. In type $A$,
the images of certain central elements under the difference Miura
transformation are given by the same formulas as the transfer-matrix
eigenvalues \cite{FRcenter}. For general $\mathfrak g$,
\cite[Conjecture~2]{FR} predicts an isomorphism of Poisson
algebras between this limit and the critical-level center.

\Needspace{4\baselineskip}
The classical companion paper \cite{CW} gives a common geometric
description of the two Poisson limits $q\to1$ and $t\to1$
in terms of solutions of difference equations.
A universal $q$-Wronskian records a normalized choice of solutions.
Its generalized minors provide cluster coordinates in which we
can express the equation coefficients. The Poisson brackets constructed there are compatible with
these cluster structures. Restricting them to the algebra of
equation coefficients gives the two classical limits in every finite
simple type. With the spectral conventions of
\cite[Theorem~1.3]{CW}, the limit $q\to1$ corresponds to
untwisted difference Drinfeld--Sokolov reduction, and the limit
$t\to1$ to its automorphism-twisted analogue. Can we recover
$\mathcal W_{q,t}(\mathfrak g)$ by quantizing the cluster structure
on the space of discrete universal $q$-Wronskians?

We answer this question using \emph{currents}, formal series
in a spectral variable with operator coefficients. We choose
currents to represent elements of the quantum cluster algebra
and define a product on these representatives that realizes
cluster multiplication and respects changes of coordinates.
For the same currents we can also form the operator product.
Keeping the ratio of the spectral arguments variable, we use
the cluster construction to compute Laurent coefficients of
this product at prescribed values of the ratio.

The currents associated with fundamental representations play
a special role. Under operator composition their Fourier
coefficients generate the completed deformed $W$-algebra in its
free-field realization. We establish a
Poincar\'e--Birkhoff--Witt theorem for this algebra and determine
the minimal families of fundamental currents needed for generation.

How do the solutions of a difference equation give rise to
cluster coordinates? We start with a linear equation
\[
 s(\mathfrak{q} z)=A(z)s(z),\qquad z\ne0,
\]
where $A(z)$ is an invertible matrix and $s(z)$ is a vector-valued
solution. The shift $\mathfrak q\ne0$ is independent of the
deformation parameters $q,t$. Along an orbit $z_j=\mathfrak q^jz_0$
with $z_0\ne0$, the values $A_j=A(z_j)$ and $s_j=s(z_j)$ satisfy
$s_{j+1}=A_js_j$ for $j\in\mathbb Z$. For a fixed invertible
matrix $Z$, the change of variables $s_j\mapsto W_js_j$ makes
the coefficient matrix equal to $Z$ precisely when the invertible
matrices $W_j$ satisfy
\[
                    A_j=W_{j+1}^{-1}ZW_j.
\]
Indeed, the transformed equation is $W_{j+1}s_{j+1}=ZW_js_j$,
so $W_js_j=Z^jW_0s_0$. Thus the columns of $W_j^{-1}Z^j$ form
a basis of solutions, and two consecutive matrices $W_j,W_{j+1}$
recover the coefficient $A_j$.

We now restrict to equations in the normal form of difference
Drinfeld--Sokolov reduction. For a simple simply connected complex
group $G$, we use an ordered Steinberg section to make the
individual coefficients of $A_j$ explicit \cite[\S7]{SteinbergReg}. A pinning fixes
a maximal torus $H$, a Borel subgroup $B_+$ containing it, and compatible
simple-root homomorphisms $SL_2\to G$. We order the simple roots
and denote their index set by $I$. For the root $i$,
$z_i(a)$ is the image of
$\left(\begin{smallmatrix}a&-1\\1&0\end{smallmatrix}\right)$
under the corresponding homomorphism. The section consists of
the ordered products of these elements of $G$. For
$Z\in H$, called the \emph{Cartan twist}, the identity for $A_j$ becomes
\begin{equation}\label{intro:universal-q-wronskian}
 W_{j+1}^{-1}ZW_j
       =\prod_{i\in I}^{\longrightarrow}z_i(\vartheta_{i,j}).
\end{equation}
Following \cite[Definition~2.3]{CW}, we call each sequence
$(W_j)_{j\in\mathbb Z}$ in $G$ satisfying
\eqref{intro:universal-q-wronskian} a
\mbox{\emph{discrete universal $q$-Wronskian}}. Given the initial
value $W_0$ and all the Steinberg parameters $\vartheta_{i,j}$,
we recover the entire sequence by iterating
\eqref{intro:universal-q-wronskian} in both directions. The letter
$q$ in this name refers to the geometric shift $\mathfrak q$.

The two classical limits lead to two versions of this construction.
We call a formal expansion near $t=1$ with $q$ fixed the
\emph{$t=1$ branch}, and similarly for the \emph{$q=1$ branch}.
On either branch $q$ and $t$ remain independent until specialization.
In nonsimply laced type the group in which the $W_j$ take values
also depends on the branch.
\[
\begin{array}{@{}lcc@{}}
\toprule
 & t=1\text{ branch} & q=1\text{ branch}\\
\midrule
\text{Parameter held fixed}&q&t\\
\text{Group}&\text{simply laced }\widetilde G &G\text{ of the given type}\\
\text{Equation}&\text{automorphism-twisted}&\text{untwisted}\\
\bottomrule
\end{array}
\]
On the $t=1$ branch a pinning-preserving automorphism $\varsigma$
of $\widetilde G$ permutes its simple roots. The left side of
\eqref{intro:universal-q-wronskian} becomes
$W_{j+1}^{-1}Z\varsigma(W_j)$, and the product on the right uses
one chosen simple root from each orbit, with the orbits indexed
by $I$. For types $B_n,C_n,F_4,G_2$ the simply laced types are
$A_{2n-1},D_{n+1},E_6,D_4$, respectively. The automorphisms have order two in the first three cases.
In the last case we use triality of order three in $D_4$.

On the $q=1$ branch the equation in $G$ is untwisted.\footnote{If
we realize $G$ as the identity component of a fixed-point subgroup,
the ambient group can differ from $\widetilde G$. For $G$ of type
$B_n$ the ambient group in this realization has type $D_{n+1}$,
whereas $\widetilde G$ on the $t=1$ branch has type $A_{2n-1}$.}
In simply laced type $\widetilde G=G$ and the automorphism is
trivial on both branches. Both equations retain the Cartan twist $Z$.

The geometric meaning of the Steinberg form is most easily seen
on flags. Here $G$ denotes the group of the chosen branch and
$\varsigma=\id_G$ in the untwisted case. A meromorphic difference
connection $A(z)$ sends a flag $F(z)\in G/B_+$ to
$A(z)\varsigma(F(z))$ over $\mathfrak q z$. Together with a
meromorphic family of flags it is a
\emph{$(G,\mathfrak q,\varsigma)$-oper} if, for generic $z$,
$F(\mathfrak q z)$ and $A(z)\varsigma(F(z))$ have relative position
given by the product of the simple reflections in the order
of the Steinberg factors \cite[\S2.5]{CW}.\footnote{For the role of these opers in the geometric
description of the Bethe ansatz equations see \cite[\S4]{BetheNotes}.}
For $\varsigma=\id_G$ this is the usual oper condition
\cite{KSZ,FKSZ}. In Steinberg form the standard flag satisfies
it. For $SL_2$ the condition says that the two lines are distinct.

For an oper in Steinberg form we can now ask whether a
meromorphic change of trivialization reduces its step to
$g\mapsto Z\varsigma(g)$. Such a change $W(z)$ must satisfy
\[
 A(z)=W(\mathfrak q z)^{-1}Z\varsigma(W(z))
     =\prod_{i\in I}^{\longrightarrow}z_i(\vartheta_i(z)).
\]
We call any such $W(z)$ a \emph{meromorphic universal
$q$-Wronskian}.\footnote{In simply laced type, connection matrices
of differential equations give such meromorphic realizations
under the hypotheses of \cite{ZeitlinMon}.}
On any orbit where the functions are defined, the values
$W_j=W(z_j)$ form a discrete universal $q$-Wronskian with
coefficients $\vartheta_{i,j}=\vartheta_i(z_j)$.

For the cluster construction we work directly with the lattice
equation, without requiring the sequence to come from meromorphic
functions. With $Z$ and $\varsigma$ fixed, the initial value $W_0$
and all the Steinberg parameters $\vartheta_{i,j}$ vary
independently. The resulting
\emph{space of discrete universal $q$-Wronskians} has coordinate
ring
\begin{equation}\label{intro:universal-coordinate-ring}
 \mathbb C[G]\otimes
 \mathbb C[\vartheta_{i,j}:i\in I,\ j\in\mathbb Z].
\end{equation}
The first factor describes the choice of $W_0$. Each element of
the second involves only finitely many equation coefficients.
A meromorphic specialization may impose additional relations
among these coordinates.

To change coordinates on this space we use determinant identities
among minors of the $W_j$.
In $SL_N$ the ordinary minors are matrix coefficients of exterior
powers of the defining representation. In general we use the
fundamental representations of the group containing the $W_j$.
On the automorphism-twisted branch a simple root $a$ of
$\widetilde G$ specifies such a representation, while its orbit
has label $i\in I$.

In the representation $V_{\omega_a}$ of fundamental highest
weight $\omega_a$, we choose a highest weight vector $v_a$.
The covector $v_a^*$ takes value one on $v_a$ and vanishes on
the other weight spaces. A reduced word for a Weyl group
element $w$ is a shortest expression for $w$ in the simple
reflections $s_b$. Replacing each $s_b$ by $\dot s_b=z_b(0)$
gives the representative $\dot w$. For Weyl group elements
$u,v$ the corresponding \emph{generalized minor} is
\[
 \Delta_{u\omega_a,v\omega_a}(g)
       =v_a^*\bigl(\dot u^{-1}g\dot v v_a\bigr).
\]
The labels $u\omega_a,v\omega_a$ are extremal weights, meaning
Weyl translates of the highest weight. In $SL_N$ this formula
recovers the usual minors with the signs fixed by our choice of
representatives. For $u=v=1$ it gives the \emph{principal minor}
$\Delta_{\omega_a,\omega_a}$.

A chart specifies the generalized minors and the group elements
at which to evaluate them.
The generalized determinant identities \cite[Theorem~1.17]{FZmin}
give relations among these solution coordinates, called the
$QQ$-relations, and exchanges between charts.
An exchange, or \emph{cluster mutation},
replaces one coordinate by another through an identity in the
common field of rational functions \cite{FZfound}. In the setting
of $q$-opers \cite{FKSZ}, the description of the $QQ$-relations
in terms of generalized minors of $(G,q)$-Wronskians
\cite[Proposition~4.17]{KZ} led to the proposal to study the
corresponding cluster structures.\footnote{For asymptotics of
polynomial solutions of the $QQ$-system as the inverse twist
parameters tend to zero, see \cite{Trop}. Related cluster
structures occur on schemes of bands \cite{FL} and in the
representation theory of shifted quantum affine algebras
\cite{GHL,GHLII}.}

For $G=SL_2$ the columns of $W_j^{-1}Z^j$ record consecutive
values of two scalar solutions. The determinant of this matrix
is one. Three consecutive values of either solution
determine the equation coefficient whenever the middle value is nonzero.
Which minors play this role in higher rank? For each
simple root, or orbit of simple roots, the corresponding principal
minors form one or more sequences along the lattice, called
\emph{chains}. Ratios of consecutive minors on a chain are
the \emph{Miura variables}. The \emph{difference Miura transformation}
expresses the equation coefficients in terms of these ratios
\cite{Miura}. Rescaling an entire chain leaves its ratios fixed.
In rank one this amounts to rescaling a solution. The ratios
of the two neighboring values to the middle value can change
with the solution line. Their sum is the equation coefficient,
which we obtain below by a single cluster mutation.

After quantization, which expressions in the minors are invariant
under these rescalings and Laurent in every chart?
On the $t=1$ branch, Theorem~\ref{intro:invariants} characterizes
them by one condition for each simple root.

To represent these expressions and their $q=1$ counterparts by
currents, we must relate two multiplication laws. A
\emph{quantum torus} is a Laurent polynomial algebra in which
interchanging two monomials multiplies their product by a scalar \cite{BZ}. In the free-field
realization \cite{FR}, reordering two exponentials of oscillators
produces a scalar function of the ratio of their spectral
arguments. We will see how to extract the torus multiplication
law from these functions. First we describe the
\emph{screening equations} that select the currents of the
deformed $W$-algebra.

The oscillators act on polynomial spaces labeled by a parameter
called the \emph{momentum}. The screening equations require the
Fourier coefficients of a current, called its \emph{modes}, to
intertwine operators that shift momentum.\footnote{Quantum
Drinfeld--Sokolov reduction for affine quantum groups also gives a
construction of deformed $W$-algebras and their screening operators
\cite{SevQDS}.} There are two such operators for each simple root.
For each fundamental representation, \cite[Conjecture~1]{FR}
asks for a current with a prescribed highest term satisfying
both families of equations and admitting a derivative-free
expansion. Theorem~\ref{intro:fundamental} constructs
\emph{fundamental currents} with the prescribed highest terms
and both screening properties in every finite simple type,
allowing logarithmic derivatives in the lower terms.

We use the fundamental currents to represent the invariant
expressions by fields that remain regular at the chosen
classical limit. Theorem~\ref{intro:section} defines a product
on these representatives that realizes quantum cluster
multiplication. To represent the
individual minors, we also record their degrees under rescaling
of the chains. The resulting fields realize finite sequences of
quantum mutations (Theorem~\ref{intro:minors}).

What additional information does the operator product retain?
For normalized products with rational coefficients,
Theorem~\ref{intro:coefficients} recovers Laurent coefficients at
prescribed ratios from finitely many tests. Theorem~\ref{intro:simple-pole}
gives a criterion for a simple pole to produce another fundamental
current.

At such a pole we can recover the modes of the resulting current
as limits of sums of products of modes of the two original currents.
In the completion of Section~\ref{intro:sec:modes} the action on
each polynomial eventually stabilizes with the momentum still
a variable. The fundamental modes topologically generate the
algebra of modes of all fields in the specified class satisfying
both families of screening equations. Ordered products
of fundamental modes form a topological
Poincar\'e--Birkhoff--Witt basis (Theorem~\ref{intro:pbw}).

How many of these currents are needed? The modes of one suitably
chosen current generate the completed algebra in every finite simple
type except $D_{2m}$, where two currents are necessary and
sufficient. For each fundamental current we determine how many
of the selected modes must be multiplied to recover its modes
by taking linear combinations and limits
(Theorem~\ref{intro:generation}). In $E_8$, for example,
the modes of the current associated with the adjoint representation
generate the completed mode algebra. Every mode of the
current at the branching node lies in the closed span of products
of at most five adjoint modes, and four do not suffice.

On the $q=1$ branch the folded $T$-system describes cluster
exchanges for variables attached to finite strings of successive
spectral shifts. Theorem~\ref{intro:tsystem} recovers the
two terms of each exchange from a regular value and a polar
coefficient of the same normalized product of currents.
What do we obtain if we keep the full product, including the
scalar contraction removed in the normalization? Its local
expansions give the vertex products of a quantum vertex algebra.
Theorem~\ref{intro:vertex} recovers this algebra from the currents
representing one seed. Section~\ref{intro:sec:limits} then examines
the conformal limit, duality and specialization at roots of unity.

\subsection{From the rank-one universal \texorpdfstring{$q$}{q}-Wronskian to quantum cluster coordinates}

In this subsection we express the rank-one equation coefficient
as a cluster variable. Its quantum exchange gives the two
monomials that will become the terms of the deformed Virasoro
current. The rescaling and Laurent conditions in this example
lead to the screening subalgebras in finite type.

\subsubsection{The rank-one difference equation and Miura variables}

For $G=SL_2$ and $Z=\operatorname{diag}(\zeta,\zeta^{-1})$,
equation~\eqref{intro:universal-q-wronskian} reads
\[
 ZW_n=W_{n+1}\begin{pmatrix}\vartheta_{1,n}&-1\\1&0\end{pmatrix}.
\]
We remove the powers of $Z$ from the first column by writing
$Q_n=\zeta^{-n}(W_n)_{11}$ and $R_n=-\zeta^n(W_n)_{21}$.
The second column of $ZW_n$ is the negative of the first
column of $W_{n+1}$. It follows that
\begin{equation}\label{intro:rank-one-geometric}
 W_n=\begin{pmatrix}
 \zeta^n Q_n&-\zeta^n Q_{n+1}\\
 -\zeta^{-n}R_n&\zeta^{-n}R_{n+1}
 \end{pmatrix},\qquad
 Q_nR_{n+1}-Q_{n+1}R_n=1.
\end{equation}
Since $\det W_n=1$, the solution matrix is
\[
 W_n^{-1}Z^n=\begin{pmatrix} R_{n+1}&Q_{n+1}\\ R_n&Q_n\end{pmatrix}.
\]
Its columns record the two scalar solutions $R$ and $Q$.
Comparing first columns in $ZW_{n-1}=W_n z_1(T_n)$,
where $T_n=\vartheta_{1,n-1}$, gives
\begin{equation}\label{intro:rank-one-classical}
 Q_{n-1}+Q_{n+1}=T_nQ_n.
\end{equation}
The same equation holds for $R$. For fixed $T_n$, two consecutive
values determine a solution in both directions. The determinant
identity in \eqref{intro:rank-one-geometric} is the rank-one
$QQ$-relation. It says that the two solutions have discrete
Wronskian one and are therefore independent.\footnote{Section~\ref{sec:torus}
numbers the sites by $m=-n$. With this numbering, $(R_n,Q_n)$ and
$T_n$ correspond to $(P_m,Q_m)$ and $\theta_m$ in \cite[\S1.1]{CW}.}

The solution coordinate $Q_n$ is a principal minor up to a fixed
Cartan factor. To distinguish its position from that of a ratio
of adjacent minors, we give $Q_n$ the \emph{spectral label} $2n$
and the ratio between $Q_n$ and $Q_{n+1}$ the intervening label
$2n+1$. Where all $Q_n$ are nonzero, division of
\eqref{intro:rank-one-classical} by $Q_n$ gives the Miura formula
\begin{equation}\label{intro:rank-one-classical-miura}
 Y_{2n+1}=\frac{Q_n}{Q_{n+1}},\qquad
 T_n=Y_{2n-1}+Y_{2n+1}^{-1}.
\end{equation}
The ratios determine $Q$ up to a common scalar. Changing the
solution line generally changes the ratios, but their indicated
combination still gives $T_n$. This is the form of a Baxter
relation \cite{Baxter}, which expresses a transfer-matrix
eigenvalue through ratios of shifted $Q$-functions \cite{BLZq,FH}.

In the universal family the coefficients $T_n$ themselves vary.
The $Q_n$ are independent coordinates on the initial
principal-minor chart. They determine the $T_n$ wherever
\eqref{intro:rank-one-classical-miura} is defined, but still
leave a choice of the second solution. Indeed, replacing $R_n$
by $R_n+cQ_n$ for a common scalar $c$ preserves the determinant
identity in \eqref{intro:rank-one-geometric} and leaves every
$Q_n$ unchanged.

On the principal-minor chart, solving \eqref{intro:rank-one-classical}
for $T_n$ replaces $Q_n$ by $T_n$ and leaves the other coordinates
unchanged. A directed graph, the \emph{quiver}, records the two
terms in the exchange. Its arrows are $n\to n+1$. At $n$ the
incoming arrow contributes $Q_{n-1}$ and the outgoing arrow
contributes $Q_{n+1}$. In general, the two monomials are the
products over the tails of incoming arrows and the heads of
outgoing arrows, with one factor per arrow. A variable available
for exchange is \emph{mutable}. A variable kept as a coefficient
is \emph{frozen}.

\subsubsection{Quantum mutation and the discrete \texorpdfstring{$W$}{W}-algebra}

In this subsubsection we quantize the preceding chart. We fix the
normalization of its quantum monomials, derive the exchange, and
use the Miura formula to compute the commutation and Poisson
relations of the $T_n$.

The coordinates of a chart, together with the data specifying
their exchanges and commutation rules, form a \emph{quantum seed}.
We write $v$ for the parameter of the quantum torus. On the $t=1$
branch $v=t^{-1}$, so the classical limit is $v=1$.

The exponents of Laurent monomials form the lattice of finitely
supported integer sequences, with $e_n$ the unit vector at $n$.
The matrix $B$ of the quiver has $B_{n,n+1}=1$,
$B_{n+1,n}=-1$ and all other entries zero. The skew form
governing multiplication is
\begin{equation}\label{intro:rank-one-form}
 \Omega'(e_j,e_n)=
 \begin{cases}
 -\operatorname{sgn}(n-j),&n-j\text{ is odd},\\
 0,&n-j\text{ is even}.
 \end{cases}
\end{equation}
Row $j$ of $B\Omega'$ is row $j+1$ of $\Omega'$ minus row
$j-1$. Thus $B\Omega'=2I$. In our normalization the compatibility
condition for quantum mutation is $B_v^{\mathsf T}\Omega'=2I$,
where $B_v$ is the exchange matrix. Since $B$ is skew-symmetric,
we take $B_v=-B$. Reversing all arrows interchanges the two
exchange monomials and preserves their sum.

Following \cite[Definition~4.1]{BZ}, we equip the quantum torus
over $\mathbb Z[v^{\pm1/2}]$ with a distinguished basis of
normalized Laurent monomials $X(a)$. We call the torus with
this basis a \emph{based quantum torus} and each $X(a)$ a
\emph{based monomial}. The multiplication law
\begin{equation}\label{intro:rank-one-based}
 X(a)X(b)=v^{\Omega'(a,b)/2}X(a+b),\qquad Q_n=X(e_n),
\end{equation}
gives $X(a)X(b)=v^{\Omega'(a,b)}X(b)X(a)$ by skew symmetry.

Quantum mutation at $n$ replaces $Q_n$ by
$T_n=X(e_{n-1}-e_n)+X(e_{n+1}-e_n)$. The second exponent minus
the first is column $n$ of $B_v$. By the identity
$B_v^{\mathsf T}\Omega'=2I$, this column pairs to zero with
$e_j$ for $j\ne n$. Thus commuting $Q_j$ past either
summand gives the same scalar, and $T_n$ can serve as a generator
of the new quantum torus. Multiplication on the left by $Q_n$ gives
\begin{equation}\label{intro:rank-one-exchange}
 Q_nT_n=v^{1/2}Q_{n-1}+v^{-1/2}Q_{n+1}.
\end{equation}
The powers of $v$ come from pairing $e_n$ with the two exponents.
At $v=1$ we recover \eqref{intro:rank-one-classical}.

The based monomials for the consecutive ratios give the quantum
Miura formula
\begin{equation}\label{intro:rank-one-miura}
 Y_{2n+1}=X(e_n-e_{n+1}),\qquad T_n=Y_{2n-1}+Y_{2n+1}^{-1}.
\end{equation}
A common rescaling $Q_n\mapsto cQ_n$ multiplies $X(a)$ by
$c^{\sum_n a_n}$. When $\sum_n a_n=0$, the partial sums
$b_n=\sum_{j\le n}a_j$ vanish for $|n|$ large and
$a=\sum_n b_n(e_n-e_{n+1})$. Thus the $Y_{2n+1}$ and their
inverses generate the invariants in this chart. Which of
these invariants remain Laurent when we change charts?
The mutable coordinates of a seed form a \emph{cluster}.
We call the members of all clusters reached by finite sequences
of mutations, including the initial cluster, \emph{cluster variables}. Together with the frozen variables and
their inverses, they generate the \emph{quantum cluster algebra}.

The quantum Laurent phenomenon \cite[Corollary~5.2]{BZ} says
that every cluster variable has a finite Laurent expansion in
the coordinates of every such seed. In our example a finite
sequence can be treated on a finite interval with its boundary
vertices retained. The elements that are Laurent in every chart
form the \emph{upper quantum cluster algebra}, which
therefore contains the quantum cluster algebra.

The coefficient $T_n$ illustrates both requirements. The exchange
\eqref{intro:rank-one-exchange} makes $T_n$ a cluster variable,
so it is Laurent in every chart. The Miura formula
\eqref{intro:rank-one-miura} shows that it is also independent
of the normalization of the solution. Thus $T_n$ belongs to the
invariant part of the upper quantum cluster algebra.

The same two terms give the discrete $W$-algebra relations.
For $j<n$, bilinearity gives
$\Omega'(e_j-e_{j+1},e_n-e_{n+1})=2(-1)^{n-j}$.
Passing from $Y_{2n+1}^{-1}$ to $Y_{2n-1}$ shifts the position
by one and negates the exponent. The two changes of sign cancel
when the positions stay distinct. Thus for $n\ge j+2$ all four
terms in $T_jT_n$ have the same interchange factor. At $n=j+1$
the pair $Y_{2j+1}^{-1},Y_{2j+1}$ contributes one in either order.
Consequently
\begin{align}
 T_jT_n&=v^{2(-1)^{n-j}}T_nT_j,
                  &&n\ge j+2,\label{intro:rank-one-distant}\\
 T_jT_{j+1}-v^{-2}T_{j+1}T_j&=1-v^{-2}.
                  \label{intro:rank-one-adjacent}
\end{align}
To take the classical limit we write $h=2\log t$, so
$v=e^{-h/2}$. With $[a,b]=ab-ba$ the bracket
$\{a,b\}=\left.h^{-1}[a,b]\right|_{h=0}$ is
\begin{equation}\label{intro:rank-one-poisson}
 \{T_j,T_n\}=(-1)^{n-j+1}T_jT_n-\delta_{n,j+1},
       \qquad j<n,
\end{equation}
where $\delta$ is the Kronecker delta. Skew symmetry determines
the opposite order.

The two descriptions of $T_n$ now suggest a question in higher
rank. Which Laurent polynomials in the Miura ratios remain
Laurent after every change of chart?

\subsubsection{Screening invariants in finite type}

On the $t=1$ branch it suffices to test the single mutations
of the initial seed, one simple root at a time. To see which
chains enter each test, we use a quiver of spectral labels.

We now use \(I\) for the simple-root indices of the finite
Cartan type. In the automorphism-twisted construction these
also index the chosen representatives of the simple-root
orbits of \(\widetilde G\). The Cartan matrix is
\(C=(c_{ij})_{i,j\in I}\), and its
positive integer symmetrizers, relatively prime on each component, satisfy
\(d_ic_{ij}=d_jc_{ji}\). Our convention is
\(c_{ij}=\langle\alpha_i^\vee,\alpha_j\rangle\), where
\(\alpha_i^\vee\) is the coroot of the simple root \(\alpha_i\).

The spectral quiver for the $t=1$ branch has vertices
\((i,r)\in I\times\mathbb Z\). We call the simple-root index \(i\)
the \emph{color} of the vertex and \(r\) its \emph{spectral label}.
Two colors are adjacent if the corresponding vertices of the
finite Dynkin diagram are joined by an edge.

The quiver has an arrow \((i,r)\longrightarrow(j,r+d_ic_{ij})\)
whenever \(c_{ij}\ne0\). For \(j=i\) these arrows form vertical
chains. Along each chain the color is constant and the spectral
label increases by \(2d_i\) at each step. On this branch \(d_i\)
is the size of the simple-root orbit of color \(i\). We fix a
connected component of the underlying undirected graph. Its
exchange matrix has \(B_{uv}=1\) for \(u\to v\), \(B_{uv}=-1\)
for \(v\to u\), and zero otherwise.

We denote the principal minor at \((i,r)\) by \(\widehat Q_{i,r}\),
where the hat indicates that \(r\) is a spectral label.
As in rank one, we label a ratio of consecutive minors by
the midpoint \(s\) of their labels. Thus the weight variable
\(Y_{i,s}\) corresponds classically to the ratio
\(\widehat Q_{i,s-d_i}/\widehat Q_{i,s+d_i}\).
A weight label \((i,s)\) is allowed when both endpoints lie
in the chosen component.

An exponent array \(a\) has integer entries, only finitely many
of which are nonzero. We write \(Y^a=\prod_{i,s}Y_{i,s}^{a_{i,s}}\)
for a commutative weight monomial. With \(e_{i,r}\) and
\(e^Y_{i,s}\) the unit vectors for \(\widehat Q_{i,r}\) and
\(Y_{i,s}\), respectively, the ratio map on exponents is
\[
 \Delta e^Y_{i,s}=e_{i,s-d_i}-e_{i,s+d_i}.
\]
In rank one \(\widehat Q_{1,2n}=Q_n\), so
\(\Delta e^Y_{1,2n+1}=e_n-e_{n+1}\), as in
\eqref{intro:rank-one-miura}.

The arrows determine an integral skew form \(\Omega'\) on
principal-minor exponents \cite[Proposition~4.3 and Theorem~6.2]{Paganelli}.
Section~\ref{sec:invariants} gives its construction. As in rank
one, \(B\Omega'=2I\) and \(B_v=-B\). Pairing the images under
\(\Delta\) gives the skew form \(\Omega=\Delta^T\Omega'\Delta\)
on weight exponents. If \([Y^a]\) denotes the based monomial
with exponent \(a\) in the weight torus, then
\[
 [Y^a][Y^b]=v^{\Omega(a,b)/2}[Y^{a+b}],\qquad
 \Phi([Y^a])=X(\Delta a).
\]
Thus the Miura map \(\Phi\) respects multiplication. In particular,
\(\Phi([Y_{1,2n+1}])=Y_{2n+1}\). The equivalent convention in
Section~\ref{sec:invariants} uses \(\nu=v^{-1/2}\) and
\(\lambda_Q=-2\Omega'\) on the principal minors.

The torus \(H_{\mathrm{ch}}\) rescales each vertical chain
\((i,r+2d_i\mathbb Z)\) independently, extending the common
rescaling in rank one. A superscript \(H_{\mathrm{ch}}\) denotes
the subalgebra fixed by these rescalings. A Laurent polynomial
is invariant if and only if each of its monomials has exponent
sum zero on every vertical chain.

When does such a polynomial remain Laurent after a single mutation?
With \(b_{au}=(B_v)_{au}\), quantum mutation at \(u\) replaces
\(X(e_u)\) by
\[
 X\left(-e_u+\sum_a[b_{au}]_+e_a\right)
 +X\left(-e_u+\sum_a[-b_{au}]_+e_a\right),
 \qquad [m]_+=\max\{m,0\},
\]
and retains every other generator. The sums use the full exchange
column, including its frozen entries. The mutation formulas
identify the quantum Laurent tori of all the resulting charts
inside a common division algebra. Their intersection is the upper
quantum cluster algebra $\mathcal U$. We write $\mathcal T$ for
the initial torus and $\mathcal T_u$ for the torus obtained by a
single mutation at $u$.

We group the mutations by color. For mutations of color \(i\)
we treat the weights of all other colors as coefficients. The analogue of \(T_n\) is a
two-term sum. The root monomial \(A_{i,r}\)
determines the second term from the first and records the
neighboring chains that enter the exchange. More precisely,
the subalgebra \(K_{i,v}\) of the weight torus is generated by
\([Y_{j,s}^{\pm1}]\) for all allowed weight labels \((j,s)\)
with \(j\ne i\), together with one two-term sum for each vertex
\((i,r)\) of the chosen component. The sum and its root monomial are
\[
 [Y_{i,r-d_i}]+[Y_{i,r-d_i}A_{i,r}^{-1}],\qquad
 A_{i,r}=Y_{i,r-d_i}Y_{i,r+d_i}
 \prod_{j:c_{ji}<0}\prod_{a=0}^{-c_{ji}-1}
 Y_{j,r+d_ic_{ij}+d_j+2ad_j}^{-1}.
\]
Here \([Y_{j,s}^{\pm1}]\) denotes the two based monomials
\([Y_{j,s}]\) and \([Y_{j,s}^{-1}]\). We call \(K_{i,v}\) the
\emph{screening subalgebra} at \(i\) and membership in it the
\emph{discrete screening condition} at \(i\).
In rank one, the sum at $r=2n$ is precisely the two-term
expression that $\Phi$ sends to $T_n$. In higher rank the
screening condition at $i$ has a similar interpretation. A Laurent
polynomial in the Miura variables belongs to $K_{i,v}$ if
and only if its image under $\Phi$ remains Laurent after every
single mutation of color $i$ (Lemma~\ref{quant:integral-chain}).
We write $\mathcal K_v=\bigcap_{i\in I}K_{i,v}$.
Theorem~\ref{quant:chaininvariants} and its proof give the
following characterization.

\begin{introtheorem}[Screening invariants and quantum cluster Laurentness]
\label{intro:invariants}
In every finite Cartan type the following statements hold on
each connected component of the spectral quiver on the $t=1$
branch, with the forms specified above and coefficients in
$\mathbb Z[v^{\pm1/2}]$.
\begin{enumerate}
\item \textup{\textbf{Chain invariants.}}
The map \(\Phi\) from weights to ratios of consecutive minors
restricts to an algebra isomorphism
\begin{equation}\label{intro:chain-invariant-algebra}
 \Phi:\mathcal K_v
       \xrightarrow{\;\sim\;}\mathcal U^{H_{\mathrm{ch}}}.
\end{equation}
\item \textup{\textbf{A finite test.}}
A chain-invariant Laurent polynomial $f\in\mathcal T^{H_{\mathrm{ch}}}$
belongs to $\mathcal U$ if and only if $f\in\mathcal T_u$ for
each vertex $u$ whose variable occurs in $f$. Each of these
finitely many mutations starts from the initial seed.
\end{enumerate}
\end{introtheorem}

\subsection{Screened currents and quantum cluster multiplication}
\label{sec:virasoro}

In this subsection we relate the discrete screening conditions
of Theorem~\ref{intro:invariants} to screening operators on
polynomial spaces. In rank one the two Miura terms together
satisfy the screening equation. Their contributions to the
difference of its two sides cancel upon taking the residue
that defines the screening operator. The normalized product of
two copies of the resulting current has a pole at the ratio of
arguments for consecutive sites. We recover discrete multiplication
from its rational coefficients at independent arguments. We then
extend this construction to the fundamental currents on both
branches in every finite type.

\subsubsection{The rank-one current and its operator product}

In the Heisenberg realization of the deformed Virasoro algebra
\cite{FR,Shiraishi} we write $p=q/t$ and $P=p^2$, with $q,t$
algebraically independent. Successive lattice positions $n,n+1$ will correspond
to arguments $z,P^{-1}z$. We first keep the arguments $z,w$
independent to see what happens at $w/z=P^{\pm1}$. The lattice
index in $T_n$ records a shift of argument. A mode index, as in
$F(z)=\sum_{m\in\mathbb Z}F[m]z^{-m}$, records a power of $z$.

We realize the Miura variables by exponentials of Heisenberg
operators whose nonzero modes satisfy
\begin{equation}\label{intro:rank-one-bosons}
 [y[n],y[m]]=\delta_{n,-m}
   \frac{(q^n-q^{-n})(t^n-t^{-n})}{n(p^n+p^{-n})}.
\end{equation}
We realize the algebraic Fock module as the ring of polynomials
in the variables $x_{1,n}$, $n>0$. The mode $y[-n]$ multiplies
by $x_{1,n}$,
while $y[n]$ acts by the scalar in \eqref{intro:rank-one-bosons}
with $m=-n$ times $\partial/\partial x_{1,n}$. We call $y[-n]$ and
$y[n]$ the creation and annihilation modes, respectively. The
positive modes annihilate the vacuum vector $1$. The
\emph{energy} of a monomial is its weighted degree for
$\deg x_{1,n}=n$, so $\prod_{n>0}x_{1,n}^{a_n}$ has energy
$\sum_{n>0}na_n$.

Fields built from these oscillators are called free fields.
Normal ordering, indicated by colons, places creation modes on
the left. The eigenvalues of the commuting zero modes specify
a momentum sector. We call fields that preserve momentum
\emph{neutral} and fields that shift it by a fixed nonzero
amount \emph{charged}.
In the sector of momentum $\lambda$, the scalar
$\kappa_0=p^{-1}q^\lambda$ gives the two Miura terms
\begin{equation}\label{intro:rank-one-fields}
\begin{gathered}
 Y(z)=\kappa_0:\!\exp\!\left(\sum_{n\ne0}y[n]z^{-n}\right)\!:,
 \\
 U(z)=Y(z),\quad
 V(z)=:\!Y(P^{-1}z)^{-1}\!:,
 \quad T(z)=U(z)+V(z).
\end{gathered}
\end{equation}
A normally ordered inverse inverts the scalar and negates the
oscillator exponent. On the $t=1$ branch a factor $Y(p^{-s}z_0)$
has spectral label $s$ relative to the base argument $z_0$.
Thus at $w_n=p^{1-2n}z_0$ the terms $U(w_n)$ and $V(w_n)$
correspond to $Y_{2n-1}$ and $Y_{2n+1}^{-1}$ in
\eqref{intro:rank-one-miura}. The shift $P$ is determined by
$q,t$ independently of the geometric step $\mathfrak q$.

The screening condition couples the two Miura terms through
the root field
\[
 A(w)=:\!Y(pw)Y(p^{-1}w)\!:.
\]
The coefficient of $w^{-n}$ in its oscillator exponent is
$a[n]=(p^n+p^{-n})y[n]$ for $n\ne0$. Since
$A(p^{-1}z)=:\!Y(z)Y(P^{-1}z)\!:$, we have
$:\!U(z)A(p^{-1}z)^{-1}\!:=V(z)$.
We call $U$ the highest term and $V$ the lower term.

To relate these terms by a shift, we seek a screening field $S_b$
for each $b\in\{q^{-1},t\}$ such that $S_b(bz)$ is a scalar
multiple of $\nn{A(z)S_b(b^{-1}z)}$. Subtracting the two shifted
oscillator exponents multiplies the coefficient of $z^{-n}$ by
$b^{-n}-b^n$. To recover $a[n]$ we therefore divide by this factor.

The translation $E_c$ sends the vacuum polynomial $1$ in sector
$\lambda$ to $1$ in sector $\lambda+c$. With $\beta=\log t/\log q$
for a fixed choice of logarithms, $S_b(z)$ is the normally
ordered exponential with exponent
$\sum_{n\ne0}a[n]z^{-n}/(b^{-n}-b^n)$, multiplied on the left
by $E_{-2\beta}z^{-\lambda}$ for $b=q^{-1}$ and by
$E_2z^{\lambda/\beta}$ for $b=t$. At zero momentum
$\kappa_0=p^{-1}$, so $p^2A$ has scalar term one.
With these normalizations the shift identity is
\[
 S_b(bz)=p^2:\!A(z)S_b(b^{-1}z)\!:\,,
 \qquad b\in\{q^{-1},t\}.
\]
The screening operator $\operatorname{Res}_w S_b(w)\,dw$ extracts
the coefficient of $w^{-1}$. We take the input momentum to be zero
so that the powers of $w$ in the residue calculation are integral.
The output momentum is $-2\beta$ for $b=q^{-1}$ and $2$ for $b=t$.
We retain the momentum parameter in the neutral field formulas.

For a fixed $b$, the screening equation says that applying a mode
and then the screening operator gives the same result as screening
first and applying that mode in the translated sector. For $T=U+V$,
the two contributions to the difference cancel in the residue for
each of $b=q^{-1}$ and $b=t$. Thus $T$ satisfies both equations.
The link with the discrete screening condition is already visible
here. The same two Miura terms whose contributions cancel in the
residue give the Laurent expression for $T_n$ that is independent
of the choice of solution line.

We next compute the product at independent arguments $z,w$.
Writing $u=w/z$, we call the scalar factor introduced by normal
ordering the \emph{contraction} of the two fields. For two weight
fields it is the series $G(u)$ given by
\[
 Y(z)Y(w)=G(w/z):\!Y(z)Y(w)\!:,
 \qquad
 G(u)=\exp\!\sum_{n>0}
 \frac{(q^n-q^{-n})(t^n-t^{-n})}{n(p^n+p^{-n})}u^n.
\]
The contraction lies in $1+u\mathbb C(q,t)[[u]]$. Dividing
by the contraction of the two highest terms leaves only the
relative factors that enter the exchange relation.
The normalizing factor is $f=G^{-1}$. The two mixed terms have
scalar factors $S(u)$ and $S(u^{-1})$. We write $\kappa$ for
the coefficient of $(1-u)^{-1}$ in $S(u)$. Explicitly,
\begin{equation}\label{intro:rank-one-scalar}
 S(u)=\frac{(1-q^2u)(1-t^{-2}u)}{(1-u)(1-Pu)},
 \qquad
 \kappa=\frac{(1-q^2)(1-t^{-2})}{1-P}.
\end{equation}
The symbols $\iota_0,\iota_\infty$ denote
rational-function expansions at zero and infinity. These are the
radial expansions for the two orders of the spectral arguments.
Dividing by the highest-term contraction gives
\begin{align}
 f(u)T(z)T(uz)={}&:\!U(z)U(uz)\!:
   +\iota_0S(u):\!V(z)U(uz)\!:\notag\\
 &+\iota_0S(u^{-1}):\!U(z)V(uz)\!:
   +:\!V(z)V(uz)\!:.
 \label{quant:virfour}
\end{align}
The relative coefficients of the first and fourth terms are one.
For the second, the oscillator pairing changes by
$-(t-t^{-1})(q-q^{-1})p=1+P-q^2-t^{-2}$ in degree one,
with the corresponding powers in degree $n$. Exponentiation gives
$S(u)$. Reversing the arguments gives $S(u^{-1})$.
Thus these relative coefficients are rational although $G$ is a
formal series. Only the mixed terms have poles, at $u=1,P^{-1},P$.
With the formal delta function $\delta(u)=\sum_{n\in\mathbb Z}u^n$,
the identity
\[
 (\iota_0-\iota_\infty)(1-u/a)^{-1}=\delta(u/a)
\]
converts the poles into delta functions. We denote the identity
operator by $\mathbf1$. The exchange below compares the two orders
of the currents after division by their respective highest-term
contractions. The two delta functions record the ratios at which
the factors in a mixed normal product cancel.

\begin{proposition}[The rank-one current exchange]\label{quant:vir}
The current $T$ satisfies
\begin{equation}\label{quant:virex}
 \begin{split}
 f(w/z)T(z)T(w)-f(z/w)T(w)T(z)
   =\kappa\bigl(\delta(w/(Pz))-\delta(Pw/z)\bigr)\mathbf1.
 \end{split}
\end{equation}
\end{proposition}
\begin{proof}
A term $c/(1-u/a)$ contributes $c\delta(u/a)$ to the
difference of radial expansions, while its residue against
$du/u$ is $-c$. For $S(u)\,du/u$ the residues are $-\kappa$ at
$1$ and $\kappa$ at $P^{-1}$. Under inversion, the residues
change sign and the second pole moves to $P$.

At $u=1$ the two mixed normal products agree, so their delta
terms cancel. At $u=P^{-1}$ the factors in
$:\!V(z)U(P^{-1}z)\!:$ are inverses. At $u=P$ the same holds
for $:\!U(z)V(Pz)\!:$. Both products therefore equal $\mathbf1$.
The coefficients of $\delta(Pu)$ and $\delta(u/P)$ are respectively
$-\kappa$ and $\kappa$, as in \eqref{quant:virex}.
\end{proof}

How does this deformed Virasoro relation \cite{FR,Shiraishi}
compare with the discrete exchange \eqref{intro:rank-one-adjacent}? Since $w_{n+1}/w_n=P^{-1}$,
the cancellation of $V(z)U(P^{-1}z)$ in normal order is exactly
the cancellation of $Y_{2n+1}^{-1}Y_{2n+1}$ responsible for the
constant in \eqref{intro:rank-one-adjacent}. The coefficient
$1-v^{-2}$ comes from multiplication in the quantum torus,
whereas $\kappa$ comes from the contraction of the two fields.
Equation~\eqref{quant:virex} is
an identity of formal distributions, so substitution at the
support of a delta function is undefined. We will return to the
four rational coefficients in \eqref{quant:virfour} to recover
the discrete exchange in Section~\ref{intro:current-product}.

In rank one all the poles we used were simple. In higher rank
individual summands can have double poles even when the full
normalized product has only a simple pole.
Near a pole at $w/z=u_0\ne0$, we use the local coordinate $\zeta=1-(w/z)/u_0$. If $H$
is regular at zero, then $[\zeta^{-1}]\,\zeta^{-2}H(\zeta)=H'(0)$.
Thus the simple-pole coefficient can involve derivatives of
the scalar normalization as well as of the field factors. With
$D_z=z\partial_z$ and $w$ independent, the product rule gives
\begin{equation}\label{intro:normalized-derivative}
 \begin{split}
 D_z\bigl(f(w/z)T(z)T(w)\bigr)
 ={}&f(w/z)(D_zT(z))T(w)\\
 &+(D_zf(w/z))T(z)T(w).
 \end{split}
\end{equation}
Differentiating \eqref{quant:virfour} gives rational coefficients
only when both terms are retained. The same rule applies when
the extracted coefficient enters a further product.

\subsubsection{Fundamental currents and the two families of screening equations}

We now seek a current satisfying both families of screening
equations for each fundamental representation. We begin with
the characters prescribed by the two classical limits. To write
them we need to know which shifted weight fields correspond to
the same discrete variable on each branch.

Two spectral arguments can coincide in the classical limit
while their fields are distinct before specialization. Relative
to a common base $z_0$, we write an argument as $q^at^{-b}z_0$.
At $t=1$ the shift $q^a$ survives, and at $q=1$ the shift
$t^{-b}$ survives. We call $k=a$ or $k=b$, respectively, the
\emph{spectral index}. Removing the surviving factor leaves the
\emph{remaining spectral argument} $a_0=t^{-b}z_0$ or $q^az_0$.
The weight label is $r=-k$. For instance, $qz_0$ and
$qt^{-1}z_0$ both have label $-1$ on the $t=1$ branch, with
remaining arguments $z_0$ and $t^{-1}z_0$. On either branch
$p^{-s}z_0$ has label $s$. The quantum torus parameter $v$ is
$t^{-1}$ on the $t=1$ branch and $q$ on the $q=1$ branch.
In \cite{CW} the letter $v$ denotes the parameter held fixed.

On the $q=1$ branch the labels satisfy $r\equiv\epsilon_i\pmod2$,
where $\epsilon_i\in\{0,1\}$ and adjacent vertices have opposite
parities. The labels with these parities form the \emph{parity
component}. A \emph{spectral translation} $z\mapsto q^a t^{-b}z$
is allowed if it preserves the chosen component. On the $q=1$
branch this means that $b$ is even.

On each branch $\star$ denotes the product of based weight
monomials, extended by linearity. Thus
$[m]\star[n]=v^{\Omega(m,n)/2}[mn]$, where $\Omega$ pairs the
exponent arrays of $m$ and $n$ on that branch \cite{FHOO,JLO}.
Section~\ref{sec:minor-kernels} computes the pairing from the
Poisson brackets of the Miura ratios on the two branches.

On each branch $\mathcal K_v$ denotes the intersection of the
rank-one screening subalgebras over $\mathbb Z[v^{\pm1/2}]$.
On the $t=1$ branch these are the subalgebras of
Theorem~\ref{intro:invariants}.
On the $q=1$ branch we use the definition in
Section~\ref{sec:discrete-screening-algebras}. The generators
for color $i$ are the two-term sums below for all allowed
labels $(i,r-1)$,
\[
 a_{i,r}=Y_{i,r-1}Y_{i,r+1}\prod_{j\ne i}Y_{j,r}^{c_{ji}},
 \qquad [Y_{i,r-1}]+[Y_{i,r-1}a_{i,r}^{-1}],
\]
together with $[Y_{j,s}^{\pm1}]$ for all allowed labels with $j\ne i$.

A monomial is \emph{dominant} if all its weight exponents are
nonnegative. The fundamental element $F_v(Y_{i,r})$ is the
unique element of $\mathcal K_v$ with just one dominant monomial,
$[Y_{i,r}]$, of coefficient one. Setting $v=1$ gives a commutative
Laurent polynomial in the weight variables. On the $t=1$ branch
this polynomial is the $q$-character of the fundamental
representation at node $i$ of the quantum affine algebra
$U_q(\widehat{\mathfrak g})$. A $q$-character records the joint
eigenvalues of the Cartan currents as monomials in the weight
variables, with the dimensions of the corresponding generalized
eigenspaces as coefficients \cite{FRq}. On the $q=1$ branch the
specialization of $F_v(Y_{i,r})$ is the \emph{folded fundamental
character}. The effect of folding is visible in the root monomial
$a_{i,r}$ above. All factors of a given neighboring color $j$
occur at the same label $r$. For example, $c_{ji}=-2$ gives the
factor $Y_{j,r}^{-2}$.

We write $\chi_i(z)$ for the fundamental character with highest
monomial $Y_i(z)$, using the folded character on the $q=1$ branch.
In a character the symbols $Y_j(cz)$ are commuting variables.
The argument $z$ records a common shift of all the factors.

The classical Miura transformation expresses the $i$th Steinberg
coefficient of the difference equation as $\chi_i$ in the ratios
of principal minors, with the spectral shifts of the chosen branch
\cite{CW,Miura}. Thus $\chi_i$ plays the role of the sum of two
ratios in \eqref{intro:rank-one-classical-miura}. We seek a current
with this classical limit. More generally, each $q$-character
covered by Corollary~\ref{intro:lifts} is the specialization at
$t=1$ of a field satisfying both families of screening equations.
We use the same symbols $Y_j(cz)$ for the weight fields that
represent the character variables in normally ordered expressions.

\medskip
\noindent\textbf{Classical reduction.}
The weight torus on each branch becomes commutative at $v=1$.
On the $t=1$ branch we use $h=2\log t$ and $R_+=\mathbb C(q)[[h]]$.
On the $q=1$ branch we use $h=2\log q$ and $R_-=\mathbb C(t)[[h]]$.
We denote the ring on the chosen branch by $R$ and its fraction
field by $F$. The corresponding parameter $t-1$ or $q-1$ equals
$e^{h/2}-1=h/2+O(h^2)$ and gives the same filtration as $h$.
We expand fractional
powers of $v$ with constant term one. A scalar is integral if
its expansion has no negative powers of $h$.
A field is \emph{regular} at the specialization if its coefficients
are integral after expansion of the shifted arguments in $h$ and
cancellation of like terms. Its \emph{reduction} is the coefficient
of $h^0$ in this expansion.
For the discrete algebra, extending scalars from
$\mathbb Z[v^{\pm1/2}]$ to $R$ and then to $F$ gives
$\mathcal K_{v,R}=\mathcal K_v\otimes_{\mathbb Z[v^{\pm1/2}]}R$
and $\mathcal K_{v,F}=\mathcal K_{v,R}\otimes_R F$.

\medskip
\noindent\textbf{Weight fields and root fields.}
To represent the character variables we use one oscillator family
for each simple root. With $q_i=q^{d_i}$ and $p_i=q_i/t$, the
deformed Cartan matrix $C(q,t)$ and the oscillator pairings are
\[
 \begin{aligned}
 C(q,t)_{ii}&=p_i+p_i^{-1},\\
 C(q,t)_{ij}&=-\sum_{a=0}^{-c_{ij}-1}q^{-c_{ij}-1-2a}\quad(i\ne j),\\
 [y_i[n],y_j[m]]&=
 \delta_{n,-m}\frac{(t^n-t^{-n})(q_i^n-q_i^{-n})}{n}
       \bigl(C(q^n,t^n)^{-1}\bigr)_{ij}\quad(n,m\ne0).
 \end{aligned}
\]
Empty sums are zero. The matrix $C(q,t)$ is invertible over
$\mathbb C(q,t)$. In rank one the single entry of $C(q^n,t^n)$
is $p^n+p^{-n}$, so its inverse gives the factor
$1/(p^n+p^{-n})$ in \eqref{intro:rank-one-bosons}.
In the polynomial realization of the Fock module, we take
$\deg x_{i,r}=r$ for $r>0$. The modes act by
\[
 y_i[-r]=x_{i,r},\qquad
 y_i[r]=\sum_{j\in I}[y_i[r],y_j[-r]]
                      \frac{\partial}{\partial x_{j,r}}.
\]
We use two normalizations of the same fields. For the screening
equations we use weight fields $B_i$ and root fields $R_i$ with
vacuum value one. For the character formulas we restore the
constant factors and denote the fields by $Y_i$ and $A_i$,
respectively. The vacuum value is obtained by setting the
oscillator variables to zero in normal order at zero momentum.
The fields $B_i$ and the root oscillators $a_i[n]$ are
\[
 B_i(z)=\varkappa_i:
       \exp\!\left(\sum_{n\ne0}y_i[n]z^{-n}\right):,
 \qquad
 a_i[n]=\sum_j C(q^n,t^n)_{ji}y_j[n].
\]
For the simple roots $\alpha_i$ and fundamental weights $\omega_i$
our invariant form satisfies $(\omega_j,\alpha_i)=d_i\delta_{ij}$.
In momentum sector $\mu$ the momentum character
$\varkappa_i=q^{2(\omega_i,\mu)}$ equals one at $\mu=0$.
In rank one, with $\lambda=(\alpha_1,\mu)$, we have
$B_1=pY$ and the corresponding root field is $R_1=p^2A$.
In general the root field is
\begin{equation}\label{intro:q-root}
 R_i(z)=:\!B_i(p_i^{-1}z)B_i(p_i z)
 \prod_{j\ne i}\prod_{a=0}^{-c_{ji}-1}
 B_j(q^{-c_{ji}-1-2a}z)^{-1}\!:.
\end{equation}
Empty products are one. For a fixed neighbor $j$ with
$-c_{ji}>1$, the arguments of the $B_j$ factors coincide
at $q=1$ and remain distinct at $t=1$.

\medskip
\noindent\textbf{The screening equations.}
As in rank one, the root fields determine the ratios needed for
screening invariance. The corresponding screening fields, with
translations on the left, are
\[
 \begin{aligned}
 S_i^+(z)&=E_{-\beta\alpha_i/d_i}z^{-a_i[0]/d_i}
   :\exp\!\left(
       \sum_{n\ne0}\frac{a_i[n]z^{-n}}{q_i^n-q_i^{-n}}
          \right):,\\
 S_i^-(z)&=E_{\alpha_i}z^{a_i[0]/\beta}
   :\exp\!\left(
       -\sum_{n\ne0}\frac{a_i[n]z^{-n}}{t^n-t^{-n}}
          \right):,
 \qquad Q_i^\pm=\operatorname{Res}_z S_i^\pm(z)\,dz.
 \end{aligned}
\]
Here $a_i[0]$ acts by $(\alpha_i,\mu)$, and $E_\lambda$
sends the vacuum vector in sector $\mu$ to the vacuum vector
in sector $\mu+\lambda$.
In rank one the translations by $-\beta\alpha_1$ and $\alpha_1$
change the scalar momentum $(\alpha_1,\mu)$ by $-2\beta$ and $2$,
respectively. Thus $S_1^+=S_{q^{-1}}$ and $S_1^-=S_t$.
The choice of logarithms in $\beta=\log t/\log q$ affects
the charged zero modes. The neutral oscillator coefficients
remain rational. The ratios are
\[
 S_i^+(q_i^{-1}z)=:R_i(z)S_i^+(q_i z):,
 \qquad
 S_i^-(tz)=:R_i(z)S_i^-(t^{-1}z):.
\]
Each charge $Q_i^\pm$ maps the zero-momentum Fock module to the
module whose momentum is shifted by the translation in $S_i^\pm$.
Since a neutral field $U$ preserves momentum, each mode $U[n]$
acts on both modules. The screening equation compares these actions.
For a fixed sign $\varepsilon\in\{+,-\}$ it reads
\[
 Q_i^\varepsilon U[n]_{\rm in}
   =U[n]_{\rm out}Q_i^\varepsilon
 \qquad (i\in I,\ n\in\mathbb Z),
\]
where the output sector depends on $i$ and $\varepsilon$.

The two families of charges are $Q^+=(Q_i^+)_{i\in I}$ and
$Q^-=(Q_i^-)_{i\in I}$. We call $U$ \emph{$Q^+$-screened} if its
modes intertwine every $Q_i^+$, and \emph{$Q^-$-screened} if they
intertwine every $Q_i^-$. A \emph{doubly
screened} field satisfies both families of equations. This
amounts to $2|I|$ equations per mode. We distinguish the two conditions at
the outset. For fields admitting a finite normally ordered
expression over $\mathbb C(q,t)$ in the weight fields
$Y_i(q^at^{-b}z)$, $a,b\in\mathbb Z$, and their logarithmic
derivatives, either family implies the other
(Theorem~\ref{intro:pbw}(2)).

The denominators in the two screening fields explain the choice
on each branch. At $t=1$ the denominators $q_i^n-q_i^{-n}$
remain nonzero, so we use $Q_i^+$. At $q=1$ the denominators
$t^n-t^{-n}$ remain nonzero, so we use $Q_i^-$. On a fixed branch,
\emph{screened} means that the equations for this regular family
hold. Regularity of the coefficients of $U$ at the same
specialization is a separate condition.

We collect the conventions for the two branches here. The last
row gives the character we prescribe for each node.
\begin{equation*}
 \begin{array}{l|c|c}
       &t=1&q=1\\ \hline
 h&2\log t&2\log q\\
 R&R_+=\mathbb C(q)[[h]]&R_-=\mathbb C(t)[[h]]\\
 v&t^{-1}&q\\
 \text{label of }q^at^{-b}z_0&-a&-b\\
 \text{remaining argument}&t^{-b}z_0&q^az_0\\
 \text{regular charges}&Q_i^+&Q_i^-\\
 \chi_i&\text{fundamental }q\text{-character}&
        \text{folded fundamental character}
 \end{array}
\end{equation*}

\Needspace{5\baselineskip}
\medskip
\noindent\textbf{What the screening equations determine.}
So far we have used the oscillator pairing to construct the
screening fields. Conversely, suppose the pairing in opposite
degrees is unspecified and invertible in every positive degree. For each
$i$ we assume that a charged exponential satisfying one of the
two ratio identities gives a charge intertwining all $B_j$ with
$j\ne i$ on the entire zero-momentum Fock module. At one vertex
$i$ in each connected component of the Dynkin diagram we also
require it to intertwine
\[
 B_i(z)+\gamma_i:\!B_i(z)R_i(p_i^{-1}z)^{-1}\!:,
 \qquad \gamma_i\ne0,
\]
on that space. These conditions force the commutators
$[y_i[n],y_j[-n]]$ given above in terms of $C(q^n,t^n)^{-1}$
and give $\gamma_i=p_i^2$ at the chosen vertices
(Theorem~\ref{qsc:kernel}).

To recover the charged fields themselves, we impose the ratio
identities on every momentum sector. For a spectral power
$z^{\ell(\mu)}$ and step $u=q_i^{-1}$ or $t$, we fix the exponent
by requiring $\ell(\mu)\log u=(\alpha_i,\mu)\log q$.
A momentum translation by $\lambda$ multiplies $\varkappa_j$
by $q^{2(\omega_j,\lambda)}$. We assume that distinct allowed
momentum translations give distinct tuples
$(q^{2(\omega_j,\lambda)})_{j\in I}$ and that each translation
carries the vacuum vector to the vacuum vector in the translated
sector.
For each step these conditions determine the charged exponential
uniquely if its products with every weight field are compatible
(Theorem~\ref{qsc:kernel}(2)). Compatibility means that, after
removal of the common normally ordered product, the two scalar
factors are expansions at zero and infinity of the same rational
function of the argument ratio.

To compare the highest terms with the character formulas,
we multiply $B_i$ by the vacuum value prescribed for $Y_i$
in \cite[\S3.1]{FR}. This scalar is independent of the momentum
and is given explicitly in Section~\ref{qsc:free-bosons}.
When we replace $B_j$ by $Y_j$ in \eqref{intro:q-root},
the vacuum factors multiply to $p_i^{-2}$, giving
$A_i=p_i^{-2}R_i$. In rank one, writing $B=B_1=pY$, the
two-term field above is
\[
 B(z)+p^2:\!B(P^{-1}z)^{-1}\!:=pT(z).
\]
Thus both terms of $T$ have coefficient one in the $Y$ variables.

\medskip
\noindent\textbf{The highest term and the lower terms.}
The distinction between the two terms of the rank-one current
extends to all types. Each factor $Y_j(cz)^{\pm1}$ contributes $\pm\omega_j$ to
the weight of a monomial, independently of the shift $c$. By
\eqref{intro:q-root}, the root field $A_j$ has weight $\alpha_j$.
Multiplying by $A_j(cz)^{-1}$ in normal order thus subtracts
$\alpha_j$ from the weight. We call a weight \emph{lower} if it
is obtained from the highest weight by subtracting a nonzero
sum of simple roots.

In the $Y$ normalization, \cite[Conjecture~1]{FR} asks for a
doubly screened current with highest term $Y_i(z)$ for each $i$.
The remaining terms are required to be normally ordered
monomials without derivatives.

In the double-pole example preceding
\eqref{intro:normalized-derivative}, the simple-pole coefficient
is the derivative of the regular numerator. If this numerator
is a scalar times a normally ordered field, the derivative acts
on both factors. Differentiating a normally ordered exponential
brings down the derivative of its exponent. For $D_z=z\partial_z$ and
a fixed nonzero shift factor $c$, the \emph{weight derivative}
of order $m$ and the corresponding \emph{root derivative} are
\[
 \begin{aligned}
 D_z^m\log Y_j(cz)&=\sum_{n\ne0}(-n)^m y_j[n](cz)^{-n},\\
 D_z^m\log A_j(cz)&=\sum_{n\ne0}(-n)^m a_j[n](cz)^{-n},
 \end{aligned}
 \qquad m\ge1 .
\]
Here $\log$ refers to the exponent in normal order. The derivatives
act only on the spectral variable $z$. Since $A_j=p_j^{-2}R_j$, the root derivatives are unchanged
if we use $R_j$ in place of $A_j$.

In rank one the product formula for $A$ gives
\[
 D_z\log A(z)=D_z\log Y(pz)+D_z\log Y(p^{-1}z).
\]
More generally, \eqref{intro:q-root} expresses every root derivative
as a finite linear combination of shifted weight derivatives.
Expressing weight derivatives in terms of root derivatives
requires inverting the deformed Cartan matrix. The entries of the inverse
can have infinite Laurent expansions, so the reverse substitution
need not preserve finiteness.

Derivative-free formulas were known in type $A$
\cite{lim-AKOS,FFell}, for the first fundamental current in the
classical types \cite[Theorem~3]{FR}, and in rank two
\cite[Appendix~A]{bp}. We use Assakaf's formulas
\cite[Theorem~4]{Assakaf} for all nodes of $A,B,C,G_2$ and for
the nodes of $D,E_6,E_7,F_4$ specified in
Section~\ref{qsc:types-and-nodes}. For the remaining currents we
use explicit adjoint fields and residues of normalized products.

A multiple pole can contribute logarithmic root derivatives to
the residue. Allowing these derivatives in the lower terms gives
the following existence result.

\Needspace{10\baselineskip}
\begin{introtheorem}[Fundamental currents in every finite simple type]
\label{intro:fundamental}
For each node $i$ of the Dynkin diagram of a finite-dimensional
simple Lie algebra $\mathfrak g$, there is a current $T_i(z)$
whose modes intertwine both $Q_j^+$ and $Q_j^-$ for every simple
root $j$. It is regular at the generic points of both divisors
$t=1$ and $q=1$. At $t=1$ it specializes to
\[
 T_i(z)\big|_{t=1}=\chi_i(z),
\]
the fundamental $q$-character with highest monomial $Y_i(z)$.

The current $T_i(z)$ is a finite sum of normally ordered terms
with coefficients in $\mathbb C(q,t)$. Its highest term is $Y_i(z)$
with coefficient one and no derivatives. Each lower term is a
normally ordered product of $Y_i(z)$ with shifted root fields and
their inverses, multiplied by a polynomial in the logarithmic Euler
derivatives of shifted root fields.
\end{introtheorem}

In type $F_4$, for instance, the two endpoint currents have
derivative-free expressions \cite[Theorem~4]{Assakaf}.
After division by the contraction of the two highest terms,
the self-product of an endpoint current has a simple pole whose
residue gives the adjacent interior current up to a nonzero scalar.
Individual summands of this normalized product can have double poles.
Their contributions to the residue involve first derivatives of
the numerators. The coefficients of the resulting field
derivatives vanish at $t=1$.

What do we recover on the $q=1$ branch? On the zero-momentum
input sector the creation part of $S_j^-(w)$ contains only
nonnegative powers of $w$. Every term contributing to its
residue therefore contains an annihilation operator whose
action carries a factor $q_j^2-1$ (see the proof of
Lemma~\ref{app:sc-free}). Direct specialization would give
the zero equation. For a regular neutral field we first divide
the difference of the two sides of the $Q_j^-$ intertwining
equation by $q_j^2-1$ and then set $q=1$. Among finite normally
ordered expressions, the common solutions of these equations
form the \emph{classical screening kernel}.

For normalized products we use the same doubly screened currents
$U_i=T_i$ on both branches. At either divisor their reductions
and the allowed spectral translates of these reductions generate
the classical screening kernel as a differential algebra with
derivation $D_z=z\partial_z$
(Theorem~\ref{loc:fundamental-existence}(2)).

To prescribe the reduction at each node we use the doubly
screened fields $\widetilde U_i$. At $t=1$ we already have
$\widetilde U_i=T_i$ with reduction $\chi_i$. At $q=1$ the
reduction of $T_i$ may differ from the prescribed folded
character. We correct it, when necessary, by adding doubly
screened terms of lower weight. These terms may contain weight
derivatives, whereas the original $T_i$ involve only root
derivatives.
On each formal branch the modes of either family generate
the same closed algebra (Section~\ref{intro:sec:modes}).

\subsubsection{Integral representatives and quantum cluster multiplication}
\label{intro:current-product}

In this subsubsection we relate the fundamental currents to the
generators of the discrete quantum algebra $\mathcal K_v$. On the
$t=1$ branch, Theorem~\ref{intro:fundamental} gives a current
$T_i(z)$ with classical reduction $\chi_i(z)$. If $z$ has label
$r$, the fundamental element $F_v(Y_{i,r})$ gives the same
$q$-character at $v=1$ upon identifying the labels with the
corresponding arguments. We will pass from the current to the
discrete element with $v$ still variable and use this map to
realize multiplication in $\mathcal K_v$.

\Needspace{6\baselineskip}
\medskip
\noindent\textbf{From a current to a discrete Laurent polynomial.}
In rank one we have $p=qv$ with $v=t^{-1}$. At argument $px$
the current of \eqref{intro:rank-one-fields} takes the form
\[
 T(px)=Y(px)+\nn{Y(p^{-1}x)^{-1}}.
\]
Relative to the scale $x$ the two weight factors have indices
$1,-1$ and hence labels $-1,1$. Replacing the arguments by
these labels gives
\[
 [Y_{1,-1}]+[Y_{1,1}^{-1}]=F_v(Y_{1,-1})=T_0,
\]
where we identify the weight torus with its image under $\Phi$
as in \eqref{intro:rank-one-miura}. At the next site,
$T(p^{-1}x)$ gives $T_1=[Y_{1,1}]+[Y_{1,3}^{-1}]$.
The labels alone cannot distinguish all currents. Relative to
the same base $x$, the highest terms of $T(px)$ and $T(pvx)$
both have index $1$ and label $-1$. Their remaining arguments
are $vx$ and $v^2x$, respectively. The lower terms both have
label $1$, so both currents give the same two labeled monomials.

To multiply currents we need to keep track of their individual
terms. A \emph{normal symbol} is a finite sum of normally ordered
monomials in the weight fields and their inverses, with polynomial
coefficients in the weight derivatives. In rank one the root
field relates the lower term to the highest one,
\[
 T(z)=Y(z)+\nn{Y(z)A(p^{-1}z)^{-1}}.
\]
More generally, two monomials lie in the same \emph{root coset}
if one is obtained from the other by multiplying in normal order
by shifted root fields and their inverses. Here we retain all
spectral arguments. By Theorem~\ref{intro:fundamental} the monomials
of each fundamental current belong to one root coset. Its highest
monomial provides a natural reference for comparing contractions.

\Needspace{6\baselineskip}
\medskip
\noindent\textbf{Recovering quantum multiplication in rank one.}
We now recover the relation between $T_0$ and $T_1$ from the
product of $T(px_1)$ and $T(p^{-1}x_2)$. When $x_1=x_2$ their
arguments have the ratio $p^{-2}$ of Proposition~\ref{quant:vir}.
We keep $x_1,x_2$ independent and divide the product by the
contraction of its highest terms. In \eqref{quant:virfour}
the lower term of the first current and the highest term of
the second give
\[
 S\left(p^{-2}\frac{x_2}{x_1}\right)H(x_1,x_2),\qquad
 H(x_1,x_2)=\nn{Y(p^{-1}x_1)^{-1}Y(p^{-1}x_2)}.
\]
The exponents at label $1$ cancel for all $x_1,x_2$, so the
discrete monomial is $1$. The field factors cancel only at
$x_1=x_2$, where the scalar has a pole.

How can we evaluate this term at a common scale? Removing the
principal parts of a rational function at its finite nonzero
poles leaves its \emph{Laurent-polynomial part}. For a function
bounded at zero and infinity this part is constant and equals
the value at infinity. For $S(p^{-2}x_2/x_1)$ we would get
$1$ in either variable.

The quantum torus distinguishes the two orders of multiplication.
The highest monomials $[Y_{1,-1}]$ and $[Y_{1,1}]$ have skew
pairing $-2$, so their
product has coefficient $v^{-1}$ in the indicated order and $v$
in the reverse order. The mutually inverse discrete factors of $H$ give
the unit in either order. Thus, with the highest coefficient
normalized to one, the coefficient of the unit must be $v$
in the first order and $v^{-1}$ in the second.

The factorization
\[
 S\left(p^{-2}\frac{x_2}{x_1}\right)
 =\frac{v^2x_1-x_2}{x_1-x_2}\,
  \frac{x_2-q^2x_1}{x_2-q^2v^2x_1}
\]
shows how to recover both values. We isolate the first factor
by setting $q=0$ in this rational function alone, with
$v,x_1,x_2$ fixed. The currents still have generic parameters
$q,t$. The first factor, which we call the \emph{leading factor},
takes the values $v^2$ and $1$ at $x_2/x_1=0$ and $\infty$,
respectively. Multiplication by $v^{-1}$ gives the required
values $v$ and $v^{-1}$. Thus the coefficient we seek for $H$,
with the highest coefficient normalized to one, is
\[
 c(x_1,x_2)=\frac{vx_1-v^{-1}x_2}{x_1-x_2}.
\]

Section~\ref{atlas:sec:gauge} obtains this coefficient by a single
rescaling $\SymbolChange$ of normally ordered monomials, called
the \emph{change of normal symbols}. In our example the inverse
root $A(x_1)^{-1}$ in the first current has weight factors at
indices $-1$ and $1$. The highest term of the second current
has index $-1$, so it meets one endpoint of this inverse root.
By \eqref{atlas:eq:B} this pairing contributes $v^{-1}$. By
\eqref{atlas:eq:neutral-change} the remaining rescaling cancels
the second factor of $S(p^{-2}x_2/x_1)$ displayed above.
The other three coefficients in \eqref{quant:virfour} are
$1,S(p^2x_1/x_2),1$. All three become $1$ under the same
normalization.

Reversing the currents gives the same rational coefficients
with the opposite order of expansion. In each order we begin the extraction with the
scale of the leftmost current. For $c$ we have
\[
 \begin{aligned}
 c(x_1,x_2)&=v+(v-v^{-1})\frac{x_2}{x_1-x_2},\\
 c(x_1,x_2)&=v^{-1}+(v-v^{-1})\frac{x_1}{x_1-x_2}.
 \end{aligned}
\]
With $x_2$ fixed the first line gives Laurent-polynomial part
$v$ in $x_1$. With $x_1$ fixed the second gives $v^{-1}$ in
$x_2$. The three other terms give the same sum of based monomials
in both orders,
\[
 \mathcal M=[Y_{1,-1}Y_{1,1}]+[Y_{1,-1}Y_{1,3}^{-1}]
                  +[Y_{1,1}^{-1}Y_{1,3}^{-1}].
\]
Restoring the torus factors of the highest pair gives
\[
 T_0\star T_1=v^{-1}(\mathcal M+v),\qquad
 T_1\star T_0=v(\mathcal M+v^{-1}).
\]
Eliminating $\mathcal M$ recovers \eqref{intro:rank-one-adjacent},
\[
 T_0\star T_1-v^{-2}T_1\star T_0=1-v^{-2}.
\]

What did we lose by passing to the discrete monomials?
For the field we take the Laurent-polynomial part of each
matrix coefficient of the entire expression $cH$ in the changed
symbols. Since $H(x_2,x_2)=\mathbf1$, subtracting the principal
part of $cH$ at $x_1=x_2$ in the variable $x_1$ leaves
\[
 vH(x_1,x_2)+(v-v^{-1})x_2
       \frac{H(x_1,x_2)-\mathbf1}{x_1-x_2}.
\]
At $x_1=x_2=x$ this is
$v\mathbf1-(v-v^{-1})D_x\log Y(p^{-1}x)$, with
$D_x=x\partial_x$. The derivative comes from the first factor
of $H$. It disappears when we pass from the changed symbols to
the discrete monomials, leaving exactly $v$
(Lemma~\ref{atlas:lem:extract}).

\Needspace{6\baselineskip}
\medskip
\noindent\textbf{The construction in arbitrary rank.}
In the example we discarded a derivative that arose after the
change of normal symbols. We write $\rho$ for the passage from
the changed symbols to the discrete weight torus. For a monomial $m$ with
exponent array $a$, we add the exponents at each color $i$ and
index $k$ to obtain the exponent $\bar a_{i,-k}$ at label $-k$.
Then $\rho(\nn{m})=[Y^{\bar a}]$, and $\rho$ sets all
positive-order weight derivatives to zero.

For an input field we must first account for the scalars that
depend on the arguments forgotten by $\rho$. We thus define the full
projection $\pi$ by composing the change of symbols $\SymbolChange$
with $\rho$,
\[
 \SymbolChange(\nn{m})=\SymbolChange(m)\nn{m},\qquad
 \pi=\rho\circ\SymbolChange .
\]
In a product of two currents we divide each contraction by that
of the reference terms. The multipliers $\SymbolChange(m)$
replace these relative contractions by their leading factors
and supply the powers of $v$ in the torus product. We compute
the leading factors at fixed spectral indices, $v$ and ratios
of remaining arguments. We use $q=0$ on
the $t=1$ branch and $t^{-1}=0$ on the $q=1$ branch. These
auxiliary evaluations determine the normalization at generic $q,t$.

Comparing monomials in a root coset determines relative
multipliers. To fix the normalization across cosets we choose a
complement to the subgroup of root exponents. Every exponent
then splits uniquely into a sum of root exponents with integer
coefficients and an element of the complement. We use the
complement generated by the allowed weight exponents at indices
$0\le k<2\ell_i$ in color $i$, with $\ell_i=d_i$ at $t=1$
and $\ell_i=1$ at $q=1$, keeping the full arguments
(Lemma~\ref{atlas:lem:split}). For a fundamental current with
highest term $E$, the change of symbols multiplies $E$ by
$\SymbolChange(E)$. Dividing the current by this scalar restores
the coefficient one after projection.

A derivative already present in the input can act on the scalar
multiplier before we apply $\rho$. Indeed, suppose a normally
ordered monomial $M(x)$ varies with an auxiliary argument $x$ at
fixed indices and $\SymbolChange(M(x))=d(x)M(x)$. Differentiating
before identifying arguments gives
\[
 \SymbolChange(D_xM)=(D_xd)M+d\,D_xM.
\]
Applying $\rho$ kills $d\,D_xM$, but $(D_xd)\rho(M)$ can be nonzero.

For instance, on the $t=1$ branch in rank one we have
\[
 M(x)=\nn{Y(qa)A(q^2ax)^{-1}},\qquad a\ne0.
\]
The inverse root contributes inverse weights at indices $1,3$.
On passing to the discrete labels the exponents at index $1$
cancel, leaving a single inverse weight at label $-3$. The contraction of $Y(qa)$ with the normally ordered
inverse of $A(q^2ax)$ is
\[
 \frac{1-t^{-1}x}{1-tx}\,g(x),\qquad
 g(x)=\frac{1-q^2tx}{1-q^2t^{-1}x}.
\]
The first factor is the leading one. Removing $g(x)$ gives
$d(x)/d(1)=g(1)/g(x)$, so
\[
 \frac{\left.\pi(D_xM)\right|_{x=1}}{d(1)}
  =\frac{q^2(t-t^{-1})}{(1-q^2t)(1-q^2t^{-1})}
    [Y_{1,-3}^{-1}].
\]

For the mixed coefficient $c(x_1,x_2)$, taking the Laurent-polynomial
part first in $x_1$ gave $v$, while starting with $x_2$ gave
$v^{-1}$. For several fields we likewise extract in the order of
the factors. Each input has an independent \emph{external scale}
$x_j$. At index $k$ its arguments have the form
\[
 \begin{cases}
 q^k x_jv^m,\quad v=t^{-1}, & t=1\text{ branch},\\
 t^{-k}x_jv^m,\quad v=q, & q=1\text{ branch},
 \end{cases}
 \qquad m\in\mathbb Z.
\]
Thus the remaining arguments in one input lie in $x_jv^{\mathbb Z}$.
The same convention applies to the reference monomials and the
arguments at which derivatives are evaluated. An \emph{allowed}
assignment sends $x_j$ to $b_j=bv^{m_j}$, $m_j\in\mathbb Z$,
for a common nonzero scale $b$. We keep $b$ as a variable or
evaluate it at a unit of $R$.

For the fundamental currents $U_i$ we divide the ordered product
by the pairwise contractions of their highest monomials, apply
$\SymbolChange$ and normalize the highest coefficient to one.
In each matrix coefficient of the resulting expression we take
the Laurent-polynomial part in $x_1$ and evaluate it at $b_1$.
We repeat this operation for each successive scale $x_j$,
evaluating at $b_j$ and keeping the later scales independent.

The same extraction also applies to more general screened
fields. We write $\mathscr S_F$ for the space of neutral screened
fields admitting a finite normally ordered expression over $F$
with the prescribed shifts. Its integral submodule is $\mathscr S_R$. In $\mathscr S_F^0$ the scalar coefficients are
invariant under dilation of the input scale. In intermediate
products we allow rational functions of the independent scales.

For two fields $U,V\in\mathscr S_F^0$ we denote the regularized
product by $\mu(U,V)$. Each field may have terms in several
root cosets. We work separately with each pair of cosets,
choosing a reference monomial in each coset. A reference need
not occur in the input. We keep all factors depending on $x_2/x_1$
inside the extraction, undo $\SymbolChange$, restore the scalar
factors of the references, including their torus factor, and
sum over the pairs. Definition~\ref{atlas:def:regularized-product}
gives the formula and the modified contractions required when
weight derivatives occur.

\Needspace{6\baselineskip}
\medskip
\noindent\textbf{Choosing integral representatives.}
The essential property of the regularized product is
\[
             \pi(\mu(U,V))=\pi(U)\star\pi(V).
\]
It gives an associative multiplication on classes of screened
fields with the same discrete image. Why pass to these classes?

For example, suppose we use $(b_1,b_2)=(vb,b)$ at each
multiplication and take the empty monomial as reference for
the unit. Since all contractions with the unit are trivial,
$\mu(U,1)(b)=U(vb)$. Thus
\[
 \mu(\mu(U,1),1)(b)=U(v^2b),\qquad
 \mu(U,\mu(1,1))(b)=U(vb).
\]
For $U(b)=T(pb)$ these are distinct rank-one currents at
generic $v$, yet both represent $T_0$.

To obtain an associative product on fields we choose one
screened representative $\sigma_{\boldsymbol b}(f)$ of each
discrete element $f$. Such a right inverse of $\pi$ is called
a \emph{section}. We choose representatives on the basis of
ordered products of fundamental elements
(Proposition~\ref{atlas:prop:source-bases}). For each basis word
of length $s$ we choose an allowed tuple $(b_1,\ldots,b_s)$
for extraction. The subscript $\boldsymbol b$ on $\sigma$
records the choices for all words. After forming $\mu(U,V)$
we return to the chosen representative of its discrete image,
\[
 U\star_{\boldsymbol b}V
     =\sigma_{\boldsymbol b}\bigl(\pi(\mu(U,V))\bigr).
\]

When arguments coalesce, poles can cancel across root cosets.
On the $t=1$ branch, Taylor expansion in $x$ gives
\[
 \left.\frac{T(pvx)-T(px)}{v-1}\right|_{v=1}
       =\left.x\partial_x T(px)\right|_{v=1}.
\]
The highest terms of the two rank-one currents have the same
label $-1$ but different remaining arguments $v^2x$ and $vx$.
At index $1$ these give distinct generators of the complement
in Lemma~\ref{atlas:lem:split}. Thus the currents lie in different
root cosets. Each coset contributes a simple pole to the quotient,
although the sum is regular. To conclude that $\mu(U,V)$ is integral,
Theorem~\ref{intro:section}(2) assumes integrality separately
in each root coset of each input, with all arguments retained.

The isomorphisms in Theorem~\ref{intro:section}(3) and~(5)
extend to completions. For an $R$-module $M$ we write
$\widehat M=\varprojlim_N M/h^NM$. An $R$-linear choice of
representatives extends to these completions because it
preserves divisibility by every $h^N$.

The charts in part~(4) are those of Section~\ref{atlas:sec:source-charts}.
On the $t=1$ branch the initial variables are images of quantum
unipotent minors indexed by prefixes of a reduced word for the
longest Weyl group element of $\widetilde G$
\cite[Theorem~8.1]{FHOO}. The word and its labels are chosen
as in Definition~\ref{loc:height-datum} and
\cite[Definitions~4.1 and~4.3]{FHOO}. On the $q=1$ branch the interval
$r,r+2,\ldots,r+2(s-1)$ at color $i$ gives a variable with
highest monomial $\prod_{j=0}^{s-1}Y_{i,r+2j}$. Both charts use
invariant Miura expressions. Individual minors require the
fields of Section~\ref{intro:minor-fields}.

\Needspace{10\baselineskip}
\begin{introtheorem}[Quantum exchange relations for integral current representatives]
\label{intro:section}
In finite type, on either branch, we use a fixed connected
spectral component, the regular family of screening charges
and a fixed order of extraction.
\begin{enumerate}
\item \textup{\textbf{Projection.}}
The $F$-linear map $\pi=\rho\SymbolChange:\mathscr S_F\to
\mathcal K_{v,F}$ is surjective and
$\pi(\mathscr S_R)\subseteq\mathcal K_{v,R}$.
Suppose a screened fundamental current $U$ has derivative-free
highest term $E=Y_i(z)$ of coefficient one at label $(i,r)$.
After replacing arguments by labels, each other monomial is
required to be $Y_{i,r}$ times a nonempty product of inverse
simple-root monomials. Then
\[
 U^\flat=\SymbolChange(E)^{-1}U
 \quad\Longrightarrow\quad \pi(U^\flat)=F_v(Y_{i,r}).
\]

\item \textup{\textbf{Product on the quotient.}}
For $U,V\in\mathscr S_F^0$ at independent scales $x_1,x_2$,
all remaining arguments of input $j$ and its references in the
respective root cosets must lie in $x_jv^{\mathbb Z}$. For every
such choice and every $b_1,b_2\in bv^{\mathbb Z}$,
\[
 \mu(U,V)\in\mathscr S_F^0,\qquad
 \pi\mu(U,V)=\pi(U)\star\pi(V).
\]
The output has remaining arguments in $bv^{\mathbb Z}$ and is
integral if each root-coset component of each input is integral
with full arguments retained. The quotient product is associative and independent
of the references and evaluations. Projection induces a unital
algebra isomorphism
$\mathscr S_F^0/(\ker\pi\cap\mathscr S_F^0)\simeq\mathcal K_{v,F}$.

\item \textup{\textbf{Product on representatives.}}
For every allowed $\boldsymbol b$, ordered extraction gives
an $R$-linear right inverse
\[
 \sigma_{\boldsymbol b}:\mathcal K_{v,R}\longrightarrow
 \mathscr S_R\cap\mathscr S_F^0,\qquad \sigma_{\boldsymbol b}(1)=1.
\]
For $U,V$ in its image we use independent scales as in (2).
Once $\sigma_{\boldsymbol b}$ is fixed, the product
\[
 U\star_{\boldsymbol b}V
 =\sigma_{\boldsymbol b}\bigl(\pi\mu(U,V)\bigr)
 =\sigma_{\boldsymbol b}\bigl(\pi(U)\star\pi(V)\bigr)
\]
depends only on the discrete projections of $U$ and $V$.
The auxiliary choices in (2) disappear under $\pi$.
With this product $\sigma_{\boldsymbol b}$ is a unital algebra
isomorphism onto its image, also after separated completion.

\item \textup{\textbf{Mutation.}}
Every polynomial exchange $XX'=c_+M_++c_-M_-$ in the indicated
charts lifts with all frozen factors and scalars unchanged,
\[
 \sigma_{\boldsymbol b}(X)\star_{\boldsymbol b}\sigma_{\boldsymbol b}(X')
 =c_+\sigma_{\boldsymbol b}(M_+)+c_-\sigma_{\boldsymbol b}(M_-).
\]
For each prescribed finite mutation sequence the map in (3)
extends to the required finite quantum tori and their division
rings of fractions. The extensions agree on enlarging the supports
and intertwine rational mutation. Inverses are taken for $\star_{\boldsymbol b}$.

\item \textup{\textbf{Change of arguments.}}
For two allowed assignments, $\sigma_{\boldsymbol b'}\pi$ is
an $R$-algebra isomorphism from the image of $\sigma_{\boldsymbol b}$
to that of $\sigma_{\boldsymbol b'}$ with their respective products.
It extends to the separated completions and the localizations in (4).
\end{enumerate}
\end{introtheorem}

The support condition in (1) holds for the $U_i$ by
Theorem~\ref{loc:fundamental-existence}(2). In (3) we order
the fundamental factors by increasing spectral label, with a
fixed order of colors at ties \cite{FHOO,JLO}. After the
extraction described above we undo $\SymbolChange$ to obtain
the representative of the ordered word with highest coefficient
one in the discrete algebra. Equations~\eqref{atlas:eq:gauges}
and~\eqref{atlas:eq:regularized-product} give the normalizations.

The equality $\pi\sigma_{\boldsymbol b}=\mathrm{id}$ gives
associativity on the chosen representatives. Part~(5) compares
the products for different choices of representatives.

If a commutator equals $h^m f$ in $\mathcal K_{v,R}$, its chosen
representative is $h^m\sigma_{\boldsymbol b}(f)$ by $R$-linearity.
In rank one on the $t=1$ branch,
\eqref{intro:rank-one-adjacent} gives
$T_0\star T_1-T_1\star T_0=(e^h-1)(T_1\star T_0-1)$.
Dividing by $h$ and reducing modulo $h$ gives $T_0T_1-1$,
the bracket of neighboring coefficients in
\eqref{intro:rank-one-poisson}.

Theorem~\ref{intro:section} allows us to choose the representatives
and defines their product. When the fields and their product are
prescribed in advance, Theorems~\ref{ex:standard} and~\ref{ex:ordinary}
give criteria for agreement with the discrete algebra on the
$t=1$ and $q=1$ branches, respectively. In type $A$,
Theorem~\ref{ex:typeA-words} verifies the $t=1$ criterion for
Miura currents with the linear orientation. We discuss the
$q=1$ comparison for the interval variables in
Section~\ref{intro:sec:tsystem}.

On the $t=1$ branch the extraction of Laurent-polynomial parts
also lets us prescribe the specialization of a field. The proposed
correspondence between representations and fields
in \cite[\S8.6]{FRq} and \cite[Conjecture~3.2]{bp} requires the field
attached to a representation to recover its $q$-character at $t=1$.
We obtain the following existence result. We write
$\chi_q(V)(z)$ for the $q$-character of $V$ with all its
spectral arguments multiplied by $z$.

\Needspace{7\baselineskip}
\begin{introcorollary}[Screened lifts of $q$-characters]
\label{intro:lifts}
We assume that $V$ is a finite-dimensional module of type~$1$
over $U_q(\widehat{\mathfrak g})$ and that $\chi_q(V)(z)$ is
a polynomial with integer coefficients in the fundamental
$q$-characters $\chi_i(q^kz)$, where the labels $(i,-k)$
belong to the chosen component of the spectral quiver. Then
there exists a doubly screened field $T_V(z)$ given by a finite
normally ordered expression with coefficients in $\mathbb C(q,t)$.
It is regular at $t=1$ and satisfies
\[
                     T_V(z)\big|_{t=1}=\chi_q(V)(z).
\]
\end{introcorollary}

The polynomial description of $q$-characters \cite{FRq} allows
general spectral parameters. The hypothesis here requires the
parameters in the polynomial to lie in the chosen component.
For a fixed polynomial expression and an ordering of the factors
in each product, we lift the products separately, keeping the
arguments independent until extraction. Every extraction order
gives the prescribed specialization. Corollary~\ref{intro:lifts}
makes no assertion that these choices give the same field.
The uniqueness assertion in \cite[Conjecture~3.2]{bp} concerns
the construction specified there.

\subsection{Generalized minors and Laurent coefficients of current products}
\label{intro:minor-fields}

In Section~\ref{intro:current-product} we recovered the exchange
\eqref{intro:rank-one-adjacent} between consecutive equation
coefficients $T_n$ and $T_{n+1}$ from a product of deformed
Virasoro currents. The original cluster exchange
\eqref{intro:rank-one-exchange} also involves the principal minors,
\[
                  Q_nT_n=v^{1/2}Q_{n-1}+v^{-1/2}Q_{n+1}.
\]
Can we represent the individual $Q_n$ by fields and recover the
two terms on the right from a single operator product?

The Miura ratios determine the $Q_n$ only up to a common rescaling.
Every element of the discrete algebra in Theorem~\ref{intro:section}
is invariant under this rescaling, as is every fraction of such
elements. To represent the minors themselves we take a graded direct
sum of copies of the Fock module. The degree of each minor
records how it transforms under rescaling.

In this subsection we first recover the two neighboring minors
in rank one and then realize quantum mutation in a finite chart
of generalized minors. We also show how to recover Laurent
coefficients from derivatives at a regular point when the
relative contractions are rational. Finally, we give a criterion
for a simple pole to yield another fundamental current.

\subsubsection{Recovering neighboring principal minors from a rank-one current product}

In this subsubsection we construct a field for the principal
minors and multiply it by the rank-one current $T$ of
\eqref{intro:rank-one-fields}. One neighbor is determined by a
pole of this product. To recover the other we compute the
contribution of the singular summand to the constant term.

\Needspace{6\baselineskip}
\medskip
\noindent\textbf{From a Miura ratio to a minor.}
The rescaling $Q_n\mapsto cQ_n$ assigns the same degree $\gamma$
to every $Q_n$. The ratios of consecutive minors and the
coefficients $T_n$ have degree zero. We use one copy of the Fock module
for each degree in $\mathbb Z\gamma$. The translation $E_\gamma$ sends
the copy of degree $m\gamma$ to that of degree $(m+1)\gamma$.
It commutes with the oscillators and preserves Heisenberg momentum.
This distinguishes $E_\gamma$ from the translations in the
screening fields, which shift momentum.

In the classical identity $Y_{2n+1}=Q_n/Q_{n+1}$ the label of
the ratio lies halfway between the labels of the two minors.
For $p=q/t$ and $z=p^{-(2n+1)}z_0$, the arguments of $Q_n$ and
$Q_{n+1}$ are therefore $pz$ and $p^{-1}z$. We therefore seek a
minor field $Q^{\mathrm d}$ satisfying
\[
 Q^{\mathrm d}(pz)=:\!Y(z)Q^{\mathrm d}(p^{-1}z)\!:_{\mathrm W}.
\]
Here $:\!\cdot\!:\!_{\mathrm W}$ places the translation to the
left of the oscillators. An inverse inside the colons reverses
the translation and inverts the normally ordered exponential.
The superscript $\mathrm d$ indicates that we equip $E_\gamma$
with a zero-mode factor and an oscillator exponential. We seek
a field of the form
\[
 :\!E_\gamma z^\delta
      \exp\!\left(\sum_{n\ne0}a_ny[n]z^{-n}\right)\!:_{\mathrm W}.
\]
Both sides of the difference equation shift the degree by $\gamma$.
Comparing their oscillator exponents and zero-mode factors gives
\[
           (p^{-n}-p^n)a_n=1,\qquad p^{2\delta}=\kappa_0 .
\]
We choose logarithms with $\log p\ne0$ and
$\log(p^{\pm1}z)=\log z\pm\log p$, and fix $\delta$ by
$2\delta\log p=\log\kappa_0$. Allowing the power $z^\delta$
in addition to Laurent powers, we obtain
\begin{equation}\label{intro:rank-one-dressed}
 Q^{\mathrm d}(z)=:\!E_\gamma
 z^{\log\kappa_0/(2\log p)}
 \exp\!\left(\sum_{n\ne0}
             \frac{y[n]}{p^{-n}-p^n}z^{-n}\right)\!:_{\mathrm W}.
\end{equation}

The auxiliary translations cancel in the corresponding Miura ratio,
\begin{equation}\label{intro:rank-one-ratio}
 :\!Q^{\mathrm d}(pz)Q^{\mathrm d}(p^{-1}z)^{-1}\!:_{\mathrm W}
       =Y(z).
\end{equation}

On the $t=1$ branch we use $u=p^{-2n}z_0$, so the argument of
the current representing $T_n$ is $w_n=pu$. The three consecutive
minors have arguments
\[
 \begin{array}{c|ccc}
 \text{principal minor}& Q_{n-1}&Q_n&Q_{n+1}\\ \hline
 \text{field argument}&p^2u&u&p^{-2}u
 \end{array}
 \,.
\]
Applying \eqref{intro:rank-one-ratio} at $pu$ and $p^{-1}u$ gives
\[
 \begin{aligned}
 :\!Q^{\mathrm d}(u)Y(pu)\!:_{\mathrm W}
     &=Q^{\mathrm d}(p^2u),\\
 :\!Q^{\mathrm d}(u)Y(p^{-1}u)^{-1}\!:_{\mathrm W}
     &=Q^{\mathrm d}(p^{-2}u).
 \end{aligned}
\]
Thus the two Miura summands of $T(pu)$ already give the two
neighbors in normal order. In the operator product each summand
carries its own contraction. How can we separate their contributions?

\Needspace{7\baselineskip}
\medskip
\noindent\textbf{A pole and a regular value.}
We first keep $w$ independent of $u$. With $x=w/u$ we write
\[
 H_+(u,w)=:\!Q^{\mathrm d}(u)Y(w)\!:_{\mathrm W},\qquad
 H_-(u,w)=:\!Q^{\mathrm d}(u)Y(p^{-2}w)^{-1}\!:_{\mathrm W}.
\]
In the contraction with the first summand, the denominator
$p^{-n}-p^n$ in \eqref{intro:rank-one-dressed} combines with
$p^n+p^{-n}$ in \eqref{intro:rank-one-bosons}. The inverse
weight in the second summand reverses the sign of the exponent
and shifts the argument. Normal ordering therefore gives
\begin{equation}\label{intro:rank-one-charged-product}
 \begin{split}
 Q^{\mathrm d}(u)T(w)&=F(x)H_+(u,w)+F(p^{-2}x)^{-1}H_-(u,w),\\
 \log F(x)&=\sum_{n>0}
   \frac{(q^n-q^{-n})(t^n-t^{-n})}
        {n(p^{-2n}-p^{2n})}x^n.
 \end{split}
\end{equation}

We can separate the neighbors if $F(x)$ has a simple pole at
$x=p$ and $F(p^{-1})$ is finite and nonzero. To expand $F$ at
these two points we continue its series at zero meromorphically.
For nonzero complex $q,t$ with $|p|>1$ we have the convergent
product
\[
 F(x)=\prod_{r\ge0}
 \frac{(1-qt\,p^{-2-4r}x)(1-(qt)^{-1}p^{-2-4r}x)}
      {(1-p^{-1-4r}x)(1-p^{-3-4r}x)}.
\]
At $x=p$ only the denominator factor $1-p^{-1}x$ vanishes.
At $x=p^{-1}$ the denominator is nonzero. The numerator is nonzero
at the two points under the respective conditions
\[
 qt\notin\{p^{\pm(1+4r)}:r\ge0\},\qquad
 qt\notin\{p^{\pm(3+4r)}:r\ge0\}.
\]
Here the $t=1$ branch specifies the labeling of the arguments.
The evaluation uses both parameters, since setting $t=1$ would
give $qt=p$ and violate the first condition. The scalar values
and Laurent coefficients are meromorphic germs in $q,t$ and
need not be rational functions of these parameters.

\Needspace{7\baselineskip}
\medskip
\noindent\textbf{Separating the two neighbors.}
In the theory of deformed chiral algebras, residues at shifted
diagonals give fields \cite[\S3, axiom~(3)]{FRchiral}. Here we
need two coefficients at the same diagonal. We hold $u$ fixed
and use $\zeta=1-w/(pu)$, so that
\[
 \begin{aligned}
 F(x)&=c_{-1}\zeta^{-1}+c_0+O(\zeta),\\
 Q^{\mathrm d}(u)T(w)&=P_{-1}\zeta^{-1}+P_0+O(\zeta).
 \end{aligned}
\]
The negative-power coefficients in a local expansion are its
\emph{polar coefficients}, and the constant term is its
\emph{finite part}. Here these are $P_{-1}$ and $P_0$. Only the first summand of
\eqref{intro:rank-one-charged-product} contributes to $P_{-1}$.
It also contributes to $P_0$ because its pole multiplies the
linear term in
\[
 H_+(u,w)=Q^{\mathrm d}(p^2u)
 -\zeta\,\left.w\partial_wH_+(u,w)\right|_{w=pu}
 +O(\zeta^2).
\]
The minus sign comes from $w=pu(1-\zeta)$. Comparing coefficients
and using the two neighboring values gives
\begin{equation}\label{intro:rank-one-two-coefficients}
 \begin{aligned}
 Q^{\mathrm d}(p^2u)&=c_{-1}^{-1}P_{-1},\\
 Q^{\mathrm d}(p^{-2}u)&=F(p^{-1})\left(
 P_0-c_0Q^{\mathrm d}(p^2u)
 +c_{-1}\left.w\partial_wH_+(u,w)\right|_{w=pu}\right).
 \end{aligned}
\end{equation}

The first line recovers $Q^{\mathrm d}(p^2u)$. To evaluate the
derivative in the second line we also use the known weight field
$Y$, since only $Y(w)$ varies in $H_+(u,w)$. Writing $(D\log Y)(pu)$ for
$\left.w\partial_w\log Y(w)\right|_{w=pu}$, we have
\[
 \left.w\partial_w H_+(u,w)\right|_{w=pu}
   =:\!Q^{\mathrm d}(p^2u)(D\log Y)(pu)\!:_{\mathrm W}.
\]
Consequently
\[
 Q^{\mathrm d}(p^{-2}u)=F(p^{-1})\left(
 P_0-\frac{c_0}{c_{-1}}P_{-1}
       +:\!P_{-1}(D\log Y)(pu)\!:_{\mathrm W}\right).
\]
Thus $P_{-1}$ recovers $Q_{n-1}$, and the finite part corrected
by the known weight field and the scalar contraction recovers
$Q_{n+1}$. The factors $v^{1/2}$ and $v^{-1/2}$ in the exchange
come from the quantum torus multiplication law.

Why does this correction matter in a longer product? Even a
regular scalar factor $g(\zeta)=g_0+g_1\zeta+O(\zeta^2)$ gives
\[
 \begin{aligned}
 [\zeta^{-1}]\,g(\zeta)Q^{\mathrm d}(u)T(w)&=g_0P_{-1},\\
 [\zeta^0]\,g(\zeta)Q^{\mathrm d}(u)T(w)&=g_0P_0+g_1P_{-1}.
 \end{aligned}
\]
An additional field at an independent argument introduces such
factors through its contractions with each summand. Recovering
the finite part then requires differentiating these contractions
as well. We will use this rule when performing a mutation inside
a product of several fields.

\subsubsection{Fields for the generalized minors of a finite chart}

In this subsubsection we extend the rank-one construction to a
finite chart of generalized minors. We first explain how the
fields record the degrees of the minors and realize quantum
mutation. We then compare their product with that of
Theorem~\ref{intro:section} and describe the effect of an exchange
on a longer product.

\Needspace{7\baselineskip}
\medskip
\noindent\textbf{Auxiliary degrees and fields representing minors.}
The three minors in the rank-one exchange have the same degree.
Once we choose $Q_n$ as the base minor, the two Miura ratios
determine its neighbors. On exponent vectors this reads
\[
 e_{n-1}=e_n+(e_{n-1}-e_n),\qquad
 e_{n+1}=e_n-(e_n-e_{n+1}).
\]
The three vectors have the same class modulo the sublattice
generated by the two differences. This class records the
rescaling of the chain. The differences record the positions
of the neighbors relative to the base.

In higher rank the generalized minors of the discrete universal
$q$-Wronskian give the coordinates of a quantum cluster chart
$\Sigma$. A principal chart keeps one extremal weight fixed
along each chain. A full chart allows both weight labels of a
minor to vary (Section~\ref{frm:sec:bridge}). We write $L$ for
the exponent lattice of a finite chart and $\lambda$ for its
skew form. The map $\Delta$ sends the exponent of each chosen
Miura variable to the difference of the exponents of the two
consecutive principal minors in its ratio. The image of $\Delta$
is a sublattice $M_\Delta\subset L$. The \emph{auxiliary degree}
of $X(a)$ is its class $\bar a$ in $\Gamma=L/M_\Delta$.

On each principal chain we choose a finite interval and use
all successive ratios there. Their exponents, together with
one base vector per interval and the
coordinate vectors outside the intervals, form an integral basis
of $L$. The latter two sets of vectors give a splitting
$s:\Gamma\to L$ of the quotient map. Thus
every exponent has a unique decomposition
\[
                    a=s(\bar a)+\Delta m(a).
\]
As in rank one, we use one copy of the algebraic Fock module
for each auxiliary degree. The two summands of $a$ specify the degree
and the powers of the ratios. The choice of a field for the
base minor depends on how we assign the arguments of the ratios.
For independent arguments we represent a base minor of degree
$\gamma$ by the translation $E_\gamma$ alone. We assign to each
ratio $d$ of color $i(d)$ a nonzero argument $Z_d$, the same for
all its powers. With $m_d(a)$ the corresponding exponent in $m(a)$,
we represent $X(a)$ by
\[
      N(a)=:\!E_{\bar a}
         \prod_dY_{i(d)}(Z_d)^{m_d(a)}\!:_{\mathrm W}.
\]
The translation $E_{\bar a}$ adds $\bar a$ to the auxiliary degree
and preserves Heisenberg momentum. The weight factors distinguish
the minors along a chain.

To realize successive minors as shifts of a single field,
we take the arguments along the geometric progressions of
Section~\ref{frm:sec:fields}. At the base vertex we then multiply
the translation by the zero-mode factor and oscillator exponential
in \eqref{frm:eq:dressed}. The ratio equation gives the other
minors on that chain, just as for $Q^{\mathrm d}$ in
\eqref{intro:rank-one-dressed}.

Why do the fields distinguish the monomials of the chart?
Distinct auxiliary degrees give distinct copies of the Fock module.
Within one degree the base factors are common to all terms.
For each color $i$ the creation modes recover the power sums
$\sum_{d:\,i(d)=i}m_d(a)Z_d^r$, $r>0$, after removal of these
common factors.
When the arguments are pairwise distinct within each color, a
Vandermonde matrix recovers these coefficients. The resulting
distinct exponentials are linearly independent
(Lemma~\ref{frm:lem:faithful}).

\Needspace{7\baselineskip}
\medskip
\noindent\textbf{Quantum mutation in a finite chart.}
As in the free-field mutations of \cite{BBF}, we use operator
products to realize changes of coordinates. For our chart the
quantum torus law specifies the scalar we need. We use a field
$\mathbb F$ containing $\mathbb C(q,t)$, the required fractional
powers of $v$, and the contractions and their local Laurent
coefficients in the prescribed radial expansions or meromorphic
germs. We write
\[
 \mathbb T_\Sigma=\bigoplus_{a\in L}\mathbb F X(a),\qquad
 \mathscr N_\Sigma=\operatorname{span}_{\mathbb F}\{N(a):a\in L\}.
\]
Since $X(a)X(b)=v^{\lambda(a,b)/2}X(a+b)$, we remove the
contractions between the two fields at independent arguments
and insert the scalar from the skew form. This defines
\[
            N(a)\odot_\Sigma N(b)=v^{\lambda(a,b)/2}N(a+b).
\]

For example, in rank one we write
$\mathcal Q_n=N(e_n)$ and
$\mathcal T_n=N(e_{n-1}-e_n)+N(e_{n+1}-e_n)$.
Since $\lambda(e_n,e_{n-1}-e_n)=1$ and
$\lambda(e_n,e_{n+1}-e_n)=-1$, we obtain
\[
       \mathcal Q_n\odot_\Sigma\mathcal T_n
           =v^{1/2}\mathcal Q_{n-1}+v^{-1/2}\mathcal Q_{n+1}.
\]
The product $\odot_\Sigma$ realizes the complete quantum
exchange. Keeping the contractions in
\eqref{intro:rank-one-charged-product} allowed us to recover
each neighbor separately.

The exchange at $n$ needs both neighboring vertices, even if
they are frozen. In general we say that a
finite chart has \emph{complete mutable columns} if it retains
every nonzero entry of each mutable exchange column of the
ambient chart, including entries in frozen rows. We write $e_i$
for the coordinate exponent vectors and $b_{ik}$ for the
exchange entries.

\Needspace{7\baselineskip}
\medskip
\noindent\textbf{Compatibility with screened currents.}
How does the product $\odot_\Sigma$ compare with
$\star_{\boldsymbol b}$ of Theorem~\ref{intro:section}? A finite
collection of Laurent expressions in Miura ratios uses only
finitely many principal minors. We choose an interval on each
chain containing both endpoints of every required ratio and the
base vertex. We denote the set of vertices in these intervals by
$J$. The surrounding chart $\Sigma$ also retains the rows needed
for the exchanges, including boundary rows outside $J$.

The subalgebra $\mathcal K_v[J]$ consists of the elements of
$\mathcal K_v$
supported on ratios with both endpoints in $J$. Substitution of
the ratios gives $\iota_J([m])=X(\Delta_Jm)$ on based weight
monomials, where $\Delta_J$ is the corresponding difference map.
The two skew forms agree under this substitution
(Lemma~\ref{frm:lem:miura}). For a screened field $U$ with
$\pi(U)\in\mathcal K_v[J]$ the comparison therefore proceeds
in three steps,
\[
 U\ \xmapsto{\ \pi\ }\ \pi(U)
    \ \xmapsto{\ \iota_J\ }\ \iota_J(\pi(U))
    \ \xmapsto{\ N_\Sigma\ }\ \mathscr E_J(U),\qquad
 N_\Sigma(X(a))=N(a).
\]
We extend the last two maps by $\mathbb F$-linearity. For
$f\in\mathcal K_v[J]$ we view its coefficients in $R$ when
applying $\sigma_{\boldsymbol b}$ and in $\mathbb F$ when
applying $\iota_J$. The principal vertices alone give a quantum
torus with realization $N^Q_J$ and product $\odot_J$ on its
image $\mathscr N^Q_J$. We enlarge these intervals with the base
vertices, base fields, arguments and scalar field fixed.

\Needspace{6\baselineskip}
\medskip
\noindent\textbf{Operations inside a longer product.}
For example, the two fields in \eqref{intro:rank-one-charged-product}
can form a block in a product with a third field at an independent
argument. We call such an additional field an \emph{insertion}.
Replacing the block changes its contractions with the insertion.
As the term $g_1P_{-1}$ illustrates, even a regular contraction
can change a finite part.

At independent arguments we consider a linear operation
$\mathcal R:V_{\rm in}\to V_{\rm out}$ on a block of normal
symbols, retaining their arguments and derivatives. Multilinear
operations act on tensor products. The insertions span a space
$E$. We remove the input contractions, apply $\mathcal R$ to
the block and restore the output contractions. The operators
$\mathcal C_{\rm in}$ and $\mathcal C_{\rm out}$ supply the
respective contractions from normal ordering and their derivatives.
For separate factors we include their mutual contractions. For a
block already formed we include only its contractions with the
insertions.

\Needspace{11\baselineskip}
\begin{introtheorem}[Generalized minors and quantum mutation]
\label{intro:minors}
On either branch in finite type, suppose the finite chart
$\Sigma$ of the discrete universal $q$-Wronskian has complete
mutable columns. The assigned arguments of the initial weight
variables must be nonzero and pairwise distinct within each color.
\begin{enumerate}
\item \textup{\textbf{Mutation.}}
The fields $N(a)$ are linearly independent. The embedding
\[
 N_\Sigma:\mathbb T_\Sigma\hookrightarrow
 (\mathscr N_\Sigma,\odot_\Sigma),\qquad X(a)\longmapsto N(a),
\]
extends to division rings of fractions for $\odot_\Sigma$.
Every finite mutation sequence gives finite Laurent expressions
in the initial fields. For a mutation at $k$ in the initial seed, the exponents
$a_k^\pm=-e_k+\sum_i[\pm b_{ik}]_+e_i$ include all frozen rows.
The new variable is represented by $N(a_k^+)+N(a_k^-)$.
Left multiplication by $N(e_k)$ gives the coefficients
$v^{\lambda(e_k,a_k^\pm)/2}$. Subsequent mutations use the
updated seed in the same division ring.

\item \textup{\textbf{Insertions and changes of chart.}}
Polynomial exchanges persist with finitely many insertions at
independent arguments assigned identically on both sides. On
overlaps the coefficient identities agree in a common chart with matching arguments, local coordinates,
normalizations and orders of expansion. Under chart inclusions
preserving the skew form, splitting, base fields, arguments and
auxiliary shifts, extension by zero on exponents preserves the
realization after identification of the sectors.

\item \textup{\textbf{Miura ratios.}}
On screened representatives the map $\mathscr E_J$ gives
the algebra embedding
\[
 \begin{aligned}
 (\sigma_{\boldsymbol b}(\mathcal K_v[J]),\star_{\boldsymbol b})
       &\hookrightarrow(\mathscr N_\Sigma,\odot_\Sigma),\\
 \sigma_{\boldsymbol b}(f)&\longmapsto N_\Sigma(\iota_J(f)).
 \end{aligned}
\]
Under the conditions of Theorem~\ref{intro:section}(2), a
product with minor fields is unchanged if we combine
consecutive representatives of the same section by
$\star_{\boldsymbol b}$ before applying $\mathscr E_J$ and
$\odot_\Sigma$. One finite chart suffices
for any finite subset of $\mathcal K_v$ and prescribed finite
mutation sequence, including any necessary changes of starting
chart. The maps $N^Q_J\circ\iota_J$ induce an embedding
$\mathcal K_v\hookrightarrow\varinjlim_J(\mathscr N^Q_J,\odot_J)$.

\item \textup{\textbf{Operations on a block.}}
At independent arguments the contraction operators are invertible
over $\mathbb F$. The induced operations satisfy
\[
 \widetilde{\mathcal R}
 =\mathcal C_{\rm out}(\mathcal R\otimes\mathrm{id}_E)
                     \mathcal C_{\rm in}^{-1},\qquad
 \widetilde{\mathcal R_2}\,\widetilde{\mathcal R_1}
                     =\widetilde{\mathcal R_2\mathcal R_1}
\]
when the intermediate spaces and assignments agree. In (3)
we keep the other arguments independent until extraction.
For consecutive representatives from the same section
multiplied using $\star_{\boldsymbol b}$, changing the parentheses
leaves the Laurent coefficients of the full expansion unchanged.
Intermediate spectral indices may change, provided the final
assignment is the same.
\end{enumerate}
\end{introtheorem}

\Needspace{5\baselineskip}
To form the direct limit in part~(3), we enlarge the principal
intervals and extend the old exponent vectors by zero. The sum of the exponents on each chain still
gives the same auxiliary degree, and the fixed base fields
give the same representatives. These inclusions identify the smaller principal torus with
a subalgebra of the larger one. The surrounding full charts are
related by mutations and relabelings.

\subsubsection{Finite reconstruction at prescribed arguments}

For the principal minor in \eqref{intro:rank-one-charged-product}
we knew the contraction $F(x)$ explicitly.
Its meromorphic continuation can have infinitely many poles.
We now return to normalized products of neutral fields with
rational relative contractions. In this setting, how many
derivatives at a regular point suffice to recover a Laurent
coefficient at a prescribed pole?

\Needspace{7\baselineskip}
\medskip
\noindent\textbf{From a regular point to a pole.}
The rank-one product \eqref{quant:virfour} gives a first example.
For its mixed term with scalar factor $S(x)$, $x=w/z$, we know
from \eqref{intro:rank-one-scalar} that
\[
           D_S(x)=(1-x)(1-Px),\qquad
           D_S(x)S(x)=(1-q^2x)(1-t^{-2}x),\qquad P=p^2 .
\]
Suppose we are given just the denominator and the information
that the numerator has degree at most two. At a regular point $b$ the three values
$S(b),S'(b),S''(b)$ determine the Taylor polynomial of $D_S(x)S(x)$
through order two, hence the entire numerator. For example,
in the coordinate $\zeta=1-Px$ the polar coefficient at
$x=P^{-1}$ is
\[
       [\zeta^{-1}]S(x)
       =\frac{\left.D_S(x)S(x)\right|_{x=P^{-1}}}{1-P^{-1}}=-\kappa .
\]
Here the normally ordered field at the pole is the identity.
In general we must recover a sum of normally ordered fields,
possibly with derivatives. How do we distinguish the terms by
scalar calculations?

\Needspace{7\baselineskip}
\medskip
\noindent\textbf{Distinguishing the two Miura terms.}
At zero momentum $B_1=pY$ and its normally ordered inverse
both have vacuum value one. Suppose we
know the two monomials of the rank-one current but seek their
coefficients,
\[
          U(w)=aB_1(w)+b\nn{B_1(p^{-2}w)^{-1}}.
\]
The vacuum value $\Phi_0(U)$ gives only $a+b$. Inserting the
root field $R_1(Z)$ on the left at an independent argument gives
another scalar, the vacuum value $\Phi_1(U;Z)$ of $R_1(Z)U(w)$.
By \eqref{marked:eq:k} the contraction of $R_1(Z)$ with $B_1(w)$
is $k(w/Z)$, where
\[
 k(x)=\frac{(1-px)(1-p^{-1}x)}
           {(1-qt x)(1-(qt)^{-1}x)}.
\]
Consequently
\[
       \Phi_0(U)=a+b,\qquad
       \Phi_1(U;Z)=a\,k(w/Z)+b\,k(p^{-2}w/Z)^{-1}.
\]
The two rational factors differ for generic $q,t$. The
coefficient of $x$ in $k(x)-k(p^{-2}x)^{-1}$ is
$(1+p^{-2})(q-q^{-1})(t-t^{-1})$. The two tests therefore
determine both coefficients. For $U=T$ they give
$a=p^{-1}$ and $b=p$. In counting tests we retain $\Phi_1(U;Z)$ as a single rational function of $Z$.

\Needspace{6\baselineskip}
\medskip
\noindent\textbf{Tests for monomials with derivatives.}
For a general normal symbol we prescribe a finite list of possible
weight monomials and derivatives, including their arguments.
The coefficient field $K$ contains $\mathbb C(q,t)$ and the
fixed nonzero spectral arguments in this list. For independently
varying inputs $\boldsymbol x$ we use $K(\boldsymbol x)$.

We write the weight derivatives as
\[
          \xi_{i,a,d}=(a\partial_a)^d\log Y_i(a),
                    \qquad d\ge1 .
\]
Root derivatives are linear combinations of these variables.
We combine coincident weight factors by adding exponents and
identify repeated derivative variables. The support consists
of the distinct weight monomials with nonzero coefficient
polynomials that remain.

Two bounds enter the scalar tests. In this subsubsection $N\ge1$
bounds the number of possible monomials and $J\ge0$ bounds the
total polynomial degree in the derivative variables. For example, $\xi_{i,a,3}$ has
degree one and derivative order three, whereas $\xi_{i,a,1}^2$
has degree two. For a finite list $\boldsymbol\xi$ and a set
$\mathcal S$ of at most $N$ monomials the space of candidates is
\[
 \mathscr V_{\mathcal S,J}
   =\left\{\sum_{m\in\mathcal S}:mP_m(\boldsymbol\xi):
          \;:\;P_m\in K[\boldsymbol\xi],
                         \deg P_m\le J\right\}.
\]

We absorb the vacuum scalars of the weight fields into the
coefficients of $P_m$. The vacuum functional $\epsilon$ then
satisfies $\epsilon(:mP(\boldsymbol\xi):)=P(0)$ and extends
by linearity. For a list of colors $i_1,\ldots,i_\ell$, with
repetitions allowed, we insert $n$ copies of the list of root
fields at arguments $\boldsymbol Z=(Z_1,\ldots,Z_\ell)$,
\[
 \Phi_n(U;\boldsymbol Z)
   =\epsilon\!\left(:\!\prod_{s=1}^{\ell}R_{i_s}(Z_s)^n\!:\,U\right),
       \qquad n\in\mathbb Z_{\ge0}.
\]
We normally order the test roots together, retaining all their
contractions with $U$. Each test is a rational function of
$\boldsymbol Z$.

For one term $:\!m(a+b\xi)\!:$, suppose one copy of the list
contracts with $m$ by a factor $F_m$ and shifts $\xi$ by $H$.
For instance, if $\xi=w\partial_w\log Y(w)$, differentiating
the contraction with one $R_1(Z)$ gives
$H=w\partial_w\log k(w/Z)$.
With $n$ copies the scalar test is $F_m^n(a+bnH)$. More generally, if
$\boldsymbol H$ is the vector of shifts of the derivative
variables, we obtain
\[
      \Phi_n(U;\boldsymbol Z)
        =\sum_{m\in\mathcal S}F_m(\boldsymbol Z)^n
                    P_m\bigl(n\boldsymbol H(\boldsymbol Z)\bigr).
\]
Thus each monomial contributes an exponential in $n$ multiplied
by a polynomial of degree at most $J$. The example with the two
Miura terms has $N=2$ and $J=0$.

The factors $F_m$ must distinguish the monomials and the shifts
$\boldsymbol H$ must detect the coefficients of each $P_m$.
Theorem~\ref{intro:coefficients} gives a sufficient number of
test fields of each color for both purposes.

\Needspace{6\baselineskip}
\medskip
\noindent\textbf{Reconstructing a coefficient of a product.}
To apply these tests to a Laurent coefficient we first specify
the product and the operations that give the coefficient. We
consider finite neutral products $W(\boldsymbol z)$ over
$\mathbb C(q,t)$ divided by the complete contractions of chosen
reference monomials. In input $a$ all arguments are $q^rt^{-s}z_a$,
$r,s\in\mathbb Z$. Each monomial differs from its reference by a
product of shifted root fields and their inverses and has a
polynomial prefactor in positive-order logarithmic root derivatives.

A \emph{monomial variation} sets $z_a=b_ax^{w_a}$ for $b_a\ne0$
and integers $w_a$. A restriction imposes a relation among the
arguments. It is regular when the product has no pole along
that relation. We write $\Lambda$ for an ordered composition
of regular restrictions, argument derivatives, local Laurent
coefficients and Laurent-polynomial extractions. At intersections
we prescribe the local coordinates and expansion order or a
transverse direction. We include in $K$ the fixed nonzero
spectral scales, the coefficients of the local coordinates,
the regular evaluation points and the parameters of the restrictions.
For a one-variable extraction we also adjoin the finitely many
original pole positions it requires.

The testing procedure can introduce poles of its own. For
instance, the matrix coefficients of $B_1(x)$ are Laurent
polynomials, whereas its test $k(x/Z)$ has poles at finite
nonzero $x$. Each Laurent-polynomial extraction therefore uses
the pole set of its input before testing
(Section~\ref{marked:sec:one-parameter}).

We choose the list of root fields once, with enough entries
of each color as above. Using $0\le n<N(J+1)$ copies of this
list gives $N(J+1)$ scalar tests. How many Taylor coefficients
at a regular point $b$ determine each rational function $\Phi_n$
and hence its expansion at a prescribed pole? As in the example of $S(x)$, we clear a common denominator
$D(x)$ and bound the degrees of the resulting polynomials by
$M$. A denominator chosen before cancellation
may vanish at the regular point $b$. Even then the product rule
recovers the Taylor coefficients of each $D\Phi_n$ through order
$M$. We reconstruct the polynomial first and divide by $D$ in
the rational function field $K(\boldsymbol Z)(x)$
(Proposition~\ref{marked:prop:interp}).

\Needspace{7\baselineskip}
\medskip
\noindent\textbf{Comparing two products along a curve.}
Can we test equality of two products in several independent
arguments by restricting both to a single curve? After clearing
denominators, it suffices to choose a curve that distinguishes
all polynomials within the given degree bounds. For example,
a polynomial of degree at most one in $x_1$ and at most two in
$x_2$ has six possible monomials.
Restricting to $x_1=x_2$ would lose the difference $x_1-x_2$.
For $b_1,b_2\ne0$, the substitution
\[
 x_1=b_1(1+y),\qquad x_2=b_2(1+y)^2
\]
sends $x_1^a x_2^b$ to $b_1^a b_2^b(1+y)^{a+2b}$.
For $0\le a\le1$ and $0\le b\le2$ the six exponents are
$0,1,\ldots,5$, each occurring once. Thus the Taylor coefficients
through order five at $y=0$ determine the original polynomial.
The same argument applies to the difference of the scalar tests
of two products after we clear their denominators.

\Needspace{10\baselineskip}
\begin{introtheorem}[Finite reconstruction of operator coefficients]
\leavevmode\label{intro:coefficients}%
In finite type we use the following test list on either branch.
For each color $i$ occurring in $\mathcal S$ or $\boldsymbol\xi$
we include at least $\max(1,r_i)$ root fields of that color,
where $r_i$ counts the distinct derivative variables of color $i$.
The test arguments $\boldsymbol Z$ are algebraically independent
over $K$, or over $K(\boldsymbol x)$ for varying inputs.
\begin{enumerate}
\item \textup{\textbf{Determination of a normal symbol by scalar tests.}}
The $N(J+1)$ rational functions
\[
 \bigl(\Phi_n(U;\boldsymbol Z)\bigr)_{0\le n<N(J+1)}
\]
determine $U\in\mathscr V_{\mathcal S,J}$. For several symbols
we use a common test list, with $N$ bounding the union of the
possible supports and $J$ the total degree in the combined
derivative variables.

\item \textup{\textbf{Rationality and possible poles.}}
With momentum characters retained as formal monomials, the
normally ordered oscillator coefficients of $W(\boldsymbol z)$
are rational in $q,t,\boldsymbol z$. For nonzero arguments
their possible spectral poles satisfy $1-\lambda z_b/z_a=0$
with $\lambda$ a monomial in $q,t$. Parts (3)--(5) also allow
prescribed rational prefactors with their possible poles and
numerator and denominator degrees given.

\Needspace{9\baselineskip}
\item \textup{\textbf{Recovery of Laurent coefficients from Taylor data.}}
For a monomial variation $W(x)$ with regular point $b\in K^\times$
and a fixed finite list of procedures $\Lambda$, we use (1) for
the combined candidate lists of all outputs $\Lambda W$.
A common nonzero denominator $D\in K(\boldsymbol Z)[x]$ and
a bound $M$ can be chosen so that for every test
\[
 D(x)\Phi_n(W(x);\boldsymbol Z)\in K(\boldsymbol Z)[x]_{\le M}.
\]
The supports, derivative bounds, shifts and powers of the arguments,
possible contraction factors, rational prefactors and requested
orders suffice to choose $D,M$ before cancellations. The tests
of $\left.\partial_x^\ell W(x)\right|_{x=b}$ for $0\le\ell\le M$
determine each full output symbol, including all arguments and
derivatives, even if
$D(b)=0$. We differentiate the entire normalized product. For
successive extractions the remaining scales stay independent
at each step. These bounds are uniform in the weighted degrees
of the input and output vectors.

\Needspace{10\baselineskip}
\item \textup{\textbf{Testing equality along a single curve.}}
Suppose $U,V$ have common independent coordinates, the same
scalar normalization and a common regular point
$\boldsymbol b\in(K^\times)^s$. They may include prescribed
operations in other variables. We choose a common nonzero
denominator $D$ so that $D\Phi_n(U;\boldsymbol Z)$ and
$D\Phi_n(V;\boldsymbol Z)$ are polynomials of degree at most
$d_a$ in each $x_a$ for every test in (1). With
\[
 w_a=\prod_{c<a}(d_c+1),\qquad
 x_a(y)=b_a(1+y)^{w_a},\qquad M=\prod_{a=1}^s(d_a+1)-1,
\]
the products agree at independent arguments if and only if
\[
 [y^j]\Bigl(D(\boldsymbol x(y))\,
 \Phi_n\bigl((U-V)(\boldsymbol x(y));\boldsymbol Z\bigr)\Bigr)=0
 \quad(0\le j\le M,\ 0\le n<N(J+1)).
\]
Derivatives at $\boldsymbol b$ determine these coefficients.
For equality of two prescribed outputs alone it suffices to
compare their tests by (1) and (3).

\item \textup{\textbf{Compatibility with insertions and coefficient extraction.}}
Equality in (4) persists under all prescribed coefficient operations,
including those involving other scales. Reconstruction and
comparison allow insertions at independent arguments and simultaneous
changes of arguments, local coordinates and reference normalizations.
These act on the entire germ in the prescribed order, with the
other arguments independent until extraction.
\end{enumerate}
\end{introtheorem}

For the expansion at the pole in part~(3), only a finite
number of derivatives is needed once the pole is cleared.
In a local coordinate $u$ at the pole, if
$W(u)=u^{-m}A(u)$ with $A$ regular at zero, then
\[
       [u^j]W(u)=\frac{A^{(m+j)}(0)}{(m+j)!},
                       \qquad j\ge-m .
\]

For the comparison in part~(4), the exponents $\sum_a w_a e_a$
with $0\le e_a\le d_a$ are distinct, as in the six-monomial
example. This explains why one curve suffices. The two products
must have the same normalization. In rank one we saw how a regular
factor can add a multiple of the polar coefficient to the finite
part.

\Needspace{6\baselineskip}
\medskip
\noindent\textbf{Recognizing a fundamental current at a pole.}
Once we have recovered a Laurent coefficient, we can ask when
it is a nonzero scalar multiple of a fundamental current.
The proposed relation between poles of current products and
the decomposition of tensor products \cite[\S8.6]{FRq} was
formulated for each subquotient in \cite[Conjecture~3.3]{bp}.
We consider the case in which two fundamental representations
give rise to a third.

We use the family of Theorem~\ref{intro:fundamental} constructed
on the $t=1$ branch in Appendix~\ref{sec:fundamental}. The
argument relies on the bounds on the spectral positions of the
root factors in these currents.

We first determine which monomial products become dominant
when we specialize the arguments. In each current we collect
equal normally ordered monomials over $\mathbb C(q,t)$ and retain
those whose coefficient polynomial in logarithmic derivatives
is nonzero. Only then do we specialize the arguments of the
weight factors. Specializing the coefficients as well could
hide a monomial whose contributions cancel or vanish at $t=1$.

When the only dominant products are the highest monomial and
one lower fundamental monomial, the latter identifies the
possible output current. Our second check is that this lower
monomial occurs with positive coefficient in the product of
the two classical characters. This ensures that the pole
survives in the normalized current product.

\Needspace{13\baselineskip}
\begin{introtheorem}[Fundamental currents as simple-pole coefficients]
\label{intro:simple-pole}
We write $\mathcal N_{ij}(z,w)$ for the ordered product of the
prescribed currents $T_i(z),T_j(w)$ on the $t=1$ branch divided
by the contraction of their highest terms. For an integer $a>0$,
we assume that the following two conditions hold.
\begin{enumerate}
\item \textup{\textbf{Dominant monomials.}}
In each pair of monomials retained over $\mathbb C(q,t)$,
we substitute $w=q^az$ and $t=1$ only in the arguments of the
weight factors. We add exponents at equal colors and arguments.
Among all these products, the only monomials with nonnegative
exponents throughout are
\[
  Y_i(z)Y_j(q^az)\qquad\text{and}\qquad Y_k(q^cz),
  \qquad c\in\mathbb Z.
\]
\item \textup{\textbf{Positive coefficient.}}
The monomial $Y_k(q^cz)$ has positive coefficient in
$\chi_i(z)\chi_j(q^az)$.
\end{enumerate}
Then among the ratios $w/z=q^at^{-b}$, $b\in\mathbb Z$, there is
exactly one pole. It is simple, and its coefficient recovers the
fundamental current at node $k$ up to a shift and a scalar. For
the corresponding $b$ there are an integer $e$ and a nonzero scalar
$\kappa_{ij;k}$ such that
\[
 [u^{-1}]\mathcal N_{ij}(z,w)=\kappa_{ij;k}\,T_k(q^ct^{-e}z),
 \qquad u=1-\frac{w}{q^at^{-b}z}.
\]

In types $A,D,E$ the following criterion suffices for both
hypotheses. We assume that $a$ is smaller than the Coxeter
number and that the tensor product of the two fundamental modules
at relative spectral parameter $q^a$ has composition length two.
If its lower composition factor is fundamental with highest
monomial $Y_k(q^cz)$, the hypotheses above hold and $b=a$,
$e=c$. Thus the pole is at $w/z=(q/t)^a$ and the resulting
current is evaluated at $(q/t)^cz$.
\end{introtheorem}

\Needspace{8\baselineskip}
\medskip
\noindent\textbf{Recovering $T_2$ from two copies of $T_1$ in type $A_2$.}
With $p=q/t$ the first fundamental current is
$T_1(z)=M_1(z)+M_2(z)+M_3(z)$, where
\[
 M_1(z)=Y_1(z),\quad
 M_2(z)=\nn{\frac{Y_2(p^{-1}z)}{Y_1(p^{-2}z)}},\quad
 M_3(z)=\nn{Y_2(p^{-3}z)^{-1}} .
\]
At $t=1$ this gives the character
\[
 \chi_1(z)=Y_1(z)+\frac{Y_2(q^{-1}z)}{Y_1(q^{-2}z)}
                    +\frac{1}{Y_2(q^{-3}z)} .
\]
All three monomials survive with coefficient one. Hence for
$a=2$ we can check the nine pairs in part~(1) directly in
$\chi_1(z)\chi_1(q^2z)$. A denominator from the first factor cannot
cancel against a numerator from the second. Thus a dominant
product must use the first term of $\chi_1(z)$. It can pair
with either of the first two terms of $\chi_1(q^2z)$, giving
\[
       Y_1(z)Y_1(q^2z),\qquad
       Y_1(z)\frac{Y_2(qz)}{Y_1(z)}=Y_2(qz).
\]
Each occurs once. This verifies both hypotheses directly
(see also Lemma~\ref{gen:AC-channels}).

Before specialization the same cancellation occurs at $w=p^2z$.
The denominator $Y_1(p^{-2}w)$ of $M_2(w)$ cancels $Y_1(z)$,
leaving $Y_2(pz)$. To see which terms contribute to the pole,
we write $x=w/z$ and divide each contraction by that of
$M_1(z)M_1(w)$. Since
$M_2(w)=\nn{Y_1(w)A_1(p^{-1}w)^{-1}}$, the relative contraction
of $M_1(z)$ with $M_2(w)$ is $k(p^{-1}x)^{-1}=S(x^{-1})$.

\Needspace{10\baselineskip}
Both colors have $q_i=q$, so the same function $k$ gives all
nine relative contractions. For $s=1,2$ we obtain $M_{s+1}(w)$
from $M_s(w)$ by inserting $A_s(p^{-s}w)^{-1}$ in normal order.
Only weight factors of color $s$ contract with this inverse root. The numerator in $M_s(z)$ gives the multiplier
$k(p^{-1}x)^{-1}=S(x^{-1})$, and the denominator in
$M_{s+1}(z)$ gives $k(px)=S(x)^{-1}$. We obtain the contractions
with $M_1(w)$ by interchanging $z$ and $w$ in those with $M_1(z)$,
since $k(y)=k(y^{-1})$. Thus the relative contractions, with
$M_r(z)$ indexing the rows and $M_s(w)$ the columns, are
\[
  \begin{pmatrix}
    1 & S(x^{-1}) & S(x^{-1})\\
    S(x) & 1 & S(x^{-1})\\
    S(x) & S(x) & 1
  \end{pmatrix}.
\]
Only the three entries above the diagonal have a pole at
$x=p^2$. In the coordinate $u=1-w/(p^2z)$ each has coefficient
\[
       \kappa_{11;2}=\frac{(q^2-1)(t^2-1)}{q^2-t^2}
                     =\kappa ,
\]
in agreement with \eqref{qsc:kappa}. At $w=p^2z$ the normal
products for $(r,s)=(1,2),(1,3),(2,3)$ are respectively
\[
 Y_2(pz),\qquad
 \nn{\frac{Y_1(z)}{Y_2(p^{-1}z)}},\qquad
 \nn{Y_1(p^{-2}z)^{-1}} .
\]
Interchanging the two colors in the formula for $T_1$ shows
that these are precisely the three terms of $T_2(pz)$. Thus
we recover the identity of Theorem~\ref{intro:simple-pole},
\[
           [u^{-1}]\mathcal N_{11}(z,w)=\kappa T_2(pz).
\]

In rank one the same cancellation at $w=p^2z$ left the identity
operator in \eqref{quant:virfour}. In type $A_2$ the neighboring
color contributes $Y_2(pz)$, and the full polar coefficient
recovers the second fundamental current.

\subsection{The mode algebra and minimal fundamental generators}
\label{intro:sec:modes}

Can we also recover the modes of $T_2$ by composing modes
of $T_1$? In this subsection we study the algebra generated by
the Fourier modes under composition. We continue the calculation
in type $A_2$.

As above, $x=w/z$, $p=q/t$ and $P=p^2$. We denote the inverse
of the contraction of $Y_1(z)$ with $Y_1(w)$ by
$f_{11}(x)=\sum_{\ell\ge0}f_\ell x^\ell$. We have already computed the
contribution of the three entries above the diagonal at $x=P$.
To compare the two orders of the currents, we also need the poles
at $x=1$ and $x=P^{-1}$.

At $x=1$ the entries $(r,s)$ and $(s,r)$ for $r\ne s$ have
opposite pole coefficients, and their normal products agree.
At $x=P^{-1}$ only the three entries below the diagonal have
a pole. By \eqref{intro:rank-one-scalar} the polar part of their
common factor $S(x)$ is $-\kappa/(1-Px)$. Interchanging $z$ and
$w$ in the calculation at $x=P$ shows that their normal products
sum to $T_2(pw)=T_2(p^{-1}z)$ at this ratio.
As in Proposition~\ref{quant:vir}, taking the difference of the
two radial expansions gives
\[
 \begin{aligned}
 &f_{11}(x)T_1(z)T_1(w)-f_{11}(x^{-1})T_1(w)T_1(z)\\
 &\qquad=\kappa\bigl(\delta(x/P)T_2(pz)-\delta(Px)T_2(p^{-1}z)\bigr).
 \end{aligned}
\]
The coefficient of $w^{-n}$ in $\delta(x/P)$ is $P^nz^n$.
Together with the shift of $T_2$ this gives the factor
$P^np^{-(m+n)}=p^{n-m}$ at $z^{-m}w^{-n}$. The second
term gives $P^{-n}p^{m+n}=p^{m-n}$. Equating the coefficients
of $z^{-m}w^{-n}$ on both sides gives
\[
 \begin{aligned}
 &\sum_{\ell\ge0} f_\ell
 \bigl(T_1[m-\ell]T_1[n+\ell]-T_1[n-\ell]T_1[m+\ell]\bigr)\\
 &\qquad=\kappa\bigl(p^{n-m}-p^{m-n}\bigr)T_2[m+n].
 \end{aligned}
\]
Every integer is a sum of two distinct integers $m,n$. For
such a choice the scalar on the right is nonzero over
$K=\mathbb C(q,t)$. In particular, $m=-1$ and $n=1$ give
the zero mode $T_2[0]$.

In what sense does the sum on the left converge? A mode of
index $r$ sends the energy-$e$ subspace of the Fock module
to the energy-$(e-r)$ subspace, which is zero for $e<r$. Since the rightmost mode acts first, both
products vanish on all inputs of degree at most $M$ as soon
as $\ell>M-\min(m,n)$. Thus one finite sum works for all
these inputs. The number of terms we need may grow with $M$.

In higher rank we can isolate one pole among several.
For the expressions in Proposition~\ref{p:wick} we clear the
denominators of the relative contractions. On inputs of degree
at most $M$, a finite sum of mode products then recovers each
mode of the desired Laurent coefficient
(Lemma~\ref{gen:lem:mode-extraction}). Under the hypotheses of
Theorem~\ref{intro:simple-pole}, every $T_k[n]$ is therefore a
limit of finite linear combinations of $T_i[m]T_j[n-m]$.

The calculation in type $A_2$ recovers the modes of a second
fundamental current. Can products of fundamental modes, with no
fixed bound on their length, recover the modes of every doubly
screened field? This generation assertion is part of
\cite[Assumption~2.4]{bp}, which also specifies a form for
the fundamental currents. For the deformed algebra
of type \(\mathfrak{gl}_r\), Negu\c{t} obtained an ordered
monomial basis in a shuffle presentation and identified the
algebra with its free-field realization
\cite[Propositions~2.25 and~5.5, (2.69)]{NegutShuffle}.

In every finite simple type we prove generation and a topological
Poincar\'e--Birkhoff--Witt (PBW) theorem for the fields and
completions below. We then determine minimal generating families
and optimal product lengths, and study the action of the selected
modes on the algebraic Fock module at generic momentum.

\medskip
\noindent\textbf{Rational fields and screening.}
We first specify the fields whose modes we want to recover.
A \emph{finite normally ordered expression} over $K$ is a finite
sum of normally ordered Laurent monomials in the weight fields
$Y_i(cz_0)$, with coefficients polynomial over $K$ in the
logarithmic derivatives $D_{z_0}^m\log Y_j(c'z_0)$, $m\ge1$.
Here $z_0$ is a common base argument and the shifts $c,c'$ have
the form $q^at^{-b}$ with $a,b\in\mathbb Z$.

The space $\mathscr F_K$ consists of the fields admitting such an
expression on the chosen spectral component. We use the $t=1$
labeling while keeping $q,t$ independent. Thus each weight field
or derivative of color $i$ at $q^at^{-b}z_0$ must have an allowed
label $(i,-a)$ on that component.

For each fundamental current $T_i$ of
Theorem~\ref{intro:fundamental} we choose the argument so
that its highest term has an allowed label. In the $A_2$
calculation the highest terms of $T_1(z_0)$ and $T_2(pz_0)$
have labels $0$ and $-1$, respectively. These belong to the
component with even labels at node $1$ and odd labels at node $2$.
Each allowed shift rescales the modes by nonzero scalars in $K$,
since $F(cz_0)=\sum_n c^{-n}F[n]z_0^{-n}$. The modes of
$F(cz_0)$ and $F(z_0)$ therefore generate the same algebra.

In a linear combination of products of modes the coefficients
lie in $K$. All dependence on the momentum characters
$\boldsymbol\varkappa=(\varkappa_i)_{i\in I}$ comes from the
weight monomials in the fields. We keep these characters
independent in identities of modes. To test a screening equation
we evaluate the modes on the zero-momentum input sector and on
the translated output sector of the charge in question.

\medskip
\noindent\textbf{Completion by annihilation weight.}
Even a single mode $F[n]$ of a field in $\mathscr F_K$ can
contain infinitely many normally ordered oscillator monomials.
As in the sum giving $T_2[m+n]$, we ask which terms can act
on inputs of bounded degree.

As in rank one, energy is weighted degree for $\deg x_{i,r}=r$.
Creation by $y_i[-r]$ raises it by $r$ and annihilation by
$y_i[r]$ lowers it by $r$.
We write $p_{i,r}$ for $y_i[r]$ in normal order. In a normally
ordered monomial the annihilation modes act first. Their indices,
added with multiplicity, give its \emph{annihilation weight}.
A term of weight $a$ therefore annihilates every input of energy
less than $a$. The weighted degree in the variables $x_{i,r}$
alone is its \emph{creation weight}.

We allow infinite sums over $a$, with a finite polynomial at
each weight. The resulting space of normally ordered oscillator
series is
\[
 \mathcal H_K=\prod_{a\ge0}
 K[\boldsymbol\varkappa^{\pm1}][x_{i,r},p_{i,r}:i\in I,\ r>0]_a,
\]
where the subscript $a$ selects the terms of annihilation
weight $a$. Only the $p_{i,r}$ contribute, each with weight $r$.
Convergence means eventual agreement through every fixed weight
$M$, hence on all inputs of energy at most $M$. Operator
composition is continuous in this topology.

For a set $\mathscr M$ of modes, $A\langle\mathscr M\rangle$
denotes the unital $A$-algebra they generate under composition.
The limits of polynomials over $K$ in the fundamental modes form
the closed algebra
\[
 \mathcal B_K=\overline{K\langle T_i[n]:i\in I,\ n\in\mathbb Z\rangle}
 \ \subseteq\ \mathcal H_K.
\]
The series for $T_2[m+n]$ converges in this topology.
In a term of $T_1[n+\ell]$ the annihilation weight is
the creation weight plus $n+\ell$, hence at least $n+\ell$.
Multiplication on the left preserves all annihilation variables
of this right factor. Applying the same argument to $T_1[m+\ell]$
gives agreement through weight $M$ once we retain all terms
with $\ell\le M-\min(m,n)$.

\medskip
\noindent\textbf{Ordered products of modes.}
Energy measures the input, and annihilation weight measures
a term in the oscillator expansion. To bound this weight for
a product of modes, we use the order of the factors.
In rank one we write $w_{\rm vac}=1$ for the vacuum polynomial
and recall that $\kappa_0=p^{-1}\varkappa_1$. Expanding
\eqref{intro:rank-one-fields} on the vacuum gives
\[
 T[1]w_{\rm vac}=0,\quad
 T[0]w_{\rm vac}=(\kappa_0+\kappa_0^{-1})w_{\rm vac},\quad
 T[-1]w_{\rm vac}=(\kappa_0-\kappa_0^{-1}P^{-1})x_{1,1}.
\]
Thus $T[-1]T[1]$ kills the vacuum. In the other order we need
$T[1]x_{1,1}$. Only the terms linear in $y[1]$ contribute,
with coefficients $\kappa_0$ and $-\kappa_0^{-1}P$.
By \eqref{intro:rank-one-bosons} we obtain
\[
 T[1]T[-1]w_{\rm vac}
 =\frac{(q-q^{-1})(t-t^{-1})}{p+p^{-1}}\,
   (\kappa_0-\kappa_0^{-1}P^{-1})(\kappa_0-\kappa_0^{-1}P)\,w_{\rm vac}.
\]
This scalar is nonzero at generic momentum. At zero momentum
$\kappa_0=p^{-1}$ and already $T[-1]w_{\rm vac}=0$.

To control which inputs a product annihilates, we place modes
with nonpositive indices to the left of those with positive
indices and fix a total order within each group.
Thus the positive modes act first. We call the sum $a$ of the
positive indices the \emph{positive-mode weight} of the ordered
product. Together the positive modes lower energy by $a$, so
every term in their oscillator expansion has annihilation
weight at least $a$. Multiplication on the left by the remaining
modes preserves this lower bound (Lemma~\ref{mq:lem:suffix}).

For example, $T_i[-2]T_j[3]$ lowers energy by one, but its
positive-mode weight is three. It kills all inputs of energy
less than three. In rank one the same estimate gives convergence
of $\sum_{r\ge1}T[-r]T[r]$. Why do we still require a finite
sum at each weight? All powers of $T[0]$ have positive-mode
weight zero. On the vacuum, the $r$th term of $\sum_{r\ge0}T[0]^r$
acts by $(\kappa_0+\kappa_0^{-1})^r$, so the partial sums fail
to stabilize at generic momentum.

Commuting variables $u_i[n]$ of weight $\max(n,0)$ record
the multiplicities of the modes in an ordered product.
Allowing a finite polynomial at each positive-mode weight gives
\[
 P_K=\prod_{a\ge0}K[u_i[n]:i\in I,\ n\in\mathbb Z]_a .
\]
Convergence in $P_K$ means eventual agreement through each fixed
positive-mode weight. The linear map $S_K:P_K\to\mathcal H_K$
replaces each monomial by its ordered product of modes. Through
annihilation weight $M$ only terms of positive-mode weight at
most $M$ contribute. The PBW assertion is that every element of
$\mathcal B_K$ arises in this way from a unique series in $P_K$.

\Needspace{5\baselineskip}
\medskip
\noindent\textbf{The two formal branches.}
How do ordered expansions behave near each classical limit?
We work over $R=k[[h]]$. On the $t=1$ branch we take
$k=\mathbb C(q)$, $t=e^{h/2}$ and the regular charges $Q_i^+$.
On the $q=1$ branch we take $k=\mathbb C(t)$, $q=e^{h/2}$ and
the regular charges $Q_i^-$.

On either branch $\mathscr F_R$ consists of power series in $h$
whose coefficients are finite normally ordered expressions in
weight fields and their logarithmic derivatives over $k$.
A shift $q^at^{-b}$ has label $-a$ at $t=1$ and $-b$ at $q=1$.
We use the allowed labels on the chosen component and expand
the varying part of each shift by Taylor's formula. Each charge
acts between the sectors specified in Section~\ref{sec:virasoro}.

The doubly screened lifts $\widetilde U_i$ prescribe the reduction
of each generator. At $t=1$ they equal $U_i=T_i$. At $q=1$ the
lower-weight corrections preserve the closed algebra of modes.
Both families give topological bases of ordered products
(Theorem~\ref{quant:local}). Evaluating the characters on the
classical weight fields gives
\[
 \chi_i(z)=\sum_{n\in\mathbb Z}\chi_i[n]z^{-n},
 \qquad \chi_i[n]=\widetilde U_i[n]\bmod h .
\]

The spaces $\mathcal H_k$ and $P_k$ are defined as above over $k$.
In the normal symbols of $\mathcal H_k$, $x_{i,r}$ and $p_{i,r}$
remain independent variables. In the polynomial realization of
the Fock module, however, every $y_i[r]$ with $r>0$ acts by zero
after reduction modulo $h$.

For convergence we require eventual agreement modulo each $h^N$
through any fixed annihilation weight in $\mathcal H_k[[h]]$
or positive-mode weight in $P_k[[h]]$. We write
\[
 \mathcal B=\overline{R\langle \widetilde U_i[n]:i\in I,\ n\in\mathbb Z\rangle}
 \ \subseteq\ \mathcal H_k[[h]]
\]
and denote by $S_R:P_k[[h]]\to\mathcal H_k[[h]]$ the ordered
map for the modes $\widetilde U_i[n]$.

\Needspace{12\baselineskip}
\begin{introtheorem}[Generation by fundamental modes and the topological PBW basis]
\label{intro:pbw}
The following statements hold in every finite simple type.
\begin{enumerate}
\item \textup{\textbf{Rational parameters.}}
Over $K=\mathbb C(q,t)$, every mode of a doubly screened field
in $\mathscr F_K$ belongs to the closed algebra generated by
the fundamental modes. Each element of this algebra has a
unique convergent expansion in ordered products of the $T_i[n]$,
with finitely many terms at each positive-mode weight. More
precisely,
\[
 \begin{gathered}
 \mathcal B_K=
 \overline{K\langle F[n]:
   F\in\mathscr F_K\text{ doubly screened},\
   n\in\mathbb Z\rangle},\\
 S_K:P_K\xrightarrow{\sim}\mathcal B_K.
 \end{gathered}
\]
The ordered map $S_K$ is a $K$-linear homeomorphism.

\Needspace{5\baselineskip}
\item \textup{\textbf{One family of screening equations suffices.}}
Let $F$ be a neutral field admitting a finite normally ordered
expression over $K=\mathbb C(q,t)$. Its shifts $q^at^{-b}$ may
belong to several spectral components. On the prescribed sectors,
$F$ is $Q^+$-screened if and only if it is $Q^-$-screened.
In either case $F[n]\in\mathcal B_K$ for every $n\in\mathbb Z$.

\Needspace{12\baselineskip}
\item \textup{\textbf{Formal parameters.}}
On either branch, the modes of the lifts $\widetilde U_i$
topologically generate the algebra of modes of fields in
$\mathscr F_R$ screened for the regular family. In the unique
ordered expansion of an element of $\mathcal B$, only finitely
many terms at each positive-mode weight survive modulo any
given $h^N$. Writing $\varepsilon=+$ on the $t=1$ branch and
$\varepsilon=-$ on the $q=1$ branch, we have
\[
 \begin{gathered}
 \mathcal B=
 \overline{R\langle F[n]:
 F\in\mathscr F_R\text{ is }Q^\varepsilon\text{-screened},\,
       n\in\mathbb Z\rangle},\\
 S_R:P_k[[h]]\xrightarrow{\sim}\mathcal B,\\
 \mathcal B/h\mathcal B
 \simeq
 \overline{k\langle\chi_i[n]:
                i\in I,\ n\in\mathbb Z\rangle}.
 \end{gathered}
\]
The ordered map $S_R$ is an $R$-linear homeomorphism. Reduction
modulo $h$ induces the last isomorphism of algebras.
\end{enumerate}
\end{introtheorem}

By part~(3), $\mathcal B$ is isomorphic to $P_k[[h]]$ as an
$R$-module and hence flat over $R=k[[h]]$.

\Needspace{6\baselineskip}
To see how mode generation gives the second family of screening
equations in Theorem~\ref{intro:pbw}(2), suppose that $F$ satisfies
the $Q^+$ equations. For $Q_i^-$ at zero momentum, the factor
$z^{a_i[0]/\beta}$ in $S_i^-(z)$ is one. In the residue, a term
of annihilation weight $b$ has creation weight $b-1$. Thus
$Q_i^-$ takes an input $w$ of energy $e$ to energy $e-1$ or
to zero.

By definition of $\mathcal B_K$, some polynomial in the
fundamental modes agrees with $F[n]$ through annihilation weight
$e$ before evaluation of the momentum characters. Thus it
agrees on both $w$ and $Q_i^-w$ in their respective sectors.
The polynomial intertwines $Q_i^-$, so $F[n]$ does as well.

On either formal branch we can make the same comparison for
$F[n]$ on inputs of energy $e$. The opposite charge acts at
energy $e$ or $e-n$ according as it acts before or after $F[n]$.
If its pole order on these spaces is at most $L$, then for each
$N\ge1$ we choose a polynomial of Fourier degree $n$ agreeing with
$F[n]$ through annihilation weight $e$ modulo $h^{N+L}$.
The two compositions then agree modulo $h^N$
(Corollary~\ref{mq:frsandwich}).

\Needspace{7\baselineskip}
\medskip
\noindent\textbf{From an ordered basis to a smaller generating set.}
The PBW basis uses every fundamental family. How can the modes
of $T_1$ alone generate the algebra in type $A_2$? In our
formula for $T_2[0]$ with $m=-1$ and $n=1$, the only product
out of order is $T_1[1]T_1[-1]$. Its coefficient is $-1$
since $f_0=1$. Solving for this product gives its ordered
expansion, which contains a nonzero multiple of $T_2[0]$.

Thus the modes of $T_1$ can generate the algebra even though
$T_2[0]$ is a basis element. Can the three pairs of Miura terms
that gave $T_2$ at the pole also recover its discrete counterpart?

\Needspace{9\baselineskip}
\medskip
\noindent\textbf{The discrete exchange in type $A_2$.}
On the $t=1$ branch the arguments $z,p^2z,pz$ in the
calculation of the pole have labels $0,-2,-1$, respectively.
With $v$ still indeterminate, the corresponding fundamental
elements are
\[
 A=F_v(Y_{1,0}),\qquad B=F_v(Y_{1,-2}),\qquad C=F_v(Y_{2,-1}).
\]
At any allowed label $r$ of color $1$ we have
\[
 F_v(Y_{1,r})=[Y_{1,r}]
       +[Y_{2,r+1}Y_{1,r+2}^{-1}]+[Y_{2,r+3}^{-1}].
\]
The first two terms give a generator of $K_{1,v}$ as in the
discussion before Theorem~\ref{intro:invariants}. To check the
screening condition for color $2$, we write the last two terms as
\[
 v^{-1/2}[Y_{1,r+2}^{-1}]\star
 \bigl([Y_{2,r+1}]+[Y_{1,r+2}Y_{2,r+3}^{-1}]\bigr).
\]
The sum in parentheses is a generator of $K_{2,v}$. In each
test the remaining term involves only the other color.
Thus the three-term sum belongs to $\mathcal K_v$ and its only
dominant monomial is $[Y_{1,r}]$.
Interchanging the colors gives the formula for $C$.

In this order the pairings $\Omega$ of the terms of $A$ (rows)
with those of $B$ (columns) are
\[
 \begin{pmatrix}1&-1&-1\\1&1&-1\\1&1&1\end{pmatrix}.
\]
For a row factor $Y_{i,r}$ and a column factor $Y_{j,s}$ the
commutation exponent is $\Omega(e^Y_{i,r},e^Y_{j,s})$.
Section~\ref{sec:minor-kernels} computes it from the difference
$r-s$. For equal colors it is $1$ at differences $2,4$, and for
distinct colors it is $-1,2,-1$ at differences $1,3,5$,
respectively. The highest terms have equal colors and difference
$0-(-2)=2$, giving the upper left entry $1$.
An entry $b$ gives factors $v^{b/2}$ and $v^{-b/2}$ in
the two orders.

In $v^{-1/2}A\star B-v^{1/2}B\star A$ the six pairs with
$b=1$ cancel, including the highest monomial. Each pair above
the diagonal contributes $v^{-1}-v$ times its monomial.
These monomials are the three terms of $C$, so
\[
 v^{-1/2}A\star B-v^{1/2}B\star A=(v^{-1}-v)C .
\]
The same three pairs gave the pole at $w=p^2z$. We can also
obtain this identity by combining the two orders of the exchange
in Example~\ref{ex:adapted-A2}, with labels shifted by $-2$. Whenever $[Y_{j,r}]$ is the only
dominant monomial left after cancellation, the result is a
nonzero scalar multiple of $F_v(Y_{j,r})$
(Lemma~\ref{gen:based-recovery}).

\Needspace{7\baselineskip}
\medskip
\noindent\textbf{Why two factors are necessary.}
We have recovered every mode of $T_2$ using products of two
modes of $T_1$. Could scalars and single modes of $T_1$
suffice? The independent momentum characters give an obstruction.
We assign the monomial $\prod_i\varkappa_i^{b_i}$ the weight
$\sum_i b_i\omega_i$. Every term of $T_1$ has weight congruent
to $\omega_1$ modulo the root lattice. Every mode of $T_2$
contains a nonzero term of weight $\omega_2$ from $Y_2$.
For the zero mode it is the term without oscillators, and for
each other mode it is a linear oscillator term.

In type $A_2$ the classes of $0,\omega_1,\omega_2$ modulo the
root lattice are distinct. A linear combination over $K$ of
the identity and single modes of $T_1$ therefore has no term
of weight $\omega_2$. Taking limits cannot introduce such a
term, since the coefficients at each annihilation weight
eventually stabilize.
Thus two factors are optimal for every mode of $T_2$. The same
argument with $Y_{i,r}$ of weight $\omega_i$ gives the lower
bound in the discrete algebra.

More generally, the weights of $T_i$ are obtained from $\omega_i$
by subtracting nonnegative integral combinations of simple roots.
Contractions preserve the sum of the weights. Suppose a
product of modes has $a_i$ factors of each color $i$ in a set
$S\subseteq I$. For this product to contribute the term of
weight $\omega_j$ in $T_j[n]$ we must have
\[
       \sum_{i\in S}a_i\omega_i-\omega_j
              \in\sum_{i\in I}\mathbb Z_{\ge0}\alpha_i .
\]
This gives a lower bound on the length $\sum_{i\in S}a_i$.
The products in Appendix~\ref{app:minimal-generation} attain
the bounds for the choices of $S$ below.

\Needspace{8\baselineskip}
\medskip
\noindent\textbf{Word length in the two algebras.}
For $S\subseteq I$, a word in the selected modes is a product
of operators $T_i[n]$ with $i\in S$. Its degree is its length,
the number of factors. The closed span of words of degree at
most $d$ is
\[
 \mathcal B_{S,\le d}=
 \overline{\operatorname{span}_K
 \left\{T_{i_1}[n_1]\cdots T_{i_r}[n_r]:
       0\le r\le d,\ i_a\in S,\ n_a\in\mathbb Z\right\}},
 \qquad d\in\mathbb Z_{\ge0}.
\]
All Fourier indices are allowed, and the empty product is $1$.
The bound $d$ applies to each product. The number of summands
in a finite approximation may grow with the cutoff.

Recovering $C$ from the two discrete products requires division
by $v^{-1}-v$. We therefore work in the generic discrete algebra
\[
 \mathcal K_{\mathrm{gen}}
   =\mathcal K_v\otimes_{\mathbb Z[v^{\pm1/2}]}\mathbb C(v^{1/2}).
\]
For any dominant monomial $m$, we write $F_v(m)$ for the
element of $\mathcal K_v$ whose only dominant monomial is
$[m]$, with coefficient one. Here dominance means that all
weight exponents are nonnegative. We also write $F_v([m])$
to exhibit the based monomial $[m]$. The space
$\mathcal K_{S,\le d}$ is the $\mathbb C(v^{1/2})$-linear
span of products of at most $d$ fundamental elements
$F_v(Y_{i,r})$ under $\star$, with $i\in S$ and all allowed
spectral translates. Here finite sums suffice.

In type $A_n$, the exchange relation in
\cite[\S6.1, following (6.2)]{FFell} already gives generation
by the modes of $T_1$ and an expression of degree $i$ for $T_i$
in these modes. We show that in the completion used here this
degree is minimal for every mode of $T_i$. We address the same
question in all finite simple types and in the discrete algebras
on both branches.

For the generating sets and degree tuples in
Theorem~\ref{intro:generation} we use the following node conventions.
We number the classical diagrams along the chain. Node $n$
is short in $B_n$ and long in $C_n$. In $D_n$ the two half-spin
nodes $n-1,n$ are called the spinor nodes. The rank ranges are
\(n\ge1\) for \(A_n\),
\(n\ge2\) for \(B_n,C_n\), and \(n\ge4\) for \(D_n\).
In \(E_n\), the chain is \(1,3,4,5,\ldots,n\), with \(2\)
attached to \(4\). In \(F_4\), the chain is \(1,2,3,4\), with
\(1,2\) long. The short endpoint \(4\) used here as a generator
is node \(1\) in the residue calculation in
Appendix~\ref{fund:interior-four}. In \(G_2\), \(1\) is long
and \(2\) short. Degree tuples use increasing node order.

\Needspace{14\baselineskip}
\begin{introtheorem}[Minimal generating families and optimal word lengths]
\label{intro:generation}
The modes of one suitably chosen fundamental current
topologically generate $\mathcal B_K$ in every finite simple
type except $D_{2m}$, where two fundamental currents are necessary
and sufficient. The same minimum holds in the generic discrete
algebra on either branch.

The table gives a set $S$ of minimum cardinality in each type.
For this $S$ the same integer $d_S(j)$ gives the optimal word
length for each mode of $T_j$ and each allowed translate of
the corresponding discrete element.
\begin{enumerate}
\item \textup{\textbf{Fourier modes.}}
With independent momentum characters, the algebra generated by
the selected modes under operator composition has closure
$\mathcal B_K$ in the annihilation-weight topology,
\[
 \overline{K\langle T_i[n]:
                i\in S,\ n\in\mathbb Z\rangle}=\mathcal B_K,
\]
and the least word degree for \emph{each} mode of $T_j$ is $d_S(j)$,
\[
 T_j[n]\in
 \mathcal B_{S,\le d_S(j)}
       \setminus\mathcal B_{S,\le d_S(j)-1}
 \qquad(j\in I,\ n\in\mathbb Z).
\]
\Needspace{12\baselineskip}
\item \textup{\textbf{Discrete elements.}}
On either branch the fundamental elements at the same nodes
generate $\mathcal K_{\mathrm{gen}}$ by finite sums and products
under $\star$,
\[
 \mathbb C(v^{1/2})
 \langle F_v(Y_{i,r}):
          i\in S,\ (i,r)\text{ allowed}\rangle_\star
       =\mathcal K_{\mathrm{gen}},
\]
and the least word degree at each allowed label of color $j$ is again $d_S(j)$,
\[
 F_v(Y_{j,r})\in
 \mathcal K_{S,\le d_S(j)}
       \setminus\mathcal K_{S,\le d_S(j)-1}
 \qquad\bigl((j,r)\text{ allowed}\bigr).
\]
\item \textup{\textbf{Minimality.}}
If $S'\subseteq I$ gives the generating equality in part~(1)
or the equality in part~(2) on either fixed branch, then
\[
 |S'|\ge |S|=
 \begin{cases}
 2,&\mathfrak g\text{ of type }D_{2m},\\
 1,&\text{otherwise}.
 \end{cases}
\]
\end{enumerate}
\begin{center}
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.16\linewidth}
 >{\raggedright\arraybackslash}p{0.20\linewidth}
 >{\raggedright\arraybackslash}p{0.57\linewidth}@{}}
\toprule
Type&Nodes \(S\)&Exact degrees \(d_S(j)\)\\
\midrule
\(A_n,C_n\)&\(\{1\}\)&\(d_S(j)=j\).\\
\(B_n\)&\(\{n\}\)&\(2\) for \(j<n\), and \(1\) for \(j=n\).\\
\(D_n,\ n\) even&\(\{n-1,n\}\)&\(2\) for \(j\le n-2\), and \(1\) for both spinors.\\
\(D_n,\ n\) odd&\(\{n\}\)&\(2\) for odd \(j\le n-2\), \(4\) for even \(j\le n-2\);
\(d_S(n-1)=3,\ d_S(n)=1\).\\
\(E_6\)&\(\{1\}\)&\((1,3,2,3,4,2)\).\\
\(E_7\)&\(\{7\}\)&\((2,3,4,4,3,2,1)\).\\
\(E_8\)&\(\{8\}\)&\((2,3,4,5,4,3,2,1)\).\\
\(F_4\)&\(\{4\}\)&\((2,3,2,1)\).\\
\(G_2\)&\(\{2\}\)&\((2,1)\).\\
\bottomrule
\end{tabular}
\end{center}
\end{introtheorem}

In type \(D_{2m}\) the two currents at the spinor nodes form a minimal generating pair.
For both the completed mode algebra and the discrete algebra, the classes
of the generating weights must span the weight lattice modulo the root
lattice. In this type the
quotient is \((\mathbb Z/2\mathbb Z)^2\), so a single family
cannot suffice.

\Needspace{7\baselineskip}
The \(E_8\) row illustrates how to read the degree bounds.
Starting with the adjoint current \(T_8\), successive products
with \(T_8\) recover \(T_7,T_6,T_5,T_4\), in that order.
Thus at most five factors suffice for every mode of the
branching-node current \(T_4\). For the reverse inequality,
the coefficients of the simple root \(\alpha_4\) in the
fundamental weights \(\omega_8,\omega_4\) are \(6,30\),
respectively. Four copies of \(\omega_8\) contribute only
\(24\), and subtracting simple roots cannot increase that coefficient.
Example~\ref{gen:adjoint-example} identifies the four successive
products. For each row of the table, Appendix~\ref{app:minimal-generation}
gives products that attain the bound and proves that shorter
products cannot suffice.

\Needspace{8\baselineskip}
\medskip
\noindent\textbf{Finite interpolation on the Fock module.}
Theorem~\ref{intro:generation}(1) recovers each fundamental
mode on the whole module as a limit of polynomials over $K$.
We now prescribe the action on finitely many inputs and allow
the coefficients to depend rationally on the momentum characters.
Taking $q,t$ and the $\varkappa_i$ algebraically independent
over $\mathbb C$, we write the algebraic Fock module as
\[
 L=K(\boldsymbol\varkappa),\qquad
 V=L[x_{i,r}:i\in I,\ r>0]=\bigoplus_{e\ge0}V_e,\qquad
 \deg x_{i,r}=r .
\]
Each $V_e$ is finite dimensional, and each vector in $V$ has
only finitely many nonzero energy components. For $r>0$ the commutator
matrix is nonsingular over $L$, so the annihilation modes
$y_i[r]$ span the derivatives $\partial/\partial x_{j,r}$.

For the set $S$ of Theorem~\ref{intro:generation} we consider
the algebra of polynomials in the selected modes
\[
 \mathcal A_S=
 L\langle T_i[n]:i\in S,\ n\in\mathbb Z\rangle
 \subseteq\operatorname{End}_L(V).
\]
Given linearly independent vectors $w_1,\ldots,w_s\in V$ and
arbitrary $v_1,\ldots,v_s\in V$, can we find a single
$\mathcal P\in\mathcal A_S$ such that $\mathcal P w_j=v_j$
for every $j$?

\Needspace{10\baselineskip}
\begin{introcorollary}[Irreducibility and finite interpolation for the selected modes]
\label{intro:fock}
Polynomials in the selected modes realize every $L$-linear
map from a finite-dimensional subspace of $V$ to $V$.
In particular, the action is irreducible and its commutant
consists of scalars.
\begin{enumerate}
\item \textup{\textbf{Irreducibility.}}
If \(W\subseteq V\) is an \(L\)-linear subspace and
\(\mathcal A_SW\subseteq W\), then \(W=0\) or \(W=V\).
\item \textup{\textbf{Commutant.}} The endomorphisms commuting with the selected modes are precisely the scalars,
\[
 \{A\in\operatorname{End}_L(V):
       AT_i[n]=T_i[n]A\ (i\in S,\ n\in\mathbb Z)\}
       =L\,\operatorname{id}_V.
\]
\item \textup{\textbf{Finite interpolation.}}
For every \(L\)-linear subspace \(E\subseteq V\) with
\(\dim_LE<\infty\), restriction gives a surjection
\[
 \mathcal A_S\twoheadrightarrow\operatorname{Hom}_L(E,V),
 \qquad A\longmapsto A|_E.
\]
\end{enumerate}
\end{introcorollary}

Taking a single nonzero input in part~(3) gives irreducibility.
If $A\in\operatorname{End}_L(V)$ commutes with every selected
mode and $w,Aw$ are
linearly independent, interpolation gives $\mathcal P$ with
$\mathcal P w=0$ and $\mathcal P Aw\ne0$, contradicting
$\mathcal P Aw=A\mathcal P w$. Thus every nonzero vector is
an eigenvector of $A$, and linearity forces a common eigenvalue.

The degree needed for interpolation may depend on the prescribed
data. The bounds in Theorem~\ref{intro:generation}(1) concern
the recovery of a fixed mode on the whole space.

\subsection{The folded \texorpdfstring{$T$}{T}-system and local products of currents}
\label{intro:sec:tsystem}

Two families of currents can generate the same closed algebra
of modes and still have different operator products. We now
study these products at particular ratios of the arguments.
Two coefficients of the normalized products give the terms of
a quantum cluster exchange. Retaining the scalar contractions
will then lead to the quantum vertex algebra of
Theorem~\ref{intro:vertex}.

We study the folded $T$-system on the $q=1$ branch, using the
initial fields $U_i=T_i$ of Section~\ref{sec:virasoro}. The
lower-weight corrections that give $\widetilde U_i$ in
Theorem~\ref{intro:pbw}(3) can introduce weight derivatives.
For the products below we use the fact that only root
derivatives occur in the coefficients of $U_i$.

\medskip
\noindent\textbf{Interval variables and their exchanges.}
The folded $T$-system describes exchanges between the interval
variables of Section~\ref{intro:current-product}. Its relation
to the $q\to1$ limit of the deformed $W$-algebra is explained
in \cite{FHR}. The $q$-characters of Kirillov--Reshetikhin
modules satisfy the related $T$-systems proposed in \cite{KNS}.
The proof in simply laced type appears in
\cite[Theorem~1.1]{NakKR} and the proof for all untwisted
quantum affine algebras in \cite{Hernandez}.
Cluster mutation computes these characters \cite{HL}.

On the $q=1$ branch, $q^at^rz_0$ has label $r$ relative to
$z_0$. We retain the full argument in the current product and
use $v=q$ in the discrete algebra. The rank-one example below
explains why we keep $q$ variable.

At node $i$ the labels satisfy $r\equiv\epsilon_i\pmod2$,
so consecutive labels differ by two. An exchange shifts an
interval by one such step. For example, the intervals
\[
                \{r,r+2\},\qquad \{r+2,r+4\}
\]
have union $\{r,r+2,r+4\}$ and intersection $\{r+2\}$.
One term of the exchange uses the union and the intersection,
retaining both copies of the common label. The other uses
$\{r+1,r+3\}$ at each neighboring node $j$, with multiplicity
$-c_{ji}$.

For an interval of length $k\ge1$ starting at $r$, we write
\[
 m^{(i)}_{k,r}=\prod_{a=0}^{k-1}Y_{i,r+2a},
 \qquad T^{(i)}_{k,r}=F_v(m^{(i)}_{k,r}),\qquad
 m^{(i)}_{0,r}=T^{(i)}_{0,r}=1.
\]
Thus $T^{(i)}_{k,r}$ is the element of $\mathcal K_v$ whose
only dominant monomial is $[m^{(i)}_{k,r}]$, with coefficient
one.

\Needspace{9\baselineskip}
\medskip
\noindent\textbf{A regular value and a pole in rank one.}
The simplest exchange involves the single labels $r+2$ and
$r$. In rank one, with the labels in decreasing order, it reads
\[
 T^{(1)}_{1,r+2}\star T^{(1)}_{1,r}=q\,T^{(1)}_{2,r}+1.
\]
The intersection is empty, so the first term uses just the
union. The second is $1$ since there are no neighbors.
As $a_{1,r+1}=Y_{1,r}Y_{1,r+2}$, the root pairing
\eqref{atlas:eq:Omega} gives $\Omega(Y_{1,r+2},Y_{1,r})=2$,
which accounts for the factor $q$. Where do the length-two
current and the identity occur in the product of two
fundamental currents?

In rank one the full current $U_1$ is the deformed Virasoro
current $T$. We use the notation of \eqref{intro:rank-one-fields}
for its two summands. With $p=q/t$ and $P=p^2$ we have
\[
  T(z)=U(z)+V(z),\qquad
  U(z)=Y(z),\qquad V(z)=\nn{Y(P^{-1}z)^{-1}}.
\]
For $\tau=t^{-2}$ and $z=t^{r+2}z_0$, the arguments $z,\tau z$
have labels $r+2,r$, in the order of the exchange above.
We vary the second argument by writing $w=\lambda\tau z$.

We denote by $\mathcal N[T(z),T(w)]$ the ordered product
divided by the contraction of the two highest terms. We use
the rational coefficients in \eqref{quant:virfour} before
taking either radial expansion. For $x=w/z$, the four normal
products $UU,VU,UV,VV$, with the first factor at $z$ and
the second at $w$, have respective coefficients
\[
                 1,\qquad S(x),\qquad S(x^{-1}),\qquad 1.
\]
By \eqref{intro:rank-one-scalar} the coefficient of
$\nn{U(z)V(w)}$ is
\[
 S\bigl((\lambda\tau)^{-1}\bigr)
 =\frac{(\lambda-q^2t^2)(\lambda-1)}
        {(\lambda-t^2)(\lambda-q^2)}.
\]
At $\lambda=1$ this term vanishes and the other three terms
are regular. We call the restriction to $z,\tau z$ \emph{fusion}.
It gives the length-two current
\[
 \begin{aligned}
 K_{1,2}(z)&=\mathcal N[T(z),T(\tau z)]\\
 &=\nn{U(z)U(\tau z)}+S(\tau)\nn{V(z)U(\tau z)}
                   +\nn{V(z)V(\tau z)}.
 \end{aligned}
\]
For a longer string, fusion requires joint regularity when
all successive ratios are set equal to $\tau$.

At $\lambda=q^2$ the same mixed term is the only one with a
pole. Now $w=Pz$, so the factors in $\nn{U(z)V(Pz)}$ cancel.
Multiplying the rational coefficient by $u=1-\lambda/q^2$
and evaluating at $u=0$ gives
\[
 [u^{-1}]\mathcal N[T(z),T(P(1-u)z)]
 =\frac{(1-q^2)(1-t^2)}{q^2-t^2}\,\mathbf1
 =\kappa\,\mathbf1.
\]
The pole thus gives the identity up to the scalar $\kappa$
already computed in \eqref{intro:rank-one-scalar}.

The fusion point and the pole coincide at $q=1$. If we fuse first, the
coefficient of $UV$ stays zero when we set $q=1$. If we set
$q=1$ with $\lambda$ still variable, the same rational function
simplifies to $1$. At $\lambda=1$ the extra normal product is
then the identity because $P=\tau$ at $q=1$. As $S(\tau)$
also reduces to $1$, we recover the classical exchange
\[
 \chi_1(z)\chi_1(\tau z)=K_{1,2}(z)\big|_{q=1}+1,\qquad
 \chi_1(z)=Y(z)+Y(t^2z)^{-1}.
\]

\Needspace{9\baselineskip}
\medskip
\noindent\textbf{The folded exchange in higher rank.}
What replaces the identity when the node has a neighbor?
At node $1$ of $A_2$ we computed the polar coefficient at the
end of Section~\ref{intro:minor-fields}. It is $\kappa U_2(pz)$.
The single neighbor contributes one fundamental current.
For longer intervals the neighboring currents themselves
occur in strings.

We wrote the rank-one exchange in decreasing order of labels
to follow the arguments $z,t^{-2}z$. The general discrete
formula uses increasing left endpoints. For $k=1$ in rank one
its left side is therefore $T^{(1)}_{1,r}\star T^{(1)}_{1,r+2}$
and the coefficient of $T^{(1)}_{2,r}$ is $q^{-1}$.
With $j\sim i$ meaning $c_{ji}<0$, the \emph{quantum folded
$T$-system} \cite[Theorem~6.9]{JLO} reads
\[
 \begin{split}
 T^{(i)}_{k,r}\star T^{(i)}_{k,r+2}
 ={}&v^{\alpha_{i,k}}\,
       T^{(i)}_{k-1,r+2}\star T^{(i)}_{k+1,r}\\
 &+v^{\alpha_{i,k}+d_i}
       \prod_{j\sim i}\bigl(T^{(j)}_{k,r+1}\bigr)^{-c_{ji}},
 \qquad k\ge1.
 \end{split}
\]
All products here use $\star$ in $\mathcal K_v$. The factors
indexed by $j\sim i$ commute. The two products at node $i$ have
the same highest monomial, since the union and intersection
retain each label with its multiplicity. Matching its coefficients
by the torus multiplication law gives
\[
 2\alpha_{i,k}
 =\Omega(m^{(i)}_{k,r},m^{(i)}_{k,r+2})
  -\Omega(m^{(i)}_{k-1,r+2},m^{(i)}_{k+1,r}).
\]

To an interval we associate a fused current. As before,
$\mathcal N$ denotes the ordered product at independent
arguments divided by all pairwise contractions of the highest
monomials. Restricting to the string gives
\[
 K_{i,k}(z)=\mathcal N[U_i(z),U_i(\tau z),\ldots,
                         U_i(\tau^{k-1}z)],\qquad K_{i,0}=1.
\]
Thus $K_{i,1}=U_i$. The highest monomial of a string is the
product of the highest monomials of its factors. For
$z=t^{r+2k}z_0$ the labels decrease from $r+2k$ to $r+2$.
The strings at $z$ and $\tau z$ have left endpoints $r+2,r$,
reversing the order in the discrete exchange.

Which arguments occur at the neighboring nodes? With
$q_i=q^{d_i}$ and $p_i=q_i/t$, the fundamental pair has a
pole at $w=p_i^2z$. In the $Y$ normalization of
\eqref{intro:q-root}, removing one simple-root factor from
the highest input monomial gives
\[
 \nn{\frac{Y_i(z)Y_i(p_i^2z)}{A_i(p_i z)}}
  =\nn{\prod_{j\sim i}\prod_{a=0}^{-c_{ji}-1}
                     Y_j(q^{-c_{ji}-1-2a}p_i z)}.
\]
The neighboring product has one string of length $k$
starting at each of these arguments,
\[
 L_{i,k}(z)=\mathcal N[\,K_{j,k}(q^{-c_{ji}-1-2a}p_i z):
                           j\sim i,\ 0\le a<-c_{ji}\,].
\]
The $-c_{ji}$ strings at each neighbor $j$ have independent
starting arguments until this last restriction. In rank one
$L_{1,k}=\mathbf1$.

\Needspace{8\baselineskip}
\medskip
\noindent\textbf{Two strings of length two.}
The intervals $\{r,r+2\}$ and $\{r+2,r+4\}$ give the first
example of overlapping strings. The product
$\mathcal N[K_{i,2}(z),K_{i,2}(\lambda\tau z)]$ involves the
arguments
\[
 (z,\tau z),\qquad (\lambda\tau z,\lambda\tau^2z).
\]
At $\lambda=1$ they overlap at $\tau z$. The joint regularity
proved in Lemma~\ref{ex:KRregularity} allows us to group the
arguments according to the union and the intersection,
\[
 \mathcal N[K_{i,2}(z),K_{i,2}(\tau z)]
       =\mathcal N[K_{i,3}(z),U_i(\tau z)] .
\]

At $\lambda=q_i^2$ both pairs of corresponding positions
have argument ratio $p_i^2$. Each pair can contribute a pole.
Why is the pole of the product still simple?

In rank one the three terms of each length-two string are
$UU,VU,VV$. For $UU$ in the first string and $VV$ in the
second, the four cross contractions contribute
\[
 \underbrace{S((\lambda\tau)^{-1})^2}_{\text{double pole}}\,
 \underbrace{S(\lambda^{-1})}_{\text{one simple zero}}\,
 \underbrace{S((\lambda\tau^2)^{-1})}_{\text{regular and nonzero}}
 \qquad\text{at }\lambda=q^2.
\]
A pole at either matching position requires $U$ in the first
string and $V$ in the second at that position. Since neither
string contains $UV$, the first string must then end in $U$
and the second must begin with $V$. These two factors have arguments
$\tau z$ and $\lambda\tau z$, giving the zero of
$S(\lambda^{-1})$. It cancels a single matching pole.
Only $UU$ against $VV$ has both matching poles and hence
contributes to the polar coefficient. The two pairs of
weights cancel in normal order, leaving a scalar multiple
of the identity.

\Needspace{7\baselineskip}
\medskip
\noindent\textbf{Additional fields at independent arguments.}
How does the polar coefficient change if we include a third
current $U_j(y)$ at an independent argument? For the fundamental
pair, division by $A_i(p_i z)$ gives the highest monomial of
the neighboring product. Changing the normalization from the
input to the output therefore changes the contraction with
the highest term $Y_j(y)$ of the third current. The extra scalar is $1$
for $j\ne i$ and
$J_i(y/(p_i z))$ for $j=i$, where
\[
 J_i(x)=\frac{(1-q_itx)(1-q_i^{-1}t^{-1}x)}
              {(1-p_ix)(1-p_i^{-1}x)}.
\]
In either case $U_j(y)$ remains in the product.

In rank one $J_1(x)=k(x)^{-1}$, where $k$ is the contraction
used to distinguish the two Miura terms by a root-field
insertion. The reciprocal occurs here because the normalization
involves an inverse root field. We can see the same factor in
\eqref{quant:virfour}. At $w=Pz$ the term $U(z)V(w)$
contributes the pole. Its relative contractions with $U(y)$
and $V(y)$ are respectively $S(y/(Pz))$ and $S(z/y)$.
Both equal $J_1(y/(pz))$. Thus, for
$u=1-w/(Pz)$,
\[
 [u^{-1}]\mathcal N[T(z),T(P(1-u)z),T(y)]
          =\kappa J_1(y/(pz))\,T(y).
\]

For strings of length $k$ the normalization changes at each
root argument $p_i\tau^a z$, $0\le a<k$. To account for all
additional fields, we use a finite, possibly empty, ordered
list $\mathcal S$ of insertions as in
Section~\ref{ex:sec:folded-fusion}. Each entry is a finite
normally ordered expression with root derivatives and a
designated highest monomial of nonzero coefficient. We require
generic, independent arguments and joint regularity of the contractions with the
two strings at the restrictions used below. We call such a
list \emph{allowed}.

If the designated highest monomials have product
$\prod_{j,y}Y_j(y)^{m_{j,y}}$ with $m_{j,y}\in\mathbb Z$,
the extra scalar for the inverse root factor $A_i(R)^{-1}$ at
argument $R\ne0$ is
\[
 \Gamma_i(R;\mathcal S)=\prod_y J_i(y/R)^{m_{i,y}},
 \qquad \Gamma_i(R;\varnothing)=1 .
\]

With no insertions the polar coefficient is a scalar
$C_{i,k}$ times $L_{i,k}(z)$. In rank one we found
$C_{1,1}=\kappa$. The following result, proved in
Theorem~\ref{ex:KR}, gives the scalar at every length
and includes the factors contributed by the insertions.

\Needspace{26\baselineskip}
\begin{introtheorem}[Operator realization of the folded \(T\)-system]
\label{intro:tsystem}
On the $q=1$ branch, the two terms of the folded exchange
arise from a regular value and a simple pole of the same
normalized product. For every finite simple type, $i\in I$,
$k\ge1$, $z\ne0$ and any allowed list $\mathcal S$, we write
\[
 F_{i,k}(\lambda;z,\mathcal S)
 =\mathcal N[K_{i,k}(z),K_{i,k}(\lambda\tau z),\mathcal S].
\]
We take the regular value and the polar coefficient over
$\mathbb C(q,t)$.
\begin{enumerate}
\item \textup{\textbf{Fusion.}}
The restrictions defining $K_{i,k}$ and $L_{i,k}$ are regular.
Both fields intertwine every $Q_j^-$ and have coefficient one
at their designated highest monomials. For allowed labels they
belong to $\mathscr F_{R_-}$ of Theorem~\ref{intro:pbw}(3),
where $q=e^{h/2}$ and $R_-=\mathbb C(t)[[h]]$.
\item \textup{\textbf{Overlapping strings.}}
The product is regular at $\lambda=1$, with value
\[
 F_{i,k}(1;z,\mathcal S)
 =\mathcal N[K_{i,k+1}(z),K_{i,k-1}(\tau z),\mathcal S].
\]
\item \textup{\textbf{Neighboring strings.}}
The pole at $\lambda=q_i^2$ is simple. In the coordinate
$u=1-\lambda/q_i^2$ its coefficient is
\[
 [u^{-1}]F_{i,k}(q_i^2(1-u);z,\mathcal S)
 = C_{i,k}\left(\prod_{a=0}^{k-1}
               \Gamma_i(p_i\tau^az;\mathcal S)\right)
   \mathcal N[L_{i,k}(z),\mathcal S],
\]
where
\[
 C_{i,k}=(1-q_i^2)(1-t^{2k})
   \frac{\prod_{a=1}^{k-1}(1-q_i^2t^{2a})}
        {\prod_{a=1}^{k}(q_i^2-t^{2a})}.
\]
\end{enumerate}
\end{introtheorem}

\Needspace{10\baselineskip}
\medskip
\noindent\textbf{The double bond in type $B_2$.}
How does a square in the discrete exchange arise from two
currents at distinct arguments? For the long node $i$ and
the short node $j$ we have $d_i=2$ and $c_{ji}=-2$.
Example~\ref{ex:ordinary-B2} gives the first exchange in
both orders,
\[
 \begin{aligned}
 T^{(i)}_{1,0}\star T^{(i)}_{1,2}
   &=T^{(i)}_{2,0}+q^2\bigl(T^{(j)}_{1,1}\bigr)^{\star 2},\\
 T^{(i)}_{1,2}\star T^{(i)}_{1,0}
   &=T^{(i)}_{2,0}+q^{-2}\bigl(T^{(j)}_{1,1}\bigr)^{\star 2}.
 \end{aligned}
\]
Relative to $z_0=t^{-2}z$, the arguments $z$ and
$q^4t^{-2}z$ have labels $2$ and $0$, respectively.
Thus the ordered current product corresponds to the second
line. In the coordinate $u=1-w/(q^4t^{-2}z)$,
Theorem~\ref{intro:tsystem}(3) gives
\[
 [u^{-1}]\mathcal N[U_i(z),U_i(w)]
 =\frac{(1-q^4)(1-t^2)}{q^4-t^2}\,
       \mathcal N[U_j(qt^{-1}z),U_j(q^3t^{-1}z)] .
\]
Both short-root arguments have label $1$, which accounts for
the square. Their ratio is $q^2$, so we retain both arguments
throughout the pole calculation. The scalar $C_{i,1}$ on the
right comes from the contractions. The powers $q^{\pm2}$
in the discrete exchange come from the skew form and the
order of multiplication.

\Needspace{8\baselineskip}
\medskip
\noindent\textbf{Comparison with the interval variables.}
Theorem~\ref{intro:tsystem} identifies the regular value and
the polar coefficient in every finite type. Does a fused current
also project to its interval variable? For a string with highest
monomial $E$ and left endpoint $r$, this means
\[
 \pi\bigl(\SymbolChange(E)^{-1}K_{i,k}(z)\bigr)=T^{(i)}_{k,r}.
\]
Division by $\SymbolChange(E)$ restores the highest coefficient
to one. This projection identity holds for length two in every
finite type (Proposition~\ref{atlas:prop:KR}). In type $A$ it
holds for every length, with successive arguments in the ratio
$t^{-2}$ (Corollary~\ref{ex:typeA-string}).

Under the hypotheses of Theorem~\ref{ex:ordinary}(3) we may then
choose the normalized string as a representative. But the projection does
not determine the field. In Section~\ref{intro:current-product}
two distinct shifts of the rank-one current both represented
$T_0$. When does the normalized string coincide with the field
assigned to its interval in a fixed realization?

For a normalized string in the $\mathbb Z[v^{\pm1/2}]$-span of
the prescribed ordered fields, Theorem~\ref{ex:ordinary}(2)
characterizes agreement by two conditions. First, reversing words,
inverting $v^{1/2}$ and reordering must fix the normalized field.
Second, after we subtract the ordered field with the same highest
monomial, only ordered fields indexed by strictly lower dominant
monomials may occur, with coefficients in
$v^{1/2}\mathbb Z[v^{1/2}]$. Here a monomial is lower if it is
obtained from the highest monomial by multiplying by a nonempty
product of inverse simple-root monomials on the $q=1$ branch.

In type $A$, Proposition~\ref{ex:typeA-fixed} verifies both
conditions and the projection identity for fundamental currents
and normalized regular pairs with no lower term in the exchange
(those outside \eqref{ex:typeA-range}). In $A_2$ a separate
assignment works for both length-two strings, with arguments
$z,t^{-2}z$ for color $1$ and $qt^{-1}z,qt^{-3}z$ for color $2$.

\Needspace{12\baselineskip}
\medskip
\noindent\textbf{A higher-order pole in type $E_8$.}
How can the pole order change with the argument ratio for a
fixed pair of currents? At the branching node $4$ of $E_8$,
Theorem~\ref{intro:tsystem} with $k=1$ gives a simple pole
of $\mathcal N[U_4(z),U_4(w)]$ at $w=p^2z$, where $p=q/t$.
At $w=p^{10}z$ the same product has a pole of order exactly
five. In the local coordinate $u=1-w/(p^{10}z)$ we obtain
\[
 \mathcal N[U_4(z),U_4(w)]
 =\frac{\kappa_5(q,t)}{u^5}\,
  \mathcal N[U_5(p^5z),U_7(p^5z),U_2(p^5z)]+O(u^{-4}),
\]
where $\kappa_5(q,t)$ is a nonzero rational function.
The normalized product on the right is regular at the common
argument $p^5z$ and has highest coefficient one.
Theorem~\ref{oe:gap-ten-exact-order} in Appendix~\ref{app:ordinary-proofs}
computes $\kappa_5(q,t)$ and proves this formula.\footnote{In
Appendix~\ref{app:ordinary-proofs}, $p$ is denoted by $s$, and
the chain $1,\ldots,7$ has vertex $8$ attached to $3$. Thus
$4\mapsto(5,7,2)$ here is $3\mapsto(4,6,8)$ there.}

\Needspace{10\baselineskip}
\medskip
\noindent\textbf{From individual poles to a quantum vertex algebra.}
In the $E_8$ example we expanded the same product at two ratios
of its arguments. We can use a single local coordinate for both
expansions by shifting the first field. For
$c\in\Gamma=q^\Z t^\Z$ we write $(\tau_c A)(z)=A(cz)$, so that
\[
       A(ce^xz)B(z)=(\tau_c A)(e^xz)B(z).
\]
In the preceding examples the ratio was $w/z$, so for the
product in the order $U_4(z)U_4(w)$ the corresponding values
of $c$ are $p^{-2}$ and $p^{-10}$, where $p=q/t$.
The local product retains the scalar contraction of the highest
terms. Division by its Laurent series gives the expansion of
the normalized product in the new coordinate.

The scalar contraction is generally an infinite product. Its
local coefficients are meromorphic in the deformation parameters,
which leads us to work on either of the two domains
\[
 \lvert q^{r h^\vee}t^{-h}\rvert<1
 \qquad\text{or}\qquad
 \lvert q^{r h^\vee}t^{-h}\rvert>1,
\]
where $h$ and $h^\vee$ are the Coxeter and dual Coxeter numbers
and $r=\max_i d_i$. We adjoin a square root of the torus parameter
when the seed requires it.

The local expansions also describe what happens when we reverse
the order of two fields. After we clear the poles at coinciding
arguments, the braiding expresses a product in terms of products
in the opposite order. Etingof and Kazhdan introduced quantum vertex
operator algebras in the setting of formal deformations \cite{EKQVA}.
We use Li's formulation \cite{LiNonlocal,LiQVA}, in which we can
work directly over this field of meromorphic functions.
In our construction a state is itself a field in $z$, and $e^x$
is the ratio of the two arguments in the vertex product. Nondegeneracy means that products at
independent arguments, applied to the vacuum, distinguish
tensors of states (Definition~\ref{qva:def}).

\begin{introtheorem}[Local products and reconstruction from one seed]
\label{intro:vertex}
In every finite simple type the following assertions hold over
the indicated field of meromorphic functions.
\begin{enumerate}
\item The doubly screened fields admitting a finite normally ordered
expression with shifts in $\Gamma$ form a nondegenerate quantum
vertex algebra.
The vacuum is $1$, translation is $z\partial_z$,
and the vertex product $\mathcal Y(A,x)B$ is the Laurent expansion
of $A(e^xz)B(z)$ continued from radial order.
The vacuum and the fundamental currents generate all these
fields under spectral shifts, coefficients of vertex products
and finite linear combinations.
\item We may replace the fundamental currents in part~\textup{(1)}
by the currents assigned to the variables of one seed by
the right inverse of the projection in Theorem~\ref{intro:section}.
On the $t=1$ branch we start with the seed of an adapted reduced
word for the longest element, including the frozen variables.
On the $q=1$ branch we start with the full infinite interval
seed. In either case we may perform finitely many mutations
before choosing the representatives. In the ordered products
defining these representatives, a factor of label $-n$ has
argument $(qt)^n z$ on the $t=1$ branch and $(qt)^{-n}z$
on the $q=1$ branch.
\end{enumerate}
\end{introtheorem}

Generation by modes in Theorem~\ref{intro:pbw} involves limits
of products. Here each field is obtained in finitely many steps.
Mutation changes the generating fields but preserves the subspace
they generate in the free-field realization.

The ratios at which we expand these products vary with the
deformation parameters. For instance, the two ratios $p^2$ and
$p^{10}$ in the $E_8$ example both tend to $1$ in the conformal
limit. We next study how the algebra behaves under specialization.

\subsection{Limits and duality}\label{intro:sec:limits}

In this subsection we compare the conformal and Poisson limits
and construct cluster coordinates on jets of differential opers.
We then study how duality and specialization at a root of unity
affect the products of Section~\ref{intro:sec:tsystem}.

\Needspace{8\baselineskip}
\medskip
\noindent\textbf{The three limits in rank one.}
We follow the pole at $w=Pz$, where $P=p^2$ and $p=q/t$. At $t=1$ the ratio $P$ becomes $q^2$, and
at $q=1$ it becomes
$t^{-2}$. Each of these limits retains a nontrivial shift. Dividing the commutator by $h$ before specialization gives
the corresponding Poisson bracket, with $h=2\log t$ in the
first case and $h=2\log q$ in the second.

On the conformal path
\[
 q=e^\varepsilon,\qquad t=e^{\beta\varepsilon},\qquad
 P=e^{\delta\varepsilon},\qquad \delta=2(1-\beta),
\]
with formal $\varepsilon$ and generic $\beta$, every shift
$q^at^b$ with fixed exponents tends to $1$. We can still
distinguish the two pole positions in the $E_8$ example by
writing $w=e^{s\varepsilon}z$. The ratios $p^2$ and $p^{10}$
then correspond to $s=\delta$ and $s=5\delta$, respectively.
The geometric step $\mathfrak q$ of the universal $q$-Wronskians
remains independent of this specialization.

Along this path the numerator in \eqref{intro:rank-one-bosons}
vanishes to order two. For $n\ne0$ the commutator of
$y[n]/\varepsilon$ and $y[-n]/\varepsilon$ therefore tends
to $2\beta n$. In general type we divide the nonzero root modes
by $q-q^{-1}$ and keep the additive zero modes finite. The limiting
screenings define the principal quantum $W$-algebra at generic
coupling (Section~\ref{sec:conf-screenings}).

To see its stress tensor in rank one, we write
\eqref{intro:rank-one-fields} in terms of the rescaled modes,
\[
 T(z)=Y(z)+\nn{Y(P^{-1}z)^{-1}},\qquad
 Y(z)=\nn{\exp\bigl(\varepsilon J_\varepsilon(z)\bigr)}.
\]
Here $J_\varepsilon$ has modes $y[n]/\varepsilon$ for $n\ne0$
and constant term $-\delta/2$ at zero momentum.
With $J=J_\varepsilon|_{\varepsilon=0}$ and
$\mathsf D=z\partial_z$, the shift gives
\[
 J_\varepsilon(P^{-1}z)
 =J_\varepsilon(z)-\delta\varepsilon\,\mathsf DJ(z)
   +O(\varepsilon^2),
\]
so the linear terms cancel. At order two the squares add and
the shift contributes the derivative. Subtracting the vacuum value
$a_\varepsilon=p+p^{-1}=2+\delta^2\varepsilon^2/4+O(\varepsilon^4)$
gives
\[
 \begin{aligned}
 T(z)-a_\varepsilon
 &=\varepsilon^2\bigl(\nn{J(z)^2}+\delta\mathsf DJ(z)
                         -\delta^2/4\bigr)+O(\varepsilon^3)\\
 &=4\beta\varepsilon^2 z^2 L_\beta(z)+O(\varepsilon^3).
 \end{aligned}
\]
Here $L_\beta$ is the Virasoro stress tensor with central charge
$c=1-6(1-\beta)^2/\beta$ (see \eqref{conf-eq:frvir}).

The currents $T(z)$ and $T(e^{s\varepsilon}z)$ have the same
quadratic coefficient. Their difference detects the first
derivative. Indeed, for fixed $s\ne0$ and $\mathcal L(z)=z^2L_\beta(z)$,
\[
 T(e^{s\varepsilon}z)-T(z)
   =4\beta s\varepsilon^3\mathsf D\mathcal L(z)+O(\varepsilon^4).
\]
The cubic coefficient of $T$ cancels to this order because
the shift changes its contribution only at order four.

What happens if we fuse the two currents as in
Section~\ref{intro:sec:tsystem}? At $s=-2\beta$ we have
$e^{s\varepsilon}=t^{-2}$. Theorem~\ref{conf-thm:rankone}
gives the same stress tensor with four times the coefficient,
\[
 K_{1,2}(z)-K_{1,2}^{\mathrm{vac}}
    =16\beta\varepsilon^2\mathcal L(z)+O(\varepsilon^3).
\]
To vary the separation $s$ we use the normalization of
\eqref{ope-eq:ope}. There the nonzero modes of $J_\varepsilon$
are identified with their limits by power series in
$\varepsilon^2$, and $d$ denotes our $\delta=2(1-\beta)$.
After vacuum subtraction $\mathcal N[T(z),T(e^{s\varepsilon}z)]$
has quadratic coefficient $16\beta\mathcal L(z)$ and cubic
coefficient $8\beta(s-\delta)\mathsf D\mathcal L(z)$. Subtracting
the cubic coefficients at two distinct regular separations
isolates $\mathsf D\mathcal L(z)$.

\Needspace{6\baselineskip}
\medskip
\noindent\textbf{The rank-one exchange in the conformal limit.}
Can we retain $\mathcal L$ and $\mathsf D\mathcal L$ while
preserving cluster multiplication? On the $q=1$ branch, with
$v=q$, we write
\[
 x=T^{(1)}_{1,r},\qquad y=T^{(1)}_{1,r+2},\qquad H=T^{(1)}_{2,r}.
\]
The labels of $x,y$ correspond to the currents $T(z)$ and
$T(t^2z)$ with $z=t^rz_0$. The difference $y-x$ thus uses $s=2\beta$.
In the fusion calculation of Section~\ref{intro:sec:tsystem}
the order was $y,x$, with $s=-2\beta$. With juxtaposition
denoting cluster multiplication, the two orders give
\[
 yx=1+vH,\qquad xy=1+v^{-1}H.
\]
Eliminating $H$ gives the exchange $xy-v^{-2}yx=1-v^{-2}$
of \eqref{intro:rank-one-adjacent}. On the $t=1$ branch
the same exchange holds with $v=t^{-1}$.

The current expansions suggest adjoining the elements
\[
 A=\frac{x-a_\varepsilon}{\varepsilon^2},\qquad
 B=\frac{y-x}{\varepsilon^3}.
\]
Since $a_\varepsilon$ is scalar, the exchange becomes
\[
 \varepsilon^5[A,B]=[x,y-x]=(v^{-2}-1)(yx-1).
\]
We write $R_\varepsilon=\mathbb C(\beta)[[\varepsilon]]$.
Suppose $v\in1+\varepsilon R_\varepsilon$ and $A,B$ lie
in a flat unital $R_\varepsilon$-algebra with nonzero reduction
modulo $\varepsilon$. Bars denote this reduction.
Since $\bar x=\bar y=2$, we have $\overline{yx-1}=3$.
If $v-1$ had order $m<5$, flatness would let us cancel
$\varepsilon^m$. Reduction would then equate zero with a
nonzero scalar.

Thus $\varepsilon^5$ must divide $v-1$. For this single
exchange with $v$ prescribed independently, the condition also
suffices (Theorem~\ref{ope-thm:threshold}). For example,
$v=e^{\gamma\varepsilon^5}$ with $\gamma\in\mathbb C$ gives
$[\bar A,\bar B]=-6\gamma$.

In the current realization $v=q$ or $v=t^{-1}$. Both differ
from $1$ to first order on the conformal path, so neither branch
admits both rescalings in such a flat algebra.

The fifth-order condition concerns a quantum exchange.
Already for classical minors we face a second question.
When the arguments coalesce, do the leading coefficients
still distinguish the solution data? For a regular two-entry
column $\mathbf s(z)$ and distinct scalars $a_1,\ldots,a_4$,
the six minors with $i<j$ satisfy
\[
 P_{ij}=\det\bigl(\mathbf s(e^{a_i\varepsilon}z),
           \mathbf s(e^{a_j\varepsilon}z)\bigr)
 =\varepsilon(a_j-a_i)\det(\mathbf s,\mathsf D\mathbf s)
   +O(\varepsilon^2).
\]
If $\det(\mathbf s,\mathsf D\mathbf s)\ne0$, both terms on the
right of the Pl\"ucker relation
$P_{13}P_{24}=P_{12}P_{34}+P_{14}P_{23}$ survive at order two.
Yet all six leading coefficients record the same determinant
(Section~\ref{conf:sec:leading}).

\Needspace{9\baselineskip}
\medskip
\noindent\textbf{Cluster coordinates on oper jets.}
To separate the coefficients of a differential oper and their
derivatives, we keep higher Taylor coefficients of a normalized
solution. In rank one the oper in principal Drinfeld--Sokolov
gauge on a disk has the form
\[
 \partial_u+f+\phi(u)e,\qquad
 e=E_{12},\quad f=E_{21},\qquad
 \phi(u)=\phi_0+\phi_1u+O(u^2),
\]
where $E_{ij}$ are the matrix units. The first jet records
the value $\phi_0$ and the derivative $\phi_1$ at the origin.
How can we recover them separately by cluster mutation?

We normalize the solution of $g^{-1}g'=f+\phi(u)e$ by
$g(0)=I$ and write $g(u)=S_{\mathrm{op}}(u)e^{uf}$ to remove
the constant nilpotent term. If $(a,b)$ is the first row of
$g$, then $a'=b$ and $b'=a\phi$. Since the first row of
$S_{\mathrm{op}}$ is $(a-ub,b)$, its
upper unipotent factor $[S_{\mathrm{op}}]_+$ in the Gauss
decomposition has upper right entry $b/(a-ub)$. Hence
\[
 \log[S_{\mathrm{op}}(u)]_+
    =\bigl(\phi_0u+\tfrac12\phi_1u^2+O(u^3)\bigr)e .
\]
In $SL_2$ the two coefficients $x_1=\phi_0$ and $x_2=\phi_1/2$
give the upper unipotent matrices $P_j=I+x_je$, $j=1,2$.
Multiplication by the representative $\dot s$ of the simple
reflection gives
\[
 g_j=P_j\dot s=\begin{pmatrix}x_j&-1\\1&0\end{pmatrix}.
\]
The upper left entries of $g_1$ and $g_1g_2$ are the first two
\emph{prefix minors}, $M_1=x_1$ and $M_2=x_1x_2-1$. Mutation
at the first position gives
\[
                M_1 M'_1=1+M_2.
\]
Thus $M_1=\phi_0$ and $M'_1=x_2=\phi_1/2$. The initial and
mutated variables generate $\mathbb C[\phi_0,\phi_1]$. Here we
want polynomial functions on the entire space of first jets.
Inverting the frozen minor $M_2=\phi_0\phi_1/2-1$ as in a
Laurent chart would restrict us to the open set $M_2\ne0$.

In general type the oper in the same gauge has the form
$\partial_u+f+\sum_i u_i(u)b_i$. Here $f$ is the sum of
negative simple-root vectors and $e$ is its partner in a
principal $\mathfrak{sl}_2$-triple. The $b_i$ form a homogeneous
basis of the centralizer of $e$. Their degrees $m_i$ in the
principal grading are the \emph{principal exponents}.
The jet of order $k$ records the derivatives of each $u_i$
through order $k$ at the origin.

We form $S_{\mathrm{op}}$ as above with $\sum_i u_i(u)b_i$
in place of $\phi(u)e$. To construct $P_\ell$, we decompose
$\log[S_{\mathrm{op}}]_+$ under the principal $\mathfrak{sl}_2$.
In each summand of highest weight $2m$ we take the coefficient
of $u^{\ell m}$.
Exponentiating the sum of these components gives $P_\ell$
(Lemma~\ref{qjet:transport}).

Why the order $\ell m$? For $m_i=m$ the linear terms involve
$u_i^{(k)}(0)$ for $(\ell-1)m\le k\le\ell m-1$. In rank one $m=1$,
so we take successive Taylor coefficients. For $m=2$ the first two choices
of $\ell$ give the pairs of orders $0,1$ and $2,3$. These
intervals cover all orders as $\ell$ varies. The coordinates of
$P_1,\ldots,P_L$ generate increasing subalgebras whose union
is the polynomial jet algebra.

We factor each $P_j\dot w_0$ along the same reduced word for
the longest Weyl group element $w_0$. In the concatenated list
of factors a prefix ending in color $i$ gives the principal
minor of its product in $V_{\omega_i}$. These are the
initial cluster coordinates. Theorem~\ref{qjet-thm:jet} gives a flat
quantization for each $L$ without inverting frozen variables.

Which Poisson bracket does this quantization recover on the
prefix minors? The repeated word determines a Bott--Samelson
variety. For
its standard Poisson structure \cite[\S\,2.2]{EL}, the bracket
of any two prefix minors is a constant multiple of their
product \cite[Lemma~2.21]{lim-LuMi}. We recover this bracket
by dividing the commutator of the quantum minors by $v-1$
before specializing $v^{1/2}$ to $1$. For the two rank-one minors
\eqref{qjet-eq:lambda} gives
\[
 \widehat M_1\widehat M_2=v^2\widehat M_2\widehat M_1,
 \qquad \{M_1,M_2\}=2M_1M_2.
\]

How do these charts depend on the branch? On the $q=1$ branch
they use the given root datum.
The product on representatives in Theorem~\ref{intro:section}(3)
gives a faithful current realization after scalar extension
(Theorem~\ref{qjet-thm:jet}). In nonsimply laced type the
$t=1$ branch gives the charts of $\widetilde G$. On the
commutative special fiber we restrict them to the connected
fixed-point subgroup $G_0=(\widetilde G^\varsigma)^\circ$ of
dual type $\mathfrak g^\vee$ (Section~\ref{ope-sec:fold}).
For example, if $G$ has type $B_n$, then $\widetilde G$ has
type $A_{2n-1}$ and $G_0$ has type $C_n$.

\Needspace{9\baselineskip}
\medskip
\noindent\textbf{Duality of the current realizations.}
How does this duality affect the currents? In rank one, with
$q,t$ again independent, the change
$(q',t')=(t^{-1},q^{-1})$ preserves $p=q/t$ and interchanges
the numerator factors in the rank-one contraction
\eqref{intro:rank-one-scalar},
\[
 S(x)=\frac{(1-q^2x)(1-t^{-2}x)}{(1-x)(1-p^2x)}.
\]
Thus $S(x)$ is unchanged, while the primed string spacing
$(t')^{-2}$ becomes $q^2$. The $t=1$ and $q'=1$ branches
share the torus parameter $v=t^{-1}=q'$. On the conformal
path the same change gives $\varepsilon'=-\beta\varepsilon$
and $\beta'=1/\beta$, preserving the rank-one central charge.

In simply laced type we use the same positive braid word on
both branches, that is, the same ordered product of braid
generators without inverses. The free-field isomorphism of
Theorem~\ref{swap-thm:ADE} identifies the normalized products,
regular values and Laurent coefficients at every string length,
including paired insertions at independent arguments with their
prescribed normalizations. For each finite quantum exchange the
discrete projections admit compatible sections. These can retain
prescribed representatives and their images under the hypotheses
of Corollary~\ref{atlas:cor:retention}.

At a multiple bond we pass from the given root datum to its
dual, interchanging long and short roots. In $B_2$, with $i$ long
and $j$ short in the source, the target parameters are
$(q^\vee,t^\vee)=(t^{-1},q^{-2})$. We substitute
\[
 T_i^\vee(Z)\longmapsto T_i(Z),\qquad
 T_j^\vee(Z)\longmapsto
       \mathcal N[T_j(q^{-1}Z),T_j(qZ)].
\]
Node $i$ is long in the source and short in the target, so
$p_i=q^2/t=q^\vee/t^\vee$. At the common pole $w=p_i^2z$ the
neighboring target current has argument $Z=p_i z$. Its two
source factors have arguments $q^{-1}Z=qt^{-1}z$ and $qZ=q^3t^{-1}z$,
as in Section~\ref{intro:sec:tsystem}.

In general, with lacing number $r=\max_j d_j$, the target is
the coroot datum with $(q^\vee,t^\vee)=(t^{-1},q^{-r})$.
We replace $T_j^\vee(Z)$ by the normalized product of
$m_j=r/d_j$ source currents $T_j(q_j^{1-m_j+2a}Z)$
for $a=0,\ldots,m_j-1$ in that order.

At a long source root in $B_n,C_n,F_4,G_2$ this substitution
preserves the regular value and the simple-pole coefficient at
every positive string length (Theorem~\ref{long-thm:compare}).
The comparison includes all logarithmic derivatives in the
prescribed fields and allows additional target fundamental
currents at independent arguments, with the same substitution
and the corresponding normalizations.

At the short end of the multiple bond the highest monomials
obstruct equality at the first pole for length one
(Theorem~\ref{long-thm:failure}). In $B_2$, substituting the
source currents into the polar coefficient of the target product
gives a nonzero field. If we substitute before taking the
coefficient, the product is regular at the same ratio, so the
polar coefficient is zero (Example~\ref{long:rank-two-obstruction}).

\Needspace{6\baselineskip}
\medskip
\noindent\textbf{Specialization at a root of unity.}
In the $B_2$ exchange at the long source root, the two short-root
arguments $qt^{-1}z,q^3t^{-1}z$ have ratio $q^2$.
At $q=\mathrm i$ they form the orbit $\{\mathrm i t^{-1}z,
-\mathrm i t^{-1}z\}$ under multiplication by $-1$.
In general we keep $t$ generic and set $q=q_0=e^{\pi\mathrm i/r}$,
so $q_0^2$ has order $r$.

At the long nodes listed below we specialize the fundamental
current directly. At the indicated short nodes we first form
the full normalized product at $z,q^2z,\ldots,q^{2(r-1)}z$
for generic $q$, since poles can cancel among summands.
After relabeling the arguments, these fields give fundamental
twisted $t$-characters, the $q$-characters of twisted quantum
affine algebras with parameter $t$. Theorems~\ref{cycl-thm:b}
and~\ref{cycl-thm:exchange} give the following identifications.
\begin{center}
\small
\setlength{\tabcolsep}{6pt}
\begin{tabular}{@{}llll@{}}
\toprule
Source & Twisted affine type & Fundamental characters & First exchange\\
\midrule
$B_n$ & $A_{2n-1}^{(2)}$ & All nodes & Long nodes\\[2pt]
$C_n$ & $D_{n+1}^{(2)}$ & Both endpoints & No assertion\\[2pt]
$G_2$ & $D_4^{(3)}$ & Both nodes & Long node\\
\bottomrule
\end{tabular}
\end{center}
In $C_n$ the column formulas in Appendix~\ref{app:lim-cycl}
give fundamental fields regular at $q=\mathrm i$ at every node
(Theorem~\ref{cycl-thm:b}). The character comparison covers
only the two endpoints of $C_n$ and makes no assertion for $F_4$.

How does the neighboring term survive specialization?
For a long node $i$ of $B_n$ or $G_2$ the pole of
$\mathcal N[T_i(z),T_i(w)]$ at $w=q^{2r}t^{-2}z$ approaches
the fusion point $w=t^{-2}z$. Both $C_{i,1}$ in
Theorem~\ref{intro:tsystem} and the local coordinate
$u=1-w/(q^{2r}t^{-2}z)$ evaluated at the fusion point
tend to zero. The scalar in the principal part there is
\[
 \frac{C_{i,1}}{1-q^{-2r}}
 =\frac{(1-q^{2r})(1-t^2)}
        {(q^{2r}-t^2)(1-q^{-2r})}
 =-q^{2r}\frac{1-t^2}{q^{2r}-t^2}
 \ \longrightarrow\ -1 .
\]
By Theorem~\ref{cycl-thm:exchange} the remainder after subtraction
of the principal part is jointly regular in $q$ and $w/z$
at $(q_0,t^{-2})$. Its value there is the product of the two
fundamental twisted characters. The principal part contributes
the neighboring term with a minus sign.

In $B_2$ node $1$ is long and node $2$ short. The short-root
pair has twisted label $-(\mathrm i t^{-1}z)^2=t^{-2}z^2$
(Proposition~\ref{cycl-prop:btwo}). We denote the fundamental
twisted $t$-character of type $A_3^{(2)}$ at node $i$ with
label $a$ by $\chi_i^{\mathrm{tw}}(a)$. Fusing at generic $q$
and then specializing gives the length-two character
\[
 \left.K_{1,2}(z)\right|_{q=\mathrm i}
   =\chi_1^{\mathrm{tw}}(z)\chi_1^{\mathrm{tw}}(t^{-2}z)
        -\chi_2^{\mathrm{tw}}(t^{-2}z^2).
\]

The two short-root arguments form a full orbit. At $q_0$ the
normally ordered products of short-root weight fields over such
orbits are central in the neutral Heisenberg algebra, as are
the individual long-root weight fields.

The number $r/d_i$ of factors also occurs in the power map
between quantum tori (Proposition~\ref{ope-prop:frob}). For
$v_0=q_0$ it sends a variable of color $i$ in the dual torus
at $v_0^r$ to the $(r/d_i)$-th power of the corresponding variable
at $v_0$. This map commutes with mutation at corresponding positions.

\Needspace{5\baselineskip}
Can central fields satisfy the same commutation relations as
the images of torus generators? In $B_3$ a word starting with
the two long nodes gives two invertible coordinates with exponent
one. Their images anticommute since $v_0^{-2}=-1$. A unital
homomorphism to the center would make their product both zero
and invertible (Proposition~\ref{cycl-prop:obstruction}).

\Needspace{15\baselineskip}
\subsection{Organization of the paper}

The body of the paper can be read independently of the
introduction. Section~\ref{sec:torus} introduces the Lie-theoretic
notation and the quantum seeds for discrete universal $q$-Wronskians.
Section~\ref{sec:currents} develops the free-field realization
and recovers the Heisenberg pairing from rank-one screening
conditions (Theorem~\ref{qsc:kernel}). Section~\ref{qsc:fusions}
constructs the fundamental currents and studies the poles of
their normalized products.

Sections~\ref{sec:screened-section}--\ref{sec:q-dilog} construct
integral representatives, recover operator coefficients and realize
the individual minors. Section~\ref{sec:exchange} treats fusion
and the comparison with prescribed products of currents.
Subsection~\ref{ex:typeA} gives the type $A$ constructions.
Section~\ref{sec:reconstruction} establishes the PBW basis
and determines minimal generating families for the algebra of
modes. In Section~\ref{qva:finite} we use the same argument with
highest terms to construct a basis of the state space in
Theorem~\ref{intro:vertex}.

Section~\ref{sec:limits} treats the Poisson and conformal limits
and quantizes cluster coordinates on jets of differential opers.
Section~\ref{sec:lim-dual} compares the cluster charts and their
currents under duality. Section~\ref{sec:lim-rootunity} obtains
twisted \(t\)-characters by specialization at a root of unity.

The table locates the proofs of Theorems~\ref{intro:invariants}--\ref{intro:vertex}
and the two introductory corollaries.
\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lll@{}}
\toprule
Result&Subject&Proofs and supporting results\\
\midrule
\ref{intro:invariants}&Screening invariants&
\ref{loc:quantum-upper-bound}, \ref{quant:integral-chain}, \ref{quant:chaininvariants}\\
\ref{intro:fundamental}&Fundamental currents&
\ref{loc:fundamental-existence}(1), Appendices~\ref{sec:fundamental} and~\ref{app:fundamental-residues}\\
\ref{intro:section}&Projection and multiplication&
\ref{atlas:prop:fund}, \ref{atlas:prop:congruence}, \ref{atlas:thm:main}, \ref{atlas:cor:retention}\\
Cor.~\ref{intro:lifts}&Lifts of $q$-characters&\ref{t:lift}, \ref{atlas:cor:q-character-lifts}\\
\ref{intro:minors}&Generalized minors&\ref{frm:thm:all-marked}\\
\ref{intro:coefficients}&Finite reconstruction&
\ref{marked:thm:probes}, \ref{marked:prop:interp}, \ref{marked:thm:overlap}, \ref{atlas:thm:operator}\\
\ref{intro:simple-pole}&Simple poles&\ref{qsc:isolated}, \ref{qsc:ade}\\
\ref{intro:pbw}&Generation and the PBW basis&
\ref{mq:thm:generic}, \ref{quant:local}, \ref{mq:frsandwich}\\
\ref{intro:generation}&Minimal generators&\ref{gen:fundamental-generation}, Appendix~\ref{app:minimal-generation}\\
Cor.~\ref{intro:fock}&Finite interpolation&\ref{quant:rationalmodes}, \ref{gen:fock-density}\\
\ref{intro:tsystem}&Folded $T$-system&\ref{ex:KR}, Example~\ref{ex:ordinary-B2}\\
\ref{intro:vertex}&Local products and one seed&\ref{qva:thm}, \ref{qva:basis-prop}, \ref{qva:one}\\
\bottomrule
\end{tabular}
\end{center}

Appendices~\ref{sec:fundamental}--\ref{app:screening-jet-test}
give the field constructions, residue calculations and classical
screening arguments. Appendices~\ref{app:standard-local}--\ref{spec:sec:marks}
supply the pole bounds, normalizations and spectral arguments for
comparisons and specializations. The fifth-order pole in $E_8$
is proved in Appendix~\ref{app:ordinary-proofs}, with further
coefficients and finite data in Appendices~\ref{app:higher-e8}
and~\ref{app:e8-exact-data}. Appendix~\ref{app:minimal-generation}
establishes the sharp word degrees. Appendix~\ref{qva:app}
proves that the currents representing one seed generate the
quantum vertex algebra.
The index of notation begins on page~\pageref{index:notation}.

\Needspace{14\baselineskip}
\section*{Acknowledgments}

The author is partially supported by NSF grant DMS-2526435
(formerly DMS-2203823) and by the Simons Foundation through its
Travel Support for Mathematicians program.

\section*{Use of AI tools}

The original ideas underlying this work are due to the author.
ChatGPT (GPT-6) was used as a research assistant to discuss and
explore these ideas, investigate possible approaches, and address
mathematical and technical questions. Its assistance also extended
to the formulation of mathematical arguments, the preparation and
refinement of the exposition, and the proofreading of the manuscript.
The author takes full responsibility for the mathematical content
and conclusions of the paper.

\Needspace{14\baselineskip}

\section{Quantum seeds for discrete universal \texorpdfstring{$q$}{q}-Wronskians}\label{sec:torus}

In this section we construct and quantize cluster coordinates for
discrete universal \mbox{\(q\)-Wronskians}. These coordinates arise from
difference equations associated with the two classical limits of
deformed \(W\)-algebras \cite[Theorem~1.3]{CW}.

Which scalar functions of a solution determine the coefficients?
In rank one, three consecutive values of a scalar solution suffice
if the middle value is nonzero. In higher rank generalized minors
play the role of these values. Their Poisson brackets determine
the quantum commutation rules.

We write \(\mathfrak g\) for a finite-dimensional complex simple
Lie algebra and \(G\) for the simply connected complex group with
Lie algebra \(\mathfrak g\). A maximal torus \(H\) and a Borel
subgroup \(B_+\supset H\) determine the simple roots
\(\alpha_i\), indexed by \(i\in I\).

We first consider a difference equation in \(G\),
\[
 \Xi_{j+1}=A_j\Xi_j,\qquad A_j,\Xi_j\in G,\qquad j\in\mathbb Z.
\]
To specify the coefficients \(A_j\), we order the simple roots and
choose a pinning of \(G\). The pinning gives a homomorphism
\(\varphi_i\colon SL_2\to G\) for each simple root. We write
\[
 z_i(x)=\varphi_i\!\begin{pmatrix}x&-1\\1&0\end{pmatrix},
 \qquad
 A_j=\prod_{i\in I}^{\longrightarrow}z_i(\vartheta_{i,j}).
\]
As the scalars \(\vartheta_{i,j}\) vary, these ordered products
form the \emph{Steinberg section} in \(G\)
\cite[Theorem~1.4 and \S7]{SteinbergReg}. The coefficients we
seek are the coordinates \(\vartheta_{i,j}\) of \(A_j\) on this section.

To obtain scalar functions of \(\Xi_j\), we use representations
of \(G\). In a finite-dimensional representation \(\rho\colon G\to GL(V)\),
each \(v\in V\) gives a solution \(\psi_j=\rho(\Xi_j)v\) of
\(\psi_{j+1}=\rho(A_j)\psi_j\).
Since \(\rho(\Xi_0)\) is invertible, varying \(v\) gives every
initial vector and hence every solution of this vector equation.

For \(SL_2\) with its standard pinning, the second row of \(A_j\)
in the defining representation is \((1,0)\). Thus
\(\psi_j=(f_j,f_{j-1})^{\mathsf T}\), and the first row gives
\[
 f_{j+1}=\vartheta_{1,j}f_j-f_{j-1},\qquad
 \vartheta_{1,j}=\frac{f_{j+1}}{f_j}+\frac{f_{j-1}}{f_j}
 \quad(f_j\ne0).
\]
The two ratios are unchanged if we multiply the solution by
a nonzero constant.

\medskip
\noindent\textbf{Discrete universal \(\boldsymbol{q}\)-Wronskians.}
Besides parametrizing all vector solutions, \(\Xi_j\in G\) gives a
change of variables for the difference equation. Since \(\Xi_{j+1}^{-1}A_j=\Xi_j^{-1}\), left
multiplication by \(\Xi_j^{-1}\) at site \(j\) reduces the step
\(g\mapsto A_jg\) to the identity. More generally, for any
\(Z\in H\), called the \emph{Cartan twist}, the change of variables
\(g\mapsto W_jg\) gives the constant step \(g\mapsto Zg\) when
\[
 W_j=Z^j\Xi_j^{-1},\qquad W_{j+1}A_j=ZW_j.
\]
Thus two consecutive values \(W_j,W_{j+1}\) determine
\(A_j=W_{j+1}^{-1}ZW_j\).

In nonsimply laced type, one of the two classical limits
involves a permutation of the simple roots of a simply laced
group. To include this case we allow a pinning-preserving
diagram automorphism \(\varsigma\) of \(G\) to act at each
step. It satisfies \(\varsigma(z_i(x))=z_{\varsigma(i)}(x)\).
For the resulting
\emph{automorphism-twisted} step \(g\mapsto A_j\varsigma(g)\),
we form \(A_j\) using one simple root from each orbit.
We denote the ordered list of representatives by \(J_\varsigma\).
The change of variables \(g\mapsto W_jg\) now gives the constant
step \(g\mapsto Z\varsigma(g)\) precisely when
\[
 W_{j+1}^{-1}Z\varsigma(W_j)=A_j
   =\prod_{i\in J_\varsigma}^{\longrightarrow}z_i(\vartheta_{i,j}).
\]
Following Paper~I \cite[Definition~2.3]{CW}, we call a sequence
\((W_j)_{j\in\mathbb Z}\) in \(G\) satisfying this identity a
\emph{discrete universal \(q\)-Wronskian}. For \(\varsigma=\id_G\) we recover
the \emph{untwisted} equation with \(J_\varsigma=I\).

For fixed \(Z\) and \(\varsigma\), we can choose \(W_0\) and all
the \(\vartheta_{i,j}\) independently. Indeed, the formula
\(W_{j+1}=Z\varsigma(W_j)A_j^{-1}\) determines the sequence
in both directions.

\medskip
\noindent\textbf{Relation with difference opers.}
The letter \(q\) in \(q\)-Wronskian comes from the multiplicative
shift \(z\mapsto\mathfrak q z\), with \(\mathfrak q\in\C^\times\).
Along an orbit \(z_j=\mathfrak q^jz_0\), \(z_0\in\C^\times\),
this shift advances the lattice index by one. Paper~I denotes
\((\mathfrak q,\varsigma)\) by \((\eta,\sigma)\).

A meromorphic difference connection over this shift is given
in a local trivialization by a meromorphic \(G\)-valued function
\(A(z)\). Its step from \(z\) to \(\mathfrak q z\) is
\(g\mapsto A(z)\varsigma(g)\).
Since \(\varsigma\) preserves \(B_+\), the same step sends the
flag \(gB_+\) to \(A(z)\varsigma(g)B_+\).

The order of the factors in \(A_j\) determines the Weyl group
element that enters the oper condition. With \(s_i\) the simple
reflection corresponding to \(\alpha_i\), we write
\[
 c_\varsigma=\prod_{i\in J_\varsigma}^{\longrightarrow}s_i,\qquad
 \dot c_\varsigma=\prod_{i\in J_\varsigma}^{\longrightarrow}\dot s_i,
 \qquad \dot s_i=z_i(0),
\]
where \(\dot c_\varsigma\) represents \(c_\varsigma\) in the
normalizer of \(H\). A \emph{\((G,\mathfrak q,\varsigma)\)-oper}
consists of the connection and a meromorphic family of flags
\(F(z)\in G/B_+\) such that, for generic \(z\), the flags
\(F(\mathfrak q z)\) and \(A(z)\varsigma(F(z))\), in this order,
have relative position \(c_\varsigma\) \cite[\S2.5]{CW}.
For \(\varsigma=\id_G\) this is the usual \((G,\mathfrak q)\)-oper
\cite{KSZ,FKSZ}. The connection with the Bethe ansatz is
explained in \cite[\S4]{BetheNotes}.\footnote{The relation
between different types of opers and quantum/classical duality
is studied in \cite{KZdual}. Miura difference opers also occur in the
study of three-dimensional mirror symmetry \cite[\S2]{KZmirror}.
A toroidal version is developed in \cite{KZtor}.}

In a trivialization with \(F(z)=B_+\), the oper condition reads
\(A(z)\in B_+\dot c_\varsigma B_+\). We write
\(\Sigma_{c_\varsigma}\) for the section defined by the ordered
products over \(J_\varsigma\). Choosing \(A(z)\) in this section
gives the more specific form
\[
 A(z)=\prod_{i\in J_\varsigma}^{\longrightarrow}z_i(\vartheta_i(z)).
\]
Each factor belongs to \(B_+\dot s_i B_+\), and the word
for \(c_\varsigma\) is reduced because its simple reflections are
distinct. The product therefore belongs to the required Bruhat cell.

A \emph{meromorphic universal \(q\)-Wronskian} for this choice of
\(A(z)\) is a meromorphic change of variables \(W(z)\in G\)
satisfying
\[
 W(\mathfrak q z)A(z)=Z\varsigma(W(z)).
\]
The oper condition alone does not imply that such a \(W\) exists.
In simply laced type a construction from differential monodromy
is given in \cite{ZeitlinMon}.

On any orbit where the functions are defined, restriction gives
a discrete universal \(q\)-Wronskian with \(W_j=W(z_j)\) and
\(\vartheta_{i,j}=\vartheta_i(z_j)\). In the cluster construction
the sites are indexed by \(\mathbb Z\), and \(W_0\) and the
\(\vartheta_{i,j}\) vary freely. We require no meromorphic
extension and impose no periodicity, even if \(\mathfrak q\)
has finite order.

\medskip
\noindent\textbf{The two branches.}
We now specify the group and automorphism in the discrete equation
for each of the two classical limits of the deformed \(W\)-algebra
\(\mathcal W_{q,t}(\mathfrak g)\). The deformation parameters \(q,t\) are
independent of each other and of the geometric shift \(\mathfrak q\).

On the \emph{\(q=1\) branch} we expand formally near \(q=1\) with \(t\)
fixed. The equation is untwisted and takes values in \(G\).
On the \emph{\(t=1\) branch} we expand formally near \(t=1\) with \(q\)
fixed. In this case we use a simply laced group \(\widetilde G\)
with a pinning-preserving diagram automorphism \(\varsigma\).
In simply laced type both equations use \(G\) and
\(\varsigma=\id_G\). In the remaining types the data for the
\(t=1\) branch are as follows \cite[Table~1]{CW}.
\begin{center}
\begin{tabular}{@{}cccc@{}}
\toprule
Type & Type of \(\widetilde G\) & \(\varsigma\) & Ordered representatives \(J_\varsigma\)\\
\midrule
\(B_n\) & \(A_{2n-1}\) & \(a\mapsto 2n-a\) & \((1,\ldots,n)\)\\
\(C_n\) & \(D_{n+1}\) & \((n\ \ n+1)\) & \((1,\ldots,n)\)\\
\(F_4\) & \(E_6\) & \((1\ \ 6)(3\ \ 5)\) & \((1,2,3,4)\)\\
\(G_2\) & \(D_4\) & \((1\ \ 3\ \ 4)\) & \((1,2)\)\\
\bottomrule
\end{tabular}
\end{center}
The last two columns use the labels of \(\widetilde G\).
In \(D_{n+1}\) the leaves \(n,n+1\) meet \(n-1\).
In \(E_6\) the chain is \(1,3,4,5,6\), with \(2\) attached to \(4\).
For \(F_4\) the product follows the order \(1,2,3,4\) of the
chosen \(E_6\) representatives. With the nodes of \(F_4\) numbered
from the long end, these representatives correspond to the
simple-root labels \(1,4,2,3\), respectively.

The size of an orbit determines how many sites apart the two
minors in a ratio will be. To express this size in terms of \(\mathfrak g\),
we write \(C=(c_{ij})\) for its Cartan matrix, with
\(c_{ij}=\langle\alpha_i^\vee,\alpha_j\rangle\), where
\(\alpha_i^\vee\) is the coroot of \(\alpha_i\).
The relatively prime positive integers \(d_i\) satisfying
\(d_ic_{ij}=d_jc_{ji}\) are the symmetrizers of \(C\).
With the shortest roots of squared length two,
\((\alpha_i,\alpha_i)=2d_i\).
In the table the simple root \(\alpha_i\) of the first column
is realized as the sum of the roots in the corresponding orbit.
These roots are orthogonal and each has squared length two.
The orbit therefore has \(d_i\) elements.

On the \(q=1\) branch an automorphism may enter the description of
\(G\) itself. In nonsimply laced type we realize \(G\) as the identity
component of the fixed subgroup of a simply laced group under a
pinning-preserving diagram automorphism. For example, \(B_n\) arises
from the involution exchanging the spinor nodes of \(D_{n+1}\).
This involution fixes every element of \(G\), so the equation
on \(G\) still has \(\varsigma=\id_G\). The Cartan twist \(Z\)
may be nontrivial on either branch.

\medskip
\noindent\textbf{Generalized minors.}
We can now ask which scalar functions of a solution play the role
of \(f_j\) in rank one. On both branches we use the fundamental
representations of the group containing the \(W_j\). In what
follows, \(H,B_+\) and the simple-root homomorphisms refer to
this group. We use \(a\) for any of its simple-root labels and
identify \(i\in I\) with the corresponding representative in
\(J_\varsigma\).

For \(SL_N\) the fundamental representations are the exterior
powers \(\bigwedge^a\C^N\), \(1\le a<N\). A minor of order \(a\)
is a matrix coefficient in this representation. Its column set
selects the input vector and its row set selects the component
of the image. The first \(a\) rows and columns give the leading
principal minor.

For a general group, two extremal weights take the place of the
two index sets. We write \(\rho_a\) for the fundamental representation
of highest weight \(\omega_a\) and choose a highest weight vector
\(v_a\). The covector \(v_a^*\) takes value one on \(v_a\) and
vanishes on the other weight spaces. For a Weyl group element \(w\),
the product of the lifts \(\dot s_b\) along a reduced word for
\(w\) gives a representative \(\dot w\). The \emph{generalized minor}
\cite{FZmin}
\[
 \Delta_{u\omega_a,v\omega_a}(g)
   =v_a^*\bigl(\rho_a(\dot u^{-1}g\dot v)v_a\bigr)
\]
selects the component of weight \(u\omega_a\) for an input of
weight \(v\omega_a\). Our lifts give the signs of
\(\Delta^{\mathrm{section}}\) in \cite[\S2.2]{CW}. Using
\(\dot s_b^{-1}\) instead can change these signs. For the
\emph{principal minor} \(\Delta_{\omega_a,\omega_a}\) both
words are empty, so the conventions agree.

\medskip
\noindent\textbf{Principal minors of a discrete universal \(\boldsymbol{q}\)-Wronskian.}
In the untwisted case the identity \(\Xi_j=W_j^{-1}Z^j\) relates
the minors of \(W_j\) to solutions of the difference equation.
When \(\varsigma\) acts at each step, the power \(Z^j\) is
replaced by the accumulated Cartan twist \(\mathcal Z_j\),
denoted by \(R_j\) in \cite[Proposition~2.5 and (4.1)]{CW}.
Thus
\[
 \mathcal Z_0=1,\qquad
 \mathcal Z_{j+1}=Z\varsigma(\mathcal Z_j),\qquad
 \Xi_j=W_j^{-1}\mathcal Z_j.
\]
The defining identity for \(W_j\) now gives
\(\Xi_{j+1}=A_j\varsigma(\Xi_j)\).

Iterating once gives
\(\Xi_j=A_{j-1}\varsigma(A_{j-2})\varsigma^2(\Xi_{j-2})\).
The coefficient indices decrease from left to right. To follow
the factors in this order we reverse the numbering of the sites,
\[
 g_m=\Xi_{-m}=W_{-m}^{-1}\mathcal Z_{-m},\qquad
 g_m=A_{-m-1}\varsigma(g_{m+1}).
\]
To remove the Cartan factor from the minors of \(W_{-m}\),
we take the minors of \(g_m^{-1}=\mathcal Z_{-m}^{-1}W_{-m}\).
Since \(H\) acts by a scalar on each weight space, we obtain
\[
 Q_{a,m}=\Delta_{\omega_a,\omega_a}(g_m^{-1})
   =\omega_a(\mathcal Z_{-m})^{-1}
           \Delta_{\omega_a,\omega_a}(W_{-m}).
\]

For \(SL_2\) in the defining representation, the upper left entry
of \(g_m^{-1}\) is the lower right entry of \(g_m\).
Thus if \(Z=\operatorname{diag}(\zeta,\zeta^{-1})\) and the
second column of \(\Xi_j\) is \((f_j,f_{j-1})^{\mathsf T}\), then
\[
 Q_m=Q_{1,m}=(g_m)_{22}=\zeta^m(W_{-m})_{11}=f_{-m-1}.
\]
In particular these minors give consecutive values of one
scalar solution. With \(T_m=\vartheta_{1,-m-1}\), the equation
at \(j=-m-1\) becomes
\[
 Q_{m-1}=T_m Q_m-Q_{m+1},\qquad
 T_m=\frac{Q_{m+1}}{Q_m}+\frac{Q_{m-1}}{Q_m}
 \quad(Q_m\ne0).
\]

\medskip
\noindent\textbf{Chains of principal minors.}
Which minors in higher rank correspond to consecutive values
of the same scalar solution? To answer this question we follow
one minor through the factors of the ordered product. Replacing
\(g\) by \(z_b(x)g\) replaces \(g^{-1}\) by \(g^{-1}z_b(x)^{-1}\).
For \(b\ne a\), the factor \(z_b(x)^{-1}\) fixes \(v_a\), since
\(\langle\alpha_b^\vee,\omega_a\rangle=0\). Thus the principal
minor of \(g^{-1}\) with label \(a\) can change only at a factor
with label \(a\).

To follow the same label across several steps we incorporate
the permutation of the labels by writing \(h_m=\varsigma^m(g_m)\).
The equation then takes the form
\[
 h_m h_{m+1}^{-1}=\varsigma^m(A_{-m-1}).
\]
The factors on the right have labels \(\varsigma^m(J_\varsigma)\).
As \(m\) increases, their ordered lists form the successive blocks
of the word
\[
 \ldots,\ \varsigma^{-1}(J_\varsigma),\
 J_\varsigma,\ \varsigma(J_\varsigma),\ \ldots .
\]
For \(i\in J_\varsigma\), the label \(\varsigma^m(i)\) in
block \(m\) next occurs in block \(m+\ell_i\), where
\[
 \ell_i=\big|\{\varsigma^b(i):b\in\mathbb Z\}\big|=
 \begin{cases}
 d_i & \text{on the \(t=1\) branch},\\
 1   & \text{on the \(q=1\) branch}.
 \end{cases}
\]
In particular, on the \(q=1\) branch the step is one even at
a long root.

Since \(\varsigma\) permutes the fundamental weights, the principal
minor of \(h_m^{-1}\) with label \(\varsigma^m(i)\) is \(Q_{i,m}\).
At the next occurrence of this label the corresponding minor is
\(Q_{i,m+\ell_i}\). For fixed \(i\), the minors \(Q_{i,m}\) with
\(m\) in one residue class modulo \(\ell_i\) therefore form a
\emph{chain}.

The same argument expresses the minors for all other labels in
terms of these chains. If \(a\notin J_\varsigma\), no factor of
\(A_{-m-1}^{-1}\) changes the minor with label \(a\).
Hence \(g_m^{-1}=\varsigma(g_{m+1}^{-1})A_{-m-1}^{-1}\) gives
\(Q_{a,m}=Q_{\varsigma^{-1}(a),m+1}\). Iterating until the label
is the chosen representative yields
\[
 Q_{\varsigma^b(i),m}=Q_{i,m+b}\qquad(0\le b<\ell_i).
\]
For example, in type \(B_n\) on the \(t=1\) branch,
\(\varsigma\) interchanges \(1\) and \(2n-1\). Thus
\(Q_{2n-1,m}=Q_{1,m+1}\), while consecutive minors on a chain
are \(Q_{1,m}\) and \(Q_{1,m+2}\). The even and odd sites form
separate chains.

\medskip
\noindent\textbf{The principal torus and the Miura ratios.}
To form ratios of consecutive minors on each chain we restrict
to the locus where all \(Q_{i,m}\) are nonzero. In the universal
family, where the equation coefficients vary, the minors with
\(i\in J_\varsigma\) and \(m\in\mathbb Z\) are algebraically
independent \cite[Proposition~4.3]{CW}. They are coordinates on
the \emph{principal torus}. Fixing the coefficients can impose
relations among these coordinates, as the rank-one equation shows.

The Gauss decomposition explains how the ratios enter the
equation. We write \(B_-\) for the opposite Borel subgroup and
\(N_+\) for the unipotent radical of \(B_+\). Nonvanishing of the
principal minors of \(g_m^{-1}\) gives a unique decomposition
\(g_m=u_m b_m\) with \(u_m\in N_+\) and \(b_m\in B_-\).
Substitution gives the \emph{Miura form} of the equation,
\(b_m=M_m\varsigma(b_{m+1})\), where
\[
 M_m=u_m^{-1}A_{-m-1}\varsigma(u_{m+1})
     =b_m\varsigma(b_{m+1})^{-1}\in B_-.
\]

To read off the Cartan component of \(M_m\), we write \([b]_0\in H\)
for the image of \(b\in B_-\) under the projection onto \(H\).
In \(g_m^{-1}=b_m^{-1}u_m^{-1}\) the factor \(u_m^{-1}\) fixes
\(v_a\), so \(Q_{a,m}=\omega_a([b_m]_0)^{-1}\). Evaluating the
fundamental weights on \([M_m]_0\) therefore gives the
\emph{Miura ratios}
\[
 \omega_i([M_m]_0)
   =\frac{Q_{\varsigma^{-1}(i),m+1}}{Q_{i,m}}
   =\frac{Q_{i,m+\ell_i}}{Q_{i,m}}
 \qquad(i\in J_\varsigma).
\]
The last equality uses the shift identity for the label
\(\varsigma^{-1}(i)=\varsigma^{\ell_i-1}(i)\). This is why
the two minors in each ratio are consecutive on the same chain.

In general the Cartan component alone does not determine an
element of \(B_-\). Here the ordered product for \(A_{-m-1}\)
forces a corresponding factorization of \(M_m\)
\cite[Lemma~4.1]{CW},
\[
 P_i(y)=\varphi_i\!\begin{pmatrix}y&0\\1&y^{-1}\end{pmatrix},
 \qquad
 M_m=\prod_{i\in J_\varsigma}^{\longrightarrow}
 P_i\!\left(\frac{Q_{i,m+\ell_i}}{Q_{i,m}}\right).
\]

Thus the ratios determine each \(M_m\). To pass back to the
original equation, we use the normalization theorem
\cite[Theorem~2.9]{CW}. Since the products above lie in
\(N_+\dot c_\varsigma N_+\), there is a unique sequence
\(u_m\in N_+\) for which
\[
 u_m M_m\varsigma(u_{m+1})^{-1}\in\Sigma_{c_\varsigma}
 \qquad(m\in\mathbb Z).
\]
At a single step, this condition determines \(u_{m+1}\) once
\(u_m\) is given. The normalization theorem shows that after
a fixed number \(L\) of steps the result is independent of
the initial choice. Thus on the two-sided lattice each \(u_m\)
is determined by \(M_{m-L},\ldots,M_{m-1}\).

The Gauss factors satisfy the same condition. By uniqueness,
the elements on the left are the original coefficients
\(A_{-m-1}\). The theorem also expresses each \(\vartheta_{i,j}\)
as a Laurent polynomial in finitely many Miura ratios.

Recovering the \(W_j\) requires more data. On each chain the
ratios determine the minors up to a common rescaling. Once one
nonzero value on each chain is given, all principal minors are
known. To recover the full sequence \((W_j)\) one also chooses
the lower unipotent factor \([b_0]_0^{-1}b_0\)
\cite[Lemma~4.2]{CW}.

On the principal torus the rank-one formula for the coefficient
also gives a change of coordinates. The identity
\[
 Q_mT_m=Q_{m-1}+Q_{m+1}
\]
allows us to exchange \(Q_m\) for \(T_m\) wherever both are nonzero,
keeping the other minors fixed. In higher rank a cluster exchange
has the same form, with two monomials in the unchanged coordinates
on the right. To quantize these exchanges, we need to specify
how the coordinates commute and how their commutation rules
change from one chart to the next.

\subsection{Quantum seeds, mutations, and Laurent tori}\label{sec:quantum-seeds}

In this subsection we describe changes of coordinates in the
conventions of \cite{FZfound,BZ}. We begin
with a finite set of coordinates, give the rules for successive
exchanges and recall the Laurent property that relates the
resulting charts. We then explain why these finite calculations
suffice for the lattice of minors.

\medskip
\noindent\textbf{Exchange matrices.}
We start with a chart with algebraically independent commuting
coordinates $x_i$ indexed by a finite set $J$. Those indexed by
$J_{\rm m}\subseteq J$ are \emph{mutable}, meaning that they can
be exchanged. The remaining coordinates are \emph{frozen}.
They enter the exchanges as coefficients and stay fixed throughout.

For each $k\in J_{\rm m}$ the new coordinate $x'_k$ is determined
by two monomials in the unchanged coordinates. We record their
exponents in a single column $b_k=(b_{ik})_{i\in J}$ by writing
\[
 x_k x'_k
   =\prod_{i\in J} x_i^{[b_{ik}]_+}
    +\prod_{i\in J} x_i^{[-b_{ik}]_+},
 \qquad [m]_+=\max\{m,0\}.
\]
An empty product is one. The integer columns form the
\emph{extended exchange matrix} $\widetilde B=(b_{ik})_{i\in J,\,k\in J_{\rm m}}$.
Its \emph{principal part} $B$ consists of the mutable rows.
We require $B$ to be skew-symmetrizable, meaning that $DB$ is
skew-symmetric for some positive diagonal matrix $D$. In particular
$b_{kk}=0$.
For instance, in the rank-one exchange above the column for
\(Q_m\) has entries \(1\) and \(-1\) at \(Q_{m-1}\) and
\(Q_{m+1}\), respectively, if we write the two terms in that
order. All its other entries are zero.

When $B$ is skew-symmetric we can draw a directed graph, or
\emph{quiver}, on $J$. A positive entry $b_{ik}$ gives $b_{ik}$
arrows $i\to k$, and a negative entry gives $-b_{ik}$ arrows
$k\to i$. For two mutable vertices the two entries describe the
same arrows. Thus incoming arrows at $k$ give the first monomial
and outgoing arrows give the second. For a skew-symmetrizable
matrix the two ends of an edge can have different multiplicities.
The column at the vertex being exchanged specifies the exponents.

\medskip
\noindent\textbf{Quantum tori and seeds.}
To quantize a chart we prescribe how its Laurent monomials
commute. Their exponents form the lattice
$L=\bigoplus_{i\in J}\Z e_i$, with $e_i$ the exponent of $x_i$.
We regard each column $b_k$ as a vector in $L$. It is the
difference of the exponents of the two exchange monomials.
We assume that $L$ admits an integral skew form $\lambda$
\emph{compatible} with $\widetilde B$ in the sense that
\begin{equation}\label{quant:compat}
 \lambda(b_k,e_j)=h_k\delta_{kj},\qquad k\in J_{\rm m},\ j\in J,\quad h_k>0.
\end{equation}
Thus the two exponents pair equally with $e_j$ for $j\ne k$.
This equality will ensure that both terms of the exchange
commute with each unchanged coordinate up to the same scalar.

For an indeterminate $v$, the \emph{based quantum torus}
$\mathcal T_X$ is the free $\Z[v^{\pm1/2}]$-module with basis
$X(a)$, $a\in L$, and multiplication
\begin{equation}\label{quant:based}
 X(a)X(b)=v^{\lambda(a,b)/2}X(a+b).
\end{equation}
We call $X(a)$ the \emph{based monomial} of exponent $a$.
Bilinearity gives associativity. The unit is $X(0)$ and
$X(a)^{-1}=X(-a)$.
Skew-symmetry gives
\[
 X(a)X(b)=v^{\lambda(a,b)}X(b)X(a).
\]
This relation also applies to the frozen variables. Although
they stay fixed under mutation, they need not be central.

To express a based monomial in the generators $X_i=X(e_i)$,
we choose a total order on $J$. For $a=\sum_i a_i e_i$,
\[
 X(a)=v^{-\frac12\sum_{i<j}a_ia_j\lambda(e_i,e_j)}
       \prod_{i\in J}^{\longrightarrow}X_i^{a_i}.
\]
The scalar compensates for the chosen order. Each element of
the torus has a unique finite Laurent expansion in the based
monomials. The same multiplication law applies to a rational
skew form with common denominator $d$ if we use the integral
form $d\lambda$ and the parameter $v^{1/d}$.

All charts are compared in the division ring of fractions of
the initial torus \cite[\S4.1]{BZ}. A \emph{quantum seed}
$\Sigma=(X,\widetilde B)$ consists of a based quantum torus
$\mathcal T_X$ in this ring and an exchange matrix compatible
with its skew form. We require $\mathcal T_X$ to generate the
ambient division ring under arithmetic operations and inversion
of nonzero elements. We also write $\mathcal T_\Sigma$ for
$\mathcal T_X$.

\medskip
\noindent\textbf{Mutation of a seed.}
For each mutable direction $k\in J_{\rm m}$, we decompose the
exchange column as $b_k=b_k^+-b_k^-$, where
$b_k^\pm=\sum_{i\in J}[\pm b_{ik}]_+e_i$. Both sums include the
frozen rows. Mutation $\mu_k$ keeps $X'_j=X_j$ for $j\ne k$ and
replaces $X_k$ by
\begin{equation}\label{quant:mutation}
 X'_k=X(-e_k+b_k^+)+X(-e_k+b_k^-).
\end{equation}
The two exponents differ by $b_k$. By \eqref{quant:compat},
commuting $X_j$ past either summand gives the same factor for
$j\ne k$. Multiplying on the left by $X_k$ gives the two
exchange monomials with scalar factors prescribed by
\eqref{quant:based}. At $v^{1/2}=1$
both scalars become one and we
recover the commutative exchange.

To perform the next mutation we need the new exchange columns
and commutation form. The entries of $\widetilde B'$ are
\begin{equation*}
 b'_{ij}=
 \begin{cases}
  -b_{ij}, & i=k\ \text{or}\ j=k,\\
  b_{ij}+[b_{ik}]_+[b_{kj}]_+-[-b_{ik}]_+[-b_{kj}]_+,
      &\text{otherwise}.
 \end{cases}
 \tag{\theequation a}\label{quant:exchange-matrix}
\end{equation*}
Here $i$ ranges over $J$ and $j$ over $J_{\rm m}$. A frozen
coordinate stays fixed, but its row can change. For the commutation
form we may use the exponent of either summand of
\eqref{quant:mutation}, since the two pair equally with the
unchanged generators. Using the second gives
\begin{equation*}
 \lambda'=E^{\mathsf T}\lambda E,\qquad
 Ee_k=-e_k+b_k^-,\qquad Ee_j=e_j\quad(j\ne k).
 \tag{\theequation b}\label{quant:exchange-form}
\end{equation*}
The new generators determine a based quantum torus with this
form. It is compatible with $\widetilde B'$, and mutating the
new seed $\mu_k\Sigma=(X',\widetilde B')$ again at $k$ recovers
$\Sigma$ \cite[Propositions~3.4, 4.7, 4.9 and~4.10]{BZ}.

\medskip
\noindent\textbf{Two successive mutations.}
In this example the seed has two mutable variables $X_1,X_2$
and no frozen variables. In the basis $e_1,e_2$ the exchange
matrix and the compatible skew form are
\[
 B=\begin{pmatrix}0&-1\\2&0\end{pmatrix},\qquad
 \lambda=\begin{pmatrix}0&-1\\1&0\end{pmatrix}.
\]
Then $B^{\mathsf T}\lambda=\operatorname{diag}(2,1)$.
Since $b_1=2e_2$, mutation at the first vertex gives
\[
 X'_1=X(-e_1+2e_2)+X(-e_1),\qquad X_1X'_1=1+v^{-1}X_2^2.
\]
The power $-1$ of $v$ is $\lambda(e_1,2e_2)/2$. Here $E$ negates
$e_1$ and fixes $e_2$. Hence
\[
 B'=\begin{pmatrix}0&1\\-2&0\end{pmatrix},\qquad
 \lambda'=\begin{pmatrix}0&1\\-1&0\end{pmatrix}.
\]
We now mutate at the second vertex. Its new column is $b'_2=e_1$,
so the two terms are based monomials in the chart $(X'_1,X_2)$.
We obtain
\[
 X''_2=X'(e_1-e_2)+X'(-e_2),\qquad
 X_2X''_2=1+v^{-1/2}X'_1.
\]
The exponent $-1/2$ comes from $\lambda'(e_2,e_1)/2$. Thus the
second exchange uses both the new variable and the new commutation
form.

\medskip
\noindent\textbf{Cluster algebras and Laurent expansions.}
Two seeds are \emph{mutation-equivalent} if a finite sequence
of mutations takes one to the other. The mutable variables of
a seed form its \emph{cluster}. For a given initial seed $\Sigma_0$,
a \emph{cluster variable} is a member of the cluster of any seed
mutation-equivalent to $\Sigma_0$, including $\Sigma_0$ itself.

The \emph{quantum cluster algebra}
$\mathcal A$ is the subalgebra of the common division ring generated
over $\Z[v^{\pm1/2}]$ by the cluster variables, the frozen variables
and the inverses of the frozen variables. We also ask which elements
of the division ring have a finite Laurent expansion in every chart.
They form the \emph{upper quantum cluster algebra}
\[
 \mathcal U=\bigcap_{\Sigma\sim\Sigma_0}\mathcal T_\Sigma,
\]
where $\sim$ denotes mutation equivalence. All coordinates, mutable
and frozen, are invertible in the torus of their own chart.
This intersection is the quantum analogue of the upper cluster
algebra of \cite{BFZupper}.

The intersection of the initial Laurent torus with the tori
obtained by a single mutation is called the \emph{upper bound}
of the seed. For a finite quantum seed the following theorem
identifies this finite intersection with \(\mathcal U\).

\begin{theorem}[The upper quantum cluster algebra from single mutations]
\label{loc:quantum-upper-bound}
For a finite quantum seed $\Sigma=(X,\widetilde B)$ with an
integral compatible skew form and indeterminate parameter $v$,
the upper quantum cluster algebra with the frozen variables
inverted satisfies
\[
 \mathcal U=\mathcal T_\Sigma\cap
      \bigcap_{k\in J_{\rm m}}\mathcal T_{\mu_k\Sigma}.
\]
The right-hand side is unchanged under mutation. Every cluster
variable is Laurent in every seed.
\end{theorem}

This is \cite[Theorem~5.1 and Corollary~5.2]{BZ} with the
multiplication law \eqref{quant:based}. The last assertion is the
\emph{quantum Laurent phenomenon}. In particular,
$\mathcal A\subseteq\mathcal U$. For instance, substituting the
first exchange of our example into the second gives the Laurent
expansion in the initial chart,
\[
 X''_2=X_2^{-1}
    +v^{-1/2}X_2^{-1}X_1^{-1}(1+v^{-1}X_2^2).
\]

\medskip
\noindent\textbf{Finite calculations on an infinite lattice.}
Theorem~\ref{loc:quantum-upper-bound} concerns a finite seed,
whereas the minors of a discrete universal $q$-Wronskian occur
at infinitely many sites. We use finitely supported exponents and assume
that each exchange column has finite support. The upper quantum
cluster algebra is again the intersection over charts reached by
finite mutation sequences.

For a finite mutation sequence, $K$ denotes the set of vertices
mutated in the sequence. We retain $K$, every row with a nonzero entry in an initial
column indexed by $K$, and the coordinates occurring in the
Laurent expressions under consideration. We freeze the retained
vertices outside $K$. The columns at $K$ are complete, so the
restriction of the skew form still satisfies \eqref{quant:compat}.
If row $i$ is omitted then $b_{ij}=0$ for every $j\in K$.
At any step $k\in K$ the correction terms in
\eqref{quant:exchange-matrix} vanish on this row because
$b_{ik}=0$. Thus the row stays zero on $K$ throughout the
sequence. Both the successive exchanges and their commutation
factors can therefore be computed in the finite seed.

This reduction applies to any prescribed finite sequence. To
test membership in the intersection over all charts, we will
also need to compare Laurent expansions in the retained
variables with those on the full lattice.

For the principal minors we first determine the commutation
form from the classical Poisson bracket. We then describe the
exchange columns in the same spectral labels.

\subsection{Fourier kernels for principal minors and Miura ratios}
\label{sec:minor-kernels}

In this subsection we compute the commutation form for the
quantum minors and their Miura ratios. We first label the
two endpoints of each ratio and recall the geometric bracket of
the minors. Taking a difference in each argument gives the bracket
of the ratios. We then express the bracket at all separations
in terms of a rational matrix and use it to compute the
commutation exponents.

\medskip
\noindent\textbf{Sites and spectral labels.}
To compare the bracket of two minors with that of two ratios,
we label both kinds of coordinates on the same integer lattice.
The ratio at site \(m\) uses the minors at \(m\) and \(m+\ell_i\).
We give it an integer label midway between the labels of these
two minors. The convention is that advancing one site decreases
the spectral label by two. With an origin \(o_i\) for each
\(i\), the label of the ratio is therefore \(r=-2m+o_i\).

We write \(Q_{i,m}\) when the second index is a site and
\(\widehat Q_{i,s}\) when it is a spectral label. Thus
\[
 \widehat Q_{i,r+\ell_i}=Q_{i,m},\qquad
 \widehat Q_{i,r-\ell_i}=Q_{i,m+\ell_i},\qquad
 Y_{i,r}=\frac{Q_{i,m+\ell_i}}{Q_{i,m}}
        =\frac{\widehat Q_{i,r-\ell_i}}{\widehat Q_{i,r+\ell_i}}.
\]
We call \(Y_{i,r}\) the \emph{weight variable} at \(r\) and the
simple-root index \(i\) its \emph{color}. In the quantum torus
the ratio denotes the based monomial
\(X(e_{i,r-\ell_i}-e_{i,r+\ell_i})\), where \(e_{i,s}\)
is the exponent vector of \(\widehat Q_{i,s}\).

For ratios of different colors, the spectral labels also depend
on the relative origins of the two chains. The order of adjacent
simple roots fixes these origins
\cite[\S5 and \S17.1]{CW}. For neighbors \(i\prec j\) in the
chosen order we take
\[
 o_j-o_i=
 \begin{cases}
  \max(d_i,d_j)-d_i-d_j & \text{on the \(t=1\) branch},\\
  -1 & \text{on the \(q=1\) branch}
 \end{cases}
 .
\]
The Dynkin diagram is a tree, so choosing one origin determines
all the others. As \(m\) ranges over \(\mathbb Z\), the
\emph{allowed labels} of color \(i\) are therefore
\(r\equiv o_i\pmod 2\) for ratios and
\(s\equiv o_i+\ell_i\pmod 2\) for principal minors.

In rank one, for example, \(o_1=-1\) gives
\(\widehat Q_{1,-2m}=Q_{1,m}\). Numbering the vertices in order
of increasing spectral label gives \(n=-m\), so
\[
 \widehat Q_{1,2n}=Q_{1,-n},\qquad
 Y_{1,2n+1}=\frac{\widehat Q_{1,2n}}{\widehat Q_{1,2n+2}}
          =\frac{Q_{1,-n}}{Q_{1,-n-1}}.
\]
The smaller spectral label belongs to the numerator.

\medskip
\noindent\textbf{The weights of a chamber coordinate.}
The spectral label locates a minor on its chain. The geometric
bracket uses its position in the word of simple-root factors.
We relate these two descriptions and recall the two weights
attached to a position
\cite[\S7.1 and (20.2)]{CW}.

A cut in the word is a place between two consecutive letters.
Starting with \(h_m=\varsigma^m(g_m)\) at the beginning of block
\(m\), we pass one factor at a time from \(h_m\) to \(h_{m+1}\).
We write \(F_p\) for the group element at the cut just after
position \(p\). If the letter there has simple-root label
\(a_p=\varsigma^m(i)\) and parameter
\(\vartheta_p=\vartheta_{i,-m-1}\), the two neighboring
group elements satisfy
\[
 F_{p-1}=z_{a_p}(\vartheta_p)F_p.
\]

We denote the next occurrence of \(a_p\) by \(p^+\).
The principal minor with label \(a_p\) has value \(Q_{i,m}\)
just before \(p\), since the preceding factors of block \(m\)
fix \(v_{a_p}\). Just after \(p\) its value is
\[
 X_p=\Delta_{\omega_{a_p},\omega_{a_p}}(F_p^{-1}).
\]
All factors strictly between \(p\) and \(p^+\) fix \(v_{a_p}\),
so this value persists up to the cut just before \(p^+\).
The next occurrence lies in block \(m+\ell_i\). Hence
\(X_p=Q_{i,m+\ell_i}\), and the ratio across the letter at
\(p\) is \(Q_{i,m+\ell_i}/Q_{i,m}\). Thus \(X_p\) labels
the interval \((p,p^+)\) by its left endpoint, while the
site of the minor is the block of its right endpoint.

We call the coordinates attached to these intervals
\emph{chamber coordinates}. The letters used so far are called
positive, and their chamber coordinates form the \emph{principal
chart}. To include minors with different input and output weights,
we insert negative letters whose simple reflections, in order,
form a reduced expression for the longest Weyl group element.
The chamber coordinates for the resulting word form a \emph{full
chart}. At a negative letter \(F_{p-1}=F_p\), and the extremal
weight line used in the minor changes. If \(K_p\) is the ordered
product of the inverse lifts \(\dot s_{a_b}^{-1}\) for the
negative letters at positions \(b\le p\), then
\[
 X_p=\Delta_{\omega_{a_p},\omega_{a_p}}(K_p^{-1}F_p^{-1}).
\]
Here \(p^+\) is the next occurrence of \(a_p\) with either sign.

The input and output weights specify a matrix coefficient.
To compute its Poisson brackets we also need the two torus
weights determined by the position of the cut. We choose
a reference cut before all negative letters.
We write \(w_p^-\) for the product of the simple reflections
at the negative letters through \(p\), and \(w_p^+\) for the
product at the positive letters from the reference cut through
\(p\).
Both products follow the order of the word. For a cut to the
left of the reference cut we use the inverse positive product
between the two cuts. The two torus weights of \(X_p\) are
\[
 \lambda_p=-w_p^-\omega_{a_p},\qquad
 \mu_p=-w_p^+\omega_{a_p}.
\]
In the principal chart \(w_p^-=1\). To compute \(\mu_p\) for
\(Q_{i,m}\) we may stop the positive product just \emph{before}
\(p^+\), since the reflections strictly between \(p\) and
\(p^+\) fix \(\omega_{a_p}\). Thus even though the two labels of
the principal matrix coefficient are equal, its two torus weights
can differ.

For \(p<p'\), the geometric Poisson bracket of \(X_p\) and
\(X_{p'}\) is a constant multiple of their product. The formula in
Paper~I expresses the coefficient in terms of the torus weights.
\[
 \frac{\{X_p,X_{p'}\}}{X_pX_{p'}}=\Lambda^{\rm I}_{pp'}=
 \tfrac12\big((\mu_p,\mu_{p'})-(\lambda_p,\lambda_{p'})\big).
\]
We extend \(\Lambda^{\rm I}\) by skew symmetry. The pairing is taken in the
weight space of the group containing the \(W_j\). On the \(t=1\)
branch its simple roots have squared length two. On the \(q=1\)
branch we use \((\alpha_i,\alpha_i)=2d_i\).

For example, in the principal chart of type \(A_1\) the first
weight is always \(-\omega\) and the
second alternates between \(\omega\) and \(-\omega\).
Since \((\omega,\omega)=1/2\), the coefficient for two successive
sites in increasing site order is \(-1/2\).

\medskip
\noindent\textbf{Taking the bracket of two ratios.}
For principal minors of fixed colors, the coefficient in the
chamber formula depends only on the difference of the spectral
labels. We write
\[
 j_{ij}(s-r)=
 \frac{\{\widehat Q_{i,r},\widehat Q_{j,s}\}}
      {\widehat Q_{i,r}\widehat Q_{j,s}}.
\]
For the bracket of a ratio \(Y_{i,r}\) with a minor
\(\widehat Q_{j,s}\), we use the two minor labels \(r-\ell_i\)
and \(r+\ell_i\) in the first argument. With \(a=s-r\), the
corresponding separations are \(a+\ell_i\) and \(a-\ell_i\).
The quotient rule therefore gives
\[
 \frac{\{Y_{i,r},\widehat Q_{j,s}\}}{Y_{i,r}\widehat Q_{j,s}}
   =j_{ij}(a+\ell_i)-j_{ij}(a-\ell_i).
\]
For two ratios we take the corresponding difference in the
second argument. The label \(s\) enters \(a=s-r\) with the
opposite sign to \(r\), so we obtain
\[
\begin{aligned}
 \frac{\{Y_{i,r},Y_{j,s}\}}{Y_{i,r}Y_{j,s}}
 &=j_{ij}(a+\ell_i-\ell_j)-j_{ij}(a-\ell_i-\ell_j)\\
 &\quad-j_{ij}(a+\ell_i+\ell_j)+j_{ij}(a-\ell_i+\ell_j).
\end{aligned}
\]

To keep track of these shifts we encode the coefficients
\(j_{ij}(a)\) in a rational matrix \(J(x)\), the \emph{Fourier
kernel} for the minors. We denote its Laurent expansions at zero
and infinity by \(\iota_0 J\) and \(\iota_\infty J\), respectively.
With the normalization of Paper~I, the coefficient of the
geometric bracket at any allowed separation \(a\) is recovered as
\[
 j_{ij}(a)=[x^a]\tfrac12\bigl(\iota_0 J_{ij}+\iota_\infty J_{ij}\bigr).
\]

In either expansion multiplication by \(x^{-b}\) brings the
coefficient at \(a+b\) to \(a\). With
\(E=\operatorname{diag}(x^{\ell_i}-x^{-\ell_i})\), the first
difference therefore multiplies \(J\) on the left by \(-E\)
and the second on the right by \(E\). The Fourier kernel for
the ratios is thus \(H=-EJE\).

\medskip
\noindent\textbf{Rational kernels on the two branches.}
To compute the kernels explicitly we use the Cartan matrix
of each branch.
We use \(+\) for the \(t=1\) branch and \(-\) for the \(q=1\)
branch. With \(D_0=\operatorname{diag}(d_i)\), the deformed
Cartan matrices are
\begin{align}
 C^+(x)_{ii}&=x^{d_i}+x^{-d_i},&
 C^+(x)_{ij}&=[c_{ij}]_x\quad(i\ne j),\notag\\
 C^-(x)&=C+(x+x^{-1}-2)I,&
 [m]_x&=(x^m-x^{-m})/(x-x^{-1}).\label{quant:cartanaxes}
\end{align}
On the first branch the step in a ratio depends on the root
length. On the second branch the step is one and the root
length enters the pairing. Accordingly we use
\[
 \begin{array}{ll}
 E_+=\operatorname{diag}(x^{d_i}-x^{-d_i}), & L_+=E_+,\\
 E_-=(x-x^{-1})I, & L_-=D_0E_- .
 \end{array}
\]
The rational matrices for the ratios and the minors are
\[
 H_\pm=L_\pm(C^\pm)^{-1},\qquad
 J_\pm=-E_\pm^{-1}H_\pm E_\pm^{-1}.
\]
On either branch \((C^\pm)^T L_\pm=L_\pm C^\pm\).
For \(C^-\) this follows from \(C^TD_0=D_0C\). For \(C^+\)
only multiple edges require a calculation. In finite type,
if \(c_{ji}=-m<-1\), then \(c_{ij}=-1\) and our normalization
gives \(d_j=1\), \(d_i=m\). The equality on this edge is
\((x-x^{-1})[m]_x=x^m-x^{-m}\).
Thus \(H_\pm\) and \(J_\pm\) are symmetric. Inverting \(x\)
negates both kernels.

Using the same coefficient convention for the ratios and
suppressing the branch index, we set
\begin{equation}\label{quant:half}
 \Omega_{ij}(a)=[x^a]\tfrac12(\iota_0 H_{ij}+\iota_\infty H_{ij}).
\end{equation}
The two symmetries give \(\Omega_{ij}(a)=-\Omega_{ji}(-a)\).
The following proposition identifies the coefficients obtained
in this way with the geometric brackets.

\Needspace{10\baselineskip}
\begin{proposition}[Chamber bracket for universal $q$-Wronskians]
\label{loc:chamber-bracket}
On either branch the chamber coordinates satisfy
\[
 \{X_p,X_{p'}\}=\Lambda^{\rm I}_{pp'}X_pX_{p'}.
\]
For principal minors with allowed labels \((i,r)\) and \((j,s)\),
\[
 \{\widehat Q_{i,r},\widehat Q_{j,s}\}
   =j_{ij}(s-r)\widehat Q_{i,r}\widehat Q_{j,s},
\]
where \(j_{ij}(s-r)\) is the coefficient of \(x^{s-r}\) in
\(\tfrac12(\iota_0 J_{ij}+\iota_\infty J_{ij})\).
For any two Miura ratios \(Y_{i,r},Y_{j,s}\) on this chart,
\[
 \{Y_{i,r},Y_{j,s}\}=\Omega_{ij}(s-r)Y_{i,r}Y_{j,s}.
\]
\end{proposition}

The chamber formula and its restriction to principal minors
are the geometric input from
\cite[(20.3) and Theorem~20.9]{CW}. For the ratios, multiplication
by the Laurent polynomial entries of \(E\) commutes with both
expansions. The two differences computed above therefore give
the half-sum for \(-EJE=H\), as in \cite[(19.4)]{CW}.

\medskip
\noindent\textbf{From the Poisson bracket to commutation exponents.}
Proposition~\ref{loc:chamber-bracket} gives the skew form
needed in \eqref{quant:based} up to a change of normalization.
We take \(v=t^{-1}\) on the \(t=1\) branch and \(v=q\) on the
\(q=1\) branch. In the parameter \(v\) our exchange matrix and
commutation form are \(-B^{\rm I}\) and \(-2\Lambda^{\rm I}\),
where \(B^{\rm I}\) is the exchange matrix of the same chart
in Paper~I. The formulas in \cite[(7.3) and (12.3)]{CW} give
the entries of \(B^Q\), including those for words with negative
letters. Paper~I takes \(B^{\rm I}=-B^Q\), so our matrix in
the parameter \(v\) is \(B^Q\). Negating the exchange column
interchanges the two summands of \eqref{quant:mutation}.
In \eqref{quant:compat}
the compatibility diagonal is \(2I\) for the seed of the
simply laced group and \(2D_0\) for the untwisted seed of the
given root datum.

Writing \(e^Y_{i,r}\) for the exponent vector of \(Y_{i,r}\),
we obtain the integral commutation form
\[
 \Omega(e^Y_{i,r},e^Y_{j,s})
   =-2\Omega_{ij}(s-r)=2\Omega_{ij}(r-s).
\]
Thus \(\Omega_{ij}(s-r)\) is the coefficient in the Poisson
bracket of the two ratios, whereas
\(\Omega(e^Y_{i,r},e^Y_{j,s})\) is the exponent of \(v\) in
their commutation relation.
Indeed, for \(v=e^u\) the commutator of two torus monomials
divided by \(-2u\) specializes at \(u=0\) to their geometric
Poisson bracket.

We call the based quantum torus of the weight variables
\(Y_{i,r}\), with commutation form \(\Omega\), the
\emph{weight torus}.
\medskip
\noindent\textbf{Example in type \(\boldsymbol{A_1}\).}
Here \(C^\pm=x+x^{-1}\) and on either branch
\[
 J(x)=\frac{x^2}{1-x^4},\qquad H(x)=\frac{x^2-1}{x^2+1}.
\]
Increasing the site by one decreases the label by two.
At separation \(-2\) the half-sum for \(J\) gives \(-1/2\),
in agreement with the chamber weights. Multiplication by \(-2\)
gives the commutation exponent \(1\) in \(v\) for successive
minors in site order. In order of increasing spectral label the
exponent is \(-1\).

For the ratios we use \(H\). Its expansion
at zero is \(-1+2x^2-2x^4+\cdots\), and the expansion at infinity
is its negative with \(x\) replaced by \(x^{-1}\). Hence
\(\Omega_{11}(0)=0\) and \(\Omega_{11}(2m)=(-1)^{m-1}\) for \(m>0\).
For the pair of ratios in the order \(r,r+2\), the geometric
coefficient is \(1\) and the commutation exponent is \(-2\).
On the $t=1$ branch the principal-minor parameter $\nu$ satisfies
$v=\nu^{-2}=t^{-1}$. Thus for the same ordered pair a Poisson
bracket coefficient $\gamma$ gives commutation exponent
$-2\gamma$ in $v$ and $4\gamma$ in $\nu$. In order of increasing spectral
label the commutation factor is $v^{-1}=\nu^2$ for successive
minors and $v^{-2}=\nu^4$ for successive ratios.

The Laurent coefficients of \(H_\pm\) determine the bracket
on the lattice. In Section~\ref{sec:currents}, values of the
same rational functions will determine the first-order
commutators of the modes used to realize the weight variables.

\subsection{Folding the weight pairing on the \texorpdfstring{$q=1$}{q=1} branch}
In this subsection we derive \(H_-=(x-x^{-1})D_0(C^-)^{-1}\)
by folding the simply laced pairing. This explains how the
root lengths enter the bracket even though the step along every
chain is one.

In nonsimply laced type the \(q=1\) branch uses \(G\) realized
as the identity component of the fixed subgroup of a simply
laced group. The following table compares the ambient diagrams
for this construction and for the orbit sums on the \(t=1\)
branch.
\[
\begin{array}{c|cccc}
 \text{Type of }\mathfrak g & B_n & C_n & F_4 & G_2\\ \hline
 t=1\ \text{(orbit sums)} & A_{2n-1} & D_{n+1} & E_6 & D_4\\
 q=1\ \text{(fixed subgroup)} & D_{n+1} & A_{2n-1} & E_6 & D_4
\end{array}
\]
On the \(q=1\) branch the ambient diagram automorphism has
order \(d\), and no two vertices in the same orbit are adjacent.
It acts trivially on \(G\), so every simple-root label of \(G\)
occurs in every block and \(\ell_i=1\). The ambient orbits can
nevertheless have several elements. In simply laced type the
automorphism is the identity and \(d=1\).

For the simply laced Dynkin diagram, $\widetilde C(x)$ has diagonal
entries $x+x^{-1}$ and off-diagonal entries $-1$ at adjacent
vertices and $0$ otherwise. The corresponding Fourier kernel is
$\widetilde H(x)=(x-x^{-1})\widetilde C(x)^{-1}$.
For the orbit $O_i$ corresponding to color $i$ under this
ambient automorphism, we set $P_{ai}=\mathbf1_{a\in O_i}$.
Then $S=P^TP$ is the diagonal matrix of orbit sizes. For the
fixed subgroup the symmetrizer is $d_i=d/|O_i|$, so $D_0=dS^{-1}$.

This orbit size need not agree with the size $d_i$ of the orbit
whose roots we summed on the $t=1$ branch. For example, the short
node of $B_n$ comes here from the two spinor nodes of $D_{n+1}$.
On the $t=1$ branch it comes from the singleton orbit in $A_{2n-1}$.

On the fixed torus, all the variables in a given orbit are
equal. Differentiating with respect to their common logarithmic
coordinate therefore sums the logarithmic derivatives in that
orbit. At a fixed point the logarithmic derivatives of an
invariant Laurent polynomial are equal within each orbit, so each
is $|O_i|^{-1}$ times the corresponding derivative of the
restriction. Applying this calculation to both arguments
gives the matrix $S^{-1}P^T\widetilde H P S^{-1}$.
To match the normalization $(\alpha_i,\alpha_i)=2d_i$ we
multiply the bracket by $d$, since $d/|O_i|=d_i$. The resulting
kernel is
\[
 dS^{-1}P^T\widetilde H P S^{-1}.
\]
Counting edges between orbits gives the incidence identities
$\widetilde C P=P(C^-)^T$ and $(C^-)^TS^{-1}=S^{-1}C^-$.
The first gives $\widetilde C^{-1}P=P((C^-)^T)^{-1}$. Substituting
in the restricted matrix and using the second identity gives
$d(x-x^{-1})S^{-1}(C^-)^{-1}=H_-$, as claimed.

The derivative calculation shows that the bracket of invariant
functions on the fixed torus depends only on their restrictions.
Restriction is surjective, since averaging a variable and its
inverse separately over their orbit gives invariant lifts of
the corresponding coordinate and its inverse.
Identifying orbit variables throughout the ambient algebra would
require the ideal of the fixed torus to be Poisson. The brackets of
differences of orbit variables need not vanish there.

\subsection{Commutative specializations and the two division rings}
Folding explains how the root lengths enter the classical
bracket. Even in simply laced type, where \(H_+=H_-\), the
two quantum tori use different parameters. In this subsection
we ask whether their multiplications can be realized in a single
algebra with a commutative specialization.

The parameters are \(t^{-1}\) and \(q\). At \(t=1\) the first torus becomes
commutative while the second retains its powers of \(q\).
At \(q=1\) the roles are reversed.

An embedding may send a generator to an element with a zero or
a pole at specialization. The following lemma shows that such
zeros and poles do not affect the specialization of a scalar
commutation factor.

\begin{lemma}\label{quant:specialscalar}
We assume that $R$ is a discrete valuation ring with uniformizer $\pi$ and
fraction field $K$, and that $A$ is a torsion-free $R$-algebra with
$\bigcap_{n\ge0}\pi^n A=0$ and commutative domain $A/\pi A$. Then every
relation $xy=c\,yx$ with $x,y\ne0$ in $K\otimes_R A$ and $c\in R^\times$
satisfies $\bar c=1$.
\end{lemma}
\begin{proof}
Multiplying $x$ and $y$ separately by central powers of $\pi$ leaves
the commutation factor unchanged. We can first clear denominators
and then divide each element by the largest power of $\pi$ dividing
it in $A$. Such a largest power exists by separatedness, and
torsion freeness identifies $A$ with its image in the localization.
Both reductions are now nonzero. Their commutation relation in
the commutative domain $A/\pi A$ gives
$(1-\bar c)\bar y\bar x=0$, so $\bar c=1$.
\end{proof}

A single mutable direction \(k\) now suffices. By
\eqref{quant:compat}, the commutation factor of \(X(b_k)\) with
\(X(e_k)\) is \(v^{h_k}\). The two choices of \(v\) give different
specializations of this factor. We also compare the division
algebras, where no choice of specialization is needed.

We denote by $F$ the finite extension of $\C(q,t)$ obtained by
adjoining the fractional powers of the parameters in the two
quantum torus multiplication laws. For either divisor $D=\{t=1\}$
or $D=\{q=1\}$, we choose a prolongation $\operatorname{ord}_D$
to $F$ of the valuation at the generic point of $D$. We write
\[
 R_D=\{f\in F:\operatorname{ord}_D(f)\ge0\}
\]
for the associated discrete valuation ring and $\pi_D$ for a
uniformizer.

\begin{theorem}\label{quant:nogo}
We assume that each of the two seed tori has at least one
mutable direction.
\begin{enumerate}
\item \textup{\textbf{Commutative specialization.}}
Here $A$ is a torsion-free $R_D$-algebra satisfying
\[
 \bigcap_{n\ge0}\pi_D^nA=0,\qquad
 A/\pi_DA\ \text{is a commutative domain}.
\]
At the generic point of $t=1$, the seed torus of the $q=1$
branch admits no $F$-algebra embedding into $F\otimes_{R_D}A$
preserving its prescribed product. At the generic point of $q=1$
the same holds for the seed torus of the $t=1$ branch. In
particular, the two tori cannot both embed in such an algebra.
\item \textup{\textbf{Division algebras.}}
After extension of scalars to $F$, the division rings of fractions
of the two quantum tori are not isomorphic as $F$-algebras.
\end{enumerate}
\end{theorem}
\begin{proof}
For part~(1) we choose a mutable direction $k$ in the seed for the
$q=1$ branch. The commutation factor of $X(b_k)$ with $X(e_k)$
is $q^{h_k}$. At the generic point of $t=1$, the parameter $q$
remains indeterminate. Since $h_k>0$, this scalar contradicts
Lemma~\ref{quant:specialscalar}. At the generic point of $q=1$,
a mutable direction of the $t=1$ branch gives the same
contradiction with $t^{-h_k}$.

For part~(2), a translation-invariant total order on the
lattice of finitely supported exponents selects a leading monomial,
including its scalar coefficient, in each nonzero Laurent sum.
Only the two leading terms can attain the largest exponent in a
product. The leading-monomial map is therefore multiplicative
and extends to the division ring of fractions. On scalars this
map is the identity.
Consequently, if a product of multiplicative commutators is scalar,
it equals the product of the commutators of the corresponding
leading monomials. Conversely, every monomial commutator is scalar.
These commutators thus generate the intersection of the derived
group of the multiplicative group of the division ring with the
units of the base field.

By \eqref{quant:compat}, this invariant is a nontrivial subgroup of
the rational powers of $q$ on the $q=1$ branch and of the rational powers
of $t$ on the $t=1$ branch. Algebraic independence makes their intersection
trivial, so the two division rings are not isomorphic over the
scalar field. In an infinite chart every fraction expression uses
finitely many directions, and the same argument applies. This is
the scalar invariant of \cite{GY}.
\end{proof}

We therefore keep the two torus multiplications separate.
Each branch still uses both parameters. One determines the
multiplication, and powers of the other record spectral shifts.

\subsection{The two spectral index conventions}
\label{atlas:sec:depth}

In this subsection we explain which part of a spectral shift
is recorded by the label of a Miura variable. The root monomials
will illustrate what happens when distinct arguments give the
same label.

For the two specializations in Theorem~\ref{quant:nogo} we
use the respective completed coefficient rings
\[
 R_+=\mathbb C(q)[[t-1]],\qquad R_-=\mathbb C(t)[[q-1]].
\]
We expand each fractional power of $v$ in the multiplication law
with constant term one. In particular, $v^{1/2}$ specializes to
one on either branch.

\medskip
\noindent\textbf{Spectral arguments and labels.}
We write \(Y_i(z)\) for a weight variable of color \(i\) with
full spectral argument \(z\). To label a shift we specify a base
argument \(z_0\). For \(z=q^{b}t^{-c}z_0\), with \(b,c\in\mathbb Z\),
the \emph{spectral index} \(k\) is \(b\) on the \(t=1\) branch
and \(c\) on the \(q=1\) branch. The remaining argument \(a\)
is \(t^{-c}z_0\) in the first case and \(q^b z_0\) in the second.

The weight label is \(r=-k\). For a Miura ratio based at site
\(m\) this label is \(r=-2m+o_i\). The minor labels are
\(r-\ell_i\) in the numerator and \(r+\ell_i\) in the denominator.
For example, in rank one with \(o_1=-1\), site \(m=0\) gives
the weight label \(-1\), the minor labels \(-2,0\) and the
spectral index \(1\).
\[
\begin{array}{c|c|c|c|c|c}
 & \text{specialization} & \text{argument} & v & \ell_i & \nu_i\\ \hline
t=1\text{ branch} & t=1 & q^k a & t^{-1} & d_i & 1\\
q=1\text{ branch} & q=1 & t^{-k}a & q & 1 & d_i
\end{array}
\]
The last two columns describe the effect of multiplying the
argument by \(q_i t^{-1}\), where \(q_i=q^{d_i}\). The index
increases by the chain step \(\ell_i\), and the remaining
argument is multiplied by \(u_i=v^{\nu_i}\). Indeed,
\[
 q_i t^{-1}=
 \begin{cases}
 q^{\ell_i}u_i & \text{on the \(t=1\) branch},\\
 t^{-\ell_i}u_i & \text{on the \(q=1\) branch}.
 \end{cases}
\]
We distinguish the integer \(\nu_i\) from the principal-minor
parameter \(\nu\) on the \(t=1\) branch, where \(v=\nu^{-2}=t^{-1}\).

At spectral indices \(k,l\) the labels are \(r=-k,s=-l\),
so the commutation exponent \(2\Omega_{ij}(r-s)\) is
\(2\Omega_{ij}(l-k)\). A \emph{spectral translation}
\(z\mapsto q^b t^{-c}z\) subtracts \(b\) from each label on
the \(t=1\) branch and \(c\) on the \(q=1\) branch.

\medskip
\noindent\textbf{Allowed labels.}
We now interpret the congruences of
Section~\ref{sec:minor-kernels} in terms of the vertices
of a quiver. On the $t=1$ branch the \emph{spectral quiver}
is the quiver of principal minors. It has vertices
$(i,r)\in I\times\mathbb Z$ and arrows
$(i,r)\to(j,r+d_ic_{ij})$ for $c_{ij}\ne0$. We choose a connected
component of the underlying undirected graph and fix the common
additive constant in the origins $o_i$ so that $(i,o_i+d_i)$
belongs to this component for every $i$. The weight variable
$Y_{i,r}$ is allowed when both $(i,r-d_i)$ and $(i,r+d_i)$ belong
to the component. These vertices index the numerator and
denominator of \(Y_{i,r}\), respectively. On the \(q=1\)
branch we take \(\epsilon_i\in\{0,1\}\) congruent to \(o_i\)
modulo two. Adjacent colors then have opposite parities. The allowed weight labels form the \emph{parity component}
\[
 \{(i,r)\in I\times\mathbb Z:r\equiv\epsilon_i\pmod 2\}.
\]

\medskip
\noindent\textbf{Root monomials.}
In an initial exchange of principal minors on the \(t=1\)
branch, the difference of the two exponents is the exponent
of a monomial in the weight variables. To describe this
monomial on both branches we begin with the full spectral
arguments of its factors. We write \(j\sim i\) for adjacent colors, so
\(c_{ji}<0\). The \emph{simple-root monomial} of color \(i\)
at \(w\) has two factors of color \(i\) with exponent one
and arguments
$q_it^{-1}w$ and $q_i^{-1}tw$. For each neighboring color $j$
it has inverse factors of color $j$ at $q^\mu w$ for
\[
\mu\in\{-c_{ji}-1,-c_{ji}-3,\ldots,1+c_{ji}\}
\qquad(j\sim i).
\]
If \(w\) has spectral index \(k\) and remaining argument \(a\),
the two positive factors have indices \(k+\ell_i,k-\ell_i\)
and remaining arguments \(au_i,au_i^{-1}\), respectively. We
write \(\rho_i=u_i^2\) for the ratio of these remaining arguments.
Collecting the exponents at each color and spectral index gives
the exponent array \(\mathbf a_{i,k}\) of the root monomial.
Every entry of a neighboring color lies strictly between the two color-\(i\)
endpoints. Indeed, on the $t=1$ branch
the absolute displacement is at most \(-c_{ji}-1<d_i\). On the
$q=1$ branch all \(-c_{ji}\) entries of color \(j\) have
displacement zero.

For example, if \(c_{ji}=-2\), the two inverse factors of
color \(j\) have arguments \(q^{-1}w\) and \(qw\). Their
ratios to a third argument \(z\) are \(q^{-1}w/z\) and \(qw/z\).
On the \(t=1\) branch their indices are \(k-1,k+1\). On the
\(q=1\) branch both have index \(k\), although their full
arguments differ before specialization. Passing from indices
to labels, we obtain the neighboring factors
\[
 \begin{cases}
 Y_{j,-k+1}^{-1}Y_{j,-k-1}^{-1} & \text{on the \(t=1\) branch},\\
 Y_{j,-k}^{-2} & \text{on the \(q=1\) branch}.
 \end{cases}
\]
These labels and exponents determine the simple-root monomial
in the weight torus. We now describe its role in a mutation
of the principal minors. The full arguments will matter again
when we multiply currents.

\subsection{Chain rescalings and screening conditions}\label{sec:invariants}
Rescaling all principal minors on any one chain by the same
factor leaves the Miura ratios unchanged. Which Laurent
polynomials in the ratios remain Laurent after every finite
sequence of mutations of the principal minors? In this
subsection we show that on the \(t=1\) branch these are
precisely the Laurent polynomials satisfying all the screening
conditions.

\medskip
\noindent\textbf{The initial seed of principal minors.}
We work on the component of the spectral quiver chosen in
Section~\ref{atlas:sec:depth} for the \(t=1\) branch. Its
vertices \((i,r)\) index the principal minors \(\widehat Q_{i,r}\).
The arrows determine the exchange matrix \(B\), with \(B_{uv}=1\)
and \(B_{vu}=-1\) for an arrow \(u\to v\). Together with the
commutation form specified below, these coordinates and columns
define the initial quantum seed \(\Sigma_0\). The quiver comes
from the cluster structure on a Grothendieck ring of
representations of a quantum affine Borel subalgebra
\cite{HLBorel}.

The vertical arrows at color \(i\) have step \(2d_i\).
We write \(e_{i,r}\) for the exponent vector of
\(\widehat Q_{i,r}\). For an allowed weight label \(s=-2m+o_i\), the numerator
\(Q_{i,m+d_i}\) and denominator \(Q_{i,m}\) have spectral
labels \(s-d_i\) and \(s+d_i\), respectively. Thus the
exponent of the Miura ratio is
\[
 \Delta e^Y_{i,s}=e_{i,s-d_i}-e_{i,s+d_i}.
\]

The arrows also give a direct way to read off the kernel for
the minors. Recording an arrow of displacement \(a\) by \(x^a\)
and its reverse by \(-x^{-a}\) gives the matrix
\[
 \mathsf B(x)_{ij}=x^{d_ic_{ij}}-x^{-d_ic_{ij}}.
\]
By \eqref{quant:cartanaxes} and the multiple-edge calculation
in Section~\ref{sec:minor-kernels}, \(\mathsf B=E_+ C^+\). Hence
\(J_+=-\mathsf B^{-1}\) and \(H_+=E_+\mathsf B^{-1}E_+\).
The two factors of \(E_+\) reflect the two differences of
minor exponents in the pairing of ratios.

The integral skew form \(\Omega'\) on the exponents of the
principal minors was constructed in simply laced type in
\cite{BittmannO} and in all finite types in \cite{Paganelli}.
We derive its compatibility with \(B\) and its relation to the
form \(\Omega\) on the Miura ratios from the geometric bracket
of Section~\ref{sec:minor-kernels}
\cite[Proposition~4.3 and Theorem~6.2]{Paganelli}.
The identity \(J_+=-(C^+)^{-1}E_+^{-1}\) gives
\[
 \iota_0(J_+)_{ij}
 =\bigl(\iota_0\big[(C^+)^{-1}\big]_{ij}\bigr)
   \frac{x^{d_j}}{1-x^{2d_j}}.
\]
By \cite[Definition~2.9]{Paganelli}, the entry
\(\Omega'(e_{i,r},e_{j,s})\) is the coefficient of \(x^{r-s}\)
in this expansion minus that of \(x^{s-r}\).
Since \(J_+(x^{-1})=-J_+(x)\), the half-sum formula for
\(j_{ij}\) gives
\[
 \Omega'(e_{i,r},e_{j,s})=-2j_{ij}(s-r).
\]

The two differences of minor exponents in a ratio now give
\(\Omega=\Delta^{\mathsf T}\Omega'\Delta\). To check
compatibility, we use the finite Laurent support of \(\mathsf B\)
and the identity \(\mathsf B J_+=-I\) in each expansion. Thus
\[
 \begin{aligned}
 (B\Omega')_{(i,r),(j,s)}
 &=-[x^{s-r}]\bigl(\mathsf B(\iota_0J_++\iota_\infty J_+)\bigr)_{ij}\\
 &=2\delta_{ij}\delta_{rs}.
 \end{aligned}
\]
Since \(B^{\mathsf T}=-B\), the product in the convention
\eqref{quant:compat} is \(B^{\mathsf T}\Omega'=-2I\).
Over \(R_0=\Z[\nu^{\pm1}]\) we take
\[
 \lambda_Q=-2\Omega',\qquad \tau=\nu^{-2}.
\]
Then \(B^{\mathsf T}\lambda_Q=4I\), as required.

The identity \(\Omega=\Delta^{\mathsf T}\Omega'\Delta\)
now relates multiplication in the two tori.
For a finitely supported integer array $a=(a_{i,s})$ on the allowed weight labels, we write
$Y^a=\prod_{i,s}Y_{i,s}^{a_{i,s}}$ and denote the corresponding
based monomial in the weight torus by $[Y^a]$. By
\eqref{quant:based}, the Miura map
\[
 \Phi([Y^a])=X(\Delta a)
\]
respects the product $[Y^a][Y^b]=\tau^{\Omega(a,b)/2}[Y^{a+b}]$.
Indeed, the scalar on the principal-minor side is
$\nu^{\lambda_Q(\Delta a,\Delta b)/2}=\nu^{-\Omega(a,b)}$,
which equals $\tau^{\Omega(a,b)/2}$ in the chosen convention.

In the parameter \(v=\tau=\nu^{-2}\) of
Section~\ref{sec:minor-kernels} the same multiplication reads
\[
 \nu^{\lambda_Q(a,b)/2}=v^{\lambda_v(a,b)/2},
 \qquad \lambda_v=-\tfrac12\lambda_Q=\Omega'.
\]
For positive compatibility in \eqref{quant:compat} we take
$B_v=-B$, so $B_v^T\lambda_v=2I$. On this principal chart,
with the same ordering of spectral labels, $B_v$ is the
matrix $B^Q$ of Section~\ref{sec:minor-kernels}. Changing the
sign of the exchange matrix interchanges the two monomials
and preserves their sum. In this subsection we retain $B$
and $\lambda_Q$ for the seed in the parameter $\nu$.

\medskip
\noindent\textbf{Rescaling the chains.}
Each vertical chain \(C=\{i\}\times(r+2d_i\Z)\) in the chosen component
defines a grading on the initial torus. The torus \(H_{\rm ch}\)
of \emph{chain rescalings} multiplies all minors on a chain \(C\)
by the same invertible parameter \(z_C\), independently for each
chain. Thus
\[
 \deg_C X(a)=\sum_{u\in C}a_u,\qquad
 X(a)\longmapsto\left(\prod_C z_C^{\deg_C X(a)}\right)X(a).
\]
The invariants are the elements of degree zero on every chain.
In particular, the two minors in a Miura ratio lie on the same
chain, so their ratio is invariant.

For the seed \(\Sigma_0\) of principal minors we write
\[
 \mathcal U=\bigcap_{\Sigma\sim\Sigma_0}\mathcal T_\Sigma,
\]
where the intersection runs over finite mutation sequences as in
Section~\ref{sec:quantum-seeds}. The invariant subalgebra
$\mathcal U^{H_{\rm ch}}$ consists of the elements fixed by all
chain rescalings.

\medskip
\noindent\textbf{Mutations of one color.}
We first require a Laurent expansion after each single
mutation of color \(i\). In rank one the exchange expresses
\(T_m\) as a sum of two ratios. In higher rank the two
monomials in the mutation have the same degree on each chain.
After removing a common monomial in the neighboring minors
and a common scalar, we can express both terms in Miura ratios.
The difference of their exponents is the exponent vector of
the simple-root monomial.

In the spectral labels of Section~\ref{atlas:sec:depth}, a root
monomial centered at \(r\) has spectral index \(-r\).
For neighboring colors we set $\ell_{ij}=-d_ic_{ij}=-d_jc_{ji}>0$.
The classical root monomial is
\[
 A_{i,r}=Y_{i,r-d_i}Y_{i,r+d_i}
 \prod_{j:c_{ji}<0}\prod_{a=0}^{-c_{ji}-1}
 Y_{j,r-\ell_{ij}+d_j+2ad_j}^{-1}.
\]
Dividing \(Y_{i,r-d_i}\) by \(A_{i,r}\) cancels the first
color-\(i\) factor and leaves \(Y_{i,r+d_i}^{-1}\) times the
neighboring factors. The \emph{screening subalgebra} \(K_{i,\tau}\)
of the weight torus is generated by the variables of the other
colors and their inverses, together with the following sums,
one for each vertex \((i,r)\),
\begin{equation}\label{quant:irank}
 G_{i,r}=[Y_{i,r-d_i}]+[Y_{i,r-d_i}A_{i,r}^{-1}].
\end{equation}
Membership in $K_{i,\tau}$ is the screening condition for the
simple root $i$ \cite{FHOO}. Intersecting these subalgebras
over $i$ imposes all the screening conditions on the chosen
spectral component.
In Section~\ref{sec:currents} we relate these algebraic
conditions to screening operators.

In type $A_1$, for example, the product over neighboring colors
is empty. The generator is $[Y_{1,r-1}]+[Y_{1,r+1}^{-1}]$.
Its image under $\Phi$ is
\[
 X(e_{1,r-2}-e_{1,r})+X(e_{1,r+2}-e_{1,r}),
\]
precisely the coordinate obtained by mutation at $(1,r)$.

In type \(A_2\) the exchange at \((1,r)\) also involves the
minors of color \(2\). Here
\[
 A_{1,r}=Y_{1,r-1}Y_{1,r+1}Y_{2,r}^{-1}.
\]
The two terms of the mutation have neighboring factors
\(\widehat Q_{2,r+1}\) and \(\widehat Q_{2,r-1}\), respectively.
Multiplying on the left by \(\widehat Q_{2,r+1}^{-1}\) subtracts
\(e_{2,r+1}\) from both exponents. The contributions of color
\(2\) become \(0\) and \(e_{2,r-1}-e_{2,r+1}=\Delta e^Y_{2,r}\).
By compatibility, the multiplication introduces the same scalar
in both terms. Removing it gives the \emph{normalized exchange}
\[
 \Phi\bigl([Y_{1,r-1}]+[Y_{1,r+1}^{-1}Y_{2,r}]\bigr)
 =\Phi(G_{1,r}).
\]

We now compare \(\Phi(K_{i,\tau})\) with the invariant
elements that remain Laurent after each single mutation of
color \(i\). We write \(\mathcal T\) for the initial torus
and \(\mathcal T_u\) for the torus obtained by mutating
\(\Sigma_0\) at \(u\). We set
\[
 \mathcal U_i=\mathcal T\cap
       \bigcap_{\operatorname{color}(u)=i}\mathcal T_u.
\]
We prove one inclusion directly, establish the converse at
\(\nu=1\), and then lift the converse to \(R_0\).

\begin{lemma}\label{quant:onecolor-inclusion}
The invariant subalgebra of the initial torus is
$\mathcal T^{H_{\rm ch}}=\operatorname{im}\Phi$, and
$\Phi(K_{i,\tau})\subseteq\mathcal U_i^{H_{\rm ch}}$.
\end{lemma}
\begin{proof}
Invariance under $H_{\rm ch}$ means that the exponents sum to
zero on each chain. On a chain indexed by $\Z$, the partial sums
of a finitely supported sequence of total sum zero have finite
support as well. They are the unique coefficients expressing that
sequence in consecutive differences. Applying this observation to
every chain identifies $\operatorname{im}\Delta$ with the lattice
of invariant monomials and proves that $\Delta$ is injective.
The multiplication formula for $\Phi$ gives the torus identification.

For the exchange at $u=(i,r)$, the neighboring exponent sums are $p_\pm=\sum_{j:c_{ij}<0}e_{j,r\pm\ell_{ij}}$. The two mutation exponents are
\[
 a_+=-e_u+e_{i,r-2d_i}+p_+,\qquad
 a_-=-e_u+e_{i,r+2d_i}+p_-.
\]
The two exponents have the same chain degrees, since
$r+\ell_{ij}$ and $r-\ell_{ij}$ belong to the same $j$-chain.
Thus the new coordinate is homogeneous for each chain grading.
This homogeneity persists under mutation. Indeed, for a row
$g$ of chain degrees we have $gB=0$. At a mutation in
direction $k$ the new degree row is $g'=gE$, with $E$ as in
\eqref{quant:exchange-form}. By \eqref{quant:exchange-matrix},
$B'=EBF$, where $F$ is the identity with row $k$ replaced by
$-e_k^{\mathsf T}+([b_{kj}]_+)_j$. Since $E^2=I$, we obtain
$g'B'=gBF=0$.

For the exchange at $u$, compatibility implies that $-p_+$
pairs trivially with $a_+-a_-=b_u$.
Multiplying the mutation by $X(-p_+)$ therefore introduces the
same scalar in both terms. After removing that scalar, the first
exponent is $e_{i,r-2d_i}-e_u$. In the second exponent the
neighboring contribution is $p_--p_+$. For each $j$, the
successive differences at $r-\ell_{ij}+d_j+2ad_j$ telescope to
$e_{j,r-\ell_{ij}}-e_{j,r+\ell_{ij}}$. This identifies the sum
with $\Phi(G_{i,r})$, including at double and triple edges.

In its own mutated chart the normalized exchange is a Laurent
monomial up to a scalar. In a one-step chart at another vertex of
color $i$, the variable being replaced occurs only to nonnegative
powers in the numerator. The denominator involves only $X(e_u)=\widehat Q_{i,r}$ and
variables of other colors, all still present in that chart.
Substitution thus preserves Laurentness. The other-color
$Y$-monomials are Laurent in every such chart as well, proving
$\Phi(K_{i,\tau})\subseteq \mathcal U_i^{H_{\rm ch}}$.

\end{proof}

For the reverse inclusion we first work in the commutative
tori. We call a Miura monomial \emph{$i$-dominant} if all
its exponents of color $i$ are nonnegative. Solving the
exchange relations along the $i$-chains gives the following
description.

\begin{lemma}\label{quant:ordinary-chain}
We specialize the initial torus and all one-step tori of color
$i$ at $\nu=1$ before taking their intersection. The invariant
subalgebra of this intersection is
the polynomial algebra in the normalized $i$-exchanges over
the Laurent algebra of the Miura variables of the other colors.
Every nonzero element has an $i$-dominant monomial in its
expansion in the Miura variables.
\end{lemma}
\begin{proof}
We write \(A\) for the Laurent polynomial ring in the
principal minors of colors \(j\ne i\) over \(\Z\).
On a fixed \(i\)-chain we use the notation
$r_n=r_0+2d_i n$ and $Q_n=\widehat Q_{i,r_n}$. The image of
$G_{i,r_n}$ under $\Phi$ at $\nu=1$ will be denoted by $T_n$. By
\eqref{quant:irank} the normalized exchange is
\[
 Q_nT_n=Q_{n-1}+\gamma_n Q_{n+1},\qquad \gamma_n\in A^\times,
\]
where $\gamma_n$ is the image under $\Phi$ of the product of the
neighboring factors in $A_{i,r_n}^{-1}$.
On a finite interval containing $0,1$, the exchange relation expresses
the $Q_n$ successively in both directions as polynomials over $A$
in $Q_0,Q_1$ and the internal $T_j$. Conversely, each internal
$T_j$ is rational in the $Q_n$. These two lists have the same
cardinality and generate the same rational function field over
$\operatorname{Frac}(A)$. Since the original $Q_n$ are independent,
so are the new coordinates. Passing to the union of the finite
intervals gives the polynomial ring
$L=A[Q_0,Q_1,T_n:n\in\mathbb Z]$.

Successive pairs $(Q_n,Q_{n+1})$ form bases of the same free module
of rank two over $A[T_j]$, since the transition matrix has unit
determinant $\gamma_n^{-1}$. Each $Q_n$ is therefore a prime in $L$. For
$m>n$, the expansion of $Q_m$ in the basis $(Q_n,Q_{n+1})$ is unique.  The coefficient
of $Q_{n+1}$ has leading term
$\prod_{j=n+1}^{m-1}\gamma_j^{-1}T_j$ in total $T$-degree, with the
empty product equal to one. This follows by induction from
$Q_{m+1}=\gamma_m^{-1}(T_mQ_m-Q_{m-1})$. Hence $Q_m$ and $Q_n$ are
nonassociate. No $Q_n$ divides a $T_m$, since the latter is a
nonzero element of the coefficient ring in this same polynomial
basis.

An element of the initial Laurent torus belongs to the localization
of $L$ obtained by inverting all $Q_n$. If it also belongs to the
one-step chart at $k$, we can express it in a localization of $L$
inverting only $T_k$ and the $Q_n$ with $n\ne k$. None of these
elements is divisible by $Q_k$, so the element has no pole at that
prime. Varying $k$ eliminates every possible denominator. Conversely,
the generators of $L$ are Laurent in each of these charts.

For several chains, the same argument uses two independent initial
coordinates per chain. Rescaling gives those two variables degree
one on their chain and fixes the normalized exchanges. The invariant
ring is therefore the polynomial ring in the $T_n$ over the
invariant Laurent ring in the other colors.

In a nonzero polynomial in the $T_n$, we consider the terms of
maximal total $T$-degree. Choosing the first summand of
\eqref{quant:irank} in every factor gives an $i$-dominant
monomial. Distinct products of the $T_n$ give distinct
color-$i$ monomials this way, since the first summands have
different labels. Each choice of a second summand lowers the
total exponent of color $i$ by two. Thus no other term can
cancel these $i$-dominant monomials.
\end{proof}

We now pass from \(\nu=1\) to \(\mathbb Z[\nu^{\pm1}]\).
Generation after specialization alone would not justify this
step. For example, over a field \(k\) the polynomial \(x+h x^2\)
reduces to \(x\) modulo \(h\), and successive substitution
recovers \(x\) in the \(h\)-adic completion. Yet every nonconstant
polynomial in \(x+h x^2\) over \(k(h)\) has even degree in \(x\),
so \(x\notin k[h,x+h x^2]\).

Instead, we match the \(i\)-dominant terms by elements of
\(K_{i,\tau}\). Lemma~\ref{quant:ordinary-chain} then forces
the remainder to vanish at \(\nu=1\). The key point is that
division by \(\nu-1\) preserves the Laurent condition in every
chart under consideration, so the argument can be repeated.

\begin{lemma}\label{quant:integral-chain}
Over \(R_0=\mathbb Z[\nu^{\pm1}]\), the invariant intersection
for mutations of color \(i\) is precisely the image of the
rank-one screening subalgebra,
\(\mathcal U_i^{H_{\rm ch}}=\Phi(K_{i,\tau})\).
\end{lemma}
\begin{proof}
For each $i$-dominant monomial $m$ we construct a finite
$F_i(m)\in K_{i,\tau}$ whose only $i$-dominant term is $[m]$,
with coefficient one. In a fixed ordering of the factors of $m$,
we replace each color-$i$ variable by the corresponding generator
\eqref{quant:irank} and retain the other colors. Multiplying by
a scalar unit normalizes the highest coefficient to one. Choosing
a lower summand in any factor decreases the total color-$i$
exponent by two. Thus all other $i$-dominant terms have strictly
smaller nonnegative total exponent. Subtracting the corresponding
multiples of the previously constructed lifts completes the induction.

For $f\in \mathcal U_i^{H_{\rm ch}}$, subtraction of the images under $\Phi$
of these lifts with the dominant coefficients of $f$ leaves a
remainder $g$ without $i$-dominant terms. Its specialization at
$\nu=1$ vanishes by Lemma~\ref{quant:ordinary-chain}.

We claim that $g$ is divisible by $\nu-1$ simultaneously in all
the one-step charts of color $i$. For a nonzero Laurent sum in
the initial chart, we consider the minimum of the valuations of its
coefficients at $\nu=1$. This valuation is additive on products,
since the product of two nonzero leading reductions in the
commutative Laurent ring is nonzero. It extends to the division
ring of fractions by
\[
 \operatorname{ord}_{\nu=1}(ab^{-1})
 =\operatorname{ord}_{\nu=1}(a)-\operatorname{ord}_{\nu=1}(b)
 \qquad(a,b\ne0).
\]
Passage to a common right denominator and additivity on products
show that this value is independent of the presentation.

In a one-step chart the specialized variables are
algebraically independent rational coordinates. After removing
the common power of $\nu-1$, the leading reduction in those
coordinates is still nonzero in the initial rational function
field. Thus both charts give the same minimum valuation, proving
the claim over $R_0$.

The quotient $g/(\nu-1)$ still has no $i$-dominant term and again
specializes to zero. Iteration makes every Laurent coefficient of
$g$ divisible by all powers of $\nu-1$ in $R_0$, so $g=0$. This
proves $\mathcal U_i^{H_{\rm ch}}=\Phi(K_{i,\tau})$ integrally.

\end{proof}

Intersecting the equalities of Lemma~\ref{quant:integral-chain}
over all colors accounts for every single mutation. The finite
upper-bound theorem allows us to pass to arbitrary finite
sequences.

\Needspace{13\baselineskip}
\begin{theorem}[Chain rescalings and screening conditions]\label{quant:chaininvariants}
We work on the \(t=1\) branch in any finite Cartan type.
On each connected component of the quiver of principal minors,
the Miura map restricts to an isomorphism of \(R_0\)-algebras
\[
 \Phi\colon\bigcap_{i\in I}K_{i,\tau}
 \xrightarrow{\ \sim\ }\mathcal U^{H_{\rm ch}},
 \qquad \tau=\nu^{-2}.
\]
Here \(R_0=\Z[\nu^{\pm1}]\), \(\mathcal U\) is the upper
quantum cluster algebra of the initial seed \(\Sigma_0\) of
principal minors, and \(H_{\rm ch}\) rescales each chain
independently.

Equivalently, an element of the weight torus satisfies every
screening condition precisely when its image under \(\Phi\)
is Laurent after every finite sequence of mutations of
\(\Sigma_0\).
\end{theorem}
\begin{proof}
It remains to show that any element of the initial torus
belonging to every one-step torus is Laurent after every
finite sequence of mutations.
For a sequence with direction set $K$ we use the finite seed
of Section~\ref{sec:quantum-seeds}, retaining also the support
of the element in the initial chart. Its full columns at $K$
ensure compatibility. By \eqref{quant:exchange-matrix}, every
omitted row stays zero on $K$ throughout the sequence.

For each omitted vertex \(j\) we give \(X_j\) degree one and
all other initial variables degree zero. The retained exchanges
involve no omitted variable, so every retained coordinate keeps
degree zero. In a chart obtained by a single mutation at a
vertex of \(K\), the degree of a Laurent monomial for this
grading is the exponent of \(X_j\). Our element has degree
zero for every such \(j\). By uniqueness of the Laurent
expansion, only retained variables occur in it.

To apply Theorem~\ref{loc:quantum-upper-bound} over $R_0$, we take
the parameter in that theorem to be $w=\nu^2$ and the integral
form to be $\lambda_Q/2=-\Omega'$. With $w^{1/2}=\nu$ we have
$\mathbb Z[w^{\pm1/2}]=R_0$ and
\[
 w^{(\lambda_Q/2)(a,b)/2}=\nu^{\lambda_Q(a,b)/2},\qquad
 (\lambda_Q/2)(b_k,e_j)=2\delta_{kj}
\]
for every mutable $k$ and every retained row $j$. Thus the
multiplication is unchanged and the finite seed is compatible.
The theorem gives Laurentness after the specified sequence.
Consequently \(\mathcal U=\bigcap_i\mathcal U_i\). By
Lemma~\ref{quant:integral-chain} the invariant subalgebra is
\(\bigcap_i\Phi(K_{i,\tau})\). Since \(\Phi\) is injective by the
proof of Lemma~\ref{quant:onecolor-inclusion}, this intersection
is \(\Phi(\bigcap_i K_{i,\tau})\).
\end{proof}

For a given Laurent polynomial in the initial torus, the
one-step test is finite. Only mutations at variables occurring in
the polynomial need to be checked, since every other single
mutation leaves the expression unchanged.

\subsection{The algebras defined by the screening equations}
\label{sec:discrete-screening-algebras}

The initial seed in Section~\ref{sec:invariants} has principal
minors as its coordinates. On the \(t=1\) branch,
Theorem~\ref{quant:chaininvariants} identifies the invariants
under chain rescaling in the upper quantum cluster algebra
with an algebra of Laurent polynomials in the Miura ratios.
We denote this latter algebra by \(\mathcal K_v\). In this
subsection we give the corresponding definition on the
\(q=1\) branch and explain how to compute the scalar factors
in an exchange of cluster coordinates in \(\mathcal K_v\) itself.

On each branch we work in the weight torus over
\(\Z[v^{\pm1/2}]\) on the component chosen in
Section~\ref{atlas:sec:depth}. We denote its multiplication
by \(\star\). The algebra \(\mathcal K_v\) is the intersection
of the screening subalgebras for the individual simple roots.
For color \(i\), the generators of the screening subalgebra
are the variables of the other colors and their inverses,
together with the two-term generators of color \(i\).

On the \(t=1\) branch these last generators are given by
\eqref{quant:irank}, so
\[
 \mathcal K_v=\bigcap_{i\in I}K_{i,\tau},\qquad v=\tau=t^{-1}=\nu^{-2}.
\]
Since \(v^{1/2}=\nu^{-1}\), the coefficient ring is the same
\(R_0\) as in Theorem~\ref{quant:chaininvariants}.
These screening subalgebras arise in the
theory of deformed $q$-characters, developed geometrically
in simply laced type \cite{NakT} and algebraically in
\cite{HernScreen,HernT}. Here $v$ denotes the deformation
parameter of the character ring.

On the $q=1$ branch we take $v=q$.
All the neighboring factors of a given color now have the
same label, as in Section~\ref{atlas:sec:depth}. For every
allowed weight label $(i,r-1)$ the root monomial
centered at $r$ and the corresponding two-term generator are
\[
 a_{i,r}=Y_{i,r-1}Y_{i,r+1}\prod_{j\ne i}Y_{j,r}^{c_{ji}},
 \qquad
 [Y_{i,r-1}]+[Y_{i,r-1}a_{i,r}^{-1}].
\]
The exponent array of \(a_{i,r}\) is \(\mathbf a_{i,-r}\), since the corresponding
spectral index is \(-r\) in Section~\ref{atlas:sec:depth}.
Both algebras are defined before classical specialization.

The screening conditions define $\mathcal K_v$ independently
of a choice of cluster chart. Theorem~\ref{quant:chaininvariants}
identifies this algebra on the $t=1$ branch with the invariants
of the upper quantum cluster algebra of principal minors.
The charts we use on $\mathcal K_v$ itself come from separate
constructions. On the $t=1$ branch we use the reduced-word
charts of \cite{FHOO} and the quantum cluster structure for
an adapted infinite word in \cite[Theorem~5.16]{FHOOcluster}.
On the $q=1$ branch we use the interval charts of \cite{JLO}.
Each cluster coordinate belongs to $\mathcal K_v$.

A weight monomial is \emph{dominant} if it is \(i\)-dominant for
every \(i\), so all its exponents are nonnegative. For each such
monomial $m$, $F_v(m)$ denotes the unique element of $\mathcal K_v$
whose only dominant monomial is $[m]$, with coefficient one.
Existence and uniqueness follow from \cite[Theorem~3.6]{FHOO}
on the $t=1$ branch and \cite[Theorem~5.23(a)]{JLO} on the
$q=1$ branch. In particular $F_v(Y_{i,r})$ is the
\emph{fundamental element} at $(i,r)$.

We call $[m]$ the \emph{highest monomial} of an element if it
occurs in the expansion and every other monomial is obtained
from $m$ by multiplying by a nonempty product of inverse
simple-root monomials. In the charts below the highest monomial
labels the coordinate. The exchange uses its full Laurent
expansion.

In a quantum exchange the scalar factors depend on the order of
multiplication. In the torus of the chart,
with based monomials \(X(a)\) and skew form \(\lambda\), multiplying
\eqref{quant:mutation} on the left by \(X_k=X(e_k)\) gives
\begin{equation}\label{ex:based}
 X_kX'_k=v^{\lambda(e_k,b_k^+)/2}X(b_k^+)
            +v^{\lambda(e_k,b_k^-)/2}X(b_k^-).
\end{equation}
Both \(b_k^+\) and \(b_k^-\) include the frozen rows.
Multiplying on the left by \(X_k^{-1}\) recovers \(X'_k\)
in the Laurent torus of the original chart.
To use \eqref{ex:based} we therefore need the full exchange
column and the commutation form of the chosen chart.

\subsection{Charts of \texorpdfstring{$\mathcal K_v$}{K v} and their localizations}
\label{atlas:sec:source-charts}

In this subsection we specify the data for \eqref{ex:based}
in two families of charts of \(\mathcal K_v\). We use reduced
words on the \(t=1\) branch and intervals of spectral labels on
the \(q=1\) branch. We then explain which coordinates we invert
to pass from polynomial exchanges to the Laurent torus of a
finite chart.

In each chart the highest monomials of the initial variables
determine their commutation exponents. The exchange relation
involves the full Laurent expansion of each variable in the
weight torus. We write \(\Omega(m,n)\) for the pairing of the
exponent arrays of the monomials \(m,n\).

\subsubsection{Reduced-word charts on the \texorpdfstring{$t=1$}{t=1} branch}
\label{atlas:sec:reduced-charts}

In this subsubsection we describe the seed associated with
a reduced word for the longest Weyl group element of
\(\widetilde G\) that is adapted to a choice of heights.
The height of a vertex just before it is used gives the
spectral label at that position. We describe the variables,
frozen rows and commutation form following
\cite[Proposition~7.4, Theorem~8.1 and Corollary~8.7]{FHOO}.

\begin{definition}[Height datum and adapted word]\label{loc:height-datum}
In this subsubsection \(\Delta\) denotes the simply laced
Dynkin diagram of \(\widetilde G\). A vertex \(i\) of \(\Delta\)
has color \(\bar i\), its orbit under the diagram automorphism
\(\varsigma\). These orbits index the simple roots of the folded
root system. On the \(t=1\) branch the symmetrizer \(d_{\bar i}\) is the
size of the orbit $\bar i$. Two orbits are adjacent if an edge
of $\Delta$ joins a vertex of one to a vertex of the other.

A \emph{height datum} assigns an integer $\xi_i$ to each vertex
$i$ of $\Delta$. If $i$ and $j$ are adjacent vertices with
$d_{\bar i}=d_{\bar j}$, then $|\xi_i-\xi_j|=d_{\bar i}$.
If the singleton orbit $\{i\}$ is adjacent to an orbit $\mathcal O$
of size $r>1$, there is a unique $j\in\mathcal O$ satisfying
both $|\xi_i-\xi_j|=1$ and $\xi_{\varsigma^a(j)}=\xi_j-2a$ for
$1\le a<r$.
We require \((\bar i,\xi_i)\) to be an allowed weight label in
the chosen component for every vertex \(i\). Lowering \(\xi_i\)
by \(2d_{\bar i}\) preserves this condition.

A vertex is a source if its height exceeds the heights of its
neighbors. A word is \emph{adapted} if each letter is a source
after the heights at all preceding letters have been lowered by
twice their orbit symmetrizers, with multiplicity.
\end{definition}

The diagram, automorphism and heights form the \emph{$Q$-datum}
$(\Delta,\varsigma,\xi)$ of \cite[\S2]{FOdata}. With the
conventions of \cite[Definitions~4.1 and~4.3]{FHOO}, the
spectral label of a letter in an adapted reduced word is its
height just before it is lowered. The letter at position
$a$ is $i_a$, and $a^+$ denotes the position of its next occurrence.
We write $w_{<a}=s_{i_1}\cdots s_{i_{a-1}}$ and
$w_{\le a}=w_{<a}s_{i_a}$ for the prefixes, and $\omega_i$ for
the fundamental weight at vertex $i$ of $\Delta$. The spectral and root labels are
\[
 r_a=\xi_{i_a}-2d_{\bar i_a}\#\{b<a:i_b=i_a\},
 \qquad \beta_a=w_{<a}\alpha_{i_a}.
\]
As \(a\) runs through a reduced word for the longest element,
the \(\beta_a\) enumerate the positive roots of \(\Delta\).
The vertex \(i_a\) determines the color \(\bar i_a\), so the
weight label at position \(a\) is \((\bar i_a,r_a)\). The
highest monomial collects all occurrences of the same vertex
\(i_a\) up to that position,
\[
 m_a=\prod_{\substack{r_a\le r\le \xi_{i_a}\\
                     r\equiv r_a\ ({\rm mod}\ 2d_{\bar i_a})}}
                     Y_{\bar i_a,r}.
\]
The quantum unipotent minors attached to the prefixes of the word
satisfy the determinantal identities of
\cite[Proposition~5.5]{GLSquantum}. The isomorphism of
\cite[Theorem~8.1]{FHOO} extends the constructions of
\cite{HLhall,HOiso} to arbitrary $Q$-data. We denote the image
of the minor $D(w_{\le a}\omega_{i_a},\omega_{i_a})$ under this
isomorphism by $X_a$. At $v=1$ this minor is the restriction
of the generalized minor with the indicated weights to the lower
unipotent subgroup. The initial variable \(X_a\) has highest
monomial \([m_a]\) with coefficient one
\cite[Theorem~8.1 and Corollary~8.7]{FHOO}. We use the full
element \(X_a\in\mathcal K_v\) in the exchange relations.

We freeze the last occurrence of each letter. For a mutable
position $b$, the entry in row $a$ is $1$ if $b=a^+$ or if
$b<a<b^+<a^+$ and the vertices $i_a$ and $i_b$ are adjacent
in $\Delta$. The entry is $-1$ if $a=b^+$ or if
$a<b<a^+<b^+$ and $i_a,i_b$ are adjacent. All other entries
are zero. A nonexistent successor is placed after the word.
These are the rows of
\cite[Proposition~7.4]{FHOO}. The commutator exponent is
$\Omega(m_a,m_b)$, extended bilinearly on exponents. The torus
identification of \cite[Theorem~8.1]{FHOO} matches it with the
compatible form of the reduced-word chart, including the rows of
the last occurrences. Its scalar
parameter is $v=t^{-1}$ in our $t=1$ branch. Spectral
translations preserving the component give the translated charts.

\Needspace{10\baselineskip}
\begin{example}[The word $121$ in type $A_2$]\label{ex:adapted-A2}
Here \(\varsigma=\mathrm{id}\) and \((\xi_1,\xi_2)=(2,1)\).
The chosen component has even weight labels at color \(1\)
and odd weight labels at color \(2\).
At each step the vertex of greater height is the source.
Lowering its height by two gives
\[
 (2,1)\xrightarrow{1}(0,1)\xrightarrow{2}(0,-1)
      \xrightarrow{1}(-2,-1).
\]
Thus \(121\) is an adapted reduced word for \(w_0=s_1s_2s_1\).
Reading the height of the source before each step gives the
spectral labels \(2,1,0\).
The table pairs each quantum unipotent minor with the highest
monomial \(m_a\) of its image \(X_a\) in \(\mathcal K_v\).
Here \(X_a=F_v(m_a)\) by \cite[(8.7) and Corollary~8.7]{FHOO}.
\[
 \begin{array}{c c c c c l}
 a & i_a & r_a & \beta_a & m_a & \text{Quantum unipotent minor}\\
 \hline
 1 & 1 & 2 & \alpha_1 & Y_{1,2} & D(s_1\omega_1,\omega_1)\\
 2 & 2 & 1 & \alpha_1+\alpha_2 & Y_{2,1} & D(s_1s_2\omega_2,\omega_2)\\
 3 & 1 & 0 & \alpha_2 & Y_{1,0}Y_{1,2} & D(w_0\omega_1,\omega_1)
 \end{array}
\]
In the last row, the first two reflections give
\(\beta_3=s_1s_2\alpha_1=\alpha_2\), while all three act on
\(\omega_1\) in the minor. Since \(1\) occurs twice, \(m_3\)
contains the factors at both labels \(2\) and \(0\).
At \(v=1\) the Miura substitution gives
\[
 \Phi([m_3])=
 \frac{\widehat Q_{1,-1}}{\widehat Q_{1,1}}\,
 \frac{\widehat Q_{1,1}}{\widehat Q_{1,3}}
 =\frac{\widehat Q_{1,-1}}{\widehat Q_{1,3}}.
\]
This is the image of the highest monomial. The exchange uses
the full element \(X_3=F_v(m_3)\), including its lower terms.

Positions \(2\) and \(3\) are the last occurrences of their
letters, so only position \(1\) is mutable. Since \(1^+=3\),
row \(3\) contributes \(-e_3\) to the exchange column. The
vertices are adjacent and \mbox{\(1<2<1^+<2^+\)}, so row \(2\)
contributes \(e_2\). Thus \(b_1=e_2-e_3\).

The powers of \(v\) in the exchange follow from the expansions at zero
\[
 \iota_0(H_+)_{12}=-x+O(x^3),\qquad
 \iota_0(H_+)_{11}=-1+x^2+O(x^4).
\]
For \(r>s\), only the expansion at zero contributes to
\eqref{quant:half}, so the commutation exponent
\(2\Omega_{ij}(r-s)\) is \([x^{r-s}]\iota_0(H_+)_{ij}\).
The label \(1\) of \(m_2\) lies midway between the two labels
of \(m_3\), so \(\Omega(m_2,m_3)=-1+1=0\). We obtain
\[
 \lambda=\bigl(\Omega(m_a,m_b)\bigr)_{a,b=1}^3
 =\begin{pmatrix}0&-1&1\\1&0&0\\-1&0&0\end{pmatrix},
 \qquad b_1^{\mathsf T}\lambda=(2,0,0).
\]
With \(X_1\) on the left, \eqref{ex:based} gives
\[
 X_1X'_1=v^{-1/2}X_2+v^{1/2}X_3.
\]
This exchange relates the two fundamental elements of color
\(1\) at labels \(2\) and \(0\) to the element with highest
monomial \([Y_{1,0}Y_{1,2}]\) and the fundamental element of
color \(2\) at label \(1\). Indeed, the quantum \(T\)-system
for color \(1\) with the larger label on the left
\cite[Theorem~6.8]{FHOO} gives \(X'_1=F_v(Y_{1,0})\).

At $v=1$ we can also read the exchange on a lower unitriangular
matrix $n\in SL_3$. Here $n_{31}$ represents the full variable
$X_3$, whereas the earlier ratio of principal minors was the
Miura image of its highest monomial alone. The exchange replaces
$n_{21}$ by $n_{32}$, since expansion of the second minor gives
\[
 n_{21}n_{32}=\begin{vmatrix}n_{21}&1\\ n_{31}&n_{32}\end{vmatrix}
                 +n_{31}.
\]
\end{example}

\subsubsection{Interval charts on the \texorpdfstring{$q=1$}{q=1} branch}

In this subsubsection we describe the interval seed on the
\(q=1\) branch and the folded \(T\)-system governing its exchanges.
We use \cite[(9.1)--(9.3), Theorems~9.4 and~9.6]{JLO}.

Here the starting data are a parity component and an integer
cutoff \(s\). For each color \(i\), \(\xi_i^{(s)}\) is the largest
allowed label at most \(s\). The vertex label \(r\le\xi_i^{(s)}\)
determines the length of the interval. Its left endpoint
\(a^{\mathrm{left}}_{i,r}\) depends also on whether \(\xi_i^{(s)}=s\).
Explicitly, we set
\begin{equation}\label{atlas:eq:ordinary-interval}
 \begin{gathered}
 \ell=\frac{\xi_i^{(s)}-r}{2},\qquad
 \eta_i=\mathbf1_{\xi_i^{(s)}=s},\\
 a^{\mathrm{left}}_{i,r}=\xi_i^{(s)}-2\left\lfloor\frac{\ell+\eta_i}{2}\right\rfloor,\qquad
 m_{i,r}=\prod_{b=0}^{\ell}Y_{i,a^{\mathrm{left}}_{i,r}+2b}.
 \end{gathered}
\end{equation}
For example, the vertex \(r=\xi_i^{(s)}\) gives the single factor
\(Y_{i,\xi_i^{(s)}}\). At \(r=\xi_i^{(s)}-2\) the interval acquires a second
factor on the left if \(\xi_i^{(s)}=s\), and on the right otherwise.
The initial variable at \((i,r)\) is
$F_v(m_{i,r})$ of \cite[(9.2)--(9.3) and Theorem~9.6]{JLO}.
Thus $[m_{i,r}]$ is its only dominant monomial and has
coefficient one.

To specify the exchange matrix, we set
$\epsilon_{i,r}=(2\eta_i-1)(-1)^{\ell}$. The
row $(i,r)$ has entry $\epsilon_{i,r}$ in columns $(i,r\pm2)$,
and entry $\epsilon_{i,r}c_{ij}$ at $(j,r+1-2\eta_i)$ for $j\sim i$.
Only columns in the seed are used. These entries give the
exchange matrix of \cite[(9.1)]{JLO} in our labeling.
The commutator form on two vertices is
$\Omega(m_{i,r},m_{j,u})$ by \cite[Theorem~9.4 and Lemma~9.5]{JLO},
with $v=q$.

The infinite interval seed on the $q=1$ branch has no frozen
vertices. For a finite mutation sequence we take the finite seed
of Section~\ref{sec:quantum-seeds}. The retained vertices outside
the mutation set serve as coefficients. In the initial interval
chart these coordinates are the $F_v(m_{i,r})$ with the commutation
factors specified above. For a sequence starting in a different
chart we use its exchange matrix to select the rows to retain.

To state the exchanges we index each interval by its length
\(k\) and its left endpoint \(a\). For \(k\ge0\) and an allowed
label \(a\) of color \(i\) in the fixed parity component, we set
\[
 m^{(i)}_{k,a}=\prod_{b=0}^{k-1}Y_{i,a+2b},\qquad
 T^{(i)}_{k,a}=F_v(m^{(i)}_{k,a}),\qquad T^{(i)}_{0,a}=1.
\]
Here the empty monomial is \(1\). At the vertex \((i,r)\) in
\eqref{atlas:eq:ordinary-interval} we have
\[
 k=\ell+1,\qquad a=a^{\mathrm{left}}_{i,r},\qquad
 F_v(m_{i,r})=T^{(i)}_{k,a}.
\]
The left endpoint \(a\) corresponds to spectral index \(-a\)
and can differ from the vertex label \(r\).
For example, if $\xi_i^{(s)}=s$,
then the vertex $(i,s-4)$ gives $\ell=2$ and the three labels
$s-2,s,s+2$. Its interval has length three and left endpoint
$s-2$, so $F_v(m_{i,s-4})=T^{(i)}_{3,s-2}$.

In the initial interval chart, mutation at \((i,r)\) exchanges
the interval starting at \(a\) for one of the same length
starting at \(a-2\epsilon_{i,r}\). Formula~\eqref{ex:based}
places the old variable on the left. In the relation below the
two factors are ordered by increasing left endpoint. Thus the
new variable comes first when \(\epsilon_{i,r}=1\), and the old
one comes first when \(\epsilon_{i,r}=-1\). For instance, at
\(r=\xi_i^{(s)}=s\) the single label \(s\) is exchanged for
\(s-2\), so the product is \(T^{(i)}_{1,s-2}T^{(i)}_{1,s}\).

\Needspace{18\baselineskip}
\begin{samepage}
\begin{definition*}[Quantum folded $T$-system]
On the $q=1$ branch the \emph{quantum folded $T$-system}
consists of the exchange relations in $\mathcal K_v$ given
for \(k\ge1\) and each allowed left endpoint \(a\) by
\[
\begin{aligned}
 T^{(i)}_{k,a}T^{(i)}_{k,a+2}
 &=v^{\alpha_{i,k}}
      T^{(i)}_{k-1,a+2}T^{(i)}_{k+1,a}\\
 &\quad+v^{\alpha_{i,k}+d_i}
      \prod_{j\sim i}\bigl(T^{(j)}_{k,a+1}\bigr)^{-c_{ji}}.
\end{aligned}
\]
The neighboring factors in the second term commute. With the multiplication rule
$[m][n]=v^{\Omega(m,n)/2}[mn]$, the exponent is fixed by
\[
 2\alpha_{i,k}
 =\Omega(m^{(i)}_{k,a},m^{(i)}_{k,a+2})
  -\Omega(m^{(i)}_{k-1,a+2},m^{(i)}_{k+1,a}).
\]
This is the ordering and normalization of
\cite[Theorem~6.9]{JLO}. The quantum scalars agree with
\eqref{ex:based}, including all coefficient rows. At $v=1$ the
powers of $v$ disappear, giving the commutative folded $T$-system.
The same-color step is $2$ for every color, and each neighboring
factor has the same length $k$, with multiplicity $-c_{ji}$.
\end{definition*}
\end{samepage}

Throughout the discussion of the $q=1$ branch, the folded $T$-system
means this family of interval exchanges. The $t=1$ branch retains
its own quantum $T$-systems and their color-dependent spectral shifts.

\subsubsection{Localizing a finite chart}

The exchange \eqref{ex:based} gives \(X'_k\) by multiplication
on the left by \(X_k^{-1}\). How do we obtain the torus in
which this inverse exists from the algebra generated by the
cluster variables and frozen coordinates? In this subsubsection
we verify the left and right denominator conditions for both
families of charts.

For a finite seed, $\mathcal A_{\rm pol}$ denotes the algebra
generated by its frozen variables and all cluster variables obtained
by finite sequences of mutations, including the initial variables.
Here we adjoin no inverses. Adjoining the inverses of the frozen
variables gives the coefficient convention of
Section~\ref{sec:quantum-seeds}. To recover the Laurent torus
of a fixed chart we invert all the coordinates of that chart.

Indeed, by Theorem~\ref{loc:quantum-upper-bound},
$\mathcal A_{\rm pol}$ lies in this torus. The based monomials
with nonnegative exponents in the chosen chart, including powers
of the frozen coordinates, form a multiplicative set up to scalar
units. For such a monomial $b$ and $f\in\mathcal A_{\rm pol}$,
the Laurent sum $b^{-1}f$ is finite. We can therefore choose a
monomial $c$ with nonnegative exponents large enough that
$b^{-1}fc$ has only nonnegative exponents. It belongs to
$\mathcal A_{\rm pol}$, so $fc=b(b^{-1}fc)$ gives the required
common right multiple. Clearing $fb^{-1}$ by multiplication on
the left proves the other Ore condition. Localization recovers
the full Laurent torus, an iterated skew Laurent polynomial domain.
Its division ring of
fractions provides a common setting for comparing the charts.
The polynomial exchange itself retains the entries of all
frozen rows and requires no division by a frozen variable.

The discrete exchange thus fixes the two monomials and their
scalar factors. To realize it by operators we now restore the
full spectral arguments and examine how their ratios enter
the products.

\section{Free fields and reconstruction of the screenings}\label{sec:currents}

A \emph{current} is a formal series
\(U(z)=\sum_{n\in\mathbb Z}U[n]z^{-n}\) with operator
coefficients. In this section we realize the Miura variables as
Heisenberg fields. We first use the oscillator commutators to
compare the two classical limits with the Poisson brackets of
Section~\ref{sec:torus} and to compute products of fields.
We then ask which of these commutators follow from the screening
equations and what additional conditions determine the
momentum shifts of the screenings.

\subsection{The free bosons}\label{qsc:free-bosons}
In this subsection we define the weight oscillators and their
Fock representation. Pairing the simple-root modes with the
weight modes cancels the inverse Cartan matrix. We will use this
cancellation to compute products of fields.

We work over $K=\C(q,t)$ and use $q_i=q^{d_i}$ and $p_i=q_i/t$.
As in Section~\ref{sec:torus}, the positive integer symmetrizers
satisfy $d_ic_{ij}=d_jc_{ji}$. For a semisimple root datum we
normalize them to be relatively prime on each connected component
of the Dynkin diagram. The deformed Cartan matrix and the weight
form are
\begin{align}
 C(q,t)_{ii}&=p_i+p_i^{-1},&
 C(q,t)_{ij}&=-[-c_{ij}]_q\quad (i\ne j),\notag\\
 L(q)&=\operatorname{diag}(q_i-q_i^{-1}),&
 H(q,t)&=L(q) C(q,t)^{-1}.\label{quant:frkernel}
\end{align}
We write $B(q,t)=\operatorname{diag}([d_i]_q) C(q,t)$ for the
symmetrized Cartan matrix. At $q=t=1$, the determinant of $C$
specializes to the determinant of the finite Cartan matrix.
Hence $C$ is invertible over $K$. For the possible pairs
$(c_{ij},c_{ji})$, the equality $d_ic_{ij}=d_jc_{ji}$ gives
$C^TL=LC$ on the off-diagonal entries. Thus $B$ and $H$ are
symmetric. Simultaneous inversion of $q,t$ fixes $C$ and negates $H$.

The independent weight oscillators $y_i[n]$, $n\in\Z\setminus\{0\}$, have central brackets
\begin{equation}\label{quant:yy}
 [y_i[n],y_j[m]]=\delta_{n,-m}\frac{t^n-t^{-n}}{n}\,H_{ij}(q^n,t^n).
\end{equation}
These are the oscillator relations in the column
convention of \cite[\S3.1]{FR}. For $n<0$ the simultaneous
inversion just proved gives the negative transpose of the bracket
for $-n$. Writing $y[n]=(y_j[n])_{j\in I}$ as a column,
we define the root oscillators by $a_i[n]=(C(q^n,t^n)^Ty[n])_i$. Multiplication of
\eqref{quant:yy} by the Cartan matrix on one or both indices gives
\begin{align}
 [a_i[n],y_j[-n]]&=\frac{(t^n-t^{-n})(q_i^n-q_i^{-n})}{n}\delta_{ij},\label{quant:ay}\\
 [a_i[n],a_j[-n]]&=\frac{(t^n-t^{-n})(q^n-q^{-n})}{n}B_{ij}(q^n,t^n).\label{quant:aa}
\end{align}
The inverse Cartan denominator in the weight form has
disappeared from both commutators involving a simple root.

We realize these commutators on a space of polynomials.
To distinguish representations with the same oscillator action
but different constant factors in the fields, we introduce a
momentum $\mu$ in the weight space. For the simple roots $\alpha_i$ and fundamental weights
$\omega_j$ we use the form $(\omega_j,\alpha_i)=d_i\delta_{ij}$.
The corresponding momentum characters are
$\varkappa_j|_\mu=q^{2(\omega_j,\mu)}$.

At generic momentum we treat the $\varkappa_j$ as independent
variables. The \emph{algebraic Fock module} then has the polynomial
realization
\[
 V=K(\boldsymbol\varkappa)[x_{i,n}:i\in I,\ n>0].
\]
The variable $x_{i,n}$ has degree $n$, so the weighted degree
(or energy) of $\prod_{i,n}x_{i,n}^{a_{i,n}}$ is
$\sum_{i,n}n a_{i,n}$. The homogeneous subspaces $V_e$ of energy $e$
are finite dimensional, and $V=\bigoplus_{e\ge0}V_e$. Thus every
vector is a finite sum of homogeneous vectors. For $n>0$ the \emph{creation operator}
$y_i[-n]$ acts by multiplication by $x_{i,n}$ and the
\emph{annihilation operator} $y_i[n]$ acts by
$\sum_j[y_i[n],y_j[-n]]\partial/\partial x_{j,n}$.

In the Fock module $\F_\mu$ of momentum $\mu$ the characters act
by the scalars specified above. The highest vector $|\mu\rangle$
is the constant polynomial $1$. In particular, the vacuum vector
$|0\rangle$ generates the whole zero-momentum module $\F_0$ under
the creation operators. A \emph{neutral} field preserves each
momentum sector. A screening can map one sector to another.

In a \emph{normally ordered} product, denoted by colons, all
creation operators stand to the left of all annihilation operators.
Replacing the oscillators in this ordered expression by
commuting variables gives its \emph{normal symbol}.
For a neutral field, setting the momentum and all oscillator
variables to zero in this symbol gives its \emph{vacuum value}. Thus the weight field
\[
 B_j(z)=\varkappa_j
 \nn{\exp\!\Big(\sum_{n\ne0}y_j[n]z^{-n}\Big)}
\]
has vacuum value one. We realize the weight variable $Y_j(z)$
of Section~\ref{atlas:sec:depth} by the field
$Y_j(z)=b_j B_j(z)$. With $\rho$ and $\rho^\vee$ the half-sums
of the positive roots and coroots, respectively, the vacuum
factor of \cite[\S3.1]{FR} in our normalization is
\[
 b_j=q^{-2(\rho,\omega_j)}t^{2\langle\rho^\vee,\omega_j\rangle}.
\]
The full zero-mode factor of $Y_j$ is $Y_j^0=b_j\varkappa_j$.

The column $C(q,t)e_i$ specifies the factors of the root field.
A term $m q^at^b$ in row $j$ contributes $B_j(q^at^bz)^m$ to
the normally ordered product. The shift multiplies the coefficient
of $y_j[n]$ by $q^{-an}t^{-bn}$. Since simultaneous inversion
fixes $C$, the resulting root modes are precisely $a_i[n]$.
We denote this root field of vacuum value one by $R_i(z)$.
Its zero-mode factor on $\F_\mu$ is $q^{2(\alpha_i,\mu)}$,
the product of the weight characters with the Cartan exponents.
Since $\sum_j c_{ji}\omega_j=\alpha_i$, the identities
$(\rho,\alpha_i)=d_i$ and $\langle\rho^\vee,\alpha_i\rangle=1$
give $\prod_j b_j^{c_{ji}}=q^{-2d_i}t^2=p_i^{-2}$.
Thus replacing the $B_j$ by the $Y_j$ in the same product gives
$A_i(z)=p_i^{-2}R_i(z)$.

Rewriting a product of two neutral exponential fields in normal
order introduces a scalar factor, the \emph{contraction}.
The constant rescalings above leave it unchanged. It depends on
the ratio of the full spectral arguments. For instance, on the
$q=1$ branch the arguments $q^{-1}w$ and $qw$ of
Section~\ref{atlas:sec:depth} have the same discrete label but
give different ratios to $z$ before specialization.

For a normally ordered product we evaluate its action on a
vector in $V_e$ against a functional on $V_{e'}$. We call the
result a \emph{finite-energy matrix coefficient}. Only finitely many oscillator terms of the
normally ordered product contribute at fixed $e,e'$. The scalar
contraction can still be an infinite series, which we expand
formally in the ratio of the arguments.

\subsection{Heisenberg commutators at the two classical limits}
In this subsection we compare the first-order commutators of
opposite oscillator modes with the Poisson brackets of the
Miura ratios. The oscillator commutators involve
values of the rational matrices $H_\pm$ of
Section~\ref{sec:minor-kernels}, whereas the lattice brackets
involve their Laurent coefficients.

At $t=e^{h/2}$ we have $(t^n-t^{-n})/n=h+O(h^3)$, while
$C(q^n,1)=C^+(q^n)$. At $q=e^{h/2}$ one has
$(q_i^n-q_i^{-n})/n=d_i h+O(h^3)$ and
$C(1,t^n)=C^-(t^n)$. In each case the other parameter remains
indeterminate.

\Needspace{18\baselineskip}
\begin{theorem}[A common rational kernel for the oscillator and lattice brackets]\label{thm:qcomparison}
On each branch the same rational matrix $H_\pm$ determines
the first-order oscillator commutators and the Poisson brackets
of the Miura ratios on the principal chart of the universal
$q$-Wronskian.
\begin{enumerate}
\item \textup{\textbf{Oscillator modes.}}
For $n\ne0$ the commutators \eqref{quant:yy} satisfy
\[
 \bigl([y_i[n],y_j[-n]]\bigr)_{i,j}
 =
 \begin{cases}
 hH_+(q^n)+O(h^2),& t=e^{h/2},\quad q\ \text{fixed},\\
 hH_-(t^n)+O(h^2),& q=e^{h/2},\quad t\ \text{fixed}.
 \end{cases}
\]
\item \textup{\textbf{Miura ratios.}}
With the geometric normalization of
Proposition~\ref{loc:chamber-bracket}, the bracket on the
corresponding principal chart satisfies
\[
 \frac{\{Y_{i,r},Y_{j,s}\}}{Y_{i,r}Y_{j,s}}
   =\Omega_{ij}(s-r)
   =\tfrac12[x^{s-r}]\bigl(\iota_0H_\pm+\iota_\infty H_\pm\bigr)_{ij}.
\]
Here $+$ refers to the $t=1$ branch and $-$ to the $q=1$ branch.
\end{enumerate}
\end{theorem}
\begin{proof}
Substituting the expansions above into \eqref{quant:yy} gives
part~(1). The normalization in part~(2) comes independently
from the geometric bracket of \cite{CW}. By
Proposition~\ref{loc:chamber-bracket}, the coefficient of
\(Y_{i,r}Y_{j,s}\) in \(\{Y_{i,r},Y_{j,s}\}\) is obtained by
pairing the exponent vectors of the two ratios under
\(\Lambda^{\rm I}\). In the kernel \(J\) the two differences
act by \(-E\) on the left and \(E\) on the right. This
accounts for the sign in \(-EJE=H\).
Since the entries of $E$ are Laurent polynomials, multiplication
by them commutes with taking the half-sum of the two expansions.
This gives \eqref{quant:half} at separation $s-r$.
Bilinearity extends the formula to all finite monomials.
\end{proof}

In type \(A_1\), for example, \(H_+(x)=(x^2-1)/(x^2+1)\).
The coefficient of \(h\) in the oscillator commutator at
\(t=e^{h/2}\) is \(H_+(q^n)=(q^{2n}-1)/(q^{2n}+1)\).
For two ratios at labels \(r\) and \(r+2\), the coefficient
of \(x^2\) in the expansion of \(H_+\) is \(2\) at zero and
\(0\) at infinity, giving
\(\Omega_{11}(2)=1\). On the \(q=1\) branch the same
root-length factor \(D_0\) enters both calculations in every
finite type.

The two limits leave the pairing at generic parameters
undetermined. To see what further information the screening
equations supply, we first compute the scalar factors in
products of fields.

\subsection{The normalized operator product}
In this subsection we normalize products of fields with
prescribed highest terms. For two fields with highest monomials
$Y_i(z)$ and $Y_j(w)$, we divide every term of their ordered
product by the contraction of this pair. We show that the
remaining contractions are rational and compare the two radial
orders.

Moving the annihilation exponential of $Y_i(z)$ through the creation exponential of $Y_j(w)$ gives
\begin{equation}\label{eq:G}
 Y_i(z)Y_j(w)=G_{ij}(w/z)\nn{Y_i(z)Y_j(w)},\qquad
 G_{ij}(u)=\exp\sum_{n>0}\frac{t^n-t^{-n}}nH_{ij}(q^n,t^n)u^n.
\end{equation}
The scalar series $G_{ij}(w/z)$ belongs to $1+(w/z)K[[w/z]]$.
Its inverse $f_{ij}=G_{ij}^{-1}$ is the \emph{inverse highest-term
contraction}. In the reverse order the scalar series is
$G_{ji}(z/w)$ in $K[[z/w]]$. Rationality concerns the factors
that remain after division by the highest-term contraction
in the corresponding order.

We describe a term of the first field by the shifted root
factors multiplying $Y_i(z)$ in normal ordering. A finitely
supported array of integers $(h_{\ell,a,b})$ records these
factors. The exponential part of the term and the associated
column $\boldsymbol h=(h_\ell)_\ell$ of Laurent polynomials are
\[
 \nn{Y_i(z)\prod_{\ell,a,b}A_\ell(q^at^{-b}z)^{-h_{\ell,a,b}}},
 \qquad
 h_\ell(q,t)=\sum_{a,b}h_{\ell,a,b}q^at^{-b}.
\]
Inside colons we take inverses in the normal symbol.
Each inverse root subtracts the corresponding shifted column of
$C$, so the column of weight exponents is $e_i-C\boldsymbol h$.
We write $\boldsymbol k$ for the analogous column of inverse-root
multiplicities relative to $Y_j(w)$.

The arguments of the first field enter the denominators of the
argument ratios. This accounts for the entrywise involution
$\boldsymbol h^\star(q,t)=\boldsymbol h(q^{-1},t^{-1})$. With $u=w/z$, the coefficient
of $u^n$ in the logarithm of the remaining contraction is
$K_{\boldsymbol h,\boldsymbol k}(q^n,t^n)/n$, where
\begin{equation}\label{eq:finitekernel}
 K_{\boldsymbol h,\boldsymbol k}=(t-t^{-1})\big[-(L\boldsymbol k)_i-(L\boldsymbol h^\star)_j+(\boldsymbol h^\star)^TLC\boldsymbol k\big].
\end{equation}
Indeed, the pairing of these exponent vectors is
$(e_i-C\boldsymbol h^\star)^TH(e_j-C\boldsymbol k)$. Subtracting the pairing of the two highest terms
$H_{ij}$ and using $HC=C^TH=L$ gives the expression in brackets
in \eqref{eq:finitekernel}. Thus $K_{\boldsymbol h,\boldsymbol k}$ is an integral Laurent
polynomial in $q,t$ and vanishes on both $t=1$ and $q=1$.
Writing $K_{\boldsymbol h,\boldsymbol k}=\sum_{a,b}m_{ab}q^at^b$ and exponentiating the
logarithmic series gives
\begin{equation}\label{quant:relprod}
 R_{\boldsymbol h,\boldsymbol k}(u)=\prod_{a,b}(1-uq^at^b)^{-m_{ab}}.
\end{equation}
For shifted products with more than one highest weight factor,
bilinearity applies the same formula to each pair of factors. An
Euler derivative of a shifted root differentiates both its rational
contraction and its normally ordered exponential. A finite expression in root
fields and their logarithmic derivatives therefore still has
rational relative contractions, with all arguments independent.

The same calculation relates the two orders of multiplication.
Reversing the exponent vectors sends $K_{\boldsymbol h,\boldsymbol k}(q,t)$ to
$K_{\boldsymbol k,\boldsymbol h}(q^{-1},t^{-1})$ because the Heisenberg numerator is even
under simultaneous inversion. Each term of \eqref{eq:finitekernel}
has the factor $(q-q^{-1})(t-t^{-1})$. Evaluation at $(1,1)$
of the Laurent polynomial and its two Euler derivatives gives
\[
 \sum m_{ab}=\sum a m_{ab}=\sum b m_{ab}=0.
\]
Inverting $u$ in the reversed product \eqref{quant:relprod}
introduces powers of $-u,q,t$ with these three sums as exponents.
All three factors are therefore one. With the highest monomials
interchanged on the right, we obtain
\[
 R_{\boldsymbol h,\boldsymbol k}(u)=R_{\boldsymbol k,\boldsymbol h}(u^{-1})
\]
as rational functions. Their expansions in the two radial orders
can differ by formal delta distributions. For a logarithmic root
derivative we apply $\xi\partial_\xi$ to the product containing
the auxiliary factor $\nn{A_i(\xi z)A_i(z)^{-1}}$ and then set
$\xi=1$. The same reciprocity follows by differentiation.

\subsection{Contraction with a third field after Laurent coefficient extraction}
In this subsection we compute the contraction with a third field
after replacing two fields by a Laurent coefficient. We compare the
old and new highest-term contractions and track the derivatives
that can contribute at a multiple pole. The procedure also applies
to successive residue constructions.

For three highest monomials the scalar contraction in their original order is
\[
 G_{ij}(z_2/z_1)\,G_{ik}(z_3/z_1)\,G_{jk}(z_3/z_2).
\]
The highest monomial assigned to a Laurent coefficient $U$ of the
first two fields can differ from the product of their highest
monomials by a finite root monomial. We write $G_{U,k}$ for the contraction of the
highest monomial of $U$ with the third highest monomial.
With the arguments suppressed, the change of normalization
contributes
\[
  \frac{G_{ik}G_{jk}}{G_{U,k}}\quad
     \text{if the first pair was divided by $G_{ij}$},
 \qquad
  \frac{G_{ij}G_{ik}G_{jk}}{G_{U,k}}\quad
     \text{for the full product}.
\]
Thus the internal contraction $G_{ij}$ occurs only once. For
exponential inputs the first quotient is rational by
\eqref{quant:ay} and \eqref{quant:relprod}.

\Needspace{7\baselineskip}
The multiplier enters before Laurent coefficient extraction.
For logarithmic derivatives we differentiate the whole expression,
including this multiplier. If $F$ has a pole of order $d$ in a
local coordinate $\zeta$ and the multiplier $C$ is regular there,
derivatives of $C$ through order $d$ can contribute to the
constant term. For example, the expansions
\[
 F(\zeta)=F_{-1}\zeta^{-1}+F_0+O(\zeta),\qquad
 C(\zeta)=C_0+C_1\zeta+O(\zeta^2)
\]
give \([\zeta^0](C(\zeta)F(\zeta))=C_0F_0+C_1F_{-1}\).
The second summand records the contribution of the pole to the
new constant term. Extracting the constant term before applying the
multiplier would lose this contribution.

For successive extractions we keep the remaining spectral
arguments independent. At each step we divide the product of the
old highest-term contractions by the product of the new ones,
omitting any internal contraction already divided out.
The intermediate products cancel, so the scalar normalizations
are compatible at independent spectral arguments.
When poles meet, agreement between different orders of residue
extraction requires a further local argument. For example, if
the polar divisors are coordinate hyperplanes in local coordinates,
we can compare the two orders in a common Laurent expansion.
In the absence of such an argument, the order of extraction
is part of the prescription.

\subsection{From the screening derivation to operators between Fock modules}\label{sec:screenings}

So far we have used \eqref{quant:yy} to compute contractions.
In this subsection we ask which commutators are forced by
cancellation between the two terms of a cluster exchange.
We first express this cancellation as a derivation on the quantum
torus. We then realize it by operators between Fock modules and
determine what it implies for the oscillator pairing and the
momentum shifts.

\subsubsection{The spectral root monomial and its lattice derivation}\label{qsc:lattice-derivation}

In this subsubsection we recover the root monomial from the
two terms in the normalized exchange and use it to construct
the screening derivation for a single color.

On the $t=1$ branch the two monomials in \eqref{quant:irank} are
$Y_{i,r-d_i}$ and $Y_{i,r-d_i}A_{i,r}^{-1}$. Their quotient is
$A_{i,r}$ when we divide the first by the second at the level of
exponents, omitting the scalar from quantum torus multiplication.
The analogous quotient on the $q=1$ branch gives $a_{i,r}$ of
Section~\ref{sec:discrete-screening-algebras}.

To recover the full spectral arguments we use the orientation
of Section~\ref{atlas:sec:depth}. The endpoint shifts $q_i^{-1}$
and $q_i$ are paired with $t$ and $t^{-1}$, respectively. Each
neighboring factor has $t$-degree zero. The multiplicities alone
would leave this matching undetermined. For $j\ne i$ and
$m=-c_{ji}$ the neighboring $q$-degrees form the set
$M_{ji}=\{m-1,m-3,\ldots,1-m\}$, empty if $m=0$. With center
$z$ and weight fields of vacuum value one, we obtain
\begin{equation}\label{qsc:root}
 R_i(z)=\nn{B_i(p_i^{-1}z)B_i(p_i z)
       \prod_{j\ne i}\prod_{b\in M_{ji}}B_j(q^b z)^{-1}} .
\end{equation}
On a sector of momentum $\mu$ this product retains the zero-mode
factor $q^{2(\alpha_i,\mu)}$. It will determine the power of the
spectral variable in the screening field.

We first examine cancellation in the quantum torus, where only
the labels of the factors enter. We write $h$ for the label of
the first endpoint and $L=2\ell_i$ for the distance to the
second. Since the spectral index is the negative of the label,
the root centered at label $h+\ell_i$ has index $-h-\ell_i$.
In the notation of Section~\ref{atlas:sec:depth} we put
\[
 X_h=[Y_{i,h}],\qquad
 \mathsf A_h=[\mathbf a_{i,-h-\ell_i}],\qquad
 u_i=v^{\nu_i},\qquad \rho_i=u_i^2 .
\]
In the quantum torus the generator is
$X_h+u_i^{-1}X_h\mathsf A_h^{-1}$. The factor $u_i^{-1}$
cancels the scalar in the product of the two based monomials
$X_h$ and $\mathsf A_h^{-1}$.

We seek a derivation $\partial_i$ that annihilates this generator.
For each allowed $h$ we introduce a symbol $e_h$ for the value
of $X_h^{-1}\partial_i X_h$. If $n_h(M)$ is the exponent of
$Y_{i,h}$ in a torus monomial $M$, the right action on these
symbols and the derivation are given by
\[
 e_hM=\rho_i^{-n_h(M)}M e_h,\qquad
 \partial_i M=\sum_h
       \frac{1-\rho_i^{-n_h(M)}}{1-\rho_i^{-1}}\,M e_h .
\]
Only finitely many summands are nonzero. Each scalar quotient is
a Laurent polynomial in $\rho_i$, so the formula is regular at
$\rho_i=1$. At generic parameters it is the sum of the commutators
$M e_h-e_h M$ divided by $1-\rho_i^{-1}$ and hence satisfies
the bimodule Leibniz rule.

In particular, $\partial_i X_h=X_he_h$. The only nonzero
color-$i$ exponent of $X_h\mathsf A_h^{-1}$ is $-1$ at $h+L$.
It follows that
\[
 \partial_i(X_h+u_i^{-1}X_h\mathsf A_h^{-1})
    =X_h e_h-u_i X_h\mathsf A_h^{-1}e_{h+L}.
\]
Thus cancellation is equivalent to the shift relation
$e_{h+L}=u_i^{-1}\mathsf A_he_h$.
To check compatibility with the right action we use the root
commutation form
\[
 \mathsf A_h M\mathsf A_h^{-1}
       =\rho_i^{n_h(M)-n_{h+L}(M)}M .
\]
Together with the factor $\rho_i^{-n_h(M)}$ from $e_hM$, it gives
$\rho_i^{-n_{h+L}(M)}$, as required. The resulting screening
bimodule is free as a left module on one generator for each
allowed congruence class modulo $L$, since every step along the
chain is invertible.

This is the rank-one lattice construction of \cite{JLO}. To
realize the shift by a field between Fock modules we must restore
the arguments of the root factors in \eqref{qsc:root} and
specify the action on momentum sectors.

\subsubsection{Lifting rank-one cancellation to a residue equation}\label{qsc:rank-one-problem}

In this subsubsection we lift the lattice cancellation to a
residue equation between Fock modules. Commutation in distinct
colors will reduce the unknown oscillator pairing to one scalar
per degree and connected component. Cancellation in a single
color then determines that scalar.

We retain the root monomial \eqref{qsc:root} and the fields $B_j$,
but now leave the commutators in opposite degrees undetermined.
The weight oscillators commute in nonopposite degrees, and for
$n>0$ we write
\[
 [y_j[n],y_k[-n]]=B_{jk}(n)/n,\qquad B(n)\in\operatorname{GL}_{|I|}(K).
\]
Here $B(n)$ records the unknown weight pairing, whereas $B(q,t)$
in \eqref{quant:aa} is the symmetrized Cartan matrix.
The logarithmic root modes are $a_i[n]=\sum_j(C_n)_{ji}y_j[n]$,
where $C_n=C(q^n,t^n)$. By \eqref{qsc:root},
\[
 (C_n)_{ii}=p_i^n+p_i^{-n},\qquad
 (C_n)_{ji}=-\sum_{b\in M_{ji}}q^{bn}\quad(j\ne i).
\]
In particular $C_{-n}=C_n$ and $C_n$ is invertible over $K$.

For color $i$ the two possible spectral steps are $u=q_i^{-1}$
and $u=t$. On a sector of momentum $\mu$ we consider a
\emph{screening exponential} of the form
\[
 S(w)|_{\F_\mu}
 =E_\lambda w^{\ell(\mu)}
   \nn{\exp\!\left(\sum_{n\ne0}s[n]w^{-n}\right)},
 \qquad \ell(0)=0 .
\]
Each $s[n]$ is a linear combination of the $y_j[n]$.
The translation $E_\lambda$ identifies the oscillator polynomials
in $\F_\mu$ and $\F_{\mu+\lambda}$, sending $|\mu\rangle$ to
$|\mu+\lambda\rangle$ with coefficient one. In normal ordering
the translation stands to the left of all neutral zero modes.

We require the ratio of the two shifted screening fields in
normal ordering to equal the root monomial. The ratio identity
and its consequence for the oscillator modes are
\begin{equation}\label{qsc:ratio}
 S(uz)=\nn{R_i(z)S(u^{-1}z)},\qquad
 s[n]=\frac{a_i[n]}{u^{-n}-u^n}\quad(n\ne0).
\end{equation}
The zero-mode part of the ratio identity reads
$u^{2\ell(\mu)}=q^{2(\alpha_i,\mu)}$. To specify the exponent
itself, we impose the logarithmic normalization
\[
 \ell(\mu)\log u=(\alpha_i,\mu)\log q,\qquad
 \log(q_i^{-1})=-d_i\log q,\qquad \beta=\frac{\log t}{\log q}.
\]
For complex powers the multiplicative identity alone determines
$\ell(\mu)$ only up to an integer multiple of $\pi\mathrm i/\log u$.

The ratio identity makes sense on every momentum sector.
The powers of $w$ in $S(w)|_{\F_\mu}$ belong to
$\ell(\mu)+\mathbb Z$, so a term in $w^{-1}$ can occur only
when $\ell(\mu)$ is integral. We test the \emph{screening charge}
$Q=\Res_w S(w)\,dw$ on the entire zero-momentum module $\F_0$,
where $\ell(0)=0$. For a neutral field $U(z)$ the commutator
on this module is the difference
\[
 [U(z),Q]=U(z)|_{\F_\lambda}Q-Q\,U(z)|_{\F_0}.
\]
The two actions of $U(z)$ can have different zero-mode factors.
Their ratio enters the screening equation even though these
factors leave neutral contractions unchanged.

For a root centered at $a$, the endpoint with smaller label
has argument $p_i a$, since multiplication by $p_i$ increases
the spectral index. Thus the root that lowers $B_i(z)$ is
centered at $a=p_i^{-1}z$. The lowered monomial is
$M_i(z)=\nn{B_i(z)R_i(p_i^{-1}z)^{-1}}$. The screening equations to be tested are
\begin{equation}\label{qsc:twoterm}
 [B_j(z),Q]=0\quad(j\ne i),\qquad
 [B_i(z)+\gamma_i M_i(z),Q]=0,\quad \gamma_i\in K^\times .
\end{equation}
The second equation expresses the two-term cancellation for a
single color. In higher rank the full fundamental current
generally contains further summands.

Each vertex carries one candidate screening satisfying
\eqref{qsc:ratio} at its chosen step. We impose the first equation
of \eqref{qsc:twoterm} for every ordered pair of distinct
colors. At one chosen vertex of each connected component of the
Dynkin diagram we also impose the second equation, leaving
$\gamma_i$ unknown. The steps may be chosen independently.
In particular, the tests can use just the $+$ family
($u=q_i^{-1}$) or just the $-$ family ($u=t$).

We will recover the pairing \eqref{quant:yy}. In the present
notation its diagonal root--weight pairings and the weight pairing are
\begin{align}
 \widehat k_i(n)&=(q_i^n-q_i^{-n})(t^n-t^{-n}),&
 \widehat B(n)&=C_n^{-\mathsf T}\operatorname{diag}(\widehat k_i(n)).
 \label{qsc:pair}
\end{align}
Indeed, $C_n^{\mathsf T}H(q^n,t^n)=L(q^n)$ gives
$\widehat B(n)=(t^n-t^{-n})H(q^n,t^n)$.
For $x=w/z$ the contraction of the weight field $B_i(z)$ with
the inverse root of color $i$ at $w$ is the expansion at zero of
\begin{equation}\label{qsc:J}
 J_i(x)=\frac{(1-q_itx)(1-q_i^{-1}t^{-1}x)}
              {(1-p_ix)(1-p_i^{-1}x)}.
\end{equation}
We write $a_i[0]|_{\F_\mu}=(\alpha_i,\mu)$. With the
logarithmic normalization above, the two screening fields for
$u=q_i^{-1}$ and $u=t$, respectively, are
\begin{align}
 S_i^+(z)&=E_{-\beta\alpha_i/d_i}z^{-a_i[0]/d_i}
 :\!\exp\sum_{n\ne0}\frac{a_i[n]z^{-n}}{q_i^n-q_i^{-n}}\!:,
 \label{qsc:Splus}\\
 S_i^-(z)&=E_{\alpha_i}z^{a_i[0]/\beta}
 :\!\exp\left(-\sum_{n\ne0}
                  \frac{a_i[n]z^{-n}}{t^n-t^{-n}}\right)\!:.
 \label{qsc:Sminus}
\end{align}
The charges $Q_i^\pm=\Res_z S_i^\pm(z)\,dz$ act from $\F_0$
to $\F_{-\beta\alpha_i/d_i}$ and $\F_{\alpha_i}$, respectively.
The oscillator coefficients are rational over $K$. The
translations and spectral powers use the chosen logarithms.

We write $L_{\mathrm{ch}}$ for the additive group of allowed
formal momentum shifts. It contains $-\beta\alpha_i/d_i$ and
$\alpha_i$ for every $i$. Translation by $\lambda$ multiplies
the character $\varkappa_j$ by the phase $q^{2(\omega_j,\lambda)}$.
We assume that the weight-character map
\[
 \lambda\longmapsto\bigl(q^{2(\omega_j,\lambda)}\bigr)_{j\in I}
\]
is injective on $L_{\mathrm{ch}}$, so the full collection of
phases determines the momentum shift.

\Needspace{13\baselineskip}
\medskip
\noindent\textbf{Commutation in distinct colors.}
For a screening of color $i$ we denote by $\phi_j$ the scalar
acquired when the zero mode of $B_j$ passes the translation,
so $\varkappa_j E_\lambda=\phi_j E_\lambda\varkappa_j$.
The first equation of \eqref{qsc:twoterm} determines these
phases for $j\ne i$ and constrains the oscillator pairing.

\begin{lemma}\label{qsc:propagation}
In each positive degree $n$, the ratio identities
\eqref{qsc:ratio} and commutation in distinct colors leave one
free nonzero scalar $\lambda_{\Gamma,n}$ in the oscillator pairing
for each connected component $\Gamma$ of the Dynkin diagram.
More precisely,
\[
 B(n)C_n=C_n^{\mathsf T}B(n)=D_n,\qquad
 (D_n)_{ii}=\lambda_{\Gamma,n}(q_i^n-q_i^{-n})\quad(i\in\Gamma),
\]
where $D_n$ is diagonal. Conversely, every choice of
$\lambda_{\Gamma,n}\in K^\times$ gives trivial oscillator
contractions in distinct colors.
\end{lemma}
\begin{proof}
We put $x=w/z$ and write $F_j(x)$ and $G_j(x^{-1})$ for the
oscillator contractions in $B_j(z)S(w)$ and $S(w)B_j(z)$,
respectively. Both $F_j$ and $G_j$ have constant term one.
By \eqref{qsc:ratio}, for $n>0$,
\[
 [x^n]\log F_j(x)=\frac{(B(n)C_n)_{ji}}{n(u^n-u^{-n})},
 \qquad
 [x^n]\log G_j(x)=-\frac{(C_n^{\mathsf T}B(n))_{ij}}{n(u^n-u^{-n})}.
\]
The signs differ because the oscillator indices of the
screening in the two contractions are $-n$ and $n$.
After the common normally ordered product has been factored
out, the scalar difference of the radial expansions is
$D_j(x)=\phi_j F_j(x)-G_j(x^{-1})$.

A bilateral distribution $D$ gives the functional
$L_D(f)=\operatorname{Res}_x D(x)f(x)\,dx$ on $K[x^{\pm1}]$.
Testing all Laurent monomials detects every coefficient of $D$.
After division by the neutral symbol of $B_j(z)$, the remaining
oscillator symbol is $\exp(\sum_{\nu\ne0}U_\nu x^\nu)$, where
$U_\nu$ denotes the commuting symbol of $s[-\nu]z^\nu$.
By \eqref{qsc:ratio} each $U_\nu$ is a
nonzero linear form in the variables of its own oscillator degree.
The disjoint sets of variables make these forms algebraically
independent. The polynomial realization of the Fock module
detects the normal symbol. Indeed, in any finite set of oscillator
degrees the positive modes act as independent partial derivatives
after an invertible linear change of variables. Testing a
normally ordered operator first on $1$ and then on monomials of
increasing degree recovers every derivative coefficient. Applying
this argument degreewise justifies coefficient comparison in the
completed exponential.

For $j\ne i$, the coefficients of powers of $U_1$ and $U_{-1}$
now give $L_{D_j}(x^m)=0$ for every integer $m$. Hence $D_j=0$.
Comparison of constant terms gives $\phi_j=1$, and the positive
and negative powers give $F_j=G_j=1$. Thus the two logarithmic
coefficient formulas imply that $BC_n$ and $C_n^{\mathsf T}B$
are diagonal, where $B=B(n)$. Their diagonal entries agree,
since the $i,i$ entry of $C_n^{\mathsf T}(BC_n)=(C_n^{\mathsf T}B)C_n$
contains the same nonzero factor $(C_n)_{ii}$ on both sides.
We write $k_i(n)$ for the common diagonal entries and
$L_i=q_i^n-q_i^{-n}$. Since $B$ and $C_n$ are invertible,
$k_i(n)\ne0$. On an edge $(i,j)$ the deformed
symmetrizer obeys $L_i(C_n)_{ij}=L_j(C_n)_{ji}$. Indeed a single
edge has equal symmetrizers, and on a bond of multiplicity $r=2,3$
the identity reduces to $(X-X^{-1})[r]_X=X^r-X^{-r}$ with
$X=q^n$ in the minimal normalization. The $i,j$ entry of
$C_n^{\mathsf T}D_n=D_n C_n$ now reads
\[
     k_j(n)(C_n)_{ji}=k_i(n)(C_n)_{ij}.
\]
The edge entries are nonzero at generic parameters. Division gives
$k_i(n)/L_i=k_j(n)/L_j$. The quotient is therefore constant
on each connected component. Conversely, for any nonzero
$\lambda_{\Gamma,n}$ on each component, the displayed $D_n$
satisfies $C_n^{\mathsf T}D_n=D_n C_n$. Hence $B=D_n C_n^{-1}$
gives $BC_n=C_n^{\mathsf T}B=D_n$. Both oscillator contractions
in distinct colors are then trivial.
\end{proof}

\Needspace{17\baselineskip}
\medskip
\noindent\textbf{Cancellation in one color.}
We now use the second equation of \eqref{qsc:twoterm} to determine
the remaining scalar on a component. For each of $B_i(z)$ and
$M_i(z)$ we compare the products with $S(w)$ in the two radial
orders. As in the preceding proof we remove the common normally
ordered product and retain the translation phases. We denote
the resulting scalar differences by $D_H(x)$ and $D_L(x)$,
respectively, with $x=w/z$ and the coefficient $\gamma_i$ left
outside $D_L$. We use the formal delta distribution
$\delta(v)=\sum_{m\in\Z}v^m$.

\begin{lemma}\label{qsc:contact}
In addition to the hypotheses of Lemma~\ref{qsc:propagation},
we assume the two-term equation at the vertex $i$. Then
$D_H$ and $D_L$ are nonzero scalar multiples of $\delta(x/\xi)$
and $\delta(x/\eta)$, respectively, where
\[
       \xi=u^{-1}p_i^{-1},\qquad \eta=up_i^{-1}.
\]
In the ordered product $B_i(z)S(w)$ the oscillator contraction
and translation phase are
\[
       F(x)=\frac{1-\xi x}{1-\xi^{-1}x},\qquad \phi=\xi^{-2}.
\]
\end{lemma}
\begin{proof}
We write $F=F_i$ and $\phi=\phi_i$. The denominators in
\eqref{qsc:ratio} have opposite signs in degrees $n,-n$, and
Lemma~\ref{qsc:propagation} gives equal diagonal pairings in
both orders. Thus $G_i=F_i^{-1}$.

We first determine the supports of the scalar differences
and show that no derivatives of delta distributions occur.
For a Laurent polynomial $f$ we write
\[
 L_H(f)=\Res_x D_H(x)f(x)\,dx,\qquad
 L_L(f)=\Res_x D_L(x)f(x)\,dx.
\]
By \eqref{qsc:ratio} the inverse root in $M_i(z)$ subtracts
$\sum_{\nu\ne0} U_\nu\delta_\nu^{\rm sh}$ from the screening
exponent, where $\delta_\nu^{\rm sh}=\eta^\nu-\xi^\nu$.
Comparing coefficients in the independent variables $U_\nu$
in the two-term equation gives
\begin{equation}\label{qsc:moments}
  L_H\big(P((x^\nu)_\nu)\big)+
  \gamma_i L_L\big(P((x^\nu-\delta_\nu^{\rm sh})_\nu)\big)=0
\end{equation}
for every polynomial $P$ in finitely many independent variables $X_\nu$.

To isolate one functional, we use a polynomial relation between
$x$ and $x^2$ that holds under just one of the two substitutions
in \eqref{qsc:moments}.
The polynomial $P=X_2-(X_1+\delta_1^{\rm sh})^2+\delta_2^{\rm sh}$ vanishes under the second
substitution. Under the first it becomes $-2\delta_1^{\rm sh}(x-\xi)$, since
$\delta_2^{\rm sh}=\delta_1^{\rm sh}(\eta+\xi)$. Multiplying $P$ by arbitrary polynomials in
$X_1,X_{-1}$ shows that $L_H$ annihilates the entire ideal
$(x-\xi)$ in the Laurent ring. Conversely, $X_2-X_1^2$ vanishes
under the first substitution and becomes $2\delta_1^{\rm sh}(x-\eta)$ under
the second. Multipliers in $X_{\pm1}+\delta_{\pm1}^{\rm sh}$ now show that $L_L$
annihilates $(x-\eta)$. Each quotient is one-dimensional, so the
functionals are scalar multiples of point evaluations. This
excludes all positive-order derivatives of the delta distribution.

We have $D_H(x)=\phi F(x)-F(x^{-1})^{-1}$. Its constant
term is $\phi-1$, so $D_H(x)=(\phi-1)\delta(x/\xi)$.
Comparing positive and negative powers of $x$ gives
\[
 F(x)=\frac{1-\phi^{-1}x/\xi}{1-x/\xi},\qquad
 F(x)^{-1}=\frac{1-\phi\xi x}{1-\xi x}.
\]
If $\phi=1$, the first formula gives $F=1$. Its logarithmic
coefficients would force every $k_i(n)$ to vanish, contrary to
invertibility. For $\phi\ne1$, the product of the two displayed
rational functions must equal one. Comparison of the linear
coefficients gives $\phi=\xi^{-2}$, hence
$F(x)=(1-\xi x)/(1-\xi^{-1}x)$. Since $D_H$ is nonzero,
cancellation in \eqref{qsc:moments} with $P=1$ forces $D_L$
to be nonzero as well.
\end{proof}

\Needspace{14\baselineskip}
\medskip
\noindent\textbf{Determination of the momentum shifts.}
We have determined the translation phase at a tested vertex.
We next ask which condition fixes the momentum shift at
\emph{every} vertex once the oscillator pairing is known.
For a weight field and a screening we say that the two radial
expansions are \emph{compatible} if, after the common normally
ordered product is removed, the scalar factors including the
translation phases are the expansions at zero and infinity of
one rational function of $x$.

\begin{lemma}[Charged normalization]\label{qsc:charged-normalization}
For the pairing \eqref{qsc:pair}, the fields
\eqref{qsc:Splus}--\eqref{qsc:Sminus} satisfy the ratio identity
\eqref{qsc:ratio}. Their phases in distinct colors are one, and
their same-color phases are $t^{-2}$ and $q_i^2$, respectively.

For each step we impose the ratio identity on all input
sectors with the logarithmic normalization
$\ell(\mu)\log u=(\alpha_i,\mu)\log q$. Under the injectivity
assumption on $L_{\mathrm{ch}}$, compatibility of the two radial
expansions with every weight field and the normalization of
the translations on highest vectors then determine the
screening field uniquely.
\end{lemma}
\begin{proof}
For $k_i=\widehat k_i(n)$ the symmetrizer identity gives
$C_n^{\mathsf T}\operatorname{diag}(k)=\operatorname{diag}(k)C_n$.
Consequently $\widehat B(n)$ is symmetric and invertible and
gives the oscillator action in the polynomial realization of
each Fock module.
Substituting \eqref{qsc:pair} into the coefficient formulas in
the proof of Lemma~\ref{qsc:propagation} gives trivial factors in
distinct colors. In the same color the coefficient of $x^n$
in the logarithm of the first factor is
\[
 \frac{\widehat k_i(n)}{n(u^n-u^{-n})}
   =\frac{\xi^{-n}-\xi^n}{n}.
\]
Thus this factor is $F(x)$ of Lemma~\ref{qsc:contact}.
The reverse factor, written as a rational function of $x$, is
$F(x^{-1})^{-1}=\xi^{-2}F(x)$.

Compatibility therefore requires $\phi_j=1$ for $j\ne i$ and
$\phi_i=\xi^{-2}$. For $u=q_i^{-1}$ this last phase is $t^{-2}$,
and for $u=t$ it is $q_i^2$. Since
$\phi_j=q^{2(\omega_j,\lambda)}$, the shifts
$-\beta\alpha_i/d_i$ and $\alpha_i$ give exactly these phases.
Injectivity of the weight-character map on $L_{\mathrm{ch}}$
makes each shift unique.

The oscillator part of \eqref{qsc:ratio} gives the oscillator
exponents in \eqref{qsc:Splus}--\eqref{qsc:Sminus}.
Substituting $\log u=-d_i\log q$ and $\log u=\beta\log q$
in the logarithmic normalization gives, respectively,
$\ell(\mu)=-(\alpha_i,\mu)/d_i$ and
$\ell(\mu)=(\alpha_i,\mu)/\beta$.
The coefficient one on highest vectors fixes the remaining
scalar on each sector. We thus recover the charged screenings
of \cite{FR} with the root field of vacuum value one.
\end{proof}

\begin{lemma}[The two-term residue]\label{qsc:charged-two-term}
The fields \eqref{qsc:Splus}--\eqref{qsc:Sminus} satisfy
\eqref{qsc:twoterm} with $\gamma_i=p_i^2$ at every color.
\end{lemma}
\begin{proof}
The only factor of color $i$ in $M_i(z)$ is the normally ordered
inverse of $B_i(p_i^{-2}z)$. Its phase is $\phi^{-1}$ and its
contraction is $F(p_i^2x)^{-1}$, with a pole at
$x=\eta=(p_i^2\xi)^{-1}$. Thus the two scalar differences are
\[
 D_H(x)=(\phi-1)\delta(x/\xi),\qquad
 D_L(x)=(\phi^{-1}-1)\delta(x/\eta).
\]
At the argument $p_i^{-1}z$, \eqref{qsc:ratio} gives
$S(\eta z)=\nn{R_i(p_i^{-1}z)S(\xi z)}$. Consequently
\[
       \nn{M_i(z)S(\eta z)}=\nn{B_i(z)S(\xi z)} .
\]
The measure $dw$ gives
$\Res_w\delta(w/(\xi z))\,dw=\xi z$ and the corresponding
factor $\eta z$ for the second term. The residues cancel
precisely when
\[
 \xi(\phi-1)+\gamma_i\eta(\phi^{-1}-1)=0.
\]
Since $\phi=\xi^{-2}\ne1$, this gives
$\gamma_i=\xi\phi/\eta=1/(\xi\eta)=p_i^2$.
Equivalently,
$p_i^2 M_i(z)=\nn{B_i(z)A_i(p_i^{-1}z)^{-1}}$.
Thus the coefficient of the lowered monomial is one when it is
written with the inverse of $A_i$.
\end{proof}

\Needspace{34\baselineskip}
The preceding lemmas separate the determination of the pairing
on a connected component from the normalization of each
screening on that component.

\begin{theorem}[Reconstruction from charged rank-one tests]
\label{qsc:kernel}
We normalize the positive integer symmetrizers to be relatively
prime on each connected component of the finite Dynkin diagram.
We assume that the matrix $B(n)$ in $[y_j[n],y_k[-n]]=B_{jk}(n)/n$
is invertible for every $n>0$.
\begin{enumerate}
\item \textup{\textbf{Determination of the oscillator pairing.}}
For each color $i$ we assume that a screening exponential $S_i$
satisfies \eqref{qsc:ratio} with either $u=q_i^{-1}$ or $u=t$.
On the whole zero-momentum Fock module its screening charge
$Q_i=\Res_w S_i(w)\,dw$ intertwines every $B_j(z)$ with $j\ne i$.
At one chosen vertex $i$ in each connected component we also
assume that for some $\gamma_i\in K^\times$ the charge $Q_i$
intertwines the two-term field
\[
 B_i(z)+\gamma_i M_i(z),\qquad
 M_i(z)=\nn{B_i(z)R_i(p_i^{-1}z)^{-1}}.
\]
Then for every $n>0$,
\[
 B(n)=\widehat B(n)=(t^n-t^{-n})H(q^n,t^n).
\]
The contraction of $B_j(z)$ with the inverse root of color $i$
at $w$, in that order, is $J_i(w/z)^{\delta_{ij}}$ with $J_i$
as in \eqref{qsc:J}. At each chosen vertex the same-color
phase is $(u^{-1}p_i^{-1})^{-2}$ and $\gamma_i=p_i^2$.

\item \textup{\textbf{Existence and uniqueness of normalized screenings.}}
For this pairing both steps give screenings at every vertex.
The fields \eqref{qsc:Splus}--\eqref{qsc:Sminus} satisfy
\eqref{qsc:ratio} and both equations in \eqref{qsc:twoterm}
with $\gamma_i=p_i^2$ at every color.

For uniqueness we assume that the weight-character map is
injective on $L_{\mathrm{ch}}$. We impose \eqref{qsc:ratio}
on every input sector with $\ell(\mu)\log u=(\alpha_i,\mu)\log q$.
For each step there is then a unique screening exponential
whose radial expansions with every weight field are compatible
and whose translation has coefficient one on highest vectors.
\end{enumerate}
\end{theorem}
\begin{proof}
At the chosen vertex of a connected component of the finite Dynkin
diagram, the two possible values of $\xi$ are $t$ and $q_i^{-1}$.
The oscillator contraction with $S$
has logarithmic coefficient $k_i(n)/(n(u^n-u^{-n}))$ at $x^n$,
whereas Lemma~\ref{qsc:contact} gives
$(\xi^{-n}-\xi^n)/n$. For either step this yields
$k_i(n)=(q_i^n-q_i^{-n})(t^n-t^{-n})$. Lemma~\ref{qsc:propagation}
therefore fixes $\lambda_{\Gamma,n}=t^n-t^{-n}$ throughout the
Dynkin component. Solving $C_n^{\mathsf T}B(n)=D_n$ gives
\eqref{qsc:pair}. The negative root exponent gives
$\log J_i(x)=-\sum_{n>0}k_i(n)x^n/n$, hence \eqref{qsc:J}.

At a chosen vertex Lemma~\ref{qsc:contact} gives the phase.
The residue calculation in Lemma~\ref{qsc:charged-two-term}
uses only this phase, the contractions and the ratio identity
on $\F_0$, so it forces $\gamma_i=p_i^2$ there.
This proves part~(1). Lemmas~\ref{qsc:charged-normalization}
and~\ref{qsc:charged-two-term} give part~(2).
\end{proof}

For example, on a multiple bond the short and long colors $s,l$
satisfy $c_{sl}=-r$, $c_{ls}=-1$, with $r=2$ or $3$. The tests
in distinct colors give $k_l(n)=[r]_{q^n}k_s(n)$. Once the
short-root test fixes $k_s(n)$, multiplication by $[r]_{q^n}$
replaces the factor $q^n-q^{-n}$ by $q^{rn}-q^{-rn}$. Starting
at the long vertex and dividing by $[r]_{q^n}$ recovers the
same pairing. Either endpoint thus suffices.

The momentum shift of a screening at an untested vertex $i$
can still vary. Replacing $E_\lambda$ by
$E_{\lambda+\alpha_i}$ preserves the phases in every other color
and multiplies the same-color phase by $q^{2d_i}$. It also
preserves the zero-mode ratio on the input sector, since the
translation stands to the left in normal ordering. Compatibility
as in Lemma~\ref{qsc:charged-normalization}, or the two-term
equation at that vertex, fixes the momentum shift.

\Needspace{6\baselineskip}
The momentum shift is already visible in degree one.
The residues $Q_i^+$ and $Q_i^-$ send $y_i[-1]|0\rangle$ to
$(t-t^{-1})|{-\beta\alpha_i/d_i}\rangle$ and
$-(q_i-q_i^{-1})|{\alpha_i}\rangle$, respectively. Neutral
mutations preserve each momentum sector. A character of the
group of momentum shifts rescales the translations while fixing
all neutral operators. This is why the coefficient of the
translation on highest vectors must also be specified.

To identify the screening derivations on the two classical branches,
we express the residue calculation in the Miura variables $Y_j$. The scalar relating
$Y_j$ and $B_j$ is the same on the input and target sectors,
so the residue calculation gives
\[
 [Y_i(z),Q_i^\pm]
       =(\phi_i^\pm-1)\,\xi_i^\pm z
          :\!Y_i(z)S_i^\pm(\xi_i^\pm z)\!: .
\]
Here $(\xi_i^+,\phi_i^+)=(t,t^{-2})$ and
$(\xi_i^-,\phi_i^-)=(q_i^{-1},q_i^2)$.
We first divide the commutator by $\phi_i^\pm-1$. For $Q_i^+$
at $t=1$ and $Q_i^-$ at $q=1$, the corresponding $\xi_i^\pm$
specializes to one. On $\F_0$ the spectral power is $z^0$ and the
oscillator denominator involves only the parameter held fixed,
$q$ for the first family and $t$ for the second. We write $s_i^\pm(z)$
for the specialized symbol of $zS_i^\pm(z)$, retaining the target
momentum as a label of the screening module. The resulting
derivation sends $Y_j(z)$ to $\delta_{ij}Y_j(z)s_i^\pm(z)$.

Substituting $q_i z$ in the $+$ ratio identity and $tz$ in the
$-$ identity gives the two shift relations. The factors $q_i^2$
and $t^2$ from the leading $z$ cancel the vacuum normalization
of $R_i=p_i^2A_i$ on the respective fibers. Thus
\[
     s_i^+(q_i^2z)=A_i(q_iz)^{-1}s_i^+(z),\qquad
     s_i^-(t^2z)=A_i(tz)s_i^-(z).
\]
With the spectral arguments of the chosen chart, these formulas
on the generators and the two shift relations agree with the
simple-root variations of the Miura flag at fixed Steinberg
connection \cite{Miura,CW}. The classical screening equations
therefore express invariance under changes of the initial flag
that preserve the coefficients of the normalized difference
equation.

How much of this reconstruction would be possible using only
neutral products and their two classical limits? For each radial
order separately we can compare the scalar contractions arising
from two different pairings. The resulting ambiguity explains
the role of the charged residue equation.

\begin{proposition}[Ambiguity of the neutral contractions]
\label{qsc:ambiguity}
There exist distinct generic oscillator pairings with the same
labelled root monomials, normally ordered ratio identities and
first-order Poisson brackets at $t=1$ and $q=1$. For each pair
of neutral Miura monomials at independent spectral arguments,
the change of pairing multiplies the two ordered contractions
by the expansions of a common rational factor at zero and
infinity, respectively. The two pairings need not satisfy the
same charged two-term residue equation.
\end{proposition}
\begin{proof}
For $X=q^n$ and $T=t^n$, the diagonal entries of $C_n$ are
$X^{d_i}T^{-1}+X^{-d_i}T$. Multiplication of $\widehat B(n)$ in
\eqref{qsc:pair} by
$1+c(X-X^{-1})^2(T-T^{-1})^2\det C_n$,
$c\in\mathbb Z$, gives a generically invertible form,
and the change vanishes to higher order at both $t=1$ and $q=1$. The determinant
cancels the inverse matrix, so the change of every matrix entry is
a finite integral Laurent polynomial. It is symmetric under
$(X,T)\mapsto(X^{-1},T^{-1})$ and its coefficient sum is zero.
Exponentiation of its contribution to a logarithmic contraction gives
a rational multiplier $P(x)=\prod_\rho(1-\rho x)^{-b_\rho}$
for the ordered contraction, with
$b_\rho=b_{\rho^{-1}}$ and $\sum b_\rho=0$. Pairing inverse
monomials gives $P(x^{-1})=P(x)$. Thus the multiplier in the
reverse order is the expansion at infinity of the same rational
function. This holds for each pair of factors at its full
argument ratio and hence for products with any spectral shifts.

The momentum shifts and the mode relation \eqref{qsc:ratio}
remain unchanged. For $c\ne0$ the diagonal value $k_i(1)$
changes, while contractions in distinct colors remain trivial.
Theorem~\ref{qsc:kernel} therefore rules out the two-term
residue identity for the modified pairing.
\end{proof}

\Needspace{16\baselineskip}
The table relates the screenings on each branch to the conventions
of Section~\ref{sec:torus}.
\begin{center}
\begingroup\small
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.24\textwidth}
 >{\raggedright\arraybackslash}p{0.34\textwidth}
 >{\raggedright\arraybackslash}p{0.34\textwidth}@{}}
\toprule
Convention & $t=1$ branch & $q=1$ branch\\
\midrule
Poisson divisor & $t=1$ & $q=1$\\
Parameter held fixed & $q$ & $t$\\
Weight-field argument & $q^k a$ & $t^{-k}a$\\
Torus parameter $v$ & $t^{-1}$ & $q$\\
Regular screening & $Q_i^+$ & $Q_i^-$\\
Universal $q$-Wronskian & Automorphism-twisted in $\widetilde G$ ($\varsigma=1$ in simply laced type) & Untwisted in the connected group $G$ of the given Cartan type\\
\bottomrule
\end{tabular}
\endgroup
\end{center}
Here $k$ is the spectral index and $a$ the remaining spectral argument from
Section~\ref{atlas:sec:depth}. The geometric shift $\mathfrak{q}$ is
independent of $q$ and $t$ and hence of the torus parameter $v$.
On each branch a \emph{screened} field intertwines the family
regular at the corresponding classical limit. A \emph{doubly
screened} field intertwines both $Q_i^+$ and $Q_i^-$ for every
simple root $i$.

\Needspace{7\baselineskip}
\subsubsection{Fundamental fields and their normalization}\label{qsc:fundamental-normalization}

In this subsubsection we relate the fundamental fields to the
Steinberg coordinates. We illustrate the normalization in rank
one and compare the two classical limits in type $B_2$.

A coordinate on the Steinberg section is a coefficient of the
normalized difference equation determined by the universal
$q$-Wronskian. Its pullback under the Miura map is a fundamental
character in the ratios of principal minors. On the $t=1$
branch we seek a doubly screened field $T_i(z)$ specializing
to that character. Its highest term is $Y_i(z)$ with coefficient
one and no logarithmic derivatives.

The same fields $T_i$ are regular at $q=1$. Their reductions
and the allowed spectral shifts of these reductions generate
the kernel of the classical screening derivations as a
differential algebra. To recover the prescribed folded character
at each node we may need to add lower-weight terms to $T_i$
before specialization. These corrections preserve both families
of screening equations.

We construct lower terms by multiplying successively by shifted
inverse root monomials and imposing cancellation of the
corresponding residues. Alternatively, we extract a prescribed
Laurent coefficient from a normalized product of fields.
A multiple pole can introduce logarithmic derivatives of root
fields. Adding a lower-weight term that satisfies the same
screening equations and vanishes at the chosen specialization
leaves the classical character unchanged. Thus the character
alone need not determine its lift.

In rank one we write $B=B_1$ for the weight field of vacuum
value one. With $p=q/t$ and $P=p^2$,
Lemma~\ref{qsc:charged-two-term} gives the doubly screened
expression $B(z)+p^2\nn{B(P^{-1}z)^{-1}}$. Since $Y=p^{-1}B$,
\[
 p^{-1}\bigl(B(z)+p^2\nn{B(P^{-1}z)^{-1}}\bigr)
     =Y(z)+\nn{Y(P^{-1}z)^{-1}} .
\]
The right side is the rank-one current in the normalization
of \cite[\S5.1.1]{FR}.

In type $B_2$ the five-term fundamental field for the long
root contains a term with two short-root weight factors
$Y_s(a)$ and $Y_s(aq^{-2})$. Their argument ratio is $x=q^{-2}$.
Lowering the second factor inserts the inverse root centered
at $p_s^{-1}aq^{-2}$. Its contraction with the first factor is
therefore $J_s(p_s^{-1}x)$, where $p_s=q/t$. By \eqref{qsc:J},
\[
 J_s(q^{-1}t x)\big|_{x=q^{-2}}
 =\left.\frac{(1-q^{-2}x)(1-t^2x)}
                 {(1-x)(1-q^{-2}t^2x)}\right|_{x=q^{-2}}
 =\frac{(1+q^{-2})(1-q^{-2}t^2)}{1-q^{-4}t^2}.
\]
This middle coefficient of the five-term field agrees with
\cite{Assakaf,bp}. It specializes to one at $t=1$ and two at
$q=1$ with the other parameter held fixed.

\section{Fundamental currents and poles of their normalized products}\label{qsc:fusions}

In this section we construct screened fields that recover the
fundamental characters, the pullbacks of the Steinberg coordinates
under the classical Miura map. We first describe the screening
equations at the two classical limits and specify the fields
used on each branch.

For the fundamental currents on the $t=1$ branch we then ask
when a Laurent coefficient of a product of two currents gives
a third fundamental current. Individual terms of the normalized
product can have poles that cancel in the sum. We determine the
order of a pole of the full product and give a sufficient condition
for the pole to be simple with a nonzero multiple of a shifted
fundamental current as its coefficient. We also compute the shift
and the scalar.

\subsection{Normal symbols and dominance after spectral specialization}

In this subsection we describe how to record the arguments of
the weight and root fields in a normally ordered expression.
We distinguish the projection of their exponents from the
specialization of the field itself. This distinction allows us
to use the classical screening equations even when several
arguments coincide in the limit.

The variables $X,V$ record the powers of $q,t^{-1}$, respectively.
We represent the factor $Y_i(q^rt^{-s}z)$ by the exponent vector
$X^rV^se_i$. Here $r$ and $s$ are spectral indices. The
corresponding labels in Section~\ref{atlas:sec:depth} are $-r$
on the $t=1$ branch and $-s$ on the $q=1$ branch.
In the convention of \eqref{quant:frkernel}, the matrix of spectral
root exponents is $C(X,V)=C(q,t)|_{q=X,\,t=V^{-1}}$. Its columns are
\begin{equation}\label{qsc:spectralC}
 C(X,V)e_i=(X^{d_i}V+X^{-d_i}V^{-1})e_i
        -\sum_{l\ne i}[-c_{li}]_Xe_l,\qquad C_q(X)=C(X,1).
\end{equation}
The matrix is invertible over $\mathbb Q(X,V)$. We encode a finite
integer array $(n_{i,a,b})$ by the vector of Laurent polynomials
$n(X,V)=\sum_{i,a,b}n_{i,a,b}X^aV^be_i$. Its inverse-root product
is $A^{-n}(z)=:\!\prod_{i,a,b}A_i(q^at^{-b}z)^{-n_{i,a,b}}\!:$,
with $A_i(z)=p_i^{-2}R_i(z)$ as in Section~\ref{sec:currents}.
If a monomial has exponent array $m$, multiplication
by $A^{-n}$ in normal ordering gives the array $m-C(X,V)n$.
The entries of $n$ may have either sign.

The projections of a weight exponent array $m$ are $m(X,1)$
on the $t=1$ branch and $m(1,V)$ on the $q=1$ branch. In each
projection we add exponents at equal colors and equal remaining
spectral positions. A projected monomial is \emph{dominant} if
all these sums are nonnegative. In either projection a root of
color $l$ centered at index $r$ has two endpoints in that color,
at $r-\ell_l$ and $r+\ell_l$. Here $\ell_l=d_l$ on the $t=1$
branch and $\ell_l=1$ on the $q=1$ branch.

For example, the monomial $\nn{Y_i(z)Y_i(tz)^{-1}}$ has exponent
array $(1-V^{-1})e_i$. Its image at $V=1$ is the zero array,
so the monomial passes the dominance test. We retain both original
arguments and the full coefficient of the term. Specializing the
monomial itself at $t=1$ gives $1$. If a coefficient has a pole,
we may also need higher terms of the Taylor expansion. For instance,
with $D=z\partial_z$, we have in normal ordering
\[
 \left.\frac{\nn{Y_i(z)Y_i(tz)^{-1}}-1}{t-1}\right|_{t=1}
       =-\left.D\log Y_i(z)\right|_{t=1}.
\]
This elementary cancellation explains why derivatives enter
the class of expressions we consider.

\begin{definition}[Finite normally ordered expressions]\label{qsc:fieldclass}
\leavevmode
\par\noindent\textbf{Normal symbols.}
A \emph{finite normally ordered expression} over $K=\mathbb C(q,t)$
is a finite sum of normally ordered Laurent monomials in the
shifted $Y_i$, with coefficients polynomial over $K$ in their
positive-order logarithmic Euler derivatives. We allow no
independent functions of the Fock momenta. Only finitely many
shifts and derivative orders occur in any one expression.
The resulting field can have infinitely many nonzero Fourier
modes, and a single mode can contain infinitely many oscillator
monomials.
We call the expression a \emph{normal symbol} when discussing its
operator realization, and the exponential factor of a term its
\emph{normally ordered monomial}.

We call $D^a\log Y_i$ and $D^a\log A_i$, for $a\ge1$ and at the
indicated arguments, \emph{weight derivatives} and \emph{root
derivatives}, respectively. The jet of order $m$ of a field
consists of its value and its Euler derivatives of orders
$1,\ldots,m$. In an \emph{expression with root derivatives},
each exponential monomial differs from a specified reference
monomial by a finite product of root fields and their inverses,
and its polynomial coefficient involves only root derivatives.
For a fundamental current the reference monomial is its highest
term $Y_i(z)$.

\smallskip
\noindent\textbf{Screening equations.}
Unless another source is specified, we take the residue of
$S_i^\pm(z)$ on the entire zero-momentum Fock module. Thus
\[
 Q_i^\pm\colon\F_0\longrightarrow\F_{\lambda_i^\pm},
 \qquad \lambda_i^+=-\beta\alpha_i/d_i,\qquad
 \lambda_i^-=\alpha_i.
\]
For $\varepsilon\in\{+,-\}$ we write
$Q^\varepsilon=(Q_i^\varepsilon)_{i\in I}$. A neutral field $U$
is \emph{$Q^\varepsilon$-screened} if its modes satisfy
\[
 Q_i^\varepsilon U[n]_{\rm in}
       =U[n]_{\rm out}Q_i^\varepsilon
       \qquad (i\in I,\ n\in\mathbb Z).
\]
The subscripts $\mathrm{in}$ and $\mathrm{out}$ denote the
actions of $U[n]$ on the source and target of
$Q_i^\varepsilon$, respectively. A \emph{doubly screened}
field satisfies both families of equations. Screening \emph{in
color $i$} restricts the equations to that simple root.

On a given branch, \emph{screened} refers to all the equations
of the family regular there, $Q_i^+$ at $t=1$ and $Q_i^-$ at $q=1$.
For screened inputs of a product we use the same family of
charges and, for each charge, the same source and target for
every input.

\smallskip
\noindent\textbf{Regularity.}
A normal symbol is regular at a parameter divisor if, after
cancellation, each coefficient in the commuting oscillator
variables has no negative powers of a local parameter at the
generic point. A finite presentation is regular if its individual
normal symbols and scalar coefficients are integral separately.
For the action of a field on a Fock module we test regularity
on its matrix coefficients between fixed degrees. At $t=1$ or
$q=1$ we Taylor expand the shifted arguments before collecting
coincident terms. For a field of bounded valuation, multiplication
by a power of the local parameter clears any pole.
\end{definition}

The shift \(z\mapsto q^a t^{-b}z\) translates spectral indices
by \(a\) on the $t=1$ branch and by \(b\) on the $q=1$
branch. It preserves the chosen connected component of the spectral quiver precisely when this
translation preserves the allowed indices at each color. If a common dilation takes one spectral orbit to another,
applying it to every spectral argument identifies the corresponding
field spaces.

To pass from the screening equations to the classical Miura map,
we need the action of the classical screenings on jets. We
\emph{prolong} a screening by differentiating its action on the
weight variables. This also differentiates the screening
parameters. There is one free parameter for each orbit of the
screening shift in a given color, and its derivatives at the
different jet orders are independent (Lemma~\ref{app:sc-free}).

To describe the leading terms of the fundamental characters,
we use the usual order on finite weights. The finite weight of
a monomial with exponent array $m$ is
$\sum_l m_l(1,1)\omega_l$. A strictly lower weight is obtained
by subtracting a nonzero sum of simple roots with nonnegative
integral coefficients.

\begin{theorem}[Faithfulness and the classical screening kernel]\label{loc:finite-input}
In the charged Heisenberg realization of
Theorem~\ref{qsc:kernel} the following assertions hold for the
finite expressions of Definition~\ref{qsc:fieldclass}.
\begin{enumerate}
\item \textup{\textbf{Faithfulness.}}
The map from neutral normal symbols to fields is injective
over $K$. At the generic point of either classical divisor
the full Laurent expansion is also injective.

\item \textup{\textbf{Derivatives and shifts.}}
For either fixed sign, $D$ and the spectral shifts preserving
the chosen component of the spectral quiver preserve the fields
screened for that family on the component. A common dilation
$z\mapsto cz$, $c\in\mathbb C^\times$, identifies these fields
with those on the translated orbit. The character arguments
below are then dilated by the same $c$.

\item \textup{\textbf{Target modules.}}
Each screening translates the input momentum by its charge.
The target Fock module is torsion-free coefficientwise over the
corresponding complete discrete valuation ring.

\item \textup{\textbf{First nonzero coefficient.}}
On either branch, $\varpi$ denotes a uniformizer and $k$ the
residue field. We work on the chosen component of the spectral
quiver. We assume that $F$ has bounded valuation and
intertwines all charges of the family regular on this branch.
For any $r\in\mathbb Z$ such that $\varpi^{-r}F$ is integral
with nonzero reduction, we have
\[
 \overline{\varpi^{-r}F}\in
 k[D^a\chi_i(\alpha z)\mid i\in I,\ \alpha\in L_i,\ a\ge0].
\]
Here $\chi_i$ is the normalized fundamental character of the
branch. The allowed shifts $L_i$ at color $i$ on the chosen
component are powers of $q$ at $t=1$ and of $t^{-1}$ at $q=1$.

\item \textup{\textbf{Classical screening kernel.}}
At jet order $m$, the common kernel of the prolonged classical
screenings is the polynomial algebra in the character jets
$D^a\chi_i(\alpha z)$ with $\alpha\in L_i$ and $0\le a\le m$.
Each $\chi_i$ has highest monomial $Y_i$ with coefficient one.
All its other finite weights are strictly below $\omega_i$.
\end{enumerate}
\end{theorem}
\begin{proof}
Corollary~\ref{app:sc-faithful-generic} proves (1).
For (2), differentiation preserves the intertwiner equations,
and dilation multiplies the mode $F[n]$ by $c^{-n}$.
The translations of spectral indices described above determine
which shifts preserve the component. For (3), the target Fock
module has a free oscillator basis in each degree. In particular,
dividing an integral field by a common power of $\varpi$ preserves
the screening equations whenever the quotient is integral.

For (4) and (5), Lemmas~\ref{app:sc-free}
and~\ref{app:sc-independent} show that the divided operator
equations detect all coefficients of the classical screening
parameters. Lemma~\ref{app:chain-kernel} solves the equation
for one color by eliminating the weights along its chains.
Lemma~\ref{app:joint-highest} then determines the form of
the highest part of a common solution. Subtracting polynomials
in the character jets gives (5) in Lemma~\ref{mq:geojets},
and Lemma~\ref{mq:faithjets} applies this result to the first
nonzero coefficient in (4).
\end{proof}

\subsection{Fundamental fields and rational normalized products}
\label{qsc:normalized-products}

In this subsection we describe the support of the fundamental
currents on the $t=1$ branch and prove rationality of their
normalized products. We then explain how specialization affects
these products and which families of screened fields are
available on the two branches.

We state the support bounds first. The constructions in
Appendices~\ref{sec:fundamental} and~\ref{app:fundamental-residues}
establish these bounds and Theorem~\ref{loc:fundamental-existence}(1)
using Proposition~\ref{p:wick} and
Lemmas~\ref{qsc:principal} and~\ref{qsc:dominant}.
The proofs of these three results are independent of the
support bounds.

\Needspace{6\baselineskip}
\begin{proposition}[Support of the fundamental fields]\label{qsc:primitives}
The fundamental fields $T_i(z)$ constructed in
Appendix~\ref{sec:fundamental} are doubly screened. Each is
regular at $t=1$ with reduction $\chi_i(z)$ and has highest
term $Y_i(z)$ with coefficient one and no derivatives.
Each other term has normally ordered monomial \(Y_iA^{-n}\) for a finite signed
Laurent array \(n\) of root counts and a polynomial coefficient
in logarithmic root derivatives. Both arrays \(n(X,1)\) and
\(n(1,V)\) are nonnegative and nonzero. A root of color \(l\)
at \(q\)-degree \(r\) in \(n(X,1)\) has \(r+d_l\le0\)
relative to the input argument. Every root in \(n(1,V)\)
has strictly negative \(V\)-degree.
\end{proposition}

\begin{proof}
The proof at the end of Appendix~\ref{sec:fundamental}
applies the bounds of Appendix~\ref{fund:sec:support} to each
finite-type construction. They apply even to terms whose
coefficients vanish at a classical divisor.
\end{proof}

The two bounds on root positions serve different purposes.
In a product at $w/z=q^at^{-b}$ with $a>0$, the bound
$r+d_l\le0$ forces the first field to contribute its highest
term to every monomial with dominant projection at $V=1$.
The bound on the $V$-degrees constrains the $t$-shift of the pole.

\smallskip
\noindent\textbf{Normalized products.}
For fields at independent spectral arguments, $\mathcal N$ denotes
their ordered product under operator composition divided by the
scalar contractions of the reference monomials, one for each
pair of inputs in the given order. For the fundamental fields
these are the contractions of their highest terms. The remaining
scalar factors are the relative contractions of
\eqref{quant:relprod}. The \emph{product with contractions omitted}
multiplies the normal symbols with every contraction replaced by one.

We compare these products along a prime parameter divisor
$\mathfrak p$ of $(\mathbb C^\times)^2$. We write
$\mathcal O_{\mathfrak p}$ for the local ring at its generic
point, $k_{\mathfrak p}$ for the residue field and $\varpi$ for
a uniformizer. At $t=1$ or $q=1$ the other parameter remains
indeterminate. We first specialize the normal symbols.
For the oscillator action to specialize as well, the annihilation
operators must preserve the polynomial realization of the Fock
module over $\mathcal O_{\mathfrak p}$ with the momentum characters
adjoined as independent units.

\begin{proposition}[Rationality and specialization of normalized products]\label{p:wick}
The inputs form a finite list of expressions over $K$ with root
derivatives as in Definition~\ref{qsc:fieldclass}. Their spectral
arguments are independent.
\begin{enumerate}
\item \textup{\textbf{Rationality.}}
Each normally ordered oscillator monomial in $\mathcal N$ has
coefficient rational in $q,t$ and the arguments. The only possible
spectral poles on the torus lie on $1-\lambda z_b/z_a=0$, with
$\lambda$ a monomial in $q,t$. For fixed inputs their orders are
bounded uniformly over the oscillator monomials.

\item \textup{\textbf{A parameter divisor.}}
If the finite input presentations are regular at $\mathfrak p$,
the normal symbol of the normalized product is regular there.
Its reduction is the Wick product formed with the specialized
relative contractions and their root-shift derivatives.
The criterion for omitting these contractions is
\eqref{wick:eq:exact-specialization-test} below.
If in addition
\[
 \det C(q^n,t^n)\in\mathcal O_{\mathfrak p}^{\times}
                 \qquad(n\ge1),
\]
the specialized Wick formula also gives the reduction of the
action on this Fock module.

\item \textup{\textbf{The classical divisors.}}
At the generic point of $t=1$ or $q=1$, regularity of the fields
after cancellation suffices. The normalized product is regular
and reduces to the product of the reductions with contractions
omitted.
\end{enumerate}
\end{proposition}

\begin{proof}
For each choice of one term from each input,
formula~\eqref{quant:relprod} gives a finite product of rational
pairwise factors. Independent auxiliary shifts in the root
factors generate their logarithmic derivatives. The product rule
differentiates both the scalar contractions and the normally
ordered exponential. These operations increase orders only on
the same binomial spectral divisors. At fixed input and output
degrees the matrix coefficients of the remaining exponential are
Laurent polynomials in the arguments. Since the numbers of terms and
derivatives are finite, the pole bounds are uniform over the
oscillator monomials.

Every parameter monomial \(\lambda\) is a unit in
\(\mathcal O_{\mathfrak p}\). With the spectral arguments independent,
\(1-\bar\lambda z_b/z_a\) is nonzero in
\(k_{\mathfrak p}(z_1,\ldots,z_n)\). Thus every spectral denominator
is a unit for the parameter valuation, including after the
finitely many auxiliary-shift derivatives and evaluations.
Reduction therefore commutes with the finite Wick formula for
normal symbols. Under the determinant hypothesis in (2),
$C(q^n,t^n)^{-1}$ has integral entries for every $n>0$.
By \eqref{quant:yy} the coefficients of the annihilation
operators are then integral as well. At fixed input and output
degrees only finitely many oscillator terms contribute, so
evaluation of the symbol commutes with reduction.

The determinant hypothesis holds at the generic point of each
classical divisor, since further evaluation at $q=t=1$ gives
the nonzero determinant of the finite Cartan matrix.
On either classical divisor, $K_{\boldsymbol h,\boldsymbol k}$
in \eqref{eq:finitekernel} vanishes identically with the auxiliary
root shifts still independent. Each reduced relative contraction
is the constant function one and all its positive-order
root-shift derivatives vanish. This proves (3) for regular
presentations.

If the field is regular only after cancellation of apparent
parameter poles, we first collect the Taylor expansions of its
normal symbols. The Heisenberg multiplication is integral
coefficientwise, all oscillator commutators reduce to zero, and
the normalizing contraction of the reference monomials reduces to one. Hence the product of the collected expansions has the same
reduction with contractions omitted.
\end{proof}

In type $A_1$, for example, normalization cancels the only
contraction in $Y_1(z)Y_1(w)$. The resulting normal symbol
$\nn{Y_1(z)Y_1(w)}$ is regular along $q=\mathrm i t$.
On $\F_0$, the constant term of
$\mathcal N(Y_1(z),Y_1(w))x_{1,1}$ in the Fock variables is
\[
 b_1^2(z^{-1}+w^{-1})
       \frac{(t-t^{-1})(q-q^{-1})}{q/t+t/q}.
\]
This matrix coefficient has a simple pole along that divisor.

In Lemmas~\ref{wick:lem:specialized-contractions}
and~\ref{wick:lem:laurent-specialization}, regularity and
reduction at an arbitrary divisor refer to normal symbols.
We first determine when a single relative contraction
specializes to one. In this calculation $v=w/z$ denotes the
independent ratio of two arguments, distinct from the torus
parameter used in Section~\ref{sec:torus}. A bar denotes
reduction at $\mathfrak p$.

\Needspace{5\baselineskip}
\begin{lemma}[The specialization criterion for omitting contractions]
\label{wick:lem:specialized-contractions}
For two elementary normally ordered terms, a relative
contraction has the form
\(R(v)=\prod_{a,b}(1-vq^at^b)^{-m_{ab}}\).
For every attained value \(\lambda\in k_{\mathfrak p}^\times\), its
collected exponent is
\[
 M_\lambda=\sum_{\bar q^a\bar t^b=\lambda}m_{ab}.
\]
Then
\[
 \bar R(v)=\prod_\lambda(1-\lambda v)^{-M_\lambda},
 \qquad
 \bar R(v)=1\ \Longleftrightarrow\quad
 M_\lambda=0\quad\hbox{for every }\lambda.
\]
The latter condition is equivalent to
\[
 \sum_{a,b}m_{ab}\bar q^{an}\bar t^{bn}=0
                  \quad\hbox{for every }n\ge1.
\]
For two regular derivative-free presentations, we assume that
the products of specialized normal monomials are linearly
independent over $k_{\mathfrak p}(v)$. Then the normalized
product specializes to the product with contractions omitted
if and only if all $M_\lambda$ vanish for each pair of terms
with nonzero specialized scalar coefficients.
\end{lemma}

\begin{proof}
Equal parameter monomials give equal binomial factors and their
integer exponents add. Distinct values of \(\lambda\) give
distinct linear prime factors in \(k_{\mathfrak p}[v]\), proving the first
equivalence by unique factorization. Since \(\bar R(0)=1\),
\[
 \log\bar R(v)=\sum_{n\ge1}\frac{v^n}{n}
                              \sum_\lambda M_\lambda\lambda^n.
\]
Characteristic zero proves the second equivalence. Independence
of the specialized normal monomials allows comparison term by term.
A pair with zero specialized scalar coefficient contributes zero.
\end{proof}

For root derivatives, a finite formula gives the exact criterion
without an independence assumption. An auxiliary-shift
presentation has the form
\[
 \mathcal N(F_1,\ldots,F_n)
 =\sum_\alpha c_\alpha
  \left.\partial_{\boldsymbol\xi}^{\nu_\alpha}
  \bigl(\mathcal R_\alpha(\boldsymbol\xi)
        \mathcal M_\alpha(\boldsymbol\xi)\bigr)
  \right|_{\boldsymbol\xi=\boldsymbol1}.
\]
Here $\mathcal M_\alpha$ is a single normally ordered product
and $\mathcal R_\alpha$ the product of its relative contractions.
The multi-index $\nu_\alpha$ specifies the orders of differentiation
in the auxiliary shifts $\boldsymbol\xi$, including order zero.
We include scalar factors from differentiation in $c_\alpha$.
For a regular presentation, the two normal symbols obtained
with and without contractions agree after specialization if and
only if
\begin{equation}\label{wick:eq:exact-specialization-test}
 \sum_\alpha\bar c_\alpha
 \left.\partial_{\boldsymbol\xi}^{\nu_\alpha}
 \bigl((\bar{\mathcal R}_\alpha(\boldsymbol\xi)-1)
          \bar{\mathcal M}_\alpha(\boldsymbol\xi)\bigr)
 \right|_{\boldsymbol\xi=\boldsymbol1}=0.
\end{equation}
We collect terms with the same specialized normal monomial before
testing this identity. A sufficient condition is that every
required contraction jet specialize to the jet of the constant
function one. An equality \(\bar R=1\) at the unshifted arguments
controls only the value, leaving derivatives of the contractions
to be checked. Likewise, at a general divisor the equation
\(K_{\boldsymbol h,\boldsymbol k}(\bar q,\bar t)=0\) tests only the first Fourier index.

\begin{lemma}[Specialization of a Laurent presentation]
\label{wick:lem:laurent-specialization}
For finite presentations of bounded valuation, we choose
integers $r_a\ge0$ so that $H_a=\varpi^{r_a}F_a$ have regular
presentations. We write $r=\sum_a r_a$ and
$W=\mathcal N(H_1,\ldots,H_n)$. The normal symbol of the
original normalized product is regular if and only if every
coefficient of the normal symbol of $W$ is divisible by
$\varpi^r$. Its reduction is then
$\overline{\varpi^{-r}W}$. With a choice of coefficient field in
the completed discrete valuation ring, this is the coefficient
of $\varpi^r$ in $W$. The expansion of the finite Wick formula
through degree $r$ in $\varpi$ therefore determines the reduction.
If the original input symbols are regular, the contractions
can be omitted after specialization exactly when this coefficient
equals the product of the reduced input symbols with contractions
omitted.
\end{lemma}

\begin{proof}
By Proposition~\ref{p:wick} \(W\) is integral, and scalar multilinearity
gives \(\mathcal N(F_1,\ldots,F_n)=\varpi^{-r}W\).
Coefficientwise regularity is therefore equivalent to vanishing
of the terms of orders below \(r\) in \(W\). The term of order
\(r\) gives the reduction and includes the parameter derivatives
of the relative contractions. Increasing any \(r_a\) multiplies
\(W\) and the dividing power by the same power of \(\varpi\), so the
reduction is independent of this choice.
\end{proof}

\begin{example}[The mixed contraction at $t=q^2$]
\label{wick:ex:nonclassical-divisor}
For the rank-one current $T(z)=Y(z)+\nn{Y(P^{-1}z)^{-1}}$,
with $P=(q/t)^2$, we consider $\mathcal N(T(z),T(w))$.
The subscript $-+$ denotes the second term of $T(z)$ paired
with the highest term of $T(w)$. For $v=w/z$ the corresponding
relative contraction satisfies
\[
 R_{-+}(v)\big|_{t=q^2}
  =\frac{(1-q^2v)(1-q^{-4}v)}{(1-v)(1-q^{-2}v)},
 \qquad
 R_{-+}(v)\big|_{t=q^2}-1
  =\frac{(1-q^2)(1-q^{-4})v}
         {(1-v)(1-q^{-2}v)}\ne0.
\]
Both copies of $T$ are regular at the generic point of $t=q^2$.
The nontrivial mixed contraction survives in the specialization
of their normalized product.
\end{example}

\begin{proof}
The root identity in rank one is
\(A(p^{-1}z)=:Y(z)Y(P^{-1}z):\), with \(p=q/t\).
For this pair the inverse-root arrays are
$\boldsymbol h=p^{-1}$ and $\boldsymbol k=0$, respectively.
Equation~\eqref{eq:finitekernel} gives
\[
 K_{\boldsymbol h,0}=-(q-q^{-1})(t-t^{-1})p
        =1+P-q^2-t^{-2}.
\]
Formula~\eqref{quant:relprod} gives
\[
 R_{-+}(v)=\frac{(1-q^2v)(1-t^{-2}v)}
                    {(1-v)(1-Pv)}.
\]
Specialization at \(t=q^2\) proves the displayed formulas.
Both terms of the current have coefficient one, and its Heisenberg denominators are nonzero at the
generic point of this divisor. Its four products of normal
monomials at independent arguments are distinct. In particular,
the mixed monomial \(:Y(q^2z)^{-1}Y(w):\) cannot cancel
with the other three. Since its contraction at \(t=q^2\) differs
from \(1\), omitting contractions changes the product.
\end{proof}

At $t=1$ and at $q=1$, Proposition~\ref{p:wick} expresses the
reduction of a normalized product in terms of the reductions of
its factors.
We use a single family of regular fields for both reductions.
At $q=1$ we distinguish generation of the classical kernel from
the identification of each generator with its prescribed folded
character.

\begin{theorem}[Fundamental fields and regular screened families]
\label{loc:fundamental-existence}
For every finite simple root datum the following fields exist.
All are doubly screened and admit finite normally ordered
expressions over $K$. Each has highest term $Y_i(z)$ with
coefficient one and no derivatives. The original fields $T_i$
involve only root derivatives as in Definition~\ref{qsc:fieldclass}.
\begin{enumerate}
\item \textup{\textbf{Prescribed characters at $t=1$.}}
The fields $T_i$ are regular at $t=1$, reduce to the prescribed
fundamental characters $\chi_i$ and satisfy the support bounds
of Proposition~\ref{qsc:primitives}. On this branch we set
$\widetilde U_i=T_i$.

\item \textup{\textbf{A common family of generators.}}
The fields $T_i$ of part~\textup{(1)} are also regular at $q=1$.
We take $U_i=T_i$ on both branches. At either divisor their
reductions and the allowed spectral translates of these reductions
generate the classical screening kernel as a differential algebra.

Each nonhighest monomial is $Y_iA^{-n}$ for a finite signed
array $n$ whose projection to either spectral lattice is nonzero
and nonnegative. In each projection the right endpoint of every
root is at most the spectral index of the highest monomial.
The normalized products of the $U_i$ at independent arguments
satisfy Proposition~\ref{p:wick}.

\item \textup{\textbf{Prescribed characters at $q=1$.}}
On this branch we obtain $\widetilde U_i$ by adding doubly
screened terms of lower finite weight to $T_i$. The field
$\widetilde U_i$ is regular at $q=1$ and reduces to the prescribed
folded fundamental character. The corrections may involve
logarithmic weight derivatives.
\end{enumerate}
\end{theorem}
\begin{proof}
Appendix~\ref{sec:fundamental} gives the finite-type constructions
and the Laurent coefficient calculations for (1).
Proposition~\ref{mq:raw} gives regularity at $q=1$ and the
generation assertion in~(2).
Proposition~\ref{qsc:primitives} gives the support assertion on
both branches. In particular, at $q=1$ each projected root has
center at most $-1$ relative to the highest term and hence right
endpoint at most zero, since $\ell_j=1$ for every color $j$.

For (3) we lift the lower-weight differential polynomials of
Lemma~\ref{app:triangular-primitive-generation} as explained
after Proposition~\ref{mq:raw}. Theorem~\ref{t:lift} applies to
the original $T_j$ at independent arguments. Scalar normalization, Euler differentiation
and the ordered extraction of Lemma~\ref{atlas:lem:local-extraction}
preserve both families of screening equations.
\end{proof}
We use the original $T_i$ in normalized products. Although the
corrected fields are doubly screened, their weight derivatives
may take them outside the hypotheses of Proposition~\ref{p:wick}.

\subsection{Construction of the fundamental fields by Lie type}\label{qsc:types-and-nodes}

In this subsection we describe the construction of the fields
$T_i$ by type. Some admit explicit formulas without derivatives.
In these formulas a string of lowerings consists of successive
multiplications by shifted inverse roots. Each admissible step
contributes a rational factor obtained from \eqref{qsc:J}, and
their product gives the coefficient of the resulting monomial.

Other fields are obtained from Laurent coefficients of normalized
products. We take the coefficient of the full product, including
all derivatives in the inputs, so that higher poles of individual
terms can cancel. In the table, the construction at an end node
uses a pole of the normalized product of two copies of the field
at that node to obtain the neighboring field.
In type $E_n$ the chain is $1,3,4,5,\ldots,n$, with node $2$
attached to $4$. In $F_4$ we number the chain $1,2,3,4$ with
$1,2$ long. In $G_2$, node $1$ is long and node $2$ short.

\begin{center}
\small
\renewcommand{\arraystretch}{1.14}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.15\linewidth}
 >{\raggedright\arraybackslash}p{0.28\linewidth}
 >{\raggedright\arraybackslash}p{0.49\linewidth}@{}}
\toprule
Root system & Starting fields & Remaining construction \\
\midrule
$A_n$ & All fundamental fields & The explicit formulas require no further residue calculation. \\
$B_n,C_n,G_2$ & All fundamental fields & The formulas retain the rational coefficients of the lowering strings. \\
$D_n$ & Vector and two spinor fields & Products of spinor fields give the interior nodes. \\
$F_4$ & Two endpoint fields & Each end node gives its neighbor of the same root length. \\
$E_6$ & Minuscule $T_1,T_6$ and adjoint $T_2$ & The end nodes $1,6,2$ give $3,5,4$, respectively. \\
$E_7$ & Minuscule $T_7$ and adjoint $T_1$ & The end nodes $1,7$ give $3,6$. Products of $T_7$ with $T_1$ and $T_6$ give $T_2$ and $T_5$, respectively. Node $2$ then gives $4$. \\
$E_8$ & Adjoint $T_8$ & Two poles of the adjoint square give $T_7,T_1$. Further products with $T_8$ give $T_6,T_5,T_4$ and $T_2$. Node $1$ gives $3$. \\
\bottomrule
\end{tabular}
\end{center}

The formulas of \cite[Theorem~4 and Section~5.2]{Assakaf}
express the screened fundamental fields as finite sums of normally
ordered monomials without derivatives. They cover all nodes of
$A,B,C,G_2$, the vector and two spinor nodes of $D_n$, the listed
minuscule nodes of $E_6,E_7$ and the two endpoints of $F_4$.
Each field has highest coefficient one and reduces to the
corresponding fundamental character at $t=1$.
Theorem~\ref{thm:leaf} gives the end-node construction,
and Appendix~\ref{fund:interior-four} treats $F_4$. The adjoint
fields in types $E_6,E_7,E_8$ are given by \eqref{eq:adj}.
The remaining exceptional products are described in
Appendix~\ref{fund:exceptional-residues}, and \eqref{dn:eq:construction}
gives the spinor products in type $D_n$.

A construction of basic currents and screenings in types $B,C,D$
uses a quantum toroidal algebra \cite{FJMV}. Derivatives arising
when arguments coincide also occur in the free-field constructions
of deformed and quiver $W$-algebras \cite{Fractional,KP}.

\Needspace{12\baselineskip}
We spell out the spinor formulas used in the specialization and
duality comparisons. In type $B_2$ the long field in
Section~\ref{qsc:fundamental-normalization} illustrates a nontrivial lowering
coefficient. The short field has four terms of coefficient one,
whose order displays the moves that generate the spinor field
in all ranks.
\begin{proposition}[The short field in type $B_2$]\label{loc:B2-spinor}
For $d_1=2$ and $d_2=1$, the short fundamental current in the
normalization of \cite[\S3.1]{FR} is
\begin{equation}\label{loc:eq:B2-spinor}
\begin{aligned}
 T_2(z)={}&Y_2(z)
 +:\!\frac{Y_1(tq^{-1}z)}{Y_2(t^2q^{-2}z)}\!:
 \\ &+ :\!\frac{Y_2(t^2q^{-4}z)}{Y_1(t^3q^{-5}z)}\!:
 +\nn{Y_2(t^4q^{-6}z)^{-1}}.
\end{aligned}
\end{equation}
Its successive lowering roots have colors $2,1,2$ and arguments
$tq^{-1}z$, $t^2q^{-3}z$, and $t^3q^{-5}z$, respectively.
\end{proposition}
\begin{proof}
This is the four-term formula of \cite[(A.19), (A.21)]{bp}.
The quotient of each monomial by its predecessor is the inverse
root at the stated argument. For example, the first lowering
cancels $Y_2(z)$ and leaves the numerator of color $1$ and the
inverse weight of color $2$ in the second term. At each step a
single factor of the lowering color is present, so the normalized
screening move has coefficient one. The highest term fixes the
common scalar.
\end{proof}

\begin{proposition}[The generic $B_n$ spinor]\leavevmode\label{loc:Bn-spinor}%
In type $B_n$ the short node is $n$. We index the terms of the
spinor field by the subsets $S\subseteq\{1,\ldots,n\}$, where
$S$ records the positions with negative sign. With
$\varepsilon_j=\mathbf1_{j\in S}$ and
$u_j=|S\cap\{1,\ldots,j\}|$, the field is
\begin{equation}\label{loc:eq:Bn-spinor}
 \begin{aligned}
 T_n(z)={}&\sum_{S\subseteq\{1,\ldots,n\}}
 :\!Y_n(q^{-4u_{n-1}-2\varepsilon_n}t^{2u_{n-1}+2\varepsilon_n}z)^{1-2\varepsilon_n}\\
 &\quad {}\times \prod_{j<n}Y_j(q^{2j-2n+1-4u_j}t^{n-j+2u_j}z)^{\varepsilon_{j+1}-\varepsilon_j}\!:.
 \end{aligned}
\end{equation}
Every coefficient is one. The lowering roots of color $j$ in the
term indexed by $S$ have arguments
\begin{equation}\label{loc:eq:Bn-roots}
 q^{2j-2n-1-4a}t^{n-j+1+2a}z,
 \qquad 0\le a<u_j,
\end{equation}
including $u_n=|S|$.
\end{proposition}
\begin{proof}
The formula is that of \cite[Section~5.2.3]{Assakaf}, with
shifts written as monomials in $q,t$. For $n=2$ the subsets
$\varnothing,\{2\},\{1\},\{1,2\}$ give the four terms of
Proposition~\ref{loc:B2-spinor} in that order.

In general the empty subset gives the highest term. If $n\notin S$,
adjoining $n$ multiplies the monomial by the inverse root of
color $n$ at $q^{-1-4u_{n-1}}t^{1+2u_{n-1}}z$. If $j+1\in S$
and $j\notin S$, replacing $j+1$ by $j$ inserts the inverse root
of color $j$ in \eqref{loc:eq:Bn-roots} with $a=u_j$ evaluated
before the move. The move increases $u_j$ by one. Thus successive
insertions of color $j$ use exactly the indices $0\le a<u_j$ of
the final subset. For either sign, each remaining weight factor
of color $j<n$ has the argument in \eqref{loc:eq:Bn-spinor}.
Each move has coefficient one.
\end{proof}

\subsection{Polar coefficients and projection onto dominant terms}

In this subsection we show that polar coefficients satisfy every
family of screening equations common to the inputs. For the
$Q^+$ family we use the classical kernel of
Theorem~\ref{loc:finite-input} to show that a screened field
is determined by its terms with dominant projection at $V=1$.
This reduces the calculation of the pole order to a finite
list of terms.

In a deformed chiral algebra, residues along $z=\gamma w$
are again fields \cite[\S3, axiom~(3)]{FRchiral}. We also
need to track the screening equations after normalization.
We write $v=w/z$ for the ratio of spectral arguments and
use the local coordinate $u=1-v/B$ at a finite nonzero pole
$v=B$. A \emph{polar coefficient} is
the coefficient of $u^{-r}$ for $r\ge1$. In particular, at a
simple pole the residue against $dw/w$ is the negative of the
coefficient of $u^{-1}$.

\begin{lemma}[Screening equations for polar coefficients]\label{qsc:principal}
The inputs of a normalized product are finite expressions of
Definition~\ref{qsc:fieldclass} satisfying the intertwiner equations
of a common screening family. For each charge all inputs
use the same source and target as in
Definition~\ref{qsc:fieldclass}. We assume rational relative coefficients at independent
arguments with the pole bounds of Proposition~\ref{p:wick}.
Each polar coefficient at a nonzero pole $B\in K$ satisfies
the same screening equations over $K$. In particular, polar
coefficients of doubly screened inputs are doubly screened.
\end{lemma}
\begin{proof}
The ordered product intertwines the charge in each radial order,
and division by the scalar reference contraction preserves this
property. By the reciprocity following \eqref{quant:relprod},
the two radial orders expand the same normalized rational
coefficients at zero and infinity. At fixed input and output
degrees the normal symbols are Laurent polynomials in $v$.
Extraction at a pole uses finitely many derivatives, so it
gives a finite expression in fields and their jets.

To separate the contributions of different poles, we
subtract the radial expansion at infinity from the one at zero.
A Laurent-polynomial remainder contributes zero. The term
$(1-v/B)^{-r}$ contributes $B^{-k}\binom{k+r-1}{r-1}$ to
the coefficient of $v^k$ for every integer $k$, using polynomial
continuation of the binomial coefficient.

For a pole of order $r_B$ at $B$, these sequences span the space
of $B^{-k}$ times polynomials in $k$ of degree less than $r_B$.
On this space the shift in $k$ minus $B^{-1}$ lowers the polynomial
degree. Distinct pole locations therefore give generalized
eigenspaces for distinct eigenvalues. For $\sum_B r_B$
consecutive coefficients the resulting confluent Vandermonde
matrix is invertible. Each polar coefficient is therefore a
scalar combination of screened differences. We perform the
inversion over the generic field, since poles can merge under
specialization.
\end{proof}

We now collect equal exact monomials of a finite normal symbol
$F$ and write $\Pi_{\rm dom}F$ for the sum of those terms whose
weight exponent arrays become dominant at $V=1$. Each retained
term keeps its exact arguments and its full polynomial coefficient
in logarithmic derivatives.

\begin{lemma}[Determination by the dominant terms]\label{qsc:dominant}
In the charged realization of Theorem~\ref{qsc:kernel},
$\Pi_{\rm dom}$ is injective on the finite normal symbols over
$K$ satisfying every $Q_i^+$ intertwiner equation from $\F_0$
to $\F_{-\beta\alpha_i/d_i}$. In particular it is injective on
doubly screened symbols.
\end{lemma}
\begin{proof}
At $t=1$, the algebra of finite normally ordered symbols is the
Laurent ring in the separate variables $Y_\sigma$ with freely adjoined
logarithmic jets $J_{\sigma,r}=D^r\log Y_\sigma$, $r\ge1$.
Here $\sigma$ specifies both a color and a surviving spectral
position. Highest-term substitution replaces each $D^r\chi_\sigma$ in a
differential polynomial by $D^rY_\sigma$.
For $r=0$ the substitution is $Y_\sigma$. For $r>0$ it is
$Y_\sigma(J_{\sigma,r}+P_r(J_{\sigma,1},\dots,J_{\sigma,r-1}))$.
After inverting the variables of derivative order zero this triangular substitution has
a polynomial inverse on each finite set of positions and jet orders. Its
restriction to the original polynomial algebra is therefore injective.
Every normally ordered monomial in the substituted polynomial is dominant.

We assign each formal character jet of color $i$ the weight
$\omega_i$ of its highest term. In a nonzero polynomial in
these jets, we choose a maximal weight among the nonzero homogeneous
components for this grading. A lower term of a character strictly
decreases the finite-type weight, while differentiation preserves
the weight of each monomial. Hence only the highest-term
substitution in the selected component can contribute at that
weight. Injectivity of the substitution gives a nonzero dominant
projection.

For a quantum field with zero projection, Taylor expansion of
finitely many shifted weight fields changes their jet factors but,
at every order, preserves their normally ordered monomial after
specialization of the spectral arguments to $t=1$. If the field were nonzero, separatedness and bounded valuation would
allow us to multiply it by a power of $t-1$ so that its expansion at
$t=1$ has a nonzero constant term. By Theorem~\ref{loc:finite-input}(4),
applied to the $Q_i^+$ family regular at $t=1$, this constant term
belongs to the classical differential kernel. Its dominant
projection vanishes, contradicting the preceding paragraph.
\end{proof}

We apply these two lemmas to the normalized product
$\mathcal N_{ij}(z,w)$ of the fields in
Proposition~\ref{qsc:primitives}. Thus we divide $T_i(z)T_j(w)$
by the contraction of $Y_i(z)$ with $Y_j(w)$. We test the pole
at $v=B=q^at^{-b}$ for $a,b\in\mathbb Z$ with $a>0$.

\begin{proposition}[Pole order and dominant terms]\label{qsc:poles}
Only the highest term of $T_i(z)$ can contribute to the dominant
part of a polar coefficient at $B$. In $T_j(w)$ we collect equal
exact monomials and retain the nonhighest monomials $M$ for which
$Y_i(z)\overline M(q^az)$ is dominant. Here the bar sets $V=1$
only in the exponent array of $M$. We write each retained term
as $\nn{M(w)P_M(U(w))}$ with
\[
 M(w)=Y_j(w)\prod_{l,\rho}A_l(\rho w)^{-n_{l,\rho}},\qquad
 U_{l,\rho,r}=D^r\log A_l(\rho w),\quad r\ge1 .
\]
The associated polynomial is
\[
 W_M(v;U)=\prod_\rho J_i(\rho v)^{n_{i,\rho}}\,
 P_M\big(U_{l,\rho,r}
         -\delta_{li}(v\partial_v)^r\log J_i(\rho v)\big).
\]
\noindent\textup{\textbf{Pole order.}}
The order of the pole at $v=B$ is
\[
       \max\big(\{0\}\cup
             \{-\operatorname{ord}_{v=B} W_M(v;U): M\text{ retained}\}\big),
\]
where the order of $W_M$ is the minimum of the orders of
its nonzero scalar coefficients as a polynomial in $U$.

\noindent\textup{\textbf{Dominant part.}}
For each $r\ge1$ the dominant part of the coefficient of
$u^{-r}$ in $\mathcal N_{ij}$ is the coefficient of $u^{-r}$ in
\[
 \sum_{M\ \mathrm{retained}}\nn{Y_i(z)M(vz)W_M(v;U(vz))},
 \qquad v=B(1-u).
\]
\end{proposition}
\begin{proof}
A root of color $l$ centered at $q$-degree $s$ has extreme
degrees $s-d_l,s+d_l$ in that color. In a neighboring color $j$
each shift $\mu$ satisfies $|\mu|\le -c_{jl}-1<d_l$.
Indeed, at a multiple edge the extended string belongs to the
column with the larger symmetrizer. Thus every neighboring
contribution is strictly interior. For a nonempty
nonnegative root array, the leftmost endpoint contributes a negative
weight exponent. No neighboring factor can cancel it, since that
factor would require an interval beginning still farther to the
left. A highest input must therefore supply a positive exponent
at the leftmost endpoint. By Proposition~\ref{qsc:primitives},
any lowering of the first input has a nonempty projected root
array with all right endpoints at most zero. Its leftmost endpoint
would lie strictly before both highest inputs. Thus only the second
input can be lowered in a dominant contribution, and the product
of the two highest terms is regular.

Contraction of the exponential factors gives the product of the
$J_i$ in $W_M$. The shift of a logarithmic jet has a minus sign
because the jet differentiates $\log A_l$, whereas $J_l$ is the
contraction with $A_l^{-1}$.
Distinct retained exact normally ordered monomials remain distinct after multiplying by
$Y_i$ at the same pole. Their jet variables remain faithful because
relations between finitely many translates and Euler derivatives of
one oscillator reduce to independence of exponential-polynomial
sequences $n^r\rho^n$ at distinct $\rho$. Thus the leading
Laurent coefficient survives projection onto dominant terms.
A higher pole among the discarded terms would give a nonzero
screened leading coefficient with zero projection, contradicting
injectivity.
\end{proof}

\subsection{A criterion for a simple pole with a fundamental current as coefficient}

In this subsection we give a sufficient condition for the
normalized product $\mathcal N_{ij}$ to have exactly one pole
among the ratios $w/z=q^at^{-b}$ with $a>0$ fixed and
$b\in\mathbb Z$ varying. This pole is simple and its coefficient
is a nonzero multiple of a shifted fundamental current. The
condition involves both a restriction on exponents and an
occurrence in the classical character product.

We identify a weight exponent array $d$ with its monomial by
\[
 d=\sum_{l,r}d_{l,r}X^re_l
 \quad\longleftrightarrow\quad
 \mathsf Y(d)=\prod_{l,r}Y_l(q^rz)^{d_{l,r}}.
\]
The highest terms of the two inputs at $z,q^az$ have combined
array $H=e_i+X^ae_j$, with $a\in\mathbb Z_{>0}$. A nonnegative
array $n$ of root multiplicities records a possible lowering.
The candidate dominant arrays form the set
\[
 \mathcal D(H)=\{H-C_q(X)n\mid n\in\mathbb Z_{\ge0}[X^{\pm1}]^I,                  H-C_q(X)n\in\mathbb Z_{\ge0}[X^{\pm1}]^I\}.
\]
Applying the endpoint argument on both sides confines every
root interval to $[0,a]$. At each successive left endpoint, the
highest-monomial exponents and the contributions of intervals
beginning earlier bound the new root counts. Thus the enumeration
is finite even in the presence of multiple edges. For a color $k$
and an integer $c$, the two conditions are
\begin{equation}\label{qsc:test}
        \mathcal D(H)=\{H,X^ce_k\},\qquad
       [Y_k(q^cz)]\,\chi_i(z)\chi_j(q^az)=m>0 .
\end{equation}
\noindent\textbf{Dominance.}
The first condition tests all arrays allowed by nonnegative
root multiplicities. A weaker condition suffices. We may require
that $H$ and $X^ce_k$ be the only dominant arrays on the
\emph{projected support of the exact input pair}.

To form this support we collect equal exact monomials separately
in each input and keep those whose polynomial coefficient in
logarithmic derivatives is nonzero over $K$. For each pair
of retained terms, with weight arrays $m_1,m_2$, the projected
array is
\[
                  m_1(X,1)+X^a m_2(X,1).
\]
The coefficients remain unchanged. Distinct pairs are kept
separate even when their projected arrays agree. This procedure
includes terms whose coefficients vanish at $t=1$.
By Proposition~\ref{qsc:primitives}, every dominant array on
this support belongs to $\mathcal D(H)$.

\smallskip
\noindent\textbf{Occurrence.}
The square brackets in \eqref{qsc:test} extract the coefficient
of the indicated monomial. In either version of the dominance
test we require $m>0$. Membership in $\mathcal D(H)$ alone does
not imply occurrence in the classical character product.

For example, in type $A_2$ with $H=(1+X^2)e_1$, the only
possible nonempty lowering is $n=Xe_1$. It gives
$H-C_qn=Xe_2$. The first lowering in $\chi_1(q^2z)$ contributes
$Y_2(qz)/Y_1(z)$ with coefficient one. Multiplication by
$Y_1(z)$ from $\chi_1(z)$ gives the required monomial $Y_2(qz)$.

We first show that a polar coefficient with the prescribed dominant
support is a sum of shifted fundamental currents and their Euler
derivatives. We then exclude derivatives and competing shifts,
determine the only possible pole and show that it occurs.

\Needspace{11\baselineskip}
\medskip
\noindent\textbf{Separating arguments that coincide at $t=1$.}
At $t=1$ the shifts $q^ct^\ell$ with fixed $c$ coincide. To
distinguish them we put $t=e^\epsilon$ and keep the full Taylor
expansion. A shift by $t^\ell$ adds $\ell\epsilon$ to the
logarithm of the argument. Its Taylor coefficients involve
the ordinary jets $D^jY_i$ with $D=z\partial_z$ and $j\ge0$.
The zeroth jet is $Y_i$ itself.

\begin{lemma}[Separation of coincident spectral arguments]
\label{loc:moment-separation}
Here $t=e^\epsilon$, $\sigma_0=(k,c)$, and
$U_{\sigma,\nu}=D^\nu\log Y_l(q^rz)/\nu!$ for $\sigma=(l,r)$,
where $l\in I$ and $r\in\mathbb Z$ range over the chosen spectral
component.
The polynomial space, the coefficients of the exponential, and their
linear span are
\[
 \begin{gathered}
 P=\mathbb C(q)[U_{\sigma,\nu}:\sigma=(l,r),\ \nu\ge1],\qquad
 B_d=[y^d]\exp\!\left(\sum_{\nu\ge1}U_{\sigma_0,\nu}y^\nu\right),\\
 S=\operatorname{span}_{\mathbb C(q)}\{B_d:d\ge0\}.
 \end{gathered}
\]
Each polynomial in $P$ uses only finitely many variables.
The completed span here is
$S[[\epsilon]][\epsilon^{-1}]\subseteq P[[\epsilon]][\epsilon^{-1}]$,
with convergence defined by agreement modulo $\epsilon^N P[[\epsilon]]$
for every integer $N\ge0$. Its series are bounded below in $\epsilon$, and each
coefficient is a finite $\mathbb C(q)$-linear combination of the $B_d$.
Suppose that $F$ is a finite normal symbol over $K=\C(q,t)$
in the shifted weights, their inverses and their logarithmic
derivatives. If the Taylor expansion of $F/Y_k(q^cz)$ under
normal multiplication belongs to the completed span above,
then
\[
 F=\sum_{\ell\in\Z,\ j\ge0} c_{\ell,j}\,D^jY_k(q^ct^\ell z),
 \qquad c_{\ell,j}\in K,
\]
with only finitely many nonzero coefficients.
\end{lemma}
\begin{proof}
For $\sigma=(i,a)$ we write
\[
 X_{\sigma,\ell,j}=D^jY_i(q^at^\ell z),\qquad
 y_{\sigma,j}=D^jY_i(q^az),\qquad j\ge0.
\]
The identity $Y_k(q^cz) B_d=y_{\sigma_0,d}/d!$ shows that
every Laurent coefficient of the expansion $U$ of $F$ is a
homogeneous linear form in the ordinary jets at $\sigma_0$.
At the exact arguments we write $F=A/B$
in the exact ordinary jets, with $A$ polynomial over $K$ and
$B$ a monomial in the order-zero variables. This is possible
because logarithmic derivatives introduce only such denominators.
For the Taylor substitution
\begin{equation}\label{loc:jet-taylor}
 X_{\sigma,\ell,j}\longmapsto
       \sum_{u\ge0}\frac{(\ell\epsilon)^u}{u!}y_{\sigma,j+u}
\end{equation}
we therefore have $A^{\rm Tay}=B^{\rm Tay}U$ in the Laurent
series ring with polynomial coefficients.

For each $\sigma$ we retain the finitely many shifts $\ell$ in
$A,B$ and all orders through the greatest order $r_\ell$ at
each shift, including the unshifted variable at $\sigma_0$.
Over $\C(q)((\epsilon))$ we interpolate a polynomial $L_\sigma(v)$
of degree less than $\sum_\ell(r_\ell+1)$ satisfying
\[
 L_\sigma^{(j)}(\ell\epsilon)=
       \epsilon^M w_{\sigma,\ell,j},\qquad 0\le j\le r_\ell,
\]
where the $w_{\sigma,\ell,j}$ are independent indeterminates.
The nodes are distinct over $\C(q)((\epsilon))$.
A single $M$ clears the poles of all the inverse Hermite matrices.
Indeed, in the coordinate $v/\epsilon$ the data for the $j$th
derivative at the fixed nodes $\ell$ are $\epsilon^{M+j}w_{\sigma,\ell,j}$.
It suffices to take $M$ at least the largest interpolation degree.
The coefficients of $L_\sigma$ are then integral and linear
in the variables of that group.

We substitute $y_{\sigma,j}=L_\sigma^{(j)}(0)$ in the cleared
identity, using zero for unused groups. This substitution is
continuous in the $\epsilon$-adic topology. Taylor's formula gives
\[
 A(\epsilon^M\boldsymbol w)
     =B(\epsilon^M\boldsymbol w)\,\widetilde U,
\]
where each Laurent coefficient of $\widetilde U$ is a homogeneous
linear form in the $w_{\sigma_0,\ell,j}$ alone.
Distinct monomials of $A$ remain distinct, and the expansion
of $K$ in $\C(q)((\epsilon))$ is injective. Thus each monomial
of $A$ is $B$ times one $X_{\sigma_0,\ell,j}$, which proves
the assertion.
\end{proof}

In Section~\ref{mq:sec:generic} we will need to recover
polynomials of arbitrary degree from the same Taylor expansion.
It matters here that we know every coefficient. For instance,
$Y_i(tz)/Y_i(z)$ reduces to $1$ at $t=1$, but its coefficient
of $\epsilon$ is $DY_i(z)/Y_i(z)$, which still has a denominator.

\begin{corollary}[Polynomiality at the exact arguments]
\label{loc:exact-polynomiality}
Suppose that $F$ is a finite normal symbol over $K=\C(q,t)$ in the
$Y_i(q^at^{-b}z)$, their inverses and their logarithmic derivatives,
with $a,b\in\Z$. On either branch we write the varying parameter
as $e^\epsilon$ and keep the other parameter generic.
Expansion by \eqref{loc:jet-taylor}, with the parameters interchanged
on the $q=1$ branch, is injective. If each Laurent coefficient of
$F$ is polynomial in the ordinary jets at the limiting arguments,
then $F$ is polynomial over $K$ in the ordinary jets
$D^jY_i(q^at^{-b}z)$, $j\ge0$, at the exact arguments.
\end{corollary}
\begin{proof}
As in Lemma~\ref{loc:moment-separation}, we write $F=A/B$ with
$A$ polynomial and $B$ a monomial in order-zero jets. For each
color and each limiting argument, Hermite interpolation sends
the finitely many exact jets in $A,B$ to independent variables
rescaled by a common power $\epsilon^M$. If the expansion vanishes,
then $A(\epsilon^M\boldsymbol w)=0$, hence $A=0$. This argument
also applies to several independently labeled copies of the jets.

Under the polynomiality hypothesis, the same substitution in
the cleared identity makes every Laurent coefficient of
$A(\epsilon^M\boldsymbol w)$ divisible by $B(\boldsymbol w)$.
Distinct monomials remain distinct after rescaling. Since the
expansion of scalars is injective, $B$ divides $A$ over $K$.
\end{proof}

For a screened field with a single possible dominant monomial,
the linear conclusion of Lemma~\ref{loc:moment-separation}
suffices. It identifies the dominant terms at the exact arguments,
and injectivity of $\Pi_{\rm dom}$ then determines the full field.

\begin{lemma}[A single dominant monomial]\label{qsc:moment}
Let $F$ admit a finite normally ordered expression over $K$ as
in Definition~\ref{qsc:fieldclass}. Suppose that $F$ satisfies
all $Q_i^+$ intertwining equations with source $\F_0$.
If $Y_k(q^cz)$ is the only possible dominant monomial
obtained by setting $V=1$ in its exact labels, then $F$ is a
finite $K$-linear combination of
\[
            D^r T_k(q^ct^\ell z),\qquad r\ge0,\quad \ell\in\mathbb Z,
\]
where $T_k$ is the normalized field of
Theorem~\ref{loc:fundamental-existence}(1).
\end{lemma}
\begin{proof}
At the first nonzero deformation order the field belongs to the
classical differential screening kernel. In its expression as a
polynomial in character jets, highest-term substitution at a
maximal weight must give the single monomial $Y_k(q^cz)$ by
Lemma~\ref{qsc:dominant}. Every contributing character-jet
monomial is therefore linear in a jet of that character at that
position. A single character has no other dominant monomial.
Indeed, a nonempty nonnegative root array would require positive
factors at both extreme endpoints, while the highest monomial
has only one factor. Subtracting the resulting linear combination
of character jets cancels all dominant terms, so
classical injectivity makes the remainder zero.

The same endpoint argument applies to the projected root
arrays of $T_k$ by Proposition~\ref{qsc:primitives}.
Differentiation changes the jet polynomial but preserves the
exponent array. Thus for each allowed shift we have
\[
 \Pi_{\rm dom}D^r T_k(q^ct^\ell z)=D^rY_k(q^ct^\ell z)
 \qquad(r\ge0).
\]
We can therefore subtract the corresponding derivatives of
$T_k(q^cz)$ multiplied by the appropriate power of $t-1$
without introducing any new projected dominant monomial.
Torsion-freeness preserves the screening equations when we
divide out the next power of $t-1$. Iterating shows that the
Laurent expansion of
\[
                 \frac{\Pi_{\rm dom}F}{Y_k(q^cz)}
\]
lies in the completed span of Lemma~\ref{loc:moment-separation}.
Here we project first and then divide in the algebra of normal
symbols. That lemma expresses $\Pi_{\rm dom}F$ as a finite
linear combination of shifted weight fields and their Euler
derivatives. Subtracting the corresponding derivatives of
shifted $T_k$ from $F$ cancels all dominant terms over $K$.
Lemma~\ref{qsc:dominant} gives the asserted equality.
\end{proof}

\Needspace{10\baselineskip}
\medskip
\noindent\textbf{Simplicity and the possible shifts.}
To exclude derivatives from the leading polar coefficient we
compare the logarithmic derivatives of the input and output
weight fields modulo root derivatives. Two evaluations of
\eqref{qsc:spectralC} distinguish the relevant classes.

We write $h,h^\vee$ for the Coxeter and dual Coxeter numbers,
$r_{\mathfrak g}$ for the largest edge multiplicity (one in
simply laced type), and $R=r_{\mathfrak g}h^\vee$. We use
$\xi=e^{\pi\mathrm i/R}$ and $\zeta=e^{\pi\mathrm i/h}$.
The row vector $f$ is a positive left Perron vector of $2I-C$.
The proof below gives a positive left null vector $g$ of
$C_q(\xi)$.

\begin{lemma}[Spectral degrees and logarithmic derivatives]\label{qsc:evaluations}
If $a,c\in\mathbb Z$, $a>0$, and a finitely supported
nonnegative root array $n$ satisfies
$C_qn=e_i+X^ae_j-X^ce_k$, then
\begin{equation}\label{qsc:qtriangle}
 g_i+g_j\xi^a=g_k\xi^c,\qquad 0<c<a<R.
\end{equation}
For each $r\ge1$ and every pair $\beta,\gamma\in\mathbb Z$,
the two logarithmic derivatives
\[
 D^r\log Y_j(q^at^{-\beta}z),\qquad
 D^r\log Y_k(q^ct^{-\gamma}z)
\]
are linearly independent over $K$ modulo the span of the shifted
logarithmic root derivatives of order $r$.
\end{lemma}
\begin{proof}
The expansion of $C_q(X)^{-1}$ at zero supplies both a degree
bound and the null vector. We denote its terms of degrees less
than $R$ by $P(X)$ and the permutation matrix of the longest-element
involution by $I_*$. By the coefficient identities of
Fujita--Murakami \cite[Proposition~4.2(1)--(4)]{fujitam},
the coefficients of $P$ are nonnegative, row $l$ is supported
in $[d_l,R-d_l]$, and shifting the degree by $R$ negates the
coefficients and permutes their columns by $I_*$. Thus
\[
 P_0(X)=(1-X^{2R})C_q(X)^{-1}=P(X)-X^RP(X)I_*.
\]
Since $C_q(X)\operatorname{diag}(X^{d_i})=I+O(X)$, the leading
term of $P_{ll}$ is $X^{d_l}$.

At $X=\xi$ we have $P_0(\xi)=P(\xi)(I+I_*)$.
Since $C_q(X^{-1})=C_q(X)$, the Laurent polynomial $P_0$ satisfies
$P_0(X^{-1})=-X^{-2R}P_0(X)$. Thus $\overline{P_0(\xi)}=-P_0(\xi)$.
Each nonzero coefficient of $P$ gives a
positive imaginary part, so a nonzero row divided by $\mathrm i$
is a nonnegative left null vector. Connectedness and strictly
negative edge entries force the row to be strictly positive. It
also annihilates $C_q(\xi^{-1})$.

Since $n$ is nonzero and neighboring contributions lie strictly
inside each root interval, the coefficient vectors at the two
extreme degrees of $C_qn$ are nonnegative and nonzero. The
positive terms $e_i$ and $X^ae_j$ must supply these two endpoints.
The negative term $-X^ce_k$ must therefore lie strictly between
them, so $0<c<a$. Every root interval
lies in $[0,a]$, and hence $\supp n_l\subseteq[d_l,a-d_l]$
for every color $l$.

Suppose $a>R$. We multiply $C_qn=e_i+X^ae_j-X^ce_k$ by
$P_0(X)$ and examine row $l=i^*$ in degree $R+d_l$.
On the right the negative shifted diagonal term contributes
$-1$. The unshifted positive terms in that row have ended.
The other positive terms can begin only in degrees $a+d_l$
and $R+c+d_l$, both larger. The coefficient is therefore
negative. On the left the support bound gives
\[
 [X^{R+d_l}](1-X^{2R})n_l
   =[X^{R+d_l}]n_l-[X^{d_l-R}]n_l
   =[X^{R+d_l}]n_l\ge0 .
\]
This contradiction excludes $a>R$.
For $a=R$, evaluation with $g$ gives a real left side and a
right side with positive imaginary part. Hence
\eqref{qsc:qtriangle} follows.
At each positive jet order the two evaluations
$(X,V)=(\xi^{\pm1},1)$ followed by multiplication by $g$
annihilate the columns of \eqref{qsc:spectralC}. Hence they
vanish on the span of the logarithmic root derivatives.
On the two weight derivatives in the statement their values
form a matrix with determinant
$2\mathrm i g_jg_k\sin(\pi(a-c)/R)\ne0$.
The evaluations act on the spectral labels while $q,t$ remain
independent.

\end{proof}

\begin{lemma}[Simplicity for one lower dominant monomial]\label{qsc:isolated-simple}
In the charged realization of Theorem~\ref{qsc:kernel} the
two inputs $T_i(z),T_j(w)$ are finite expressions over $K$
with root derivatives as in Definition~\ref{qsc:fieldclass}.
They satisfy all $Q_l^+$ intertwiner equations and the support
bounds of Proposition~\ref{qsc:primitives}. Their highest terms
$Y_i(z),Y_j(w)$ have coefficient one and no derivatives. Both
fields are regular at $t=1$ with reductions $\chi_i,\chi_j$.

For a fixed $a\in\mathbb Z_{>0}$ we assume \eqref{qsc:test},
allowing the alternative test on the projected support of
the exact pair and requiring $m>0$ in either case.
Every pole of $\mathcal N_{ij}$ at $w/z=q^at^{-b}$,
$b\in\mathbb Z$, is simple. Its polar coefficient is a scalar
multiple of a shift of the normalized $T_k$ of
Theorem~\ref{loc:fundamental-existence}(1), without Euler
derivatives.
\end{lemma}
\begin{proof}
At the candidate pole $w=Bz$ we use the coordinate $u=1-w/(Bz)$.
If the pole has order $d$, $L_d$ denotes the coefficient of
$u^{-d}$. Contraction and extraction of Laurent coefficients change scalar and
jet-polynomial coefficients but introduce no new projected monomial
labels. Under either version of the criterion, the only possible
dominant projected labels of a polar coefficient are therefore
$H$ and $X^ce_k$. The normalized contraction of the highest terms is one.
A nonempty projected root array cannot reproduce their product
because the arrays are nonnegative and $C_q$ is invertible.
Thus the only possible dominant monomial of a polar coefficient
is the lower one in \eqref{qsc:test}. By Lemma~\ref{qsc:principal}
each polar coefficient is screened, so Lemma~\ref{qsc:moment}
expresses it as a sum of shifts of $T_k$ and their derivatives.

We first exclude derivatives from $L_d$. Before extraction
the normalized product has the form
$\nn{Y_i(z)Y_j(w)\Phi(z,w)}$, where $\Phi$ involves only root
fields and logarithmic root derivatives with meromorphic
coefficients. The factor $Y_i(z)Y_j(w)$ is a unit in the normal
symbols at $w=Bz$. Thus $\Phi$ has the same pole order $d$,
and in $L_d$ the moving factor contributes only its value at
$w=Bz$. The polynomial on each exact monomial in $L_d$ therefore
involves only root derivatives.

For any possible output shift $E=q^ct^{-e}$ and $r>0$, the
coefficient of the highest monomial in $D^rT_k(Ez)$ has
linear term $D^r\log Y_k(Ez)$. Its class modulo root derivatives
is nonzero by Lemma~\ref{qsc:evaluations}. Comparing the linear
terms at each exact argument and each jet order eliminates all
positive-order derivatives in $L_d$.

There is also at most one shift in this sum. Each surviving
highest monomial is a product of the same two input weights at
the pole and a Laurent monomial in roots. Two distinct shifts
would give a nonzero difference of exponent arrays supported at
the single $X$-degree $c$ and of the form $C(X,V)n$ for a
finite signed root array $n$. For each nonzero component $n_l$,
$a_l,b_l$ denote its least and greatest $X$-degrees over
$\mathbb Z[V^{\pm1}]$. The extreme degrees of $C(X,V)n$ are
$\min_l(a_l-d_l)$ and $\max_l(b_l+d_l)$, taken over those
components. Indeed, neighboring contributions lie strictly inside
their own root intervals. In each color attaining either extreme,
the endpoint coefficient is the nonzero extreme coefficient of
$n_l$ multiplied by $V^{-1}$ or $V$, respectively. The two
extreme degrees therefore differ by at least two, a contradiction.

Finally, if $d>1$, then $L_{d-1}$ is also a polar coefficient.
On the highest monomial $Y_k(Ez)$ of $L_d$ with coefficient
$\gamma\ne0$, Taylor expansion of $Y_j(Bz(1-u))$ contributes
$-\gamma D\log Y_j(Bz)$ to the linear first-order jet in
$L_{d-1}$ modulo root derivatives. By Lemma~\ref{qsc:moment}
the same class must lie in the span of $D\log Y_k(Ez)$.
Lemma~\ref{qsc:evaluations} rules this out. Hence $d=1$.
\end{proof}

\begin{lemma}[The pole and the argument of the resulting current]\label{qsc:isolated-marks}
Under the assumptions of Lemma~\ref{qsc:isolated-simple},
if a pole occurs at $w=Bz$ with $B=q^at^{-b}$, its polar
coefficient is proportional to $T_k(Ez)$ with $E=q^ct^{-e}$.
For the given $a$ there is at most one such pair $(b,e)$.
It satisfies
\begin{equation}\label{qsc:ttriangle}
 f_i+f_j\zeta^b=f_k\zeta^e,\qquad 0<e<b<h.
\end{equation}
With both spectral variables retained, the exponents of the
inverse root factors form the finite Laurent array
$N=C(X,V)^{-1}(e_i+X^aV^be_j-X^cV^ee_k)$.
\end{lemma}
\begin{proof}

By the endpoint argument only $Y_i(z)$ from the earlier input
can contribute to the surviving dominant normally ordered monomial. The later normally ordered monomial
must consequently be $:\!Y_i(z)^{-1}Y_k(Ez)\!:$, giving precisely
the Laurent root array $N$. At $X=1$, all its root centers precede
$b$ by the support hypothesis. The extreme root intervals consume
the two endpoints, forcing $0<e<b$. We write
$n_s=[V^s]N(1,V)$ for the vector of root multiplicities at
$V$-degree $s$.
The support bounds give $n_0=n_b=0$. By \eqref{qsc:spectralC},
$C(1,V)=(V+V^{-1})I-(2I-C)$. Comparing coefficients of $V^s$ in
$C(1,V)N(1,V)=e_i+V^be_j-V^ee_k$ gives $n_1=e_i$ and
\[
 n_{s+1}=(2I-C)n_s-n_{s-1}-\delta_{s,e}e_k,\qquad 1\le s<b.
\]
Multiplying by the row vector $f$ and using
$f(2I-C)=2\cos(\theta)f$ with $\theta=\pi/h$, we obtain
\[
 f n_s= f_i\frac{\sin(s\theta)}{\sin\theta}
       -\mathbf1_{s>e}f_k\frac{\sin((s-e)\theta)}{\sin\theta}
      \quad (0\le s\le b).
\]
Were $b\ge h$, evaluating at $h$ when $e<h$ and at $h+1$ when
$e\ge h$ contradicts nonnegativity. Evaluation at $V=\zeta$
gives \eqref{qsc:ttriangle}. Taking absolute values determines
$\cos(b\theta)=(f_k^2-f_i^2-f_j^2)/(2f_if_j)$ and hence $b$ in
this interval. The argument of the same complex number determines
$e$. Thus only one divisor and one output shift can occur.
\end{proof}

\Needspace{9\baselineskip}
\medskip
\noindent\textbf{Existence and the scalar coefficient.}
The two degree equations leave at most one possible pole for the
given $a$. To prove that this pole occurs we now use the positive
coefficient $m$ in the classical character product.

\begin{lemma}[Existence of the pole]\label{qsc:isolated-nonzero}
Under the assumptions of Lemma~\ref{qsc:isolated-simple}, there is
a pole of the form $w/z=q^at^{-b}$, $b\in\mathbb Z$.
In the local coordinate $u=1-w/(q^at^{-b}z)$, the scalar multiplying
the shifted current in the coefficient of $u^{-1}$ is
$2m\epsilon+O(\epsilon^2)$ for $t=e^\epsilon$.
\end{lemma}
\begin{proof}
We keep $v=w/z$ independent of $\epsilon$ and first expand
each input at $t=e^\epsilon$. At every order we collect terms
with the same normal monomial at the limiting arguments.
Regularity makes all negative orders vanish in each collected
input, even when individual summands have poles. This regrouping
is compatible with the Wick formula because Taylor expansion
of a shifted field commutes coefficientwise with contraction.

At order zero the normalized product is the ordinary product
of characters. At first order the variations of the two inputs
enter with contractions omitted and are regular in $v$ near
$q^a$. The singular part therefore comes entirely from the
first variation of the relative contractions between the two
reductions. Since each contraction has constant term one, these
first variations add.

For each contribution to $Y_k(q^cz)$ in the classical character
product, exactly one inverse root has left endpoint at $q$-degree
zero. It has color $i$, is centered at $q^{d_i}z$ and cancels the sole
weight factor at degree zero. Its first-order scalar contribution
follows from the expansion at an independent spectral argument
\[
 J_i(x)=1+2\epsilon\left(\frac{q_i^{-1}x}{1-q_i^{-1}x}
                         -\frac{q_i x}{1-q_i x}\right)
                         +O(\epsilon^2).
\]
At $x=q_i v/q^a$ the coefficient of $(1-v/q^a)^{-1}$ in this
first variation is $2$. The other inverse roots have later left
endpoints, so their first variations are regular there. Summing
the contributions with their classical coefficients gives
$2mY_k(q^cz)$ in the dominant part of the polar coefficient
at first order in $\epsilon$.

If no generic
spectral divisor above $q^a$ were a pole, all remaining finite
spectral denominators would be units near $w/z=q^a$ on this
fiber, so their $\epsilon$-coefficients would be regular at
$v=q^a$. This proves existence. Uniqueness of the generic
divisor allows its simple pole $\kappa T_k(Ez)/(1-v/B)$ to be separated.
All remaining terms are regular near $v=q^a$ at each deformation
order, since their spectral denominators are units there.
The lowest order of the extracted term is the valuation of
$\kappa$, with leading output $\chi_k(q^cz)$. Comparing the coefficients of
$Y_k(q^cz)$ gives $\kappa=2m\epsilon+O(\epsilon^2)$ in the
coordinate $u=1-v/B$.

\end{proof}

The classical coefficient $m$ determines the first-order term
of the scalar multiplying $T_k(Ez)$.
For the exact scalar we need the coefficient of a single
monomial in the second input at the pole.

\begin{lemma}[The scalar in the polar Laurent coefficient]\label{qsc:isolated-scalar}
Under the assumptions of Lemma~\ref{qsc:isolated-simple} we use
the shifts $B,E$ and the array $N$ of
Lemma~\ref{qsc:isolated-marks}. We write $N_{i,r,s}=[X^rV^s]N_i$.
The coefficient $a_M$ of the exact monomial
$\nn{Y_i(z)^{-1}Y_k(Ez)}$ in $T_j(Bz)$ is scalar.
The coefficient of $(1-w/(Bz))^{-1}$ in $\mathcal N_{ij}(z,w)$
is $\kappa_{ij;k}T_k(Ez)$, where
\begin{equation}\label{qsc:kappa}
 \kappa_{ij;k}=
 \frac{(q_i^2-1)(t^2-1)}{q_i^2-t^2}\,a_M
 \prod_{(r,s)\ne(d_i,1)}J_i(q^rt^{-s})^{N_{i,r,s}}.
\end{equation}
\end{lemma}
\begin{proof}
Over $\mathbb Z[V^{\pm1}]$ the smallest $X$-degree in
$C(X,V)N$ comes only from the left endpoints of roots of the
corresponding colors. This argument works with signed exact
arrays since each position has one possible left endpoint of its color.
The degree-zero vector $e_i$ thus forces the entire first layer
to be one root $X^{d_i}V e_i$. Its left endpoint multiplies the
coefficient polynomial by $V^{-1}$, and the other colors have
zero left endpoint polynomial at degree zero. All further color-$i$ centers have
larger $X$-degree, so their $J_i$ factors are regular and nonzero
at the pole. The unique singular factor satisfies
\[
  \lim_{u\to0}u\,J_i(p_i(1-u))
       =\frac{(q_i^2-1)(t^2-1)}{q_i^2-t^2}.
\]
By Lemma~\ref{qsc:isolated-simple} the full product has only
a simple pole at $B$. In the formula for $W_M$ in
Proposition~\ref{qsc:poles}, the scalar contraction already
has a simple pole. A pole of the translated jet polynomial
would therefore give a higher pole on the retained exact
monomial. Only one pair of input monomials contributes to it,
so this higher pole could not cancel.

The translated polynomial is thus regular at $B$. Its value
there is constant in the jets, since the polar coefficient is
proportional to $T_k(Ez)$ and the highest term of $T_k$ has
no derivatives. Translation leaves the highest homogeneous
part of $P_M$ unchanged, and that part is independent of $v$.
Hence $P_M$ itself is constant. Multiplying the remaining
regular factors gives \eqref{qsc:kappa}.
\end{proof}

\Needspace{11\baselineskip}
\begin{theorem}[A simple pole with a fundamental current as coefficient]\label{qsc:isolated}
In the charged realization of Theorem~\ref{qsc:kernel}, the
inputs $T_i(z),T_j(w)$ are finite normally ordered expressions
over $K$ with root derivatives as in Definition~\ref{qsc:fieldclass}.
Both satisfy all $Q_l^+$ intertwiner equations. Their highest
terms $Y_i(z),Y_j(w)$ have coefficient one and no derivatives.
They satisfy the support bounds of Proposition~\ref{qsc:primitives}
and are regular at $t=1$ with reductions $\chi_i,\chi_j$.
We write $\mathcal N_{ij}(z,w)$ for their ordered product divided
by the contraction of their highest terms.

For an integer $a>0$ we write $H=e_i+X^ae_j$. We assume the
following two conditions for some $k\in I$ and $c\in\mathbb Z$.
\begin{enumerate}
\item[\textup{(i)}] \textup{\textbf{Dominant monomials.}}
Either $\mathcal D(H)=\{H,X^ce_k\}$ or the set of dominant
arrays on the projected support of the exact input pair, defined
after \eqref{qsc:test}, is $\{H,X^ce_k\}$.
\item[\textup{(ii)}] \textup{\textbf{Positive coefficient.}}
The monomial $Y_k(q^cz)$ occurs in $\chi_i(z)\chi_j(q^az)$
with coefficient $m>0$.
\end{enumerate}
Then the following assertions hold.
\begin{enumerate}
\item For this fixed $a$, exactly one integer $b$ gives a pole
of $\mathcal N_{ij}$ at $w=Bz$ with $B=q^at^{-b}$. This pole
is simple. The resulting current is the normalized $T_k$ of
Theorem~\ref{loc:fundamental-existence}(1) evaluated at $Ez$,
where $E=q^ct^{-e}$. The degrees satisfy
\eqref{qsc:qtriangle} and \eqref{qsc:ttriangle}, with
$0<c<a<R$ and $0<e<b<h$.
\item In the local coordinate $u=1-w/(Bz)$ the polar coefficient is
\begin{equation}\label{qsc:residue}
 [u^{-1}]\mathcal N_{ij}(z,w)=\kappa_{ij;k}T_k(Ez),
 \qquad \kappa_{ij;k}=2m\epsilon+O(\epsilon^2),\quad t=e^\epsilon,
\end{equation}
where \eqref{qsc:kappa} gives the exact scalar $\kappa_{ij;k}$.
\end{enumerate}
\end{theorem}
\begin{proof}
Lemma~\ref{qsc:isolated-simple} gives simplicity and the form of
the coefficient. Lemma~\ref{qsc:isolated-marks} determines its
unique possible spectral arguments, and Lemma~\ref{qsc:isolated-nonzero}
proves existence and the first deformation coefficient.
Lemma~\ref{qsc:isolated-scalar} gives the exact scalar.
\end{proof}

The two hypotheses play different roles. Dominance constrains
the possible output field and its argument. The positive
coefficient ensures that the corresponding pole survives.
In simply laced type, representation theory gives a way to
verify both conditions at once.

\subsection{Dominant monomials in products of two simply laced fundamental \texorpdfstring{\mbox{characters}}{characters}}

In this subsection we work in type $A,D$ or $E$ and assume
$0<a<h$. We show that every array in $\mathcal D(e_i+X^ae_j)$
occurs as the highest monomial of a composition factor of the
tensor product of the two fundamental modules. When the tensor
product has composition length two and the lower factor is
fundamental, this verifies both conditions in \eqref{qsc:test}.

We represent the highest $\ell$-weight of a composition factor
by its dominant monomial in the $q$-character. Our argument
uses representations of a Dynkin quiver to construct the
stratum of a graded quiver variety corresponding to each
candidate monomial.

Related questions occur in Dorey's rule for fundamental
quotients of tensor products of Yangian modules \cite{CPDorey}
and in the criterion for the monomial $1$ to occur in a product
of three simply laced fundamental $q$-characters \cite{YZDorey}.
Here we need the highest monomial of the lower composition
factor of a product of two modules.

We use the forward convention for $q$-characters in the quiver
argument. On $[0,a]$, reversal of spectral indices sends
$(l,r)$ to $(l,a-r)$, or equivalently $d(X)$ to $X^ad(X^{-1})$.
It exchanges the two endpoints and preserves the exponent
equation because $C_q(X^{-1})=C_q(X)$. We return to the backward
convention of Theorem~\ref{qsc:isolated} when stating the shifts.

A root centered at $(l,s)$ has endpoints $(l,s-1),(l,s+1)$
and contributes to the neighboring colors $(v,s)$ with $v\sim l$.
These vertices form a mesh in the repetition quiver. If
$\delta_l\in\{0,1\}$ records the bipartite class of $l$, then
$r+\delta_l\bmod 2$ is constant on the vertices $(l,r)$ of
each mesh. By the extreme-degree argument, a nonempty root
array in one parity class needs two available endpoints in
that class. If the input parities differ, only the highest
monomial is possible.

Otherwise we work in the parity class of $x=(i,0)$ and $y=(j,a)$.
The two \emph{framings} are one-dimensional graded auxiliary
spaces at $x$ and $y$. We orient the Dynkin quiver $Q$ from
the bipartite class of $j$ to the other class. The height
$\xi_l$ is $a$ on the class of $j$ and $a-1$ on the other.
We write $\operatorname{rep}Q$ for the category of finite-dimensional
complex representations of $Q$. Under the identification of the
repetition quiver with the indecomposables in
$D^b(\operatorname{rep}Q)$, the object $E_{l,r}$ assigned to
$(l,r)$ is a representation in degree zero for
\[
                  \xi_{l^*}-h<r\le\xi_l ,
\]
where $l^*$ is the longest-element involution. The upper
boundary consists of the indecomposable injectives
$E_{l,\xi_l}$. The lower boundary is excluded since
$E_{l,\xi_{l^*}-h}[1]\simeq E_{l^*,\xi_{l^*}}$
\cite[Theorem~3.2 and Remark~3.4]{qscFujita}. Since $a<h$ and only $y$ is
occupied at degree $a$, the vertices used in the exponent
equation and its meshes all satisfy the displayed inequalities.
In particular $U_0=E_{i,0}$ and $V_0=E_{j,a}$ are representations,
and $V_0$ is injective. We also write $E_x=U_0$ and $E_y=V_0$.

\begin{proposition}[Dynkin degenerations and strata of the graded quiver variety]
\label{loc:dynkin-inputs}
\leavevmode
\begin{enumerate}
\item \textup{\textbf{Degeneration.}}
For representations $M,N$ of a Dynkin quiver $Q$ with the
same dimension vector, the orbit of $N$ lies in the closure
of the orbit of $M$ if and only if
\[
 \dim\operatorname{Hom}_Q(P,M)\le\dim\operatorname{Hom}_Q(P,N)
\]
for every indecomposable $P$ \cite{qscBongartz}.

\item \textup{\textbf{Extensions.}}
The two one-dimensional framings are at vertices \(x=(i,p)\)
and \(y=(j,r)\) with \(p\le r\). We assume that \(E_x\)
and \(E_y\) both lie in \(\operatorname{rep}Q\) in degree zero
for the chosen orientation. Then the graded affine quiver variety
is the space of extensions of the framing
simple $S_y$ by $S_x$ in the singular Nakajima category of
\cite{qscKS}. Its dimension is $\dim\operatorname{Ext}^1_Q(E_y,E_x)$
\cite[Corollary~4.8]{qscFujita}. The stratification functor
$\Phi_Q$ sends an extension with middle term $L$ to a triangle
\[
 E_x\longrightarrow\Phi_Q(L)\longrightarrow E_y
       \longrightarrow E_x[1]
 \quad\text{in }D^b(\operatorname{rep}Q).
\]

\item \textup{\textbf{Strata and composition factors.}}
Two framing extensions belong to the same stratum precisely
when their images under $\Phi_Q$ have isomorphic middle terms.
The stratum with zero root multiplicities consists of the origin.
The monomial of a stratum is the product of the labels of the
indecomposable summands of its image, counted with multiplicity
\cite[Theorem~4.11]{qscFujita}. The nonempty strata give the
highest monomials of the composition factors by the
intersection-complex multiplicity formula at the origin
\cite[Theorem~14.3.10]{NakGeom} in the graded form of
\cite[Theorem~4.10]{qscFujita}.
\end{enumerate}
\end{proposition}

We first use the degeneration criterion to pass from a dominant
array to a representation. We then realize this representation
as the middle term of an extension and identify its stratum.

\begin{lemma}[Dominant monomials and Dynkin degenerations]\label{loc:mesh-balance}
For $d=H-C_qn\ge0$ with $n\ge0$, the representation
$M=\bigoplus_{l,r} E_{l,r}^{\oplus d_{l,r}}$ has the dimension vector
of $U_0\oplus V_0$, and the orbit of $U_0\oplus V_0$ lies in
the closure of the orbit of $M$.
\end{lemma}
\begin{proof}

The column of a root at $(l,s)$ is the relation of the almost split
sequence
\[
 0\longrightarrow E_{l,s-1}\longrightarrow
   \bigoplus_{v\sim l}E_{v,s}\longrightarrow E_{l,s+1}
   \longrightarrow0 .
\]
In particular $M$ and $U_0\oplus V_0$ have the same dimension
vector. Applying $\operatorname{Hom}(P,-)$ to this sequence for an
indecomposable $P$ gives a defect of one if $P=E_{l,s+1}$ and
zero otherwise. Indeed, every map into $E_{l,s+1}$ that is not a
split epimorphism factors through the right almost split map. The
quotient for the target itself consists of the scalar class of
the identity. Summing the defects with coefficients $n_{l,s}$
gives
\[
 \dim\operatorname{Hom}_Q(P,U_0\oplus V_0)
 -\dim\operatorname{Hom}_Q(P,M)
 =\sum_{l,s} n_{l,s}\mathbf1_{P\simeq E_{l,s+1}}\ge0 .
\]
Proposition~\ref{loc:dynkin-inputs}(1) now gives the claimed
orbit inclusion.
\end{proof}

\begin{lemma}[Realization as an extension]\label{loc:middle-extension}
Every representation $M$ in Lemma~\ref{loc:mesh-balance} occurs
in an exact sequence $0\to U_0\to M\to V_0\to0$.
\end{lemma}
\begin{proof}
We seek an extension class in $\operatorname{Ext}^1_Q(V_0,U_0)$.
The obstruction to deforming the submodule $U_0$ at the split
point lies in the opposite group $\operatorname{Ext}^1_Q(U_0,V_0)$.

The incidence variety of quiver representations
with an invariant graded subspace of dimension vector $\dim U_0$
is a vector bundle over a product of Grassmannians. At the split
representation with submodule $U_0$, the missing tangent blocks in
the projection to representations are the maps from $U_0$ to $V_0$
along the arrows. Varying the invariant subspaces adds the standard
quiver coboundaries to these blocks, so the cokernel of the
differential is $\operatorname{Ext}^1_Q(U_0,V_0)$, which vanishes
because $V_0$ is injective. The projection is therefore smooth at
the split point. By rigidity of $U_0$ and $V_0$, the conditions
that the submodule and quotient be isomorphic to them are open.
The image of this open locus contains a neighborhood of the split
representation. By the preceding lemma, that neighborhood meets
the orbit of $M$, giving the desired exact sequence.

\end{proof}

\begin{lemma}[Occurrence of the prescribed highest monomial]
\label{loc:balanced-occurrence}
For the array $d$ of Lemma~\ref{loc:mesh-balance}, the monomial
$\mathsf Y(d)$ is the highest monomial of a composition factor
of the tensor product with highest array $H=e_i+X^ae_j$.
\end{lemma}
\begin{proof}
With $x=(i,0)$ and $y=(j,a)$, the map from framing extension
classes to $\operatorname{Ext}^1_Q(V_0,U_0)$ assigns to each
class the connecting morphism $V_0\to U_0[1]$ of the triangle
in Proposition~\ref{loc:dynkin-inputs}(2). This map is
$\mathbb C$-linear. Additivity and naturality of the connecting
morphism for $\Phi_Q$ give compatibility with Baer sums.
A pushout along a scalar multiple of the identity on $S_x$
multiplies the connecting morphism by the same scalar, since
$\Phi_Q$ is $\mathbb C$-linear.

A class in its kernel gives a split triangle. The middle term
is then isomorphic to $U_0\oplus V_0$, the image of the split
framing extension. By Proposition~\ref{loc:dynkin-inputs}(3)
the class belongs to the stratum of the origin, which consists
only of the origin. Thus the map is injective. The dimension
equality in part~(2) makes it surjective.

By Lemma~\ref{loc:middle-extension}, $M$ is the middle term of
an extension in the image. Its stratum is therefore nonempty
and has monomial $\mathsf Y(d)$, the product of the variables
labeling the summands of $M$. The criterion in
\cite[Theorem~4.10(1)]{qscFujita} proves occurrence.
\end{proof}

\begin{proposition}[Dominant monomials in simply laced type]\label{qsc:ade}
In type $A,D$ or $E$, for $0<a<h$, the following three sets
agree under the identification $d\longleftrightarrow\mathsf Y(d)$.
\begin{enumerate}
\item the arrays in $\mathcal D(e_i+X^ae_j)$,
\item the dominant monomials in $\chi_i(z)\chi_j(q^az)$,
\item the highest $\ell$-weights of the composition factors of
the corresponding tensor product of fundamental modules.
\end{enumerate}
If the tensor product has composition length two and the lower
factor is fundamental with highest monomial $Y_k(q^cz)$ in the
backward convention, then both conditions in \eqref{qsc:test}
hold. Theorem~\ref{qsc:isolated} gives the pole at
$w/z=(q/t)^a$ and the output current $T_k((q/t)^cz)$ up to
a nonzero scalar.
\end{proposition}

\begin{proof}
A composition factor's highest monomial occurs in the character
product by additivity and positivity. Every dominant monomial in
that product lies in $\mathcal D(H)$ by the simple-root support
of fundamental characters. If the endpoints have different
parities, only the highest monomial is possible, and it occurs.
For endpoints of the same parity,
Lemmas~\ref{loc:mesh-balance}--\ref{loc:balanced-occurrence}
show that every member of $\mathcal D(H)$ occurs as the highest
monomial of a composition factor. This proves the two set
equalities.

In the case of length two, the only two such monomials have
arrays $H$ and $X^ce_k$. The lower monomial occurs with
positive coefficient. Its lowering array satisfies
$C_qn=e_i+X^ae_j-X^ce_k$, so Lemma~\ref{qsc:evaluations}
gives $0<c<a<R=h$. In simply laced type we may take $g=f$,
and \eqref{qsc:qtriangle} and \eqref{qsc:ttriangle} then give
$b=a$ and $e=c$.
\end{proof}

\subsection{A simply laced path and the triple bond of \texorpdfstring{$G_2$}{G2}}

In this subsection we apply the two versions of the criterion
to explicit products. For a simply laced path the exponent
inequalities determine the lowering array, and
Proposition~\ref{qsc:ade} gives occurrence. In type $G_2$ we
need the projected support of the exact inputs. For the short
color $s$, a zero of the relative contraction $J_s$ rules out
one of the arrays allowed by the exponent inequalities.

In a simply laced diagram, we write the unique path from $i$ to $j$
as $i=i_0,i_1,\ldots,i_L=j$, and use $a=L+2$. In a nonzero
solution of the exponent equation the roots at levels
$1$ and $a-1$ have colors $i$ and $j$ with multiplicity one.
The coefficient inequalities bound the support at level $r$ by the
vertices within distances $r-1$ of $i$ and $a-1-r$ of $j$.
The two bounds sum to $L$, so the only candidate there is $i_{r-1}$.
At each step along the path the count is at most the preceding
count, since the preceding root is the only one that can supply
the required weight at the left endpoint. The first and last
counts are both one, so every count is one. The nonempty
lowering array is therefore
\[
                    n=\sum_{s=0}^{L} X^{s+1}e_{i_s}.
\]
After cancellation along the path, the output has one weight
for each edge leaving it. If the only such edge joins $i_{c-1}$
to $k$, then $\mathcal D(H)=\{H,X^ce_k\}$. For $L+2<h$,
Proposition~\ref{qsc:ade} gives the required occurrence.
Thus the pole and output shifts are $(q/t)^{L+2}$ and $(q/t)^c$,
respectively.

For example, in $E_8$ the path $1,3,4,5,6,7,8$ has length six.
Its only outgoing edge joins the third vertex $4$ to $2$, so
\[
              \mathcal D(e_1+X^8e_8)=\{e_1+X^8e_8,X^3e_2\}.
\]
Since $8<30$, both conditions in \eqref{qsc:test} hold.
With $p=q/t$ and $u=1-w/(p^8z)$, Theorem~\ref{qsc:isolated}
gives
\[
        [u^{-1}]\mathcal N_{1,8}(z,w)
             =\kappa_{1,8;2}\,T_2(p^3z).
\]
The unique root of color $1$ on the path supplies the singular
factor in \eqref{qsc:kappa}.

In type $G_2$, the exponent inequalities alone allow an extra
candidate. We write $s,l$ for the short and long colors and
use row and column order $(s,l)=(2,1)$. For the product of
two long currents we have $H=(1+X^8)e_l$ and
\[
 C_q(X)=\begin{pmatrix}X+X^{-1}&-(X^2+1+X^{-2})\\
                         -1&X^3+X^{-3}\end{pmatrix}.
\]
There are two nonhighest solutions of the exponent equation. For
$n_F=(X^2+X^4+X^6)e_s+(X^3+X^5)e_l$ one finds
$H-C_qn_F=X^4e_l$. Omitting the middle short root gives
$H-C_q(n_F-X^4e_s)=(X^3+X^5)e_s$.
These exhaust the possibilities. The endpoints force long centers at $3,5$
with multiplicity one, and bound the short centers to $[1,7]$.
The short inequalities at degrees $0,8$ force the counts at
$1,7$ to vanish.
The long inequality at $1$ excludes the long center $4$. The long
inequalities at $2,6$ force the short counts at $2,6$ to be at
least one. The short inequalities at $1,7$ bound them by one.
The same inequalities at degrees $2,6$ exclude short centers at
$3,5$, and the short inequality at $3$ allows zero or one at $4$.

By the endpoint argument the first input must contribute
$Y_l(z)$. In the second input the first lowering creates three
weight factors of color $s$,
\[
 \nn{Y_l(w)A_l(wq^{-3}t)^{-1}}
  =\nn{\frac{Y_s(wq^{-5}t)Y_s(wq^{-3}t)Y_s(wq^{-1}t)}
            {Y_l(wq^{-6}t^2)}} .
\]
The candidate $(X^3+X^5)e_s$ would require lowering the two
outer factors while retaining the middle one. For the lowering
centered at $wq^{-2}t^2$, the relative argument with respect
to the middle factor is
\[
        \frac{wq^{-2}t^2}{wq^{-3}t}=qt,\qquad J_s(qt)=0
\]
by \eqref{qsc:J}. The remaining long lowering needs a factor
created by this excluded move. Thus the extra candidate is
absent from the projected support of the exact pair.

Lowering all three weight factors of color $s$ and then
lowering once more in color $l$ gives the term $a_M M(w)$
in $T_l(w)$ with
\[
 \begin{gathered}
 M(w)=:\!Y_l(wq^{-4}t^2)Y_l(wq^{-8}t^4)^{-1}\!:,\\
 a_M=J_l(q^{-1}t)
 =\frac{(q^2-q^{-2})(qt-q^{-1}t^{-1})}
        {(q-q^{-1})(q^2t^{-1}-q^{-2}t)}.
 \end{gathered}
\]
The three short lowerings together have coefficient one.
The remaining long weight factor supplies $a_M$, in agreement
with \cite[(A.31), (A.33)]{bp}.

It remains to verify occurrence. At $t=1$ the coefficient
$a_M$ is one. At $w=q^8z$ the monomial $M(w)$ reduces to
$Y_l(q^4z)/Y_l(z)$. Among the three zero-weight terms of
the long field in \cite[(A.31)]{bp}, only this one gives the
required ratio. The other two retain short-color variables at
distinct $q$-degrees. Multiplication by the highest term of the
first input therefore gives
\[
           [Y_l(q^4z)]\,\chi_l(z)\chi_l(q^8z)=1.
\]
Thus $\mathcal D(H)$ contains three arrays, but only $H$ and
$X^4e_l$ are dominant on the projected support of the exact
pair. The second version of the criterion applies.

The denominator in $M(w)$ cancels $Y_l(z)$ precisely when
$wq^{-8}t^4=z$. Thus $B=q^8t^{-4}$ and the remaining factor is
$Y_l(Ez)$ with $E=q^4t^{-2}$. The two long-root centers
relative to $z$ are $q^3t^{-1}$ and $q^5t^{-3}$. With
$u=1-w/(Bz)$, equations \eqref{qsc:kappa} and
\eqref{qsc:residue} give
\[
 [u^{-1}]\mathcal N_{ll}(z,w) = \frac{(q^3-q^{-3})(t-t^{-1})}{q^3t^{-1}-q^{-3}t}\,
 J_l(q^{-1}t)J_l(q^5t^{-3})
                 T_l(q^4t^{-2}z).
\]
Both regular factors $J_l(q^{-1}t)$ and $J_l(q^5t^{-3})$
specialize to one at $t=1$. The scalar multiplying the current
therefore begins with $2\epsilon$ for $t=e^\epsilon$, as
predicted by \eqref{qsc:residue} with $m=1$.

\section{Realizing quantum cluster multiplication by screened currents}\label{sec:screened-section}\label{app:normalized-currents}

In this section we realize quantized functions of the Miura ratios
of a universal $q$-Wronskian as screened currents.
Section~\ref{qsc:fusions} gives screened fields with prescribed
classical limits. To realize the quantum algebra we must also
specify how to multiply their representatives. We first construct
lifts of products of classical fields at prescribed spectral
arguments. We then choose a screened representative of each
discrete element and define a product on these representatives
that realizes multiplication in $\mathcal K_v$ and the quantum
mutations in its cluster charts.

We use the spectral component and coefficient ring of
Section~\ref{atlas:sec:depth}. Thus $R=R_+$ on the $t=1$ branch
and $R=R_-$ on the $q=1$ branch. With $F=\operatorname{Frac}R$,
the two scalar extensions of the discrete algebra are
\[
 \mathcal K_{v,R}
  =\mathcal K_v\otimes_{\mathbb Z[v^{\pm1/2}]}R,\qquad
 \mathcal K_{v,F}=\mathcal K_{v,R}\otimes_R F .
\]

We start with the doubly screened families of
Theorem~\ref{loc:fundamental-existence}(2). For projection on a
given branch we use only the equations of its regular family,
as in Theorem~\ref{loc:finite-input}.
To evaluate a normalized product at coincident arguments, we first
keep the arguments independent and remove the principal parts at
finite nonzero poles. This operation can introduce logarithmic
derivatives of the weight fields. We therefore work with the full
class of normal symbols of Definition~\ref{qsc:fieldclass}.

\begin{definition*}[Screened normal symbols on a branch]
The space $\mathscr S_F$ consists of neutral fields on the chosen
component that admit finite normally ordered expressions over $F$
and satisfy the screening equations of the regular family,
$Q^+$ on the $t=1$ branch and $Q^-$ on the $q=1$ branch.
We identify each field with its normal symbol. A doubly screened
field satisfies either screening requirement.

For a single input at scale $x$ we extend the scalar field of
Definition~\ref{qsc:fieldclass} from $\mathbb C(q,t)$ to $F$.
The variable $x$ enters only through the shifted fields and their
derivatives. Their arguments have the form $q^a t^{-b}x$
with $a,b\in\mathbb Z$. In the conventions of
Section~\ref{atlas:sec:depth} we write these as
\[
 \begin{array}{c|c|c|c}
 \text{branch}&\text{argument}&\text{spectral index }k
                         &\text{remaining argument}\\ \hline
 t=1 &q^a v^b x,\quad v=t^{-1}&a&xv^b\\
 q=1 &t^{-b}v^a x,\quad v=q&b&xv^a
 \end{array}
\]
The weight labels $(i,-k)$ must lie in the chosen component.
In particular, all remaining arguments of one input lie in
$xv^{\mathbb Z}$. We use the same shifts for its reference
monomials and for the arguments of its logarithmic derivatives.
Auxiliary arguments used for differentiation are independent
until we evaluate the derivatives.

We use $\mathscr S_F^0$ to record the condition that the scalar
coefficients are invariant under dilation of each input separately,
with its internal shifts fixed. For a single input this is automatic
under the preceding convention. The $R$-submodule $\mathscr S_R$ of
$\mathscr S_F$ consists of symbols whose coefficients lie in $R$
after cancellation and Taylor evaluation of divided differences
at coalescing arguments. Individual summands may have poles in
the deformation parameter.
\end{definition*}

The $j$th input has its own variable $x_j$, called its external
scale. In normalized products at independent scales we temporarily
allow rational scalar factors in $F(x_1,\ldots,x_s)$. The maps
$\rho$ and $\pi$ defined below act on symbols coefficientwise over
this extension. The scalar factors can depend on the ratios of
the scales until extraction and evaluation.

An \emph{allowed} assignment $\boldsymbol b$ sends $x_j$ to
$b_j=bv^{m_j}$ with $m_j\in\mathbb Z$ and a common nonzero
scale $b$. Here $j$ records the input position, whereas the
vacuum normalization $b_j$ in Section~\ref{qsc:free-bosons} is
indexed by color. We keep $b$ as a variable or evaluate it at a
unit of $R$. The ratios $x_j/x_i$ remain free before extraction.
Within an input, repeated labels may already carry different
powers of $v$.

The projection $\Pi_{\rm dom}$ of Lemma~\ref{qsc:dominant}
selects terms and retains their spectral arguments. Here
$\pi=\rho\SymbolChange$ first changes the normal symbols.
The map $\rho$ then discards terms containing field derivatives
and collects terms with the same discrete exponents. This
projection retains $v$ and can send different fields to the same
element of $\mathcal K_{v,F}$.

Usual operator composition retains the contractions between fields
at independent spectral arguments. To compare it with the product
$\star$ of the weight torus, we decompose the exponent of each monomial into
a component in the lattice generated by root exponents and a
component in a fixed complement. The
modified Wick product $\diamond$ removes the contraction between
the two complementary components. A change of normal symbols and
ordered Laurent-polynomial extraction then give the regularized
product $\mu$. On $\mathscr S_F^0$ the discrete projection $\pi$
carries $\mu$ to $\star$ and identifies the quotient by
$\ker(\pi|_{\mathscr S_F^0})$ with $\mathcal K_{v,F}$.

A \emph{section} of $\pi$ is a right inverse $\sigma$ that chooses
a screened representative $\sigma(f)$ of each discrete element
$f$, so that $\pi(\sigma(f))=f$. For $U,V$ in its image we define
\[
 U\star_\sigma V=\sigma\bigl(\pi(\mu(U,V))\bigr).
\]
The regularized product $\mu$ supplies a screened field. Applying
$\sigma\pi$ replaces it by the chosen representative of its
discrete image. These representatives retain their spectral
arguments for calculations of operator coefficients.

We prove integrality of $\mu$ when
the inputs are integral separately in each coset of the sublattice
generated by root monomials with their full spectral arguments.
For the section \(\sigma\) we give an independent integrality argument
using an ordered basis.

\subsection{Laurent-polynomial extraction and lifts regular at the parameter divisors}\label{sec:laurent-extraction}

In this subsection we construct a normally ordered field whose reductions are
the prescribed products of classical fields. A normalized operator
product can have a pole at the required arguments, so direct
evaluation need not define that field. We remove its principal parts at finite nonzero poles and evaluate the remaining Laurent polynomial.
When the inputs are regular on both classical parameter divisors, the result
lifts both classical products, including at coincident arguments.

\begin{definition}[Laurent-polynomial extraction]\label{def:laurent-extraction}
For a rational function \(f(s)\), the Laurent polynomial \(L_s f\) is the sum of
its strictly negative powers at \(s=0\) and its nonnegative powers
at \(s=\infty\), written in powers of \(s\). Both sums are finite,
and \(L_s f\) is a Laurent polynomial. For a normalized product of fields
we apply $L_s$ to each rational matrix coefficient between fixed
energy subspaces.
\end{definition}

The extraction fixes Laurent polynomials and removes the principal
parts at finite nonzero poles. Even for two variables the order of
extraction matters.

\smallskip
\noindent\textit{Example.}
The function
\[
 f(x_1,x_2)=\frac{1}{1-x_2/x_1}=1+\frac{x_2}{x_1-x_2}
\]
has a pole at $x_1=x_2$. As a function of $x_1$ its
Laurent-polynomial part is $1$. As a function of $x_2$ it is
regular at zero and vanishes at infinity, so its Laurent-polynomial
part is $0$. Thus extracting first in $x_1$ gives $1$, whereas
extracting first in $x_2$ gives $0$.

For a nonzero argument $b$, the residue theorem gives
\begin{equation}\label{e:allpoles}
 (L_s f)(b)=\sum_{a\in\{b\}\,\cup\,\{\text{nonzero finite poles of }f\}}
                 \Res_{s=a}\frac{f(s)}{s-b}\,ds .
\end{equation}
The union in the sum counts $b$ once even when $b$ is a pole.
Indeed, $f-L_s f$ is the sum of the principal parts at the finite
nonzero poles. Each principal part is regular at zero and decays
at infinity. It contributes no residue to $f(s)\,ds/(s-b)$ at
either endpoint. The sum of the two endpoint residues is therefore
the same as for $L_s f$, namely $-(L_s f)(b)$.

\begin{lemma}[Extraction and reduction at a parameter divisor]\label{mq:projection}
We write $\mathcal O$ for the local ring at the generic point
of either classical parameter divisor. The assertion holds for
$A=\mathcal O$ and for its completion $A=R$.
We consider rational functions $f$ in independent
variables $z_1=s,z_2,\ldots,z_m$, with numerator in
$A[z_1^{\pm1},\ldots,z_m^{\pm1}]$ and denominator a product of
binomials $1-\lambda z_j/z_i$ with $i\ne j$ and $\lambda\in A^\times$.
For a Laurent monomial $b$ in $z_2,\ldots,z_m$ times a unit of $A$,
$(L_s f)(b)$ belongs to the same class in the remaining variables.
Extraction followed by evaluation commutes with reduction in $A$
and introduces no new denominator involving $b$. A common factor
independent of $s$ may be taken outside $L_s$.
\end{lemma}
\begin{proof}
At zero we write each denominator binomial involving $s$ as a
monomial unit times $1-cs$, with $c$ a Laurent monomial in the
remaining variables times a parameter unit. At infinity we do
the same with $s^{-1}$. To obtain the strictly negative powers
at zero and the nonnegative powers at infinity, we need only
finitely many terms of the geometric series in each expansion.
Their coefficients belong to $A[z_a^{\pm1}:a\ne1]$ localized
at the original binomials independent of $s$. Substitution of the
monomial $b$ preserves this localization. Since both expansions
take place over $A$, they commute with reduction. In particular,
even when poles coalesce, we never divide by differences of their
positions.
\end{proof}

For complete normally ordered expressions, the two properties needed
below are preservation of integral coefficients and compatibility with
the screening charges.

\begin{lemma}[Integral coefficients after clearing denominators]
\label{atlas:lem:cleared-integral}
The input fields are regular at the chosen classical divisor and
admit finite normally ordered expressions over $K$ with root
derivatives as in Proposition~\ref{p:wick}. We form their normalized product $W$
at independent arguments. For each prescribed list of Euler
derivatives in these arguments, a single product $P$ of spectral
binomials with parameter units clears the denominators of the
differentiated product at all input and output degrees. The cleared
matrix coefficients are Laurent polynomials integral at the chosen
divisor. If the inputs are regular at the generic points of both
classical divisors, $P$ can be chosen with nonzero reduction at both.
\end{lemma}
\begin{proof}
Each Euler derivative can raise the multiplicity of an existing
pole. We choose a common denominator $P$ for the relative Wick
factors, increasing the powers of its binomials to account for all
the prescribed derivatives. This choice depends only on the factors
and the derivative orders. Independence of the arguments and the
unit condition on the parameters give $P$ nonzero reduction on
either divisor.

At fixed input and output energies we expand the differentiated
product multiplied by $P$ in normally ordered oscillator monomials.
The coefficients are Laurent polynomials in the arguments. The ordered product of the integral fields and
its normalization by the contractions of the reference monomials have integral radial expansions.
If a negative power of the uniformizer survived in a cleared
coefficient, the lowest such power would have a nonzero Laurent
polynomial as coefficient, with zero radial expansion in independent
variables. Injectivity of this expansion rules out such a pole.
The argument applies at each divisor where the inputs are regular.
\end{proof}

\begin{lemma}[Finite normally ordered form and screening under extraction]
\label{atlas:lem:local-extraction}
Suppose the input fields admit finite normally ordered expressions
with root derivatives. We form their normalized product at
independent arguments. Its coefficients
are rational, with the spectral denominators of
Proposition~\ref{p:wick}(1) and pole orders bounded independently
of the input and output degrees. Successive extraction of
the Laurent-polynomial part and evaluation at nonzero monomial
arguments, in a fixed order, give a field admitting a finite
normally ordered expression with rational coefficients.
If the modes of the original product intertwine the specified
screening charges, the modes of the extracted field intertwine
the same charges. Under the hypotheses of
Lemma~\ref{atlas:lem:cleared-integral}, extraction also preserves
integrality at the chosen parameter divisors.
\end{lemma}
\begin{proof}
We apply Lemma~\ref{mq:projection} in the prescribed order and
compute each step on the generic fiber by \eqref{e:allpoles}.
At a pole of order $d$ distinct from the evaluation point, the
residue uses Taylor coefficients of the normally ordered product
through order $d-1$. When the two points coincide, the kernel
$1/(s-b)$ supplies one further pole, so order $d$ suffices.
The bound on $d$ is independent of the input and output degrees.
Each residue
thus produces a finite sum of normally ordered expressions with
rational coefficients and finitely many argument derivatives.
The same argument applies at the next step. The resulting derivatives
can involve weights as well as roots.

Finally the two sides of each charge intertwining equation for the
product at independent spectral arguments are equal in its ordered radial expansion. The
scalar normalizing factor commutes with the charge. For a fixed total mode
and finite input energy the charge and that total mode change energy
by fixed integers on the two sectors. All intermediate spaces at
these changes of energy are finite dimensional. Consequently the
rational matrix coefficients of the equality with independent spectral arguments can be
differentiated and subjected to the same scalar residue functionals
on both sides. The equality persists at each step of the indicated
order of extraction. Integrality follows from
Lemmas~\ref{mq:projection} and~\ref{atlas:lem:cleared-integral}.
\end{proof}

\begin{theorem}[Simultaneous lift at the two classical divisors]\label{t:lift}
The fundamental fields $W_1,\ldots,W_s$ admit finite normally
ordered expressions over $K$ with root derivatives as in
Proposition~\ref{p:wick}. They are regular at the generic points
of both classical divisors and intertwine the same screening family
on the prescribed input and target sectors.

For each $j$, we prescribe an integer $r_j\geq 0$ and a monomial
argument $a_j$ that is a unit at both divisors. These arguments
are independent of the variables $z_1,\ldots,z_s$ and may coincide.
Write $D_{z_j}=z_j\partial_{z_j}$. Each fixed order of extraction
gives a single field $W$ admitting a finite normally ordered
expression over $K$. It is regular at both generic points and
satisfies
\[
 \left.W\right|_{\mathfrak p}
   =\prod_{j=1}^s
      \left.\Bigl(D_{z_j}^{r_j}(W_j|_{\mathfrak p})(z_j)\Bigr)
      \right|_{z_j=a_j|_{\mathfrak p}},
 \qquad \mathfrak p\in\{(t-1),(q-1)\}.
\]
The lift $W$ involves only finitely many logarithmic derivatives
and intertwines the same family. Doubly screened inputs give a
doubly screened lift.
\end{theorem}
\begin{proof}
We apply $\prod_j D_{z_j}^{r_j}$ to the full normalized product
while its arguments are independent. By
Lemmas~\ref{atlas:lem:cleared-integral} and~\ref{atlas:lem:local-extraction},
ordered extraction and evaluation give a rational field
intertwining the same charges and regular at both generic points.

At the generic point of either divisor all the determinants
$\det C(q^n,t^n)$, $n\ge1$, are units, as in the proof of
Proposition~\ref{p:wick}. Thus its part~(3) identifies the
reduction of the full normalized product at independent arguments
with the product of the reduced inputs, allowing cancellation
between summands before reduction. Euler differentiation
in the independent variables commutes with reduction, so on each fiber we obtain the product of
the separately differentiated inputs. Its finite-energy matrix
coefficients are Laurent polynomials. By Lemma~\ref{mq:projection},
each extraction commutes with reduction and fixes these polynomials. Thus on
each fiber extraction followed by evaluation amounts to substitution
of the reduced arguments, as asserted.
\end{proof}

If the inputs are regular at only one parameter divisor, the same
extraction gives a lift there. We apply this observation at $t=1$
to $q$-characters. We write $\chi_q(V)(z)$ for the $q$-character
of $V$ with all spectral arguments multiplied by $z$.

\Needspace{8\baselineskip}
\begin{corollary}[Screened lifts of $q$-characters]\label{atlas:cor:q-character-lifts}
We assume that $V$ is a finite-dimensional module of type~$1$
over $U_q(\widehat{\mathfrak g})$ and that $\chi_q(V)(z)$ is
a polynomial with integer coefficients in the fundamental
$q$-characters $\chi_i(q^kz)$, where the labels $(i,-k)$
belong to the chosen component of the spectral quiver. Then
there exists a doubly screened field $T_V(z)$ given by a finite
normally ordered expression with coefficients in $\mathbb C(q,t)$.
It is regular at $t=1$ and satisfies
\[
                     T_V(z)\big|_{t=1}=\chi_q(V)(z).
\]
\end{corollary}

\begin{proof}
The classes of fundamental modules with spectral shifts generate
the representation ring \cite[Corollary~2]{FRq}. We use the
polynomial expression for $\chi_q(V)(z)$ in the corollary,
with shifts in the chosen component. For each product
$\prod_{\ell=1}^s\chi_{i_\ell}(q^{k_\ell}z)$ we start with the
fields $T_{i_\ell}(z_\ell)$ of
Theorem~\ref{loc:fundamental-existence}(1) at independent
arguments. They are regular at $t=1$ and satisfy both families
of screening equations. Proposition~\ref{p:wick} applies to
their normalized product.

We take the Laurent-polynomial parts in a fixed order,
evaluating each at $z_\ell=q^{k_\ell}z$ after extraction.
By Lemma~\ref{atlas:lem:local-extraction} the resulting field
admits a finite normally ordered expression over $\mathbb C(q,t)$,
is regular at $t=1$ and remains doubly screened. By Lemma~\ref{mq:projection},
reduction at $t=1$ commutes with extraction and evaluation.
By Proposition~\ref{p:wick}(3) the full normalized product
reduces to the product of the fundamental characters, whose
finite-energy matrix coefficients are Laurent polynomials. Extraction fixes these coefficients,
so the reduction is $\prod_{\ell=1}^s\chi_{i_\ell}(q^{k_\ell}z)$.
Taking the same linear combination of these lifts as in the
polynomial for $\chi_q(V)(z)$, with the identity field for the
constant term, gives $T_V(z)$.
\end{proof}

Theorem~\ref{t:lift} uses the same inputs at both generic points.
Suppose instead that two prescribed reductions are realized by
rational fields $T_i^+$ and $T_i^-$ regular at $t=1$ and $q=1$,
respectively. We can interpolate between them by setting
\begin{equation}\label{e:interpolate}
 \widehat T_i=\frac{(q-1)^N T_i^+ +(t-1)^N T_i^-}
 {(q-1)^N+(t-1)^N}.
\end{equation}
Choose a positive integer $N$ larger than every pole order of
the coefficients of the two fields at the opposite divisors.
At the generic point of $t=1$ the denominator reduces to the
unit $(q-1)^N$ and $(t-1)^N T_i^-$ vanishes. At $q=1$ the roles
are reversed. The two scalar weights sum to one, so interpolation
preserves a common normalized highest term. By linearity it also
preserves every screening equation satisfied by both inputs.

In particular, take $T_i^+=T_i$ and let $T_i^-$ be the corrected
field $\widetilde U_i$ of Theorem~\ref{loc:fundamental-existence}(3).
Equation~\eqref{e:interpolate} gives a single doubly screened
rational field $\widehat T_i$ with both prescribed reductions,
the fundamental $q$-character at $t=1$ and the folded fundamental
character at $q=1$. Its highest term is $Y_i(z)$ with coefficient
one. The argument gives no regularity statement at the
intersection of the divisors.

To use interpolated fields in Theorem~\ref{t:lift}, one must
also check the root-derivative hypothesis and the finite binomial
form of the relative contractions in Proposition~\ref{p:wick}
for all products, including mixed products of the two families,
with the same reference monomials. In the example above the
corrections in $\widetilde U_i$ may introduce weight derivatives.

\subsection{Leading contractions and the skew form of the weight torus}\label{app:scalar-projection}

In this subsection we compare normalized products with multiplication
in the weight torus. We separate each weight--root contraction into
a leading factor and a regular quotient. For an inverse root these
are $J_i^0(r,x)$ and $J_i(y)/J_i^0(r,x)$, respectively. The
leading factors determine the pairing of a weight with a root.
The regular quotients enter the change of normal symbols in
Section~\ref{atlas:sec:gauge}.

\subsubsection{The contraction at a fixed index difference}

In this subsubsection we compute the leading factor at a fixed
difference of spectral indices and prove that the remaining
quotient is a unit at the allowed arguments.

A weight of color \(i\) and an inverse root of color \(i\)
contract with factor
\begin{equation}\label{atlas:eq:J}
 J_i(y)=
 \frac{(1-q_it y)(1-q_i^{-1}t^{-1}y)}
      {(1-q_it^{-1}y)(1-q_i^{-1}t y)},
\end{equation}
in the argument ratio $y$ of root to weight. The factor for
other colors is one. This is \eqref{qsc:J} with $p_i=q_i/t$,
obtained by summing the weight--root oscillator pairing
\cite[Section 3]{FR}.

For a root at index $l$ and a weight at index $k$, we write
$r=l-k$ and denote the ratio of their remaining arguments, root
to weight, by $x$. As in Section~\ref{atlas:sec:depth}, the
branch determines $\ell_i,\nu_i$ and we put $u_i=v^{\nu_i}$,
$\rho_i=u_i^2$. On the $t=1$ branch, for example, $r=d_i$ gives
\[
 J_i(q_i x)=
 \underbrace{\frac{1-t^{-1}x}{1-tx}}_{\displaystyle J_i^0(d_i,x)}
 \ \frac{1-q_i^2tx}{1-q_i^2t^{-1}x}.
\]
As $q$ tends to zero with $v=t^{-1}$ fixed, the first factor
remains and the second tends to one. The second factor is the
regular quotient used in the change of symbols.

In general the leading factor depends on whether the weight lies
at an endpoint of the root, between its endpoints, or outside
that interval. It is
\begin{equation}\label{atlas:eq:J0}
 J_i^0(r,x)=
 \begin{cases}
 (1-u_i x)/(1-u_i^{-1}x),&r=\ell_i,\\
 \rho_i(1-u_i^{-1}x)/(1-u_i x),&r=-\ell_i,\\
 \rho_i,&-\ell_i<r<\ell_i,\\
 1,&|r|>\ell_i.
 \end{cases}
\end{equation}
On the $t=1$ branch we substitute $y=q^rx$ into
\eqref{atlas:eq:J} and take the leading value at $q=0$.
On the $q=1$ branch we substitute $y=t^{-r}x$ and take the
leading value at \(t^{-1}=0\). In either calculation, a binomial
whose monomial has positive degree in the small parameter contributes
one. A negative degree leaves the signed monomial, and degree zero
retains the entire binomial. These auxiliary limits give exact
rational functions of \(v,x\) for the comparison at generic \(q,t\).
On the parity component for the $q=1$ branch, a weight and root of the same
color cannot have \(r=0\).

We form the quotient of \eqref{atlas:eq:J} by \eqref{atlas:eq:J0}
before restricting $x$. This cancels all binomials of degree
zero in the small parameter, even those that would vanish
identically at the prescribed ratio. Every remaining spectral
binomial involves a nonzero power of \(q\) on the $t=1$ branch
or of \(t\) on the $q=1$ branch. Thus at $x=v^m$,
$m\in\mathbb Z$, each is a unit at $v=1$, since the parameter
held fixed is indeterminate. The same argument applies with
independent insertion scales. The quotient reduces to one at
$v=1$. Its reciprocal has the same
properties, and its positive-order logarithmic argument derivatives
are regular and reduce to zero. For a positive root we use the
reciprocals of \eqref{atlas:eq:J} and \eqref{atlas:eq:J0}.

\subsubsection{The skew form of the weight torus}

In this subsubsection we fix the orientation of the spectral indices
and compute the pairing of a weight with a root. This pairing identifies
the values at zero and infinity with multiplication in the weight torus. The notation $[m]$ denotes the based monomial of a finite
discrete exponent array $m$, with multiplication
\( [m]\star[n]=v^{\Omega(m,n)/2}[m+n] \). We use the weight-torus coordinate at label \(-k\) for a weight \(e_{j,k}\) at index \(k\).
With \(\mathbf a_{i,l}\) the exponent array of the simple-root
monomial at index \(l\), the root pairing on either branch is
\begin{equation}\label{atlas:eq:Omega}
 \Omega(e_{j,k},\mathbf a_{i,l})=
  2\nu_i\delta_{ij}
   \bigl(\delta_{k,l-\ell_i}-\delta_{k,l+\ell_i}\bigr).
\end{equation}
On the $q=1$ branch this is \cite[Proposition 4.6]{JLO},
using a positive root and reversing the spectral indices. For the $t=1$ branch, the quantum Cartan matrix is $C(X)=C(X,1)$
and $F_{ij}(X)=(X^{d_i}-X^{-d_i})(C(X)^{-1})_{ij}$ is expanded at zero. The skew form of \cite[(3.1)]{FHOO} takes
the difference of the coefficients of \(F_{ij}\) at the two
opposite differences of labels. Pairing with the \(i\)-th root
amounts to multiplying by column \(i\) of \(C(X)\). Its entries
are invariant under \(X\mapsto X^{-1}\), and
\(F(X)C(X)=\operatorname{diag}(X^{d_i}-X^{-d_i})\).
The weight and root have labels $h=-k$ and $p=-l$, respectively.
For equal colors the coefficient difference in these labels gives
\[
 2(\delta_{h,p+d_i}-\delta_{h,p-d_i})
   =2(\delta_{k,l-d_i}-\delta_{k,l+d_i}),
\]
as in \eqref{atlas:eq:Omega}. For different colors the pairing
vanishes.

\subsection{Changing normal symbols}
\label{atlas:sec:gauge}

In this subsection we change the normal symbols so their relative
contractions equal the leading factors computed above. Two
symmetric pairings determine the rescaling. The first removes the
regular contraction quotient and the second fixes the scalar
factors at zero and infinity. Differentiating the rescaled
expressions in normal order extends the operation to logarithmic
derivatives.

\subsubsection{Two symmetric forms}

In this subsubsection we decompose the lattice of weight monomials with their full arguments into the root sublattice and a complement. We use that splitting to extend the regular contraction
pairing and the pairing determined by values at zero and infinity to symmetric forms on the entire lattice.

The free abelian group $M$ consists of finitely supported weight
exponent arrays with every spectral argument and its branch index
recorded. The subgroup $M_{\mathrm{root}}$ is generated by the root
arrays. Two arrays $m,n$ belong to the same \emph{root coset}
if $m-n\in M_{\mathrm{root}}$. Thus their monomials differ by a
finite product of root fields and their inverses with all arguments
retained. We obtain the discrete array $\bar m$ by summing exponents
over the remaining arguments at each color and index. The following
decomposition selects a unique representative of each coset in
either lattice.

\begin{lemma}[A complement to the root lattice]\label{atlas:lem:split}
In the full argument lattice $M$ and in the discrete exponent lattice
obtained by forgetting the remaining spectral arguments, the root arrays
form a free subgroup. A free complement is generated by the weight arrays
of color \(i\) with \(0\le k<2\ell_i\), retaining the allowed remaining
arguments in $M$ and restricting to the chosen spectral component.
\end{lemma}
\begin{proof}
The left endpoint of a root has coefficient one. All other entries
lie strictly to its right. Beginning with the smallest negative index,
we solve for its weight using the left endpoint of a root. Each such
replacement increases the index and uses only invertible shifts of
the exact arguments. Since the index ranges of the root monomials
are bounded, this eliminates the negative indices in finitely many
steps. We then use the right endpoint to eliminate weights of
color \(i\) at \(k\ge2\ell_i\), beginning with the largest such
index. Each replacement now has strictly smaller, nonnegative
indices. Both procedures preserve the parity component.

In a nonzero finite linear combination of roots the smallest
left endpoint survives, since its contribution can coincide only
with another left endpoint of the same color and exact argument,
which would be the same root. The largest right endpoint
survives for the same reason. If the combination were supported
in the claimed complement, the first observation would imply
that every left endpoint is nonnegative. The surviving largest
right endpoint is then at least \(2\ell_i\) in its own color.
This proves both independence claims.
\end{proof}

We denote the complement in $M$ by $M_{\mathrm c}$ and the
projection onto it along $M_{\mathrm{root}}$ by $c$.
We use the splitting to define two symmetric forms. The form
$L$ depends on the full arguments and removes the regular
quotient. The form $B$ depends only on the discrete arrays
and supplies the powers of $v$ needed for the torus product.

For a positive root and a weight of the same color, $L$ is the
logarithm of $J_i^0(r,x)/J_i(y)$, since \eqref{atlas:eq:J}
uses an inverse root. The pairing is zero for different colors.
For two roots it is symmetric under exchange of the roots together
with their remaining arguments. Indeed the root--root
oscillator numerator is symmetric in the two colors and invariant
under simultaneous inversion of the shift parameters. On an edge
this uses
\[
 (q_i^n-q_i^{-n})[-c_{ij}]_{q^n}
   =(q_j^n-q_j^{-n})[-c_{ji}]_{q^n},
\]
where \([m]_x=(x^m-x^{-m})/(x-x^{-1})\). Inverting the argument
ratio in the reversed rational product introduces no monomial
factor. Indeed the relative oscillator numerator is divisible by
\((q-q^{-1})(t-t^{-1})\), so the total exponent and the two
parameter exponents of such a factor vanish. At independent
remaining arguments the factors have finite nonzero leading
values. Taking these values commutes with multiplication, so
the same reciprocity holds for the leading rational factors.
We extend \(L\) symmetrically to the whole
lattice by setting it to zero on pairs in the complement of
Lemma~\ref{atlas:lem:split}. Logarithms here express multiplicative
identities among rational factors.

On the discrete lattice we denote the symmetric form by $B$.
For a pair with one root argument it is given by
\begin{equation}\label{atlas:eq:B}
 B(\mathbf a_{i,l},m)=\nu_i\left(
    m_{i,l-\ell_i}+m_{i,l+\ell_i}
      +2\sum_{l-\ell_i<k<l+\ell_i}m_{i,k}\right).
\end{equation}
For a positive root paired with $m$, we multiply the reciprocals
of \eqref{atlas:eq:J0} over the weight factors of $m$. The values
of the resulting function at $x=0$ and $x=\infty$ have product
$v^{-2B(\mathbf a_{i,l},m)}$. The root--root symmetry just proved
exchanges the endpoints, so \(B\) is symmetric on pairs of
roots. Its symmetric extension is zero on pairs of complement vectors.
The scalar factors $C_0$, $G$, and $\SymbolChange$ are defined by
\begin{equation}\label{atlas:eq:gauges}
 C_0(m)=\exp\bigl(-L(m,m)/2\bigr),\qquad
 G(m')=v^{B(m',m')/2},\qquad
 \SymbolChange(m)=C_0(m)G(\bar m).
\end{equation}
The factor \(C_0\) is rational despite the factor of one half in
its exponent. In the root--complement decomposition, off-diagonal
pairings occur twice. For a diagonal root pairing, only the two
endpoint weights of the root's own color contribute, and reciprocity
makes their quotients equal. Halving the diagonal pairing therefore
also leaves integer powers of rational factors. Each \(C_0(m)\)
is a regular unit at the allowed remaining spectral arguments.

The same symbol \(\SymbolChange\) denotes the linear map
\(\nn{m}\mapsto\SymbolChange(m)\nn{m}\) on symbols of normally ordered exponentials.
If the reference monomial $E$ specifies the scalar normalization, the normalized change of symbols multiplies a normally ordered exponential $m$ by
\(\SymbolChange(m)/\SymbolChange(E)\). We first apply the unnormalized map \(\SymbolChange\) and divide by $\SymbolChange(E)$ after
changing symbols. If \(m-E,n-F\) are root arrays and \(R_{m,n}\)
denotes the full cross contraction divided by the contraction of
\(E,F\), its leading counterpart is denoted by \(R_{m,n}^0\).
The mixed term in $-L(m+n,m+n)/2$ is $-L(m,n)$. On dividing
by the corresponding expression for $E+F$, it cancels the regular
quotient of the relative contractions. Thus
\begin{equation}\label{atlas:eq:neutral-change}
 \frac{C_0(m+n)}{C_0(E+F)} R_{m,n}
 =\frac{C_0(m)}{C_0(E)}\frac{C_0(n)}{C_0(F)}R_{m,n}^0 .
\end{equation}
Indeed the ratio \(R_{m,n}/R_{m,n}^0\) is the exponential of
\(L(m,n)-L(E,F)\). In the unnormalized product the other
quadratic factor contributes
$G(\bar m+\bar n)/(G(\bar m)G(\bar n))=v^{B(\bar m,\bar n)}$.
The same calculation applies to any finite ordered product
by summing the cross pairings.

\subsubsection{Logarithmic derivatives and specialization}
\label{atlas:sec:integral-symbols}

In this subsubsection we extend the change of normal symbols to
logarithmic derivatives and local Laurent coefficients. We then verify
that this extension preserves the integral symbol lattice, including
divided differences of coalescing arguments.

A derivative can contribute to the discrete projection even though
$\rho$ discards field derivatives. For a moving normal monomial
$M(x)$ with $\SymbolChange M(x)=d(x)M(x)$ and $D=x\partial_x$,
we use the product rule
\[
 \SymbolChange(DM)=(Dd)M+d\,DM .
\]
With the index held fixed, $\rho$ kills the second term but the
first can survive. For repeated arguments we therefore introduce
independent variables and differentiate the full multiplier together
with the normally ordered field before identifying the arguments.
For example,
the coefficient of \(x^d/d!\) in the formal logarithm of
\(\nn{Y_i(ae^x)Y_i(a)^{-1}}\) gives the logarithmic derivative
of order \(d\) at \(a\). Independent copies of \(x\) generate
products of such derivatives.

To see why this rule acts on the polynomial algebra of logarithmic
derivatives, we expand the bilinear kernel \(L\) in its two
arguments. Its Taylor coefficients pair the corresponding derivatives
of the two weight exponents. On the exponential with independent
arguments, these pairings give precisely the derivatives of
\(L(m,m)/2\). At a fixed exponential monomial the \(C_0\) part
of the change thus multiplies by \(C_0(m)\) and applies the
exponential of a constant-coefficient differential operator of
orders one and two in the logarithmic derivative variables.
This exponential terminates on each polynomial. Negating the
operator gives its inverse. The factor \(G\) remains constant
while the spectral indices are fixed. Expressing each root in
weights gives the same rule for logarithmic root derivatives.

At an allowed remaining spectral argument where both the change and its
inverse are regular, the unnormalized change commutes with local
Laurent coefficient extraction as long as the spectral indices
are retained. Indeed, for $f(x)\nn{m(x)}$ the Taylor rule sends
the expansion of $\nn{m(x)}$ term by term to that of
\(C_0(m(x))G(\bar m)\nn{m(x)}\). Multiplying this expansion by
\(f\) incorporates the Taylor terms needed at a multiple pole.
The same argument applies with insertions at independent spectral
arguments. This is a local assertion at a specified point with
the indices retained. It gives no general commutation rule for
$\SymbolChange$ and the global extraction $L_s$.

The change of symbols $\SymbolChange$ and its inverse preserve the
integral lattice. At independent arguments their multipliers are
units congruent to one at $v=1$. To see how this applies when
individual terms have poles in $v-1$, we first Taylor expand the
shifts at fixed indices and collect the terms with the same
limiting arguments. At each order the result is a finite sum
of exponential monomials with polynomial coefficients in the
logarithmic derivatives. For an integral input every coefficient
polynomial at a negative order vanishes. Indeed, a first nonzero
negative order would be detected on the source vacuum by
Lemma~\ref{app:sc-independent}, applied to the neutral symbols.
For several independent scales the same proof works over the
field of rational functions in the scales, since the sequences
$n^b a^n$ for distinct pairs of derivative order $b$ and nonzero
limiting argument $a$ are linearly independent.

By the Taylor rule, changing symbols before expanding gives
the same result as applying the change to the collected expansion.
After cancellation in $J_i^0/J_i$, the remaining denominator
factors are units at the allowed arguments by \eqref{atlas:eq:J0}
and the calculation following it. Hence all the scalar Taylor
coefficients of the change and its inverse are integral, and both
maps reduce to the identity.
Thus the negative orders still vanish. In particular, a divided
difference at coalescing arguments must be expanded before those
arguments are identified.

For a single input $U$ the remaining arguments lie in $xv^\Z$.
At each order, the coefficient of a discrete monomial $[\bar m]$
in $\pi U=\rho\SymbolChange U$ is the sum of the constant terms
in the derivative variables of the corresponding coefficient
polynomials of $\SymbolChange U$. Indeed, Taylor expansion of a
moving weight produces a field derivative at every positive
order, and $\rho$ discards these derivatives. The derivatives
of the scalar multipliers have already been included in
$\SymbolChange U$. At every negative order each of these
constant terms is zero. Hence $\pi U$ has integral torus
coefficients whenever $U$ is integral.

\subsection{The discrete projection of screened currents}
\label{atlas:sec:screening}

In this subsection we prove that the discrete projection sends
screened currents to \(\mathcal K_{v,F}\). We extend the change of
normal symbols to a single charged field and compute the
difference between the values of the resulting rational factor
at zero and infinity. We then identify
the projected fundamental current.

\subsubsection{Spectral shift of the charged field}

In this subsubsection we show that the change of normal symbols
respects the spectral shift of a charged field. We then explain
why the screening equation on the vacuum module can be evaluated
in a sector where the explicit factor \(w^\gamma\) in the
charged field has exponent \(\gamma=0\).

We use the plus sign on the $t=1$ branch and the minus sign on
the $q=1$ branch. With the currents of
\eqref{qsc:Splus}--\eqref{qsc:Sminus} we write
\[
 \mathbf s(w)=wS_i^\pm(w),\qquad
 Q_i^\pm=\Res_w\mathbf s(w)\,\frac{dw}{w}.
\]
Thus the screening charge is the logarithmic residue of the
charged field. For the contraction of this field with a weight
of the same color we use the rational function
\[
 F_i(x)=\frac{1-u_i^{-1}x}{1-u_i x}.
\]
With the momentum translation placed in the same position in both normal orderings, the
two radial expansions of the product with a weight of the same color
are those of \(\rho_iF_i(w/z)\), where \(z\) is the weight-field argument. The factor for a different color is one. The
leading value of the \(F_i\) part for a weight at index \(s\)
and the charged field at index \(k\) is one for \(s<k\), is \(\rho_i^{-1}\)
for \(s>k\), and is \(F_i\) in the ratio of the remaining spectral arguments if
\(s=k\).

The spectral shift is \(w\mapsto\delta_i w\) with
\(\delta_i=q_i^{-2}\) on the $t=1$ branch and \(\delta_i=t^2\)
on the $q=1$ branch. On both branches the shift
changes the index of the charged field from \(k\) to \(k-2\ell_i\). The
charged field satisfies the shift relation
\begin{equation}\label{atlas:eq:physical-step}
 \mathbf s(\delta_i w)=\rho_i\nn{A_i(\delta_i^{1/2}w)\mathbf s(w)}.
\end{equation}
For the plus sign the oscillator exponent changes by the
root exponent at \(q_i^{-1}w\). The spectral power of \(S_i^+\)
contributes its root zero mode. Replacing the root field with vacuum coefficient one
by \(A_i=(q_i/t)^{-2}R_i\) and including the factor \(w\) gives
\(q_i^{-2}(q_i/t)^2=\rho_i\). For the minus sign the analogous factors
are \(t^2(q_i/t)^2=\rho_i\), and the root is at \(tw\). These are
the step equations of \cite[Section 3]{FR} in the indicated
normalizations.

\begin{lemma}[Relations between charged normal symbols]
\label{atlas:lem:charge-symbols}
For the chosen sign and a fixed color, two oscillator exponents
of the charged field differ by a finite neutral weight exponent
if and only if their arguments lie in the same orbit $w\delta_i^{\mathbb Z}$.
By \eqref{atlas:eq:physical-step} we can express every field on
this orbit in terms of the charged field at one chosen argument
and neutral root factors. At that argument the positive-order
logarithmic derivatives of the charged field are independent of
the finite neutral derivative variables. The resulting
normally ordered exponentials with distinct exponents are linearly independent
over the polynomial algebra in the finitely many variables for logarithmic derivatives
under consideration.
\end{lemma}
\begin{proof}
We consider the case in which two charged exponents differ by a finite neutral
exponent. In mode $n$, multiplication by $q_i^n-q_i^{-n}$ for
the plus sign or $t^n-t^{-n}$ for the minus sign clears the
denominator of the charged exponent. A finite sum of exponential sequences with
distinct bases and polynomial coefficients in $n$ can vanish only
if each polynomial vanishes. Thus we may work with a Laurent
polynomial identity in the variables representing $q^n,t^n$ and
the $n$-th powers of the independent remaining spectral arguments.

On the $t=1$ branch, we evaluate the variable representing
\(q^n\) at every \(2d_i\)-th root of unity. On the $q=1$
branch, we evaluate the variable representing \(t^n\) at
\(1,-1\). These evaluations kill the cleared neutral contribution
while leaving the diagonal entry of the root column nonzero
over the field of the other variables. The difference of the
spectral monomials must vanish at every one of the indicated
roots of unity. Their arguments therefore differ by a power of
\(\delta_i\).
Expressing the charged fields at one argument by \eqref{atlas:eq:physical-step}
accounts for all relations modulo finite neutral exponents. The same
argument with the polynomial factors in \(n\) shows that positive-order
logarithmic derivatives of the charged field at that representative are independent of the
neutral derivative variables. Neutral directions at each fixed argument
are independent by the same exponential-polynomial test. The passage from exponents to normally ordered products uses sufficiently many oscillator coordinates to distinguish the finitely many
exponents and derivative variables in an expression. Exponentials of
distinct linear forms are linearly independent over the polynomial
ring of these coordinates. This proves the assertions about the
normal symbols, including the relations obtained by differentiating
\eqref{atlas:eq:physical-step}.

\end{proof}

\begin{lemma}[Extension of the change of symbols to a charged field]
\label{atlas:lem:charged-multiplier}
The multiplier \(C_0\) extends to normal symbols containing one
charged field. The extension removes the regular weight--screening
contraction ratios, is regular at the allowed values of the remaining spectral arguments,
and respects the step relation and its differentiated versions.
\end{lemma}
\begin{proof}

The pairing $L(Y,\mathbf s(w))$ is the logarithm of the ratio of the full $F_i$ factor to its leading value. Pairings between different colors vanish, and symmetry defines the pairing with the arguments reversed. The rational identity
\[
 \frac{F_i(\delta_i x)}{F_i(x)}=J_i(\delta_i^{1/2}x)^{-1}
\]
and its leading counterpart show that this is compatible with
\(\mathbf s(\delta_i w)-\mathbf s(w)=A_i(\delta_i^{1/2}w)\)
at the level of logarithmic exponents. We set
$L(\mathbf s(w),\mathbf s(w))=0$. To check that
\(L(\mathbf s(\delta_i w),\mathbf s(\delta_i w))=0\),
we denote the root in the shift relation by
$A$. Only the two endpoints of $A$ of the same color as the
charged field contribute. The quotients at matching indices are one,
and the other two are \(F_i(x)\) and
\(\rho_iF_i(x^{-1})\), whose product is one. Hence
\(L(A,\mathbf s(\delta_i w))=-L(A,\mathbf s(w))\). By bilinearity
this is exactly the equality of the two diagonal values. The
extended multiplier is
\[
 C_0(m+\mathbf s(w))=C_0(m)\exp\bigl(-L(m,\mathbf s(w))\bigr).
\]
It is rational and regular at the values of the remaining spectral arguments under consideration. Differentiation in independent arguments as in Section~\ref{atlas:sec:gauge} extends it
to logarithmic derivatives and to complete local residue coefficients.
Lemma~\ref{atlas:lem:charge-symbols} identifies all relations between
these charged symbols, so the extension is well defined on their
expressions in normal order and on their logarithmic derivatives.
\end{proof}

For the endpoint calculation we choose a sector in which the
exponent \(\gamma\) in the explicit factor \(w^\gamma\) of
\(\mathbf s(w)\) vanishes. The factor is then \(1\), so only the rational
contraction enters the endpoint values. On the input module
$\F_\mu$, equations~\eqref{qsc:Splus}--\eqref{qsc:Sminus} give
the respective exponents
\[
 1-\frac{(\alpha_i,\mu)}{d_i}\quad(+),\qquad
 1+\frac{(\alpha_i,\mu)}{\beta}\quad(-).
\]
On \(\F_0\) both exponents are one, since the corresponding
exponent for $S_i^\pm(w)$ itself is zero there. To make
$\gamma=0$ for the chosen color $i$, we need
$(\alpha_i,\mu)=d_i$ for the plus sign and
$(\alpha_i,\mu)=-\beta$ for the minus sign. Since
$(\alpha_i,\alpha_i)=2d_i$, we may use the respective momenta
\[
 \mu_+=\frac{\alpha_i}{2},\qquad
 \mu_-=-\frac{\beta\alpha_i}{2d_i}.
\]
Only the chosen charge needs an integral spectral power on this
auxiliary sector.

\begin{lemma}[Change of momentum sector]\label{atlas:lem:charge-change}
Let $U$ be a neutral field admitting a finite normally ordered
expression. For the chosen color and sign we assume that its
screening equation holds as an identity of normal symbols on
the whole vacuum module $\F_0$. The momentum enters only through
the prescribed weight and charged fields and their logarithmic
derivatives. Then the equation also holds on an input sector
where the exponent \(\gamma\) in \(\mathbf s(w)\) vanishes.
\end{lemma}

\begin{proof}
On a sector where this exponent is integral, the commutator
\([Q_i^\pm,U]\)
is the sum of the logarithmic residues at the finite nonzero poles
of the product with $\mathbf s(w)$. For each orbit
$w\delta_i^{\mathbb Z}$ we use \eqref{atlas:eq:physical-step}
and its derivatives to express all charged fields at a single
chosen argument, retaining the resulting neutral root factors.
The extension of $C_0$ in Lemma~\ref{atlas:lem:charged-multiplier}
respects this rewriting, including the derivatives at multiple
poles. The rational coefficients and the commutation scalar
$\rho_i$ are independent of the input momentum. All momentum
dependence is now in the normally ordered symbols.

For each exponential monomial with one charged field, changing sectors
multiplies the undifferentiated symbol by a nonzero scalar. It
also translates the first logarithmic derivative of the charged field
by the change in this exponent. This translation is invertible
on the polynomial ring in the independent derivative variables.
A vacuum identity of universal symbols is therefore a polynomial
identity that persists in the sector of power zero on either branch.
\end{proof}

\subsubsection{The two endpoint values of the weight--screening contraction}

In this subsubsection we define the discrete projection on neutral
symbols and extend it to symbols containing one charged field.
We verify compatibility with its spectral shift and recover the
discrete screening equation from the values of the rational
contraction at zero and infinity.

We use the normalization of \cite[\S3.1]{FR} for the weight
monomials in the projection, so the root in the charged step
is \(A_i=p_i^{-2}R_i\). In rank one this means writing the
weight as \(Y=p^{-1}B\), where \(B\) has vacuum value one.
In these variables the two summands in the normalized
fundamental current have the same coefficient.

The map $\rho$ sends a neutral normally ordered exponential $m$
to $[\bar m]$ and sets positive-order logarithmic derivatives
to zero. The \emph{discrete projection} $\pi=\rho\SymbolChange$
first changes the normal symbols of neutral fields, then applies
$\rho$. For a screened field normalized by a reference monomial
$E$, the corresponding projection is $\pi/\SymbolChange(E)$.
Here $\rho$ is a map, whereas $\rho_i=u_i^2$ is a scalar.

In the screening bimodule of Section~\ref{qsc:lattice-derivation},
the label $h$ corresponds to the spectral index $k=-h$ used here. In this notation
$\mathsf s_{i,k}=e_{-k}$ is the bimodule generator for color $i$
and $\mathsf d_i=\partial_i$. The shift from $h$ to $h+2\ell_i$
and the right action of the weight torus become
\begin{equation}\label{atlas:eq:based-step}
 \mathsf s_{i,k-2\ell_i}=u_i^{-1}[\mathbf a_{i,k-\ell_i}]\mathsf s_{i,k},
 \qquad \mathsf s_{i,k}[m]=\rho_i^{-m_{i,k}}[m]\mathsf s_{i,k}.
\end{equation}
Left multiplication uses the product of the weight torus. Compatibility of right multiplication with the first
rule follows from \eqref{atlas:eq:Omega}. Any one representative
for each congruence class of \(k\) modulo \(2\ell_i\) gives a
basis of the left module. We write
$S_{\le k}(m)=\sum_{s\le k}m_{i,s}$.

For a charged normal symbol we first apply the extended multiplier
$C_0$ of Lemma~\ref{atlas:lem:charged-multiplier}. The projection
to the screening module then includes the factor $G(\bar m)$.
It sends the resulting monomial $(m,\mathbf s(w))$, with the
charged field at index $k$, to
\begin{equation}\label{atlas:eq:charged-projection}
 \rho_i^{-S_{\le k}(\bar m)}G(\bar m)[\bar m]\mathsf s_{i,k}.
\end{equation}
This sends positive-order logarithmic derivatives to zero. It respects the
spectral shift. For this verification the notation $m$ stands for $\bar m$, with
\(a=\mathbf a_{i,k-\ell_i}\), \(b=k-2\ell_i\), and
\(M=\sum_{b<s<k}m_{i,s}\). Then
\[
 \frac{G(m+a)}{G(m)}=u_i^{m_{i,b}+m_{i,k}+2M+1},\qquad
 [m]\star[a]=u_i^{m_{i,b}-m_{i,k}}[m+a].
\]
The projection of the left side of \eqref{atlas:eq:physical-step}
with an extra weight \(m\), using \eqref{atlas:eq:based-step}, has
coefficient
\(G(m)u_i^{-2S_{\le b}(m)-1+m_{i,b}-m_{i,k}}\)
in front of \([m+a]\mathsf s_{i,k}\). On the right the coefficient is
\(G(m+a)u_i^{-2S_{\le k}(m)-2}\), since
\(S_{\le k}(a)=2\). The equality follows from
\(S_{\le k}(m)-S_{\le b}(m)=M+m_{i,k}\). The interior
sum \(2M\) in the quadratic factor is required for a long
root on the $t=1$ branch. The coefficients in \eqref{atlas:eq:charged-projection}
are constant under variation of the remaining spectral arguments of the charged field and the weights,
so the projection also respects the relations obtained by
differentiating \eqref{atlas:eq:physical-step} in these arguments.

\begin{lemma}[Projection of the screening equations]\label{atlas:lem:intertwine}
The normalized discrete screening derivation \(\mathsf d_i\) of
color \(i\) is given on based monomials by
\begin{equation}\label{atlas:eq:based-screening}
 \mathsf d_i([m])=
  \sum_k\frac{1-\rho_i^{-m_{i,k}}}{1-\rho_i^{-1}}[m]\mathsf s_{i,k}.
\end{equation}
If \(U\) is a screened neutral field, then its projection satisfies
\[
                  \mathsf d_i(\pi U)=0\qquad\text{for all }i.
\]
\end{lemma}

\begin{proof}
By Lemma~\ref{atlas:lem:charge-change} we may work in the
sector where the explicit power of \(w\) in \(\mathbf s(w)\)
is \(w^0=1\). At fixed
index $k$ the full argument is $w=q^k y$ on the $t=1$ branch
and $w=t^{-k}y$ on the $q=1$ branch. For a neutral monomial
$m$, the regular change of symbols leaves the rational factor
\[
 \rho_i^{S_{\le k}(\bar m)}
   \prod_{a\text{ of color }i\text{ at index }k}
      F_i(y/a)^{m(a)} .
\]
Here $a$ ranges over the remaining arguments of the weights
of color $i$ at index $k$. We write
$S_{<k}(\bar m)=\sum_{s<k}\bar m_{i,s}$. Since $F_i(0)=1$ and
$F_i(\infty)=\rho_i^{-1}$, the value at zero minus the value at
infinity is
\[
 \rho_i^{S_{\le k}(\bar m)}-\rho_i^{S_{<k}(\bar m)}
 =\rho_i^{S_{<k}(\bar m)}(\rho_i^{\bar m_{i,k}}-1).
\]
This difference is the negative of the sum of the finite
nonzero logarithmic residues.
Multiplying by \eqref{atlas:eq:charged-projection} gives
\(G(\bar m)(1-\rho_i^{-\bar m_{i,k}})[\bar m]\mathsf s_{i,k}\).
The endpoints depend only on discrete exponents. Their derivatives
with respect to independent remaining spectral arguments therefore vanish.
For a polynomial in logarithmic derivatives this observation applies
after the regular change of symbols. The scalar derivatives of its
multiplier have already entered the coefficients, and $\rho$ kills the
remaining positive-order logarithmic derivatives of the
normally ordered factors. The endpoint difference corresponds to
$[U,Q_i^\pm]$ of Section~\ref{qsc:rank-one-problem}, the negative
of the residue sum for $[Q_i^\pm,U]$. For a screened field it
vanishes after summation over the terms and indices. The right
action in \eqref{atlas:eq:based-step}
gives the derivation rule by the identity
\(1-\rho_i^{-a-b}=(1-\rho_i^{-a})\rho_i^{-b}+1-\rho_i^{-b}\).
Dividing by the common scalar \(1-\rho_i^{-1}\) gives the
normalization in the statement.
\end{proof}

\subsubsection{Images of fundamental currents under the discrete projection}

In this subsubsection we identify the kernel of each discrete screening derivation and the image of each fundamental current.
We use the classical one-color statement and the basis theorem for
$\mathcal K_v$, then use the extreme spectral indices to identify the
normalized discrete projection of each fundamental current.

We work on the spectral components of
Section~\ref{atlas:sec:depth}. In the cited descriptions of the
discrete bases the label is $h=-k$. Thus the step
$h\mapsto h+2\ell_i$ becomes $k\mapsto k-2\ell_i$, as in
\eqref{atlas:eq:based-step}.

\begin{proposition}[Classical screening kernel for a single simple root]
\label{atlas:prop:classical-one-color}
At $v=1$, the Laurent weight generators are denoted by $y_{j,k}$ and
the simple-root monomials by $a_{i,k}=y^{\mathbf a_{i,k}}$.
Here $k$ is the spectral index.
The derivation
\[
 \mathsf d_i^0(y^m)=\sum_k m_{i,k}y^m s_k,
 \qquad s_{k-2\ell_i}=a_{i,k-\ell_i}s_k,
\]
has kernel generated by \(y_{j,k}^{\pm1}\), \(j\ne i\), and
\(y_{i,k}(1+a_{i,k-\ell_i}^{-1})\). The statement holds on the
spectral components of both branches over the
field of the remaining generic parameter.
\end{proposition}

\begin{proof}
The assertion follows by taking jet degree zero in
Lemma~\ref{fund:classical-one-color}. The weights and their
inverses have degree zero, and $D$ raises jet degree by one.
In degree zero the screening is $\mathsf d_i^0$, so only the
weights of other colors, their inverses and the undifferentiated
generators $\tau_{i,k}$ of the lemma are needed. Since the two
weights of color $i$ in $a_{i,k-\ell_i}$ have indices $k$ and
$k-2\ell_i$, we have
$\tau_{i,k}=y_{i,k}(1+a_{i,k-\ell_i}^{-1})$.

This is the
single-root description of \cite{FRq} and
\cite[Proposition~5.2]{FM} at $t=1$ and of
\cite[Section~3.4, Proposition~3.2]{FHR} at $q=1$.
For the quantum screening and its specialization on the latter
branch see \cite[(4.16)--(4.17)]{JLO}.
\end{proof}

On both branches we order the fundamental factors by increasing
spectral label $-k$, equivalently by decreasing spectral index
$k$, with a fixed order of colors at ties. This order determines
the basis element $E_P$ below and the order of extraction used
to represent it.

When the dominant monomial $m$ has exponent array $P$, we write
$F_v([P])$ for $F_v(m)$ of
Section~\ref{sec:discrete-screening-algebras}. In particular,
$F_v([e_{i,k}])=F_v(Y_{i,-k})$.

\begin{proposition}[Bases of the algebra \(\mathcal K_v\)]
\label{atlas:prop:source-bases}
For each dominant based monomial \([P]\), there is a unique element
\(F_v([P])\in\mathcal K_v\) whose only dominant monomial is \([P]\),
with coefficient one. Every other monomial is obtained from \([P]\)
by a nonempty product of inverse roots. These elements form a basis
of the integral algebra $\mathcal K_v$. The ordered products
of fundamental elements, normalized to have leading coefficient
one, form another basis $\{E_P\}$. The canonical basis
\(\{L_v(P)\}\) and \(\{E_P\}\) have mutually inverse
unitriangular transition matrices, ordered by root lowering.
The expansion of each basis element is finite, with coefficients
in \(\mathbb Z[v^{\pm1/2}]\).
\end{proposition}

Explicitly, on either branch, for
$P=\sum_{a=1}^m e_{i_a,k_a}$ listed in the prescribed order we have
\[
 E_P=v^{-\frac12\sum_{a<b}\Omega(e_{i_a,k_a},e_{i_b,k_b})}
       F_v([e_{i_1,k_1}])\star\cdots\star F_v([e_{i_m,k_m}]),
 \qquad -k_1\le\cdots\le-k_m.
\]
Reversing the word on the $q=1$ branch gives the bar-conjugate
standard basis and requires the conjugate triangular convention.

For the $t=1$ branch the basis results are
\cite[Theorems~3.6--3.7 and equation~(3.6)]{FHOO}, and for the
$q=1$ branch they are
\cite[(5.21), Proposition~5.22 and Theorems~5.23, 5.27]{JLO}.
Algebraic extension of scalars to the generic coefficient field
or to the chosen complete local ring preserves the bases and
their finite transition expansions. On passing to the separated
parameter-adic completion, finiteness holds modulo each power of
the uniformizer, so the same families are topological bases.
Since each \(F_v([P])\) has exactly one dominant monomial with
coefficient one, the dominant coefficients determine the element
of $\mathcal K_v$. In the completion this applies at each
parameter order.

\Needspace{6\baselineskip}
\begin{lemma}[The kernel of a single screening derivation]\label{atlas:lem:one-color}
In the weight torus over $\mathbb Z[v^{\pm1/2}]$ on the chosen
spectral component, the kernel of \(\mathsf d_i\) is generated as a
$\mathbb Z[v^{\pm1/2}]$-algebra by the invertible weight variables of
colors different from \(i\) and the elements
\begin{equation}\label{atlas:eq:one-color}
 [e_{i,k}]+[e_{i,k}-\mathbf a_{i,k-\ell_i}].
\end{equation}
The same description holds after extension to the generic coefficient
field $F$ of either branch.
\end{lemma}
\begin{proof}
Equations~\eqref{atlas:eq:based-step} and~\eqref{atlas:eq:Omega} place
each displayed two-term generator in $\ker\mathsf d_i$. On either branch
it factors as \([e_{i,k}]\star(1+u_i^{-1}[-\mathbf a_{i,k-\ell_i}])\). The screening
coefficients in \eqref{atlas:eq:based-screening} are Laurent polynomials
in $v$, and the screening module is free over the weight torus on
representatives of the spectral shift orbits. Thus the integral torus
and module embed in their scalar extensions to $F$, and the normalized
screening equation is regular at \(v=1\). Its reduction is the
one-color equation of Proposition~\ref{atlas:prop:classical-one-color}.

We first work over $F$. We order monomials by the height $H_i(m)=\sum_km_{i,k}$ and
write $h$ for the largest height in a nonzero finite kernel
element. After rescaling, its coefficients are integral at $v=1$ and at
least one is a unit. The reduction is a nonzero polynomial in
the classical generators. In each product of these generators,
the top term is obtained by taking the positive weight at every
occurrence of color \(i\). Distinct products, collected in the
other colors, have distinct top monomials. Hence the maximum
height of the reduction is nonnegative and at most \(h\), and
any terms of height \(h\) are \(i\)-dominant.

Lifting the polynomial by the corresponding quantum products
introduces no terms above height \(h\) and no \(i\)-nondominant
terms at height \(h\). We subtract the lift and divide by the
uniformizer. Repeating the argument shows that every
\(i\)-nondominant coefficient at height \(h\) of the original
element is divisible by every power of the uniformizer, hence
is zero.

We now assume that the original kernel element has coefficients in
$\mathbb Z[v^{\pm1/2}]$. By the preceding argument, each monomial
$[m]$ of height $h$ has nonnegative color-$i$ exponents. An ordered
product containing one displayed generator for each color-$i$ weight
factor of $m$ and the invertible weight factors of the other colors
has the unique height-$h$ term $[m]$, with coefficient a power
of $v^{1/2}$ determined by the skew form. Every other term has
smaller height.
Multiplying by the inverse of that unit normalizes the coefficient
to one. Subtracting this product times the actual coefficient of
$[m]$ cancels the term within $\mathbb Z[v^{\pm1/2}]$.
After all height-$h$ terms are canceled in this way, a nonzero remainder in
the kernel again has nonnegative maximum height, so the strictly
decreasing integer height makes the process finite. This proves
integral generation. The same descent over $F$ proves the
scalar-extension assertion.
\end{proof}

\begin{proposition}[Projection of a fundamental current]\label{atlas:prop:fund}
We consider a screened fundamental current $T_i(z)$ with
derivative-free highest term $E=Y_i(z)$ of coefficient one at
index $k$. For every other monomial of exponent $m$ we assume
that its discrete exponent on the chosen branch satisfies
\[
 \bar m=e_{i,k}-\sum_{j,l} n_{j,l}\mathbf a_{j,l},
 \qquad n_{j,l}\in\mathbb Z_{\geq 0},\qquad
 0<\sum_{j,l}n_{j,l}<\infty .
\]
The nonnegativity condition is imposed after projection. The
root counts with full arguments may be signed, as in
Theorem~\ref{loc:fundamental-existence}(2). Then
\[
 \pi\bigl(\SymbolChange(E)^{-1}T_i(z)\bigr)=F_v([e_{i,k}]).
\]
In particular the normalized image belongs to $\mathcal K_v$
before extension of scalars.
\end{proposition}
\begin{proof}
Lemma~\ref{atlas:lem:intertwine} places the left side in the
intersection of the kernels of the $\mathsf d_j$. By
Lemma~\ref{atlas:lem:one-color} and
Section~\ref{sec:discrete-screening-algebras}, this intersection
is $\mathcal K_{v,F}$. Indeed, extension of scalars to $F$
is flat and preserves the finite intersection, which is the
kernel of the map with components $\mathsf d_j$.

In the normalized projection the highest monomial $[e_{i,k}]$
has coefficient one. By hypothesis each other monomial is obtained
from it by a nonempty product of inverse roots. Theorem~\ref{loc:fundamental-existence}(2)
supplies this hypothesis for the families on both branches. The
leftmost and rightmost endpoints of those roots give negative
entries at distinct indices. A neighboring weight in a root lies
strictly between that root's endpoints, so it cannot cancel either
extreme entry. The single highest weight factor can cancel at
most one. Hence only the highest monomial is dominant.
Proposition~\ref{atlas:prop:source-bases} now determines the
whole projected element over the indicated field extension,
including any scalar terms produced by the change of symbols
on derivatives.
\end{proof}

\Needspace{7\baselineskip}
\smallskip
\noindent\textit{Example in type $A_1$.}
Here $\ell_i=1$ and $\mathbf a_{i,k-1}=e_{i,k-2}+e_{i,k}$.
Consequently the two-term generator \eqref{atlas:eq:one-color}
is
\[
 F_v([e_{i,k}])=[e_{i,k}]+[-e_{i,k-2}]
               =[Y_{i,-k}]+[Y_{i,2-k}^{-1}].
\]
These are exactly the two terms of the normalized projection.
The shift by $-2$ in the index is a shift by $+2$ in the label.

\Needspace{10\baselineskip}
\smallskip
\noindent\textit{Dependence on the complement in type $B_2$.}
The multiplier $\SymbolChange(E)$ in Proposition~\ref{atlas:prop:fund}
can change under a shift of the spectral index. We work over
the coefficient ring of the $t=1$ branch, with $v=t^{-1}$, on
the component with even indices for the long color $l$ and
odd indices for the short color $s$. For this calculation
$e_{i,k}(x)$ and $\mathbf a_{i,k}(x)$ denote the weight and root
exponents with full argument $q^kx$. The complement in
Lemma~\ref{atlas:lem:split} contains the weights at indices $0,2$
for $l$ and $1$ for $s$.

To compare the long weights at indices $0$ and $4$, we use the
two root monomials centered at index $2$. In additive notation,
\[
 \begin{aligned}
 e_{l,4}(v)&=\mathbf a_{l,2}(1)-e_{l,0}(v^{-1})
                         +e_{s,1}(1)+e_{s,3}(1),\\
 e_{s,3}(1)&=\mathbf a_{s,2}(v^{-1})-e_{s,1}(v^{-2})
                         +e_{l,2}(v^{-1}).
 \end{aligned}
\]
For both $L$ and $B$, a root pairs equally with its two endpoint
weights and pairs to zero with weights of the other color. Its
self-pairing therefore cancels twice its pairing with the
subtracted endpoint. Since both forms vanish on pairs of
complement vectors, half the self-pairing of $e_{l,4}(v)$
reduces to the pairing of $\mathbf a_{s,2}(v^{-1})$ with
$e_{s,1}(1)$. For this pair \eqref{atlas:eq:B} gives $B=1$,
and the quotient $J_s^0/J_s$ at $r=1$, $x=v^{-1}$ gives
$\exp L=(1-q^2)/(1-q^2/v^2)$ after cancellation.
Consequently \eqref{atlas:eq:gauges} yields
\[
 \SymbolChange(e_{l,0}(v))=1,\qquad
 \SymbolChange(e_{l,4}(v))=v\,\frac{1-q^2/v^2}{1-q^2}.
\]
The first weight belongs to the chosen complement, whereas the
second requires both root substitutions. Dividing by the
corresponding multiplier gives $F_v([e_{l,k}])$ at each index
$k=0,4$.

\subsection{Wick multiplication of screened fields}
\label{atlas:sec:modified-wick}

We define a Wick multiplication on the normal symbols of
fields admitting finite normally ordered expressions. The extraction of Section~\ref{sec:laurent-extraction}
can produce weight derivatives even when all the original inputs
have only root derivatives. To multiply the resulting fields again
we need a rule for these new contractions.

We remove the contraction between the two complement components
before differentiating. Each remaining contraction then involves
a root or a root derivative in at least one entry. This gives a
rational product that preserves the screening equations. We use
the splitting of Lemma~\ref{atlas:lem:split} with all spectral
arguments retained and recall the complement projection
\begin{equation}\label{atlas:eq:complement-projection}
 M=M_{\mathrm{root}}\oplus M_{\mathrm c},\qquad
 c:M\longrightarrow M_{\mathrm c}.
\end{equation}
The same letter denotes the projection in the discrete lattice, so
\(\overline{cm}=c(\bar m)\). The symbol \(\log Y_i(a)\) denotes
the linear logarithmic exponent of the weight field, without adjoining
scalar logarithms to the coefficient field.

\begin{lemma}[Projection of logarithmic derivatives onto the complement]
\label{atlas:lem:complement-derivatives}
The projection \(c\) extends to logarithmic derivatives of positive
order by
\[
 c\bigl(D_a^r\log Y_i(a)\bigr)
       =D_a^r c\bigl(\log Y_i(a)\bigr),\qquad r\geq1.
\]
It annihilates root exponents and their derivatives of positive order, respects
the linear relations between logarithmic derivatives, and commutes with
Taylor expansion in the remaining spectral arguments and admissible identifications of arguments
that retain their spectral indices.
\end{lemma}
\begin{proof}
The endpoint elimination in Lemma~\ref{atlas:lem:split} expresses each
weight as a finite integral combination of roots and complement weights.
At a fixed index, the substitutions use fixed multiplicative shifts of
the remaining spectral argument and constant integral coefficients. Differentiation
and substitution in the remaining spectral arguments therefore commute with these expressions.
A root and its derivatives have zero complement component. At coincident
arguments, identical terms combine by addition before and after applying
\(c\). The same identities hold coefficientwise in their Taylor expansions.
\end{proof}

For a fixed screening color and sign, \(s(w)\) denotes the logarithmic
exponent of the charged symbol \(\mathbf s(w)\). Its sector translation
retains the ordering used in \eqref{atlas:eq:physical-step}.
At the level of logarithmic exponents, the two charged shift equations
from \eqref{qsc:Splus}--\eqref{qsc:Sminus} are
\begin{equation}\label{atlas:eq:both-charge-steps}
 s_i^+(q_i^{-2}w)-s_i^+(w)=\log A_i(q_i^{-1}w),\qquad
 s_i^-(t^2w)-s_i^-(w)=\log A_i(tw).
\end{equation}
Their scalar normalizing factors remain coefficients of the charged
symbols. Both relations are used with the exact arguments of the neutral
root on the chosen branch.

Lemma~\ref{atlas:lem:charge-symbols} treated the sign regular on
the chosen branch. To prove that the modified product preserves
double screening we need the same description of the orbits for
either sign, with the indexing of the neutral weights held fixed.

\begin{lemma}[Complement projection with one charged field]
\label{atlas:lem:charged-complement}
For either screening sign on either branch, two charged exponents differ
by a finite neutral exponent precisely when the ratio of their arguments
belongs to \(q_i^{2\mathbb Z}\) for the plus sign or to
\(t^{2\mathbb Z}\) for the minus sign. We use
\eqref{atlas:eq:both-charge-steps} to express the charged exponents
in terms of one charged exponent per shift orbit. The positive-order
derivatives of the chosen charged exponents are independent of the finite neutral derivative variables. On the normal symbols containing
one charged field, the prescriptions
\[
 c_s(s(w)+m)=c(m),\qquad c_s(D_w^rs(w))=0\quad(r\geq1)
\]
respect the shift relations \eqref{atlas:eq:both-charge-steps},
their logarithmic derivatives, and changes of basis among the
logarithmic derivative variables.
\end{lemma}
\begin{proof}
The same argument treats either screening sign on either
branch. We work in the multiplicative group
$\Gamma_{\mathrm{arg}}$ generated by $q,t$ and the finitely many
spectral arguments of a proposed relation. Its group algebra has
basis $e_\lambda$, with $e_\lambda e_\mu=e_{\lambda\mu}$.
Distinct sequences $n^r\lambda^n$ are linearly independent over
the generic coefficient field. The shift in $n$ separates the
distinct characteristic roots $\lambda$, and the powers of $n$
distinguish the multiplicities at each root. Thus after clearing
the denominator of the charged exponent we obtain an identity in
$F_{\mathrm{arg}}[\Gamma_{\mathrm{arg}}][N]$. Here $F_{\mathrm{arg}}$ is the field generated by
the coefficient scalars and independent arguments, and $N$
records the powers of $n$ from differentiation.

For the plus sign the denominator is a unit times
$e_{q_i}^2-1$. Modulo that element, the diagonal entry of the
root column becomes
\[
 e_{q_i}e_t^{-1}+e_{q_i}^{-1}e_t
       =e_{q_i}(e_t+e_t^{-1}).
\]
This element is a non-zero-divisor. Indeed, $t$ has infinite
order in $\Gamma_{\mathrm{arg}}/\langle q_i^2\rangle$ by the
algebraic independence of $q,t$. If $(1+e_{t^2})f=0$, then
$e_{t^2}f=-f$. The finite support of $f$ would be invariant
under translation by $t^2$, whose orbits are infinite. Thus
$f=0$. Since $e_{q_i}e_t^{-1}$ is a unit, the difference of the
two monomials representing the charged arguments must vanish in
the quotient. Equivalently, their ratio belongs to $q_i^{2\Z}$.

For the minus sign, reduction modulo $e_t^2-1$ gives
\[
 e_{q_i}e_t^{-1}+e_{q_i}^{-1}e_t
       =e_t(e_{q_i}+e_{q_i}^{-1}).
\]
The same argument applies because $q_i$ has infinite order in
$\Gamma_{\mathrm{arg}}/\langle t^2\rangle$. It forces the ratio of the two
arguments to belong to $t^{2\mathbb Z}$. Once all charged exponents
on an orbit are expressed in terms of the chosen representative,
the same comparison with a polynomial in
$N$ shows that no nonzero linear combination of positive-order derivatives of the
charged exponent is a finite combination of neutral derivatives.
Thus the description of relations in
Lemma~\ref{atlas:lem:charge-symbols} applies to both signs,
independently of which branch indexes the neutral weights.

For either sign, the change in the neutral logarithmic exponent
in \eqref{atlas:eq:both-charge-steps} is the logarithm of the
root field $A_i$ at the indicated argument. The projections of
this logarithm and its positive-order derivatives onto the
complement vanish by
Lemma~\ref{atlas:lem:complement-derivatives}. The prescription
is therefore independent of the chosen argument on the
orbit and respects all its differentiated relations. The
independence just proved excludes any further relation equating
a nonzero neutral complement derivative to a derivative of the
charged exponent assigned zero. It follows that the prescription descends to
finite charged normal symbols.
\end{proof}

Each screening residue contains one charged field. Multiplication
by a neutral field preserves this property.
Thus we work with one color and sign at a time. The differentiated
shift relations express the derivatives along an orbit in terms
of those at one representative and the neutral derivatives.

To keep track of derivatives in Wick multiplication we introduce
independent auxiliary variables \(\xi_\alpha\) and write the
logarithmic exponent of a normal symbol as
\[
 a=m+\sum_\alpha\xi_\alpha J_\alpha,
 \qquad J_\alpha=D_{a_\alpha}^{r_\alpha}\log Y_{i_\alpha}(a_\alpha).
\]
Here $J_\alpha$ denotes a logarithmic derivative of a weight
field, distinct from the scalar contraction $J_i(x)$ in
\eqref{atlas:eq:J}. We identify an exponent array with its
linear logarithmic exponent. Applying $P(\partial_\xi)$ to $\nn{e^a}$ at
\(\xi=0\) gives \(P(J)\nn{m}\), in the notation for normal
symbols used above. The original ordered Wick contraction is the
multiplicative kernel \(K\) defined by
\[
 \nn{e^a}\,\nn{e^b}=K(a,b)\nn{e^{a+b}}.
\]
Its zero-mode order is the original one. Its logarithm is bilinear in
the logarithmic exponents, and its auxiliary-variable terms are linear
or bilinear.

\begin{definition}[Modified Wick multiplication]
\label{atlas:def:modified-wick}
The modified contraction and product are
\begin{equation}\label{atlas:eq:modified-wick}
 K^\circ(a,b)=\frac{K(a,b)}{K(ca,cb)},\qquad
 \nn{e^a}\diamond\nn{e^b}
       =K^\circ(a,b)\nn{e^{a+b}}.
\end{equation}
Auxiliary-variable differentiation of the complete right side defines
the product on finite normal symbols. If one factor contains a charged
field, its projection in the denominator is \(c_s\).
\end{definition}

We form the quotient in \eqref{atlas:eq:modified-wick} before
specializing the arguments. Its denominator cancels the
complementary weight--weight contraction, which can be
nonrational. If a derivative field occurs in either input,
the auxiliary-variable rule differentiates both numerator and
denominator. In particular, when a Laurent coefficient
contains a weight derivative, the corresponding differentiation can also act on the removed contraction.

\begin{lemma}[Independence of normal-symbol presentations]
\label{atlas:lem:modified-intrinsic}
The product \(\diamond\) is an intrinsic bilinear operation on finite
normal symbols at independent spectral arguments with their assigned spectral
indices. It has a finite formula on each polynomial in logarithmic
derivatives. Its left and right actions on the space with one charged
field are also well defined.
\end{lemma}
\begin{proof}
The maps \(c\) and \(c_s\) respect the actual linear relations among
exponents and derivatives. Changes of derivative basis induce inverse
linear changes in the auxiliary variables and preserve coefficient
extraction. An explicit formula also verifies finiteness. The bilinear
kernel
\[
 \beta^\circ(a,b)=\log K(a,b)-\log K(ca,cb)
\]
acts on inputs \(P(J)\nn{m}\) and \(Q(H)\nn{n}\) through
\(K^\circ(m,n)\nn{m+n}\) times
\begin{equation}\label{atlas:eq:modified-derivatives}
 \exp\!\left(
 \sum_\alpha\beta^\circ(J_\alpha,n)\partial_{J_\alpha}
 +\sum_\gamma\beta^\circ(m,H_\gamma)\partial_{H_\gamma}
 +\sum_{\alpha,\gamma}\beta^\circ(J_\alpha,H_\gamma)
                 \partial_{J_\alpha}\partial_{H_\gamma}
 \right)\bigl(P(J)Q(H)\bigr).
\end{equation}
During differentiation the lists $J,H$ are independent variables,
even if some of the underlying fields coincide. We identify
the corresponding entries only after differentiation. Every
nonconstant summand lowers polynomial degree. The exponential is
therefore finite on the indicated inputs. Bilinearity preserves their
linear relations, including those in the charged space. Lemma
\ref{atlas:lem:complement-derivatives} makes differentiation of a moving
exponential agree with its expression in logarithmic derivatives. This
includes \(DY=Y D\log Y\) and its higher derivatives. Independence of
finite normal symbols then proves the assertion on finite sums.
\end{proof}

\begin{lemma}[Rationality of the modified product]
\label{atlas:lem:modified-rational}
Let $U,V$ be neutral fields at independent scales, each admitting
a finite normally ordered expression. Then $U\diamond V$ has
rational normal coefficients. The only new spectral poles
introduced by $\diamond$ come from the root--weight binomials
in \eqref{atlas:eq:modified-root-factors}. Their orders are
bounded independently of the input and output degrees.
\end{lemma}
\begin{proof}
The decompositions \(a=ca+r_a\), \(b=cb+r_b\) give
\begin{equation}\label{atlas:eq:modified-root-factors}
 K^\circ(a,b)=K(r_a,r_b)K(r_a,cb)K(ca,r_b).
\end{equation}
Every factor has a root or root derivative in one entry. On integral
exponent arrays, the root--weight formulas of Proposition~\ref{p:wick}
make these finite products of rational binomials and their inverses.
A root--root contraction is obtained by expressing the second root in
weights. Derivative entries give logarithmic derivatives of those rational
factors. Formula~\eqref{atlas:eq:modified-derivatives} uses finitely many
such derivatives, so their pole orders have the asserted uniform bound.
\end{proof}

\begin{lemma}[Associativity at independent spectral arguments]
\label{atlas:lem:modified-associativity}
The modified Wick product \(\diamond\) at independent spectral
arguments is associative with unit \(1\).
Normal symbols containing one charged field of a fixed color and sign
form a bimodule for this product.
\end{lemma}
\begin{proof}
Multiplicativity of \(K\) in each argument and additivity of
the projection onto the chosen complement give
\[
 K^\circ(a,b)K^\circ(a+b,d)
       =K^\circ(b,d)K^\circ(a,b+d).
\]
Both sides are the product of the same three ordered pair factors.
Auxiliary-variable differentiation gives associativity on derivative
polynomials, and the zero exponent has contraction one. With exactly one
charged entry, Lemma~\ref{atlas:lem:charged-complement} gives the same
identity under addition of neutral exponents. It proves all three mixed
associativity identities.
\end{proof}

\begin{proposition}[Preservation of the screening equations]
\label{atlas:prop:modified-screenings}
For each screening charge $Q=Q_i^\pm$ we write
$[Q,U]=QU_{\rm in}-U_{\rm out}Q$. This is the negative of
$[U,Q]$ in Section~\ref{qsc:rank-one-problem}. At independent
spectral arguments the map $U\mapsto[Q,U]$ is a derivation for
$\diamond$ into the bimodule of symbols containing one charged field,
\begin{equation}\label{atlas:eq:modified-screening-derivation}
 [Q,U\diamond V]=[Q,U]\diamond V+U\diamond[Q,V].
\end{equation}
The common kernel of the screenings is closed under modified products at independent spectral arguments.
\end{proposition}
\begin{proof}
We write $S(w)=S_i^\pm(w)$, so that $Q=\Res_w S(w)\,dw$.
The complement of a pure screening exponent is zero. Hence its
modified products, including all derivative terms, agree with
the usual operator products,
\[
 S(w)\diamond U=S(w)U,\qquad U\diamond S(w)=US(w).
\]
Mixed associativity gives
\begin{align*}
 S(w)\diamond(U\diamond V)-(U\diamond V)\diamond S(w)
 &=(S(w)\diamond U-U\diamond S(w))\diamond V\\
 &\quad+U\diamond(S(w)\diamond V-V\diamond S(w)).
\end{align*}
The left side is the original screening-current commutator.

To take the screening residue on the right, we check that
the correcting denominator is the same before and after extraction.
For a charged exponent \(s(w)+a\) and a neutral exponent \(b\),
the denominator before extraction is
\[
 K(c_s(s(w)+a),cb)=K(ca,cb).
\]
Even with the neutral auxiliary variables present, the denominator
is independent of \(w\). It therefore passes through the residue
before differentiation in those variables. After extraction, derivatives of the charged field
have zero complement. Rewriting that field at another argument
in its orbit adds only root exponents in \(M_{\mathrm{root}}\) with their full
spectral arguments. This gives the same correcting denominator on the
extracted symbol. Its usual contractions still retain all the
Taylor derivatives.

At every fixed derivative degree the weight--screening contraction has
finitely many poles of finite order. On the prescribed finite-energy
matrix coefficients, the residue operation therefore applies termwise
to this identity.
Taking the screening residue proves
\eqref{atlas:eq:modified-screening-derivation}. Its right side vanishes
for each color and sign for which all inputs intertwine the
corresponding charge.
\end{proof}

\begin{lemma}[Screened components in root cosets]
\label{atlas:lem:screened-cosets}
In a finite normally ordered expression for a field $U$, we group
the monomials by their cosets of $M_{\mathrm{root}}$, retaining
all spectral arguments. Every screening equation satisfied by
$U$ holds for each component. This applies to either family
separately and to both together.
\end{lemma}
\begin{proof}
In a screening equation, equality of two charged exponential outputs
requires the arguments of the charged fields to lie in the same orbit under the spectral shift by
Lemma~\ref{atlas:lem:charged-complement}. Expressing both
charged fields at the same argument changes their neutral
exponents only by elements of \(M_{\mathrm{root}}\). The neutral inputs therefore
have the same complement label. Charged-symbol independence separates
the cancellations by these labels. Derivative polynomials do not change
the exponential label.
\end{proof}

For an ordered list of finite normally ordered expressions \(U_1,\ldots,U_s\), supported
respectively on the root cosets represented by \(E_1,\ldots,E_s\), the
normalized modified product is
\begin{equation}\label{atlas:eq:modified-word}
 \mathcal N^\circ(U_1,\ldots,U_s;E_1,\ldots,E_s)
 =\frac{U_1\diamond\cdots\diamond U_s}
        {\displaystyle\prod_{a<b}K^\circ(E_a,E_b)}.
\end{equation}
The assigned indices and all remaining spectral arguments are retained in this
expression.

\begin{proposition}[Normalized products of finite normally ordered expressions]
\label{atlas:prop:normalized-modified-product}
For inputs $U_a$ supported on the respective root cosets
$E_a+M_{\mathrm{root}}$ at independent scales, the normalized
product \eqref{atlas:eq:modified-word} is a finite normal symbol
with rational coefficients. Its spectral pole orders are bounded
independently of the input and output degrees. It satisfies every
screening equation common to the inputs. In particular, doubly
screened inputs give a doubly screened product.

If all derivative factors in the inputs are root derivatives,
the complement contractions cancel against the reference factors
and
\[
 \mathcal N^\circ(U_1,\ldots,U_s;E_1,\ldots,E_s)
       =\frac{U_1\cdots U_s}{\prod_{a<b}K(E_a,E_b)}.
\]
\end{proposition}
\begin{proof}
Lemmas~\ref{atlas:lem:modified-rational} and
\ref{atlas:lem:modified-associativity} give a finite rational expression
for the numerator. The same rationality statement applies to every
reference factor in the denominator. The pole bounds depend only on
the finite list and its derivative degrees. The screening assertion
follows from Proposition~\ref{atlas:prop:modified-screenings}, since the
reference factors are scalars.

For two inputs with only root derivatives, every exponential in the
first coset has complement \(cE\), every one in the second has complement
\(cF\), and all derivative directions have complement zero. Thus
\begin{equation}\label{atlas:eq:modified-root-inputs}
 U\diamond V=\frac{UV}{K(cE,cF)},\qquad
 K^\circ(E,F)=\frac{K(E,F)}{K(cE,cF)},\qquad
 \frac{U\diamond V}{K^\circ(E,F)}=\frac{UV}{K(E,F)}.
\end{equation}
The corresponding product over all ordered pairs proves the equality
for a finite list.
\end{proof}

For the original fundamental inputs, the complementary contractions
therefore cancel against those in the reference factors, leaving
the usual normalization by highest-monomial contractions. When an
input contains weight derivatives we use the complete auxiliary-variable
formula~\eqref{atlas:eq:modified-derivatives}.

\subsection{Regularized products of screened fields}
\label{atlas:sec:words}

In this subsection we use the modified Wick product at independent
arguments to realize multiplication in $\mathcal K_{v,F}$. The values of
the rational contraction factors at zero and infinity determine the
discrete image of the regularized product. Extracting
the Laurent-polynomial part then gives finite normally ordered
representatives, first for products of fundamental currents
and then for arbitrary fields in $\mathscr S_F^0$.

\subsubsection{Limits at zero and infinity}

In this subsubsection we calculate the scalar that relates the successive
limits of the projected product of fundamental fields to the ordered
product of their discrete images in $\mathcal K_{v,F}$. We
compute the weight--root pairing first and use bilinearity to
obtain the scalar in the prescribed product order.

For the ordered product we use the original fields
$U_{i_a}=T_{i_a}$ of Theorem~\ref{loc:fundamental-existence}(2)
at the prescribed spectral indices and independent remaining
arguments $x_a$. They are regular at both divisors and involve
only root derivatives.
We write $E_a(x_a)$ for the highest monomial of the $a$th
current and $E(\boldsymbol x)=\sum_a E_a(x_a)$.
Dividing the ordered product by all pairwise contractions of the
highest monomials in the given order gives $\N(\boldsymbol x)$.
After changing symbols and normalizing the highest term we obtain
\begin{equation}\label{atlas:eq:widehat-word}
 \widehat W(\boldsymbol x)=
  \frac{\SymbolChange\bigl(\N(\boldsymbol x)\bigr)}{\SymbolChange(E(\boldsymbol x))}.
\end{equation}
It is a normalized screened product in the changed symbols, meaning
that its inverse change is a scalar multiple of the screened operator product. At independent arguments all matrix coefficients
of the normalized product are rational by Proposition~\ref{p:wick}.
After the change of symbols, the only remaining finite poles in
any one argument \(x_a\) have equations \(x_a=\lambda x_b\) with
\(\lambda\) a monomial in \(v\) and \(b\ne a\). This follows from
\eqref{atlas:eq:neutral-change} on every pair, including after the
Taylor rule for logarithmic derivatives. Quotients involving two
inputs outside \(M_{\mathrm{root}}\) appear only in the highest
scalar and cancel in \eqref{atlas:eq:widehat-word}.
The pole orders are bounded independently of the input and output degrees,
since the input products and the degrees of their logarithmic root derivatives are
finite.

For a fixed weight and a moving positive root at index difference
$r$, multiplication of the pair factor by $v^B$ gives the following limits.
At \(r=\ell_i\) its values at zero and infinity are
\(u_i,u_i^{-1}\) by \eqref{atlas:eq:J0}. At \(r=-\ell_i\) they are
\(u_i^{-1},u_i\). In the interior the contraction is \(\rho_i^{-1}\)
and the quadratic multiplier is \(u_i^2\), so both values are
one. Both are one also when the colors differ or the index
is outside the interval. For the ratio of the later argument
to the earlier one, \eqref{atlas:eq:Omega} therefore gives
$v^{\Omega(e_{i,k},\mathbf a_{i,l})/2}$ at zero and
$v^{-\Omega(e_{i,k},\mathbf a_{i,l})/2}$ at infinity.
When the root is in the first factor, the ratio is reversed
and the alternating form changes sign. Since $m-E$ and $n-F$
belong to the root sublattice, bilinearity gives the factors
$v^{\pm(\Omega(\bar m,\bar n)-\Omega(\bar E,\bar F))/2}$ for
a general pair, with the plus sign at zero.
Derivatives of the scalar cross factors have
zero endpoint values. This holds for every positive Euler
derivative of a rational function regular at zero and infinity.
It follows by differentiating its power series in the respective
local coordinate.

After applying \(\rho\), the normally ordered weights retain only
their discrete exponents. Hence each coefficient of
\(\rho\widehat W(\boldsymbol x)\) is bounded at zero and infinity in
each argument separately. The terms from derivatives within an
individual current have already entered its changed symbol, whose
normalized projection is given by Proposition~\ref{atlas:prop:fund}.
We take the limits $x_1\to\infty,\ldots,x_s\to\infty$ in that
order. The first limit sends each $x_b/x_1$ with $b>1$ to
zero, and the same holds for each subsequent group of pairs.
With $F^{(a)}=F_v([\bar E_a])$, this gives
\begin{equation}\label{atlas:eq:word-endpoint}
 \left.\rho\widehat W(\boldsymbol x)\right|_{x_1\to\infty,\ldots,x_s\to\infty}
 =
 v^{-\frac12\sum_{a<b}\Omega(\bar E_a,\bar E_b)}
 F^{(1)}\star\cdots\star F^{(s)}.
\end{equation}
The successive limits thus recover the ordered product with
its highest coefficient normalized to one. We next extend the
endpoint calculation to the modified kernel.

The leading modified kernel \(K^{0,\circ}\), obtained from
\eqref{atlas:eq:modified-root-factors} by replacing the root contractions
by \eqref{atlas:eq:J0} and their reciprocals, has complement pair factor
one. Its complete auxiliary-variable expansion defines the leading
contractions of logarithmic derivatives. In the next lemma
$\SymbolChange(a)$ denotes the scalar multiplier extended to the
auxiliary variables in $a$ by the Taylor rule of
Section~\ref{atlas:sec:gauge}. Since the complement pair has been
removed, its skew pairing is subtracted in the endpoint formula.

\begin{lemma}[Limits of contractions after the change of normal symbols]
\label{atlas:lem:modified-endpoints}
The generating logarithmic exponents
\(a=m+\sum_\alpha\xi_\alpha J_\alpha\) and
\(b=n+\sum_\gamma\eta_\gamma H_\gamma\) satisfy
\begin{equation}\label{atlas:eq:modified-change}
 \SymbolChange(a+b)K^\circ(a,b)
 =\SymbolChange(a)\SymbolChange(b)
       v^{B(\bar m,\bar n)}K^{0,\circ}(a,b).
\end{equation}
When the scale of the first block tends to infinity with the second
fixed, the limit of the pair kernel between the changed inputs is
\begin{equation}\label{atlas:eq:modified-endpoint}
 \left.v^{B(\bar m,\bar n)}K^{0,\circ}(m,n)\right|_{\rm endpoint}
 =v^{\{\Omega(\bar m,\bar n)
            -\Omega(\overline{cm},\overline{cn})\}/2}.
\end{equation}
Every positive-order Euler derivative of this pair kernel in the
variables for the remaining spectral arguments tends to zero in this limit.
\end{lemma}
\begin{proof}
The form \(L\) vanishes on complement pairs. Its defining root
pairings therefore give
\(\log K^\circ(a,b)-\log K^{0,\circ}(a,b)=L(a,b)\).
The quadratic identity
\[
 -\tfrac12L(a+b,a+b)+L(a,b)
       =-\tfrac12L(a,a)-\tfrac12L(b,b)
\]
and the corresponding identity for \(B\) prove
\eqref{atlas:eq:modified-change}. Derivative directions in the remaining spectral arguments
have zero discrete array, so the factor involving \(B\) is constant in
their auxiliary variables. Differentiating the complete generating
identity proves the statement for all finite derivative polynomials.

For a weight and a root, the endpoint calculation preceding
\eqref{atlas:eq:word-endpoint} gives \(v^{\Omega/2}\) in the
specified order. Decomposition into root and complement components then
gives \eqref{atlas:eq:modified-endpoint} by bilinearity. The complement
pair contributes one, accounting for the subtracted pairing.
All leading factors are rational and regular at zero and infinity,
and their values there depend only on the discrete arrays. Every
positive-order Euler derivative in the remaining spectral arguments
therefore vanishes at both points.
\end{proof}

\subsubsection{Laurent-polynomial extraction after the change of normal symbols}

In this subsubsection we apply the Laurent-polynomial extraction of
Section~\ref{sec:laurent-extraction} to the changed screened product.
The endpoint formula determines the image of the result under $\rho$, while the residue
formula~\eqref{e:allpoles} determines its full normally ordered expression, including
all derivatives at coincident arguments.

\begin{lemma}[Projection of an ordered product after extraction]\label{atlas:lem:extract}
For an allowed assignment $b_j\in bv^{\mathbb Z}$, successive
application of $(L_{x_a}\,\cdot)(b_a)$ to
\eqref{atlas:eq:widehat-word} in the order of the factors gives
a finite normally ordered expression
$\widehat S_{\boldsymbol b}(1,\ldots,s)$. Its remaining arguments
lie in $bv^{\mathbb Z}$. Its inverse change of symbols is screened
and is integral over \(R\) if the fundamental fields are integral.
We have
\begin{equation}\label{atlas:eq:section-proj}
 \rho\widehat S_{\boldsymbol b}(1,\ldots,s)=
 v^{-\frac12\sum_{a<b}\Omega(\bar E_a,\bar E_b)}
                       F^{(1)}\star\cdots\star F^{(s)}.
\end{equation}
For a fixed list in a fixed order, the discrete image is independent
of $\boldsymbol b$. The normally ordered expression can still depend
on $\boldsymbol b$.
\end{lemma}
\begin{proof}
The product after changing symbols has finitely many rational contraction
factors and a pole bound uniform in the input and output degrees. Its inverse
symbol change is a scalar multiple of the screened product at independent
arguments. By \eqref{atlas:eq:J0} the nonzero finite poles
relating two scales have the form $x_a=v^n x_b$, $n\in\mathbb Z$.
Taking a coefficient at such a pole replaces one scale by a
power of $v$ times the other. Evaluating a scale at $b_a$ puts
its remaining arguments in $bv^{\mathbb Z}$. Successive
restrictions thus leave all final arguments in this same set.
The change of symbols and its inverse are regular at these
ratios. Their complete Taylor rules therefore commute with the local
coefficients in \eqref{e:allpoles}, including derivatives of the
normalizing scalar determined by the highest monomials. Inverse change
of the evaluated Laurent polynomial is consequently a finite combination
of local coefficients and evaluations of that screened product.
Lemma~\ref{atlas:lem:local-extraction} preserves its screening equations.
The same argument applies at each successive extraction, including when
an earlier extraction has differentiated a later input.

To see that extraction commutes with \(\rho\), we restrict the
arguments of a normally ordered monomial while keeping its discrete
array fixed. The projection \(\rho\) kills all positive-order derivatives of the
field factors and retains the scalar Taylor coefficients.
This applies term by term to polynomials in logarithmic derivatives
and to finite sums. The projected coefficient is bounded at both
endpoints of each remaining argument. Its Laurent-polynomial part
therefore has no negative powers at zero and only the constant
term at infinity. Iterating this observation in the order of
\eqref{atlas:eq:word-endpoint} proves \eqref{atlas:eq:section-proj}.

For integrality we first keep the scales independent. The
fundamental inputs have only root derivatives, so
Lemma~\ref{atlas:lem:cleared-integral} gives integral Laurent
coefficients after clearing the spectral denominators of
$\N(\boldsymbol x)$. These denominators have nonzero reduction.
The change of symbols preserves integrality by
Section~\ref{atlas:sec:integral-symbols}, and the normalizing
factor $\SymbolChange(E(\boldsymbol x))$ is a unit there.

After the change, a product of binomials $1-v^e x_b/x_a$ clears
the remaining denominators. Each cleared matrix coefficient is a
Laurent polynomial with integral coefficients. Indeed, a lowest
negative parameter order would give a nonzero Laurent polynomial
at that order, contradicting integrality at independent scales.
Lemma~\ref{mq:projection} now applies at each extraction.
The inverse change preserves integrality at the resulting
arguments. By Proposition~\ref{p:wick}(3) the original normalized
product reduces to the product of the reductions of the $U_{i_a}$.
Both changes of symbols reduce to the identity, and extraction
reduces to evaluation at the prescribed arguments.
\end{proof}

When the remaining scales have the same nonzero reduction,
we can compute the extraction as one iterated constant term.
In \eqref{atlas:eq:widehat-word} we work at fixed input and
output degrees. The variables $x_a$ are the remaining scales
after the spectral indices have been separated. The full
arguments, for example $t^{-k_a}x_a$ on the $q=1$ branch,
can therefore still have different reductions.

\begin{lemma}[Ordered local form of the extraction]
\label{atlas:lem:ordered-local}
We use a local parameter $\hbar$ with $v=e^{\gamma\hbar}$ for
a fixed nonzero scalar $\gamma$. The units $b_1,\ldots,b_m$
have the same nonzero reduction. For a rational coefficient
$\Phi(x_1,\ldots,x_m)$ with Laurent-polynomial numerator and
denominator a product of binomials $1-v^e x_j/x_i$, $i\ne j$,
we write $\mathcal E_i\Phi=(L_{x_i}\Phi)(b_i)$. Its scalars
may have finite-order poles in $\hbar$. With $x_i=b_i(1+\zeta_i)$,
we expand in the iterated Laurent series field
\[
 k((\zeta_1))\cdots((\zeta_m))((\hbar)),
\]
where $k$ contains the remaining generic parameters and the
common scale. We first expand in $\hbar$. In each coefficient
$\zeta_m$ is the smallest displacement and $\zeta_1$ the largest.
Then
\[
 [\zeta_1^0\cdots\zeta_m^0]\,
 \Phi\bigl(b_1(1+\zeta_1),\ldots,b_m(1+\zeta_m)\bigr)
       =\mathcal E_m\cdots\mathcal E_1\Phi,
\]
where $\mathcal E_1$ acts first. The entire parameter series
is retained.
\end{lemma}

\begin{proof}
We decompose the expression into partial fractions in $x_1$ over
the rational function field of the remaining scales and parameters,
grouping coincident poles. The $\zeta_1$-constant of the Laurent-polynomial
part is $(L_{x_1}\Phi)(b_1)$ because $(1+\zeta_1)^n$ has constant term one
for every integer $n$. Each remaining partial fraction is a multiple
of $(x_1-v^e x_j)^{-d}$, $d\ge1$, by a coefficient independent of $\zeta_1$.
With $\delta=v^e(b_j/b_1)(1+\zeta_j)-1$, the expansion is
\[
 (x_1-v^e x_j)^{-d}
   =b_1^{-d}\sum_{a\ge0}\binom{d+a-1}{a}
                         \zeta_1^{-d-a}\delta^a.
\]
Since $\delta\in(\hbar,\zeta_j)$, the coefficient of $\hbar^n$ in
$\delta^a$ is divisible by $\zeta_j^{\max(0,a-n)}$ for $n\ge0$.
Thus at fixed orders in $\hbar$ and $\zeta_j$ only finitely many $a$
contribute. The series belongs to the stated iterated Laurent field
and has strictly negative powers of $\zeta_1$. Its multiplier is
independent of $\zeta_1$ and cannot create a constant term in that
variable. A finite pole in the parameter merely shifts the orders
in this argument. The $\zeta_1$-constant, read coefficientwise in the
other variables, is therefore the expansion of $\mathcal E_1\Phi$.
By Lemma~\ref{mq:projection} only the original denominator factors
independent of $x_1$ remain, so induction proves the formula.

The equality holds for every pair of input and output degrees.
We differentiate the inputs using the complete Taylor rule in
\eqref{atlas:eq:widehat-word}, including the change of normal symbols
and its highest normalization scalar. Thus all rational multipliers
and normally ordered factors are differentiated together before
extraction. For each matrix coefficient this retains Laurent-polynomial numerators
and only increases the finite orders of the same poles in the remaining spectral arguments. The
argument therefore includes all logarithmic derivatives created by
the residue formula. It recovers exactly the normal symbol of
Lemma~\ref{atlas:lem:extract}, so its screening, integrality and
projection identity hold without a new limiting argument.
\end{proof}

For the example following Definition~\ref{def:laurent-extraction},
with $b_1=b_2$, the prescribed order gives
\[
 \frac{1+\zeta_1}{\zeta_1-\zeta_2}
   =(1+\zeta_1)\sum_{n\geq 0}\zeta_2^n\zeta_1^{-n-1}.
\]
Its constant term in both displacements is $1$, as in extraction
first in $x_1$. Expanding in the opposite order gives $0$.
If the remaining scales have distinct reductions, we use the
Laurent-polynomial extraction of Lemma~\ref{atlas:lem:extract}
directly.

\subsubsection{Regularization of the Wick product}

We now regularize the modified Wick product on $\mathscr S_F^0$,
allowing logarithmic weight derivatives. We define the product
$\mu$ on each pair of root cosets, compute its image under $\pi$
and extend it by bilinearity to finite sums. On the quotient
by $\ker(\pi|_{\mathscr S_F^0})$ the induced product is associative.

We first treat the case in which $U,V\in\mathscr S_F^0$ are each
supported on a single coset of $M_{\mathrm{root}}$. They satisfy the screening
equations of the same family, regular on the chosen branch.
We give them independent scales $x_1,x_2$. The operator
$\mathcal L_{\boldsymbol b}$ first takes the Laurent-polynomial
part in $x_1$ and evaluates it at $b_1$, then does the same in
$x_2$ at $b_2$.

\begin{definition}[Regularized product of screened fields]
\label{atlas:def:regularized-product}
For the root cosets of $U,V$ we choose reference monomials
$E,F$, respectively. A reference need not occur in the input.
For input $j$ the remaining arguments of both the input and
its reference lie in $x_jv^{\mathbb Z}$. The combined reference
factors depend on $x_2/x_1$ and remain inside $\mathcal L_{\boldsymbol b}$.
The individual multipliers depend only on ratios within the
respective inputs, so they and the torus scalar can be taken
outside. For $b_1,b_2\in bv^{\mathbb Z}$ we define
\begin{equation}\label{atlas:eq:regularized-product}
\begin{split}
 \mu_{\boldsymbol b}^{E,F}(U,V)
 ={}&\SymbolChange(E)\SymbolChange(F)
                  v^{\Omega(\bar E,\bar F)/2}\\
 &{}\times\SymbolChange^{-1}\mathcal L_{\boldsymbol b}
 \left(
   \frac{\SymbolChange(U\diamond V)}
        {\SymbolChange(E+F)K^\circ(E,F)}
 \right).
\end{split}
\end{equation}
For a fixed choice of references for the input cosets and a fixed
allowed evaluation, we sum the pairwise products of the coset
components. This defines a bilinear operation on finite sums,
denoted by $\mu(U,V)$ when the choices are understood.
\end{definition}

One uniform choice is given by the unique complement representatives
$E=c(m)$ and $F=c(n)$ for exponents $m,n$ in the respective cosets.
Both symmetric forms vanish on complement pairs, and the modified
kernel divides out their entire contraction. Thus the three
\(\SymbolChange\)-multipliers and \(K^\circ(E,F)\) all equal
one, giving
\begin{equation}\label{atlas:eq:complement-product}
 \mu_{\boldsymbol b}(U,V)
 =v^{\Omega(\bar E,\bar F)/2}
       \SymbolChange^{-1}\mathcal L_{\boldsymbol b}
          \SymbolChange(U\diamond V).
\end{equation}
For inputs with only root derivatives,
\eqref{atlas:eq:modified-root-inputs} identifies
\eqref{atlas:eq:regularized-product} with the original normalization
by the contraction of the reference monomials, followed by the
same change of symbols and Laurent-polynomial extraction. For
fundamental currents the references are their highest monomials.

\begin{lemma}[Screening and integrality of the regularized product]
\label{atlas:lem:modified-extraction}
The field $\mu_{\boldsymbol b}^{E,F}(U,V)$ belongs to
$\mathscr S_F^0$ and has remaining arguments in $bv^{\mathbb Z}$.
It is integral if both inputs are integral in their individual
root cosets.
\end{lemma}
\begin{proof}
Proposition~\ref{atlas:prop:modified-screenings} proves that
\(U\diamond V\) is screened. Lemma~\ref{atlas:lem:modified-rational}
gives its finite pole bound. By \eqref{atlas:eq:modified-change},
the only possible nonzero finite poles in the scales come from
the leading contractions and the inverse reference factors.
The endpoint shifts and the shifts at neighboring colors in each
root monomial multiply the remaining arguments by integral powers
of $v$ (Section~\ref{atlas:sec:depth}). The eliminations in
Lemma~\ref{atlas:lem:split} use these shifts and their inverses,
so the same holds for the factors of the complement monomials.
Consequently each binomial from \eqref{atlas:eq:J0} has the form
\[
  1-v^e\frac{x_2v^{m_2}}{x_1v^{m_1}}
     =1-v^{e+m_2-m_1}\frac{x_2}{x_1},
       \qquad e,m_1,m_2\in\mathbb Z,
\]
or the analogous form with the indices interchanged.
Logarithmic differentiation can increase multiplicities but
introduces no new pole positions.

In \eqref{e:allpoles} the first extraction takes residues at
$x_1=b_1$ and at poles $x_1=v^n x_2$, $n\in\mathbb Z$.
At $x_1=b_1$ the preceding binomials can give poles only at
$x_2\in b_1v^{\mathbb Z}$. At $x_1=v^n x_2$ all remaining
arguments lie in $x_2v^{\mathbb Z}$, and the denominator
$x_1-b_1$ in the residue formula can contribute powers of
$(v^n x_2-b_1)^{-1}$. Thus for the individual residue expressions,
the second extraction uses only $x_2=b_2$ and points of
$b_1v^{\mathbb Z}$. These possible poles locate the remaining
field arguments. In the sum, Lemma~\ref{mq:projection} rules out
new scalar denominators involving $b_1$. Since
$b_1,b_2\in bv^{\mathbb Z}$, the output has all its remaining
arguments in $bv^{\mathbb Z}$, including the arguments of the
derivative factors.

At these ratios the change of symbols and its inverse are
regular. Indeed, after the leading factors have been removed,
the remaining binomials involve a nonzero power of the parameter
held fixed, as shown after \eqref{atlas:eq:J0}. This parameter
is still indeterminate when $v=1$. With the spectral indices
fixed, the full Taylor rules for the change of symbols thus
commute with the local coefficient operations. We count a pole
at an evaluation point only once in \eqref{e:allpoles}.
After the inverse change, each summand is a local coefficient or
a regular evaluation of a scalar multiple of $U\diamond V$.
The argument with fixed input and output degrees in
Lemma~\ref{atlas:lem:local-extraction} preserves the screening
equations. Only finitely many derivatives occur by the pole
bound. We use commutation with the local coefficient operations
at these divisors. No global commutation of $\SymbolChange$
with Laurent-polynomial extraction is needed.

Finally, simultaneous dilation of $x_1,x_2$ and $b$ leaves the
scalar factors unchanged, since the input coefficients are
invariant under dilation and the cross contractions depend only
on ratios. Taking Laurent-polynomial parts commutes with this
dilation by Definition~\ref{def:laurent-extraction}. Thus the
output coefficients are invariant under dilation of $b$.

For integrality we work separately in each pair of root cosets.
Here the inputs may contain weight derivatives. We therefore use
the modified contraction formula \eqref{atlas:eq:modified-change}
with its full Taylor rule. By
Section~\ref{atlas:sec:integral-symbols} the changed inputs are
integral after collecting terms at the limiting arguments within
each coset. The projection $c$ uses only shifts by powers of $v$
and extends to derivatives by
Lemma~\ref{atlas:lem:complement-derivatives}. At independent
scales the leading kernels, their derivatives and the inverse
reference factors are integral after inverting binomials
$1-v^e x_2/x_1$ and $1-v^e x_1/x_2$. Thus the Taylor expansion
of the modified product uses the collected coefficients of the
two inputs, and no negative parameter orders survive.

Clearing these binomials gives integral Laurent polynomials at
each pair of input and output degrees, as in the proof of
Lemma~\ref{atlas:lem:extract}. Successive extraction and evaluation
at units preserve integrality by Lemma~\ref{mq:projection}, as
does the inverse change of symbols. This argument requires
integrality within each coset because the complement and reference
factors are chosen before the sum over cosets.
\end{proof}

\Needspace{6\baselineskip}
\begin{lemma}[Product in two cosets of \(M_{\mathrm{root}}\)]
\label{atlas:lem:two-cosets}
For the two fields and normalizing factors in
Definition~\ref{atlas:def:regularized-product},
\begin{equation}\label{atlas:eq:regularized-projection}
 \pi\bigl(\mu_{\boldsymbol b}^{E,F}(U,V)\bigr)
       =\pi(U)\star\pi(V).
\end{equation}
The regularized product \(\mu_{\boldsymbol b}^{E,F}(U,V)\) is screened
and is integral whenever both inputs are integral in their cosets of \(M_{\mathrm{root}}\).
\end{lemma}
\begin{proof}
For complement references, every pair of terms with exponential arrays
\(m,n\) has the endpoint factor
\[
 v^{\{\Omega(\bar m,\bar n)-\Omega(\bar E,\bar F)\}/2}
\]
by Lemma~\ref{atlas:lem:modified-endpoints}. Positive cross derivatives
have endpoint zero, and \(\rho\) annihilates the remaining positive
logarithmic derivatives in each changed input. The scalar coefficients
of each input are fixed under its external dilation. The endpoint after
\(\rho\) is consequently
\[
 v^{-\Omega(\bar E,\bar F)/2}\pi(U)\star\pi(V).
\]
The projected coefficients are bounded at zero and infinity in each
external scale, so their Laurent-polynomial part is their value at
infinity. On the changed symbols, \(\rho\) commutes with the allowed
local extraction, since
the discrete arrays are retained and the positive-order Taylor
derivatives of normally ordered fields project to zero. Formula~\eqref{atlas:eq:complement-product}
therefore proves \eqref{atlas:eq:regularized-projection} in this case.

For arbitrary references, \eqref{atlas:eq:modified-change} gives
\[
 \frac{\SymbolChange(E+F)K^\circ(E,F)}
      {\SymbolChange(E)\SymbolChange(F)}
       =v^{B(\bar E,\bar F)}K^{0,\circ}(E,F).
\]
Its endpoint is
\(v^{\{\Omega(\bar E,\bar F)-
\Omega(\overline{cE},\overline{cF})\}/2}\), which compensates
the change in the external phase. Derivatives in the remaining spectral arguments of this
endpoint vanish. The same argument proves
\eqref{atlas:eq:regularized-projection} for all references and derivative
polynomials. Screening and integrality follow from
Lemma~\ref{atlas:lem:modified-extraction}.
\end{proof}

\begin{proposition}[Multiplication on the quotient of screened fields]\label{atlas:prop:congruence}
The inputs $U,V\in\mathscr S_F^0$ have independent scales
$x_1,x_2$. For $j=1,2$, we assume that all remaining arguments
of input $j$ and of its reference monomials lie in
$x_jv^{\mathbb Z}$.
For every allowed evaluation $b_1,b_2\in bv^{\mathbb Z}$, the
regularized product of Definition~\ref{atlas:def:regularized-product}
has the following properties.
\begin{enumerate}
\item \textup{\textbf{Projection.}} We have
\[
 \mu(U,V)\in\mathscr S_F^0,\qquad
 \pi(\mu(U,V))=\pi(U)\star\pi(V).
\]
\item \textup{\textbf{Quotient.}} The class of $\mu(U,V)$ depends
only on $\pi(U)$ and $\pi(V)$. It is independent of the references
and the allowed evaluation. The induced product is associative
and unital, and
\[
 \bar\pi:\mathscr S_F^0/(\ker\pi\cap\mathscr S_F^0)
                 \xrightarrow{\ \sim\ }\mathcal K_{v,F}
\]
is an isomorphism of $F$-algebras.
\item \textup{\textbf{Integrality.}} If each component of each
input in a coset of $M_{\mathrm{root}}$ is integral, then
$\mu(U,V)$ is integral.
\end{enumerate}
\end{proposition}
\begin{proof}
Lemma~\ref{atlas:lem:screened-cosets} shows that each root-coset
component is screened. Its shifts and dilation invariance are
inherited from the input. Lemma~\ref{atlas:lem:modified-extraction}
places each pairwise product in $\mathscr S_F^0$ at the common
scale $b$. We can therefore use the sum as an input to a further
product. Summing \eqref{atlas:eq:regularized-projection} from
Lemma~\ref{atlas:lem:two-cosets} gives the projection identity.
Applying Lemma~\ref{atlas:lem:modified-extraction} to each pair
of integral components gives the integrality assertion.
The projection identity shows that
changing a representative, a reference monomial or an allowed
evaluation leaves the class of the product unchanged.

By Lemma~\ref{atlas:lem:intertwine}, the image of
$\mathscr S_F^0$ under $\pi$ lies in the common kernel of the
discrete screening derivations. Lemma~\ref{atlas:lem:one-color}
and Section~\ref{sec:discrete-screening-algebras} identify that
kernel with $\mathcal K_{v,F}$. The image is a subalgebra by
the projection identity. The fields of
Theorem~\ref{loc:fundamental-existence}(2) have the required
shifts and dilation-invariant coefficients. After normalization
they project to all fundamental elements by
Proposition~\ref{atlas:prop:fund}. Their ordered products span
$\mathcal K_{v,F}$ by Proposition~\ref{atlas:prop:source-bases}.
Thus the induced map on the quotient is bijective. Associativity
and the unit follow from the product on $\mathcal K_{v,F}$,
with $1$ represented by the unit field.
\end{proof}

The modified Wick product $\diamond$ is associative at independent
spectral arguments by Lemma~\ref{atlas:lem:modified-associativity}.
Proposition~\ref{atlas:prop:congruence} gives associativity of
$\mu$ on the quotient. The following example shows why passing
to the quotient matters.

\Needspace{8\baselineskip}
\smallskip
\noindent\textit{An evaluation for which $\mu$ fails to be associative.}
At each multiplication we use the allowed assignment
$(b_1,b_2)=(vb,b)$ with output scale $b$ and the empty monomial
as reference for the unit field. All contractions with $1$ are
trivial, the reference multipliers cancel, and extraction fixes
each Laurent-polynomial matrix coefficient. Hence
$\mu(U,1)(b)=U(vb)$. Using the same rule for the next multiplication
gives
\[
 \mu(\mu(U,1),1)(b)=U(v^2b),\qquad
 \mu(U,\mu(1,1))(b)=U(vb).
\]
For a fundamental current $U$ in type $A_1$ the two fields have
different highest arguments at generic $v$. Their discrete
images agree because the shift changes only the remaining
argument.

To represent the associative product on the quotient by
specific fields over $R$, we now choose a right inverse of $\pi$
on an ordered basis. Its $R$-linearity gives integrality of the
section product without requiring separate integrality in each
root coset of the intermediate field.

\subsection{Integral sections of the discrete projection and quantum mutations}
\label{atlas:sec:atlas}

In this subsection we choose an integral current representative
for each element of the ordered basis of $\mathcal K_v$. On the span of these representatives we realize $\star$ by
the regularized product $\mu$ followed by the discrete projection $\pi$
and the choice of representative by $\sigma_{\boldsymbol b}$. We extend this representation to localizations and
changes of spectral arguments, where it realizes the quantum
cluster exchanges in $\mathcal K_v$.

\subsubsection{The integral current representation}

In this subsubsection we choose one screened representative for each
ordered basis element. We prove that the discrete projection $\pi$
preserves integrality and use the endpoint formula to define
the product on the chosen representatives.

On both branches we order the factors as in
Proposition~\ref{atlas:prop:source-bases}. We extract first the
scale of the factor with smallest spectral label, hence largest
spectral index. For each ordered basis word $E_P$ of length $s$
we choose a tuple
\[
 \boldsymbol b(P)=(b_1(P),\ldots,b_s(P)),\qquad
 b_j(P)\in bv^{\mathbb Z}.
\]
The symbol $\boldsymbol b$ denotes this collection of choices.
Different occurrences of the same label may have different
arguments. For this ordered list we denote the output of
Lemma~\ref{atlas:lem:extract} by $\widehat S_{\boldsymbol b(P)}(P)$,
abbreviated to $\widehat S_{\boldsymbol b}(P)$. We set
\[
 \sigma_{\boldsymbol b}(E_P)=
         \SymbolChange^{-1}\widehat S_{\boldsymbol b(P)}(P)
\]
and extend $R$-linearly. The empty word represents $1$ and maps
to the unit field.

Each $E_P$ has highest coefficient one. To restore highest
coefficient one in the original field variables at the specified
arguments we would multiply the representative by
$\SymbolChange(E(\boldsymbol b(P)))$. We retain this scalar
when comparing prescriptions. For the section we use the
unnormalized map $\SymbolChange$ on the whole span, so
\eqref{atlas:eq:section-proj} gives
\begin{equation}\label{atlas:eq:right-inverse}
 \pi\sigma_{\boldsymbol b}=\mathrm{id}.
\end{equation}
Proposition~\ref{atlas:prop:source-bases} identifies the ordered basis
and its integral unitriangular change to the canonical basis. These
finite Laurent-polynomial changes are defined before formal completion.
Thus each canonical basis element $L_v(P)$ has an integral
screened representative $\sigma_{\boldsymbol b}(L_v(P))\in\mathscr S_R$.

For an integral screened field $U\in\mathscr S_R$, the constant-term
argument of Section~\ref{atlas:sec:integral-symbols} gives integral
torus coefficients of $\pi U$. We check that its coefficients
in the ordered basis are also integral. The ordered
basis elements have independent reductions there. Indeed their
highest monomials are distinct with coefficient one, and their
remaining monomials are strictly lower. If an ordered basis
coefficient of the image had a pole, multiplication by the least
power of the uniformizer clearing all poles would yield a nonzero
linear combination of these reductions. The torus coefficients
of the same element would all reduce to zero, a contradiction.

This proves integrality on the finite span and therefore continuity
for its separated parameter-adic completion. Equation
\eqref{atlas:eq:right-inverse} makes $\sigma_{\boldsymbol b}$ injective and
persists on completion, so the completed representation is faithful.

Each representative has remaining arguments in $bv^{\mathbb Z}$
by Lemma~\ref{atlas:lem:extract}. For $U,V$ in the image of
$\sigma_{\boldsymbol b}$ we give the inputs independent scales
and define the \emph{section product} by
\[
 U\star_{\boldsymbol b}V
       =\sigma_{\boldsymbol b}\bigl(\pi(\mu(U,V))\bigr).
\]
The references and the pair of evaluations used in $\mu$ may be
chosen as in Definition~\ref{atlas:def:regularized-product}.
By Proposition~\ref{atlas:prop:congruence} the result is independent
of these choices for the fixed section $\sigma_{\boldsymbol b}$.

For two ordered basis elements we can also concatenate their
lists of fundamental factors. To obtain the same projected
product we multiply the result of Lemma~\ref{atlas:lem:extract}
by the scalar
\[
 v^{\frac12\sum_{a\text{ in first},\ b\text{ in second}}
                         \Omega(\bar E_a,\bar E_b)}.
\]
Indeed, \eqref{atlas:eq:section-proj} removes the contributions of
all pairs, whereas normalizing the two inputs separately removes
only the contributions of pairs within each list. The displayed
scalar restores precisely the contributions of pairs from
different lists. After the inverse change of symbols, applying
\(\sigma_{\boldsymbol b}\pi\) to this corrected expression gives
the same representative as applying it to $\mu(U,V)$.
Equations \eqref{atlas:eq:regularized-projection}
and \eqref{atlas:eq:right-inverse} give
\begin{equation}\label{atlas:eq:product}
 \sigma_{\boldsymbol b}(f)\mathbin{\star_{\boldsymbol b}}
 \sigma_{\boldsymbol b}(g)=\sigma_{\boldsymbol b}(f\star g).
\end{equation}
Thus the section product is associative and unital on the image
of $\sigma_{\boldsymbol b}$. Since the
discrete product $\star$ and the map $\sigma_{\boldsymbol b}$ are
integral, the product $\star_{\boldsymbol b}$ is integral as well.
This conclusion does not require integrality of each root-coset
component of the intermediate regularized product.
Every finite polynomial relation in $\mathcal K_v$ therefore holds
for the representatives under $\star_{\boldsymbol b}$.

The same construction applies to divided commutators over $R$.
For a uniformizer $h$, an integer $m\geq0$, $v^\alpha\in R$
and $f,g\in\mathcal K_{v,R}$, the required condition is
\[
 A=f\star g-v^\alpha g\star f\in h^m\mathcal K_{v,R}.
\]
By $R$-linearity and \eqref{atlas:eq:product}, the integral
representative $\sigma_{\boldsymbol b}(h^{-m}A)$ is obtained
by forming the corresponding difference with $\star_{\boldsymbol b}$
and dividing by $h^m$. This applies successively whenever the
divisibility condition holds at each step.

For example, on the $t=1$ branch with $t=\exp(\eta/2)$, the
commutative reduction and $v^\alpha\equiv 1\bmod\eta$ give
$A\in\eta\mathcal K_{v,R}$. The quotient can require extension
of scalars to $R$. Already for $f=g=1$ and $\alpha=1/2$,
\[
 \frac{1-\sqrt v}{t-1}=\frac{v}{1+\sqrt v}\in R_+,
 \qquad v=t^{-1}.
\]
The denominator on the right reduces to $2$, but the quotient
is not a Laurent polynomial in $v^{1/2}$.

\subsubsection{Chart overlaps and changes of spectral arguments}

In this subsubsection we show how the chosen representatives
realize polynomial exchanges and chart localizations. We then
compare two choices of remaining spectral arguments and prove
that their transition maps compose.

In \eqref{ex:based} we denote the two based monomials by
$M_\pm=X(b_k^\pm)$ and their coefficients by
$c_\pm=v^{\lambda(e_k,b_k^\pm)/2}$. For the polynomial exchange
$X_k\star X'_k=c_+M_++c_-M_-$ in $\mathcal K_v$,
\eqref{atlas:eq:product} gives
\[
 \sigma_{\boldsymbol b}(X_k)\star_{\boldsymbol b}\sigma_{\boldsymbol b}(X'_k)
       =c_+\sigma_{\boldsymbol b}(M_+)+c_-\sigma_{\boldsymbol b}(M_-).
\]
Thus the skew-form coefficients and the frozen factors in the
monomials are preserved.

For a rational exchange we work in the division ring of fractions
of a finite quantum torus containing the required supports.
Such a torus is an iterated skew Laurent polynomial algebra,
hence an Ore domain. Enlarging the supports gives compatible
embeddings of the division rings. By \eqref{atlas:eq:product},
the algebra of chosen representatives has the same localizations under these
embeddings. Inverting and canceling the mutated variable in the
section product therefore yields the same rational maps. The
fractions here are elements of the localized algebra of
representatives. This construction does not require inverses of
the corresponding fields as operators on a Fock module.

To pass from \(\sigma_{\boldsymbol b}\) to \(\sigma_{\boldsymbol b'}\),
we start from \eqref{atlas:eq:widehat-word} at independent spectral
arguments and evaluate the successive Laurent polynomials at the new
arguments \(\boldsymbol b'\). The
assignment may distinguish different occurrences of the same label
in a chosen basis monomial. On the image of \(\sigma_{\boldsymbol b}\)
the transition map is \(\sigma_{\boldsymbol b'}\pi\). It intertwines
\eqref{atlas:eq:product} and extends to the indicated localization.

In a composite of transitions, every intermediate projection
cancels its section by \eqref{atlas:eq:right-inverse}. Only the
initial and final assignments remain. In particular, if the
final assignment equals the initial assignment \(\boldsymbol b\),
the composite is the identity on \(\operatorname{im}\sigma_{\boldsymbol b}\).
For varying arguments, Taylor expansion of the Laurent polynomials
differentiates the moving normally ordered factors together with
their coefficients. On each chart overlap these maps therefore
retain both the prescribed ordered basis representatives and
their exact remaining spectral arguments.

\subsection{Current realization and prescribed representatives}

In this subsection we collect the properties of the discrete
projection and its integral sections. We then describe when
prescribed screened fields can be retained as representatives.

Proposition~\ref{atlas:prop:congruence} determines the class
of a product in the quotient. To recover a particular field
from this class, we choose the remaining arguments of each
ordered basis word. Two choices can yield different fields,
but their discrete images agree. This is why a change of
arguments can be made by projecting once and then applying
the new section.

\Needspace{18\baselineskip}

\begin{theorem}[Current realization of the algebra \(\mathcal K_v\)]\label{atlas:thm:main}
We work in finite Dynkin type on a fixed spectral component.
For the projection $c$ and the change of symbols $\SymbolChange$
we use the complement of Lemma~\ref{atlas:lem:split}, generated
by the allowed weights at indices $0\le k<2\ell_i$ in color $i$.
The screening equations are those of all $Q_i^+$ on the $t=1$
branch and all $Q_i^-$ on the $q=1$ branch. We write $R$ for
the complete coefficient ring of the chosen branch,
$F=\operatorname{Frac}R$, and $\mathcal K_{v,R},\mathcal K_{v,F}$
for the corresponding scalar extensions of $\mathcal K_v$.
\begin{enumerate}
\item \textup{\textbf{Projection.}}
The change of normal symbols $\SymbolChange$ followed by $\rho$
gives a surjective $F$-linear map
\[
 \pi=\rho\SymbolChange:\mathscr S_F\longrightarrow\mathcal K_{v,F},
 \qquad \pi(\mathscr S_R)\subseteq\mathcal K_{v,R}.
\]
For a single input the scalar coefficients lie in $F$. The map
$\rho$ collects the weight exponents at each color and index and
sets positive-order logarithmic field derivatives to zero.
For a fundamental current $T_i$ satisfying the hypotheses of
Proposition~\ref{atlas:prop:fund} with highest monomial $E$ at
index $k$, we have
\[
 \pi\bigl(\SymbolChange(E)^{-1}T_i\bigr)=F_v([e_{i,k}]).
\]

\item \textup{\textbf{Integral representatives and multiplication.}}
We use the fields $U_i$ of Theorem~\ref{loc:fundamental-existence}(2).
For each allowed assignment $\boldsymbol b$ to the ordered basis
words, ordered Laurent-polynomial extraction gives an $R$-linear
section
\[
 \sigma_{\boldsymbol b}:\mathcal K_{v,R}\longrightarrow
       \mathscr S_R\cap\mathscr S_F^0,\qquad
 \pi\sigma_{\boldsymbol b}=\mathrm{id},\qquad
 \sigma_{\boldsymbol b}(1)=1.
\]
For $U,V$ in its image we use independent scales and any references
and evaluations allowed in Definition~\ref{atlas:def:regularized-product}.
By Proposition~\ref{atlas:prop:congruence},
$\pi(\mu(U,V))=\pi(U)\star\pi(V)$. The product
\[
 U\star_{\boldsymbol b}V
      =\sigma_{\boldsymbol b}\bigl(\pi(\mu(U,V))\bigr)
\]
is therefore independent of these choices and satisfies
\[
 \sigma_{\boldsymbol b}(f)\star_{\boldsymbol b}\sigma_{\boldsymbol b}(g)
        =\sigma_{\boldsymbol b}(f\star g).
\]
Thus $\sigma_{\boldsymbol b}$ is a unital algebra isomorphism
onto its image and induces an isomorphism of the separated
parameter-adic completions. It gives integral representatives
of all canonical basis elements and of every divided commutator
belonging to $\mathcal K_{v,R}$.

\Needspace{6\baselineskip}
\item \textup{\textbf{Mutation.}}
In the charts of Section~\ref{atlas:sec:source-charts} every
polynomial exchange holds for $\star_{\boldsymbol b}$ with
unchanged scalar coefficients and frozen factors. For each finite
sequence of mutations the section extends to the localizations
at the Ore sets specified there and intertwines the rational
mutation maps.

\Needspace{10\baselineskip}
\item \textup{\textbf{Change of arguments.}}
For two allowed assignments the map
\[
 \sigma_{\boldsymbol b'}\pi:
  (\operatorname{im}\sigma_{\boldsymbol b},\star_{\boldsymbol b})
   \longrightarrow
  (\operatorname{im}\sigma_{\boldsymbol b'},\star_{\boldsymbol b'})
\]
is an $R$-algebra isomorphism. It evaluates the same ordered basis
formulas at the new arguments, starting from the original
independent variables. It extends to the separated completions
and the localizations of part~(3). For a third assignment the
composition law on $\operatorname{im}\sigma_{\boldsymbol b}$ is
\[
 (\sigma_{\boldsymbol b''}\pi)\circ(\sigma_{\boldsymbol b'}\pi)
       =\sigma_{\boldsymbol b''}\pi .
\]
\end{enumerate}
\end{theorem}

\begin{proof}
Lemmas~\ref{atlas:lem:intertwine} and~\ref{atlas:lem:one-color}
give the discrete screening equations and identify their common
kernel. Proposition~\ref{atlas:prop:fund} gives the fundamental
images, Lemma~\ref{atlas:lem:extract} the ordered products, and
Proposition~\ref{atlas:prop:congruence} surjectivity and the
product formula after projection.

Section~\ref{atlas:sec:atlas} proves integrality of the projection,
constructs the $R$-linear section and verifies the assertions
about division, localization and mutation. Equations
\eqref{atlas:eq:right-inverse} and \eqref{atlas:eq:product}
give the isomorphism, also after completion. Finally,
$\pi\sigma_{\boldsymbol b'}=\mathrm{id}$ gives the composition law.
\end{proof}

\Needspace{11\baselineskip}
The section just constructed chooses a representative for every
basis element at once. In applications some representatives
may already be given. The next corollary allows us to retain
them when their projections belong to a common integral basis
containing $1$.
\begin{corollary}[Sections with prescribed current representatives]
\label{atlas:cor:retention}
We fix an integral basis of $\mathcal K_v$ containing $1$. For
each $f$ in a subset of this basis we prescribe a field
$W_f\in\mathscr S_R\cap\mathscr S_F^0$ with $\pi(W_f)=f$.
At a common scale $x$ all remaining arguments of the prescribed
fields must lie in $xv^{\mathbb Z}$. If the subset contains $1$, we require
$W_1=1$. Then there is an $R$-linear section
\[
 \sigma:\mathcal K_{v,R}\longrightarrow\mathscr S_R\cap\mathscr S_F^0
 \qquad\text{with}\qquad \sigma(1)=1,\quad \sigma(f)=W_f
\]
for every prescribed $f$. The section product and the induced
mutations act on these representatives. For any other such section $\sigma'$,
the map between the two images is $\sigma'\pi$.
\end{corollary}

\begin{proof}
We start with the section of Theorem~\ref{atlas:thm:main}
obtained by ordered Laurent-polynomial extraction. On the chosen basis we
replace its values at the prescribed elements by $W_f$, retain all other values,
and extend $R$-linearly. The resulting section fixes the unit field
and satisfies $\pi\sigma=\mathrm{id}$.

Both the prescribed and the retained representatives have
remaining arguments in $xv^{\mathbb Z}$ and coefficients invariant
under dilation of $x$. Thus Proposition~\ref{atlas:prop:congruence}
applies to the regularized product of
Definition~\ref{atlas:def:regularized-product} even when the fields
contain logarithmic weight derivatives. For $U=\sigma(f)$ and
$V=\sigma(g)$ we obtain
\[
 U\star_\sigma V=\sigma\pi\mu(U,V)=\sigma(f\star g).
\]
The localization and exchange constructions of
Section~\ref{atlas:sec:atlas} therefore give the same quantum mutations. Since $\sigma'\pi$ sends $\sigma(f)$ to $\sigma'(f)$,
it identifies the section products $\star_\sigma$ and $\star_{\sigma'}$
and their induced mutations.
\end{proof}

\Needspace{20\baselineskip}
The table compares the four operations on fields used in the
construction. The symbol $\star$ denotes multiplication in the
discrete algebra. The references and evaluations for $\mu$ are
as in Definition~\ref{atlas:def:regularized-product}.
\begin{center}
\begingroup\small
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.29\textwidth}
 >{\raggedright\arraybackslash}p{0.65\textwidth}@{}}
\toprule
Operation & Information retained or selected\\
\midrule
Usual operator composition $U(z)V(w)$ & Retains the complete contractions, exact spectral arguments, and prescribed radial order.\\
Modified Wick product $U\diamond V$ & At independent arguments,
removes the contraction of the two complement components.
It preserves the common screening equations and is associative
before evaluation.\\ 
Regularized product $\mu(U,V)$ & For $U,V\in\mathscr S_F^0$ with
independent scales and an allowed evaluation, the modified Wick
product, change of symbols and ordered Laurent-polynomial extraction
give a screened representative of $\pi(U)\star\pi(V)$. \\
Section product $U\star_{\boldsymbol b}V$ & For inputs in the image of
$\sigma_{\boldsymbol b}$, applies $\sigma_{\boldsymbol b}\pi$ to the regularized product and selects the representative of $\pi(U)\star\pi(V)$.\\
\bottomrule
\end{tabular}
\endgroup
\end{center}
The section product realizes multiplication in $\mathcal K_v$.
To identify a prescribed Laurent coefficient of the operator
product in the first row, we must compare the full normal symbols.
Section~\ref{sec:operator-transport} explains how to make this comparison.

\Needspace{9\baselineskip}
\section{Reconstructing and comparing Laurent coefficients of current products}\label{sec:operator-transport}\label{sec:rational}\label{app:marked-operator}

Two current representatives of the same element of $\mathcal K_{v,F}$ can
differ in their spectral arguments and logarithmic derivatives. These
differences can affect the Laurent coefficients of their operator
products. In this section we ask when finitely many derivatives of a
normalized product at one regular spectral point determine a prescribed
Laurent coefficient at another point.

The coefficient depends on the local coordinate, the normalization and
the order of expansion. We first explain how to combine poles that
coalesce at a classical parameter divisor and how an insertion or a change
of normalization affects the coefficient. We then insert root fields at
independent arguments. The resulting scalar functions distinguish normal
symbols on a prescribed list of monomials and derivatives. After clearing
denominators, we recover these functions by polynomial interpolation.
This also gives a finite test for comparing two independently prescribed
products.

For the initial products we use Proposition~\ref{p:wick}.
Their Laurent coefficients may contain weight derivatives as well as
root derivatives. When such coefficients enter a new product, the
rational reconstruction below requires rational relative contractions
and a pole bound uniform in the weighted degrees of the input and
output vectors.

\subsection{Coalescing poles and rational identities}

In this subsection we expand in the deformation parameter before
extracting a Laurent coefficient in the spectral variable. Poles
that approach the same argument then contribute together. We
express this contribution as a sum of residues and use the
injectivity of Laurent expansion to recover a rational identity
from an identity to all formal orders.

As in Lemma~\ref{mq:projection}, $\mathcal O$ is the local ring at the
generic point of $t=1$ or $q=1$, $R$ is its completion, and $\varpi$
is a uniformizer. Here $K=\Fr\mathcal O=\C(q,t)$. We allow independent
spectral parameters as coefficients, extending the valuation to the
rational function field in these parameters. In a rational coordinate
$u$ vanishing at the prescribed spectral point, several distinct poles
can reduce to $u=0$ modulo $\varpi$.

\begin{example}
\label{laurent:colliding-example}
In the local coordinate $u$, the rational function
\[
 f(u,\varpi)=\frac1{u-\varpi}-\frac1u=\sum_{j\ge1}\varpi^j u^{-j-1}
\]
has vanishing $u^{-1}$ coefficient after expansion in $\varpi$. Taking
the residue at $u=0$ before expanding in $\varpi$ gives $-1$. The second
pole, at $u=\varpi$, also tends to $u=0$ and contributes $+1$. Expanding
in the deformation parameter first therefore combines the contributions
of both poles.
\end{example}

To extract the coefficient of $u^m$, we count the poles of
$f(u)\,du/u^{m+1}$. The factor $u^{-m-1}$ can itself introduce
a pole at the origin.

\begin{lemma}[Laurent coefficients at coalescing poles]\label{l:packing}
We assume that all finite poles of $f(u)\in K(u)$ lie in $K$.
For $m\in\Z$ we write $\omega_m=f(u)\,du/u^{m+1}$.
Expanding $f$ first in $\varpi$ and then taking $[u^m]$ at zero
gives the $\varpi$-expansion of
\begin{equation}\label{e:packing}
       \sum_{a\,\mapsto\,0}\Res_{u=a}\omega_m .
\end{equation}
The sum runs over the poles of $\omega_m$ that reduce to zero,
including $u=0$ whenever it is a pole of $\omega_m$. The same
formula applies to the coefficients of normally ordered oscillator
monomials in a normalized product.
\end{lemma}
\begin{proof}
We decompose $f(u)/u^{m+1}$ into partial fractions over $K$.
When $a$ has positive valuation, expanding $(u-a)^{-j}$ in $a/u$
gives $u^{-1}$ coefficient $1$ for $j=1$ and zero for $j>1$.
This also holds for $a=0$. If $a$ is a unit or has negative
valuation, the expansion in $u/a$ gives only nonnegative powers
of $u$. The polynomial part has zero residue. At a pole reducing
to zero only finitely many terms contribute at each parameter order,
since the partial fraction coefficients can lower the valuation by
only a fixed amount. This gives
the sum in \eqref{e:packing}.
\end{proof}

For a spectral argument $s$ prescribed to equal $b\ne0$, we use
$u=s/b-1$. A nonzero pole arising from a spectral binomial in
Proposition~\ref{p:wick} has the form $s=\lambda a$, where $\lambda$
is a monomial in $q,t$ and $a$ is another argument or a previously
prescribed value. Its location in $u$ is $\lambda a/b-1$.
This is the quantity whose valuation determines whether the pole
enters \eqref{e:packing}. For several arguments we apply
Lemma~\ref{l:packing} in the prescribed order, keeping the remaining
arguments independent and retaining the derivatives produced at each step.

When the choice of regularization is free, this procedure supplies
rational representatives. The choice matters even for a constant
term. For example, \(1/u\) has zero constant term in \(u\), but
in the coordinate \(w=\log(1+u)\) its expansion begins with
\(1/w-1/2\). A current prescribed by a regular evaluation or a
residue in a fixed coordinate retains that prescription.

The passage from formal expansions back to rational identities
uses the injective field maps
\[
 K(z_1,\ldots,z_s)\hookrightarrow
 \C(q,z_1,\ldots,z_s)((t-1)),\qquad
 K(z_1,\ldots,z_s)\hookrightarrow
 \C(t,z_1,\ldots,z_s)((q-1)).
\]
An identity to all formal orders in the deformation
parameter therefore gives a rational identity among the prescribed
operations on independent spectral arguments. This applies to
regular evaluations and polar coefficients obtained by rational
operations. Without a degree bound, agreement to finite order in
the deformation parameter gives only a truncated identity.
In Section~\ref{marked:sec:transport} we will use Taylor coefficients
in a spectral variable. There a degree bound after clearing
denominators will make finitely many coefficients sufficient.

\subsection{Insertions at independent arguments and changes of normalization}
\label{sec:normal-transport}

In this subsection we compare Laurent coefficients after
inserting a field at an independent argument or changing the
highest-term normalization or local coordinate. We first show that
insertion preserves cancellations in the complete principal part.
A Taylor expansion then computes the transformed coefficients,
including the contributions of existing poles to the new finite
part.

\begin{lemma}[Pole orders with insertions at independent arguments]
\label{ex:context-regular}
The equation $u=0$ defines a spectral divisor of a consecutive
block of fields. We assume that the block has pole order at most
$m$ there after normalization by the contractions of its reference
monomials and collection of all terms of its normal symbol.
At the generic point of the divisor the same bound holds when
we multiply the block on either side by any finite product of
fields at independent arguments and include all the corresponding
reference contractions. This includes the case $m=0$ in which
the pole has canceled between different exponential terms or
between polynomials in logarithmic derivatives.
\end{lemma}

\begin{proof}
By linearity it suffices first to insert one normally ordered
exponential $V$. We work coefficientwise in the radial expansion
in its independent scale. For a monomial inside the block, the
moving oscillator exponent has a regular expansion
$L(u)=L_0+\sum_{a\ge1}u^aL_a$. The corresponding exponential has
the Taylor expansion
\[
 e^{L_0}\exp\!\left(\sum_{a\ge1}u^a L_a\right).
\]
Contraction with \(V\) multiplies this expression by the
contraction of \(L_0\) with the exponent of \(V\) and translates
each derivative variable \(L_a\) by its pairing with that exponent
in the prescribed order. This acts linearly on the expanded normal
symbols. In particular, contributions to the same exponential use
the same contraction and the same translation of each derivative
variable. Cancellations in the complete symbol therefore persist.
Auxiliary argument derivatives give the same conclusion for
derivative polynomials in either factor.

If the block has Laurent expansion $\sum_n u^n F_n$, insertion
before scalar normalization acts separately on each \(F_n\). The
remaining factor is the reciprocal of the scalar contraction
between the moving reference monomials and the inserted reference
monomial. The independent
insertion scale makes it regular in \(u\) in this radial expansion.
Multiplication by its Taylor series preserves the vanishing of all
coefficients below $-m$. For inputs with root derivatives the
relative contractions are rational by \eqref{quant:relprod} and
Proposition~\ref{p:wick}. More generally, whenever the normalized
product with the insertion is rational, the bound in the radial
expansion holds for its rational germ at generic independent scales.
We sum over the finitely many normal terms of the inserted field
and iterate for further fields.
\end{proof}

The pole bound controls how many derivatives an insertion can
contribute to a given coefficient. We write $\mathcal I(u)$ for
the linear operation on normal symbols that performs the Wick
insertion and includes the scalar factors for the change of
reference normalization. Its additional arguments remain independent.
By Lemma~\ref{ex:context-regular} we can apply it after collecting
the terms of the Laurent expansion. We call the operation
\emph{analytic} in $u$ if it has an expansion
$\mathcal I(u)=\sum_{j\ge0}\mathcal I_j u^j$ at zero.

\begin{lemma}[Laurent coefficients under insertion and changes of coordinate and normalization]
\label{ex:normal-cov}
\textup{\textbf{Principal and finite parts.}}
In a local coordinate $u$ the normalized product has expansion
\[
 W(u)=\sum_{s=1}^m P_s u^{-s}+P_0+O(u).
\]
For a change of coordinate $u=\widetilde u\,a(\widetilde u)$
with $a(0)\ne0$ and an analytic operation $\mathcal I(\widetilde u)$
in the new coordinate, we have, for $0\le r\le m$,
\begin{equation}\label{marked:eq:change}
 [\widetilde u^{-r}]\,\mathcal I(\widetilde u)
 W\bigl(\widetilde u\,a(\widetilde u)\bigr)
 =\sum_{s=r}^m [\widetilde u^{s-r}]
       a(\widetilde u)^{-s}\mathcal I(\widetilde u)P_s .
\end{equation}
For $r=0$ the summand with $s=0$ is $\mathcal I(0)P_0$.
The other contributions to the new finite part come from the
principal part. These transformations compose under successive
analytic substitutions, insertions and changes of normalization.

\smallskip
\noindent\textup{\textbf{Simple poles.}}
For an ordered pair $L(s)V(w)$ we denote the inverse contraction
of its reference monomials by $f_{LV}(w/s)$. We assume that
$f_{AB}(y/z)A(z)B(y)$ has a simple pole at $y=\alpha z$ with
coefficient $C(bz)$ of $u^{-1}$ in the chosen local coordinate $u$.
After appending $V(w)$ on the right at an independent argument
and normalizing by the contractions of the three input reference
monomials, the coefficient in the same coordinate is
\[
 \Theta_{AB,C;V}\,f_{CV}(w/(bz))\,C(bz)V(w),\qquad
 \Theta_{AB,C;V}=
 \frac{f_{AV}(w/z)f_{BV}(w/(\alpha z))}{f_{CV}(w/(bz))}.
\]
For successive simple poles we arrange the operations in a rooted
tree $T$ with the original inputs at its leaves. Each internal vertex
$e$ contributes the factor $\Theta_{e;V}$ for its two inputs and
one output. If each intermediate field retains its argument and
reference normalization at the next vertex, the total factor is
\[
 \prod_{e\ {\rm internal\ in}\ T}\Theta_{e;V}
   =\frac{\prod_{L\ {\rm input}}f_{LV}}
           {f_{\text{final output},V}} .
\]
\end{lemma}
\begin{proof}
Substituting $u=\widetilde u\,a(\widetilde u)$ in $P_su^{-s}$
and applying $\mathcal I(\widetilde u)$ gives the $s$th summand
in \eqref{marked:eq:change} after coefficient extraction.
The terms in $O(u)$ contribute only positive powers.
In the original coordinate this gives
\[
 [u^{-r}]\,\mathcal I(u)W(u)
 =\sum_{s=r}^m\frac{\mathcal I^{(s-r)}(0)P_s}{(s-r)!},
 \qquad 0\le r\le m .
\]
The derivatives act on the complete operation, including the
contractions with every moving factor. Successive substitutions
and analytic operations act on the same Laurent germ, so the
transformations compose in their prescribed order.

For the three inputs the normalizing factor is
$f_{AB}(y/z)f_{AV}(w/z)f_{BV}(w/y)$. The last two factors
are regular at $y=\alpha z$ because $w$ is independent.
Only their values there enter the coefficient of $u^{-1}$.
Factoring out $f_{CV}(w/(bz))$ gives $\Theta_{AB,C;V}$.
Contractions internal to an added product occur in both
normalizations and cancel.

In the tree formula, each intermediate reference contraction
occurs once in a numerator and once in a denominator with identical
arguments. Canceling these factors proves the identity for a fixed
tree. Comparing two different orders of extraction still requires
their defining relations or regularity on the common specified
divisors.
\end{proof}

\subsection{Scalar tests that recover full normal symbols}
\label{marked:sec:probes}

In this subsection we determine a normal symbol from scalar
coefficients of products with auxiliary root fields. We prescribe a
finite list of possible weight monomials and logarithmic derivatives,
including their arguments. The tests determine which monomials occur
and recover the polynomial in the derivative variables multiplying
each one.

We distinguish two lists of arguments. The input scales
$\boldsymbol Z_{\rm ext}$ belong to fields already present in the
product, including any root fields among the inputs. The auxiliary
roots used for testing have their own independent arguments
$\boldsymbol Z_{\rm test}$.

From here on the coefficient field $K$ contains $\C(q,t)$ and the
fixed input data, including the fixed scales, the coefficients of
the local coordinates, the regular points and the parameters of the
prescribed restrictions. We work over $K(x)$ for one varying argument
and over $K(\boldsymbol x)$ for several independent arguments.
When a monomial variation introduces algebraic poles, we may first
adjoin the finitely many pole locations required for the residue
operations on the original product. The test arguments are algebraically
independent over the resulting field, including the varying input
variables. If a restriction identifies input arguments, we collect
coincident factors before testing the resulting symbol.

\subsubsection{Root insertions}

In this subsubsection we compute the scalar tests using the
rational root--weight contraction. Its zeros and poles move
with the independent test scale and distinguish exact input
arguments. Its logarithmic derivatives distinguish the
derivative factors of a normal symbol.

We use the root field $R_i(Z)$ of Section~\ref{qsc:free-bosons},
normalized to have vacuum value one. In the product $R_i(Z)Y_j(a)$
the contraction is one for $j\ne i$. For $j=i$ it is
\begin{equation}\label{marked:eq:k}
 k_i(a/Z)=
 \frac{(1-q_i t^{-1}a/Z)(1-q_i^{-1}t a/Z)}
 {(1-q_i t a/Z)(1-q_i^{-1}t^{-1}a/Z)}.
\end{equation}
This is the positive-root contraction of \cite[Section~3]{FR}.
Indeed $k_i(a/Z)=J_i(a/Z)^{-1}$ by \eqref{qsc:J}, since the
inverse root gives $J_i$ and $J_i(x)=J_i(x^{-1})$ as rational
functions.

We absorb the vacuum factors $b_j$ of $Y_j=b_j B_j$ into
the scalar coefficients. A finite neutral normal symbol over $K$
then has the form
\[
 U=\sum_m\nn{mP_m(\boldsymbol\xi)},\qquad
 P_m\in K[\boldsymbol\xi],\qquad
 \xi_{j,a,d}=D_a^d\log Y_j(a),\quad D_a=a\partial_a,
 \quad a\in K^\times,\ d\ge1.
\]
Here $m$ denotes both a monomial in the $B_i(a)$ and its exponent
array $(m_{i,a})$. The list $\boldsymbol\xi$ is finite.
Logarithmic root derivatives are linear combinations of these
weight derivatives. The vacuum functional $\epsilon$ is given by
\[
   \epsilon\bigl(\nn{mP(\boldsymbol\xi)}\bigr)=P(0)
\]
and extended by linearity. For a list of colors $i_s$, with
repetitions allowed, and independent arguments $\boldsymbol Z_{\rm test}$,
we define
\[
 \Phi_n(U;\boldsymbol Z_{\rm test})=
 \epsilon\left(\nn{\prod_sR_{i_s}(Z_{{\rm test},s})^n}\,U\right),
 \qquad n\ge0.
\]
The test roots are normally ordered together on the left. Their
mutual contractions are absent, and their contractions with every
factor of $U$ are retained. The integer $n$ counts copies of the
whole test list.

\smallskip
\noindent\textit{Example.}
For a single test argument $Z$ of color $i$ and
$U=\nn{B_i(a)(c_0+c_1\xi_{i,a,1})}$, the differentiated Wick
rule gives
\[
 \Phi_n(U;Z)=k_i(a/Z)^n
       \bigl(c_0+n c_1D_a\log k_i(a/Z)\bigr).
\]
Each copy of the root field contributes one factor $k_i(a/Z)$.
Differentiating the contraction with respect to the weight argument
gives the shift of $\xi_{i,a,1}$. After division by $k_i(a/Z)^n$,
the coefficient of $n$ detects the derivative term.

For a general symbol the corresponding factors and shifts are
\[
 f_i(Z;m)=\prod_a k_i(a/Z)^{m_{i,a}},\qquad
 h(i,Z)_{j,a,d}=\delta_{ij}D_a^d\log k_i(a/Z).
\]
Combining the contributions of all test roots gives
\begin{equation}\label{marked:eq:exppoly}
 \begin{aligned}
 \Phi_n(U;\boldsymbol Z_{\rm test})&=
 \sum_mF_m(\boldsymbol Z_{\rm test})^n
 P_m\bigl(nH(\boldsymbol Z_{\rm test})\bigr),\\
 F_m&=\prod_sf_{i_s}(Z_{{\rm test},s};m),\qquad
 H=\sum_sh(i_s,Z_{{\rm test},s}).
 \end{aligned}
\end{equation}
Thus each $\Phi_n$ is a rational function of the independent test
arguments. To recover the polynomials $P_m$ from this formula we
need to distinguish the bases $F_m$ and to show that substituting
$H$ for $\boldsymbol\xi$ detects every nonzero polynomial.

\subsubsection{Exact arguments and logarithmic derivatives}

In this subsubsection we separate the exponential monomials by
their contraction divisors and the derivative variables by the
leading polar terms of their logarithmic contractions. We work
over the coefficient field of the original product. The input
scales can satisfy relations as long as \(q,t\) remain generic.

For a rational vector depending on \(Z\), its span over \(K\)
means the span of its values at regular \(K\)-points. Since
\(K\) is infinite, a \(K\)-linear functional vanishes on this
span exactly when it vanishes on the vector as a rational
function of \(Z\).

\begin{lemma}[Separation of exponents and derivative variables]\label{marked:lem:separation}
Over a field $K$ containing $\C(q,t)$ we consider a finite set of
nonzero arguments in $K$.
\begin{enumerate}
\item \textup{\textbf{Exponents.}}
For two distinct exponent arrays $m,m'$ at these arguments there is
a color $i$ such that $f_i(Z;m)\ne f_i(Z;m')$ in $K(Z)$.
\item \textup{\textbf{Derivatives.}}
For any finite list of distinct logarithmic weight derivatives at
these arguments, the values of $h(i,Z)$ span the coordinate space
of the list over $K$ as $i$ varies and $Z$ ranges over regular
$K$-points. The values of $\partial_Z h(i,Z)$ span the same space.
\end{enumerate}
\end{lemma}

\begin{proof}
For a fixed color, we group the arguments into orbits under
multiplication by $q$ and $t$. The action is free since $q^rt^s=1$
in $K$ forces $r=s=0$. On each orbit we choose a representative
$a_*$ and represent $q^rt^sa_*$ by the Laurent monomial $X^rY^s$.
The two zeros and the two poles of $k_i(a_*/Z)$ in
\eqref{marked:eq:k} then give the four terms of
\[
 (X^{d_i}-X^{-d_i})(Y^{-1}-Y)
 \quad\hbox{in }K[X^{\pm1},Y^{\pm1}].
\]
The divisor of the product $f_i(Z;m)$ on this orbit corresponds
to multiplication of the Laurent polynomial of the exponent array
by this nonzero factor. Since the Laurent polynomial ring is a
domain, a vanishing divisor forces the array to vanish on the
orbit. Applying this to the difference of two arrays proves~(1).

For~(2), a nonzero $K$-linear functional annihilating all the
$h(i,Z)$ would have a largest derivative order $d$ with nonzero
coefficient. At $Z=\alpha a$, in the local coordinate
$\zeta=1-\alpha a/Z$, the leading term of
$D_a^d\log(1-\alpha a/Z)$ is $-(d-1)!\zeta^{-d}$.
Its coefficient is independent of $a$ and $\alpha$.
For each color and orbit the order-$d$ polar coefficients of the
functional applied to $h(i,Z)$ therefore give the same product of
Laurent polynomials as in~(1), with the order-$d$ coefficient array
of the functional in place of $m$ and the common factor $-(d-1)!$.
Their vanishing forces this array to be zero, contrary to the choice
of $d$.

If a functional annihilates every \(\partial_Zh(i,Z)\), its
value on \(h(i,Z)\) is constant in \(Z\), since the characteristic
is zero. All logarithmic derivatives of positive order in \(h(i,Z)\)
vanish at $Z=\infty$. That constant is therefore zero, so the
functional annihilates every $h(i,Z)$ and must vanish.
\end{proof}

\Needspace{13\baselineskip}
\begin{theorem}[Finite reconstruction of a normal symbol]\label{marked:thm:probes}
We work over a field $K$ containing $\C(q,t)$ and use integers
$N\ge1$ and $J\ge0$. We prescribe a set $\mathcal S$ of at most $N$
distinct normally ordered weight monomials and a finite list
$\boldsymbol\xi$ of distinct logarithmic weight derivatives, with
all arguments specified in $K^\times$. We consider the space
\[
 \mathscr V_{\mathcal S,J}
   =\left\{\sum_{m\in\mathcal S}\nn{mP_m(\boldsymbol\xi)}
      \ \middle|\ P_m\in K[\boldsymbol\xi],\quad \deg P_m\le J\right\}.
\]
The degree is total polynomial degree in the derivative variables.
For each color $i$ occurring in $\mathcal S$ or $\boldsymbol\xi$,
$r_i$ denotes the number of derivative variables of color $i$.
We use at least $\max(1,r_i)$ test roots of that color. All their
arguments $\boldsymbol Z_{\rm test}$ are algebraically independent
over $K$.

The following $K$-linear map is injective.
\[
 \mathscr V_{\mathcal S,J}
   \longrightarrow K(\boldsymbol Z_{\rm test})^{N(J+1)},\qquad
 U\longmapsto
 \bigl(\Phi_n(U;\boldsymbol Z_{\rm test})\bigr)_{0\le n<N(J+1)} .
\]
Thus $N(J+1)$ rational functions determine all the polynomials
$P_m$. For a comparison of two symbols the list of test roots and
the bounds $N,J$ are chosen for the union of the two sets of
candidate monomials and of the two derivative lists.
\end{theorem}

Here $\xi_{i,a,3}$ has polynomial degree one and derivative order
three. The number $N(J+1)$ counts rational functions of the test
arguments and is a sufficient bound. For example, with a single
known monomial and $J>0$, the test $\Phi_1=F_mP_m(H)$ alone
suffices, since $F_m\ne0$ and the map $H$ is dominant, as shown
below. A separate degree bound determines how many Taylor
coefficients suffice to recover the tests from a regular germ.

The prescribed support matters even when $J=0$. On the span of a
single $B_i(a)$, the test $\Phi_0$ recovers its scalar coefficient.
To distinguish $B_i(a)$ from $B_i(a')$ for $a'\ne a$, we use both
candidate monomials. Now $N=2$ and $\Phi_1$ distinguishes the two
contractions by Lemma~\ref{marked:lem:separation}.

\begin{proof}
By linearity it suffices to show that a symbol whose indicated tests
all vanish is zero. We first separate the bases $F_m$ in
\eqref{marked:eq:exppoly}. We then prove injectivity of substitution
by $H$ and use the dependence on $n$ to bound the number of tests.

For distinct arrays $m,m'$, equality $F_m=F_{m'}$ would
make every single-variable ratio
\(f_i(Z;m)/f_i(Z;m')\) constant, because the test variables
are algebraically independent over \(K\). Every such constant
is one by evaluation at infinity, contrary to
Lemma~\ref{marked:lem:separation}.

For each color, the corresponding Jacobian columns of
\(\boldsymbol Z_{\rm test}\mapsto H(\boldsymbol Z_{\rm test})\)
are \(\partial_Zh(i,Z)\). The spanning assertion of the lemma
allows us to choose as many regular values of \(Z\) as there
are derivative coordinates of that color so that the resulting
columns are independent. The corresponding minor is therefore
a nonzero rational function of the independent test arguments.
Different colors occupy disjoint blocks, so the full Jacobian
has maximal rank. In characteristic zero this makes the map to
the space of derivative coordinates dominant. Thus a polynomial
$P$ over $K$ for which $P(H)=0$ must vanish identically.

Over \(K(\boldsymbol Z_{\rm test})\), the right-hand side of
\eqref{marked:eq:exppoly} is an exponential polynomial in \(n\),
with distinct nonzero bases \(F_m\) and polynomial degrees at
most \(J\). If \(\mathsf E\) advances \(n\) by one, then
\(\mathsf E-F_m\) acts on \(F_m^n\) times a polynomial by a
forward difference of the polynomial and a factor \(F_m\).
Consequently \(\prod_m(\mathsf E-F_m)^{J+1}\) gives a monic
recurrence of order at most \(N(J+1)\). Vanishing throughout
the stated range forces vanishing for all \(n\ge0\).

To isolate the term with base \(F_m\), we apply the operator
\(\prod_{m'\ne m}(\mathsf E-F_{m'})^{J+1}\). It annihilates
every other term and is invertible on the space of \(F_m^n\)
times polynomials of degree at most \(J\). Indeed, in the basis
\(F_m^n n^a\), \(0\le a\le J\), each factor \(\mathsf E-F_{m'}\)
has a triangular matrix with nonzero diagonal entries \(F_m-F_{m'}\).
Thus \(P_m(nH)=0\) for all \(n\), in particular \(P_m(H)=0\).
Dominance gives \(P_m=0\), proving injectivity.
For reconstruction, a finite confluent Vandermonde system gives
the polynomials in \(n\). The injective substitution by \(H\)
then recovers the coefficients of the derivative polynomials.
\end{proof}

Extension of scalars preserves the given test map. A restriction of
input arguments can instead reduce the support. For instance,
$B_i(a)-B_i(a')$ vanishes upon restriction to $a'=a$.
We then need tests for the resulting symbol.

\begin{lemma}[Scalar extension and restriction of the input arguments]
\label{marked:lem:physical-base}
For a field extension $K\subset L$, the map of
Theorem~\ref{marked:thm:probes} on $\mathscr V_{\mathcal S,J}$
remains injective after extension to $L$ when the test arguments
are algebraically independent over $L$.

For a restriction defined on the coefficients and sending the
arguments to nonzero elements of a field $L$ containing $\C(q,t)$,
we combine equal monomials and identify repeated derivative
variables. The test map on the resulting symbol space over $L$
is injective with the bounds and test list for that space.
\end{lemma}

\begin{proof}
The space $\mathscr V_{\mathcal S,J}$ is finite-dimensional over
$K$. Tensoring its injective test map with $L$ preserves injectivity
since a field extension is flat. Moreover
\[
 L\otimes_KK(\boldsymbol Z_{\rm test})
 \longrightarrow L(\boldsymbol Z_{\rm test})
\]
is injective since its domain is the localization of
\(L[\boldsymbol Z_{\rm test}]\) at the nonzero polynomials in
\(K[\boldsymbol Z_{\rm test}]\), all of which remain nonzero.
The composite is exactly the extended test map.

A restriction is a homomorphism on the coefficient ring where the
expression is defined. It need not extend to the entire function
field. Applying Theorem~\ref{marked:thm:probes} directly over $L$
after collection proves injectivity of the new test map without
specializing the original Vandermonde matrix.
\end{proof}

\subsubsection{Tests in the two branch normalizations}

In this subsubsection we adapt the tests to the normal symbols
obtained by the change $\SymbolChange$ in Section~\ref{atlas:sec:gauge}.
We hold the spectral indices fixed and vary the remaining arguments.

For a weight of color $i$ at index $k$ with remaining argument $a$
and a positive test root of the same color at index $l$ with remaining
argument $Z$, we use the reciprocal of \eqref{atlas:eq:J0},
\[
 \kappa_{i;l,k}(Z,a)=J_i^0(l-k,Z/a)^{-1},\qquad
 \kappa_{i;k+\ell_i,k}(Z,a)=\frac{1-u_i^{-1}Z/a}{1-u_i Z/a}.
\]
Here $(\ell_i,u_i)=(d_i,t^{-1})$ on the $t=1$ branch and
$(\ell_i,u_i)=(1,q_i)$ on the $q=1$ branch. Different colors
give the factor one. In \eqref{marked:eq:exppoly} we use these
factors in $F_m$ and $D_a^d\log\kappa_{i;l,k}(Z,a)$ in the shifts
of the derivative variables. The coefficients of the changed
symbol already include $C_0$ and its derivatives and the factor
$G$ of \eqref{atlas:eq:gauges}. We use the leading contractions
alone for the test. If the mixed factor from $G$ is also retained,
each test root contributes a known power of $v$ to the product
defining $F_m$, independent of the remaining arguments.

\begin{lemma}[Root tests after the change of normal symbols]\label{marked:lem:active}
For each pair $(i,k)$ of color and index occurring in the
candidate weight monomials or the derivative list, $r_{i,k}$ denotes
the number of distinct derivative variables there. We use
$\max(1,r_{i,k})$ test roots of color $i$ at index $k+\ell_i$,
with all remaining test arguments algebraically independent over
the input field. On either branch the resulting tests separate
the exponent arrays with their remaining arguments and recover all
derivative polynomials for $0\le n<N(J+1)$, with $N,J$ as in
Theorem~\ref{marked:thm:probes}.
\end{lemma}

\begin{proof}
For a color at which two exponent arrays differ, we choose the
largest index $k$ of difference. A root at $k+\ell_i$ has
contraction one with every weight at a smaller index, and the
contributions from larger indices cancel in the ratio. At $k$ the divisor
is the difference of two translates on the remaining spectral arguments,
by \(u_i\) and \(u_i^{-1}\). A finite array annihilated by this
difference of translations would be
invariant under translation by \(u_i^2\), which has infinite order
at generic \(u_i\). Hence a nonzero difference array gives a
nonconstant contraction ratio. The other test variables are
independent, so their factors cannot cancel this dependence.
This separates the exponent arrays in the chosen common scalar
normalization.

For derivatives we order the variables by the weight index $k$ and
group the test roots at $k+\ell_i$ with that index. The Jacobian
is block triangular since each such column vanishes at all smaller
indices. Within each diagonal block the two shifts separate the
terms of largest derivative order, as in
Lemma~\ref{marked:lem:separation}. The stated number of tests
therefore gives full rank in every diagonal block. Positive-order
logarithmic derivatives vanish at zero and infinity. Thus the
dominance argument and the exponential-polynomial argument in the
proof of Theorem~\ref{marked:thm:probes} apply.
\end{proof}

The opposite endpoints give another choice of tests.
For each $(i,k)$ we can place the same number of roots at
$k-\ell_i$ and use the smallest index of disagreement in
color $i$. The factor at every larger index is one by
\eqref{atlas:eq:J0}, and the contributions from smaller indices
cancel in the ratio. At $k$ the two test factors satisfy
\[
 \kappa_{i;k-\ell_i,k}(Z,a)
    =\rho_i^{-1}\kappa_{i;k+\ell_i,k}(Z,a)^{-1}.
\]
Thus the zero and pole exchange places, and the same two shifts
separate the arrays. Reversing the block order gives the same
triangular argument for the derivatives.

Both reconstructions use generic parameters. At $v=1$
the shifts by $u_i$ and $u_i^{-1}$ coincide and the preceding
argument no longer separates the arrays. We therefore combine
the terms of each reconstructed coefficient before specializing.
Equality at generic parameters gives equality of the Laurent
expansions at the chosen classical divisor and, for integral
coefficients, equality after reduction.

\subsection{Recovery from a prescribed regular germ}
\label{marked:sec:transport}

In this subsection we recover the scalar tests of a product from
its derivatives at a regular point. We then compute prescribed
coefficients of the original product, including at coincident
arguments. We must account for any additional poles introduced
by the test roots.

\subsubsection{One-parameter variations of the input arguments}
\label{marked:sec:one-parameter}

In this subsubsection several arguments vary with a single parameter
$x$. We explain why local and global extraction require different
treatment after testing and obtain a common Taylor bound for both.

In a \emph{monomial variation} the arguments of a finite normalized
product $W(x)$ have the form $a_s x^{h_s}$, with $a_s\in K^\times$
and $h_s\in\Z$. We assume that the scalar Wick coefficients are
rational, with a common finite pole bound, and that $b\in K^\times$
is a regular point. The product may include logarithmic derivatives,
prescribed rational prefactors and the results of earlier coefficient
operations in other variables.

A \emph{coefficient procedure} $\Lambda$ is a finite ordered
composition of regular restrictions, argument derivatives, local
Laurent coefficient extractions and Laurent-polynomial extractions.
We differentiate the entire normalized expression while the arguments
to be differentiated are still free. Along a given variation this
includes differentiation in $x$. If a derivative in an independent
argument is needed before restriction to the variation, we form
that derivative before defining $W(x)$.
The field $K$ contains the fixed data of these operations, which may
depend on other input scales. At each finite nonzero target we
specify a local coordinate. At an intersection of divisors we
also specify the order of expansion or a transverse direction.

For a local coordinate $u$ vanishing at the target point, a pole
bound $m$ gives $W(u)=u^{-m}A(u)$ with $A$ regular. Thus
\[
 [u^j]W(u)=\frac{A^{(m+j)}(0)}{(m+j)!}\quad(m+j\ge0),
 \qquad [u^j]W(u)=0\quad(j<-m).
\]
The order $m+j$ concerns the Taylor expansion of $u^mW(u)$ at
the target point. In particular, order $m$ suffices for the
principal and finite parts. To list the possible monomials and
derivative variables before cancellation, we may use a common pole
bound for the individual summands. These bounds are independent
of the input and output degrees. The Taylor order at the regular
point $x=b$ needed to reconstruct the rational tests will be
determined separately in Proposition~\ref{marked:prop:interp}.

At a pole of the original product, the additional contractions
with the test roots are regular. This allows us to move a test
inside a local Laurent coefficient.

\begin{lemma}[Independent tests and Laurent coefficients of the original product]
\label{marked:lem:physical-coefficients}
We assume that the finite Wick expression \(W(u)\) over \(K((u))\) has a
uniform finite pole bound and weight arguments
\(a_e(u)\in K[[u]]^\times\). Its finite logarithmic derivative
factors are expanded at these arguments. Test scales are
algebraically independent over \(K\). Then, for every integer
\(j\) and every fixed test \(\Phi_n\),
\[
 \Phi_n([u^j]W;\boldsymbol Z_{\rm test})
 =[u^j]\Phi_n(W;\boldsymbol Z_{\rm test}).
\]
The same identity holds for regular evaluations, argument
derivatives, prescribed scalar multipliers, invertible changes of
local coordinate and their finite ordered compositions, provided
the pole bound and unit hypotheses hold at each step. The test
arguments remain independent and fixed. An argument derivative on
the right acts on the entire tested expression, including the
contractions with the test roots. The result holds in either
branch normalization with the indices held fixed during each
Taylor expansion.
\end{lemma}

\begin{proof}
For \(a_0=a_e(0)\), every factor
\(1-\lambda a_0/Z_{{\rm test},s}\) is nonzero in
\(K(\boldsymbol Z_{\rm test})\). Thus all root--weight cross
contractions are units in
$K(\boldsymbol Z_{\rm test})[[u]]$ and their logarithmic
argument derivatives are regular there.

The formal logarithm \(\ell_e(u)\in uK[[u]]\) satisfies
\(a_e(u)=a_0\exp\ell_e(u)\). The formal Taylor identities are
\[
 Y_i(a_e(u))=
 \nn{Y_i(a_0)\exp\left(
 \sum_{d\ge1}\frac{\ell_e(u)^d}{d!}\xi_{i,a_0,d}
 \right)},\qquad
 \xi_{i,a_e(u),r}=
 \sum_{d\ge0}\frac{\ell_e(u)^d}{d!}\xi_{i,a_0,r+d}.
\]
After factoring out the weight at $a_0$ in the first identity,
each coefficient is a polynomial in finitely many derivative variables.
In testing a weight of color \(i\), only roots with \(i_s=i\)
contribute, so the sum over \(s\) below runs over these roots.
Applying \eqref{marked:eq:exppoly} coefficientwise to the first
identity replaces the derivative exponential by
\[
 \exp\left(n\sum_s\sum_{d\ge1}
 \frac{\ell_e(u)^d}{d!}
 D_{a_0}^d\log k_i(a_0/Z_{{\rm test},s})\right).
\]
Together with the contraction at \(a_0\), this equals the
contraction at \(a_e(u)\), by the scalar Taylor identity for the
unit \(k_i(a_e(u)/Z_{{\rm test},s})\). The second identity gives
the corresponding differentiated contractions. Products, integer
powers, and finite sums give the asserted equality for every
finite symbol. Coincident values \(a_e(0)\) give the same jet
variables, so collecting them commutes with this calculation.

We multiply by the scalar Laurent coefficients and use a
common power \(u^N\) to remove the pole at \(u=0\) in every
term. This extends the equality to the stated meromorphic
expression. At each coefficient, all sums in
this extension are finite. Each test \(\Phi_n\) thus extends to a
coefficientwise continuous map in the $u$-adic topology.
Differentiation and invertible substitutions preserve the Taylor
identities. Induction gives the assertion for ordered compositions.
At a restriction of the input arguments,
Lemma~\ref{marked:lem:physical-base} applies over the target
coefficient field. For the branch tests, the leading root factors
in Lemma~\ref{marked:lem:active} are also units at independent test
arguments. The same Taylor calculation applies to these factors
and the prescribed scalar normalizations.
\end{proof}

For the Laurent-polynomial extraction of
Definition~\ref{def:laurent-extraction} we must also specify
which poles enter the residue formula. Contraction with a test root
can introduce poles in $x$. The operator whose coefficient we seek
was formed before inserting the test roots, so we use its pole set
in the scalar calculation.

\begin{lemma}[Global extraction using the original pole set]
\label{marked:lem:physical-extraction}
We evaluate at $c\in K^\times$. The finite-energy matrix coefficients
of $W(x)$ are rational with a common pole bound. The finite set
$S\subset K^\times$ contains all their finite nonzero poles before
testing and may include locations where poles cancel. At each point
of $S\cup\{c\}$ the moving weight arguments are units in the local
coordinate, as is automatic for a monomial variation. The test
arguments are algebraically independent over $K(x)$.

For a rational scalar function $f$ we write
\begin{equation}\label{marked:eq:physical-extraction}
 \mathscr L^{S}_c f=
 \sum_{a\in S\cup\{c\}}\Res_{x=a}\frac{f(x)}{x-c}\,dx,
\end{equation}
counting $c$ once whether or not it belongs to $S$. Then
\[
 \Phi_n((L_xW)(c);\boldsymbol Z_{\rm test})
 =\mathscr L^{S}_c\Phi_n(W;\boldsymbol Z_{\rm test}).
\]
The same assertion holds for successive Laurent-polynomial
extractions satisfying these hypotheses, with the pole set
of the untested input to each step.
\end{lemma}

\begin{proof}
We apply \eqref{e:allpoles} to each matrix coefficient before
testing. As in the proof of Lemma~\ref{atlas:lem:local-extraction},
the common bound makes each residue a finite Taylor calculation.
This argument also applies to a symbol with weight derivatives
from earlier extractions. Indeed, at each of the finitely many
points the Taylor identities in
Lemma~\ref{marked:lem:physical-coefficients} give finite normal
symbols at the required orders.

Since the test contractions are regular at all points of
$S\cup\{c\}$, Lemma~\ref{marked:lem:physical-coefficients}
moves the test inside each residue. A canceled pole $a\ne c$
contributes zero. At $c$ we take one residue of the full
differential, even if $W$ has a pole there. This proves the formula
and allows us to repeat the argument at the next step.
\end{proof}

\Needspace{10\baselineskip}
\smallskip
\noindent\textit{Example.}
The weight field $W(x)=B_i(x)$ has Laurent-polynomial matrix
coefficients, so $S=\varnothing$ suffices and $L_xW=W$.
One test root of color $i$ gives $\Phi_1(W(x);Z)=k_i(x/Z)$.
Consequently
\[
 \Phi_1\bigl((L_xW)(c);Z\bigr)
   =\mathscr L_c^{\varnothing} k_i(x/Z)=k_i(c/Z).
\]
Applying $L_x$ directly to $k_i(x/Z)$ would give $1$, since
\eqref{marked:eq:k} is regular at zero and tends to one at
infinity. The extra poles came from the test root. When a field
belongs to the original product, any poles from its contractions
enter the pole set of that product.

For a procedure $\Lambda$ on the original product we denote the
corresponding operation on scalar tests by $\Lambda_{\rm scal}$.
We perform the local operations in the same order by
Lemma~\ref{marked:lem:physical-coefficients}. At each global
extraction we use $\mathscr L_c^S$ with the pole set specified
in Lemma~\ref{marked:lem:physical-extraction}.
It remains to recover the rational functions to which we apply
these operations.

\Needspace{9\baselineskip}
\begin{proposition}[Reconstruction from Taylor data at a regular point]
\label{marked:prop:interp}
The normalized rational product $W(x)$ has arguments $a_sx^{h_s}$,
a uniform finite pole bound and a regular point $b\in K^\times$.
For a fixed finite list of coefficient procedures $\Lambda$ along
this variation, each global extraction uses the pole set of its
input before testing. The tests of Theorem~\ref{marked:thm:probes}
cover the combined candidate monomials and derivative lists of
all the outputs $\Lambda W$. Here $N$ bounds the size of the union
of the candidate supports, $J$ bounds the total polynomial degree in
the derivative variables, and $\boldsymbol Z_{\rm test}$ is
algebraically independent over $K(x)$.

For $0\le n<N(J+1)$ we write
$G_n(x)=\Phi_n(W(x);\boldsymbol Z_{\rm test})$.
There exist a common nonzero polynomial
$D\in K(\boldsymbol Z_{\rm test})[x]$ and an integer $M\ge0$ such that
\[
 D G_n\in K(\boldsymbol Z_{\rm test})[x]_{\le M}
 \qquad(0\le n<N(J+1)).
\]
We can choose $D,M$ before cancellation from the finite supports
and derivative bounds, the shifts and powers in the variation,
the possible contraction factors and the prescribed coefficient
orders. For rational prefactors we also include their possible
poles and the degrees of their numerators and denominators.

If $T_b^M$ denotes the Taylor polynomial through order $M$ at $b$,
then $G_n=D^{-1}T_b^M(DG_n)$. In particular, for each procedure
$\Lambda$ the tests of the derivatives of $W$ at $b$ determine
the tests of the output by
\begin{equation}\label{marked:eq:formula}
 \Phi_n(\Lambda W;\boldsymbol Z_{\rm test})
 =\Lambda_{\rm scal}\left[
 \frac{1}{D(x)}\sum_{k=0}^{M}\frac{(x-b)^k}{k!}
 \sum_{j=0}^{k}\binom{k}{j}D^{(k-j)}(b)
 \Phi_n(\partial_x^jW(b);\boldsymbol Z_{\rm test})
 \right].
\end{equation}
These tests recover the full normal symbol of each $\Lambda W$.
The point $b$, the local coordinates and the procedures may
depend on the external input scales $\boldsymbol Z_{\rm ext}$
and prescribed relations among the inputs.
\end{proposition}

\begin{proof}
A term of the finite Wick expression has a rational scalar
coefficient and a polynomial in finitely many logarithmic
derivatives. Substitution of \(a_sx^{h_s}\) gives rational
contractions with bounded numerator and denominator degrees.
The rational prefactors contribute their own numerator and
denominator degrees. The extra factors in \eqref{marked:eq:exppoly}
are powers and logarithmic derivatives of \eqref{marked:eq:k}
with $n$ in a fixed finite range. For example, after clearing
Laurent powers, we list the summands $P_a/Q_a$ of all these tests,
with $Q_a\ne0$. If $d_a^+$ and $d_a^-$ bound the respective
degrees of $P_a$ and $Q_a$, one choice is
\[
 D=\prod_a Q_a,\qquad
 M=\max_a\left(d_a^++\sum_{c\ne a}d_c^-\right).
\]
Indeed, the degree of $D P_a/Q_a$ is at most the corresponding
term in the maximum. For an empty list we take $D=1$ and $M=0$.
Earlier Laurent operations in other variables involve only finitely
many derivatives and substitutions by
Lemma~\ref{marked:lem:physical-coefficients}, and global extractions
are finite residue sums by Lemma~\ref{marked:lem:physical-extraction}.
The resulting bounds are independent of the input and output degrees.

At \(x=b\), both the original operator and all additional
test contractions are regular. By Lemma~\ref{marked:lem:physical-coefficients}
the derivatives of the scalar test are the corresponding tests of
\(\partial_x^jW(b)\). The product rule gives the Taylor polynomial
of \(D\Phi_n(W)\) in \eqref{marked:eq:formula}. Since the degree
is at most \(M\), this Taylor polynomial recovers \(D\Phi_n(W)\)
exactly. Even if \(D(b)=0\) because a possible pole has canceled,
we can divide by \(D\) in the rational function field after
reconstruction.

Lemmas~\ref{marked:lem:physical-coefficients} and
\ref{marked:lem:physical-extraction} identify $\Lambda_{\rm scal}G_n$
with $\Phi_n(\Lambda W;\boldsymbol Z_{\rm test})$. We collect
coincident arguments in the target symbol and apply
Theorem~\ref{marked:thm:probes} over its coefficient field.
\end{proof}

\subsubsection{Changes of normalization and simultaneous coefficients}

In this subsubsection we compare Laurent coefficients in two
charts. We first recover the coefficients in one chart by
Proposition~\ref{marked:prop:interp}. For the finite part in the
other chart, formula~\eqref{marked:eq:change} with $r=0$ uses the
old finite part and the entire principal part. A positive coefficient
of order $j$ also requires the regular terms through order $j$.

For several variables we apply Proposition~\ref{marked:prop:interp}
in one variable at a time, keeping the others independent. Before
restricting to a diagonal, we combine the rational terms and
differentiate all moving fields and contractions. The restriction
may involve the input scales $\boldsymbol Z_{\rm ext}$. The test
scales $\boldsymbol Z_{\rm test}$ remain algebraically independent
over the field of restriction data. Equal rational symbols then give
equal coefficients in the prescribed order of expansion, even when
poles coalesce. By Lemmas~\ref{marked:lem:physical-base} and
\ref{marked:lem:physical-coefficients} we can also test the resulting
symbol directly over its target field.

Two groupings of the same ordered list of fields give identical
pairwise Wick contractions and the same normalization by the
reference monomials. Differentiation extends this identity to
polynomials in logarithmic derivatives. Hence the coefficients agree
in a common coordinate. We can insert a field at an independent
argument before extraction or apply the full operation in
\eqref{marked:eq:change} to the resulting expansion.

Successive changes of coordinates and normalization compose on the
same meromorphic product. If a quantum mutation changes the spectral
arguments, multiplication in the identified quantum tori fixes
the scalar factors. Formulas \eqref{marked:eq:formula} and
\eqref{marked:eq:change} give the change in the prescribed operator
coefficient at the new arguments. For different ordered lists we must
still compare the two normal symbols. We next give a test for equality
of the products at independent arguments.

\subsection{Comparing two formulas on a chart overlap}
\label{marked:sec:overlap}

In this subsection we compare two independently prescribed
rational formulas in common spectral coordinates. After clearing
the denominators of their scalar tests we have polynomials in
several variables. Bounds on the degree in each variable allow
us to recover such a polynomial from its restriction to one
suitably chosen curve.

For example, even for polynomials of degree at most one in each
of two variables, restriction to the diagonal loses $x_1-x_2$.
For $b_1,b_2\ne0$ the substitution
\[
 x_1=b_1(1+y),\qquad x_2=b_2(1+y)^2
\]
sends $1,x_1,x_2,x_1x_2$ to nonzero multiples of $(1+y)^j$ for
$j=0,1,2,3$, respectively. The four Taylor coefficients through
order three therefore determine the original polynomial.

\Needspace{7\baselineskip}
\begin{lemma}[A one-parameter test for polynomials of bounded degree]
\label{marked:lem:mixed-radix}
For nonnegative integers $d_1,\ldots,d_s$ and $\boldsymbol b\in(K^\times)^s$, the weights and degree bound are
\[
 w_1=1,\qquad w_a=\prod_{c<a}(d_c+1),\qquad
 M=\prod_{a=1}^s(d_a+1)-1.
\]
The substitution \(x_a=b_a(1+y)^{w_a}\) is injective on the space
of polynomials with degree at most \(d_a\) in each variable \(x_a\).
Its image has degree at most \(M\) in \(y\).
\end{lemma}
\begin{proof}
The monomial \(\boldsymbol x^{\boldsymbol e}\) maps to
\(\boldsymbol b^{\boldsymbol e}(1+y)^{\sum_a w_ae_a}\).
For \(0\le e_a\le d_a\), the integers \(\sum_aw_ae_a\) are
distinct and belong to $\{0,\ldots,M\}$. Indeed, reduction modulo
$d_1+1$ recovers $e_1$, and division followed by the same operation
recovers each successive exponent.
The polynomials \((1+y)^j\), \(0\le j\le M\), are linearly
independent, and every scalar \(\boldsymbol b^{\boldsymbol e}\)
is nonzero. Both conclusions follow.
\end{proof}

\Needspace{10\baselineskip}
\begin{theorem}[Comparison in common spectral coordinates]
\label{marked:thm:overlap}
On either branch, $U$ and $V$ are finite rational Wick expressions
as in Section~\ref{marked:sec:transport} in the same independent
spectral variables $\boldsymbol x=(x_1,\ldots,x_s)$. They have a
common scalar normalization and are regular at
$\boldsymbol b\in(K^\times)^s$. Earlier coefficient operations in
other variables are allowed. The field $K$ contains the remaining
input data, including those of the prescribed restrictions.

The tests of Theorem~\ref{marked:thm:probes} use the combined
supports and derivative lists of $U,V$ over $K(\boldsymbol x)$.
Here $N$ bounds the size of the union of the supports and $J$
the total degree in the derivative variables. The test arguments
$\boldsymbol Z_{\rm test}$ are algebraically independent over
$K(\boldsymbol x)$.

For $0\le n<N(J+1)$ a common nonzero polynomial
$D\in K(\boldsymbol Z_{\rm test})[\boldsymbol x]$ clears the
denominators of the tests of both expressions, including any powers
of the coordinates. The resulting polynomials have degree at most
$d_a$ in each $x_a$. We write
\[
 \begin{aligned}
 H_n(\boldsymbol x)&=D(\boldsymbol x)
   \Phi_n\bigl(U(\boldsymbol x)-V(\boldsymbol x);\boldsymbol Z_{\rm test}\bigr),\\
 x_a(y)&=b_a(1+y)^{w_a},\qquad
 w_a=\prod_{c<a}(d_c+1),\qquad M=\prod_{a=1}^s(d_a+1)-1 .
 \end{aligned}
\]
\begin{enumerate}
\item \textup{\textbf{Equality of operators.}}
At independent spectral arguments,
\[
 U=V\quad\Longleftrightarrow\quad
 [y^k]H_n(\boldsymbol x(y))=0
 \quad\text{for all }0\le k\le M,\quad 0\le n<N(J+1).
\]
These are identities in $K(\boldsymbol Z_{\rm test})$. The derivatives
of $U$ and $V$ at $\boldsymbol b$ through total order $M$ determine
the coefficients on the right.

\item \textup{\textbf{Coefficients.}}
Under these equivalent conditions, the two products agree after
the same regular restrictions, ordered Laurent coefficient
extractions and Laurent-polynomial extractions wherever defined.
This includes prescribed diagonals and additional input scales.
The equality persists under the same Wick insertion at independent
arguments and the same changes of local coordinate and normalization,
with the full Taylor rule \eqref{marked:eq:change}.

\item \textup{\textbf{Regular evaluations.}}
Agreement of the operators on a nonempty Zariski open set of regular
values of the independent inputs implies the identities in~(1).

\item \textup{\textbf{Composition.}}
On successive overlaps the substitutions and coefficient operations
in~(2) compose in the prescribed order. For charts $C,C'$ with sections $\sigma_C,\sigma_{C'}$ of $\pi$
on a common localization, the transition $\sigma_{C'}\pi$ sends $\sigma_C(f)$ to $\sigma_{C'}(f)$
for each element $f$ of that localization and intertwines the section
products of Theorem~\ref{atlas:thm:main}. These transitions also compose.
\end{enumerate}
\end{theorem}

\Needspace{6\baselineskip}
\begin{proof}
We first relate operator equality to equality of normal symbols
over $K(\boldsymbol x)$. The faithfulness argument of
Theorem~\ref{loc:finite-input}(1) and
Corollary~\ref{app:sc-faithful-generic} applies over this field.
Indeed, after identical arguments have been collected, the sequences
$n^j a^n$ for the finitely many distinct pairs $(a,j)$, with
$a\in K(\boldsymbol x)^\times$, are linearly independent.
The shift in $n$ separates distinct $a$ by their generalized
eigenspaces, and for a fixed $a$ the powers of $n$ are independent.
The generic Heisenberg matrices remain invertible. Thus, as in the
proof of the corollary, finitely many creation coordinates separate
the exponential monomials and their derivative polynomials.

The scalar tests are rational in $\boldsymbol x$ over
$K(\boldsymbol Z_{\rm test})$. The argument of
Proposition~\ref{marked:prop:interp} gives a common denominator
and degree bounds in each variable, also after the earlier
coefficient operations. Since the test contractions are regular
at $\boldsymbol b$, Lemma~\ref{marked:lem:physical-coefficients}
and the product rule give the Taylor coefficients in~(1) from
the operator derivatives. This holds even if $D(\boldsymbol b)=0$.

Each $H_n(\boldsymbol x(y))$ has degree at most $M$. If its
indicated Taylor coefficients vanish, Lemma~\ref{marked:lem:mixed-radix}
implies that $H_n$ vanishes in the independent variables.
We divide by $D$ in those variables and apply
Theorem~\ref{marked:thm:probes} over $K(\boldsymbol x)$ to obtain
equality of the normal symbols, hence of the operators.
Conversely, equal operators have equal normal symbols by
faithfulness, so their tests and the stated Taylor coefficients
agree. This proves~(1).

For~(2), equal rational symbols have equal expansions under every
prescribed substitution for which the expansions are defined.
Combining the rational terms before restriction gives the same
ordered Laurent coefficients at a diagonal or an intersection of
divisors. Lemmas~\ref{marked:lem:physical-coefficients} and
\ref{marked:lem:physical-extraction} give the scalar operations,
including the global extractions. Lemma~\ref{marked:lem:physical-base}
applies after collection of the restricted symbols. For insertion
and changes of normalization we apply Lemma~\ref{ex:normal-cov}
before any collision of the remaining arguments.

For~(3), the rational scalar tests agree on a Zariski dense set
and hence identically. For~(4), the transformations act on the same
expression in independent arguments in the specified order.
The assertion about the sections requires only a common discrete
image. It follows from $\pi\sigma_C=\id$ and
Theorem~\ref{atlas:thm:main}(3)--(4), including on the common
localization.
\end{proof}

To compare just one Laurent coefficient it suffices to test the two
output symbols by Proposition~\ref{marked:prop:interp} using their
combined supports and derivative lists. These coefficients can agree
even when the products at independent arguments differ.

A cycle of chart changes can return to the initial discrete labels
while changing the spectral arguments of their fields. For each
position $a$ in the ordered product we multiply the successive ratios
of its arguments along the cycle, keeping the positions independent.
On the $t=1$ branch, with $t=\exp(\eta/2)$, the substitutions
$Z_a\mapsto t^{e_a}Z_a$ act on a regular germ by
\[
 \exp\left(\frac{\eta}{2}\sum_a e_a Z_a\partial_{Z_a}\right).
\]
On the $q=1$ branch, with $q=\exp(\hbar/2)$, the factors $q^{e_a}$
give the same formula with $\hbar$ in place of $\eta$. Both formulas
follow by Taylor expansion in the logarithmic arguments. At a pole
we first make the substitution at independent arguments and then
apply \eqref{marked:eq:change} in the transformed local coordinate.
This differentiates the normalizing factors and all contractions
of moving fields with an insertion at an independent argument.

For example, on a multiple bond of the $t=1$ branch the long-root
identity prescribes the ratio $q^2$ for two successive short-root
arguments, while the short-root identity prescribes $q^2t^{-2}$
for the same labels. Following the long-root prescription in one
direction and the short-root prescription in reverse multiplies
the argument by $q^2/(q^2t^{-2})=t^2$. To compare the
two prescriptions with $Z_1$ held fixed, we change the second
argument from $Z_2=q^2Z_1$ to $t^{-2}Z_2$. This gives the
first-order term $-\eta Z_2\partial_{Z_2}$ acting on the second
factor, as in Appendix~\ref{spec:sec:marks},
\eqref{spec:eq:long}--\eqref{spec:eq:retiming}.

\Needspace{6\baselineskip}
\subsection{Finite reconstruction and tests for equality of current products}

In this subsection we combine separation by root insertions with
interpolation at a regular point. For a single product we recover
a prescribed finite list of coefficients. For two products we
distinguish equality of the entire products from equality of just
one of their coefficients.

\Needspace{10\baselineskip}
\begin{theorem}[Reconstruction and comparison of operator coefficients]
\label{atlas:thm:operator}
In any finite type and on either branch, $W(x)$ is a normalized
rational product as in Proposition~\ref{p:wick} along a monomial
variation $a_sx^{h_s}$, with $a_s\in K^\times$, $h_s\in\Z$ and a
regular point $b\in K^\times$. If the product includes prescribed
rational prefactors, their possible poles and the degrees of their
numerators and denominators are part of the input data.
\begin{enumerate}
\item \textup{\textbf{Prescribed coefficients.}}
For any fixed finite list of coefficient procedures $\Lambda$ along
this variation, the derivatives of $W$ at $b$ through a finite
order $M$ determine every $\Lambda W$. The procedures of
Section~\ref{marked:sec:one-parameter} may involve regular
evaluations, argument derivatives, local Laurent coefficients
and Laurent-polynomial extractions. Other input scales may enter
the prescriptions. At an intersection of divisors the order of
expansion or a transverse direction is part of the data.

\item \textup{\textbf{Taylor orders.}}
For $M$ we may use the degree bound for the cleared scalar tests
in Proposition~\ref{marked:prop:interp}. Such a bound depends only
on the finite supports, derivative bounds, shifts and powers of the
arguments, rational prefactors, possible contraction factors and
requested coefficient orders.

Locally, at a pole of order at most $m$ in a coordinate $u$, the
coefficient of $u^j$ for $j\ge-m$ uses Taylor order at most $m+j$
of $u^mW(u)$ at zero. Both bounds are uniform in the weighted
degrees of the input and output vectors.

\item \textup{\textbf{Recovery of the symbol.}}
For the combined lists of possible monomials and derivative
variables of the outputs, $N$ bounds the size of the union of the
supports and $J$ the total degree in the derivative variables.
With the test roots of Theorem~\ref{marked:thm:probes} for these
lists and $\boldsymbol Z_{\rm test}$ algebraically independent
over $K(x)$, the collection
\[
 \Phi_n\bigl(\left.\partial_x^\ell W(x)\right|_{x=b};
                 \boldsymbol Z_{\rm test}\bigr),
 \qquad 0\le\ell\le M,\quad 0\le n<N(J+1),
\]
determines all the output symbols, including their exact arguments
and weight or root derivatives. Each global extraction uses the
pole set before testing. Wick insertion at independent arguments
in the common normalization by the reference monomials acts on
the Laurent expansion by the full Taylor rule \eqref{marked:eq:change}.

\item \textup{\textbf{Two factorizations of the same product.}}
Two groupings of the same ordered list of fields at independent
arguments give the same coefficients when their spectral arguments,
local coordinates, reference normalizations and orders of expansion
agree.

\item \textup{\textbf{Independent products.}}
Under the hypotheses of Theorem~\ref{marked:thm:overlap}, its test
at a common regular point is necessary and sufficient for equality
of the products at independent arguments. For equality of a single
prescribed coefficient it is necessary and sufficient that the tests
of the two outputs agree on their combined candidate lists. We can
compute these tests by Proposition~\ref{marked:prop:interp} at a
regular point of each product. Changes of Laurent expansion compose
in the prescribed coordinates and order of extraction.
\end{enumerate}
\end{theorem}

\begin{proof}
The formula preceding Lemma~\ref{marked:lem:physical-coefficients}
gives the local order $m+j$. The Taylor identities in its proof
give finite lists of possible monomials and derivatives for each
output. By Lemma~\ref{marked:lem:physical-extraction}, a global
extraction requires only finitely many residues at the original poles
and the evaluation point. Thus we can choose one list of test roots
for all the outputs.

Proposition~\ref{marked:prop:interp} gives the interpolation order
$M$ and computes every output test from the data in~(3).
Lemma~\ref{marked:lem:physical-base} justifies extending the field
and collecting arguments after restriction. Theorem~\ref{marked:thm:probes}
recovers each full symbol from its $N(J+1)$ rational tests. The bounds
at both steps are independent of the weighted degrees of the vectors.
For an insertion or a change of coordinate or normalization we apply
Lemma~\ref{ex:normal-cov} to the complete expansion, retaining the
polar contributions to the finite part. This proves~(1)--(3).

For~(4), the ordered list fixes the pairwise Wick contractions
and the reference normalization. The two groupings therefore agree
before the prescribed expansions. For~(5), Theorem~\ref{marked:thm:overlap}
compares the products in independent variables and gives the
composition law. For a single coefficient we apply
Theorem~\ref{marked:thm:probes} to the difference of the two
output symbols, with their tests computed by
Proposition~\ref{marked:prop:interp}.
\end{proof}

\subsection{Quantum mutation and Laurent coefficients}
\label{sec:mutation-coefficients}

In this subsection we compare a quantum mutation in the localized
algebra of current representatives with the spectral operations
that give its two exchange terms. We then examine the effect of
inserting an additional field.

For an assignment $\boldsymbol b$ of remaining spectral arguments,
$C_a$ denotes the image of the based monomial $X(a)$ in the
localized algebra of Theorem~\ref{atlas:thm:main}(3).
For the mutable column $b_k=b_k^+-b_k^-$, compatibility
\eqref{quant:compat} gives
$\lambda(-e_k+b_k^-,b_k)=h_k$ since $(b_k^-)_k=0$.
Thus in the factored form of the mutation \eqref{quant:mutation},
the scalar $v^{-h_k/2}$ cancels the factor from
\eqref{quant:based}. The new generator is
\[
 C'_k=C_{-e_k+b_k^-}\star_{\boldsymbol b}
                  (1+v^{-h_k/2}C_{b_k})
     = C_{-e_k+b_k^-}+C_{-e_k+b_k^+}.
\]
Left multiplication by the old generator clears the inverse on
this overlap and gives the polynomial identity
\[
 C_{e_k}\star_{\boldsymbol b}C'_k
   =v^{\lambda(e_k,b_k^-)/2}C_{b_k^-}
    +v^{\lambda(e_k,b_k^+)/2}C_{b_k^+}.
\]
The column determines the exponents, and the skew form determines
these scalars. To identify the terms with prescribed coefficients
of a current product we also need the spectral arguments, local
coordinates and normalization of that product.

For instance, in the length-one $T$-system on the $q=1$ branch,
both operations start from a normalized pair of currents of color
$i$ at independent arguments $z,w$. The regular value at $w=t^{-2}z$
gives the prescribed fused current. At the first shifted pole
$w=q_i^2t^{-2}z$ we use $x=1-w/(q_i^2t^{-2}z)$.
The coefficient of $x^{-1}$ is a scalar multiple of the product of
neighboring fields at the arguments fixed by the pole. After the
change of symbols, Proposition~\ref{marked:lem:sole-pole} identifies
both discrete images. The representative chosen by the section can
differ from the fused current by the term computed in
Proposition~\ref{marked:prop:two-slot}.

For a pole of arbitrary order $d$ we write the principal part as
$\sum_{j=1}^{d}F_j(z)x^{-j}$ in a fixed coordinate $x$.
For an insertion at an independent argument $u$, we first isolate
the scalar change of normalization
$g(x,u/z)=\sum_{n\ge0}g_n(u/z)x^n$.
By \eqref{marked:eq:change}, after multiplication by $g$ the
coefficient of $x^{-r}$ is
\[
             \sum_{j=r}^{d}g_{j-r}(u/z)F_j(z),
             \qquad 1\le r\le d.
\]
For a double pole the new coefficient of $x^{-1}$ is
$g_0F_1+g_1F_2$. Even if the original simple-pole coefficients
agree, a difference in $F_2$ can be detected as soon as $g_1\ne0$.
For an original finite part $F_0$ the new finite part is
$g_0F_0+g_1F_1+g_2F_2$.
For a full insertion we expand the entire operation in
\eqref{marked:eq:change}, including its contractions and every
normally ordered field whose argument varies with $x$. We keep the
other arguments independent throughout this calculation.

In Section~\ref{frm:sec:rank-one-contact} we use a polar coefficient
and a corrected finite part of a single product to recover the two
neighboring principal minors in rank one.

\section{Generalized minors and quantum mutations}\label{sec:q-dilog}

In Section~\ref{sec:operator-transport} we recovered coefficients of
products of currents expressed in the Miura variables. Can we also
represent the individual minors whose ratios give these variables?
A common rescaling of the principal minors along a chain leaves
every Miura ratio unchanged. Thus the ratios determine the minors
on that chain only up to a common factor.

In this section we record the degree under such rescalings by an
additional label on the Fock module. Each minor field shifts this label.
We construct the fields in a finite chart of the discrete universal
$q$-Wronskian and define a product under which they satisfy the
quantum exchange relations. In rank one we recover the two neighboring
principal minors from a simple pole and a corrected finite part.
We then determine when independently prescribed fields agree with
the constructed representatives.

We will also multiply minor fields by screened currents. In such a
mixed product the currents satisfy the $Q_i^+$ equations on the $t=1$
branch and the $Q_i^-$ equations on the $q=1$ branch, for every $i$.
Their normal symbols may contain logarithmic derivatives of weight
fields.

\subsection{Generalized-minor coordinates and Miura ratios}
\label{frm:sec:bridge}

In this subsection we identify the quantum torus of Miura ratios
inside a chart of generalized minors. We write $L$ for the lattice
of monomial exponents of the chart and $M_\Delta\subset L$ for
the sublattice generated by the exponents of the chosen Miura ratios.
The class $\bar a=a+M_\Delta$ in $\Gamma=L/M_\Delta$ is the
\emph{auxiliary degree} of $X(a)$. It records the part of the
exponent that cannot be changed by multiplying by Miura ratios.

We start with a finite principal-minor chart or a finite chart of
generalized minors. In the notation of Section~\ref{sec:minor-kernels},
the first torus weight $\lambda_p$ is constant along each principal
chain. In a full chart both $\lambda_p$ and $\mu_p$ can vary.
Its coordinates are indexed by a word of positive and negative
simple-root labels. A positive letter records one factor in the
ordered Steinberg product and thus changes the group element at
which the matrix coefficient is evaluated. A negative letter keeps
that group element fixed and changes the extremal weight line used
in the matrix coefficient.

For a finite family of Miura expressions we choose finite intervals
in the principal chains containing both endpoints of every ratio in
their Laurent supports. We denote the set of principal vertices
in these intervals by $J$. By \cite[Corollary~17.1]{CW}, a finite
sequence of chamber mutations and relabelings moves the negative
letters beyond the chosen intervals while retaining the boundary
rows. Thus one full chart contains all the required principal
minors. We retain every nonzero row of each mutable column,
including its frozen rows. The chart $\Sigma$ can have further
coordinates outside $J$.

For the fixed compatibility diagonal, \cite[Theorem~20.4]{CW}
gives the unique compatible extension of the bracket on principal
minors to the full chart. In particular the commutation form on
the chosen principal coordinates, in the normalization of
Section~\ref{sec:minor-kernels}, is independent of this choice
of full chart.

Here $e^Q_{i,m}$ is the exponent vector of the minor $Q_{i,m}$
at site $m$. Its spectral label is $-2m+o_i+\ell_i$. A chain of
color $i$ consists of sites in one residue class modulo $\ell_i$,
where $\ell_i=d_i$ on the $t=1$ branch and $\ell_i=1$ on the
$q=1$ branch. Consecutive vertices on this chain have sites $m$
and $m+\ell_i$. If $e^Y_{i,r}$ is the exponent vector of the
weight variable of label $r$, the ratio map on exponents is
\[
   \Delta_J e^Y_{i,r}=e^Q_{i,m+\ell_i}-e^Q_{i,m},
   \qquad r=-2m+o_i=-k_{\rm sp}.
\]
The spectral index $k_{\rm sp}$ increases by two when $m$ increases
by one. We often write $\Delta$ for $\Delta_J$.

On each interval the successive differences together with one
base vertex form an integral basis. Indeed, adding or subtracting
successive differences recovers the vector at any vertex from the
base vector. Thus $M_\Delta=\operatorname{im}\Delta_J$ is saturated
in $L$. The base vectors and the coordinate vectors outside $J$
span a complement. We use one base vertex per interval and
include all successive differences on that interval.

We denote by $\mathcal T_Y[J]$ the weight torus generated by
the ratios with both endpoints in $J$ and their inverses. Thus
$\mathcal K_v[J]=\mathcal K_v\cap\mathcal T_Y[J]$ consists of
the elements of Section~\ref{sec:discrete-screening-algebras}
supported on these ratios.

\Needspace{9\baselineskip}
\begin{lemma}[The Miura subtorus of generalized-minor coordinates]
\label{frm:lem:miura}
On either branch the rule
\begin{equation}\label{frm:eq:miura-inclusion}
 \iota_J:\mathcal T_Y[J]\longrightarrow\mathcal T_\Sigma,
 \qquad [m]\longmapsto X(\Delta_J m)
\end{equation}
defines an injective algebra homomorphism. Here $[m]$ is the based
weight monomial of exponent $m$. The embedding restricts to
$\mathcal K_v[J]$ and agrees on the original weight monomials
under enlargement of the principal intervals.
\end{lemma}
\begin{proof}
By Proposition~\ref{loc:chamber-bracket} and the normalization
$\lambda=-2\Lambda^{\rm I}$ of Section~\ref{sec:minor-kernels},
the pairing of the difference vectors for labels $r,s$ is
$-2\Omega_{ij}(s-r)$. For $r=-k$ and $s=-l$ this is
$2\Omega_{ij}(l-k)$. On the $t=1$ branch this uses the form
$\lambda_v=-\lambda_Q/2$ and exchange matrix $B_v=-B$ obtained
by changing from $\nu$ to $v=\nu^{-2}$ in Section~\ref{sec:invariants}.

On either branch we write $f_{ij}(a)=[x^a]\iota_0(H_\pm(x))_{ij}$.
Since $H_\pm(x^{-1})=-H_\pm(x)$, equation~\eqref{quant:half} gives
\[
 \lambda(\Delta e^Y_{i,-k},\Delta e^Y_{j,-l})
   = f_{ij}(l-k)-f_{ij}(k-l)
   = \Omega(e^Y_{i,-k},e^Y_{j,-l}).
\]
On the $t=1$ branch the coefficient of
$(x^{d_i}-x^{-d_i})(C^+(x)^{-1})_{ij}$ in \cite[(3.1)]{FHOO}
gives the displayed difference. On the $q=1$ branch the symmetric
Cartan inverse in \cite[(2.9)--(2.10)]{JLO} is $D_0(C^-(x))^{-1}$.
Multiplication by $x-x^{-1}$ followed by \cite[(4.1)]{JLO} gives
the same difference with $H_-$. Thus the scalar factors in the
two multiplications agree. The independence of the successive
differences proves injectivity. Enlargement extends the old
difference vectors by zero and preserves their pairings.
\end{proof}

The classical rank-one exchange $Q_k T_k=Q_{k-1}+Q_{k+1}$
explains why we need the larger torus. Rescaling all the $Q_k$
by a common scalar fixes the $T_k$ and the Miura ratios. Every
fraction formed from $\mathcal K_v$ is invariant under this
rescaling, so localization alone cannot recover an individual
$Q_k$. Conversely, consecutive minors on the same chain are
homogeneous units of the same degree. Their ratio therefore has
degree zero. These ratios and their inverses generate the Miura
torus of the chosen intervals.

\subsection{Fields for the generalized-minor quantum torus}
\label{frm:sec:fields}

In this subsection we give each monomial $X(a)$ a normally ordered
field $N(a)$. The degree $\bar a$ specifies the shift of the
auxiliary sector. Within a fixed degree the oscillator exponents
will distinguish the different monomials.

\medskip
\noindent\textbf{The auxiliary sectors.}
The base vertices and the coordinates outside $J$ determine a
splitting $s:\Gamma\to L$ of the quotient map. Every $a\in L$
has a unique expansion
\begin{equation}\label{frm:eq:split}
 a=s(\bar a)+\Delta m(a),\qquad \bar a\in\Gamma.
\end{equation}
The array $m(a)$ gives the powers of the Miura ratios.

\Needspace{8\baselineskip}
\smallskip
\noindent\textit{Example.}
For three successive vertices with exponent vectors $e_0,e_1,e_2$
the two ratio exponents are $e_1-e_0$ and $e_2-e_1$. With the
first vertex as base,
\[
 e_2=e_0+(e_1-e_0)+(e_2-e_1).
\]
All three fields shift the auxiliary degree by the same class
$\bar e_0$. Relative to the base field, the second contains
one weight factor and the third contains both.

For each $\delta\in\Gamma$ we take a copy of the algebraic Fock
module of Section~\ref{qsc:free-bosons} with generic momentum
characters. The translation $E_\gamma$ commutes with the nonzero
oscillators and sends the highest vector in copy $\delta$ to the
highest vector in copy $\delta+\gamma$ with coefficient one.
Thus $E_\gamma E_{\gamma'}=E_{\gamma+\gamma'}$.
The auxiliary label and the Heisenberg momentum are different
gradings. In particular the auxiliary translation can preserve
momentum, as we assume unless a momentum shift is specified.

More generally the momentum in copy $\delta$ can be
$\mu+\tau(\delta)$ for a fixed homomorphism
$\tau:\Gamma\to L_{\mathrm{ch}}$ into the allowed group of
momentum shifts of Section~\ref{sec:screenings}. The factors
acquired by commuting translations past the weight characters
are then multiplicative in $\gamma$.

For example, with $P$ the weight lattice of the group defining
the chamber minors, the first weights of Section~\ref{sec:minor-kernels}
give the map of \cite[(20.2)]{CW},
\[
 \lambda_{\rm h}:L\to P,\qquad
 \lambda_{\rm h}(e_p)=\lambda_p=-w_p^-\omega_{a_p}.
\]
Since the weights are constant along each principal chain,
$\lambda_{\rm h}$ vanishes on $M_\Delta$ and factors through
$\Gamma$. Composing the induced map with a homomorphism from
its image in $P$ to $L_{\mathrm{ch}}$ gives a possible $\tau$.
Different auxiliary degrees can give the same momentum shift.

\medskip
\noindent\textbf{Fields representing the monomials $X(a)$.}
We index the selected ratios by $d=(i,r)$ with color $i(d)=i$,
and denote the coefficient of $e^Y_{i,r}$ in $m(a)$ by $m_d(a)$.
Each ratio has an assigned nonzero full argument $Z_d$, the same
for all its powers. Equation~\eqref{frm:eq:split} gives the field
\begin{equation}\label{frm:eq:normal}
 N(a)=:\!E_{\bar a}\prod_d Y_{i(d)}(Z_d)^{m_d(a)}\!:_{\mathrm W}.
\end{equation}
We write $N_\Sigma(X(a))=N(a)$ and extend linearly.
The subscript $\mathrm W$ puts the zero-mode powers and translations
in Weyl order. If the additive logarithmic zero modes satisfy
$[P_i,E_\gamma]=\chi_i(\gamma)E_\gamma$ and $b$ is a linear
zero-mode function, the Weyl-ordered expression for the translation
and $e^b$ is $E_\gamma e^{b+[b,E_\gamma]E_{-\gamma}/2}$.
This convention also applies to multiplicative characters after
adjoining the indicated square roots.

An inverse weight factor negates its logarithmic exponent.
Replacing $a$ by $-a$ reverses all the weight exponents and also
replaces $E_{\bar a}$ by $E_{-\bar a}$. The product is finite,
and each matrix coefficient between fixed oscillator degrees
uses only finitely many oscillator terms.

\medskip
\noindent\textbf{Fields satisfying the Miura ratio equations.}
Formula~\eqref{frm:eq:normal} allows independent assignments
to the ratios on a finite interval. When the arguments follow
a geometric progression we can instead obtain all the minors by
shifting the argument of a single field.

On a fixed chain $C$ of color $i$ we denote the common class of
the vertices in the chosen interval by $\gamma_C$. We call the
assignment \emph{uniform} if the successive ratio arguments differ
by a factor $s_i^2$, with the numerator of the ratio centered at
$z$ at $s_i z$ and its denominator at $s_i^{-1}z$.
Here $s_i$ is a scalar unit, and $s_i^n-s_i^{-n}$ has nonzero
reduction on the chosen branch for every $n>0$. For example,
on the $t=1$ branch the choice $s_i=q_i/t$ has this property.

The shifted oscillator exponents must differ by the exponent
of $Y_i(z)$, whose full zero-mode factor is
$Y_i^0=b_i\varkappa_i$ by Section~\ref{qsc:free-bosons}.
For a minor field with zero-mode power $z^\delta$, the ratio
requires $s_i^{2\delta}=Y_i^0$. We use a fixed $\log s_i$ and
evaluate $\log Y_i^0$ on each momentum sector using the chosen
additive zero modes. With $\log(s_i^{\pm1}z)=\log z\pm\log s_i$
this gives $\delta=\log Y_i^0/(2\log s_i)$. The exponent need
not be integral, so we allow the power $z^\delta$ in the field
\begin{equation}\label{frm:eq:dressed}
 Q_i^{\mathrm d}(z)=
 :\!E_{\gamma_C}\,z^{\log Y_i^0/(2\log s_i)}
     \exp\!\left(\sum_{n\ne0}
       \frac{y_i[n]}{s_i^{-n}-s_i^n} z^{-n}\right)\!:_{\mathrm W}.
\end{equation}
In the normally ordered ratio the translations and the factors
$z^\delta$ and $z^{-\delta}$ cancel. The zero modes leave $s_i^{2\delta}=Y_i^0$,
and the difference of the shifted powers of $z^{-n}$ cancels
the denominator in each oscillator coefficient. Hence
\begin{equation}\label{frm:eq:ratio}
 :\!Q_i^{\mathrm d}(s_i z)
       Q_i^{\mathrm d}(s_i^{-1}z)^{-1}\!:_{\mathrm W}=Y_i(z).
\end{equation}
For the normalization of vacuum value one, we use $\varkappa_i$
in place of $Y_i^0$ in \eqref{frm:eq:dressed} and obtain $B_i(z)$
on the right of \eqref{frm:eq:ratio}. An inverse inside a normal
symbol reverses the translation and the logarithmic exponent.

To use this realization in \eqref{frm:eq:normal}, we replace
the translation of the base vertex by the field
\eqref{frm:eq:dressed} at its base argument, with the same Weyl
ordering. The ratio identity then determines the fields at the
other vertices. For an oscillator exponent of the form
$\sum_{n\ne0}c_n y_i[n]z^{-n}$, equation~\eqref{frm:eq:ratio}
gives $(s_i^{-n}-s_i^n)c_n=1$ for every $n\ne0$.
Once the translation is fixed, these equations and the
logarithmic normalization of $\delta$ determine the field up
to an overall scalar, which cancels in the ratio. The oscillator coefficients
are regular on the branch by the unit condition above. For integral
assignments we also require the chosen zero-mode powers to be
units in the coefficient extension in use.

\Needspace{13\baselineskip}
\begin{lemma}[Linear independence of the fields $N(a)$]
\label{frm:lem:faithful}
For each color, distinct ratio variables have pairwise distinct
nonzero arguments. Then $N_\Sigma:X(a)\mapsto N(a)$ is injective
over the scalar coefficient field. This also holds for uniform
chains with base fields given by \eqref{frm:eq:dressed}.

For the integral assertion we use the branch ring $R$ with
uniformizer $\varpi$, or a coefficient extension with the same
uniformizer. The arguments are units with pairwise distinct
reductions within each color. The assigned fields are regular,
and the scalar factors on highest vectors are units. Then the
integral realization is strict for the $\varpi$-adic filtration.
Explicitly, for $r\ge0$ and every finite sum with $c_a\in R$,
\[
 \sum_a c_a N(a)\equiv0\pmod{\varpi^r}
 \quad\Longrightarrow\quad c_a\equiv0\pmod{\varpi^r}
 \quad\text{for every }a .
\]
The congruence on the left is tested on matrix coefficients
between monomial basis vectors in the polynomial realization.
\end{lemma}

\begin{proof}
Different classes $\bar a$ lead to different target sectors.
Within one sector the difference of two oscillator exponents has
weight coefficients $m_d(a)-m_d(b)$. For a color with $r$ arguments,
the first $r$ creation modes on a highest vector give the power
sums of orders one through $r$ with these coefficients. The
corresponding matrix is Vandermonde up to multiplication of each
column by its nonzero argument. Since the arguments are distinct,
the power sums recover all the coefficients. Thus distinct
exponent arrays in the same sector give distinct creation linear
forms.

A generic line in finitely many creation coordinates separates any
finite set of these forms. Successive derivatives at zero give a
second Vandermonde system, proving linear independence of the
exponentials. The nonzero factors from the zero modes preserve
independence. For a fixed auxiliary shift the base field contributes the
same oscillator exponent to each term, so the argument also
applies to \eqref{frm:eq:dressed}. When the specialized arguments
remain distinct, the same proof gives independence after reduction.
Dividing a proposed relation by the least power of the parameter
in its coefficients and then reducing proves strictness.
\end{proof}

\begin{lemma}[Independence of normally ordered exponentials with logarithmic derivatives]
\label{frm:lem:profiles}
We work at generic parameters and nonzero arguments. In a fixed
input sector we collect the terms of a finite normally ordered sum
by output sector and by their full creation and
annihilation exponents, absorbing scalar zero-mode factors into
the coefficients. For each exponential we express the logarithmic
derivatives in independent linear forms. The sum vanishes exactly
when every coefficient polynomial vanishes. Thus two such sums
agree if and only if the coefficients of all derivative monomials
agree in a common choice of forms for each collected exponential.
\end{lemma}
\begin{proof}
We may work in a single target sector. Finitely many creation and
annihilation coordinates suffice to distinguish the finitely many
exponents and to retain the independent derivative directions.
For the weight exponents this follows from the Vandermonde
calculation in Lemma~\ref{frm:lem:faithful}. A generic line through the
origin restricts a proposed relation to a sum of polynomials times
exponentials with distinct slopes. We can choose the line so that
each nonzero polynomial in the relation has a nonzero restriction.

If the polynomial degrees on the line are at most $d$, the operator
$(\partial-\lambda)^{d+1}$ kills the term of slope $\lambda$.
On the polynomial factor of a term of any other slope, it acts
invertibly, since conjugating by that exponential adds a nonzero
constant to the derivative. The product of the operators for all
but one slope therefore isolates a single term. Repeating this for
each slope proves independence over the polynomials in logarithmic
derivatives. These tests can be made on matrix coefficients.
At generic parameters the oscillator pairing is invertible in
each degree. Applying the operator to monomials of increasing
degree in the polynomial realization therefore recovers the
coefficient of each annihilation monomial as a series in the
creation variables.
\end{proof}

The lemma also applies when a finite list includes the fields
$Q_i^{\mathrm d}$. Their oscillator exponents are determined by
\eqref{frm:eq:dressed}. At independent arguments we can therefore
apply inverse Wick contractions separately to these collected terms.

\subsection{Normalized products of generalized-minor fields}
\label{frm:sec:exchange}

In this subsection we construct a product of minor fields that
realizes multiplication in the quantum torus. We first treat
normally ordered exponentials. We then explain how a screened
field with derivative terms enters such a product.

For a fixed chart $\Sigma$ we use a scalar field $\mathbb F$
containing $\C(q,t)$, the required fractional powers of $v$ and
the scalar factors of the chosen fields. We use prescribed radial
expansions or local meromorphic germs for contractions, with a
common extension for each comparison. Extending the scalars of
$\mathcal T_\Sigma$ to $\mathbb F$, we write
\[
 \mathbb T_\Sigma=\bigoplus_{a\in L}\mathbb F X(a),\qquad
 \mathscr N_\Sigma=\operatorname{span}_{\mathbb F}\{N(a):a\in L\}.
\]
Under the hypotheses of Lemma~\ref{frm:lem:faithful}, the fields
$N(a)$ form a basis. For $N_\Sigma$ to respect \eqref{quant:based}
the product on $\mathscr N_\Sigma$ must satisfy
\[
 N(a)\odot_\Sigma N(b)=v^{\lambda(a,b)/2}N(a+b).
\]
We use this identity to define $\odot_\Sigma$ on the basis.
To compute it from operator composition, we remove the contractions
between the two fields and insert the displayed scalar. For a product
with additional fields we must also account for their contractions,
especially when a derivative acts on one of the factors.

\medskip
\noindent\textbf{Normalization of the complete product.}
We denote by $K(a,b)$ the scalar contraction of the ordered pair
of fields in \eqref{frm:eq:normal}, with independent spectral
arguments in the two factors.
If $A_{i,n}(a)$ is the coefficient of $y_i[n]$ in the oscillator
exponent of the first field, the oscillator contribution to $\log K$
is
\[
  \sum_{n>0}\frac{1}{n}\sum_{i,j}
             A_{i,n}(a) \widehat B_{ij}(n) A_{j,-n}(b),
\]
where $\widehat B(n)=(t^n-t^{-n})H(q^n,t^n)$ is the pairing
in \eqref{qsc:pair}. Thus $[y_i[n],y_j[-n]]=\widehat B_{ij}(n)/n$.
For \eqref{frm:eq:normal},
$A_{i,n}(a)=\sum_{d:\,i(d)=i}m_d(a)Z_d^{-n}$. A field $Q_i^{\mathrm d}$
contributes the exponent from \eqref{frm:eq:dressed}. The zero-mode
factor comes from putting the translations and characters in Weyl
order. The logarithms of both factors are bilinear in the two
exponent arrays. We use the appropriate radial expansion for each
oscillator factor. For a product with exponent arrays
$a_1,\ldots,a_m$, the resulting multiplier is
\begin{equation}\label{frm:eq:whole-gauge}
    \prod_{r<s} \frac{v^{\lambda(a_r,a_s)/2}}{K(a_r,a_s)} .
\end{equation}
We multiply the operator product at independent arguments
by \eqref{frm:eq:whole-gauge} before identifying occurrences of
the same assigned argument. The contractions have then canceled.
Extra fields retain independent arguments. At a prescribed divisor
we expand the entire normalized expression in the chosen coordinate.
If $\Theta$ denotes the multiplier of the complete product, an Euler
derivative in the original germ becomes $D-D\log\Theta$, by
$\Theta D\Theta^{-1}=D-D\log\Theta$. In particular, the conjugated derivative includes contractions with every retained insertion.

\begin{lemma}[Quantum torus multiplication on normally ordered representatives]
\label{frm:lem:based-normal}
Under the hypotheses of Lemma~\ref{frm:lem:faithful}, the rule
\eqref{frm:eq:whole-gauge} gives the associative product
$\odot_\Sigma$. For every consecutive grouping of the factors,
\begin{equation}\label{frm:eq:based-word}
 N(a_1)\odot_\Sigma\cdots\odot_\Sigma N(a_m)
 =v^{\frac12\sum_{r<s}\lambda(a_r,a_s)}N(a_1+\cdots+a_m).
\end{equation}
The map $N_\Sigma:\mathbb T_\Sigma\to(\mathscr N_\Sigma,\odot_\Sigma)$
is a faithful algebra representation. For regular integral
assignments the normalized product preserves integrality at the
chosen specialization.
\end{lemma}
\begin{proof}
At independent spectral arguments, normal ordering adds the oscillator
exponents and composes the translations. The factor $K$ includes
the zero-mode phase from this composition. For example, for
logarithmic prefactors $b,c$ and translations $E_\gamma,E_\delta$,
we define $\chi_\gamma(b)$ by
$[b,E_\gamma]=\chi_\gamma(b)E_\gamma$. Moving $e^b$ past
$E_\delta$ and removing the Weyl prefactor of the combined
translation $\gamma+\delta$ gives the phase
$\exp((\chi_\delta(b)-\chi_\gamma(c))/2)$.
Applying \eqref{frm:eq:whole-gauge} and then identifying equal
assigned arguments gives \eqref{frm:eq:based-word}, with exactly
the scalar in $X(a_1)\cdots X(a_m)$. For any partition into
consecutive blocks, each pair in the exponent lies either within
one block or across two blocks. The contractions factor according
to the same partition before we identify the arguments. The result
is therefore independent of the grouping, provided we retain the
intermediate sectors and all the arguments.

Lemma~\ref{frm:lem:faithful} gives uniqueness of the expansion in
the $N(a)$, so the product extends by bilinearity and $N_\Sigma$
is injective. At fixed input and output degrees the normalized
formula can be specialized wherever its terms are regular. The
powers of $v$ are units of the branch ring, proving the assertion
about integral assignments.
\end{proof}

\Needspace{5\baselineskip}
\begin{lemma}[Localization of the algebra of normal symbols]
\label{frm:lem:fractions}
For a finite chart with the assignments of
Lemma~\ref{frm:lem:faithful}, the algebra
$(\mathscr N_\Sigma,\odot_\Sigma)$ has an Ore division ring of
fractions. For scalars admitting a compatible embedding into
$k((h))$ with $v=\exp(ch)$, $c\in k^\times$ and $k$ of
characteristic zero, the fraction division ring over these scalars
embeds in $k(\boldsymbol x)((h))$ with the product below.
Here the $x_a$ are independent commutative chart coordinates.
\end{lemma}
\begin{proof}
By Lemma~\ref{frm:lem:based-normal} the algebra is a finite-rank
quantum torus, which admits Ore fractions as in
Section~\ref{sec:quantum-seeds}. These inverses are taken with
respect to $\odot_\Sigma$.

For the formal realization we work over the indicated scalars
and send $N(a)$ to $\boldsymbol x^a$. With $D_a=x_a\partial_{x_a}$
the product on formal Laurent series with rational coefficients is
\[
 f *_h g
 =m\exp\!\left(\frac{ch}{2}
            \sum_{a,b}\lambda(e_a,e_b)D_a\otimes D_b\right)
          (f\otimes g),
\]
where $m$ is usual multiplication. On monomials this is
\eqref{frm:eq:based-word}, and distinct monomials are independent
over $k((h))$. On three tensor factors the pairwise differential
operators commute. Both bracketings therefore give the same
exponential, proving associativity.

After removing its leading power of $h$, a nonzero series has a
nonzero rational constant term. Division by this term determines
the coefficients of a right inverse recursively. The same argument
gives a left inverse, which agrees with the right inverse by
associativity. Hence the embedding extends to Ore fractions.
\end{proof}

\subsubsection{Wick contractions with logarithmic derivatives}

In this subsubsection we extend the normalization to fields with
logarithmic derivatives, such as those obtained by Laurent
coefficient extraction. Wick contractions act on the derivative
polynomials by differential operators. We invert them before
applying $\pi$ so that the exact arguments and derivatives remain
available for the operator calculation.

For a fixed exponential in block $r$, $J_r$ denotes its list
of independent linear logarithmic derivatives and $P_r(J_r)$ denotes its
polynomial factor. Inserting $\exp(\xi_r\cdot J_r)$ in the normal
symbol and applying $P_r(\partial_{\xi_r})$ at $\xi_r=0$ generates
the polynomial. The arguments of distinct blocks remain
independent throughout this construction.

\begin{lemma}[Contraction operators on polynomials in logarithmic derivatives]
\label{frm:lem:jet-contractions}
At independent arguments $K_{rs}(\xi_r,\xi_s)$ denotes the ordered
scalar contraction of the generating symbols in blocks $r,s$,
including the zero modes in Weyl order. On the polynomial factors
the contraction and its inverse act by
\begin{equation}\label{frm:eq:jet-wick}
 \mathcal C_{rs}=K_{rs}(\partial_{J_r},\partial_{J_s}),\qquad
 \mathcal C_{rs}^{-1}=(K_{rs}^{-1})(\partial_{J_r},\partial_{J_s}).
\end{equation}
After removing their nonzero constant scalar factors, both operators
act by finite sums on every polynomial. They respect linear relations
among the logarithmic derivatives and commute for distinct ordered pairs on
each fixed collection of normally ordered exponentials.
\end{lemma}
\begin{proof}
The logarithm of $K_{rs}$ differs from $\log K_{rs}(0,0)$ by
terms linear in one auxiliary variable and terms bilinear in both. They come
from pairing the annihilation exponent of factor $r$ with the
creation exponent of factor $s$ and including the Weyl pairing of
the zero modes. For example, the coefficient of the auxiliary variable for
$D_a^k\log Y_i(a)$ in this logarithm is the $k$th Euler derivative
in $a$ of the logarithm of the contraction with $Y_i(a)$.
These derivatives keep the exact arguments of both the screened
fields and the generalized-minor fields.

Multiplication of the generating function by $K_{rs}$ before
Taylor extraction acts on the polynomial factors by the operator
in \eqref{frm:eq:jet-wick}. Its constant term is a unit in the
radial expansion at independent spectral arguments. All other terms lower polynomial
degree, so the inverse series terminates on each polynomial.
The pairings are linear in the oscillator and zero-mode expressions
in each slot and hence respect their linear relations. For fixed
exponentials the differential operators have constant coefficients
in the logarithmic-derivative variables, so they commute even
when two pairs share an index. Lemma~\ref{frm:lem:profiles} now
allows us to work term by term in any finite normally ordered
expression.
\end{proof}

\Needspace{9\baselineskip}
\smallskip
\noindent\textit{Example.}
With one derivative variable $J_1$ in the first factor and none in
the second, the generating contraction has the form
$K(\xi)=K_0e^{A\xi}$, where $K_0=K(0)$ and
$A=\left.\partial_\xi\log K(\xi)\right|_{\xi=0}$. Thus
\[
 \mathcal C P(J_1)=K_0P(J_1+A),\qquad
 \mathcal C^{-1}P(J_1)=K_0^{-1}P(J_1-A).
\]
For $P(J_1)=J_1$, division by $K_0$ alone would leave the extra
term $A$. The translation in the inverse removes it.

For the neutral fields of Section~\ref{sec:screened-section},
$c$ denotes the projection in \eqref{atlas:eq:complement-projection}
onto $M_{\mathrm c}$ along $M_{\mathrm{root}}$ in the lattice
$M$ of weight exponents with their full arguments. This splitting
has a different purpose from \eqref{frm:eq:split}, which separates
the Miura ratios from the auxiliary degree. On each pair of
exponentials the usual Wick contraction factors as
\begin{equation}\label{frm:eq:neutral-contraction-factorization}
             \mathcal C_{\mathrm{ord}}
              =\mathcal C_{\circ}\mathcal C_{\mathrm c}.
\end{equation}
Here $\mathcal C_\circ$ gives the modified neutral contraction of
\eqref{atlas:eq:modified-wick} and $\mathcal C_{\mathrm c}$
restores the contraction between the two components selected by
$c$. Both act on the full derivative polynomials. They commute
and have finite inverses on each polynomial by
Lemma~\ref{frm:lem:jet-contractions}.

\medskip
\noindent\textbf{Evaluation of a screened block.}
A mixed product raises two questions. What is its image in the
quantum torus? Which operator coefficient does it give at specified
arguments? We first compute the image in the torus.

For a screened block $U$ of Section~\ref{sec:screened-section}
with $\pi U\in\mathcal K_v[J]$ we define its \emph{screened
evaluation} by
\[
 \mathscr E_J(U)=N_\Sigma\bigl(\iota_J(\pi U)\bigr),
 \qquad \pi=\rho\SymbolChange .
\]
The change of symbols $\SymbolChange$ acts by its Taylor rule
before $\rho$ discards positive-order field derivatives. To apply
$\Delta_J$ we convert the spectral index $k$ of a discrete weight
to its label $r=-k$. For $f\in\mathcal K_v[J]$ we view the
coefficients in the branch ring $R$ when applying
$\sigma_{\boldsymbol b}$ and in $\mathbb F$ when applying
$N_\Sigma\iota_J$. The same construction works after a common
extension of scalars.

For a screened block $U_r$ we write
$\iota_J(\pi U_r)=\sum_a c_{r,a}X(a)$. For a minor monomial
$N(a_r)$ we put $c_{r,a}=\delta_{a,a_r}$. These conventions
allow us to treat both kinds of blocks in the same product.

\Needspace{12\baselineskip}
\begin{lemma}[Evaluation and consecutive grouping of screened fields]
\label{frm:lem:grouping}
For $s$ ordered blocks as above we remove the contractions between
different blocks by the operators in \eqref{frm:eq:jet-wick}.
We evaluate each screened block by $\mathscr E_J$ and multiply
the resulting fields by $\odot_\Sigma$. The result is
\begin{equation}\label{frm:eq:mixed-word}
 \sum_{a_1,\ldots,a_s}\left(\prod_{r=1}^s c_{r,a_r}\right)
 v^{\frac12\sum_{r<j}\lambda(a_r,a_j)}N(a_1+\cdots+a_s).
\end{equation}
Consecutive representatives from the same section can first be
combined by its product. In particular, for $f,g\in\mathcal K_v[J]$,
\[
 \mathscr E_J\bigl(\sigma_{\boldsymbol b}(f)\star_{\boldsymbol b}
                       \sigma_{\boldsymbol b}(g)\bigr)
  =\mathscr E_J(\sigma_{\boldsymbol b}(f))\odot_\Sigma
   \mathscr E_J(\sigma_{\boldsymbol b}(g)).
\]
\end{lemma}
\begin{proof}
At independent arguments the inverses remove precisely the Wick
contractions between different blocks. Each block retains its
internal contractions and derivative polynomials. For a term
with discrete exponent $\bar m$ the assigned indices determine
$\Delta_J\bar m$, so its pairings with the other exponents are
constant as we differentiate the remaining spectral arguments.
Applying \eqref{frm:eq:based-word} to the evaluated terms gives
\eqref{frm:eq:mixed-word}.

The identity for two representatives follows from
\eqref{atlas:eq:product}, $\pi\sigma_{\boldsymbol b}=\id$ and
Lemma~\ref{frm:lem:miura}. For the intermediate regularized
product $\mu(U,V)$ we use Proposition~\ref{atlas:prop:congruence}.
The inputs belong to $\mathscr S_F^0$ with independent scales
$x_1,x_2$. The remaining arguments of input $j$ and its references
lie in $x_jv^{\mathbb Z}$, and the evaluation at
$b_1,b_2\in bv^{\mathbb Z}$ is allowed by
Definition~\ref{atlas:def:regularized-product}. Then
$\pi(\mu(U,V))=\pi(U)\star\pi(V)$, including for inputs with
logarithmic derivatives. For a longer consecutive group,
bilinearity of the skew form counts every pairing once, inside
the group or with another block.
\end{proof}

\medskip
\noindent\textbf{Operator coefficients with other fields present.}
To compute a prescribed operator coefficient we retain the input
normal symbols with their arguments and positions. In general
$\mathscr E_J(U)$ alone does not determine the contractions of
$U$ with another field. A contraction with a minor field may
involve an infinite product. We use its prescribed radial
expansion or local meromorphic germ. The finite rational pole
bounds for normalized neutral products do not apply in general
to these mixed contractions.

We write $\mathcal R:V_{\rm in}\to V_{\rm out}$ for a linear
operation on a block of normal symbols and $E$ for the space of
the remaining factors. A multilinear operation is regarded as
linear on its tensor input. The ordinary Wick contractions on
$V_{\rm in}\otimes E$ and $V_{\rm out}\otimes E$ are denoted by
$\mathcal C_{\rm in}^{\rm ord}$ and $\mathcal C_{\rm out}^{\rm ord}$.
For separate inputs we include their mutual contractions and
their contractions with the remaining fields. A block already
formed requires only the latter. The same convention applies
to the output.

If $\mathcal R$ changes a spectral index, each contraction and
the projection $c$ of \eqref{atlas:eq:complement-projection}
use the assignment of the space on which they act. We make no
assumption that $c$ commutes with the change of index.

\Needspace{10\baselineskip}
\begin{lemma}[Applying an operation inside a product of fields]
\label{frm:lem:cross-transport}
At independent arguments the operation on the block acts on
the full mixed symbol by
\begin{equation}\label{frm:eq:mixed-transport}
 \widetilde{\mathcal R}=
 \mathcal C_{\rm out}^{\rm ord}(\mathcal R\otimes\id_E)
                 (\mathcal C_{\rm in}^{\rm ord})^{-1}.
\end{equation}
When the intermediate spaces and assignments agree,
$\widetilde{\mathcal R_2}\,\widetilde{\mathcal R_1}
=\widetilde{\mathcal R_2\mathcal R_1}$.
At a prescribed spectral value we apply this rule to the full
germ before extracting coefficients, keeping the other arguments
independent. For consecutive representatives of one section
the resulting coefficients are independent of the bracketing of
the section product at a fixed final assignment.
\end{lemma}
\begin{proof}
The inverse input contraction recovers the specified tensor of
normal symbols. We apply $\mathcal R\otimes\id_E$ and restore
the contractions of the output with the remaining fields. For
successive operations the intermediate contraction operators
cancel in the displayed order,
\[
 \mathcal C_2(\mathcal R_2\otimes\id_E)\mathcal C_1^{-1}
 \mathcal C_1(\mathcal R_1\otimes\id_E)\mathcal C_0^{-1}
 =\mathcal C_2((\mathcal R_2\mathcal R_1)\otimes\id_E)\mathcal C_0^{-1}.
\]
Here $\mathcal C_0,\mathcal C_1,\mathcal C_2$ are the ordinary
contractions for the initial, intermediate and final assignments.

For factors regular in the local coordinate,
\eqref{marked:eq:change} gives the principal and finite parts.
Their positive Taylor coefficients can multiply polar terms
to contribute to the finite part. For a meromorphic multiplier
we use the full Laurent product, including the regular terms of
the symbol that can contribute to the desired coefficient. Radial
expansions are taken coefficientwise in the independent arguments
of the other fields.

For consecutive representatives $\sigma(f_1),\ldots,\sigma(f_k)$
every bracketing gives the same final field
$\sigma(f_1\star\cdots\star f_k)$ by \eqref{atlas:eq:product}.
The output contraction is therefore the same, and the composition
identity proves the last assertion. On overlaps the transitions
$\sigma'\pi$ compose by $\pi\sigma=\id$, so the same argument
applies with the final assignment fixed.
\end{proof}

\Needspace{8\baselineskip}
\begin{lemma}[Contractions between generalized-minor and screened fields]\label{frm:lem:mixed-wick}
For finite mixed products at independent arguments the evaluated
product \eqref{frm:eq:mixed-word} is unchanged by the grouping of
Lemma~\ref{frm:lem:grouping}. For a prescribed operator coefficient,
the same grouping by the section product is compatible with
\eqref{frm:eq:mixed-transport} on the retained normal symbols.
The coefficient is extracted after restoring the contractions
with the remaining factors, including all derivatives of these
contractions.
\end{lemma}
\begin{proof}
Lemma~\ref{frm:lem:jet-contractions} gives the contractions and
their inverses on the derivative polynomials. Applying
Lemma~\ref{frm:lem:grouping} after removal of the contractions
between blocks gives the evaluated product. For the operator
coefficient, Lemma~\ref{frm:lem:cross-transport} gives the
composition rule on the full input and output symbols.
The scalar factors from contractions with generalized-minor
fields remain part of that germ. They need not be rational.
\end{proof}

\subsection{Generalized-minor exchanges and finite mutations}
\label{frm:sec:finite-mutation}

In this subsection we realize a finite sequence of quantum
mutations by normally ordered fields in a common chart. The
auxiliary labels distinguish fields of different degrees. Within
one degree, Lemma~\ref{frm:lem:faithful} distinguishes monomials by
their oscillator exponents. We use this independence to compare
the representatives of Section~\ref{sec:screened-section} with the
fields obtained by substituting Miura ratios.

For the direct limit we enlarge principal intervals. We compare
full charts separately by mutation. On each chain of the fixed spectral component
we fix a base vertex and its field, including its translation.
We assign distinct nonzero arguments within each color. Each $J$ consists of one finite interval per
chain containing its base vertex. These sets are directed by
inclusion, since on each chain two intervals lie in a third.

Over a common scalar field we write $\mathbb T^Q_J$ for the
quantum torus on the principal lattice $L_J$ with its restricted
form. The map $\iota_J$ takes values in this torus. With the chosen
base fields, \eqref{frm:eq:normal} gives a realization
$N^Q_J:\mathbb T^Q_J\to(\mathscr N^Q_J,\odot_J)$.

\Needspace{16\baselineskip}
\begin{theorem}[Generalized minors and quantum mutation]
\label{frm:thm:all-marked}
We work on either branch in finite type. The finite chart $\Sigma$
of the discrete universal $q$-Wronskian retains every nonzero row
of each mutable exchange column, including the frozen rows. Each
initial weight variable has a fixed nonzero argument. These
arguments are pairwise distinct within each color.
\begin{enumerate}
\item \textup{\textbf{Mutation and insertions.}}
The map $N_\Sigma:X(a)\mapsto N(a)$ embeds $\mathbb T_\Sigma$
into $(\mathscr N_\Sigma,\odot_\Sigma)$ and extends to the division
rings of fractions. Every cluster variable reached by finitely
many mutations is represented by a finite linear combination of
the initial normally ordered fields $N(a)$.

For mutation at $k$, with $b_k=b_k^+-b_k^-$, we have
\[
 \begin{aligned}
 N_\Sigma(X'_k)&=N(-e_k+b_k^+)+N(-e_k+b_k^-),\\
 N(e_k)\odot_\Sigma N_\Sigma(X'_k)&=
 \sum_{\epsilon\in\{+,-\}}
 v^{\lambda(e_k,b_k^\epsilon)/2}N(b_k^\epsilon).
 \end{aligned}
\]
The polynomial exchange holds inside a normalized product with
finitely many insertions at independent arguments. On overlaps,
the coefficient identities agree when computed in the same chart
with the same arguments, local coordinates, normalizations and
orders of expansion. These identities persist under
chart inclusions preserving the skew form, splitting, base fields,
arguments and auxiliary shifts.

\item \textup{\textbf{Miura ratios and screened representatives.}}
One finite initial chart suffices for any finite family in
$\mathcal K_v$ and any prescribed finite mutation sequence.
When necessary we include the chart changes of
Section~\ref{frm:sec:bridge} in the sequence. The principal intervals contain the endpoints
of all required Miura ratios. The chart also contains every row
needed for the exchanges.

On the principal intervals specified above the compatible maps
$N^Q_J\circ\iota_J$ give an injective algebra homomorphism
\[
 \mathcal K_v\hookrightarrow
              \varinjlim_J(\mathscr N^Q_J,\odot_J).
\]
In a chart $\Sigma$ containing $J$, for a section
$\sigma_{\boldsymbol b}$ of Theorem~\ref{atlas:thm:main}, the map
\[
 \begin{aligned}
 (\sigma_{\boldsymbol b}(\mathcal K_v[J]),\star_{\boldsymbol b})
    &\longrightarrow (\mathscr N_\Sigma,\odot_\Sigma),\\
 \sigma_{\boldsymbol b}(f)&\longmapsto N_\Sigma(\iota_J(f))
 \end{aligned}
\]
is an injective algebra homomorphism.

\item \textup{\textbf{Mixed operator coefficients.}}
For screened representatives with images in $\mathcal K_v[J]$
we use the independent scales, references and allowed evaluations
of Proposition~\ref{atlas:prop:congruence}. In a product with
minor fields we evaluate the screened blocks by $\mathscr E_J$
and use \eqref{frm:eq:mixed-word}. Combining consecutive blocks
from the same section by $\star_{\boldsymbol b}$ gives the same
evaluated product.

For a prescribed operator coefficient we retain the normal symbols
with their full spectral arguments and logarithmic derivatives.
Formula~\eqref{frm:eq:mixed-transport} applies an operation to a
block and restores its contractions with the other fields.
Successive operations compose when the intermediate spaces and
assignments agree, including for changes of spectral indices.
With the same final assignment the resulting Laurent coefficients
are independent of the bracketing of consecutive section products.
\end{enumerate}
\end{theorem}

\begin{proof}
\textbf{Mutation.}
Lemmas~\ref{frm:lem:based-normal} and~\ref{frm:lem:fractions}
give the embedding and its extension to fractions. The quantum
Laurent property of Theorem~\ref{loc:quantum-upper-bound} expresses
each new cluster variable as a finite Laurent expansion in the
initial generators, including the frozen variables. Applying
$N_\Sigma$ gives a finite sum of normally ordered fields.
Two mutation paths inducing the same rational map give identical
Laurent expansions by injectivity in the division ring.

The two displayed formulas in~(1) follow from
\eqref{quant:mutation} and \eqref{ex:based}. In a longer product
each output exponent has the same pairings with the inserted
monomials on both sides. By \eqref{frm:eq:based-word} the
normalized exchange thus persists with insertions. We form the
complete normalized product before specializing the arguments.
Its derivatives and prescribed Laurent coefficients agree.
A change of arguments acts by substitution on this expression,
with the change of coordinate and normalization applied to the
whole germ. Under an enlargement respecting the old splitting
and fields, each exponent has the same representative and the
skew form restricts to the old form. Hence the products agree.

\smallskip
\noindent\textbf{One finite calculation.}
The given family in $\mathcal K_v$ uses only finitely many ratios.
We enlarge the principal intervals to contain their endpoints.
We include any finite mutation path from a principal or full
chart to the prescribed starting seed. A principal chart already
displays the required vertices. If the full chart lacks some
of them, the mutations and relabelings of
\cite[Corollary~17.1]{CW} move the negative letters beyond
the chosen intervals while retaining the boundary rows.
The resulting chart contains all the required vertices.
We reverse these mutations and relabelings, follow the path
to the starting seed and perform the prescribed sequence.
By~(1) all these maps
act in a common division ring.

As in Section~\ref{sec:quantum-seeds}, we retain $J$, all vertices
mutated in this combined sequence and all rows meeting their
initial columns. We include any further coordinates in the
specified expressions and freeze the retained vertices outside
the mutation set. A row initially zero on all the chosen columns
stays zero there by \eqref{quant:exchange-matrix}. This proves
the finite-chart assertion, with all required frozen factors.

\smallskip
\noindent\textbf{Compatibility on principal intervals.}
For $J\subseteq J'$ we write $j_{JJ'}:L_J\to L_{J'}$ for extension
by zero. The sum of the exponents along each chain identifies
\[
 L_J/\operatorname{im}\Delta_J
      \simeq\bigoplus_C\Z\gamma_C .
\]
Indeed, the successive differences generate the kernel on each
interval and the base vertex maps to its generator $\gamma_C$.
The same identification works for $J'$. In particular $j_{JJ'}$
induces the identity on this common group. The splitting by
base vertices satisfies $j_{JJ'}s_J=s_{J'}$. In
\eqref{frm:eq:split} the exponents of the old ratios are therefore
unchanged and those of the added ratios are zero. Using a common
base vertex on each chain avoids identifying two formerly
independent auxiliary degrees when an interval grows.

By Section~\ref{frm:sec:bridge} the restricted pairing is
unchanged. Thus the maps
\[
 \begin{aligned}
 I_{JJ'}:\mathscr N^Q_J&\longrightarrow\mathscr N^Q_{J'},\\
 N^Q_J(X(a))&\longmapsto N^Q_{J'}(X(j_{JJ'}a))
 \end{aligned}
\]
are injective algebra homomorphisms by \eqref{frm:eq:based-word}.
They act on the same chain sectors with the same base fields
and arguments. Extension by zero composes, so
$I_{J'J''}I_{JJ'}=I_{JJ''}$. In a full chart
containing $J$ with these choices we may fix the auxiliary labels
of the other coordinates at zero. A monomial supported on $J$
preserves those labels and acts there by $N^Q_J$.

By Lemma~\ref{frm:lem:miura}, on $\mathcal K_v[J]$ we have
\[
 I_{JJ'} N^Q_J\iota_J=N^Q_{J'}\iota_{J'} .
\]
Every element of $\mathcal K_v$ has finite Laurent support. Any two elements and
their product can therefore be tested in one larger interval
on each chain. This proves multiplicativity and injectivity in
the direct limit. Only the principal subalgebras enter this
limit. Changes of the surrounding full charts are compared by
the mutation maps in~(1).

Finally $\pi\sigma_{\boldsymbol b}=\id$ and
\eqref{atlas:eq:product} identify the section product with
$\star$. On the image of the section the homomorphism in~(2)
is therefore $N_\Sigma\iota_J\pi$ and is injective.

\smallskip
\noindent\textbf{Mixed products.}
Lemma~\ref{frm:lem:mixed-wick} gives the evaluated product in~(3).
For the exact coefficient we use Lemma~\ref{frm:lem:cross-transport}
on the input and output tensors. Each bracketing gives the same
final representative, hence the same output contraction, even
if the intermediate indices change. This proves~(3).

For integral representatives and regular integral assignments
the evaluated product has the coefficients of the integral torus
product. For the integral section product of
Theorem~\ref{atlas:thm:main}, reduction modulo each power of the
uniformizer gives the corresponding identity on the separated
completion.
\end{proof}

We now invert the nonzero homogeneous elements for the grading
by $\Gamma$. The degree-zero part of this graded localization
is the division ring of fractions of the quantum torus on
$M_\Delta$. Indeed, every homogeneous expression of degree
$\gamma$ is a degree-zero expression times $X(s(\gamma))$,
by \eqref{quant:based}. Conjugation by this unit preserves the
degree-zero torus and hence its division ring. After adjoining
that ring, every nonzero homogeneous expression is invertible
and the component of degree $\gamma$ is the division ring times
$X(s(\gamma))$. Thus inverting the minor coordinates retains
the individual Miura weights, including those that fail a
screening equation.

\subsection{Mutation as a monomial substitution and a conjugation}

In this subsection we compute the pullback of a mutation on an
arbitrary based monomial. Theorem~\ref{frm:thm:all-marked} gives
the new generator. The lattice map $E$ in
\eqref{quant:exchange-form} gives the monomial substitution, and
conjugation by a quantum dilogarithm supplies the remaining factor.

At a mutable position $k$ we write
$b=b_k$, $h=h_k>0$, $Q=v^{h/2}$ and $Y=X(b)$. Here $h$ denotes
the compatibility integer, and $Y$ denotes a chart monomial.
In particular $Y$ is distinct from the weight field $Y_i(z)$.
The column $b$ pairs trivially with every lattice generator except
$e_k$. Thus for $c=\sum_j c_j e_j$ compatibility gives
\[
 YX(c)=Q^{2c_k}X(c)Y.
\]
The \textbf{formal quantum dilogarithm} \(\Psi_Q(y)\) used in quantum mutation
\cite{FGensemble} is the unique
formal series with constant term one that satisfies
\[
 \Psi_Q(Q^2y)=(1+Qy)\Psi_Q(y).
\]
Its coefficients are rational in \(Q\) when \(Q\) is an indeterminate.
For \(|Q|<1\) it is also given by the product
\(\prod_{n\geq 0}(1+Q^{2n+1}y)^{-1}\).
We use the difference equation to obtain the rational conjugation formula.

For this conjugation we work over the generic scalar field containing
the fixed roots of $v$ required by \eqref{quant:based}, so that
$Q=v^{h/2}$ is generic. We use the algebra of formal sums of based monomials
whose supports lie in a finite union of translates of
$\mathbb Z_{\ge0}b$ in $L$. Multiplication is given coefficientwise
by \eqref{quant:based}. Since $h>0$ implies $b\ne0$, each product
coefficient is a finite sum. This formal-series extension contains
the torus and the invertible series $\Psi_Q(Y)$.

\Needspace{16\baselineskip}
\begin{proposition}[Quantum dilogarithm formula for mutation]
\label{quant:dilog-conjugation}
For $E e_k=-e_k+b^-$ and $E e_j=e_j$ for $j\ne k$ the primed
torus has skew form $\lambda'=E^{\mathsf T}\lambda E$.
The pullback of mutation sends
\[
 X'(a)\longmapsto \mathcal K_k(X(Ea)),\qquad
 \mathcal K_k=\operatorname{Ad}(\Psi_Q(Y)^{-1}).
\]
This conjugation in the formal series algebra acts rationally
on each unprimed monomial. For $c\in L$ and $m=c_k$ we have
\[
 \mathcal K_k(X(c))=X(c)
 \begin{cases}
 \displaystyle\prod_{j=1}^{m}(1+Q^{2j-1}Y)^{-1}, &m>0,\\[4pt]
 1, &m=0,\\[3pt]
 \displaystyle\prod_{j=1}^{-m}(1+Q^{1-2j}Y), &m<0 .
 \end{cases}
\]
\end{proposition}

\begin{proof}
Moving a power of \(Y\) past \(X(c)\) gives
\(F(Y)X(c)=X(c)F(Q^{2m}Y)\) for any formal power series \(F\).
Conjugation therefore multiplies \(X(c)\) on the right by
\(\Psi_Q(Y)/\Psi_Q(Q^{2m}Y)\). Iterating the difference equation
forward for \(m>0\) and backward for \(m<0\) gives the two finite
products. Both the conjugation and its inverse act rationally on
the torus generators.

The monomial substitution pulls back the commutation form to
\(E^{\mathsf T}\lambda E\). For \(j\ne k\) the \(k\)-coordinate of
\(Ee_j\) is zero, so conjugation fixes the corresponding generator.
For $c=Ee_k$ we have $m=-1$. Since $\lambda(c,b)=h$,
equation~\eqref{quant:based} gives $X(c)Y=QX(c+b)$. Hence
\[
 \mathcal K_k(X(Ee_k))
   =X(-e_k+b^-)(1+Q^{-1}Y)
   =X(-e_k+b^-)+X(-e_k+b^+).
\]
These are exactly the two exchange monomials, with the normalization of \eqref{quant:based}. A frozen coordinate contributes to \(b^\pm\) by the same formula, although it is never itself mutated.
\end{proof}

\subsection{The Hamiltonian flow in classical mutation}

In this subsection we identify the conjugation part of the classical
mutation with a Hamiltonian flow in logarithmic chart coordinates.
The monomial substitution is the same as in the quantum mutation.
We specialize the rational action of
Proposition~\ref{quant:dilog-conjugation} at $v^{1/2}=1$, keeping
the assigned spectral arguments fixed. All three cases
give the same formula $X(a)(1+Y)^{-m}$ with $m=a_k$. This calculation
requires no specialization of the series $\Psi_Q$ itself.

Dividing the commutator by $v-1$ before specialization gives
\[
 \{X(a),X(c)\}=\lambda(a,c)X(a)X(c).
\]
On the original chamber chart $\lambda=-2\Lambda^{\rm I}$,
so this bracket is $-2$ times the geometric bracket of
Section~\ref{sec:minor-kernels}. The Hamiltonian
\[
 H(Y)=h^{-1}\operatorname{Li}_2(-Y),\qquad
 Y\frac{dH}{dY}=-h^{-1}\log(1+Y),
\]
is a formal function near \(Y=0\), where
$\operatorname{Li}_2(x)=\sum_{r\ge1}x^r/r^2$ is the dilogarithm.
From \(\{Y,X(a)\}=hmYX(a)\) we obtain
\(\{H,X(a)\}=-m\log(1+Y)X(a)\). Since \(Y\) is constant along
the flow, the time-one map multiplies \(X(a)\) by
\((1+Y)^{-m}\), as required. The spectral arguments have remained fixed throughout
this calculation. We next examine the dependence on these
arguments in rank one.

\Needspace{9\baselineskip}
\subsection{Spectral arguments in the rank-one exchange of principal minors}
\label{frm:sec:rank-one-contact}

The normalized product realizes the sum of the two exchange
terms. How can we recover the two terms separately? In this
subsection we retain the contractions in the rank-one operator
product $Q(u)T(w)$. One neighbor comes from a simple pole.
To recover the other we subtract the full contribution of the
singular summand to the finite part. This calculation starts with
a formal expansion at $w/u=0$. Evaluating its scalar factors at
the exchange arguments requires their meromorphic continuation.
We then vary the argument of the current while keeping its
discrete label fixed.

In rank one $p=q/t$. We write $Q(u)=Q_1^{\mathrm d}(u)$ for
the field \eqref{frm:eq:dressed} with shift $s_1=p$, and
$Y=Y_1=p^{-1}B_1$. On the momentum sector $\F_\mu$ we write
$\lambda=2(\omega_1,\mu)$, so $Y_1^0=\kappa_0=p^{-1}q^\lambda$.
The auxiliary chain translation preserves Heisenberg momentum.
The two summands of the screened current
$T(w)=Y(w)+:\!Y(p^{-2}w)^{-1}\!:$ give the normal products
\[
 H_+(u,w)=:\!Q(u)Y(w)\!:_{\mathrm W},\qquad
 H_-(u,w)=:\!Q(u)Y(p^{-2}w)^{-1}\!:_{\mathrm W}.
\]
By the shifted ratio identity \eqref{frm:eq:ratio},
$H_\pm(u,pu)=Q(p^{\pm2}u)$. To separate the two values in
the operator product we compute their scalar contractions.
The rank-one pairing in \eqref{quant:yy} contains the factor
$(p^n+p^{-n})^{-1}$. The exponent of $Q(u)$ supplies
$(p^{-n}-p^n)^{-1}$, so the combined denominator is
$p^{-2n}-p^{2n}$. With $x=w/u$, normal ordering gives
\[
 \begin{aligned}
 Q(u)T(w)&=F(x)H_+(u,w)+F(p^{-2}x)^{-1}H_-(u,w),\\
 \log F(x)&=\sum_{n>0}
 \frac{(q^n-q^{-n})(t^n-t^{-n})}{n(p^{-2n}-p^{2n})}x^n .
 \end{aligned}
\]
For these evaluations we specialize to complex $q,t\ne0$ with
$|p|>1$. With $a=qt$, the series at zero gives the product
\[
 F(x)=\prod_{r\ge0}
 \frac{(1-ap^{-2-4r}x)(1-a^{-1}p^{-2-4r}x)}
      {(1-p^{-1-4r}x)(1-p^{-3-4r}x)}.
\]
The product converges locally uniformly away from its poles.
The nonresonance
conditions used at the two spectral values are
\[
 a\notin\{p^{\pm(1+4r)}:r\ge0\},\qquad
 a\notin\{p^{\pm(3+4r)}:r\ge0\}.
\]
At $x=p$ just one denominator factor vanishes. The first condition
prevents cancellation by a numerator factor, so the pole is simple.
At $x=p^{-1}$ the denominator is nonzero for $|p|>1$, and the second
condition ensures that the numerator is nonzero as well.

We hold $u$ fixed and use the local coordinate $\zeta=1-x/p$.
In this coordinate $F(x)=c_{-1}\zeta^{-1}+c_0+O(\zeta)$.
We denote the coefficients of $\zeta^{-1}$ and $\zeta^0$ in
$Q(u)T(w)$ by $P_{-1}$ and $P_0$, respectively. Only the first
summand has a pole. Since
$w=pu(1-\zeta)$, its normally ordered factor has expansion
\[
 H_+(u,w)=Q(p^2u)
    -\zeta\,\left.w\partial_w H_+(u,w)\right|_{w=pu}
    +O(\zeta^2).
\]
The pole therefore contributes a derivative to the finite part.
Comparing the two coefficients gives
\[
 \begin{aligned}
 Q(p^2u)&=c_{-1}^{-1}P_{-1},\\
 Q(p^{-2}u)&=F(p^{-1})\left(
 P_0-c_0Q(p^2u)
 +c_{-1}\left.w\partial_w H_+(u,w)\right|_{w=pu}\right).
 \end{aligned}
\]
The second line subtracts the entire contribution of the first
summand to $P_0$. With an insertion at an independent spectral
argument each term carries its own contraction with the inserted
field. In the finite part we then differentiate $H_+$ together
with that contraction.

\Needspace{9\baselineskip}
To identify the exchange terms on the $t=1$ branch we use the
quiver numbering $Q_n=\widehat Q_{1,2n}$ of
Section~\ref{sec:minor-kernels} and put $u=p^{-2n}z_0$.
The polar coefficient recovers $Q(p^2u)$ representing $Q_{n-1}$,
and the corrected finite part recovers $Q(p^{-2}u)$ representing
$Q_{n+1}$. With $v=\nu^{-2}$ the two scalars in \eqref{ex:based}
give the representative
\[
           \nu^{-1}Q(p^2u)+\nu Q(p^{-2}u)
\]
of the right-hand side of the exchange.

The evaluated scalar factors and Laurent coefficients are
meromorphic germs on any parameter domain satisfying both
nonresonance conditions.
For example, at $(q,t)=(4,2)$ the first condition holds but
$F(p^{-1})=0$. Thus simplicity of the pole alone does not suffice
to recover the second neighboring minor.

Exponentiating the logarithmic series coefficient by coefficient shows
that the Taylor coefficients of $F(x)$ at $x=0$ belong to $\C(q,t)$.
The value $F(p^{-1})$ can lie outside that field. For a fixed generic
real $p>1$, this value vanishes at $a=p^{\pm(3+4r)}$ for $r\ge0$ and is
nonzero elsewhere. Substituting $q=pt$ produces infinitely many
zeros in $t\in\C^\times$, which rules out a nonzero rational function.
Thus the realization of generalized minors uses meromorphic germs
alongside the finite rational contraction factors of neutral root
expressions.

For the comparison at $t=1$ we use the Taylor expansion of $F(x)$
at $x=0$. Indeed, at $t=1$ we have $a=p$,
which the first nonresonance condition excludes at the pole.
The first Taylor coefficient at $x=0$ is regular at $t=1$ for
generic $q$. We keep $Q(u)$ fixed and replace $w$ by $\alpha w$
in the screened block $T(w)$. The $t=1$
branch admits $\alpha=1$ and $\alpha=t^{-1}$ at the
same assigned spectral index. For the summand containing $H_+$
the contraction becomes $F(\alpha x)$.
The linear term of $\log F(x)$ gives
\[
 [x]\bigl(F(t^{-1}x)-F(x)\bigr)
  =(t^{-1}-1)\frac{(q-q^{-1})(t-t^{-1})}{p^{-2}-p^2}
  =(t-1)^2\frac{2q}{q^2+1}+O((t-1)^3).
\]
The inverse contraction in \eqref{frm:eq:jet-wick} must
therefore use the assigned argument. With
$D_\alpha=\alpha\partial_\alpha$, $F_\alpha=F(\alpha x)$ and
$H_\alpha=H_+(u,\alpha w)$ we have
\[
 D_\alpha H_\alpha
   = F_\alpha^{-1}D_\alpha(F_\alpha H_\alpha)
     -(D_\alpha\log F_\alpha)H_\alpha .
\]
The second term removes the derivative of the contraction, as in
the example following Lemma~\ref{frm:lem:jet-contractions}.
Restoring the contraction at the new argument by
\eqref{frm:eq:mixed-transport} recovers the displayed change
in the scalar coefficient. Thus two assignments with the same
discrete index can give different operator coefficients.

\subsection{Comparison with prescribed generalized-minor fields}
\label{frm:sec:prescribed}

In this subsection we compare the fields constructed above with
independently prescribed fields for the same discrete universal
$q$-Wronskian coordinates. The auxiliary translations and the
chart exponents give part of the data. As the rank-one calculation
shows, we also need the full arguments and oscillator coefficients.
We give a finite test along a prescribed variation, and then show
how the oscillator coefficients can force endpoint shifts
incompatible with the Miura chain.

On a fixed logarithmic branch we form a common list of terms
from the two expressions. In one input sector we collect terms
with the same output sector and oscillator exponent, including
scalar zero-mode factors in their coefficients. We expand each
derivative polynomial in independent linear forms. We call the
exponential times one resulting derivative monomial a \emph{column}.
For a monomial variation $z_s=a_s x^{h_s}$ with $a_s\ne0$ and
$h_s\in\Z$, we collect at the generic point of the curve.
Two columns can agree at a particular point and still be independent
along the curve.

\Needspace{12\baselineskip}
\smallskip
\noindent\textit{Example.}
In a fixed momentum sector we put $G(z)=\varkappa_i^{-1}B_i(z)$.
On the highest vector, the constant term and the coefficient
of $y_i[-1]$ in the creation variables give the two tests $1,z$.
For the columns $G(x)$ and $G(1)$ their matrix is
\[
 A(x)=\begin{pmatrix}1&1\\ x&1\end{pmatrix},
 \qquad \det A(x)=1-x .
\]
For $a(x)G(x)+b(x)G(1)$ the tests give $a+b$ and $xa+b$.
Subtracting the first from the second gives $(x-1)a(x)$. Recovering $a$ through a given
order at $1$ therefore uses one additional Taylor coefficient.
If both arguments are $x$, only the sum $a+b$ can be recovered,
regardless of how many Taylor coefficients we use.

The extra order in the example is the vanishing order of the
determinant. The following proposition gives a general bound.
In part~(2) the unknown scalar coefficients must be rational in
$x$. Known meromorphic factors may be included in the columns
when the resulting columns satisfy the stated conditions.

\Needspace{19\baselineskip}
\begin{proposition}[Comparison in the localized generalized-minor algebra]
\label{frm:prop:recognition}
We compare two candidate fields for a finite Laurent expression in
a common chart.
\begin{enumerate}
\item \textup{\textbf{Assigned arguments.}}
The two fields are finite sums of normally ordered exponentials
with polynomial factors in logarithmic derivatives. They agree
if and only if in every input sector their scalar coefficients
agree in the common list of columns collected at the assigned
arguments.

\item \textup{\textbf{A prescribed monomial variation.}}
In a fixed input sector the prescribed columns
$\mathcal B_1(x),\ldots,\mathcal B_N(x)$ are linearly independent
over the field of meromorphic functions on a connected domain of
the curve. Their matrix coefficients are meromorphic there. The unknown
scalar coefficients are rational in $x$, with numerator degrees
at most $d$ and denominator degrees at most $e$.

For $N>0$ there exist Fock matrix coefficient functionals
$\ell_1,\ldots,\ell_N$ such that
\[
 A(x)=\bigl(\ell_i(\mathcal B_j(x))\bigr)_{i,j=1}^N,\qquad
 \det A(x)\not\equiv0 .
\]
At any nonzero point $b$ of the domain where the fields and columns
are regular, we put $r_b=\operatorname{ord}_b\det A$. The Taylor
coefficients of the $N$ tests on each field through order
$d+e+r_b$ determine all its scalar coefficients along the curve
and hence their Laurent expansions. If a common denominator is
known and the cleared degrees are at most $d$, order $d+r_b$
suffices.

\item \textup{\textbf{Fractions.}}
The same test applies after both expressions are multiplied
on the same side by a common Ore denominator, provided the
resulting finite expressions satisfy the preceding hypotheses.
At specialization the evaluation must extend to the chosen
localization.
\end{enumerate}
\end{proposition}
\begin{proof}
At the specified arguments Lemma~\ref{frm:lem:profiles} separates
the exponentials and their derivative monomials after collection.
This proves~(1). The same argument at the generic point of the
curve gives the independence required in~(2) for the collected
columns. Fock matrix coefficients separate the span of the columns,
so their restrictions span its dual. We may therefore choose $N$
of them with $\det A\not\equiv0$. The empty list needs no test.
Otherwise $r_b$ is finite and nonnegative, even when $A(b)$ is
singular.

We write $h,h'$ for the vectors of scalar coefficients of the
two fields. Agreement of the tested Taylor coefficients through
order $d+e+r_b$ means that $A(h-h')$ vanishes to order at least
$d+e+r_b+1$. Multiplication by the regular adjugate of $A$ gives
the same bound for $(\det A)(h-h')$. Thus
$\operatorname{ord}_b(h_j-h'_j)\ge d+e+1$ for every $j$.
For $h_j=p/q_0$ and $h'_j=p'/q'_0$, multiplication by $q_0q'_0$
can only increase this order. The polynomial $pq'_0-p'q_0$ has
degree at most $d+e$ and hence vanishes identically. This also
covers zeros of the denominators at $b$.

For reconstruction, $A^{-1}$ has pole order at most $r_b$
at $b$. Thus the given tests recover each scalar Laurent expansion
through order $d+e$, including all negative powers. Matching the
product of this expansion and a polynomial denominator with a
polynomial numerator through that order gives a finite linear
system. A solution with nonzero denominator exists by hypothesis.
The degree argument gives uniqueness of the rational function.
For a known common denominator we first clear it and recover
the resulting polynomials through order $d$.

The reconstruction is for one input sector. If the momentum
parameters are kept as symbols, the argument works over the
corresponding coefficient field provided the independence and
degree bounds hold there. The test recovers only the restricted
list. For recovery in several independent arguments one also
needs a substitution separating the data, as in
Lemma~\ref{marked:lem:mixed-radix} for bounded polynomials.

For~(3) we use the normalized product on the chosen side to
clear the common denominator, including every external contraction
in \eqref{frm:eq:whole-gauge}. We apply the test to the resulting
finite expressions and cancel the denominator wherever it remains
invertible.
\end{proof}

Two assignments can agree on all Miura ratios while differing
on individual minors. We therefore compare the initial fields
themselves. The exchanges then propagate the comparison.

\Needspace{10\baselineskip}
\begin{corollary}[Agreement of initial fields on overlaps of generalized-minor charts]
\label{frm:cor:pinned-overlap}
In a common localization for $\odot_\Sigma$ we consider two
assignments with the same initial fields, arguments and
normalization. If they satisfy the same polynomial exchanges
along a finite mutation path and every old variable is invertible
there, the two assignments agree at every step. Equality persists
under the same normalized insertions and prescribed coefficient
extractions wherever defined. Initial classical symbols and the
neutral Miura fields alone need not determine the initial
minor fields.
\end{corollary}
\begin{proof}
Multiplying the polynomial exchange on the left by the inverse
of the old variable determines the new representative from the
two exchange monomials. Induction gives equality along the path.
With common spectral arguments the normalized product and
coefficient extraction of Theorem~\ref{frm:thm:all-marked}
preserve this equality in the presence of the other fields.

To see the freedom in the initial fields, we use
$\lambda_{\rm h}:L\to P$ of Section~\ref{frm:sec:fields}.
It vanishes on the exponent of each Miura ratio and on every
mutable exchange column by \cite[Lemma~20.13]{CW}. If $R$
is the local coefficient ring of the branch and $\mathfrak m_R$
its maximal ideal, then for any character
$\chi:P\to 1+\mathfrak m_R$ the assignment
\[
                    N(a)\longmapsto\chi(\lambda_{\rm h}(a))N(a)
\]
preserves $\odot_\Sigma$ and rescales both terms of each
homogeneous exchange by the same factor. It specializes to the
identity and acts trivially on the Miura torus and its screened
subalgebra. If $\chi$ is nontrivial on a minor's weight, its field changes.
\end{proof}

\Needspace{16\baselineskip}
\begin{lemma}[An obstruction from incompatible spectral shifts]
\label{frm:lem:undressed}
A scalar shift $\beta_i\ne0$ satisfies
$\beta_i^n\ne\beta_i^{-n}$ for every $n>0$. A field of color
$i$ shifting the auxiliary degree has oscillator exponent
\[
 \sum_{n\ne0}\frac{y_i[n]}{\beta_i^{-n}-\beta_i^n}z^{-n}.
\]
If the normally ordered ratio of two copies at $u,w$ has the
oscillator part of $Y_i(z)$, then $u=\beta_i z$ and
$w=\beta_i^{-1}z$. Such fields cannot realize a chain with
shared endpoints and consecutive Miura centers in ratio $s_i^2$
when $s_i^2$ differs from both $\beta_i^2$ and $\beta_i^{-2}$.
\end{lemma}
\begin{proof}
The coefficients of the modes of degrees one and two give
\[
 (z/u)-(z/w)=\beta_i^{-1}-\beta_i,\qquad
 (z/u)^2-(z/w)^2=\beta_i^{-2}-\beta_i^2 .
\]
The first difference is nonzero. Dividing the second difference
by the first gives the sum $\beta_i^{-1}+\beta_i$. The sum and
difference force $u=\beta_i z$, $w=\beta_i^{-1}z$. Along a chain
with consistently oriented ratios the shared endpoint forces
consecutive centers to be related by $\beta_i^2$ or its inverse,
according to the orientation. Scalar rescaling leaves both
oscillator coefficients unchanged.
\end{proof}

For example, $\beta_i=q_i$ gives centers in ratio $q_i^2$.
On the $t=1$ branch, before specialization, the choice $s_i=q_i/t$
gives the ratio $q_i^2t^{-2}$ between successive centers.
The denominators in
\eqref{frm:eq:dressed} realize these shifts.
Proposition~\ref{frm:prop:recognition} compares prescribed fields
with the resulting representatives at their exact arguments.

Theorem~\ref{frm:thm:all-marked} gives the exchanges for the
fields constructed here. Lemma~\ref{frm:lem:undressed} shows why
a prescribed field with the same auxiliary degree may fail even
the Miura ratio equation. In Section~\ref{sec:exchange} we ask
when prescribed screened currents satisfy the exchange relations
with their specified arguments and normalizations.

\section{Prescribed currents, quantum exchanges and the folded \texorpdfstring{$T$}{T}-system}\label{sec:exchange}

In this section we compare prescribed currents with the fields
chosen by a section of the discrete projection. In
Section~\ref{sec:screened-section} we constructed such a section
$\sigma_{\boldsymbol b}$, which assigns to each $f\in\mathcal K_v$
a screened field representing $f$.
Theorem~\ref{frm:thm:all-marked} then gave a realization of the
generalized minors of discrete universal $q$-Wronskians.
Here the arguments and normalization of a field $W$ are prescribed
in advance. If $\pi(W)=f$, when does $W$ agree with
$\sigma_{\boldsymbol b}(f)$ as a field?

The distinction is visible even for a single argument. On the
$q=1$ branch, $z$ and $q^2z$ have the same discrete index. For
$q=e^{\hbar/2}$, changing $z$ to $q^2z$ acts on a field by
$\exp(\hbar z\partial_z)$. The first derivative can therefore
distinguish two representatives of the same discrete element.
Such shifts occur in the terms of a cluster exchange.

For comparisons on the $t=1$ branch we impose the $Q_i^+$ equations
for every $i$. On the $q=1$ branch we impose the $Q_i^-$ equations.
When a pole estimate uses both specializations, we apply the two
families separately to the same doubly screened inputs.

We first relate the two orders of multiplication in $\mathcal K_v$
to the polar coefficients of a current product. On the $t=1$ branch
we give a criterion for prescribed products to satisfy the root
and layer relations. On the $q=1$ branch we compute both terms
of the folded $T$-system, first for length one and then for every
fusion length. These identities concern the fused currents themselves.

To compare a prescribed product with quantum cluster multiplication
in every finite chart, we also need to reorder other pairs of
currents. We study the higher poles that enter this comparison
in types $E_7$ and $E_8$ and then state a criterion for the
full family of prescribed currents. We conclude by verifying
both comparison criteria for a product of Miura currents in
type $A$.

\subsection{Laurent-polynomial parts and polar coefficients}

In this subsection we express the difference between two ordered
products in terms of the poles of a single meromorphic product.
We need all orders of each principal part, since a change of
normalization or the insertion of an additional field can mix them.

For the product $\widehat W(x)$ of \eqref{atlas:eq:widehat-word}
in the changed normal symbols, $x$ is the ratio of the second
remaining spectral argument to the first. We use the Laurent-polynomial
extraction of Definition~\ref{def:laurent-extraction} in two coordinates,
\[
 L_x^\infty f=L_x f,\qquad
 L_x^0 f=\left.L_y\bigl(f(y^{-1})\bigr)\right|_{y=x^{-1}} .
\]
Both operations fix Laurent polynomials. On rational functions
regular at both endpoints they give the values at $\infty$ and
$0$, respectively.
At $x=\gamma\ne0,\infty$ the full principal part is
$\sum_{r\ge1}P_{\gamma,r}(1-x/\gamma)^{-r}$. Each coefficient is a
normal symbol and includes the derivatives of
the change of symbols described in Section~\ref{atlas:sec:gauge}.

An insertion at an independent argument can introduce new poles
in $x$. Such an insertion is part of the product. The
auxiliary fields in Lemma~\ref{marked:lem:physical-extraction} test
an extraction whose pole set has already been specified.

\begin{proposition}[Polar coefficients and the two orders of multiplication]
\label{atlas:prop:two-regular}
For the pair product $\widehat W(x)$, the sum over all finite nonzero
poles $\gamma$ and all orders $r$ of their principal parts satisfies
\begin{equation}\label{atlas:eq:two-regular}
 (L_x^0-L_x^\infty)\widehat W(x)
 =\sum_{\gamma,r}P_{\gamma,r}.
\end{equation}
After any allowed argument evaluation, the inverse change of
symbols gives an identity of screened fields. For the two fundamental
inputs, $\bar E_a$ denotes the discrete exponent array of the
highest monomial $E_a$. We write $F_a=F_v([\bar E_a])$ and
$\omega=\Omega(\bar E_1,\bar E_2)$. Applying the projection
$\rho=\pi\circ\SymbolChange^{-1}$ on the changed symbols gives
\[
 \rho\bigl((L_x^0-L_x^\infty)\widehat W\bigr)
   =v^{-\omega/2}F_1\star F_2-v^{\omega/2}F_2\star F_1 .
\]
Each ordered product has thus been divided by its highest coefficient.

For a finite additional product \(\mathcal V\) at
generic independent input scales \(\boldsymbol Z_{\rm ext}\), the
complete product in its common highest-monomial normalization is
\(\widehat W_{\mathcal V}(x)\), and its full polar
coefficients are \(P^{\mathcal V}_{\gamma,r}\). Then
\[
 (L_x^0-L_x^\infty)\widehat W_{\mathcal V}(x)
 =\sum_{\gamma\in S_{\mathcal V}}\sum_{r\ge1}
 P^{\mathcal V}_{\gamma,r},
\]
where \(S_{\mathcal V}\) is the set of all finite nonzero
poles in \(x\) of that complete product, including poles from
contractions with \(\mathcal V\). At each original pair divisor \(\gamma\),
formula \eqref{marked:eq:change} gives each polar coefficient
\(P^{\mathcal V}_{\gamma,r}\) by applying the insertion and the
change of normalization to the original principal part. The identities retain every
prescribed subsequent regular or Laurent restriction in the input arguments.
\end{proposition}

\begin{proof}
Both endpoint operations fix Laurent polynomials, so their
difference depends only on the principal parts. A single term
\((1-x/\gamma)^{-r}\) has zero Laurent-polynomial part at infinity.
In the coordinate \(y=x^{-1}\) it becomes
\((y/(y-\gamma^{-1}))^r\), whose Laurent-polynomial part is one.
Thus every order of every principal part contributes its coefficient
once. Partial fractions of each finite-energy matrix coefficient,
together with the uniform finite pole bound, give
\eqref{atlas:eq:two-regular}. For \(\widehat W_{\mathcal V}\) we
apply the same calculation over the field \(K(\boldsymbol Z_{\rm ext})\)
of the additional input scales. The partial fractions then include
the poles introduced by the inserted fields.

Screening and allowed evaluations follow from
\eqref{e:allpoles} and Lemma~\ref{atlas:lem:local-extraction}.
For the uninserted pair the two projected terms follow from
the endpoint calculation of Section~\ref{atlas:sec:words}, in
the orders $(1,2)$ at zero and $(2,1)$ at infinity.
At a fixed original pair divisor, the added input scales
are independent, and Lemma~\ref{ex:context-regular} preserves
the bound after cancellations. Lemma~\ref{ex:normal-cov}
then gives the full local coefficient, including derivatives
of the cross contractions and normalization. Finally the
displayed equalities hold before any restriction of the input arguments.
Their prescribed regular evaluations or ordered Laurent
expansions remain equal.
\end{proof}

\subsection{The \texorpdfstring{\(t=1\)}{t=1} branch and the Serre relations}

In this subsection we use the root and layer presentation of
$\mathcal K_v$ associated with the \(t=1\) branch to test a prescribed family of currents. The
presentation supplies the relations, and the operator test uses the
chosen spectral arguments and normalization. For the cubic relation on an
edge, the leading products cancel. The remaining test involves one
dominant exponential and its full logarithmic-derivative coefficient.

We use $t=e^{\eta/2}$ and $R_+=\mathbb C(q)[[\eta]]$ on the
\(t=1\) branch. The generators are indexed by simple roots of
a simply laced root system and by integer layers. To specify
their spectral labels, we use a height function on the
\emph{unfolding} of $\mathfrak g$, that is, a simply laced Dynkin
diagram $\Delta$ equipped with an automorphism $\varsigma$.
In simply laced type we use the original
diagram with the identity automorphism. For $B_n,C_n,F_4,G_2$
we use $A_{2n-1},D_{n+1},E_6,D_4$, respectively, with the diagram
reflection in the first three cases and triality in $D_4$.
On the $t=1$ branch the orbit $\bar a$ of a vertex $a$ of
$\Delta$ has cardinality $d_{\bar a}$.

We use the height datum of Definition~\ref{loc:height-datum}.
The resulting $Q$-datum $(\Delta,\varsigma,\xi)$ assigns a spectral
label $\ell(\beta,r)$ to each positive root $\beta$ of $\Delta$ and
each integer $r$ \cite[\S2]{FOdata}. The labels for a fixed $r$
form a \emph{layer}. We number the layers by the duality action
of \cite[(3.8) and Section~10]{FHOO}. With $H=r_{\mathfrak g}h^\vee$
and $i^*$ defined by $w_0\omega_i=-\omega_{i^*}$, we have
\[
 \ell(\beta,r)=(i,p)\quad\Longrightarrow\quad
 \ell(\beta,r+1)=(i^*,p+H).
\]
Thus the spectral index $k=-p$ decreases by $H$ in passing
to the next layer.

The highest monomial of the fundamental element at $\ell(\beta,r)$
has degree $(-1)^r\beta$. We call this degree its \emph{$Q$-weight}
and extend it additively to products. In the adapted word of
Section~\ref{atlas:sec:reduced-charts} the label
$(\bar i_a,r_a)$ is $\ell(\beta_a,0)$.

\noindent\textit{Example.}
In Example~\ref{ex:adapted-A2} the three roots
$\alpha_1,\alpha_1+\alpha_2,\alpha_2$ have labels
$(1,2),(2,1),(1,0)$ in layer zero. Both simple roots give
fundamental elements of color $1$. At the last position the
fundamental label gives $X'_1$ with highest monomial $Y_{1,0}$,
whereas the minor $X_3$ has highest monomial $Y_{1,0}Y_{1,2}$.

The simple-root labels in the layers give the presentation of
\cite[Definition~10.3 and Theorem~10.4]{FHOO} after we rename the
parameter $v$ and extend the coefficient field. The symmetric root
form for $\Delta$ is normalized by $(\alpha_a,\alpha_a)=2$.

\Needspace{5\baselineskip}
\begin{proposition}[Root and layer presentation]
\label{ex:root-layer-source}
The algebra $\mathcal K_v$ on the \(t=1\) branch over
$\mathbb C(q)((\eta))$, with $v=t^{-1}$, has generators
$x_{a,r}$ indexed by the vertices $a$ of $\Delta$ and layers
$r\in\mathbb Z$. The generator $x_{a,r}$ is the fundamental element at the spectral label assigned by the Q-datum to
$(\alpha_a,r)$. In one layer, distinct nonadjacent generators commute,
and every ordered adjacent pair $a\sim b$ satisfies
\[
 x_{a,r}^{\star2}\star x_{b,r}
 -(v+v^{-1})x_{a,r}\star x_{b,r}\star x_{a,r}
 +x_{b,r}\star x_{a,r}^{\star2}=0.
\]
Between consecutive or more distant layers, the relations are
\begin{align}
 x_{a,r}\star x_{b,r+1}
 &=v^{-(\alpha_a,\alpha_b)}x_{b,r+1}\star x_{a,r}
      +\delta_{ab}(1-v^{-2})\,1,\label{ex:boson}\\
 x_{a,r}\star x_{b,l}
 &=v^{(-1)^{r+l}(\alpha_a,\alpha_b)}
      x_{b,l}\star x_{a,r},\qquad l>r+1.\label{ex:distant}
\end{align}
These are all the defining relations.
\end{proposition}

We write $X_{a,r}$ for the fundamental current at the prescribed
two-parameter spectral argument assigned to the label of $x_{a,r}$. Two choices of spectral argument,
such as $T_i(t^m z)$ and $T_i(z)$, can have the same reduction
at $t=1$ and different Taylor coefficients in $\eta$. We therefore
compare the currents at their exact arguments.

There is one inhomogeneous relation in this presentation.
For $a=b$ in \eqref{ex:boson} the two highest products cancel,
and the difference must be precisely $(1-v^{-2})\,1$. A simple
zero of its scalar coefficient at $\eta=0$ allows a choice of
normalization. To keep the original currents, we also check
the value of that coefficient. For the homogeneous relations
it suffices to test vanishing. Appendix~\ref{st:binary} gives
the support tests, and Proposition~\ref{bin:boson} computes the
leading scalar at the dual separation under the stated root
multiplicity hypotheses.

\subsubsection{The coefficient that tests the Serre relation}

In this subsubsection we isolate the dominant coefficient that
determines the cubic relation. We first prove integrality and control
the support of the divided commutator. We then express it through the fundamental current associated with a root of height two, including the derivative
terms that enter the cubic test.

For an edge $a\sim b$ in layer $r$ we write $x=x_{a,r}$,
$y=x_{b,r}$ and $\alpha=\alpha_a+\alpha_b$. The fields
$X=X_{a,r}$, $Y=X_{b,r}$ and $Z=X_{\alpha,r}$ correspond to the
labels of $\alpha_a,\alpha_b$ and $\alpha$ in this layer.
We write $m_a,m_b,m_\alpha$ for their highest monomials on the
$t=1$ lattice.

The order of the two vertices matters. We use
\[
             \Omega(m_a,m_b)=-1 .
\]
Indeed, for either order, comparison of the highest terms in the
discrete Serre relation of Proposition~\ref{ex:root-layer-source}
gives $\lambda^2-(v+v^{-1})\lambda+1=0$ with
$\lambda=v^{\Omega(m_a,m_b)}$. Thus exactly one order gives
$\lambda=v^{-1}$. For this order the highest coefficients of
$x\star y$ and $y\star x$ are $v^{-1/2}$ and $v^{1/2}$.

For instance, in Example~\ref{ex:adapted-A2}, with $\delta=1-v^{-2}$,
the exchange and its reverse give
\[
 \frac{X'_1\star X_1-v^{-1}X_1\star X'_1}{\delta}
     =v^{1/2}X_2,\qquad
 \frac{X_1\star X'_1-v^{-1}X'_1\star X_1}{\delta}
     =v^{1/2}X_3 .
\]
Here the first expression gives the element for the height-two
root up to a unit. The second retains the product of the two
highest monomials.

We denote the prescribed evaluation of an ordered word of fields
by $\mathcal P(X,Y,\ldots)$ and reserve $\star$ for multiplication
in $\mathcal K_v$. For the section of Theorem~\ref{atlas:thm:main}
the evaluation of a pair in its image is $X\star_{\boldsymbol b}Y$.
More generally we allow a multilinear prescription on words.

As in Lemma~\ref{qsc:dominant}, we first collect identical
normally ordered exponentials at the exact arguments. An exponential
is dominant if its weight exponents become nonnegative on the
$t=1$ lattice. For a dominant monomial $m$ on this lattice,
$\Pi_m$ records the full coefficient after expansion in $\eta$.
We add the contributions of all exponentials specializing to $m$,
including the logarithmic derivatives produced by Taylor expansion
of the shifts $t^j$.

\begin{lemma}[Dominant support of the divided commutator for $\alpha_a+\alpha_b$]
\label{ex:height-two-support}
In the order just specified, the two prescribed products
$\mathcal P(X,Y)$ and $\mathcal P(Y,X)$ are assumed to be integral
$Q^+$-screened fields on the domain of Definition~\ref{qsc:fieldclass}
with the same reduction. Every array is at or below $m_a m_b$
in the root order. Every dominant array is supported on the
labels of the chosen layer and has $Q$-weight $(-1)^r\alpha$.
At the array $m_a m_b$ the full contribution in each order
is the same exact derivative-free exponential, with coefficients
$v^{-1/2}$ and $v^{1/2}$, respectively.
Then
\[
 U=\frac{\mathcal P(X,Y)-v^{-1}\mathcal P(Y,X)}{\delta},
 \qquad \delta=1-v^{-2},
\]
is an integral screened field. Its only possible dominant monomial
on the $t=1$ lattice is $m_\alpha$. If $U$ and $Z$ have the same
dominant part on reduction, then $U\bmod\eta=Z\bmod\eta$.
\end{lemma}

\begin{proof}
The two products agree modulo $\eta$ and $v$ reduces to one.
Since $\delta/\eta$ has value $-1$, division gives an integral
field. The targets of the screening equations are torsion-free,
so the quotient is screened.

In the positive-root labeling of a Q-datum interval, the dominant
monomials are closed under dominant root lowering, and each
lowering root monomial has Q-weight zero \cite[Section~10]{FHOO}.
Consequently every dominant exponential of the numerator has
Q-weight $\alpha$ up to the common layer sign. A positive-root
partition of $\alpha$ can use only roots supported on $a,b$.
There are exactly two such partitions, the pair of simple roots
and the single root $\alpha$. The factor $v^{-1}$ in the numerator
cancels the two highest products representing the first partition.
They have no derivative factors. This leaves only $m_\alpha$.

For the last assertion we assume equality of the dominant parts of
$U$ and $Z$ on reduction. By Theorem~\ref{loc:finite-input}
both reductions lie in the classical screening kernel. The
projection onto dominant terms is injective there, as shown in
the proof of Lemma~\ref{qsc:dominant}. Hence the reductions agree.
\end{proof}

\begin{lemma}[The divided commutator as a differential operator on $Z$]\label{ex:height-two}
Under the hypotheses of Lemma~\ref{ex:height-two-support}, we
assume that $U$ and $Z$ have the same dominant part on reduction
and that the entire dominant part of the integral screened field
$Z$ is its assigned highest monomial with coefficient one. Then
$U=P(D)Z$ for a unique series
\[
 P(D)=\sum_{n\geq0}\eta^n P_n(D),\qquad P_0=1,\qquad
 P_n\in\mathbb C(q)[D],\qquad D=z\partial_z.
\]
Multiplication of $U$ by a scalar unit multiplies $P(D)$ by the
same unit.
\end{lemma}

\begin{proof}
By Lemma~\ref{ex:height-two-support}, $U$ is integral and has
reduction $Z^0=Z\bmod\eta$. This gives $P_0=1$. The induction hypothesis is that the
polynomials through order $n-1$ have been chosen, so that
$U-P^{(<n)}(D)Z$ is divisible by $\eta^n$, where
$P^{(<n)}=\sum_{h<n}\eta^hP_h$. The target modules of the screening equations are
torsion-free. Thus
$\eta^{-n}(U-P^{(<n)}(D)Z)\bmod\eta$ is a screened classical
field. By Theorem~\ref{loc:finite-input} it is a polynomial in
translated fundamental characters and their Euler derivatives.

To identify this polynomial we use its highest symbols. At a
fixed fundamental argument with highest exponential $Y_{\rm top}$,
the Bell polynomial $D^jY_{\rm top}/Y_{\rm top}$ contains
$D^j\log Y_{\rm top}$ with coefficient one, and all other terms
involve lower derivative orders. Distinct powers of $q$ on the
creation modes separate the spectral arguments. Hence we can
distinguish the highest terms first by their exponential monomials
and then by their derivative polynomials. This is the injectivity
of the highest substitution in Lemma~\ref{qsc:dominant}.

Differentiation preserves the underlying exponential. Hence the
derivatives of $Z$ already subtracted introduce no further dominant
monomial on the lattice. In the classical polynomial just obtained,
each nonzero component of maximal weight has nonzero highest
substitution. Its only possible highest monomial is $m_\alpha$,
which has a single weight factor. Thus this component is a linear
combination of derivatives of $Z^0$. After its removal any nonzero
remainder would again have a dominant highest term, now of lower
weight. This proves that the reduction is $P_n(D)Z^0$ for some
polynomial $P_n$. Subtracting $\eta^nP_n(D)Z$ raises the order and completes
the induction. Two different choices of the operator would give,
at their first differing order, a nonzero linear combination of
the independent highest derivatives of $Z^0$ equal to zero.
\end{proof}

In the free algebra of words, putting $U=(XY-v^{-1}YX)/\delta$
gives the two identities
\begin{equation}\label{ex:serre}
 \begin{aligned}
 X^2Y-(v+v^{-1})XYX+YX^2&=\delta(XU-vUX),\\
 XY^2-(v+v^{-1})YXY+Y^2X&=\delta(UY-vYU).
 \end{aligned}
\end{equation}
To use the evaluated field $U$ on the right, we require that
evaluating either consecutive pair first and inserting its output
give the prescribed evaluation of the whole word, with the same
arguments and normalization. In particular the first right-hand
side then evaluates to $\delta(\mathcal P(X,U)-v\mathcal P(U,X))$.

For these products we use the same screening condition and the
same interval and weight restrictions on dominant arrays as for
the original pair. The root bound applies to every array and
uses the new inputs.
On the same $A_2$ subdiagram the weight $2\alpha_a+\alpha_b$
has two positive-root partitions, the three simple-root factors
and the pair $\alpha_a,\alpha$. The first lies strictly above the
highest exponential of $\mathcal P(X,U)$, since the highest product of
$X$ and $Y$ has already canceled in $U$. Thus if $m_a$ is the
highest exponential of $X$, the only remaining dominant monomial
is $m=m_a m_\alpha$. A $Q^+$-screened field in this class is determined
by its full coefficients on dominant monomials, including logarithmic
derivatives. Hence the first cubic in \eqref{ex:serre} vanishes
precisely when
\begin{equation}\label{ex:diff-serre}
 \Pi_m\bigl(\mathcal P(X,P(D)Z)-v\mathcal P(P(D)Z,X)\bigr)=0 .
\end{equation}
For the second cubic the two orders are $(P(D)Z,Y)$ and $(Y,P(D)Z)$.

The derivative calculation starts with the usual operator products
\(X(z)Z(w)\) and \(Z(w)X(z)\) at independent arguments, with
\(D_w=w\partial_w\). In these two orderings, \(G_\pm\) denotes the
contraction of the declared highest monomials and \(F_\pm\) the full
operator product divided by that contraction. Insertion of
\(D_w^jZ\), with the original contraction \(G_\pm\) as normalizer,
therefore gives
\[
 G_\pm^{-1}D_w^j(G_\pm F_\pm).
\]
For $j=1$ this is $D_wF_\pm+(D_w\log G_\pm)F_\pm$.
For the orders $(X(z),Z(w))$ and $(Z(w),X(z))$ we denote by
$B_+$ and $B_-$, respectively, the operations that convert the
normalization and extract the prescribed coefficient. Each acts
on the entire differentiated expression before restriction. With
\(P(D)=\sum_jp_jD^j\), $p_j\in\mathbb C(q)[[\eta]]$, the test
\eqref{ex:diff-serre} becomes
\[
 \sum_j p_j\,\Pi_m\!\left(
 B_+\!\left[G_+^{-1}D_w^j(G_+F_+)\right]
 -vB_-\!\left[G_-^{-1}D_w^j(G_-F_-)\right]\right)=0 .
\]
The sum is finite at each order in $\eta$. For the section product
of Section~\ref{sec:screened-section}, the maps \(B_\pm\) convert the
usual Wick product of the complete differentiated inputs to the modified
Wick product \(\diamond\). They then perform the prescribed extraction,
apply the discrete projection \(\pi\), and choose representatives by
\(\sigma_{\boldsymbol b}\). In particular, for derivative-free inputs
whose exponent arrays lie in the cosets of \(M_{\mathrm{root}}\)
represented by \(E\) and \(F\),
the contraction in either ordering changes from \(G=K(E,F)\) to
\[
 G^\circ=\frac{G}{K(cE,cF)}.
\]
Here \(K\) is the usual Wick contraction and \(c\) the fixed projection
onto the chosen complement of the root lattice. With \(F_0\) the
undifferentiated normalized product, the modified
derivative insertion is
\[
 (G^\circ)^{-1}D_w^j(G^\circ F_0).
\]
For \(j=1\), the usual derivative insertion minus this expression is
\( (D_w\log K(cE,cF))F_0 \). For inputs already containing
derivatives, the complete auxiliary-variable rule
\eqref{atlas:eq:modified-derivatives} supplies the corresponding
conversion. These differentiations and contraction conversions act
on the complete Laurent germ before the prescribed coefficient extraction.

The commutation factors with $Z$ can be read off in the discrete
algebra. The element $u_{ab}=(x\star y-v^{-1}y\star x)/\delta$ is
nonzero by the one-layer PBW basis \cite[Sections~8--10]{FHOO}.
The two-partition argument of Lemma~\ref{ex:height-two-support}
and Proposition~\ref{atlas:prop:source-bases} give
$u_{ab}=\gamma F_v(m_\alpha)$ for a nonzero scalar $\gamma$.
The discrete Serre relations in \eqref{ex:serre} give
$x\star u_{ab}=vu_{ab}\star x$ and $u_{ab}\star y=vy\star u_{ab}$.
Comparing highest
terms yields
\[
       \Omega(m_a,m_\alpha)=\Omega(m_\alpha,m_b)=1 .
\]
Thus when $P$ is scalar and the ordered products have the
prescribed highest terms, these terms cancel in each cubic test.
For nonconstant $P$ the differentiated contractions also enter.
We next examine the scalar case for a prescription using a residue.

\subsubsection{The residue on an exceptional edge}
\label{ex:exceptional-edge}

In this subsubsection we compute the simple residue on an
exceptional edge and identify the current that occurs in it. In type
$F_4$, the two root lengths lead to spectral arguments that are
distinct before specialization. The calculation uses each argument
at its prescribed value.

The numbering of $F_4$ places the short roots first, with
$d=(1,1,2,2)$. The labels $1,2,3,4$ here correspond to
$4,3,2,1$ in the long-first convention of
Section~\ref{qsc:types-and-nodes}.
The involution $(1\,6)(3\,5)$ of $E_6$ has orbits
$\{1,6\},\{2\},\{3,5\},\{4\}$ of colors $4,1,3,2$, respectively.
An edge is labeled by vertices of $E_6$, whereas a subscript of
$T_i$ is the $F_4$ color of the spectral label assigned to a root.
The assignment is given in Appendix~\ref{st:short-four}.

We list the source before the sink in the contraction. In the
five rows below the pairing of the source with the sink is $1$,
by \eqref{quant:half} and the integral commutation form of
Section~\ref{sec:minor-kernels} applied to the displayed $q$-powers.
Thus in Lemma~\ref{ex:height-two-support} the sink is $X$ and
the source is $Y$. For a sink of color $i$ we use $p_i=q^{d_i}/t$.
An inverse root with center $w$ in the
earlier field has scalar contraction with the highest exponential
at a later argument $y$ given by
\[
 S_i\!\left(\frac{y}{p_iw}\right),\qquad
 S_i(u)=\frac{(1-q^{2d_i}u)(1-t^{-2}u)}
                   {(1-u)(1-p_i^2u)}.
\]
Roots of other colors contribute no relative factor. For the
multiplicative differential $du/u$ the pole $u=p_i^{-2}$ gives
\begin{equation}\label{ex:kappa-f4}
 \kappa_i=-(1-t^2)\frac{1-q^{-2d_i}}{1-p_i^{-2}} .
\end{equation}
In particular $\kappa_i/\delta$ is a unit of value $-1$ at $t=1$.

For the edge $3\to4$ of the $E_6$ Dynkin diagram, the source is
$T_4(q^{-4}t^2z)$, its sink is $T_2(y)$ at $y=q^{-19}t^{12}z$,
and the current for the root of height two is $Z=T_1(q^{-14}t^9z)$.
Entry 49 in the finite endpoint formula for the source is
\[
 a_{49}:Y_1(q^{-14}t^9z)Y_2(q^{-19}t^{12}z)^{-1}:,\qquad
 a_{49}=\frac{(q^2+1)(q+t)(q-t)}{(q^2+t)(q^2-t)} .
\]
The coefficient is regular at $t=1$, with $a_{49}(q,1)=1$.
The highest term of the sink cancels the inverse $Y_2$ at the
same argument. In the indexing of Appendix~\ref{app:standard-local}
a monomial is \emph{right-negative} if all nonzero exponents at
its greatest occupied index are negative. The index increases
as the $q$-power decreases. Two right-negative monomials have
right-negative product, so two such lower terms cannot contribute.
The other possibility pairs the highest source term with a lower
sink term. It would require an inverse $Y_4$ at $q^{-4}t^2z$ in
$T_2(y)$, at relative $q$-exponent $15$. But the residue defining
$T_2$ uses two $T_1$ inputs at relative exponents $\pm1$, and
every weight factor in $T_1$ has nonpositive relative exponent.
The largest possible exponent in the sink is therefore at most
one. Only the displayed source term remains.

The factor computation determines the coefficient as well as the
order of the pole. In units of the source scale $q^{-4}t^2z$,
the color-two inverse roots of entry 49 have centers $q^a t^b$ with
\[
 (a,b)=(-14,9),\ (-12,7),\ (-10,7),\ (-8,5),\ (-6,3),\ (-6,5),\ (-4,3).
\]
Appendix~\ref{st:short-four} verifies these centers from
the exponents of the inverse root factors before specialization. To verify
the substitution, the first center
is $w=q^{-18}t^{11}z$, so $y/(p_2w)=q^{-2}t^2=p_2^{-2}$.
For the other six centers the corresponding arguments are
\[
 \mathcal U=\{q^{-4}t^4,\ q^{-6}t^4,\ q^{-8}t^6,\ q^{-10}t^8,\ q^{-10}t^6,\ q^{-12}t^8\}.
\]
None has $q$-exponent $0$ or $-2$. Each $S_2(u)$ for
$u\in\mathcal U$ is regular at the divisor and specializes to one
at $t=1$. With $dy/y$ and the contraction of the two highest monomials divided out,
the scalar of the unique dominant term in the residue of the operator product is
therefore
\begin{equation}\label{ex:f4-normalization}
 h_{34}=a_{49}\,\kappa_2\prod_{u\in\mathcal U} S_2(u).
\end{equation}
Here $dy/y=du/u$. We denote by $\mathcal R_{34}$ the residue
with measure $dy/y$ of this normalized source--sink product.
In the coordinate $1-y/y_0$ at the pole $y_0=q^{-19}t^{12}z$
this residue is the negative of the coefficient of degree $-1$.
Its dominant part is $h_{34}Y_1(q^{-14}t^9z)$, and
$h_{34}/\delta$ is a unit with value $-1$ at $t=1$.
The unique contributing pair has a simple pole and no derivatives,
so its numerator is evaluated at the pole. The argument is exactly
that of $Z$. Since the residue is screened, the dominant-term
criterion of Lemma~\ref{qsc:dominant} gives
\[
                   \mathcal R_{34}=h_{34}Z .
\]

To relate this residue to the edge test, we first compare the
orders in the discrete algebra. Here $a=4$ is the sink and
$b=3$ the source. For the source $y$ followed by the sink $x$,
Proposition~\ref{atlas:prop:two-regular} gives the projected difference
\[
       v^{-1/2}y\star x-v^{1/2}x\star y=-v^{1/2}\delta u_{ab} .
\]
At the level of fields the analogous comparison requires the
ordered evaluations. For a prescription defined by this residue
we have
\[
 \mathcal P(X,Y)-v^{-1}\mathcal P(Y,X)
        =e_{34}\mathcal R_{34},
 \qquad U=e_{34}\frac{h_{34}}{\delta}Z .
\]
Here $e_{34}$ includes the orientation and the change of
normalization. The choice $e_{34}=\delta/h_{34}$ gives $U=Z$.
For independently specified products the first equality must
be checked. It suffices to check the full dominant coefficients
at the exact arguments, since both sides are screened and the
other dominant terms have been excluded. This comparison includes
all poles contributing to the prescribed operation. Equality
after $\pi$ alone would leave the derivative terms undetermined.

For the section product, if $X,Y,Z$ are the images
of $x,y,F_v(m_\alpha)$ under the same section, the calculation of
$u_{ab}$ gives $U=\gamma Z$ directly by multiplicativity. If the
assigned $Z$ is the residue field $\mathcal R_{34}/h_{34}$, the
corresponding factor is $e_{34}=\delta\gamma/h_{34}$.
In either calculation a scalar multiple of $Z$ satisfies the
cubic tests at the assigned arguments under the substitution
and highest-term conditions above.

For the \(t=1\) branch of type \(F_4\), the following table lists
the full spectral arguments of the endpoint monomials for all
five edges of the \(E_6\) Dynkin diagram. In every
row, the indicated source term is the quotient of the highest
weight factors of the output and the sink at those arguments.
The entry number refers to the finite endpoint expansion in
\cite{Assakaf}.
\[
\begin{array}{c|c|c|c|r}
\text{edge}&\text{source}&\text{sink}&\text{output}&\text{entry}\\ \hline
1\to3&T_4(z)&T_4(q^{-4}t^2z)&T_3(q^{-2}tz)&2\\
3\to4&T_4(q^{-4}t^2z)&T_2(q^{-19}t^{12}z)&T_1(q^{-14}t^9z)&49\\
5\to4&T_1(q^{-16}t^9z)&T_2(q^{-19}t^{12}z)&T_3(q^{-18}t^{11}z)&3\\
6\to5&T_4(q^{-2}z)&T_1(q^{-16}t^9z)&T_1(q^{-6}t^3z)&29\\
2\to4&T_1(q^{-2}tz)&T_2(q^{-19}t^{12}z)&T_1(q^{-18}t^{11}z)&25
\end{array}
\]
The same computation for each of the other four rows reduces
to the list of arguments of the factors $S_i$. For $1\to3$,
entry 2 of $T_4$ has just one inverse root of color 4 contributing to the pole,
giving $y/(p_4w)=q^{-4}t^2$ with
$w=q^{-2}tz$. For $5\to4$ the argument list has the single term
$q^{-2}t^2$. For $6\to5$ the list for the sink vertex is
$q^{-2}t^2,q^{-8}t^6$, and for $2\to4$ it is
\[
 q^{-2}t^2,\quad q^{-6}t^4,\quad q^{-8}t^6,\quad
 q^{-10}t^6,\quad q^{-12}t^8,\quad q^{-16}t^{10}.
\]
In each list just the first term is a pole. Entries 2, 3 and 25
have coefficient one. The coefficient of entry 29 is a rational
unit of value one at $t=1$. Appendix~\ref{st:short-four} verifies
this coefficient, the root centers for the sink color and the
exclusion of competing pairs using the formulas of \cite{Assakaf}.
Thus each listed residue is a scalar multiple of the displayed
output. The same comparison with the ordered difference applies
in each row. It extends to a translated layer when the prescribed
arguments and normalizations are the corresponding translates.
For an independent assignment the comparison uses its own arguments.

In $D_n$ the spinor sign formula selects the unique contributing
pair in arbitrary rank. The proof is given with
Lemma~\ref{st:spinor-pair} in the appendix. The coefficient
calculations within the sources $T_4$ of $E_6$, $T_1,T_4,T_6$ of
$E_7$, and $T_1,T_4,T_6,T_8$ of $E_8$ are proved in
Appendix~\ref{st:exceptional}. The terminal exponent calculation
gives the outer simple pole, with its proof in
Lemma~\ref{st:terminal}. The type-$A$ Miura proof is in
Appendix~\ref{st:binary}. On the remaining edges of the chosen
root interval the hypotheses on the interval and the projected
root multiplicities permit the same conclusion by
Theorem~\ref{qsc:isolated}. The appendix verifies those hypotheses.

\subsubsection{Insertion, integral root vectors and change of chart}

In this subsubsection we compare currents for divided root vectors
inside products at independent arguments. We identify the integral
lattice, then use the transformation rule for complete Laurent
expansions to state when a prescribed realization for the \(t=1\) branch represents
the algebra $\mathcal K_v$.

The distinction between the two integral lattices already appears
on an $A_2$ subdiagram. With $x,y$ ordered as in
Lemma~\ref{ex:height-two-support}, the divided root vector is
$r_{ab}=d^{-1}(xy-v^{-1}yx)$, where juxtaposition denotes the
discrete product and $d=v-v^{-1}=v\delta$. Thus the same numerator
divided by $d$ gives $v^{-1}u_{ab}$. The two normalizations differ by
a unit.
In weight $\alpha_a+\alpha_b$ the normalized dual
Poincar\'e--Birkhoff--Witt basis consists, up to powers of $v$,
of $xy$ and $r_{ab}$. Since $yx=vxy-vd\,r_{ab}$, the determinant
of the change from this basis to the simple words $xy,yx$ is
$-vd$. At $t=1$ we have $d=-\eta+O(\eta^3)$, so the determinant
is a nonunit. The integral span of the simple words is therefore
a proper sublattice of the span of $xy,r_{ab}$.

In general we order the normalized positive-root vectors in a
convex order within each layer and then order the layers. The
integral one-layer comparison and the standard monomial basis
identify these ordered products with an integral basis of
\(\mathcal K_v\) on the \(t=1\) branch \cite[Sections~8--10]{FHOO}.

\begin{lemma}[Faithfulness from independent reductions]
\label{ex:integral-faithfulness}
The following holds for every complete discrete valuation ring $R$ with uniformizer $\varpi$, every free $R$-module $L$, and every torsion-free, $\varpi$-adically complete and separated $R$-module $M$.
If an $R$-linear map $\phi:L\to M$ sends a basis of $L$ to
elements with linearly independent reductions in $M/\varpi M$,
then $\phi$ is injective. Its scalar extension to the fraction
field and its continuous extension from the $\varpi$-adic
completion of $L$ are also injective.
\end{lemma}

\begin{proof}
For a nonzero finite linear combination of basis elements, we
divide by the common power of $\varpi$ given by the least valuation
of its coefficients. The reduced image is then a nontrivial
combination of independent vectors. Since $M$ is torsion-free, the
original image is nonzero as well. Clearing scalar denominators
proves the assertion over the fraction field. In the completed
free module, the term of least valuation in any nonzero element
still involves only finitely many basis vectors. The same argument
therefore proves injectivity of the continuous extension.
\end{proof}

For the passage from two fields to a longer word we use the
following \emph{substitution property} of $\mathcal P$. The empty
word acts as the identity, and a consecutive block may be replaced
by its evaluated symbol with its output arguments and normalization.
With insertions at independent spectral arguments this means using
\eqref{frm:eq:mixed-transport} on
the entire germ. In particular a linear identity between block
outputs in a common normalization is preserved in every such
word. An associative product on
representatives has this substitution property when insertions
act on the entire germ as in \eqref{frm:eq:mixed-transport}. For
operations prescribed separately on words it is an additional
requirement. For example, multiplication by $1+au$ changes
the coefficient of $u^{-1}$ in $P_2u^{-2}+P_1u^{-1}$ to
$P_1+aP_2$. Equality of the two simple-pole coefficients alone
would give no control of the contribution from $P_2$.

For the following comparisons we write
$\Delta_{AB}=\mathcal P(A,B)-\lambda\mathcal P(B,A)$, where
$\lambda$ is the multiplier in \eqref{ex:boson} or
\eqref{ex:distant}, and \(\lambda=1\) for two distinct
nonadjacent vertices in the same layer.
Both orders use the same output normalization. We keep the full polynomial
in logarithmic derivatives on each normally ordered monomial.
Any scalar denominators cleared in the calculation are restored
when comparing coefficients.
\begin{enumerate}
\item\label{ex:standard-two-current-test}\textbf{Pair condition.}
After the contributions from the two highest monomials cancel
between the two orders, every term of
$\Delta_{AB}$ whose exponential becomes dominant on the spectral
lattice at \(t=1\) has coefficient zero for a nonedge, an
off-diagonal consecutive pair or a distant pair. For
$A=X_{a,r}$ and $B=X_{a,r+1}$ the only allowed dominant
exponential is $1$. We write $c_{a,r}$ for the coefficient of $1$
with no derivative factors in this difference. We require
$c_{a,r}\in\eta R^\times$, where $R=\mathbb C(q)[[\eta]]$.
\item\label{ex:standard-edge-test}\textbf{Edge condition.}
Within a layer the ordered products have the prescribed highest
monomials with the coefficients given by the torus multiplication
law. Every array is at or below the highest monomial in the
root order. Every dominant array is supported on the labels
of this layer and has the assigned $Q$-weight.

On an edge we use the order and hypotheses of
Lemma~\ref{ex:height-two-support}. The full dominant part of $Z$
is its derivative-free highest monomial with coefficient one at
the assigned two-parameter argument. The full dominant part of
the divided commutator $U$ is a unit times this same monomial,
and the unit reduces to one.

For each of the pairs $(X,Z)$ and $(Z,Y)$, the entire contribution
at the highest array in both orders consists of the same
derivative-free exponential at the exact arguments. Its coefficient
is $v^{1/2}$ in the indicated order and $v^{-1/2}$ in the reverse
order, by the torus law.
\end{enumerate}

Lemma~\ref{st:binary-criterion} explains why in the diagonal case
the screening equations also exclude derivatives multiplying $1$.
We write $R=R_+$, $\delta=1-v^{-2}=1-e^\eta$ and denote the
normalized layerwise integral lattice by $A_R$.
Its root-lattice grading is $\deg x_{a,r}=(-1)^r\alpha_a$.
The same generators are denoted by $y_{a,r}$ in
Appendix~\ref{st:boundary}. For an $R$-linear map $\Phi:A_R\to E$
we write $\Phi_0:A_R/\eta A_R\to E_0$ for its reduction, where
$E_0=E/\eta E$.

For an associative product the representation below takes values
in the algebra generated by the normalized fields. For a prescription
on words it acts by left multiplication on a quotient of the word
algebra. We quotient by the combinations that evaluate to zero in
every surrounding word, including with the allowed insertions.

\Needspace{10\baselineskip}
\begin{theorem}[Criterion for a prescribed realization on the \(t=1\) branch]
\label{ex:standard}
In finite type we work over $R=\mathbb C(q)[[\eta]]$ with $v=t^{-1}$.
We assume that the prescribed products are integral $Q^+$-screened
fields on the domain of Definition~\ref{qsc:fieldclass}, have
commutative reduction and satisfy the substitution property above.
The pair and edge conditions are imposed for every indicated
pair and layer.
\begin{enumerate}
\item \textbf{Normalization.}
There are units $s_{a,r}\in R^\times$ for which
$x_{a,r}\mapsto s_{a,r}X_{a,r}$ gives a representation of
$\mathcal K_v$ over $\mathbb C(q)((\eta))$ compatible with insertions
at independent arguments. The equations for the units are
\[
                   s_{a,r}s_{a,r+1}=\delta/c_{a,r}.
\]
The original assignment gives such a representation exactly when
$c_{a,r}=\delta$ for all $a,r$. The units can all be chosen congruent
to one modulo $\eta$ exactly when every $c_{a,r}/\delta$ is
congruent to one.
\par\Needspace{7\baselineskip}
\item \textbf{Faithfulness.}
For the chosen normalization, we assume in addition that the
divided root vectors give a unital $R$-algebra homomorphism
$\Phi:A_R\to E$ into an associative $\eta$-torsion-free algebra
of integral symbols with commutative reduction $E_0$.
Either of the following conditions suffices for injectivity of
$\Phi$ and of its continuous extension
$\widehat\Phi:\widehat A_R\to\widehat E$ to the separated
$\eta$-adic completions.
\begin{enumerate}
\item $E_0\ne0$, and either $\ker\Phi_0$ is homogeneous for the
root-lattice grading or multiplication by each $\Phi_0(x_{a,r})$
is injective on $E_0$.
\item The reductions of the ordered dual Poincar\'e--Birkhoff--Witt
representatives have independent highest symbols.
\end{enumerate}
\item \textbf{Change of chart.}
Under the hypotheses of (2), an isomorphism on an overlap of
universal $q$-Wronskian charts that respects the normalized
representatives, their assigned arguments and their Laurent germs
with all other arguments independent intertwines the polynomial
exchanges. It intertwines the rational mutations in the common
localization where the old variables are invertible.
\end{enumerate}
\end{theorem}

\begin{proof}
By Lemma~\ref{st:binary-criterion} the homogeneous relations
hold, and for consecutive layers of a fixed color the difference
is $c_{a,r}\,1$. Here the scalar refers to the specified pair
of ordered products. We write them as $\chi_+ Q_+$ and
$\chi_- Q_-$, where $\chi_\pm$ are the coefficients of their respective highest monomials
and $\lambda$ is the multiplier of the reverse product. When
$\chi_+=\lambda\chi_-$, we have
$\chi_+Q_+-\lambda\chi_-Q_-=\chi_+(Q_+-Q_-)$. Thus the
coefficient $c_{a,r}$ includes the factor $\chi_+$.

For the two adjacent layers of a vertex $a$, multilinearity gives
the equation in part~(1). Both $\delta$ and $c_{a,r}$ have
order one in $\eta$. For each $a$ we choose
$s_{a,0}=1$. The equation on each successive edge then determines
the next unit, in either direction along the integer line.
Every index is reached in finitely many steps, and no cycle can
impose another condition. The same units work on all finite
subintervals. The scalars multiply the fields themselves and
are independent of the remaining spectral arguments. Every
occurrence of a generator carries the same unit.

This freedom is per generator. If the prescription also requires
one common unit $s_a$ for all layers of a vertex $a$, the same
equations require $c_{a,r}$ to be independent of $r$ and
$\delta/c_{a,r}$ to be a square in $R^\times$. These two
conditions are also sufficient for that choice.

Each homogeneous relation acquires a common factor, since every
word in it has the same multiplicity of each generator. The
diagonal difference acquires the factor $s_{a,r}s_{a,r+1}$ and
therefore becomes $\delta\,1$. Taking all $s_{a,r}=1$ gives the
criterion for the original assignment. Reducing the equations
modulo $\eta$ proves the necessity of the congruences, and the
same recursion proves their sufficiency.

Here $\mathcal I$ consists of the linear combinations
of words over $\mathbb C(q)((\eta))$ that evaluate to zero
between all left and right words, including the empty words,
with or without insertions at independent spectral arguments. This is a two-sided ideal by
concatenation. The block substitution property puts each defining
relation in $\mathcal I$. Before extracting a prescribed
coefficient, we remove the external contractions with the input
block and restore those with the output block as in
\eqref{frm:eq:mixed-transport}. We then apply the expansion rule
of Lemma~\ref{ex:normal-cov}. Thus replacements of a block by
an equal output use the same contractions of the resulting expression. By
Proposition~\ref{ex:root-layer-source} the map to the quotient
of the free word algebra by $\mathcal I$ factors through
$\mathcal K_v$. The empty word evaluates to the nonzero identity
field, so this quotient is nonzero. Left multiplication on it
gives the asserted representation. For an associative target algebra this is just
the homomorphism to the subalgebra generated by the normalized
currents.

For part~(2), commutativity of $E_0$ gives
$UV-v^aVU\in\eta E$ for $U,V\in E$ and $a\in\mathbb Z$. Every denominator in the divided-root
construction is $\eta$ times a scalar unit. The assumed integral
divisions therefore supply the normalized root representatives.
In case (a), Proposition~\ref{st:boundary-faith} gives independence
of the reductions of their ordered products. In case (b), it follows
from independence of the highest symbols.

For the completed assertion we use $\widehat E=\varprojlim_n
E/\eta^n E$ as target. Since $E$ is $\eta$-torsion-free,
multiplication by $\eta$ identifies $E/\eta^n E$ with
$\eta E/\eta^{n+1} E$. Thus a compatible sequence killed by
$\eta$ has zero component modulo every $\eta^n$. A sequence
with zero reduction can likewise be divided by $\eta$ by using
the component one order higher. It follows that $\widehat E$
is torsion-free and that $\widehat E/\eta\widehat E=E_0$.
The same division at each order identifies the inverse-limit
topology with the $\eta$-adic topology. Applying
Lemma~\ref{ex:integral-faithfulness} with $M=\widehat E$
proves faithfulness on the lattice, over its fraction field
and on completion. When $E$ is already separated and complete,
the target is $E$ itself.

For part~(3), the overlap map respects the spectral substitutions
and the Laurent germs with the other arguments independent.
It also respects the highest monomials used for normalization.
Pullback thus preserves the ratio of their contractions with the
inserted fields. After the coordinate change,
\eqref{marked:eq:change} gives the polar coefficients. The remaining
coefficients follow by expanding the entire transformed germ,
including the regular part. Thus the
defining relations with insertions at independent spectral arguments agree in the two charts. Applying
the intertwiner and its inverse to \eqref{ex:based} identifies
both polynomial summands. Cancellation in the localized algebra
then gives the rational mutation.
\end{proof}

The hypothesis on highest symbols in part~(2)(b) can be checked
at each divided step. For $(AB-v^mBA)/d$ with $d/\eta$
a unit, the reductions are $a=A\bmod\eta$ and $b=B\bmod\eta$, and
$\{a,b\}=([A,B]/\eta)\bmod\eta$. Adding and subtracting $BA$
gives the reduction
\[
 \left.(\eta/d)\right|_{\eta=0}
 \left(\{a,b\}+\left.(1-v^m)/\eta\right|_{\eta=0}ab\right).
\]
This computes the highest specializations on the integral lattice
of normalized root vectors. The overlap in part~(3) also requires
the Laurent germs before the other arguments are restricted.

For the section product of Theorem~\ref{atlas:thm:main} the
normalization is already fixed. On the image of $\sigma_{\boldsymbol b}$,
the projection $\pi$ is unital and multiplicative for $\star_{\boldsymbol
b}$ and sends the chosen generators to $x_{a,r}$. Applying $\pi$ to a
diagonal difference gives
$c_{a,r}\,1=\delta\,1$ by \eqref{ex:boson}. Thus the section
needs no rescaling. It also represents the integral lattice of
divided root vectors. For other prescribed limiting operations,
Theorem~\ref{ex:standard} distinguishes a representation after
rescaling from one on the fields exactly as given. We now turn to
the $q=1$ branch, where a length-one exchange gives an explicit
comparison of a chosen representative with a prescribed fused field.

\subsection{The length-one \texorpdfstring{$T$}{T}-system exchange on the \texorpdfstring{\(q=1\)}{q=1} branch}
\label{atlas:sec:prescribed}\label{marked:sec:string}

In this subsection we compare two current representatives of the
length-one exchange in $\mathcal K_v$ on the \(q=1\) branch.
One comes from the chosen section by Laurent-polynomial extraction.
The other is the prescribed regular fused current. We compute
the normalized pair product and locate its unique pole after
the change of normal symbols. This gives the correction between
the representatives, including the changes in the arguments of
the neighboring fields in the second exchange term.

Throughout this section we use the doubly screened currents
$T_i=U_i$ of Theorem~\ref{loc:fundamental-existence}(2).
Only logarithmic root derivatives occur in their normally
ordered expressions, so the Wick formula of
Proposition~\ref{p:wick} applies. The corrected fields
$\widetilde U_i$ of part~(3) may also contain weight derivatives.

We work near $q=1$ with $v=q=e^{\hbar/2}$ and
$R_-=\mathbb C(t)[[\hbar]]$. The spectral calculations take place
at generic $q$, before specialization. In the fixed-point
construction for this branch $d_i=d/|O_i|$, where $d$ is the order
of the diagram automorphism and $O_i$ the orbit of color $i$.
We write $u_i=q_i=q^{d_i}$, $\rho_i=q_i^2$ and $\tau=t^{-2}$.
The earlier field $T_i(A)$ has spectral index $k$ and the later
field $T_i(B)$ has index $k+2$, with $B=\lambda\tau A$. The
highest array of the pair and its first lowering are
\[
 P=e_{i,k}+e_{i,k+2},\qquad
 P'=P-\mathbf a_{i,k+1}=\sum_{j\sim i}(-c_{ji})e_{j,k+1}.
\]
We write $W=\mathcal N[T_i(A),T_i(B)]$ for the ordered product
divided by the contraction of its highest monomials. The regular
value at $\lambda=1$ is the prescribed fused current of length two.
More generally, fusion of length $\ell$ restricts the normalized
product of $\ell$ copies of $T_i$ from independent arguments to
$A,\tau A,\ldots,\tau^{\ell-1}A$.

For $E=Y_i(A)Y_i(B)$, formula \eqref{atlas:eq:widehat-word} gives
\[
          \widehat W(A,\lambda)=\frac{\SymbolChange(W)}{\SymbolChange(E)} .
\]
Here $\SymbolChange(E)$ denotes the scalar of \eqref{atlas:eq:gauges}.
The projection $\rho$ on the changed symbols collects the discrete
exponents and discards the field derivatives. For $j\sim i$ we put
$m_{ji}=-c_{ji}$ and $M_{ji}=\{m_{ji}+1-2a:1\le a\le m_{ji}\}$.
In the same normalization $\widehat V(A)$ denotes the product
for $P'$ with arguments
\begin{equation}\label{marked:eq:marks}
 Z_{j,\mu}=q^\mu q_i t^{-1}A,\qquad j\sim i,\quad\mu\in M_{ji}.
\end{equation}
These arguments all have spectral index $k+1$ for the \(q=1\) branch. We distinguish
$V_{\mathrm{actual}}(A)=\SymbolChange^{-1}\widehat V(A)$ from
$V_{\sigma}=\sigma(F_v([P']))$, at the spectral arguments chosen for the section $\sigma$.
Here $F_v([P'])$ is the element of \(\mathcal K_v\) having $[P']$ as its only dominant
monomial, with coefficient one. Both products are one when $P'=0$.

\Needspace{18\baselineskip}
\subsubsection{Dominant coefficients and the unique pole}

In this subsubsection we isolate the root that can contribute a
lower dominant monomial. We compare its coefficient in the
normalized operator product $W$ with its coefficient in
$\widehat W$. The latter determines the pole and the regular
value used in the exchange. We keep the neighboring arguments
separate in the lower product.

\begin{lemma}[The two possible dominant arrays]\label{ordinary:first-dominant}
The only possible dominant exponent arrays of
$\rho\widehat W(A,\lambda)$ are $P$ and $P'$. Their
coefficients are
\begin{equation}\label{atlas:eq:KR-dominant}
 [P]:\ 1,\qquad
 [P']:\ u_i^{-1}\frac{1-\lambda}{1-\rho_i^{-1}\lambda}.
\end{equation}
In the operator product $W$ normalized by the highest monomials,
the individual summand giving $P'$ has relative factor
\begin{equation}\label{ordinary:first-physical-factor}
 \frac{(1-\lambda)(1-\lambda\rho_i^{-1}t^{-2})}
      {(1-\lambda t^{-2})(1-\lambda\rho_i^{-1})}.
\end{equation}
\end{lemma}

\begin{proof}
At either extreme of a nonempty array of inverse-root multiplicities,
only a highest input can cancel the inverse weight factor. Both ends
must therefore lie in $[k,k+2]$. Since the endpoints of a single
root monomial for the \(q=1\) branch are two steps apart, the array can contain only one
root, of color $i$ at $k+1$ and of multiplicity one. The support
of the fundamental fields places this root in the later factor.
There the single-color screening identity of
Lemma~\ref{ord:first-string} gives the first lowering
$Y_i(B)A_i(B/(q_i/t))^{-1}$ with coefficient one and no logarithmic
derivatives. All other arrays have a negative weight exponent at
an extreme index and hence cannot contribute to the dominant part.

The root-weight contraction of this lowering gives
\eqref{ordinary:first-physical-factor}. After the change
of symbols, the bilinear correction in
\eqref{atlas:eq:B} contributes $u_i^{-1}$ and the
kernel in \eqref{atlas:eq:J0} contributes
$(1-\lambda)/(1-\rho_i^{-1}\lambda)$. The product of highest monomials
has coefficient one in both normalizations. These two
calculations give \eqref{atlas:eq:KR-dominant} and retain
the exact arguments of the lower product.
\end{proof}

The factor in \eqref{ordinary:first-physical-factor} has an
additional pole at $\lambda=t^2$, where $B=A$. At this value
the two arguments have the same spectral index, and the pole
cancels in the sum defining $W$, as the next lemma shows.
In the changed symbols the factor $1-\lambda t^{-2}$ is already
absent from the denominator in \eqref{atlas:eq:KR-dominant}.

\begin{lemma}[Regularity at a common spectral index]\label{ordinary:equal-depth}
For a normalized product of the prescribed fundamental fields at a
single spectral index, the principal part vanishes at every pair
divisor compatible with that index. After the change of symbols
the coefficients are Laurent polynomials in the remaining arguments.
If the highest exponent array is
$P'$, applying $\rho$ to the product in the changed symbols gives
$F_v([P'])$ for every regular choice of the remaining spectral arguments.
\end{lemma}

\begin{proof}
A nonempty array of root multiplicities has two distinct extremal
endpoints. Highest weight factors at a single index cannot
cancel both. Thus every dominant normally ordered monomial in
a polar coefficient has zero coefficient at the specified
arguments, including all terms with logarithmic derivatives.
The proof of Lemma~\ref{ord:two-axes} on the \(q=1\) branch
alone then shows that the entire polar coefficient vanishes.
In the changed symbols all possible finite nonzero pair
divisors relate remaining
arguments by powers of $q$, as shown after \eqref{atlas:eq:widehat-word}.
Each therefore cancels with the other arguments generic. The resulting
Laurent polynomials are fixed by extraction.

The highest coefficient of the projection is one. The
same extremal argument excludes every lower dominant
exponent array. The basis theorem for the algebra \(\mathcal K_v\), with its uniqueness
from dominant coefficients, identifies this element with
$F_v([P'])$. In the section $\sigma$, the extraction
therefore gives precisely the normalized regular product
at its specified arguments.
\end{proof}

\begin{proposition}[The first comparison on the \(q=1\) branch]
\label{marked:lem:sole-pole}\label{atlas:prop:KR}
The only finite nonzero pole of $\widehat W(A,\lambda)$
is simple and occurs at $\lambda=\rho_i$. Its coefficient
in the coordinate $1-\lambda/\rho_i$ is
\begin{equation}\label{marked:eq:res}
 [(1-\lambda/\rho_i)^{-1}]\widehat W(A,\lambda)
           =(u_i^{-1}-u_i)\widehat V(A).
\end{equation}
Applying $\rho$ to the regular value at $\lambda=1$ and to the polar
coefficient at $\lambda=\rho_i$ gives, respectively,
\begin{align}
 \rho\widehat W(A,1)&=F_v([P]),
                       \label{atlas:eq:KR-regular}\\
 \rho\bigl([(1-\lambda/\rho_i)^{-1}]
               \widehat W(A,\lambda)\bigr)
     &=(u_i^{-1}-u_i)F_v([P']).
                       \label{atlas:eq:KR-pole}
\end{align}
For any regular arguments on the \(q=1\) branch, $\rho$ sends the
normalized lower product in the changed symbols to $F_v([P'])$.
The representative $\sigma(F_v([P']))$ is the regular product
at the arguments chosen for $\sigma$.
\end{proposition}

\begin{proof}
By \eqref{atlas:eq:widehat-word} the remaining finite nonzero
pair divisors preserve the indicated indices. We first work
\emph{before} applying $\rho$. The extreme-index argument in
Lemma~\ref{ordinary:first-dominant} and the one-color formula of
Lemma~\ref{ord:first-string} leave a single exact lowered pair
with dominant array $P'$. Its changed scalar is
\eqref{atlas:eq:KR-dominant}, and its exponential is regular at
the pole. The contraction of the two highest monomials is
regular. At any other divisor, and
at all higher polar orders, the entire dominant part vanishes,
including every derivative coefficient. After the inverse change
of symbols the corresponding vanishing follows by the
dominant-term test of Lemma~\ref{ord:two-axes} on the $q=1$ branch,
starting with the highest possible pole order.

Proposition~\ref{ord:primitive-test} identifies the lower product
at the arguments \eqref{marked:eq:marks}. The change of symbols
is a regular unit at the pole. Since the pole is simple, only
the value of this unit at the pole enters the polar coefficient.
In the changed normalization the numerator of the dominant
coefficient evaluates to $u_i^{-1}(1-\rho_i)=u_i^{-1}-u_i$.
This proves \eqref{marked:eq:res}.

At $\lambda=1$, the lower dominant coefficient vanishes
and the highest coefficient remains one. At
$\lambda=\rho_i$, the product of highest monomials has no pole.
Uniqueness from dominant coefficients in the algebra \(\mathcal K_v\) now gives
\eqref{atlas:eq:KR-regular} and
\eqref{atlas:eq:KR-pole}. By Lemma~\ref{ordinary:equal-depth}, $\sigma(F_v([P']))$ is the
normalized product of the neighboring fields at the arguments chosen for
$\sigma$. The coefficient of
$[P']$ in \eqref{atlas:eq:KR-dominant} has values $u_i^{-1}$ at
$\lambda=0$ and $u_i$ at $\lambda=\infty$. Their difference has
the scalar factor and sign prescribed by
\eqref{atlas:eq:two-regular}.
\end{proof}

The following table traces the first polar coefficient from the
normalization of the operator product through the change of symbols
and the projection to \(\mathcal K_v\). It also records the
representative of the regular value.

\begin{center}\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.24\textwidth}
 >{\raggedright\arraybackslash}p{0.68\textwidth}@{}}
\toprule
Expression&Coefficient or representative\\
\midrule
Coefficient at the first pole&
$\dfrac{(q_i^2-1)(t^2-1)}{q_i^2-t^2}$ times the
normalized product of neighboring fields at $q^\mu(q_i/t)A$.\\[7pt]
Coefficient after changing symbols&$(u_i^{-1}-u_i)\widehat V(A)$,
with the same exact neighboring arguments.\\[3pt]
Image in $\mathcal K_v$&$(u_i^{-1}-u_i)F_v([P'])$ after applying $\rho$
to the changed polar coefficient.\\[3pt]
Prescribed regular value&
$\SymbolChange^{-1}\widehat W(A,1)$, whose image under $\pi$ is
$F_v([P])$.\\
\bottomrule
\end{tabular}
\end{center}

\begin{corollary}\label{ordinary:rank-one-regular-string}
In rank one, the normalized discrete projection of each prescribed
regular fused current on the \(q=1\) branch is the element of \(\mathcal K_v\) with its product of highest monomials as its only dominant monomial.
\end{corollary}

\begin{proof}
Each fundamental current has its highest term and one lowering.
If a selection of lowerings contains the first factor,
its inverse weight factor at the smallest spectral index lies outside the progression of spectral arguments.
Otherwise the first lowered factor immediately follows
a highest factor, and their relative factor at equal
remaining spectral arguments vanishes by \eqref{atlas:eq:J0}.
Adjacent lowered factors have the same ratio of spectral
arguments as the corresponding highest monomials, with relative
contraction one. Nonadjacent factors have spectral-index separation at
least four, so their weight-root factors have no
finite pole in a remaining spectral argument. The vanishing is therefore not
offset by a singular factor. Only the highest dominant
coefficient remains, and uniqueness in the algebra \(\mathcal K_v\) proves the
assertion.
\end{proof}

\subsubsection{The difference between the two current representatives}

In this subsubsection we compute the difference between the prescribed
regular fused current and the representative $\sigma(F_v([P]))$ of its
discrete image. The extraction order decides which
argument stays fixed while we remove the principal part. This choice
determines the arguments in the correction term.

\begin{proposition}[Dependence on the order of extraction]\label{marked:prop:two-slot}
For $P$ the section $\sigma$ of Section~\ref{atlas:sec:atlas}
uses the arguments $B=\tau A$ and $A$ in increasing order of
discrete labels. The first extraction varies the argument of
index $k+2$, keeping $A$ fixed. With the section's own assigned
arguments for $P'$ we have
\begin{equation}\label{marked:eq:correction}
 \sigma(F_v([P]))-\SymbolChange^{-1}\widehat W(A,1)
       =u_i\bigl(V_{\mathrm{actual}}(A)-V_{\sigma}\bigr).
\end{equation}
For the section $\sigma_{\rm rev}$ constructed with the reverse
word order, the first extraction keeps $B=\tau A$ fixed.
Writing $V_{\sigma_{\rm rev}}=\sigma_{\rm rev}(F_v([P']))$,
we obtain
\[
 \sigma_{\rm rev}(F_v([P]))-\SymbolChange^{-1}\widehat W(A,1)
  =u_i^{-1}\bigl(V_{\mathrm{actual}}(A/\rho_i)-V_{\sigma_{\rm rev}}\bigr).
\]
Both formulas use the common normalization of
Section~\ref{atlas:sec:atlas}.
\end{proposition}

\begin{proof}
Extracting the later argument first keeps $A$ fixed and makes
\(\lambda\) the first Laurent variable. The Laurent-polynomial
part at \(1\) is the regular value there minus the principal
part at the sole pole evaluated at \(1\). The latter contributes
\((u_i^{-1}-u_i)/(1-\rho_i^{-1})=-u_i\) times the lower product.
Thus Proposition~\ref{marked:lem:sole-pole} gives
\[
   (L_\lambda\widehat W)(A,1)
       =\widehat W(A,1)+u_i\widehat V(A).
\]
After this extraction there are no finite nonzero denominators
in the remaining scale, so its Laurent-polynomial extraction is
just evaluation. Applying \(\rho\) and using
Proposition~\ref{atlas:prop:KR} identifies the ordered word with
\(F_v([P])+u_iF_v([P'])\). Applying \(\SymbolChange^{-1}\) to
the extracted product gives, by the definition of \(\sigma\)
in Section~\ref{atlas:sec:atlas},
\[
 \sigma\bigl(F_v([P])+u_iF_v([P'])\bigr)
      =\SymbolChange^{-1}\widehat W(A,1)+u_iV_{\mathrm{actual}}(A).
\]
Subtracting \(u_iV_\sigma\) from both sides gives
\eqref{marked:eq:correction}.

For the alternative order the variable is \(y=\lambda^{-1}\),
and its pole is \(y=\rho_i^{-1}\). The polar coefficient
is minus the one in \eqref{marked:eq:res}, at the now fixed \(B\).
Indeed
\((1-\lambda/\rho_i)^{-1}=1-(1-\rho_i y)^{-1}\).
The first argument at the pole is \(A/\rho_i\), so the surviving
regular added term is \(u_i^{-1}\) times that lower product.
The same calculation with the reversed ordered word in the algebra \(\mathcal K_v\)
gives the second formula.
\end{proof}

Multiplying the correction by the changed highest scalar restores
the operator normalization at the regular point. With this scalar fixed,
the calculation extends to every pole and Laurent order.

\subsubsection{The contribution of every pole to a change of section}

In this subsubsection we express a change of section in terms of the
complete principal parts of the product after the change of normal
symbols. The formula applies to evaluation at a regular point and to
the finite part in a prescribed local coordinate.

In the first extracted variable $x$, the product after the
change of symbols decomposes as
\(\widehat W(x)=L_x\widehat W(x)+
\sum_{a,r}P_{a,r}(1-x/a)^{-r}\), where $a$ ranges over the finite
nonzero poles and $r\ge1$. With the remaining variables fixed,
$\Lambda$ denotes either evaluation at a regular argument $b$ or
extraction of the Laurent constant at $b$ in a prescribed local
coordinate. We assume that the Laurent-polynomial term at $b$
is the chosen representative of its projection,
\[
 \sigma\bigl(\rho((L_x\widehat W)(b))\bigr)
             =\SymbolChange^{-1}((L_x\widehat W)(b)).
\]
The section is linear over the scalars used in the following
combination, after a common scalar extension if necessary.
For $f=\rho\Lambda\widehat W$ the exact difference is
\begin{equation}\label{marked:eq:defect}
 \sigma(f)-\SymbolChange^{-1}\Lambda\widehat W
   =
 \sum_{a,r}\Lambda\bigl((1-x/a)^{-r}\bigr)
        \left(\sigma(\rho P_{a,r})-\SymbolChange^{-1}P_{a,r}\right).
\end{equation}
All fields and expansions here use the same
normalization. When later extractions are required they can
be applied to both sides in their specified variables.

Indeed the Laurent-polynomial part is regular at \(b\), so
\(\Lambda(L_x\widehat W)=(L_x\widehat W)(b)\). On applying $\rho$ and
then $\sigma$ to the decomposition, the Laurent-polynomial
part cancels with the corresponding term of the original field.
The remaining terms give \eqref{marked:eq:defect}. Each difference
in parentheses belongs to \(\ker\pi\).

To compare regular prescriptions, we need the individual pole
coefficients, since the scalars supplied by $\Lambda$ depend on
both the pole and the order. The sum of the projected coefficients alone need
not distinguish these contributions. The finite scalar functionals
of Theorem~\ref{marked:thm:probes} recover the full \(P_{a,r}\),
including the prescribed arguments and logarithmic derivatives.

We denote the classical limits at $q=1$ by $T_j^0(C)$ and
$Y_j^{\rm cl}(C)$. The latter is the full classical weight
field. Its zero-mode factor $Y_j^0=b_j\varkappa_j$ from
Section~\ref{qsc:free-bosons} is independent of $C$.

\begin{corollary}[The two orders in type $A_2$]\label{marked:cor:A2}
In type $A_2$, for the grid $Z_p=q^{p\bmod2}t^{-p}z$ assigned to the \(q=1\) branch, extraction in the later argument first gives the following result at an odd index $k$. The color $j$ is adjacent to $i$, the common argument is $C=Z_{k+1}$, and the normalized fundamental current is $T_j^\flat(C)=T_j(C)/\SymbolChange(Y_j(C))$.
The difference in \eqref{marked:eq:correction} is
\begin{equation}\label{marked:eq:A2}
            q\bigl(T_j^\flat(q^2C)-T_j^\flat(C)\bigr).
\end{equation}
It is nonzero at generic parameters. With \(q=e^{\hbar/2}\),
its term of first order in \(\hbar\) is
\(\hbar\, C\partial_C T_j^0(C)\), where \(T_j^0\) is the
classical current obtained at \(q=1\). For the reverse extraction order
one obtains the shift \(q^{-2}\) by taking \(k\) even.
\end{corollary}

\begin{proof}
For odd \(k\), \(A=q t^{-k}z\), so \(qt^{-1}A=q^2C\).
The lower field has one fundamental factor and its individual
normalizing scalar is invariant under a common dilation.
The two highest weight factors in \eqref{marked:eq:A2} have distinct
arguments and are independent as normal symbols. Equivalently,
the first term of the formal difference has highest derivative
\(C\partial_C Y_j^{\rm cl}(C)\), which is nonzero. If \(k\) is even
in the reverse order, the actual argument of the resulting expression is
\(q^{-1}tB=q^{-2}Z_{k+1}\). This verifies both assertions.
\end{proof}

\subsubsection{One assignment of spectral arguments for all length-one exchanges on the \texorpdfstring{\(q=1\)}{q=1} branch}

In this subsubsection we ask whether one assignment of spectral
arguments matches the lower product in every length-one exchange on the \(q=1\) branch.
The type $A_2$ example shows that the lower argument depends on which
input stays fixed as the other moves to the pole. We allow the choice of
fixed input to vary with the color.
In \(Z_{i,k}\) the integer \(k\) is the spectral index for the \(q=1\) branch.
The corresponding label in the weight torus is \(r=-k\), so increasing \(k\) by two shifts
the argument by the factor \(t^{-2}\).

\begin{theorem}[Compatible arguments for the length-one exchanges]\label{marked:thm:common}
We work at generic $q$ on one parity component of an irreducible
root system. We seek an assignment of nonzero arguments satisfying
$Z_{i,k+2}=t^{-2}Z_{i,k}$. At each exchange we may hold either
input fixed as the other moves to the first pole. Every factor
of the resulting neighboring product must have the argument
assigned to its label.

In rank at least two such an assignment exists precisely in
simply laced type. The fixed input is then the earlier one on
one bipartition class and the later one on the other. For some
common $a\ne0$, the values of $t^k Z_{i,k}$ on these classes
are $a$ and $qa$, respectively. Both choices of the first class
are possible.

In rank one every assignment satisfying the shift rule works.
\end{theorem}

\begin{proof}
The spectral shift rule makes \(a_i=t^k Z_{i,k}\) independent
of the allowed \(k\) for each color. We write $\varepsilon_{i,k}=1$
when the earlier input is fixed and $\varepsilon_{i,k}=-1$ when
the later one is fixed. Equations \eqref{marked:eq:marks}
and \eqref{marked:eq:correction} require
\begin{equation}\label{marked:eq:common-ordinary}
          a_j=q^\mu q_i^{\varepsilon_{i,k}}a_i
          \qquad(j\sim i,\ \mu\in M_{ji}),
\end{equation}
where $M_{ji}$ is the shift set in \eqref{marked:eq:marks}.
These are exact equations. The normally ordered products of highest monomials
distinguish their unordered multisets of weight factors with their arguments,
and the lower product in the exchange has exactly the
prescribed same-index neighbor multiplicities.

On a multiple bond, $i$ denotes its long color. Two different
\(\mu\)'s would give different values for the same \(a_j\).
In simply laced type the only \(\mu\) is zero, so any neighbor
forces \(\varepsilon_{i,k}\) to be independent of \(k\).
Along each bond the equations in the two directions give
\(\varepsilon_i+\varepsilon_j=0\), since \(q\) is generic.
Thus \(\varepsilon_i\) is a bipartite sign, and
\eqref{marked:eq:common-ordinary} gives the corresponding two
remaining spectral arguments. Conversely, a bipartite choice satisfies every equation, so
Proposition~\ref{marked:lem:sole-pole} shows that in the coefficient
at \(\lambda=\rho_i\) the neighboring fields occur at the
arguments assigned to their labels. This is a choice of fixed
input at each exchange. A
uniform order fixing the earlier input everywhere, or the later
input everywhere, would give equal signs at adjacent vertices.
It therefore fails already in type $A_2$.
\end{proof}

\subsubsection{Expansion around coincident neighboring arguments}

In this subsubsection we compare the lower product on a multiple
bond at its exact arguments with its value at a common center. At a
long-root pole, the coefficient has two or three short-root factors
at distinct arguments. We vary those arguments independently in the
Taylor expansion of the complete normalized product.

\begin{proposition}[Relative shifts on a multiple bond]\label{marked:prop:split}
For a short neighbor $j$ in \eqref{marked:eq:marks} with
$m=-c_{ji}>1$, we compare the normalized lower product at
$Z_s=q^{\mu_s}C$ with its value at $Z_s=C$ for all $s$, using
the same center $C=q_it^{-1}A$ in both products. Here
$\mu_s=m+1-2s$ and $D_s=Z_s\partial_{Z_s}$ for $1\le s\le m$.
The difference is obtained by applying
\[
   \exp\!\left(\frac{\hbar}{2}\sum_{s=1}^m \mu_s D_s\right)-1
\]
to the product at independent arguments and then setting
$Z_1=\cdots=Z_m=C$. In the normalization given by the highest
input monomials, the first
nonzero term of this change is
\begin{equation}\label{marked:eq:split}
 \frac{\hbar^2}{8}\sum_{s=1}^m\mu_s^2\,
 \left((T_j^0)^{m-1}D^2T_j^0
              -(T_j^0)^{m-2}(DT_j^0)^2\right)
       \prod_{l\sim i,\ l\ne j} T_l^0 .
\end{equation}
Here $D=C\partial_C$ and all classical fields are evaluated
at the reduced center $C|_{q=1}$, equal to $t^{-1}A$ for fixed $A$.
The same formula holds with
generic integral insertions at independent spectral arguments,
with their classical factors included in the common normalization.
\end{proposition}

\begin{proof}
All lower factors have the same spectral index for the \(q=1\) branch.
Lemma~\ref{ordinary:equal-depth} cancels the denominators at that
index while the arguments are independent. The remaining spectral
binomials have nonzero \(t\)-degree, so they are units near the
coincident arguments over the formal coefficient ring for the \(q=1\) branch.

Before restriction, clearing the denominators in the Wick formula
gives an integral numerator. Each canceled factor has nonzero reduction as a Laurent
polynomial in those arguments, so the product of these factors
has valuation zero. Exact division over the fraction field thus
preserves the valuation of the numerator. Equivalently, the change
of normal symbols and its integral inverse act regularly at the
coincident arguments. The Taylor expansion moving the short
arguments by \(e^{\mu_s\hbar/2}\) is therefore defined in the
formal ring, also with additional generic insertions at independent spectral arguments.

The product, including its normalization determined by the highest monomials, is symmetric
under permutation of the \(m\) short factors. For normalized
Wick factors this follows from reciprocity of the root--weight
and root--root rational contractions, and extends to their
logarithmic derivatives by differentiation at independent arguments.
The first operator \(\sum_s\mu_s D_s\) therefore vanishes
at equal arguments because \(\sum_s\mu_s=0\). For the second
derivative it suffices to take the reduction of the regular
germ. It is the product of the classical currents with contractions omitted,
since all relative contractions at independent arguments reduce to
one. The relation
\(\sum_{s\ne r}\mu_s\mu_r=-\sum_s\mu_s^2\)
gives \eqref{marked:eq:split}. Its highest derivative contains
\((Y_j^{\rm cl})^m D^2\log Y_j^{\rm cl}\) with a nonzero coefficient.
The other highest factors are independent, so this term
is nonzero. Separated inserted fields preserve the symmetry and
regularity. At higher orders their contractions and the
highest scalar are differentiated along with the normally ordered product.
\end{proof}

\noindent\textit{Example.}
On a double bond the shifts are $1$ and $-1$. For fixed $A$,
with $T=T_j^0$ and the other factors suppressed, the quadratic
term is
\[
 \frac{\hbar^2}{8}(D_1-D_2)^2\bigl(T(Z_1)T(Z_2)\bigr)
       \big|_{Z_1=Z_2=t^{-1}A}
    =\frac{\hbar^2}{4}\bigl(TD^2T-(DT)^2\bigr).
\]

For longer strings the same separation of the neighboring
arguments occurs at each position. We must also account for
the apparent poles at the interior positions.

\subsection{Operator realization of the folded \texorpdfstring{$T$}{T}-system}\label{ex:sec:folded-fusion}

In this subsection we construct normalized fused currents and prove
the folded $T$-system at every fusion length. We first establish joint
regularity and show that the possible poles at interior positions
cancel. A regular value and the coefficient at the remaining pole
then give the two exchange terms. We keep the neighboring arguments
separate throughout.

In the folded $T$-system of Section~\ref{atlas:sec:source-charts}
two intervals of length $k$ differ by one same-color step
\cite[Theorem~6.9]{JLO}. We now use $k$ for the fusion length.
The parameters are $q_i=q^{d_i}$, $\rho_i=q_i^2$, $p_i=q_i/t$
and $\tau=t^{-2}$, so $p_i^2=\rho_i\tau$. We retain the shift
sets $M_{ji}$ of \eqref{marked:eq:marks}.
The notation $\mathcal N[\cdots]$ denotes the ordered product
divided by all pair contractions of the highest monomials. For a
block, the highest monomial is the product of the highest monomials
of its constituents. At a jointly regular restriction, Wick
factorization gives the same normalized product whether we first
form the blocks or concatenate their lists of fundamental fields.
An allowed list $S$ of insertions is a finite, possibly empty,
ordered list of finite normally ordered expressions with root
derivatives as in Definition~\ref{qsc:fieldclass}. Each has a
designated highest monomial with nonzero coefficient.
Their arguments are generic and independent. We require that the
cross contractions with the blocks be jointly regular at the
restrictions used below.

For each $k\ge1$, the \emph{normalized fused current} $K_{i,k}$
and the product $L_{i,k}$ of neighboring strings are
\begin{align*}
 K_{i,k}(z)&=\mathcal N[T_i(z),T_i(\tau z),\ldots,
                                     T_i(\tau^{k-1}z)],\quad K_{i,0}=1,\\
 L_{i,k}(z)&=\mathcal N[\,K_{j,k}(q^\mu p_i z):
                                      j\sim i,\ \mu\in M_{ji}\,].
\end{align*}
The blocks in the second line have independent scale variables
before the stated restriction. This convention distinguishes, for
example, the three fields of the short neighbor of the long $G_2$
vertex at arguments $q^{-2}p_i z,p_i z,q^2p_i z$.
In particular $K_{i,1}=T_i$. The subscript $k$ in $K_{i,k}$ is
an integer, whereas $K_{i,\tau}$ denotes a screening subalgebra.

By an \emph{operator realization of the folded $T$-system} we
mean the recovery of its two current products by regular evaluation
and extraction of a complete polar coefficient. Both operations
retain the exact spectral arguments and scalar normalizations.
Identifying the normalized projection of $K_{i,k}(z)$ with the
interval element $T^{(i)}_{k,r}$ also requires comparing their
monomial coefficients. Corollary~\ref{ex:typeA-string} gives
this identification in type $A$. The discrete exchange uses
the multiplication $\star$ in $\mathcal K_v$.

For the fundamental pair the coefficient at the first pole at $w=p_i^2z$
is $c_i L_{i,1}(z)$ in the variable $1-w/(p_i^2z)$, where
\[
 c_i=\frac{(\rho_i-1)(t^2-1)}{\rho_i-t^2}.
\]
Proposition~\ref{ord:primitive-test} proves this identity of full
fields in the normalization given by the highest input monomials.
Passing to the highest output monomials removes one root of color
$i$ at $R=p_i z$. For an inserted field $T_j(w)$ we compute its
contraction with this root while $w$ is independent. The factor
is $1$ for $j\ne i$ and $J_i(w/R)$ for $j=i$, where
\[
 J_i(x)=\frac{(1-q_i t x)(1-q_i^{-1}t^{-1}x)}
                   {(1-q_i t^{-1}x)(1-q_i^{-1}t x)}.
\]
If the designated highest monomials of $S$ have product
$\prod_{j,w}Y_j(w)^{m_{j,w}}$ with $m_{j,w}\in\mathbb Z$, the
change of normalization therefore contributes
\[
 \Gamma_i(R;S)=\prod_w J_i(w/R)^{m_{i,w}},\qquad
 \Gamma_i(R;\varnothing)=1 .
\]
The inserted fields themselves remain in the normalized product.

The next estimate controls the formal expansion at $q=1$.
In a coordinate $a=a_0\exp(\hbar x)$, differentiating a contraction
by $a\partial_a=\hbar^{-1}\partial_x$ can cost a power of $\hbar$.
The coefficients of the fundamental fields supply one compensating
power for every order of differentiation.

\begin{lemma}[Derivative weights on the \(q=1\) branch]
\label{ex:ordinary-derivative-weights}
In each prescribed fundamental field \(T_i\), the coefficient of
a product of logarithmic root derivatives of total differential
order \(J\) belongs to
\(\hbar^J R_-\).
Here a product $\prod_\nu D^{r_\nu}\log A_{i_\nu}$ has total
differential order $J=\sum_\nu r_\nu$.
\end{lemma}
\begin{proof}
The \(B,C,G_2\) fields and the \(F_4\) endpoint fields are
derivative-free and regular by
Lemma~\ref{app:ordinary-starting-fields}. For the two interior $F_4$ fields obtained by taking residues of endpoint
products, the scaled-coordinate calculation in
Lemma~\ref{app:ordinary-F4-leaves} assigns a factor $\hbar^J$ to Taylor
degree $J$.

In simply laced type, the change
\((q',t')=(t^{-1},q^{-1})\) used in
Proposition~\ref{mq:raw} preserves the displayed constructions in
\(p,S,\kappa\) and takes the divisor $t=1$ to the divisor $q'=1$ in the primed parameters.
The derivative-free starting terms and the adjoint degree-one
correction satisfy the estimate for the \(t=1\) branch. Proposition~\ref{prop:rees}
preserves it under the divided residue constructions. After renaming the primed parameters as \(q,t\), the parameter
change gives the required estimate for the prescribed fields on the
\(q=1\) branch.
\end{proof}

We first apply this estimate to a single string and to two strings
at the regular value of their relative scale. All arguments vary
independently before we impose the progressions.

\begin{lemma}[Joint regularity of the prescribed fused currents]
\label{ex:KRregularity}
For $k\ge1$ and $\tau=t^{-2}$, the normalized product defining
$K_{i,k}(z)$, viewed initially as a function of independent arguments,
is jointly regular near the progression
$(z,\tau z,\ldots,\tau^{k-1}z)$.
For the two progressions starting at $z$ and $\tau z$ and any
list $S$ of insertions at independent spectral arguments, we have
\[
 \mathcal N[K_{i,k}(z),K_{i,k}(\tau z),S]
 =\mathcal N[K_{i,k+1}(z),K_{i,k-1}(\tau z),S].
\]
These restrictions are integral over $R_-$ for the empty list
and, more generally, when the insertions and their regular
cross contractions are integral at $q=1$ at the independent arguments.
\end{lemma}

\begin{proof}
By Proposition~\ref{ord:sheet-bounds} there are no equal-index
poles. At a positive difference of spectral indices a pole with
earlier color $i$ requires $q$-exponent at least $2d_i$. Both
progressions lie on the even part of the grid
$z_n=q^{n\bmod 2}t^{-n}z$, so all their pair ratios have
$q$-exponent zero. Each candidate pair divisor through the
restriction has zero principal part with the other arguments
generic. Its prime factor therefore cancels before restriction.

We give the integrality argument also for the scaled coordinates
needed at the pole. For independent variables $x_a$ we write
\[
        z_a=q^{e_a}t^{-k_a}z\exp(\hbar x_a),\qquad q=e^{\hbar/2}.
\]
In each derivative-free relative contraction the total exponent
of the factors $1-q^A t^B z_b/z_a$ is zero for each fixed $B$,
by reduction to one at $q=1$ with $z_b/z_a$ independent
(Proposition~\ref{p:wick}). After substitution, a factor can
fail to be a unit only for $B=k_b-k_a$. In that group it is
\[
 1-\exp(\hbar L)=-\hbar L\bigl(1+\tfrac12\hbar L+\cdots\bigr),
 \qquad L=x_b-x_a+(A+e_b-e_a)/2.
\]
The series in parentheses is a unit. The total exponent of
$\hbar$ is the sum of the exponents in this group, hence zero.
Only the affine linear factors $L$ need to be inverted, as in
Lemma~\ref{lem:balance} with the roles of $q$ and $t$ interchanged.

For logarithmic root derivatives we vary the root arguments by
auxiliary factors $\exp(\hbar y)$ as in Proposition~\ref{prop:rees}.
An Euler derivative in the original argument acts as
$\hbar^{-1}\partial_y$. At total differential order $J$ the
factor $\hbar^J$ of Lemma~\ref{ex:ordinary-derivative-weights}
cancels the resulting $\hbar^{-J}$.
Consequently the coefficients have no negative powers of $\hbar$
after inversion of finitely many such linear factors. Their
denominator orders are bounded by the finite Wick formula.
Regular insertions at independent scales contribute no further
collision factors.

A canceled divisor can be removed over this integral ring.
Indeed, after clearing the linear denominators, divisibility
by a monic linear factor over the fraction field gives zero
remainder over $R_-$ as well, coefficient by coefficient in
$\hbar$. With $e_a=0$ the factors through the two progressions
have all canceled. The remaining linear factors are nonzero at
$x_a=0$, which proves integrality there.

We can now evaluate the product directly on the two progressions.
Their intersection has length $k-1$ and their union has length
$k+1$. Both sides contain each argument in the intersection twice
and every other argument once. By joint regularity and rational
reciprocity, the two groupings give the same restriction of the
normalized product, with the arguments of $S$ still independent.
\end{proof}

\begin{lemma}[Cancellation at interior positions]\label{ex:KRinterior}
For a color $i$ and $k\ge1$, the arguments are $A_r=\tau^rz$,
$0\le r<k$, and independent $B_s$, $1\le s\le k$, near
$\rho_i\tau^sz$. In the normalized ordered product
\[
 \mathcal N[T_i(A_0),\ldots,T_i(A_{k-1}),
             T_i(B_1),\ldots,T_i(B_k),S],
\]
with the arguments in $S$ independent, the only candidate divisors
through this point are $B_{r+1}=p_i^2A_r$. Every such divisor
with $r<k-1$ cancels from the normalized product before the
moving arguments are restricted to their common scale.
\end{lemma}

\begin{proof}
By Propositions~\ref{ord:sheet-bounds} and~\ref{ord:primitive-test},
a pair of color $i$ at positive separation and $q$-exponent $2d_i$
can have a pole only at separation two, where it is simple.
In the opposite order the exponent is negative, and equal indices
are regular. Hence the only candidates have $s=r+1$.
For $r<k-1$ the stationary progression also contains $A_{r+1}$.
Its insertion into the fundamental residue
contributes the factor
\[
 J_i(A_{r+1}/(p_iA_r))=J_i(q_i^{-1}t^{-1})=0.
\]
The resulting neighboring fields have regular contraction with the
remaining stationary product by the adjacent-color bounds.
The other moving arguments remain generic, so this zero annihilates
the full residue on the divisor. The associated prime
therefore cancels from every coefficient before restriction
to the intersection. Among the $k$ simultaneous candidates,
only the last divisor $B_k=p_i^2A_{k-1}$ remains.
\end{proof}

\noindent\textit{Example.}
For $k=2$ we have $A_0=z$, $A_1=\tau z$. On $B_1=p_i^2z$ the
factor $J_i(A_1/(p_i A_0))=J_i(q_i^{-1}t^{-1})=0$ kills the
residue while $B_2$ is still independent. At $B_2=p_i^2 A_1$
there is no successor $A_2$ to supply this zero.

We will need two regularity statements when taking the coefficient
on the last divisor. One concerns the output strings, the other
the remaining input pair.

\begin{lemma}[Regularity of the neighboring blocks]\label{ex:KRsplit}
For a color $i$, $k\ge1$ and $z\ne0$ the following hold.
\par\noindent\textup{(a) \textbf{Attaching the last factors.}} The
resulting neighboring blocks have reference scales $a_{j,\mu}^0=q^\mu p_i z$,
where $j\sim i$ and $\mu\in M_{ji}$. The normalized product
\[
 \mathcal N[\,K_{j,k}(a_{j,\mu}):
                       j\sim i,\ \mu\in M_{ji},\ S\,]
\]
is jointly regular in the independent block scales $a_{j,\mu}$
near $a_{j,\mu}=a_{j,\mu}^0$. The final fundamental factors can be attached to the shortened blocks
$K_{j,k-1}$ in increasing order of $\mu$ within each color. Each such regular restriction
commutes with specialization of the shortened block scales and
gives the displayed product at its prescribed arguments.

\noindent\textup{(b) \textbf{Removing the pole of the shortened pair.}}
For $k\ge2$ we write $R=p_i\tau^{k-1}z$. The
last neighboring arguments $w_{j,\mu}$ remain independent near
$q^\mu R$. If the shortened input product has at most a simple
pole at $\lambda=\rho_i$, then
\[
 (1-\lambda/\rho_i)\,
 \mathcal N[\,K_{i,k-1}(z),K_{i,k-1}(\lambda\tau z),
       T_j(w_{j,\mu}):j\sim i,\ \mu\in M_{ji},\ S\,]
\]
is jointly regular at $\lambda=\rho_i$ and
$w_{j,\mu}=q^\mu R$. In both assertions the additional arguments
in $S$ remain independent.
\end{lemma}
\begin{proof}
For (a) we apply Proposition~\ref{ord:sheet-bounds} near
$a_{j,\mu}=q^\mu p_i z$. On a multiple bond, two blocks of the
same color at adjacent shifts can have a pole only at a field
with a successor in the block of smaller shift.
As in Lemma~\ref{ex:KRinterior}, the zero of $J_j$ cancels this
pole before we fix the second scale. The proposition excludes the
ratio $q^4$ between the outer short blocks in $G_2$. For distinct
neighbor colors the $q$-exponents differ by at most one, so these
pairs are regular as well.

We can therefore form the shortened blocks at independent scales
and attach the final fields in increasing order of shifts within
each color. At each attachment the smaller-shift block already
contains the successor needed for cancellation. Relative to every
still shortened block of the same color, the new field has a
greater index and a smaller $q$-exponent, excluding a pole.
Each attachment thus commutes with specialization of the shortened
block scales, even if the product with all fundamental arguments
independent has a pole at the intersection of the specified divisors.

For (b) the last neighboring factors have equal index and hence
are regular with one another. Relative to an earlier stationary
field their $q$-exponents are $d_i+\mu<2d_i$. Relative to an earlier
moving field at $\lambda=\rho_i$ they are $\mu-d_i<0$.
Proposition~\ref{ord:sheet-bounds} excludes a pole in either case.
Thus $1-\lambda/\rho_i$ removes the only possible pole, giving
joint regularity.
\end{proof}

\begin{theorem}[Operator realization of the folded $T$-system]\label{ex:KR}
For any finite type, color $i$ and length $k\ge1$, we use
$\tau=t^{-2}$, $\rho_i=q_i^2$ and $p_i=q_i/t$. For $z\ne0$ and an
allowed list $S$ of insertions at independent arguments, we write
\[
 F_{i,k}(\lambda;z,S)=\mathcal N[K_{i,k}(z),K_{i,k}(\lambda\tau z),S].
\]
We evaluate the regular and polar coefficients over $\mathbb C(q,t)$.
\begin{enumerate}
\item \textbf{Fusion.}
The restrictions defining $K_{i,k}$ and $L_{i,k}$ are regular.
Both fields have coefficients in the integral lattice over $R_-$,
intertwine every $Q_j^-$ and have coefficient one at their
designated highest monomials.
\item \textbf{Overlapping strings.}
The product is regular at $\lambda=1$, with value
\begin{equation}\label{ex:upper}
 F_{i,k}(1;z,S)=\mathcal N[K_{i,k+1}(z),K_{i,k-1}(\tau z),S].
\end{equation}
\item \textbf{Neighboring strings.}
The pole at $\lambda=\rho_i$ is simple. In the coordinate
$u=1-\lambda/\rho_i$ its complete polar coefficient is
\begin{equation}\label{ex:lower}
 [u^{-1}]F_{i,k}(\rho_i(1-u);z,S)
 =C_{i,k}\left(\prod_{r=0}^{k-1}\Gamma_i(p_i\tau^rz;S)\right)
          \mathcal N[L_{i,k}(z),S],
\end{equation}
where
\begin{equation}\label{ex:constant}
 C_{i,k}=(1-\rho_i)(1-t^{2k})
       \frac{\prod_{a=1}^{k-1}(1-\rho_i t^{2a})}
            {\prod_{a=1}^{k}(\rho_i-t^{2a})}.
\end{equation}
After division by $C_{i,k}$ and conversion to the normalization
given by the highest output monomials, the coefficient is
$\mathcal N[L_{i,k}(z),S]$.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{ex:KR}]
Lemmas~\ref{ex:KRregularity} and~\ref{ex:KRsplit}(a) give the two
regular restrictions in (1). The normalized products at independent
arguments intertwine the screenings, and the equations persist
under regular restriction by the argument of Lemma~\ref{qsc:principal}.
The product of the highest terms has coefficient one. All other
terms have lower finite weight. Lemma~\ref{ex:KRregularity}
also gives integrality for $K_{i,k}$ and proves (2).
We will deduce integrality for $L_{i,k}$ from the scaled expansion
of the pair in (3).

We prove \eqref{ex:lower} by induction on $k$. The case $k=1$
is Proposition~\ref{ord:primitive-test}. For $k>1$,
Lemma~\ref{ex:KRinterior} leaves only the simple divisor
$B_k=p_i^2 A_{k-1}$. We take its coefficient first, with
$B_1,\ldots,B_{k-1}$ independent. Writing $R=p_i A_{k-1}$,
we obtain the fields $(T_j(q^\mu R))_{j,\mu}$ and the scalar
$c_i\Gamma_i(R;S)$. The remaining inputs contribute
$J_i(A_r/R)$ for $0\le r<k-1$ and $J_i(B_s/R)$ for $1\le s<k$.
We now set $B_s=\lambda\tau^s z$ for $s<k$. The coordinate
$1-B_k/(p_i^2 A_{k-1})$ on the common scale is $u$.

The remaining product is the length-$(k-1)$ pair with the new
neighbors inserted. By the induction hypothesis it has at most
a simple pole in $u=1-\lambda/\rho_i$. Lemma~\ref{ex:KRsplit}(b)
allows us to restrict the neighboring arguments before or after
evaluating $u$ times that product at $u=0$. The last moving
factor, with $s=k-1$, is
\[
 J_i(q_i t(1-u))=
 \frac{1-\rho_it^2}{(1-\rho_i)(1-t^2)}u+O(u^2).
\]
Only the linear term of this zero times the polar coefficient of
the shortened pair survives. The new insertions have colors
$j\ne i$, so they contribute no additional $\Gamma_i$ factors.
The induction hypothesis leaves precisely the factors for
$r<k-1$, in addition to $\Gamma_i(R;S)$.
Lemma~\ref{ex:KRsplit}(a) attaches the last neighboring fields
to the shortened output, giving $\mathcal N[L_{i,k}(z),S]$.
Substitution of the remaining $J_i$ factors gives
\[
 C_{i,1}=c_i,\qquad
 \frac{C_{i,k}}{C_{i,k-1}}=
 \frac{(1-t^{2k})(1-\rho_it^{2k-2})}
      {(1-t^{2k-2})(\rho_i-t^{2k})}.
\]
Multiplication of these ratios gives \eqref{ex:constant}.
For generic independent arguments the product of the designated
highest terms of $L_{i,k}$ and the insertions is nonzero. Its
coefficient in \eqref{ex:lower} is multiplied by nonzero rational
factors, so the pole is simple. Throughout the induction extraction
uses the entire normalized product, with the Taylor terms of both
the contractions and the normally ordered fields.

It remains to check integrality of $L_{i,k}$. We take
$S=\varnothing$ and write $\lambda=\rho_i\exp(\hbar x)$.
In the scaled coordinates of Lemma~\ref{ex:KRregularity} the two
strings have $q$-exponents $0$ and $2d_i$, respectively. We first
form each string with its own scale. The internal divisors through
each progression cancel as in that lemma. At generic $x$ the
remaining cross denominators, after the powers of $\hbar$ cancel,
are products of units and powers of $x+c$ with $c$ constant.
Thus the scaled product has coefficients integral in $\hbar$
with a fixed bound on the powers of $x$ in the denominator at
zero. In particular its $x^{-1}$ coefficient is integral. Since
$u=1-\exp(\hbar x)$ and the pole is simple, \eqref{ex:lower} gives
\[
 [x^{-1}]F_{i,k}(\rho_i e^{\hbar x};z,\varnothing)
               =-\frac{C_{i,k}}{\hbar}\,L_{i,k}(z).
\]
By \eqref{ex:constant}, $-C_{i,k}/\hbar$ has constant term $d_i$.
It is a unit of $R_-$, proving the remaining assertion of (1).
\end{proof}

The folded \(T\)-system in \(\mathcal K_v\) pairs two length-\(k\)
intervals with left endpoints \(a\) and \(a+2\). Its upper
monomial is their union times their intersection. For each
adjacent \(j\), the lower monomial contains \(m_{ji}\) interval
factors of color \(j\), each of length \(k\) with left endpoint
\(a+1\). The different arguments \(q^\mu p_i z\) in
\eqref{ex:lower} explain these multiplicities before passing to one
spectral index for the \(q=1\) branch. To compare the lower term of the
current exchange with the representative chosen for the lower monomial in
$\mathcal K_v$, we assign an independent scale to each neighboring block
and evaluate the regular product at the target arguments. Evaluating those blocks at
a common scale before extracting the residue of the operator product can give a
different operator.

In the order $T^{(i)}_{k,r}\star T^{(i)}_{k,r+2}$ of
Section~\ref{atlas:sec:source-charts}, the discrete coefficients
are $v^{\alpha_{i,k}}$ and $v^{\alpha_{i,k}+d_i}$ by
\eqref{ex:based}. For $z=t^{r+2k}a_0$ the labels of $K_{i,k}(z)$
decrease from $r+2k$ to $r+2$ in steps of two. The block at
$\tau z$ has lower endpoint $r$. Thus the current blocks in
\eqref{ex:upper} correspond on the input side to the reverse
discrete order. The scalar $C_{i,k}$ belongs to the meromorphic
Wick product and is removed in normalizing its lower coefficient.
Repeated interval translations reach all fundamental generators
of $\mathcal K_v$ \cite[Section~9]{JLO}. The calculation concerns
the two exchange terms at each length. Other pole divisors of
a pair of long-root fused currents require separate
operator-product calculations.

\begin{example}\label{ex:ordinary-B2}
In the two-layer chart of type \(B_2\) associated with the \(q=1\) branch, $U$ denotes the long
color and $V$ the short color. The indices in its variables are the
discrete labels of Section~\ref{atlas:sec:source-charts}. Each label
is the negative of the spectral index of the current argument
measured from the same origin.
Its mutable variables are $U_0,V_1$, and its frozen variables $H,K$ are
the length-two fused currents of the respective colors,
with labels in the discrete algebra $(0,2)$ and $(1,3)$.
In the order $(U_0,V_1,H,K)$, the extended exchange matrix and skew-symmetric commutation form are
\[
 \widetilde B=
 \begin{pmatrix}0&1\\-2&0\\1&-1\\0&1\end{pmatrix},
 \qquad
 \lambda=
 \begin{pmatrix}0&2&0&0\\-2&0&0&0\\0&0&0&0\\0&0&0&0\end{pmatrix}.
\]
The frozen rows record the upper length-two monomials, and the mutable
entries record the neighboring multiplicities. Direct multiplication gives
\(\widetilde B^{\mathsf T}\lambda=(\operatorname{diag}(4,2)\mid0)\).
The two successive exchanges in order of the discrete algebra are
\begin{equation}\label{ex:eq:B2-source-exchanges}
 U_0\star U_2=H+q^2V_1^{\star2},\qquad
 V_1\star V_3=K+qU_2.
\end{equation}
Here $e_X$ denotes the coordinate vector for the listed variable
$X$. In the first exchange $b_1^+=e_H$ and $b_1^-=2e_{V_1}$.
The half-pairing with $e_{U_0}$ is zero for the frozen term and
two for the other term. To compute the second exchange we update
the column at $V_1$ by \eqref{quant:exchange-matrix}. In
particular, the entry in the frozen row $H$ becomes
$b'_{H,2}=-1+1\cdot1=0$. Thus the second column is
$-e_{U_2}+e_K$. By \eqref{quant:exchange-form},
$\lambda'(e_{V_1},e_{U_2})/2=1$. Reversing the two products gives
\begin{equation}\label{ex:eq:B2-reversed-exchanges}
 U_2\star U_0=H+q^{-2}V_1^{\star2},\qquad
 V_3\star V_1=K+q^{-1}U_2.
\end{equation}

Which of \eqref{ex:eq:B2-source-exchanges} and
\eqref{ex:eq:B2-reversed-exchanges} corresponds to the ordered
product $\mathcal N[T_U(z),T_U(w)]$? This product is regular at
the fusion point $w=t^{-2}z$. Its first long--long pole is
at \(w=q^4t^{-2}z\). With the common reference argument
\(\zeta=t^{-2}z\), the correspondence between arguments and indices is
\[
\begin{array}{c|r|r}
\text{field argument}&\text{spectral index relative to }\zeta
                    &\text{discrete label}\\ \hline
 z&-2&2\\
 q^4t^{-2}z&0&0\\
 qt^{-1}z&-1&1\\
 q^3t^{-1}z&-1&1
\end{array}
\]
The remaining powers of \(q\) are retained in the full spectral arguments.
Thus the ordered current product corresponds to \(U_2\star U_0\)
in the first equation of \eqref{ex:eq:B2-reversed-exchanges}.
The short output arguments have the same discrete label and differ
by a factor of \(q^2\). We retain both arguments through coefficient
extraction.

For the local coordinate \(u=1-w/(q^4t^{-2}z)\), the polar
coefficient from \eqref{ex:lower} is
\[
 [u^{-1}]\mathcal N[T_U(z),T_U(w)]
 =\frac{(1-q^4)(1-t^2)}{q^4-t^2}
       \mathcal N[T_V(qt^{-1}z),T_V(q^3t^{-1}z)].
\]
This scalar belongs to the original operator normalization.
After the change of normal symbols \(\SymbolChange\), with
\(x=t^2w/z\), the lower dominant coefficient is
\[
                   q^{-2}\frac{1-x}{1-q^{-4}x}.
\]
Its values at zero and infinity are \(q^{-2}\) and \(q^2\), and its
polar coefficient at \(x=q^4\) is \(q^{-2}-q^2\).
The endpoint values reproduce the coefficients in the two orders
of multiplication in the quantum torus. The polar coefficient is
their difference. The raw
operator coefficient also retains the exact neighboring arguments and
the scalar in \eqref{ex:constant}.
\end{example}

The two specializations of $C_{i,k}$ use different vanishing factors.
At $q=1$ the quotient $C_{i,k}/(1-\rho_i^{-1})$ specializes to $-1$
by cancellation of the factors $1-t^{2a}$ in \eqref{ex:constant}.
At $t=1$ the quotient $C_{i,k}/(1-t^2)$ specializes to
$(-1)^k k$, since
$(1-t^{2k})/(1-t^2)=1+\cdots+t^{2k-2}$.
Already for $k=1$, the generic scalar has a pole along $q_i=t$.
Thus these evaluations at generic points of $q=1$ and $t=1$ do not determine
an extension through that divisor. They determine the corresponding limits of the
Laurent coefficients, while Theorem~\ref{quant:nogo} still
applies to the quantum torus products.

\subsection{Higher poles in the exceptional exchanges on the \texorpdfstring{\(q=1\)}{q=1} branch}
\label{ex:higher-ordinary}

In this subsection we study the poles of normalized products of two
fundamental currents on the $q=1$ branch in types $E_7$ and $E_8$. With $s=q/t$, the row
$(i,j;d)$ refers to the ordered product $\mathcal N[T_i(z),T_j(w)]$
at $w=s^dz$. Here $d>0$ is the separation of the spectral indices,
and $u=1-w/(s^dz)$ is a local coordinate. For each ordered pair
we first determine the least separation at which a pole occurs.
We then show how regular values and derivatives of the product at
independent arguments determine the coefficients at higher poles.

For $E_n$, $n=7,8$, we label the chain $1,\ldots,n-1$ and attach
vertex $n$ to vertex $3$. The table gives the corresponding labels
in Section~\ref{qsc:types-and-nodes}.
\begin{center}
\begin{tabular}{@{}lrrrrrrrr@{}}
\toprule
Local label & $1$ & $2$ & $3$ & $4$ & $5$ & $6$ & $7$ & $8$\\
\midrule
$E_7$ in Section~\ref{qsc:types-and-nodes} & $1$ & $3$ & $4$ & $5$ & $6$ & $7$ & $2$ & --\\
$E_8$ in Section~\ref{qsc:types-and-nodes} & $1$ & $3$ & $4$ & $5$ & $6$ & $7$ & $8$ & $2$\\
\bottomrule
\end{tabular}
\end{center}
In both types the branching vertex has local label $3$.
The minuscule current of $E_7$ and the adjoint current of $E_8$
are $T_6$ and $T_7$ here, respectively, and $T_7$ and $T_8$ in
Section~\ref{qsc:types-and-nodes}.

$A$ is the adjacency matrix of $E_n$ and $I_n$ the identity
matrix. The recurrence $H_0=0$, $H_1=I_n$,
$H_{b+1}=AH_b-H_{b-1}$ gives the generating series
$\sum_{b\ge1}H_b x^{b-1}=(I_n-xA+x^2I_n)^{-1}$. The inverse
Cartan coefficient for the ordered row $(i,j;d)$ is therefore
$(H_{d-1})_{ij}=[x^{d-2}](I_n-xA+x^2I_n)^{-1}_{ij}$.
Starting with the identity matrix at $d=2$, we count each
positive entry once for each spectral-index separation through $d=h$. The Coxeter
numbers are $h=18,30$ for $E_7,E_8$, respectively. The counts by inverse Cartan coefficient are
\[
\begin{array}{c|rrrrrr|r}
 &1&2&3&4&5&6&\mathrm{total}\\ \hline
 E_7&210&66&15&3&0&0&294\\
 E_8&390&195&80&35&10&5&715 .
\end{array}
\]
Each column counts rows $(i,j;d)$ with the indicated positive
entry of $H_{d-1}$. This entry gives a candidate multiplicity.
The full Wick expansion determines the actual pole order and
its coefficients. At the first pole the path between $i$ and $j$
also gives an independent formula for the resulting field.

For $L=\operatorname{dist}(i,j)$ the first spectral-index separation is $d=L+2$.
The coefficient is one because the shortest walk is unique.
Along the path $i=i_0,i_1,\ldots,i_L=j$, $N_k$ denotes the
neighbors of $i_k$ outside the path. All smaller positive spectral-index separations
are regular. At $w=s^{L+2}z$ the operator pole is simple, and
its coefficient in $1-w/(s^{L+2}z)$ is
\[
 \frac{(q^2-1)(t^2-1)}{q^2-t^2}\,
 \mathcal N[T_v(s^{k+1}z):0\le k\le L,\ v\in N_k].
\]
The displayed product is jointly regular, and an empty list means
the identity. The proof is given with
Theorem~\ref{ord:path-first} in the appendix. For a further row,
the actual polar coefficients are obtained by Taylor expansion of
the full Wick formula of Proposition~\ref{p:wick}, differentiating
both its scalar factors and its normally ordered factors. To compare the
polar coefficients with the representatives chosen by a section of the
discrete projection, we expand those representatives in the input
normalization, retaining their exact arguments.

\subsubsection{Prescribed fields for Laurent coefficients in exceptional types}

In this subsubsection we count the rows for which independent
formulas are available and examine the larger inverse Cartan
coefficients in type $E_8$. We compare the Laurent expansions
in a common coordinate $u$. A change of coordinate can affect
the constant term at a simple pole and the coefficients of
$u^{-r}$, $1\le r<m$, at a pole of order $m>1$.

The $E_7$ list has $291$ rows of multiplicities one through
three and three rows of multiplicity four,
$(3,3;8),(3,3;10),(3,3;12)$. The $E_8$ list has $700$ rows
of multiplicity at most four.

Theorem~\ref{ord:path-first} gives one first pole for each ordered
pair. Lemma~\ref{ord:exceptional-inventory} and
Proposition~\ref{ord:specified-sectors} give $27$ rows with second
field $T_6$ in $E_7$ and $57$ with second field $T_7$ in $E_8$.
The only double pole in these two lists is $(3,7;16)$ in $E_8$.
The first poles with these second fields have already been counted.
Thus the numbers of rows with independent formulas are
$49+27-7=69$ in $E_7$ and $64+57-8=113$ in $E_8$.

To test any further family of proposed fields against the polar
coefficients, we need the spectral arguments, normalizations and Laurent
coefficients that define those fields. After
conversion to the input normalization, equality is tested on the
full logarithmic-derivative polynomial at each exact normally
ordered monomial whose $q=1$ specialization is dominant. The proof
of this test is given with Proposition~\ref{ord:prescribed-test}
in the appendix. The inverse Cartan coefficients alone supply none
of these data.

For example, if an insertion at $Z$ contracts with $Y_i(A)$
by a factor $g(Z,A)$, then its contraction with the ratio
$Y_i(A)/Y_i(e^\epsilon A)$ gives, away from zeros and poles,
\[
 \frac{g(Z,A)}{g(Z,e^\epsilon A)}
    =1-\epsilon A\partial_A\log g(Z,A)+O(\epsilon^2).
\]
Here $\epsilon$ is a local displacement independent of $q,t$.
If it is of first order in $u$, the linear term can contribute to
$[u^{-1}]$ when it multiplies a double pole. Identifying the two
arguments before extraction loses this term. Appendix~\ref{oe:triangle}
gives the calculation in type $E_8$.

Only $E_8$ has rows of inverse Cartan multiplicity five or six.
\[
\begin{array}{c|c|l}
 \text{multiplicity}&(i,j)&d\\ \hline
 5&(3,3)&10,22\\
 5&(3,4),\ (4,3)&13,15,17,19\ \text{in each order}\\
 6&(3,3)&12,14,16,18,20 .
\end{array}
\]
For the row \((3,3;10)\), Theorem~\ref{oe:gap-ten-exact-order}
proves that the actual pole order is five. The coefficient of
\(u^{-5}\) is an explicit nonzero scalar times the normalized
regular product of \(T_4,T_6,T_8\) at the common argument \(s^5z\).
The coefficient of \(u^{-1}\) contains a three-field contribution
with colors \((2,8,2)\), identified in
Proposition~\ref{oe:282-incoming-component}. Both proofs appear
in Appendix~\ref{oe:triangle}.

The following table summarizes the data needed for comparison.
\begin{center}
\begingroup\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.25\linewidth}
                  >{\raggedright\arraybackslash}p{0.69\linewidth}@{}}
\toprule
Data & Role in the comparison\\
\midrule
Inverse Cartan coefficients & They determine the candidate divisors and multiplicities.\\[4pt]
Full Wick expansion & Determines the actual pole orders and the complete Laurent coefficients.\\[4pt]
Independent prescription for the resulting expression & Specifies a field whose full normal symbol is compared with the reconstructed coefficient at the exact arguments and in the same normalization.\\
\bottomrule
\end{tabular}
\endgroup
\end{center}
At every multiplicity we can recover a polar coefficient of the
original pair directly from regular data. If other fields have been
proposed for that coefficient, we must also compare the two expressions
at the same arguments and in the same normalization.

\subsubsection{Reconstruction of a Laurent coefficient}

In this subsubsection we recover the expansion at a possibly
singular configuration from data at a regular configuration. An
auxiliary variable moves the arguments away from the pair divisors,
and the rational residue theorem relates the two expansions. We
keep the normalization of the input product fixed and sum the
residues before restricting the independent arguments.

We denote the coefficient of $u^{-r}$ in the chosen operator
product by $P_r(z)$. To find its coefficients on dominant normally
ordered monomials we expand the full Wick expression of
Proposition~\ref{p:wick}, differentiating both the scalar and field
factors. To describe a proposed formula for $P_r(z)$, we consider
a finite ordered list $\mathcal L=(V_1,\ldots,V_m)$ of fields at
spectral indices $k_j$, with distinct directions $\beta_j$ for
the individual occurrences. Its normalized product is
\(\mathcal N^\circ\) of \eqref{atlas:eq:modified-word}, formed
componentwise in the cosets of \(M_{\mathrm{root}}\), with the
spectral arguments retained and with specified reference monomials
\(E_1,\ldots,E_m\). Each reference retains the external argument
of its field. Proposition~\ref{atlas:prop:normalized-modified-product}
identifies it with the usual normalization by the contractions of the highest monomials
for the original fundamental fields and inputs with root derivatives.
The same definition permits fields containing weight derivatives.

With $h_j=j-1$ and $\boldsymbol\beta=(\beta_1,\ldots,\beta_m)$, we set
\[
 \begin{aligned}
 z_j(x)&=s^{k_j}z\,y_j e^{\beta_jv_0}x^{h_j},\\
 \mathcal N_{\mathcal L}(x,v_0,\mathbf y)
 &=\mathcal N^\circ(V_1(z_1(x)),\ldots,V_m(z_m(x));E_1,\ldots,E_m).
 \end{aligned}
\]
The variables $\mathbf y=(y_1,\ldots,y_m)$ keep even repeated
labels independent. Since the heights $h_j$ are distinct, varying
$x$ moves every pair ratio and allows us to reach a regular
configuration at $x=\lambda$. At $x=1$ and $\mathbf y=\mathbf1$,
where $\mathbf1=(1,\ldots,1)$, the factors $e^{\beta_jv_0}$ specify
the direction of the Laurent expansion. Its parameter $v_0$ is
independent of the torus parameter $v$.

For given lists, directions and scalar coefficients, the identity
to be verified is
\begin{equation}\label{ex:nominal}
 P_r(z)=\sum_{\mathcal L,\boldsymbol\beta,l}
 c_{r,\mathcal L,\boldsymbol\beta,l}\,
 [v_0^l]\mathcal N_{\mathcal L}(1,v_0,\mathbf1).
\end{equation}
The sum is finite. Each $[v_0^l]$ acts on the complete normalized
product, which may have a pole at $v_0=0$. At a regular configuration
the extraction reduces to a Taylor coefficient. For independently
prescribed fields, \eqref{ex:nominal} requires equality of the full
normal symbols on the two sides.

For a fixed list we write $W(x)=\mathcal N_{\mathcal L}(x,v_0,\mathbf y)$
and $\vartheta=q^2$. We choose a positive integer $N$ so that
\[
 s^{k_b-k_a}\vartheta^{-N(h_b-h_a)}
\]
avoids every possible pole monomial for each pair with
$h_a\ne h_b$, and then $\lambda=\vartheta^{-N}$.
The pole set is finite by
Proposition~\ref{atlas:prop:normalized-modified-product}, and each
forbidden equality excludes at most one $N$. Every pair of distinct occurrences has \(h_a\ne h_b\).
Hence a suitable \(N\) exists and gives a jointly regular
configuration at \(x=\lambda\), \(v_0=0\), \(\mathbf y=\mathbf1\).
Any positive integer passing these finitely many tests suffices.

If all poles of the output list are pure powers $s^e$, every
positive $N$ passes the test, including $N=1$. Equality of $t$-exponents would
force $e=k_b-k_a$, and equality of $q$-exponents would then
force equal heights at the ends of a pole at the original arguments.
This contradicts their construction. Clearing each pair prime
with all other arguments generic proves joint regularity
at the resulting restriction.

\begin{lemma}[A rational Cauchy kernel]
\label{ex:cauchy-kernel}
The field $F$ has characteristic zero, and $W(x)\in F(x)$ is regular
at $1$ and at $\lambda\ne0,1$. We use a Laurent polynomial $D(x)$
with $D(1)\ne0$ that cancels a specified collection of finite nonzero
poles of $W$ to their full orders. We assume that the integers $A\ge0$
and $M\ge1$ are such that $x^AD(x)W(x)$ is regular at zero and has
degree at infinity less than $M$.
The rational kernel is
\[
 K(x)=\frac{x^A}{x-1}
       \left(\frac{1-\lambda}{x-\lambda}\right)^M
       \frac{D(x)}{D(1)}.
\]
It satisfies
\begin{equation}\label{ex:cauchyformula}
 W(1)=-\operatorname{Res}_{x=\lambda}K(x)W(x)\,dx
       -\sum_\gamma\operatorname{Res}_{x=\gamma}K(x)W(x)\,dx ,
\end{equation}
where $\gamma$ ranges over the remaining finite nonzero poles of
$x^AD(x)W(x)$ in an algebraic closure of $F$. The first residue
depends on at most the first $M$ Taylor coefficients of $W$ at $\lambda$.
\end{lemma}

\begin{proof}
The residue at $1$ of $K(x)W(x)\,dx$ is $W(1)$. The choice of
$A$ makes the differential regular at zero, and the degree bound
makes its residue at infinity zero. Its other poles occur at
$\lambda$ and at the uncanceled poles of $W$. The residue theorem
on the projective line gives \eqref{ex:cauchyformula}.
At $\lambda$, the rational kernel $K(x)$ has pole order at most $M$, so only the
Taylor coefficients of orders $0,\ldots,M-1$ can contribute.
\end{proof}

\begin{lemma}[Reconstruction before specialization]\label{ex:cauchy}
For each finite-energy matrix coefficient of the neutral normally
ordered field $W(x)$, a finite Taylor expansion at $x=\lambda$ and
the principal parts at the remaining pair divisors determine its
value at $x=1$ over the field of rational functions in the independent
scaled arguments. Over this field $x=1$ is regular. After summing
the residues we may set $\mathbf y=\mathbf1$ and take the prescribed
Laurent coefficient in $v_0$, even when this specialization produces
a pole at $v_0=0$.
A specified collection of other pair divisors may be removed from
the formula by including their equations to their full pole
orders in $D(x)$.
\end{lemma}

\begin{proof}
The coefficient field is the field of rational functions in the independent scaled arguments $y_j e^{\beta_jv_0}$. Between finite-energy vectors,
a neutral normally ordered exponential and each finite derivative of a normally ordered field
give Laurent polynomials in the individual arguments. After the
reference factors in \eqref{atlas:eq:modified-word} are divided out,
the remaining scalars are rational by
Proposition~\ref{atlas:prop:normalized-modified-product}, including
their logarithmic derivatives. Thus $W(x)$ is rational, with finite
nonzero poles only at pair divisors.

A possible pair divisor of the normalized product, between its
$a$-th and $b$-th fields at the monomial ratio $M_0$, pulls back to
\[
 (y_b/y_a)e^{(\beta_b-\beta_a)v_0}x^{h_b-h_a}
       =M_0s^{-(k_b-k_a)}.
\]
After $D$ cancels the unwanted divisors, we apply
Lemma~\ref{ex:cauchy-kernel}. The residue at $\lambda$ uses
finitely many Taylor coefficients of the regular product.
At each remaining root $\gamma$ all other pairs are generic.
Although every root of $x^n=c$ for $n\ne0$ is simple, the operator
product can have a higher-order pole there. We therefore extract
the residue from the entire normalized germ, including the
contractions with all remaining fields. For a multiple pole,
positive Taylor orders of these contractions contribute to the
residue.

Equation~\eqref{ex:cauchyformula} is a rational identity at generic
independent arguments. The residues are combined before specialization to $y_j=1$. Their sum equals the original rational matrix coefficient,
and the distinct direction parameters define the remaining Laurent
expansion in $v_0$. Taking its coefficients proves the assertion
on every finite-energy matrix coefficient. If $D$ clears all pair divisors,
only the Taylor term remains, with a correspondingly larger
finite bound.
\end{proof}

A double pole illustrates which derivatives enter the calculation.
In this example the local pair expression is
$P_2(x)/(1-cx^n)^2+P_1(x)/(1-cx^n)$, with fixed analytic
continuations of $P_1,P_2$. At a root $c\gamma^n=1$ its
contribution to $\operatorname{Res}_{x=\gamma}KW\,dx$ is
\[
 -\frac{\gamma}{n}(KP_1)(\gamma)
 +\frac{\gamma^2}{n^2}(KP_2)'(\gamma)
 -\frac{\gamma(n-1)}{n^2}(KP_2)(\gamma).
\]
The prime denotes differentiation with respect to $x$. Expansion of $1-cx^n$ through second order gives this formula.
The derivative acts on the normally ordered product, every contraction with an inserted field
and the scalar kernel. At a pole of order $m$, the same calculation
uses the analytic numerator through order $m-1$.

The same argument recovers any polar coefficient of the input pair directly. For one finite-energy matrix coefficient $F(x)$ in
the ratio $x=w/(s^d z)$, we choose $D_{\rm rem}(x)$ to clear every finite nonzero
pair pole except possibly $x=1$, with $D_{\rm rem}(1)\ne0$. The finite
Wick expansion bounds the pole order at $1$ by some $m$. We
choose $A\ge0$ large enough that
\[
 P(x)=x^A D_{\rm rem}(x)(1-x)^mF(x)
\]
is a polynomial. With $u=1-x$, for $1\le r\le m$ and any regular
$\lambda\ne0,1$ we then have
\begin{align*}
 [ (1-x)^{-r}]F(x)
 &= [u^{m-r}]
 \frac{\displaystyle\sum_{a=0}^{\deg P}
         \frac{P^{(a)}(\lambda)}{a!}(1-u-\lambda)^a}
       {(1-u)^A D_{\rm rem}(1-u)} .
\end{align*}
Indeed Taylor's formula recovers $P(1-u)$ exactly, and the
denominator is a unit at $u=0$.

\subsubsection{Reconstruction with independently varied arguments}

In this subsubsection we pass from individual matrix coefficients
to the full field. In the polynomial calculation above, the power
clearing the pole at zero and the Taylor bound can depend on the
two finite-energy vectors. To recover the field we use the finite
tests of Theorem~\ref{marked:thm:probes}.

For a fixed finite list of coefficient operations, we bound the
union of the candidate supports and the degrees in the derivative
variables for all outputs. With these bounds and the uniform pole
bound from Proposition~\ref{p:wick}, Proposition~\ref{marked:prop:interp}
gives a common clearing polynomial and a common Taylor bound for the
finitely many rational functions in the tests. In the variation of
the preceding subsubsection, $x\partial_x$ acts on the full product
by $\sum_a h_a z_a\partial_{z_a}$. We differentiate while the
arguments are independent and include the change of normalization
in \eqref{marked:eq:change}.

We now specify a family of screened fields to which this
reconstruction applies. The choice begins with their highest
normally ordered symbols.

For a dominant exponent array $H$, we index its individual
occurrences by $(i_a,k_a)$, $1\le a\le\ell$, and write
$Y_H=\prod_aY_{i_a}(s^{k_a}z)$.
At a label occurring $m$ times, the highest derivative symbols
are products of at most $m$ polynomials $D^rY/Y$, with
$r\ge1$ and $D=z\partial_z$. These are the complete Bell
polynomials in $D\log Y,D^2\log Y,\ldots$.
Products over the distinct labels, with the positive derivative
orders at each label recorded as an unordered list, give the
chosen basis of the space $\mathcal B_H$. The corresponding
highest components are $Y_H\mathcal B_H$.
For instance, for two occurrences of one label, total derivative
order two can be distributed as $1+1$ or $2+0$. After removing
$Y^2$, the two symbols are
\[
 (D\log Y)^2,\qquad
 \frac{D^2Y}{Y}=D^2\log Y+(D\log Y)^2.
\]

Polarization gives fixed lifts of these components. For each
basis symbol we choose finitely many generic rational directions
$\boldsymbol\beta=(\beta_a)$, each with distinct entries. We take a
rational linear combination of the coefficient operations
$[v_0^j]$ with $j\ge0$, chosen so that applying it to
\[
 :\!\prod_aY_{i_a}(s^{k_a}z e^{\beta_av_0})\!:
\]
gives the chosen highest component. Its lift is the same
linear combination of the full coefficients
\[
 [v_0^j]\mathcal N[
 T_{i_1}(s^{k_1}z e^{\beta_1v_0}),\ldots,
 T_{i_\ell}(s^{k_\ell}z e^{\beta_\ell v_0})],\qquad j\ge0.
\]
The product is normalized by all contractions of its highest
monomials before the Laurent coefficient is taken. The choices
of directions and polarization coefficients are fixed once for
each highest symbol.

\begin{proposition}[Polar coefficients in type $E_8$]\label{ex:high-equality}
For an ordered pair of prescribed fundamental fields in type $E_8$,
the directions and polarization coefficients are fixed as above.

\noindent\textup{(1) \emph{Expansion.}}
At each pole, every polar coefficient is a finite rational linear
combination of the fixed lifts. Relative to these lifts the coefficients
are unique and are integral at $q=1$ whenever the polar coefficient
being expanded is integral there.

\noindent\textup{(2) \emph{Recovery.}}
Each lift is recovered from regular Taylor data as in
Proposition~\ref{marked:prop:interp}, followed by the indicated Laurent
extractions in $v_0$. Equivalently, one can use \eqref{ex:cauchyformula}
with the remaining principal parts. With insertions at independent
arguments the extraction retains the normalization by the highest
input monomials and all contractions with the inserted fields.

\noindent\textup{(3) \emph{Projection.}}
For the pair without insertions, after the change of symbols
$\SymbolChange$ of Theorem~\ref{atlas:thm:main}, the image under
$\rho$ of the sum over all orders at all finite nonzero poles of
the changed product equals the difference of the two ordered
products in Proposition~\ref{atlas:prop:two-regular}, each normalized
by its highest coefficient. With insertions the sum also includes
any new poles in the moving variable.
\end{proposition}

\begin{proof}
Theorem~\ref{e8:thm:triangular} gives the unique expansion of
each polar coefficient in the chosen lifts and its integrality
when the coefficient is integral. Lemma~\ref{e8:lem:pure} gives
the allowed pole ratios, and Lemma~\ref{qsc:principal} shows
that the polar coefficients are screened. The distinct heights assigned to
the independent arguments provide a regular configuration.
Lemma~\ref{ex:cauchy} recovers each germ at the original arguments
by the residue formula, and Proposition~\ref{marked:prop:interp}
gives the same reconstruction from finite Taylor data. In both
cases we sum the contributions before imposing any further
relations among the arguments.

For additional fields at independent arguments, the normalization of the input product is retained while the resulting expressions are
reconstructed with their arguments still independent. The full
usual Wick contraction operators in
\eqref{frm:eq:mixed-transport} remove the contractions of the input
and restore those of the actual resulting normal symbols.
They include every logarithmic derivative. For an insertion $V$
with designated highest monomial $E_V$, we write $G_V(M)$ for the
product of the contractions between $M$ and $E_V$ in the given
order. If $H(v_0)$ and $E$ are the output and input highest
monomials, respectively, the change for undifferentiated factors
contributes $G_V(H(v_0))/G_V(E)$. For derivative factors the
contraction operators differentiate the entire generating expression,
including this ratio.
The coefficient in $v_0$ is extracted from this entire germ.
The product rule \eqref{marked:eq:change} includes the
corresponding derivatives when the pole coordinate of the input product
varies. Composing the operators in \eqref{frm:eq:mixed-transport}
gives
the assertion for any finite list of insertions at independent spectral arguments.
After the change of symbols $\SymbolChange$ in Theorem~\ref{atlas:thm:main},
Proposition~\ref{atlas:prop:two-regular} identifies the
projected sum with the difference of the two ordered products
under $\star$, each normalized by the coefficient of its
highest monomial.
\end{proof}

The fixed lifts give one expansion of each polar coefficient.
For an independently proposed formula, \eqref{ex:nominal} still
requires verification. In the normalization of the input pair,
the finite tests \eqref{marked:eq:formula} compare both sides at
the exact arguments, including every derivative coefficient.
We next examine how the choice of representatives affects the
multiplication of fields.

\subsection{Current representatives in every chart associated with the \texorpdfstring{\(q=1\)}{q=1} branch}

In this subsection we determine when prescribed currents on the
\(q=1\) branch represent the quantized functions in every finite
cluster chart. We first identify the canonical basis elements
attached to nonnegative cluster monomials. Once we have chosen
linearly independent representatives for the basis, multiplication
in $\mathcal K_v$ induces an associative product on their span.
To identify a prescribed operation on currents with this product,
we compare the two rules for reordering pairs, including their
behavior under insertions at independent arguments.

A \emph{dominant exponent array} $P$ is a finitely supported
list of nonnegative multiplicities of the fundamental labels $(i,k)$.
We write $Q\prec P$ if $P-Q$ is a nonzero sum of simple root
exponent arrays on the $q=1$ branch with nonnegative integral
coefficients.

We use the three bases of Proposition~\ref{atlas:prop:source-bases}.
The only dominant monomial of $F_v([P])$ is $[P]$, with coefficient
one. The standard element $E_P$ is the product of the corresponding
fundamental elements in increasing order of the labels $-k$, hence
in decreasing order of $k$, with the fixed color order at ties.
We normalize its highest coefficient to one. Bar invariance and
the one-sided triangular condition relative to the $E_Q$ determine
the canonical element $L_v(P)$. Its highest monomial is $[P]$,
and it may have other dominant monomials.

For a quantum seed $(X,\widetilde B)$, a \emph{based cluster monomial}
is the basis element $X(a)$ of its quantum torus with all exponents
$a_j\geq 0$, including those at frozen vertices. Thus the product
of the cluster variables is normalized according to
\eqref{quant:based}. We use the following identification of
the basis in these charts.

\begin{proposition}[Canonical basis elements in cluster charts associated with the \(q=1\) branch]
\label{ex:ordinary-cluster-basis}
For the cluster structure on the \(q=1\) branch in finite type
we use the interval seeds of \eqref{atlas:eq:ordinary-interval}
with their specified quantum tori and commutation forms. The
common triangular basis is the canonical basis $\{L_v(P)\}$ of
Proposition~\ref{atlas:prop:source-bases}. In every seed reached
by a finite mutation sequence, a based cluster monomial with
highest exponent array $P$ is $L_v(P)$. This identification is
compatible with enlarging the finite spectral interval containing
the calculation.
\end{proposition}

\begin{proof}
The identification in \cite[Section~5.3]{Qin} matches the initial
variables, exchange matrix and commutation form with those of
\cite[Section~9]{JLO}. By \cite[Lemma~4.1]{Qin} a finite mutation
sequence and the variables in a given monomial occur together
at some finite stage. The common triangular basis there contains
the based cluster monomials of every seed
\cite[Definitions~2.16 and~2.17]{Qin}.

For these intervals the finite bases are compatible under
inclusion by \cite[Section~5.2, before Remark~5.6, and
Section~5.3]{Qin}. Their union is therefore the common triangular
basis in the sense of the paragraph following
\cite[Lemma~4.1]{Qin}. As shown after \cite[Lemma~5.10]{Qin},
this basis agrees with the canonical basis of
\cite[Theorem~5.27]{JLO}, although the standard bases differ by
bar conjugation. The highest exponent array $P$ identifies the
element as $L_v(P)$ by Proposition~\ref{atlas:prop:source-bases}.
\end{proof}

We fix the bar involution and its triangular convention before
substituting $v=q=e^{\hbar/2}$. Negative powers of cluster
variables require the localization argument.

\subsubsection{Current representatives of ordered words and the canonical basis}

In this subsubsection we choose field representatives of the
ordered basis of $\mathcal K_v$ and recover the canonical coefficients
by finite triangular recursion. We state the fundamental comparison
needed for the recursion, including the identities with insertions at independent spectral arguments.

For the ordered element $E_P$, Laurent-polynomial extraction in
Lemma~\ref{atlas:lem:extract} gives the reference field
\[
 S_P^{\rm ref}=\sigma_{\boldsymbol b}(E_P)
     =\SymbolChange^{-1}\widehat S_{\boldsymbol b}(P),
 \qquad \pi(S_P^{\rm ref})=E_P.
\]
We first extract the remaining scale of the factor with smallest
spectral label. The ordered local formula of
Lemma~\ref{atlas:lem:ordered-local} gives the same result with
$x_a=b_a(1+\zeta_a)$ and $v=e^{\hbar/2}$. We expand first in
$\hbar$, then in the prescribed iterated Laurent order in the
$\zeta_a$. We write each prescribed argument as $t^{-k_a}b_a$.
The scales $b_a$ specialize to the same $x$ at $q=1$, so the full
arguments specialize to $t^{-k_a}x$.

Thus $S_P^{\rm ref}$ is screened and integral on the $q=1$ branch.
It admits a finite normally ordered expression with rational
coefficients. Its reduction is the product of the classical
limits of the fields $U_{i_a}$ of
Theorem~\ref{loc:fundamental-existence}(2) at $t^{-k_a}x$.
Equation~\eqref{atlas:eq:section-proj} gives the exact projected
word, including the scalar prescribed by the skew form.

We use the normalization of the screened representatives in
Section~\ref{atlas:sec:atlas}. A prescribed current with highest
monomial $E(\boldsymbol b)$ and highest coefficient one is divided
by $\SymbolChange(E(\boldsymbol b))$ before applying $\pi$.
Restoring this fixed scalar recovers the original prescribed field.
For a representative chosen by $\sigma_{\boldsymbol b}$, the
phrase \emph{highest coefficient one} refers to the coefficient
after the change of normal symbols. Each normalization
scalar is an integral unit, so the triangular independence arguments
below apply in either normalization.

Taking a Laurent constant after a one-parameter logarithmic change of
spectral arguments gives a different operation.
Already in rank one on the \(q=1\) branch, the lower dominant coefficient of the
adjacent pair is
\[
 f(\lambda)=q^{-1}\frac{1-\lambda}{1-q^{-2}\lambda}.
\]
For $q=e^{\hbar/2}$ and $\lambda=e^x$ we have
\[
 f(e^x)=\frac{\sinh(x/2)}{\sinh((x-\hbar)/2)}
 =\cosh(\hbar/2)+\sinh(\hbar/2)\coth((x-\hbar)/2).
\]
We expand in $\hbar$ before taking the constant term in $x$.
In this order $2/(x-\hbar)$ has only negative powers of $x$.
The remainder after subtracting this principal part from the
hyperbolic cotangent is regular and can be evaluated at $x=0$.
Thus
\[
 [x^0]f(e^x)=\frac{2\sinh(\hbar/2)}{\hbar}
            =1+\frac{\hbar^2}{24}+O(\hbar^4).
\]
The ordered endpoints $q^{-1}$ and $q$ have linear terms
$-\hbar/2$ and $\hbar/2$, respectively. All three choices give
the same classical product. The independent rational displacements
recover the endpoint of the specified quantum word.

Independently prescribed fields retain their exact arguments.
With $R=R_-$, suppose that $T(f)\in\mathscr S_R$ is an integral
screened candidate for $f\in\mathcal K_{v,R_-}$ in this normalization.
We obtain the desired projection by setting
\[
 T^{\pi}(f)=T(f)+\sigma_{\boldsymbol b}\bigl(f-\pi T(f)\bigr),
 \qquad \pi T^{\pi}(f)=f.
\]
Indeed, Theorem~\ref{atlas:thm:main} gives
$\pi T(f)\in\mathcal K_{v,R_-}$. The section $\sigma_{\boldsymbol b}$
takes the difference $f-\pi T(f)$ to an integral screened field
before completion. The correction therefore preserves screening
and integrality. It vanishes whenever $\pi T(f)=f$.

If $f$ has highest term $[P]$ with coefficient one and only
strictly lower remaining arrays, we can also control the support
of the correction. When $T(f)$ has the same highest array and coefficient after
the change of symbols and only lower remaining arrays,
$f-\pi T(f)$ has only lower arrays. Triangularity of $\sigma_{\boldsymbol b}$ gives the same
bound for the correction.

For the length-two fused current on the $q=1$ branch,
\eqref{atlas:eq:KR-regular} gives $\rho\widehat W(A,1)=F_v([P])$ in
every finite type. Lemma~\ref{ordinary:equal-depth} gives the
corresponding projection for products at a common spectral index.
For regular strings of every length the projection is known in
rank one by Corollary~\ref{ordinary:rank-one-regular-string} and
in all of type $A$ by Corollary~\ref{ex:typeA-string}.
These prescriptions can therefore be retained
unchanged, in their original normalization after its
fixed scalar is restored. Under the conditions on the unit,
the internal shifts and dilation invariance in
Corollary~\ref{atlas:cor:retention}, a further field prescribed at a
new basis element can be retained precisely when it projects to
that element.

\paragraph{Comparison assumptions.}\label{exchange:comparison-assumptions}
To straighten products of the prescribed currents on the \(q=1\) branch,
we impose the following three conditions.
\begin{enumerate}
\item\label{ex:comparison-pair} \textbf{Pair straightening.}
When a pair is reordered, the leading coefficient and all coefficients
of terms of strictly lower root weight agree with those in the pair
presentation of $\mathcal K_v$ on the $q=1$ branch.
\item\label{ex:comparison-current-identities} \textbf{Identities of full currents.}
The corresponding identities hold at the prescribed arguments of
all resulting fields, at every Laurent order and with every finite
list of insertions at independent spectral arguments.
\item\label{ex:comparison-normalization} \textbf{Common normalization.}
The highest monomials fix a common normalization for the comparison.
\end{enumerate}
For each specified finite comparison, the support and derivative
bounds of Theorem~\ref{marked:thm:probes} give finite tests.
Equivalently, after conversion to the input normalization, we compare
the full derivative polynomials on exact normally ordered monomials
with dominant $q=1$ specialization, as in
Proposition~\ref{ord:prescribed-test}.

For fused currents, Theorem~\ref{ex:KR} gives the regular value
and the polar coefficient at the exchange divisor independently
of these assumptions. For a prescribed product the other pair
reorderings require a separate verification. We give it for the
Miura currents in Section~\ref{ex:typeA}. At a pole of order
$m>1$ the comparison includes
all coefficients of $u^{-r}$, $1\le r\le m$, in the chosen
local coordinate $u$.
Proposition~\ref{ex:high-equality} describes these coefficients
in $E_8$, and Appendix~\ref{oe:triangle} gives the calculation at
spectral-index separation ten.

\begin{lemma}[Finite straightening with insertions at independent spectral arguments]
\label{ex:finite-straightening}
Every finite word in the fundamental elements of $\mathcal K_v$
has a unique finite expansion in increasing label order. All
spectral indices in this expansion lie in the interval spanned by
the input indices. Under the pair straightening, full current
identities and common normalization above, the same coefficients
give the expansion of the prescribed products with any generic
products inserted on the left or right at independent arguments.
\end{lemma}

\begin{proof}
We first check the interval bound. For an input array $P$, a
strictly lower dominant array has the form
\[
 Q=P-\sum_{j,r}n_{j,r}\mathbf a_{j,r},\qquad n_{j,r}\ge0.
\]
We denote the least and greatest centers with some $n_{j,r}>0$
by $r_-$ and $r_+$. Each inverse root contributes negative
exponents at the two adjacent indices and positive neighboring
factors only at its center. At $r_--1$ and $r_++1$ only the input
$P$ can cancel the negative exponents. Dominance of $Q$ therefore
puts both endpoints, and hence its entire support, in the original
interval.

Each straightening rule replaces an inverted pair by the pair
in the prescribed order times its leading coefficient and a sum
of terms of strictly lower root weight. To measure the decrease
we choose positive integers $w_i$ satisfying
\[
 2w_i-\sum_{j\sim i}(-c_{ji})w_j>0.
\]
An integral multiple of the inverse transposed finite Cartan
matrix applied to the vector of ones gives such a choice.
The displayed inequality says that each root lowering strictly
decreases $\sum_{i,k}w_iP_{i,k}$. The leading interchange preserves
that weight and removes one inversion. Thus the pair consisting
of weight and inversion number decreases lexicographically at
every step, and sorting terminates.

With factors inserted at independent arguments, the specified Laurent coefficients transform by
\eqref{marked:eq:change}. In particular, multiplication by a
series for the change of normalization $h(u)=\sum_{n\ge0}h_nu^n$ sends the coefficient
$A_r$ of a principal part $\sum_{j=1}^mA_ju^{-j}$ to
$\sum_{j=r}^m h_{j-r}A_j$. Contractions with inserted fields contribute
their Taylor coefficients in the same formula.
Independence of the ordered basis of $\mathcal K_v$ gives
uniqueness of the sorted coefficients in the algebra. The full
current identities in the common normalization give the same
expansion with insertions at every step.
\end{proof}

We perform the following recursion in $\mathbb Z[v^{\pm1/2}]$
before expanding $v=q=e^{\hbar/2}$, since the signs of the
Laurent exponents determine the coefficients.

\begin{lemma}[Recovering the canonical element by bar invariance]\label{ex:barnormal}
The bar reverses the ordered word and inverts $v^{1/2}$, including
in the normalizing factor. There is a unique bar-invariant element
\[
 L_v(P)\in E_P+\sum_{Q\prec P} v^{1/2}\mathbb Z[v^{1/2}]E_Q.
\]
It is obtained by finite triangular recursion. Under the three
comparison assumptions above, the same recursion applies to the
ordered current representatives.
\end{lemma}

\begin{proof}
We compute the bar of $E_P$ by reversing the word, inverting
$v$ and sorting by Lemma~\ref{ex:finite-straightening}. Once
the lower bar-invariant elements are known, the difference has
the expansion
\[
 \overline{E_P}-E_P=\sum_{Q\prec P}d_{P,Q}L_v(Q),
 \qquad d_{P,Q}=-\overline{d_{P,Q}}.
\]
Here each coefficient is anti-invariant because the bar
negates the left side and fixes each $L_v(Q)$. For a Laurent
polynomial $d$, $(d)_+$ denotes the sum of the strictly positive
powers of $v^{1/2}$ with their coefficients. For anti-invariant
$d$ we have $d=(d)_+-\overline{(d)_+}$. Consequently
\begin{equation}\label{ex:bar}
 L_v(P)=E_P+\sum_{Q\prec P}(d_{P,Q})_+L_v(Q)
\end{equation}
is bar-invariant and has the required triangular normalization.
Positive and negative Laurent powers have no common nonzero
part, so this normalization is unique. The finite root interval
and the weight decrease in
Lemma~\ref{ex:finite-straightening} make the recursion finite.
\end{proof}

In rank one on the \(q=1\) branch, for example, the canonical element is
$F=F_v([e_{i,0}+e_{i,2}])=L_v(e_{i,0}+e_{i,2})$.
With $E=E_{e_{i,0}+e_{i,2}}$, the specified order of the discrete algebra gives $E=F+q\,1$.
The positive Laurent part of $\overline E-E=(q^{-1}-q)1$ is $-q\,1$.
Thus \eqref{ex:bar} gives $E-q\,1=F$. This also fixes the
orientation of the recursion in terms of the spectral indices.

\subsubsection{Integral localization and prescribed realizations}

In this subsubsection we prove that finite spectral
intervals for the \(q=1\) branch admit left and right fractions. We then use these fractions
to compare the prescribed current representatives of canonical
basis elements across charts. We localize the algebra of current
representatives with the multiplication induced by $\star$. To compare
these representatives with prescribed operators, we use the full
identities for fundamental currents.

For a finite spectral interval $I$, $A(I)$ denotes the
$R_-$-subalgebra generated by the fundamental labels in $I$ on
the \(q=1\) branch. We extend scalars to the fraction field
$K_-=\mathbb C(t)((\hbar))$ of $R_-$. The support bound in
Lemma~\ref{ex:finite-straightening} ensures that sorting a word in
these generators uses only labels in the same interval.

\begin{lemma}[Fractions on a finite spectral interval]
\label{ex:ordinary-fractions}
The algebra $A(I)\otimes_{R_-}K_-$ is a domain and satisfies
the left and right Ore conditions for all nonzero elements.
Its division ring of fractions embeds compatibly into those
for larger intervals.
\end{lemma}

\begin{proof}
We filter by the positive integral weights of
Lemma~\ref{ex:finite-straightening}. Since each lowering strictly
decreases the degree, only the leading scalar interchange survives
in the associated graded algebra. The ordered basis identifies
this graded algebra with a skew polynomial algebra on finitely
many fundamental generators. It is a domain, so the filtered
algebra is a domain as well.

Here $F_N$ denotes the subspace of weight at most $N$. For nonzero
$a,b$, injectivity of left multiplication gives
$\dim aF_N=\dim bF_N=\dim F_N$. Both spaces lie in $F_{N+d}$,
where $d=\max(\deg a,\deg b)$. With $n>0$ generators,
weighted-monomial counting gives $\dim F_N$ of order $N^n$ and
$\dim(F_{N+d}/F_N)=O_d(N^{n-1})$. For large $N$, twice
$\dim F_N$ therefore exceeds $\dim F_{N+d}$. The intersection
$aF_N\cap bF_N$ contains a nonzero common right multiple.
Applying the same argument to $F_Na,F_Nb$ gives a common left
multiple. For $n=0$ the algebra is the coefficient field.
The Ore universal property now extends each inclusion of interval
algebras to an injective map of division rings.
\end{proof}

\begin{lemma}[Integral denominators]
\label{ex:ordinary-integral-ore}
In $A(I)$, the elements with nonzero reduction modulo $\hbar$
form a left and right Ore set. In particular, every cluster
variable that belongs to $A(I)$ as a polynomial in the fundamental
generators has nonzero reduction.
\end{lemma}

\begin{proof}
The least $\hbar$-valuation of the ordered basis coefficients
is additive on products because the reduction is a polynomial
domain. For nonzero $a\in A(I)$ and a denominator $s$ of valuation zero,
there is a common-multiple identity $ax=sy$ over $K_-$ using
Lemma~\ref{ex:ordinary-fractions}. Division of $x,y$ by the same scalar power of $\hbar$ makes the valuation of $x$ zero.
The equality of valuations gives
$\operatorname{val}_{\hbar}(y)=\operatorname{val}_{\hbar}(a)\ge0$.
Thus $x$ is an allowed integral denominator and $y\in A(I)$.
The argument for left multiples is identical.
By Proposition~\ref{ex:ordinary-cluster-basis} such a cluster
variable has a unit highest coefficient, so its reduction is nonzero.
\end{proof}

\begin{lemma}[Independence of triangular current representatives]
\label{ex:ordinary-current-independence}
In a finite family of integral fields $C_P$ on the domain of
Definition~\ref{qsc:fieldclass}, we assume pairwise distinct highest
arrays $P$ on the $q=1$ spectral lattice. Each field has a
derivative-free highest monomial of coefficient one and only
strictly lower remaining arrays. Then the reductions of the $C_P$
are linearly independent. The fields are independent over $R_-$
and after extension to $K_-$.
\end{lemma}

\begin{proof}
In a proposed finite relation among the reductions, we consider
the exponent arrays of maximal root weight among those with nonzero
coefficients. Their highest monomials have distinct exponent arrays
at the spectral indices for the \(q=1\) branch. For generic $t$ the spectral powers at
different indices are distinct, so the Vandermonde matrix of the
creation modes separates the arrays. Equivalently,
Theorem~\ref{loc:finite-input} gives independence of the highest
symbols. No strictly lower term can contribute at maximal weight.
All coefficients there must therefore vanish. Descending through
the finite list proves independence of the reductions, and
Lemma~\ref{ex:integral-faithfulness} gives independence over the
local ring and its fraction field.
\end{proof}

Three choices of fields for $E_P$ enter the comparison.
The section $\sigma_{\boldsymbol b}$ gives $S_P^{\rm ref}$.
Extending the prescriptions $W_P$ below gives a standard field
$S_P^W$ that may differ from $S_P^{\rm ref}$. In a realization
fixed in advance, we denote the representatives of $E_P$ and
$L_v(P)$ by $S_P^{\rm fix}$ and $C_P^{\rm fix}$, respectively.
On the $\mathbb Z[v^{\pm1/2}]$-span of the $S_P^{\rm fix}$,
before completion, the bar reverses words, inverts $v^{1/2}$
and sorts the result in the prescribed order.

\Needspace{23\baselineskip}
\begin{theorem}[Criterion for a prescribed realization on the \(q=1\) branch]
\label{ex:ordinary}
On the $q=1$ branch we assume pair straightening, identities of
full currents with independent insertions and common normalization
as in Section~\ref{exchange:comparison-assumptions}.
We write $R=R_-$, $F=\operatorname{Frac}R$ and $v=q$.

For a subset of the canonical elements $L_v(P)$ we are given
normalized integral screened fields
$W_P\in\mathscr S_R\cap\mathscr S_F^0$. At scale $x$ their arguments
are $t^{-k}xv^m$ with $k,m\in\mathbb Z$. Each $W_P$ has a
derivative-free highest monomial of coefficient one and array $P$
on the $q=1$ spectral lattice. All its other arrays are strictly
lower. Repeated prescriptions for the same $P$ agree as fields in
the same spectral variables, and $W_0=1$ if the unit is prescribed.
\begin{enumerate}
\item \textup{\textbf{Extending the prescriptions.}}
There are integral fields $C_P$ for all dominant arrays, agreeing
with every prescribed $W_P$. The $R$-linear map
\[
 \iota_W:\mathcal K_{v,R}\longrightarrow\mathscr S_R\cap\mathscr S_F^0,
 \qquad L_v(P)\longmapsto C_P
\]
is injective. The product $\star$ induces on its image the
associative product
\[
 \iota_W(f)\star_W\iota_W(g)=\iota_W(f\star g),
\]
which can be computed by straightening normalized standard words.
The standard fields are $S_P^W=\iota_W(E_P)$. Each based cluster monomial is
represented by its single $C_P$. Each finite quantum exchange
has the two polynomial current summands of \eqref{ex:based}.
The rational chart maps agree in the left and right Ore
localization at elements with nonzero reduction at $q=1$.
\item \textup{\textbf{Recognition in a fixed realization.}}
We assume that $W_P$ belongs to the $\mathbb Z[v^{\pm1/2}]$-span of
the preassigned standard fields $S_Q^{\rm fix}$. With the bar of
that realization, before completion, we have
\[
 W_P=C_P^{\rm fix}\quad\Longleftrightarrow\quad
 \overline{W_P}=W_P\quad\text{and}\quad
 W_P-S_P^{\rm fix}\in\sum_{Q\prec P}
              v^{1/2}\mathbb Z[v^{1/2}]S_Q^{\rm fix}.
\]
A family satisfying this criterion realizes the corresponding
products and quantum mutations in the fixed realization.
\item \textup{\textbf{Compatibility with projection.}}
Using the section $\sigma_{\boldsymbol b}$ of
Theorem~\ref{atlas:thm:main}, we define $\iota_\pi$ on the same
domain and with the same target as $\iota_W$ by
\[
 \iota_\pi(f)=\iota_W(f)
     +\sigma_{\boldsymbol b}\bigl(f-\pi\iota_W(f)\bigr).
\]
Then $\iota_\pi$ is an integral section of $\pi$. With its induced product it realizes
the same discrete multiplication and finite mutations. At each
prescribed index,
\[
 \iota_\pi(L_v(P))=W_P\quad\Longleftrightarrow\quad
 \pi(W_P)=L_v(P).
\]
If all prescriptions have these projections, $\iota_W$ itself is
a section and $\iota_\pi=\iota_W$. Both maps extend continuously
to the corresponding separated $\hbar$-adic completions.
\end{enumerate}
\end{theorem}

\begin{proof}
For part~(1) we construct $C_P$ and $S_P^W$ together in the
finite triangular order of Lemma~\ref{ex:barnormal}. When $P$
has no prescription, we set $S_P^W=S_P^{\rm ref}$ and obtain
$C_P$ by adding the lower combination in \eqref{ex:bar} evaluated
on the previously constructed $C_Q$. When $P$ has a prescription,
we solve the same relation for the standard representative,
\[
 C_P=W_P,\qquad S_P^W=W_P-\sum_{Q\prec P}(d_{P,Q})_+C_Q.
\]
If $\pi(W_P)=L_v(P)$ and the earlier representatives have their
assigned projections, \eqref{ex:bar} gives $\pi(S_P^W)=E_P$.
At an unprescribed index we already have $\pi(S_P^{\rm ref})=E_P$,
so the same relation gives $\pi(C_P)=L_v(P)$ by induction whenever
all prescribed fields have the assigned discrete images.

For arbitrary triangular prescriptions, both the standard and
canonical representatives have coefficient one on their highest monomials and only
strictly lower remaining exponent arrays. By
Lemma~\ref{ex:ordinary-current-independence} each family is a
basis of its span. The triangular transformation identifies the
two spans and defines the linear realization $\iota_W$.

To compute $\star_W$, we write $w_P$ for the unnormalized
ordered word with successive labels $e_a=e_{i_a,k_a}$. By
Proposition~\ref{atlas:prop:source-bases},
\[
 E_P=\epsilon_P w_P,\qquad
 \epsilon_P=v^{-\frac12\sum_{a<b}\Omega(e_a,e_b)}.
\]
If Lemma~\ref{ex:finite-straightening} gives the expansion on the
left, normalization gives the product on the right,
\[
 w_P\star w_Q=\sum_D a_{PQ}^D w_D
 \quad\Longrightarrow\quad
 S_P^W\star_W S_Q^W
   =\sum_D\frac{\epsilon_P\epsilon_Q}{\epsilon_D}\,a_{PQ}^D S_D^W .
\]
Associativity follows from that of $\star$ and injectivity of
$\iota_W$. The assumed current identities compare the prescribed
fundamental products with these straightening rules. Agreement of
an independently specified Wick operation with $\star_W$ requires
that comparison on the products in question.

Proposition~\ref{ex:ordinary-cluster-basis} identifies
each nonnegative cluster monomial with its canonical
label and hence with its single field $C_P$. This applies to the two compatible monomials in \eqref{ex:based}.
Lemma~\ref{ex:ordinary-integral-ore} permits cancellation
of the old cluster generator, and
Lemma~\ref{ex:ordinary-fractions} makes the resulting
rational maps compatible as the interval increases.

For part~(2) we apply the triangular uniqueness argument of
Proposition~\ref{ord:fixed-section} to the preassigned fields
$S_Q^{\rm fix},C_Q^{\rm fix}$, denoted there by $S_Q,C_Q^0$.
The bar and the one-sided condition select precisely $C_P^{\rm fix}$.
The assertion about mutations now follows from part~(1) in that
realization.

For part~(3), if $f\in\mathcal K_{v,R_-}$, then also
$\pi\iota_W(f)\in\mathcal K_{v,R_-}$ by
Theorem~\ref{atlas:thm:main}. Since $\sigma_{\boldsymbol b}$ is
an integral section, the correction lies in
$\mathscr S_R\cap\mathscr S_F^0$. Applying $\pi$ gives $\pi\iota_\pi(f)=f$.
The empty word represents the unit field, so $\iota_\pi(1)=1$.
If $\iota_\pi(L_v(P))=W_P$, applying $\pi$ gives
$\pi(W_P)=L_v(P)$. Conversely, this equality makes the correction
vanish. At every index where a correction is needed it involves
only lower arrays, so the highest coefficients remain one.
We take the correction and the prescribed fields at the same scale $x$.
Their linear combinations retain the shifts in $xv^{\mathbb Z}$
after removal of the discrete shifts, and their coefficients
remain invariant under dilation. The product on the corrected
image therefore satisfies
\[
 \iota_\pi(f)\star_\pi\iota_\pi(g)
   =\iota_\pi\pi\mu(\iota_\pi(f),\iota_\pi(g))
   =\iota_\pi(f\star g),
\]
by Proposition~\ref{atlas:prop:congruence}. Hence the same quantum
exchange relations and Ore localizations hold on the image of $\iota_\pi$
with product $\star_\pi$. The product $\star_\pi$ is integral because both $\iota_\pi$ and the discrete product $\star$ are integral. This argument requires no separate integrality
of the intermediate product $\mu$ in each coset of the
sublattice generated by the root fields with all spectral
arguments retained.

The induction above gives $\iota_\pi=\iota_W$ whenever all the
prescribed projections are correct. Both integral linear maps
preserve powers of $\hbar$. Modulo each such power, a completed
element is a finite basis combination, so the maps extend
continuously to the separated completions of
Theorem~\ref{atlas:thm:main} and the identities persist there.
\end{proof}

In Example~\ref{ex:ordinary-B2} the two short fields have the
same discrete label. This accounts for the square in the exchange.
Their different spectral arguments still enter the test for equality
of fields in a fixed realization. Even the constant term depends
on the local coordinate. For $\widetilde u=u/(1+au)$, the constant
of $c/u+A_0+O(u)$ becomes $A_0-ac$, since
$1/u=1/\widetilde u-a$.

For identities obtained by finite rational operations and
restrictions, equality to every order along the relevant parameter
divisor gives equality over $\mathbb C(q,t)$. Indeed, Laurent
expansion is injective on each rational finite-energy matrix
coefficient. This applies to the regular and polar coefficients
in the folded $T$-system and to straightening in charts with
rationally chosen sections.

The table summarizes what each comparison requires and what it
determines.
\begin{center}
\begingroup\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.21\linewidth}
                  >{\raggedright\arraybackslash}p{0.35\linewidth}
                  >{\raggedright\arraybackslash}p{0.37\linewidth}@{}}
\toprule
Comparison & Required data & Operation and conclusion\\
\midrule
Realization on the $t=1$ branch & Pair and edge conditions, substitution and compatible insertions. & The diagonal scalar fixes normalization. Faithfulness requires the integral map and one of the reduction conditions in Theorem~\ref{ex:standard}(2). Mutation also uses the overlap and localization in (3).\\[5pt]
Length-one exchange on the $q=1$ branch & The normalized pair and the separate neighboring arguments. & The regular value and polar coefficient determine the two fields. Proposition~\ref{marked:prop:two-slot} gives the correction between representatives.\\[5pt]
Folded $T$-system & Fused fields, exact shifts and independent additional arguments. & The regular value and full polar coefficient give both exchange products at every length in Theorem~\ref{ex:KR}.\\[5pt]
Higher poles in $E_8$ & Fixed lifts and all relevant Laurent orders in the input normalization. & Proposition~\ref{ex:high-equality} reconstructs each coefficient. An independent formula requires \eqref{ex:nominal}.\\[5pt]
Charts on the $q=1$ branch & Pair straightening, full current identities, common normalization and compatible prescriptions. & Theorem~\ref{ex:ordinary} gives the induced product and chart maps, the test in a fixed realization and the criterion for retaining a prescription under projection.\\ 
\bottomrule
\end{tabular}
\endgroup
\end{center}

All inverses in these changes of quantum cluster coordinates on
universal $q$-Wronskians refer to the induced product on current
representatives. They require no invertibility of fields or modes
on the Fock module.

\subsection{Verification of the comparison criteria in type \texorpdfstring{\(A\)}{A}}
\label{ex:typeA}

In this subsection we verify the criteria of
Theorems~\ref{ex:standard} and~\ref{ex:ordinary} for a specific
product of Miura currents. We first compute the full polar part
of every fundamental pair. The difference between two extractions
then gives a rule for interchanging adjacent factors. This rule
and the extraction on ordered words determine the product on
all words. We also determine the projection of each regular fused
string, independently of the choice of product on words.

\subsubsection{The polar part of a pair}

We work in type $A_{N-1}$ on one spectral component. On the
two formal branches we write
\[
 p=q/t=sv,\qquad
 (s,v)=
 \begin{cases}
 (q,t^{-1})&\text{on the $t=1$ branch},\\
 (t^{-1},q)&\text{on the $q=1$ branch}.
 \end{cases}
\]
We keep $q,t$ independent when computing the poles. The argument
at index $k$ is $p^kz=s^kv^kz$ and the spectral label is $-k$. As in \eqref{atlas:eq:widehat-word}, a hat
indicates the change of normal symbols followed by division by
the scalar of the highest monomial. Thus
\[
 \widehat X_i(A)=\frac{\SymbolChange(T_i(A))}{\SymbolChange(Y_i(A))}.
\]
Applying $\SymbolChange^{-1}$ to a hatted expression gives the
corresponding field in the common normalization.

With $Y_0=Y_N=1$, the Miura summand of $T_j(B)$ for the column
$J=(a_1<\cdots<a_j)$ in $\{1,\ldots,N\}$ is, in normal order,
\[
 M_J(B)=\prod_{b=1}^j
 \frac{Y_{a_b}(p^{-j+2b-a_b}B)}
      {Y_{a_b-1}(p^{-j-1+2b-a_b}B)}
\]
as in Appendix~\ref{st:binary}. The highest column gives $Y_j(B)$.
Increasing an entry $c$ in row $b$ to $c+1$ divides the summand by
$A_c(p^{-j-1+2b-c}B)$. Starting at the bottom row gives a sequence
of such moves to any column.

Every summand still has coefficient one in $\widehat X_j(B)$.
Indeed, just before a permitted move, $c$ occurs once and $c+1$
is absent. The only weight of color $c$ is therefore the positive
endpoint of the root being subtracted. In each of the two symmetric
forms in Section~\ref{atlas:sec:gauge}, the root pairs equally with
its two endpoint weights and trivially with other colors. Its
self-pairing is twice its pairing with the current column.
Subtracting the root leaves both quadratic forms in
\eqref{atlas:eq:gauges} unchanged.

For $a=(i,k)$ and $b=(j,k+d)$, $d\ge0$, we keep $A=p^kz$ fixed
and vary $B=p^dAw$. The pair in the changed symbols is
\[
 \widehat W_{ab}(w)=
 \frac{\SymbolChange\bigl(\N[T_i(A),T_j(B)]\bigr)}
      {\SymbolChange(Y_i(A)Y_j(B))}.
\]
Its ratio of remaining arguments is $v^dw$. A lower term will
occur precisely under the condition
\begin{equation}\label{ex:typeA-range}
 r=\frac{i+j-d}{2}\in\Z,\qquad
 \max(0,i+j-N)\le r<\min(i,j).
\end{equation}
In this case the output list is
\begin{equation}\label{ex:typeA-output}
 Q=\bigl((r,k+i-r),\ (i+j-r,k+j-r)\bigr),
\end{equation}
where we omit colors $0$ and $N$. We denote by $\widehat V_Q$ the product in the
changed symbols, normalized by its own highest monomial and
evaluated at $p^{k+i-r}z$ and $p^{k+j-r}z$ for the entries
that remain. An empty list gives
the unit. If \eqref{ex:typeA-range} fails, we set $\widehat V_Q=0$.

\Needspace{8\baselineskip}
\begin{theorem}[Polar coefficient of a pair of Miura currents]
\label{ex:typeA-pair}
On either branch the product defining $\widehat V_Q$ is regular
at the indicated arguments. On each finite energy cutoff we have
\begin{equation}\label{ex:typeA-polar}
 \widehat W_{ab}(w)=H_{ab}(w)+
             \frac{(v^{-1}-v)\widehat V_Q}{1-w},
 \qquad H_{ab}(w)\ \text{Laurent polynomial in }w.
\end{equation}
The coefficient includes all derivatives in the regular product
$\widehat V_Q$. In particular, at equal indices the pair is regular
at every finite nonzero ratio.
\end{theorem}

\begin{proof}
We first find the column pairs whose arrays become dominant on
the branch lattice. Each inverse root contributes negative entries
at both endpoints of its interval and positive entries only in the
interior. At the extreme endpoints of any nonempty collection of
lowerings, the input weights must absorb the negative entries.
All centers therefore lie strictly between $k$ and $k+d$.
In particular the first column is highest, since its first move
would use the center $k-1$.

Each consecutive block in the second column telescopes. A block
starting above $1$ leaves one denominator, which cannot cancel
against a different block of the same column. The first weight
$Y_i(A)$ can cancel just one such denominator. The only possible
nonhighest column is consequently
\[
 (1,\ldots,r,\ i+1,\ldots,i+j-r).
\]
Its denominator is $Y_i(p^{-i-j+2r}B)$. Matching the index of this
factor with $k$ gives \eqref{ex:typeA-range}. At $w=1$ the remaining
numerators give exactly \eqref{ex:typeA-output}.

There is just one inverse root with left endpoint $k$. Its color
is $i$ and its center is $k+1$. The other roots contribute one
against $Y_i(A)$ in the changed product. For the root at $k+1$
the ratio in \eqref{atlas:eq:J0} is $vw$. By
\eqref{atlas:eq:B} and \eqref{atlas:eq:neutral-change}, the
coefficient of this column is
\begin{equation}\label{ex:typeA-factor}
 f(w)=v^{-1}\frac{1-v^2w}{1-w}
     =v+\frac{v^{-1}-v}{1-w}.
\end{equation}
The highest pair has constant coefficient one.

We now pass from the dominant terms to the whole product.
By \eqref{atlas:eq:widehat-word} the possible finite nonzero
poles are at powers of $v$. At each such point the change of
symbols and its inverse are regular units on the individual
monomials. On derivatives we use their full Taylor expansions.
After undoing the change, the polar coefficients are screened
by Lemmas~\ref{qsc:principal} and~\ref{atlas:lem:local-extraction}.
At the greatest possible pole order only the value of the inverse
change enters. It preserves the array of each exponential.
A coefficient with no dominant part thus vanishes by
Lemma~\ref{qsc:dominant} on the $t=1$ branch and by the dominant
coefficient test of Proposition~\ref{ord:prescribed-test} on the
$q=1$ branch. Descending in pole order excludes every pole except
the possible simple pole in \eqref{ex:typeA-factor}.

If $Q$ has two entries, their colors differ by $d$ and their
indices by $|i-j|<d$. The column test just proved excludes a
lower dominant array for this pair, so its product is regular
and only its highest array is dominant. At $w=1$ the
coefficient of $(1-w)^{-1}$ in the input pair and
$(v^{-1}-v)\widehat V_Q$ now have identical dominant parts,
including their derivative polynomials. Applying the same
injectivity to their difference proves \eqref{ex:typeA-polar}.
\end{proof}

\subsubsection{From the two orders of a pair to a product on words}

The relative coordinate must be chosen consistently in the two
orders. For example, two currents of color $1$ in $A_2$ at
indices $k,k+2$ have arguments $A,p^2B$ if $B$ denotes the
second argument with its shift removed. By \eqref{ex:typeA-polar} the singular
summand is $AR(A)/(A-B)$, where
$R(A)=(v^{-1}-v)\widehat X_2(pA)$. Extracting $B$ first gives
zero on this summand. Extracting $A$ first gives
\[
 L_A\frac{AR(A)}{A-B}=\frac{AR(A)-BR(B)}{A-B}.
\]
At $A=B$ the difference is $R(A)+A\partial_A R(A)$. The derivative
disappears under projection but survives as a field. Thus extracting
the first input of each word can change the desired identity.

We return to $B=p^dAw$ and keep the smaller-index argument $A$
fixed in both orders. With $\omega=\Omega(e_a,e_b)$ and $d>0$,
we prescribe
\[
 \widehat{\mathcal P}(a,b)=v^{\omega/2}(L_w^0\widehat W_{ab})(1),
 \qquad
 \widehat{\mathcal P}(b,a)=v^{-\omega/2}(L_w^\infty\widehat W_{ab})(1).
\]
At equal indices we use the regular value with the corresponding
torus factors. Proposition~\ref{atlas:prop:two-regular} gives
\begin{equation}\label{ex:typeA-difference}
 v^{-\omega/2}\widehat{\mathcal P}(a,b)
 -v^{\omega/2}\widehat{\mathcal P}(b,a)
 =(v^{-1}-v)\widehat V_Q .
\end{equation}
In fact, before evaluation the difference of the two
Laurent-polynomial parts is already constant in $w$.

We order words by decreasing index, with the color order of
Proposition~\ref{atlas:prop:source-bases} at ties. For an ordered
word $\mathbf a=(a_1,\ldots,a_m)$ we use the extraction of
Lemma~\ref{atlas:lem:extract} at remaining scales $v^{k_j}z$,
multiplied by $v^{\phi(\mathbf a)/2}$, where
\[
 \phi(\mathbf a)=\sum_{u<u'}\Omega(e_{a_u},e_{a_{u'}}).
\]
The empty word gives the unit. On an ordered pair the larger index
is extracted first, as in $L_w^\infty$ above. For any adjacent
inversion $ab$, the interchange prescribed by
\eqref{ex:typeA-difference} is
\begin{equation}\label{ex:typeA-sort}
 ab\ \longmapsto\ v^\omega ba+
      v^{(\omega-\phi(\vec Q))/2}(v^{-1}-v)\,\vec Q ,
\end{equation}
where $\vec Q$ is the output list in the prescribed order. We omit
the second term when \eqref{ex:typeA-range} fails, in particular
at a tie. A two-factor output is regular by
Theorem~\ref{ex:typeA-pair}. Removing its ordered phase therefore
gives exactly $\widehat V_Q$. We multiply two ordered fields by
concatenating their words and applying this rule until all terms
are ordered. For insertions at independent arguments we use
\eqref{frm:eq:mixed-transport} on the entire germ.

\Needspace{9\baselineskip}
\begin{theorem}[Realization by Miura currents on the $t=1$ branch]
\label{ex:typeA-words}
On either branch \eqref{ex:typeA-sort} and ordered extraction
give a well-defined associative product on the span of the ordered
fields. It agrees with the product of Theorem~\ref{atlas:thm:main}
for the assignment $p^kz$.

On the $t=1$ branch, for the linear orientation $\xi_i=N-i$,
this prescription satisfies the hypotheses of
Theorem~\ref{ex:standard}, with $c_{a,m}=1-v^{-2}$ in every
layer $m$. The realization is faithful, including after completion,
and requires no further rescaling of the layer generators.
\end{theorem}

\begin{proof}
\textit{Independence of the order of interchanges.}
Give a letter of color $i$ the integer weight $i(N-i)$.
The second term of \eqref{ex:typeA-sort} lowers the sum of these
weights by $2(i-r)(j-r)>0$. The first term decreases the number
of inversions at fixed weight. The procedure therefore terminates.

Write $F_a=F_v([e_a])$. After projection by
$\rho=\pi\circ\SymbolChange^{-1}$, the two extractions before
multiplication by the phases give
$v^{-\omega/2}F_a\star F_b$ and $v^{\omega/2}F_b\star F_a$,
respectively. Indeed, the projected coefficients are bounded at
both endpoints, and the endpoint calculation of
Proposition~\ref{atlas:prop:two-regular} applies in the same ratio
in both orders. By \eqref{atlas:eq:section-proj} the regular lower
product projects to the ordered word multiplied by
$v^{-\phi(\vec Q)/2}$. Thus each interchange preserves the
discrete product in every surrounding word. All final expressions
have the same projection. Their fields lie in the span of ordered
fields, on which projection is injective by
Proposition~\ref{atlas:prop:source-bases} and
Lemma~\ref{atlas:lem:extract}. This proves equality of the fields.

Consequently concatenation followed by \eqref{ex:typeA-sort}
defines an associative product, and any consecutive block may be
evaluated first. Projection is multiplicative and its inverse on
the ordered basis is the specified section. In the presence
of insertions we remove the contractions with the exterior
fields before applying the block operation and restore the output
contractions afterwards, including their action on derivative
polynomials. The intermediate contractions cancel by
Lemma~\ref{frm:lem:cross-transport}. The block identities thus
persist at every subsequent Laurent order. Direct extraction on
the enlarged product could also encounter poles from the insertions.

\smallskip
\noindent\textit{Layer relations.}
Let $n=N-1$. In the adapted word
$(1,\ldots,n)(1,\ldots,n-1)\cdots(1)$ the prefix reflections
send the root of letter $j$ in run $a$ to
$\alpha_a+\cdots+\alpha_{a+j-1}$. Thus in layer zero the index
of this root is $2(a-1)+j-N$. Translation to layer $m$ gives
the simple generator of vertex $a$ the color and index
\[
 i_m=\begin{cases}1&m\text{ even},\\ N-1&m\text{ odd},\end{cases}
 \qquad k_{a,m}=2(a-1)-(N-1)-mN .
\]
For two simple generators of the same end color,
\eqref{ex:typeA-range} allows only separation $2$. For opposite
end colors it allows only $N$. Within one layer only
adjacent vertices can contribute a lower term. In consecutive
layers only equal vertices can do so. At larger layer distance
the separation is at least $4$ for even distance and $N+4$ for
odd distance. The highest coefficients give the multipliers in
\eqref{ex:boson} and \eqref{ex:distant} by the discrete relations
of Proposition~\ref{ex:root-layer-source}.

\Needspace{7\baselineskip}
For the diagonal pair $X,X'$ in consecutive layers, $X$ has
the larger index. The leading multiplier $v^{-2}$ gives
$\omega=2$ in \eqref{ex:typeA-difference}, and the lower list
is empty. Multiplying that identity by $-v^{-1}$ gives
\[
 XX'-v^{-2}X'X=(1-v^{-2})\,1 ,
\]
where juxtaposition denotes the prescribed product. For an edge
let $X,Y$ have the larger and smaller index, respectively. Here
$N>2$ and $\omega=1$ in \eqref{ex:typeA-difference}.
Indeed, at either end $i$ the coefficient of $u^2$ in
\[
 (u-u^{-1})(C(u)^{-1})_{ii}
   =(u^2-1)\frac{1-u^{2(N-1)}}{1-u^{2N}}
\]
is $1$. The lower list gives the height-two current
$Z$ at the intermediate index. We obtain
\[
 XY-v^{-1}YX=v^{1/2}(1-v^{-2})Z,\qquad
 XZ=vZX,\qquad ZY=vYZ .
\]
For the last two identities the separations are one, and
\eqref{atlas:eq:Omega} gives the phases since the highest array
of $Z$ is the sum of the two input arrays minus the root at the
intermediate index. In both orders the exact highest product
has no derivatives, since extraction fixes its Laurent-polynomial
coefficients. The divided commutator is $v^{1/2}Z$ and substitution
gives both Serre relations. In rank one there are no edges.

\smallskip
\noindent\textit{Support within a layer.}
It remains to check the support required in the edge condition.
The column formula places every array at or below the highest
product in the root order. Taking Laurent coefficients may introduce
derivatives but preserves the indices. The layer restriction in
Lemma~\ref{ex:height-two-support} concerns dominant arrays.
For instance, in the $A_2$ layer with labels $(1,2),(2,1),(1,0)$,
the field at $(1,2)$ contains
$Y_2(p^{-3}z)/Y_1(p^{-4}z)$. Its denominator has label $4$,
outside this layer. Multiplication by the highest term $Y_1(z)$
at $(1,0)$ leaves that denominator unchanged.

In layer zero the indices of color $j$ run from $j-N$ to $N-j-2$
in steps of two. Let $P$ be the input array and $n_{j,l}$ the
root multiplicities of a dominant output. Nonnegativity at the
two endpoints gives
\[
 n_{j,l}\le P_{j,l-1}+\sum_{b\sim j}n_{b,l-1},\qquad
 n_{j,l}\le P_{j,l+1}+\sum_{b\sim j}n_{b,l+1}.
\]
Starting from a nonzero entry, each inequality leads in finitely
many steps to an input factor. The color changes by at most one
per step, so $j-N+1\le l\le N-j-3$. Both endpoints and all
neighboring entries of this root belong to the layer. The interval
formula for the roots in the adapted word shows that the sum of
the two endpoint degrees equals the sum of the neighboring degrees.
Hence each lowering preserves the $Q$-weight. Translation and
opposition give the assertion in every layer.

\smallskip
\noindent\textit{Integrality and faithfulness.}
Lemma~\ref{atlas:lem:extract} gives integral screened ordered
fields. The coefficients in \eqref{ex:typeA-sort} are integral
and the second coefficient vanishes at $v=1$. The ordered span
is free with commutative reduction. Projection is an integral
algebra isomorphism onto the lattice with basis $E_P$.
By the integral basis comparison preceding
Lemma~\ref{ex:integral-faithfulness} this is $A_R$, including
the divided root vectors. The inverse of projection therefore
realizes all their iterated divisions. The reduction of this map has zero kernel, which verifies
Theorem~\ref{ex:standard}(2)(a). On chart overlaps we use the same
assignment and ordered fields, so the identity preserves their
arguments and germs. The polynomial exchanges and the rational
mutations in the common localization follow from
Theorem~\ref{atlas:thm:main}.
\end{proof}

\subsubsection{The comparison on the \texorpdfstring{\(q=1\)}{q=1} branch}

The same pair identity gives the three comparisons of
Section~\ref{exchange:comparison-assumptions} on the $q=1$ branch.
There is a further choice if the prescribed fields include regular
fusions. On the lattice $p^kz$, two successive arguments of the
same color have ratio $p^2$, whereas the regular length-two string
has ratio $t^{-2}$. In rank two we can retain both families of
regular strings of length two by changing the arguments.

\Needspace{10\baselineskip}
\begin{proposition}[Fixed realizations on the $q=1$ branch]
\label{ex:typeA-fixed}
For the product of Theorem~\ref{ex:typeA-words}, the unit, the
fundamental fields and the normalized regular pairs for which
\eqref{ex:typeA-range} fails satisfy the fixed realization and
projection tests of Theorem~\ref{ex:ordinary}.

In $A_2$ a second assignment gives one fixed realization
in which the normalized regular length-two fusions of both colors
pass both tests. Its arguments are
\[
 Z_{1,k}=t^{-k}z\quad(k\ \text{even}),\qquad
 Z_{2,k}=q\,t^{-k}z\quad(k\ \text{odd}).
\]
\end{proposition}

\begin{proof}
By \eqref{ex:typeA-difference} and the proof of
Theorem~\ref{ex:typeA-words}, the full pair identities have the
discrete straightening coefficients in the common normalization
and persist with independent insertions. The standards are fixed
by ordered extraction before the recursion of
Lemma~\ref{ex:barnormal}. For a regular pair with no lower term,
reversing the order and inverting the phase fixes the normalized
standard field. Its bar correction is zero. The projection is
the corresponding canonical element by \eqref{atlas:eq:section-proj}.
The same assertions hold for the unit and single letters.

For the second assignment we specify the standards before
comparing them with the fused fields. The pair calculation applies
at any common dilation of the arguments, since only their ratio
enters the scalar contractions. At separation two and equal
color we write $w=B/(p^2A)$ as before. We keep $A$ fixed in both
orders for color $1$ and $B$ fixed in both orders for color $2$.
The two arguments on the prescribed lattice give $w_*=v^{-2}$.
At the pole $w=1$ the surviving neighboring field has argument
\[
 pZ_{1,k}=Z_{2,k+1}\quad\text{or}\quad
 Z_{2,k+2}/p=Z_{1,k+1},
\]
respectively, as in Theorem~\ref{marked:thm:common}.
With $B$ fixed the simple coefficient in \eqref{ex:typeA-polar}
is evaluated at $A=B/p^2$. Indeed the difference between the
variable numerator and its value there is divisible by $1-w$
on each cutoff.

We choose $(L_w^\infty\widehat W_{ab})(w_*)$ as the normalized
ordered standard $\widehat S_P$ for $P=e_{i,k}+e_{i,k+2}$.
For unlike colors at separation three the lower list is empty,
so the correction is a scalar multiple of the unit. We keep the
smaller-index argument fixed for this pair. All other pairs are
regular and use evaluation. Ordered words of length at least three
use Lemma~\ref{atlas:lem:extract} at the new arguments.

Let $\widehat K$ be the normalized regular fusion at $w_*$
and $\widehat V$ the neighboring current above. Since
$(v^{-1}-v)/(1-v^{-2})=-v$, the two extractions give
\[
 \widehat S_P=\widehat K+v\widehat V,\qquad
 (L_w^0\widehat W_{ab})(w_*)=\widehat K+v^{-1}\widehat V.
\]
Thus \eqref{ex:typeA-difference} holds for every pair with the
new assignment. Projection of the two extractions still gives
the two normalized ordered words, since the projected coefficients
depend only on the ratio. For the modified pairs,
integrality follows from regular fusion and the displayed formulas.
For all other standards it follows from
Lemma~\ref{atlas:lem:extract}. The termination,
independence and insertion arguments of
Theorem~\ref{ex:typeA-words} apply to this assignment as well.

Reversal of the word and inversion of $v^{1/2}$ interchange
the two normalized extractions by \eqref{ex:typeA-difference}.
The bar fixes the single letter $\widehat V$. Hence
$\widehat K=\widehat S_P-v\widehat V$ is bar invariant and its difference from $\widehat S_P$ satisfies
the one-sided triangular condition of Theorem~\ref{ex:ordinary}(2).
The same identity after projection gives the required canonical
element. Both colors therefore pass the two tests in this one
realization.
\end{proof}

For a single regular string of arbitrary length we can determine
the discrete projection directly, without first prescribing any
multiplication on words. The following extends
Corollary~\ref{ordinary:rank-one-regular-string} to every rank
in type $A$.

\Needspace{9\baselineskip}
\begin{corollary}[Projection of a regular fused string in type $A$]
\label{ex:typeA-string}
On the $q=1$ branch let $A=t^{-k}q^c z$ with $k,c\in\Z$ and
let $E$ be the product of the highest monomials at
$A_b=t^{-2b}A$, $0\le b<m$. For $m\ge1$ we have
\[
 \pi\bigl(\SymbolChange(E)^{-1}K_{i,m}(A)\bigr)
 =F_v\Bigl(\Bigl[\sum_{b=0}^{m-1}e_{i,k+2b}\Bigr]\Bigr)
 =T^{(i)}_{m,-k-2(m-1)} .
\]
Here $\SymbolChange(E)$ denotes the scalar of
\eqref{atlas:eq:gauges}.
\end{corollary}

\begin{proof}
First consider two positions at index separation $d>0$ in the
string. Their ratio in \eqref{ex:typeA-polar} is $w=v^{-d}\ne1$,
so the sum is regular there. In fact every column pair is regular.
The sets $p^\Z A_b$ and $p^\Z A_{b'}$ are disjoint for $b\ne b'$
by independence of $q,t$. Distinct columns are distinguished
already by their finite weights. Their products at these two
positions therefore give distinct exponentials. A term of greatest
positive pole order could not cancel, by independence of the
normal symbols. Pairwise factorization now ensures that a zero
in one pair cannot be offset by a pole in another.

If the first column is lowered, the leftmost negative endpoint
lies to the left of every input, which excludes dominance.
Otherwise let $b>0$ be the first position with a nonhighest column.
The preceding column is highest. The first lowering at $b$ divides
by $A_i(p^{-1}A_b)$, whose factor against this preceding column
is $f(v^{-2})=0$ by \eqref{ex:typeA-factor}. All other centers of
color $i$ in this column lie farther to the left. A center one
step to the left of the preceding input contributes
$v(1-v^{-2}w)/(1-w)$, regular at $v^{-2}$, and more distant
centers contribute one. Thus this column selection vanishes.
Only the highest array remains dominant, with coefficient one.
Screening and integrality of the regular string and uniqueness in
Proposition~\ref{atlas:prop:source-bases} give the formula.
\end{proof}

Thus a compatible section can retain each of these strings
at its prescribed arguments. Equality with the canonical fields of
a previously fixed realization requires the additional test of
Theorem~\ref{ex:ordinary}(2), verified above for both length-two
families in $A_2$. The product used in this subsection is defined
by ordered extraction and the interchanges \eqref{ex:typeA-sort}.
We now turn to the algebra generated by Fourier modes under
operator composition.

\section{Generation by fundamental modes and the topological PBW theorem}\label{sec:reconstruction}

In this section we ask whether the Fourier modes of the fundamental
currents generate all screened modes under operator composition.
We prove that every such mode has a unique convergent expansion
in ordered products of fundamental modes. Over $\mathbb C(q,t)$
we first consider the doubly screened fields of
Definition~\ref{qsc:fieldclass}. On each formal branch we impose
the equations of the screening family regular there.
We then determine how many fundamental currents suffice and how
many factors are needed to recover each remaining mode.
We also describe how the selected modes act on the algebraic
Fock module at generic momentum.

Two bounds enter the proof. On a formal branch we keep terms
through a given order in the deformation parameter. Even at one
order a Fourier mode can contain infinitely many oscillator
monomials. On a polynomial of energy at most $D$, however, a
normally ordered monomial acts by zero if the sum of the indices
of its annihilation operators exceeds $D$. We call this sum
its \emph{annihilation weight}. The bound on annihilation weight
also applies over $\C(q,t)$, where we do not expand in a
deformation parameter.

We complete the space of normal symbols with respect to this
weight, keeping the momentum characters independent.
Reduction to a classical fiber proves independence of the
ordered products. To prove spanning, we interchange adjacent
modes at a fixed cutoff. The polar coefficients that arise in
an interchange have smaller height, measured by pairing their
finite weights with $2\rho^\vee$. For the terms of unchanged
height we keep track of the Fourier degrees of the products
to the right of each cut.

This proves the PBW theorem over $\C(q,t)$. We then show that
the ordered coefficients of an integral element are integral on
each formal branch. We recover integral normal symbols from the
action on the $h$-adically completed Fock module and then prove
finite interpolation on the algebraic Fock module at generic
momentum. We next expand Laurent coefficients in prescribed
fields and determine the smallest generating families and the
lengths of the products required for generation. In
Section~\ref{qva:finite} we use the same height bound to construct
a basis of the quantum vertex algebra from local products.

\subsection{The field space and its completion}\label{mq:sec:fields}
In this subsection we define the normal-symbol completion and prove that
mode composition is continuous. The completion allows infinitely many
oscillator monomials in an ordered product and requires a polynomial
coefficient at each fixed annihilation weight. We work at the generic
point of $t=1$ or $q=1$ over the complete discrete valuation ring
$R=k[[h]]$, with the following conventions.
\[
\begin{array}{c|c|c|c}
 &k& (q,t)&\text{regular screening current}\\ \hline
 t=1\text{ branch}&\C(v_{\mathrm{sp}})&(v_{\mathrm{sp}},e^{h/2})&S_i^+(z)\\
 q=1\text{ branch}&\C(v_{\mathrm{sp}})&(e^{h/2},v_{\mathrm{sp}})&S_i^-(z)
\end{array}
\]
Thus $v_{\mathrm{sp}}$ is the parameter held fixed, $q$ on the
$t=1$ branch and $t$ on the $q=1$ branch. We take $h=\eta=2\log t$
in the first case and $h=\hbar=2\log q$ in the second.
The oscillator denominators of the currents in the last column
are units in $R$. Their residues
$Q_i^\varepsilon=\Res_z S_i^\varepsilon(z)\,dz$ are the charges
of the regular family.

\textbf{Fields and screening equations.}
We work on a fixed spectral component as in Section~\ref{atlas:sec:depth}.
Relative to a common base argument $z_0$, a factor of color $i$
at $q^at^{-b}z_0$ with $a,b\in\mathbb Z$ has label $(i,-a)$ on
the $t=1$ branch and $(i,-b)$ on the $q=1$ branch.
We use the allowed labels on that component and expand the varying
part of each shift in $h$.
We write $\mathscr F_R$ for the space of neutral formal fields
whose coefficient at each order is a finite sum of normally ordered weight
monomials with coefficients polynomial over $k$ in the logarithmic
weight derivatives of Definition~\ref{qsc:fieldclass}. The momentum
dependence comes only from the weight monomials. Regularity refers to the chosen parameter divisor.

In $\mathscr F_R$ we call a field screened if its modes
intertwine every charge of the regular family. As in
Lemma~\ref{app:sc-free}, we obtain the classical screening
by dividing the difference of the two sides of the mode
equation by $t^{-2}-1$ for $Q_i^+$ or by $q_i^2-1$ for
$Q_i^-$ before reduction.

As in Section~\ref{sec:screenings}, the elementary screening residue
acts from a zero-momentum sector to a sector shifted by the screening
momentum. We evaluate the momentum factors of a neutral expression
on each sector. If $Q_i$ is the screening operator and
$F(z)=\sum_n F[n]z^{-n}$ a neutral field, the mode equation is
$Q_i F[n](\boldsymbol\varkappa^{\rm s})
 =F[n](\boldsymbol\varkappa^{\rm t})Q_i$,
where $\boldsymbol\varkappa^{\rm s}$ and $\boldsymbol\varkappa^{\rm t}$
are the values of the momentum characters on the two sectors.
For a doubly screened field we use the translated output sector of
each charge in its own equation. The opposite family, $Q^-$ at $t=1$
or $Q^+$ at $q=1$, has a vanishing oscillator denominator at the
chosen divisor. We bound its pole order at each fixed input energy.

\textbf{Independent momentum characters and normal symbols.}
Before this evaluation the momentum characters are independent
variables. For $l=\operatorname{rank}\mathfrak g$ the coefficient
ring is $A=k[\varkappa_1^{\pm1},\ldots,\varkappa_l^{\pm1}]$.
For $1\le i\le l$ and $n>0$, the creation and annihilation variables
$x_{i,n}$ and $p_{i,n}$ represent $y_i[-n]$ and $y_i[n]$,
respectively. We write $\mathcal H_h=\mathcal H_0[[h]]$, where
\[
 \mathcal H_0=\prod_{w\ge0} A[x_{i,n}:n>0]
                   \otimes_k k[p_{i,n}:n>0]_w .
\]
Here $\deg_+p_{i,n}=n$ and $\deg_+x_{i,n}=0$, so the subscript $w$
selects the homogeneous component of annihilation weight $w$.
The \emph{creation weight} of a monomial is its weighted degree
in the $x_{i,n}$ alone, with $x_{i,n}$ of weight $n$. A term of
annihilation weight $w$ in the Fourier mode $T[n]=[z^{-n}]T(z)$
has creation weight $w-n$. Thus $T[n]$ sends energy $e$ to
energy $e-n$, with negative energy spaces understood to be zero.

For the topology we test congruence modulo $h^N$ through
annihilation weights $w\le D$, with arbitrary $N$ and $D$.
A normally ordered term of annihilation weight greater
than $D$ kills every polynomial input of energy at most $D$.
Agreement through weight $D$ therefore gives exact agreement on those
inputs at each retained order in $h$.

\textbf{The algebra generated by the modes $U_i[n]$.}
By Theorem~\ref{loc:fundamental-existence}(2) we use $U_i=T_i$
on both branches. These fields are regular at both divisors
and involve only root derivatives.
We place the highest term of each $U_i$ on the chosen component.
Lemma~\ref{mq:fund-component} will show that all its terms then
lie on that component. A change of spectral origin rescales each
mode by a unit. We write $\mathcal B$ for the closed
unital $R$-subalgebra of $\mathcal H_h$ generated under composition
by $U_i[n]=[z^{-n}]U_i(z)$. Its scalars are independent of the
momentum variables.

\begin{lemma}\label{mq:ambient}
Operator composition is continuous in $\mathcal H_h$, and
every mode of a field in $\mathscr F_R$ belongs to $\mathcal H_h$.
If $F=hG$ with $G\in\mathscr F_R$, then $G$ satisfies every
screening equation satisfied by $F$ on the prescribed sectors.
For the opposite family we read the equation in the Laurent
module at each fixed energy.
\end{lemma}
\begin{proof}
For each $n$, the matrix $c_n=(c_{ij,n})_{ij}$ of
\eqref{quant:yy}, with $c_{ij,n}=[p_{i,n},x_{j,n}]$, is $h$
times a matrix invertible over $R$. Indeed, the reduced Cartan
matrices $C(q^n,1)$ and $C(1,t^n)$ are invertible over the
respective residue fields. In the diagonal factors
$(q_i^n-q_i^{-n})(t^n-t^{-n})/n$ exactly one factor vanishes
to first order on each branch. To compose two operators we apply
$\exp(\sum_{n,i,j}c_{ij,n}\partial_{p_{i,n}}\otimes
\partial_{x_{j,n}})$ to their symbols and multiply the result.

Modulo $h^N$ at most $N-1$ contractions contribute. Each contraction
removes an annihilation variable on the left and a creation variable on
the right. No contraction removes an annihilation variable of
the right factor. Hence only right coefficients through weight $D$
can contribute to the product through weight $D$.
Their finitely many polynomials bound the available creation weight
by some $M$, so we need only the left coefficients through weight
$D+M$. These two cutoffs suffice even when both factors vary, since
fixing the right coefficients through $D$ also fixes the bound $M$.
This proves continuity. For a field mode of Fourier degree $n$,
annihilation weight $w$ fixes the creation weight at $w-n$. Only
finitely many oscillator monomials have these two weights, as
required for membership in $\mathcal H_h$. The weight cutoffs
therefore define a linear topology.

For the screening equation we fix the input energy. The regular
screening acts integrally. In the opposite screening each creation
operator can cost one power of $h$, from the denominator at the
degenerating step. For an annihilation operator the same factor in
the commutator cancels this denominator when it acts by differentiation.
On the vacuum sector an input of energy $e$ permits total annihilation
weight $b\le e$. The residue requires creation weight $b-1$, so the
pole order is at most $\max(0,e-1)$. An integral zero-mode power in
the spectral variable shifts the bound by a fixed amount, as does a
fixed Fourier mode. Both sides of the screening equation thus lie in
a torsion-free Laurent module on each test. We can cancel $h$ in
that equation whenever the field is divisible by $h$.
\end{proof}

\subsection{The ordered map and the two filtrations}

The mode indices of an ordered product give a lower bound on
the annihilation weight of every term. We show that the bound is
attained in every nontrivial linear combination of distinct ordered
products with the same bound, first on the classical fiber and
then modulo every power of $h$. In particular, the first nonzero
weight of a series can be read from its image. This property,
called \emph{strictness} for the two filtrations below, will give
both injectivity and closedness of the image.

\textbf{Ordered symbol space.} A commuting variable $u_i[n]$ has
assigned positive-mode weight $\max(n,0)$.
The completed symbol space is
\[
 P=\prod_{a\ge0} k[u_i[n]:n\le0]\otimes_k k[u_i[n]:n>0]_a.
\]
The subscript $a$ selects the homogeneous component of positive-mode
weight $a$. We put all modes with nonpositive indices before all
modes with positive indices. We allow any fixed total order on
the pairs $(i,n)$ within each of these two groups. For each such
order the map $S:P[[h]]\to\mathcal H_h$ replaces a monomial
by the corresponding ordered product of the $U_i[n]$.
The coefficients of the ordered series lie in $k[[h]]$.
All momentum dependence in the image of $S$ comes from the
modes themselves.

We read the positive-mode weight directly from the indices of
the ordered monomial. Its oscillator expansion may contain terms
of many annihilation weights. To apply $S$ to an infinite series in
$P[[h]]$, we need the positive-mode weight to give a lower bound for the
annihilation weight of every oscillator term. For example, $u_i[-2]u_j[3]$
has positive-mode weight three. Although the product has total
Fourier degree one, every oscillator term of the rightmost mode
has annihilation weight at least three.

A suffix product consists of consecutive factors ending at the
rightmost factor of the product.

\Needspace{5\baselineskip}
\begin{lemma}[Fourier degrees of suffix products and annihilation weight]\label{mq:lem:suffix}
Every oscillator monomial occurring in a product of modes of Fourier
degrees $m_1,\ldots,m_s$ has annihilation weight at least
\[
 \max\Bigl(\{0\}\cup
       \Bigl\{\sum_{a=j}^s m_a:1\le j\le s\Bigr\}\Bigr).
\]
The ordered map $S$ is defined on $P[[h]]$ and preserves the
filtration from positive-mode weight to annihilation weight.
\end{lemma}
\begin{proof}
A term of Fourier degree $b$ and annihilation weight $a$ has
creation weight $a-b\ge0$. Thus every suffix product has
annihilation weight at least its Fourier degree. Multiplication on the
left preserves all annihilation variables already present on the
right. The lower bound for each suffix product therefore holds
for the full product. In an ordered monomial the positive-index
suffix has Fourier degree equal to the assigned positive-mode weight.
It follows that only finitely many terms of an ordered series can
contribute at any fixed pair of cutoffs in weight and $h$-order.
\end{proof}

\Needspace{5\baselineskip}
\begin{lemma}[Injectivity and strictness after specialization]\label{mq:lem:initial}
The map $S_0=S\bmod h$ is injective and preserves the lowest
nonzero weight from the positive-mode filtration to the
annihilation-weight filtration.
We write $\bar U_i=U_i\bmod h$. The oscillator-free parts of
the zero modes,
\[
 a_i(\boldsymbol\varkappa)=\left.\bar U_i[0]\right|_{x=p=0},
\]
are algebraically independent over $k$. The associated-graded
symbols of the nonzero modes are triangular polynomial coordinates
over $k(\boldsymbol\varkappa)$.
\end{lemma}
\begin{proof}
Reduction here takes place in normal symbols. In particular,
the $p_{i,n}$ remain independent variables even though the
corresponding annihilation operators act by zero on the
Fock module modulo $h$. All contractions vanish modulo $h$, so the reduced
product is commutative and independent of the order.
We compute the map induced by $S_0$ on the associated graded
spaces for these two filtrations. The initial form of $\bar U_i[0]$
is the Laurent polynomial $a_i(\boldsymbol\varkappa)$. At Fourier
degree $-n<0$, the weight-zero terms have creation weight $n$.
They are linear in the creation variables of index $n$ modulo
polynomials in smaller indices. At degree $n>0$, the terms of
weight $n$ have creation weight zero and are triangular in the
annihilation variables in the same way.

We assign $\prod_i\varkappa_i^{b_i}$ the finite weight
$\sum_i b_i\omega_i$ and give oscillator variables weight zero.
For each $n>0$ and each sign we consider the matrix of the linear
terms. By Theorem~\ref{loc:fundamental-existence}(2), the highest
term $Y_i$ has coefficient one and no derivatives. It contributes
a nonzero scalar multiple of $\varkappa_i$ in column $i$ of row
$i$. Every other contribution has strictly lower finite weight
than $\omega_i$. In the determinant the
product of those diagonal contributions is therefore the unique
term of greatest finite weight and cannot cancel.
The logarithmic Jacobian of the $a_i$ has the same property,
so the $a_i$ are algebraically independent.
Over $k(\boldsymbol\varkappa)$ the associated-graded symbols of the nonzero modes give
triangular polynomial coordinates on the creation and annihilation
variables separately. Thus a polynomial relation over $k$ among
all the associated-graded mode symbols would force each coefficient,
viewed as a polynomial in the zero-mode symbols, to vanish. Algebraic
independence of the $a_i$ then forces the relation to be
trivial. The associated graded map of $S_0$ is injective in each weight,
so $S_0$ preserves the lowest nonzero weight.
\end{proof}

\begin{lemma}[Strictness and closedness of the ordered map]\label{mq:strict}
For every $D\ge0$ and $N\ge1$, $S(f)$ vanishes through
annihilation weight $D$ modulo $h^N$ if and only if $f$ vanishes
through positive-mode weight $D$ modulo $h^N$.
Thus $S$ induces a strict injection modulo each $h^N$.
Its image is closed at every such order and in $\mathcal H_h$.
The latter image is $h$-saturated, that is,
$\operatorname{im} S\cap h\mathcal H_h=h\,\operatorname{im} S$.
\end{lemma}
\begin{proof}
Lemma~\ref{mq:lem:suffix} gives the filtered map, and
Lemma~\ref{mq:lem:initial} gives strictness after reduction.
If $S(f)$ vanishes through weight $D$ modulo $h^N$, the
constant coefficient $f_0$ of $f$ vanishes through weight $D$
by strictness of $S_0$. The bound for suffix products gives the
same vanishing for $S(f_0)$ at every order. Hence
$S((f-f_0)/h)$ vanishes
through weight $D$ modulo $h^{N-1}$. Iteration proves strictness
modulo $h^N$. A convergent sequence of images now has Cauchy
preimages at every cutoff. Completeness gives a preimage of the
limit, both modulo $h^N$ and in the inverse limit. Finally, if
$S(f)$ is divisible by $h$, then $f_0=0$ by injectivity of $S_0$.
This proves saturation.
\end{proof}

\subsection{Direct ordering over \texorpdfstring{$\mathbb C(q,t)$}{C(q,t)} and passage to the formal branches}
\label{mq:sec:generic}

The preceding argument leaves one question open. Can every word
in the fundamental modes be written as a convergent sum of ordered
words? In the shuffle presentation of the deformed
$\mathfrak{gl}_r$ algebra, ordered monomials give a basis
\cite[Proposition~2.25, (2.69) and Proposition~5.5]{NegutShuffle}.
For the free-field realization we need convergence and uniqueness
in the annihilation-weight topology.

We begin over $K=\mathbb C(q,t)$ with $U_i=T_i$ as in
Theorem~\ref{loc:fundamental-existence}(1)--(2). We write
$\mathscr F_K$ for the fields admitting a finite normally ordered
expression over $K$ on the chosen component, as in
Definition~\ref{qsc:fieldclass}. We use the $t=1$ labels of
Section~\ref{mq:sec:fields} with $q,t$ still independent.
An allowed dilation $z\mapsto cz$ replaces $F[n]$ by $c^{-n}F[n]$,
so the choice of spectral origin does not affect mode generation.
\Needspace{5\baselineskip}
We retain the independent momentum characters in the spaces
\begin{align*}
 \mathcal H_K
   &=\prod_{a\ge0} K[\boldsymbol\varkappa^{\pm1}][x_{i,r}:r>0]
                          \otimes_K K[p_{i,r}:r>0]_a,\\
 P_K
   &=\prod_{a\ge0} K[u_i[n]:n\le0]\otimes_K K[u_i[n]:n>0]_a .
\end{align*}
Here \(a\) is annihilation weight in \(\mathcal H_K\) and assigned
positive-mode weight in \(P_K\). We give these spaces the
annihilation-weight topology and the positive-mode-weight topology,
respectively, with discrete coefficient spaces. The product on
$\mathcal H_K$ is induced by operator composition with the rational
Heisenberg pairing. We denote by $\mathcal B_K$ the closure of
the unital $K$-algebra generated by the $T_i[n]$ under composition.
We use the source and target sectors of Section~\ref{mq:sec:fields}
for each screening equation.

\smallskip
\noindent\textbf{Height of finite weights.}
We measure the finite weight $\mu$ of a momentum monomial by
the integer $\mathrm{ht}(\mu)=2\langle\mu,\rho^\vee\rangle$.
Each fundamental weight has positive height, since $2\rho^\vee$
is the sum of the positive coroots. Oscillators have height zero.
Each inverse root lowers height by two. Hence $Y_i$ is the
unique term of greatest height in $T_i$. For a word
$W=T_{i_1}[n_1]\cdots T_{i_l}[n_l]$ we put
\[
 \deg W=\sum_{a=1}^l n_a,\qquad
 H(W)=\sum_{a=1}^l\mathrm{ht}(\omega_{i_a}).
\]
The empty word is the identity and both sums are zero.
Contractions preserve finite weights, so every term of the
normal symbol of $W$ has height at most $H(W)$, also after
expansion at either classical divisor. As over $R$, we define
$S_K$ by sending a commutative monomial to the word in the
chosen order. We write $\pi_D$ for the linear projection that
retains the terms of annihilation weight at most $D$.

\begin{lemma}[The rational ordered map]\label{mq:lem:rational-map}
Operator composition is continuous on $\mathcal H_K$. For every
order with the positive modes last, the map $S_K:P_K\to\mathcal H_K$ is injective with
closed image. More precisely, $\pi_D S_K(f)=0$ if and only if
$f$ has no terms of positive-mode weight at most $D$.
\end{lemma}
\begin{proof}
The bound for suffix products in Lemma~\ref{mq:lem:suffix} is an estimate on
contractions, valid over \(K\). For a fixed annihilation-weight cutoff \(D\), only the
right coefficients of weight at most \(D\) can contribute.
Their finitely many monomials in the creation variables bound the creation weight
available for contractions. The weight of a left coefficient
that can contribute is bounded by \(D\) plus that creation weight. This
proves continuity, including when both factors vary at once,
and defines \(S_K\) on \(P_K\). To prove strictness and injectivity,
we consider a finite relation among the images, truncated at $D$,
of distinct ordered monomials of positive-mode weight at most $D$.
We test this relation under the embedding
\(K\hookrightarrow k((h))\) given by \((q,t)=(v_{\mathrm{sp}},e^{h/2})\).
If the relation is nontrivial, rescaling by a common power of \(h\)
makes all coefficients integral and at least one a unit. Reduction
then contradicts strictness of the special-fiber map in
Lemma~\ref{mq:strict}. Finally, the unique preimages of successive
truncations of a limit in the closure are compatible. They define
an element of \(P_K\) mapping to that limit.
\end{proof}

\subsubsection{Screened fields and their terms of greatest height}
To interchange two modes we will need to expand the polar
coefficients of a product in fundamental modes. The poles may
involve shifts from more than one spectral component. We therefore
allow all shifts $q^at^{-b}$, $a,b\in\Z$, throughout the
ordering argument, keeping the same screening sectors. Shifting
a fundamental current only rescales its modes. The proof of
Lemma~\ref{mq:ambient} applies without change to these formal
expansions. The bound on the charge uses only the input energy,
so we may still cancel $h$ in the screening equations.

We first check that the divided screenings still distinguish
all the chains on the full lattice. For color $i$ the step is
$2s$, with $s=d_i$ at $t=1$ and $s=1$ at $q=1$. In
Lemmas~\ref{app:sc-free} and~\ref{app:sc-logarithmic-independence}
we now use every representative $0\le\rho<2s$. As in
\eqref{app:sc-diagonal}, $X=v_{\rm sp}^n$ for oscillator
index $n>0$. At each derivative order, $P$ records the
coefficients of the charged representatives as coefficients of
$X^\rho$, and $R$ those of the neutral shifts in color $i$.
Clearing the denominator in the color-$i$ component of a
relation gives
\[
 \pm(X^{2s}+1)P(X)+(X^{2s}-1)R(X)=0,
 \qquad \deg P<2s,\quad R\in k[X^{\pm1}].
\]
Since the two binomials are coprime, $X^{2s}-1$ divides $P$,
so $P=0$. The same calculation at order zero separates the
charged exponents. Lemma~\ref{app:sc-independent} therefore
detects the divided screening on each orbit separately.
Its step monomial involves only the variables of that component.
Expanding in a vector-space basis of the other components gives
the tensor product of the kernels of Lemma~\ref{mq:geojets}.
Only finitely many variables occur in any one coefficient.
This proves the full-lattice version of Lemma~\ref{mq:faithjets}.

For the reverse inclusion in Theorem~\ref{mq:thm:generic}(1)
we must also know that a fundamental field can be placed on
the chosen component. Its exponential monomials alone do not
determine where its logarithmic derivatives occur.

\begin{lemma}[Spectral support of the fundamental currents]
\label{mq:fund-component}
On either branch, if the highest weight field of a translate
of $T_i$ has its label in a component $\mathcal C$, the translate
can be written using only weights and logarithmic derivatives
with labels in $\mathcal C$.
\end{lemma}
\begin{proof}
We first expand the arguments in $h$. We use the weight
fields at the limiting arguments as formal generators, with
the normalizations $b_i$ of Section~\ref{qsc:free-bosons}
included in the fields. Thus the Taylor substitution changes
the arguments only. The expansion is integral by
Theorem~\ref{loc:fundamental-existence}(2).

On another component $\mathcal C'$ we count only the weights
of factors on $\mathcal C'$. Each monomial of each coefficient
then has weight $-\sum_j m_j\alpha_j$ with $m_j\ge0$.
Indeed the highest term belongs to $\mathcal C$, the weights
of each projected root lie in one component and the
projected root counts are nonnegative by
Proposition~\ref{qsc:primitives}. Taking jets of an exponential
does not change this weight.

We write the expansion as $\sum_{r\ge0}h^r Z_r$.
Suppose $Z_m$ is the first coefficient involving a variable
outside $\mathcal C$. We evaluate the divided screening
equation on the source vacuum at order $m$. By Lemma~\ref{app:sc-free},
$h^m Z_m$ contributes the classical screening of $Z_m$.
We claim that every contribution from an earlier coefficient
has a charged exponent in an orbit of $\mathcal C$.

For $r<m$ we use $Z_r$ itself as a normal symbol in the
fields at the limiting arguments. For a charge of color $j$,
the two orders of multiplication with a weight of color $j$
at $a$ give the radial expansions of the same rational factor
$\rho_j F_j(w/a)$ of Section~\ref{atlas:sec:screening}. The
factor for any other color is one. The difference of the two
expansions has zero contribution from the Laurent-polynomial
part. Even with inverses and derivatives, all finite nonzero
poles are at $w=u_j^{\pm1}a$.
Their reductions are $a$, since $u_j$ reduces to one.
The residue difference can therefore involve only the charged
exponent at a site of $\mathcal C$. Expanding in $h$, even
after division by a scalar of positive valuation, adds polynomial
prefactors to the reduced exponentials. This can be checked
after restricting to any finite set of creation variables.

By Lemma~\ref{app:sc-logarithmic-independence} on the full
lattice, a charged exponent belonging to $\mathcal C'$ cannot
equal any of these exponents, even after neutral factors are
included. On sufficiently many creation variables the exponents
remain distinct. Independence over polynomial prefactors, as in
Lemma~\ref{app:sc-independent}, therefore gives zero for the
classical screenings of $Z_m$ on $\mathcal C'$. Enlarging the
finite set of variables gives the same conclusion on the whole
vacuum symbol.

By Lemma~\ref{mq:geojets}, with the other components as
coefficients, $Z_m$ is polynomial in the character jets of
$\mathcal C'$. Any nonconstant such polynomial has positive
greatest height there. Indeed the highest ordinary jets are
independent, and each fundamental weight has positive height.
This contradicts the weight bound unless $Z_m$ is independent
of $\mathcal C'$. This holds for every $\mathcal C'\ne\mathcal C$.

To recover this independence at the exact sites, we replace all
variables outside $\mathcal C$ by an independent copy. The two
Taylor expansions agree. By the injectivity in
Corollary~\ref{loc:exact-polynomiality}, applied to both sets of
variables, the exact expressions also agree.
\end{proof}

We can now use the original $T_i$ on every component. Their
reductions and translates generate the classical screening
kernel as a differential algebra on either branch by
Theorem~\ref{loc:fundamental-existence}(2).
At $q=1$ it is this generation property that matters. The
individual reductions may differ from the prescribed folded
characters.

\begin{lemma}[A basis of screened fields compatible with the height bound]\label{mq:finite-height}
Consider the neutral fields admitting a finite normally ordered
expression over $K$ as in Definition~\ref{qsc:fieldclass}, with
shifts allowed on the full spectral lattice. For $i\in I$,
$a,b\in\Z$ and $j\ge0$ write
\[
 X_{i,a,b,j}=D_z^jY_i(q^at^{-b}z),\qquad D_z=z\partial_z .
\]
For every monomial $M$ in these ordinary jets there is a doubly
screened field $L_M$ in this class whose part of greatest height
is $M$. We put $L_1=1$ and fix one order of extraction for each
other $M$.

The fields $L_M$ form a $K$-basis of each of the two subspaces
defined by the $Q^+$ and $Q^-$ equations, respectively.
The expansion of a field of greatest height $d$ in either
subspace uses only $L_M$ with $\mathrm{ht}(M)\le d$.
Here $\mathrm{ht}(M)$ is the sum of the heights of the
$\omega_i$ for the factors of $M$, counted with multiplicity.
In particular the derivative order does not affect the height.
\end{lemma}
\begin{proof}
\textit{Construction.}
The currents $T_i$ of Theorem~\ref{loc:fundamental-existence}(1)--(2)
are doubly screened and regular at both divisors. They involve
only root derivatives, and the argument multipliers $q^at^{-b}$
are units at both generic points. We can therefore apply
Theorem~\ref{t:lift} with one independent argument for each
factor of $M$. In the original normal symbols we divide by the highest contractions
and differentiate the entire normalized product before ordered
Laurent-polynomial extraction at the specified arguments. The part of
greatest height before differentiation is the normally ordered
product of the highest terms. Each oscillator coefficient of
this product is a Laurent polynomial in the independent arguments.
Extraction fixes it, and the prescribed derivatives give $M$.
All other contributions have strictly smaller height.
The construction preserves both families of screening equations.
By Theorem~\ref{t:lift}, $L_M$ is regular at both divisors and
reduces at each to the prescribed product of ordinary derivatives
of the shifted reductions of the $T_i$.

\smallskip
\noindent\textit{Polynomiality of the leading part.}
For a nonzero field $F$ in the stated kernel we denote its
greatest height by $d$. Our goal is to show that the part $F_d$ of
height $d$ is polynomial in the ordinary jets. A priori these
jets may occur with order-zero weights in the denominator.

We use the $t=1$ branch for the $Q_i^+$ equations and the
$q=1$ branch for the $Q_i^-$ equations. In either case
$\epsilon=h/2$ is the logarithm of the varying parameter.
The expansion of $F$ is nonzero by
Corollary~\ref{loc:exact-polynomiality}. Multiplying by a
power of $\epsilon$, we obtain an integral series $F^{(0)}$
with nonzero reduction.

We describe one step of an induction. Suppose that $F^{(r)}$
is integral, screened for the chosen family and of height
at most $d$. By the version of Lemma~\ref{mq:faithjets} on
the whole lattice, its reduction is a polynomial in ordinary
jets of the shifted $\bar U_i$. We use one generator for each
color, limiting argument and derivative order, even when several
arguments coincide after reduction. Replacing each generator
by its highest weight jet is injective on this polynomial ring,
since those jets are independent. Thus among the monomials of
greatest height the highest parts cannot cancel. The reduction
of $F^{(r)}$ has height at most $d$, so every monomial in the
polynomial has height at most $d$. For $r=0$ this also proves
$d\ge0$.

For each limiting argument we choose the same argument before
specialization, with exponent zero on the varying parameter.
We replace the monomials of the polynomial by the corresponding
$L_M$ and call their linear combination $A_r$, taking $A_r=0$
for a zero reduction. Then
\[
 F^{(r+1)}=\frac{F^{(r)}-A_r}{\epsilon}
\]
is integral, has height at most $d$ and is screened by
Lemma~\ref{mq:ambient}. Every step uses only finite expressions
at each parameter order. For any $N$ this gives
\[
 F^{(0)}=\sum_{r=0}^{N-1}\epsilon^r A_r
                      +\epsilon^N F^{(N)}.
\]
In height $d$ only the highest parts $M$ of the lifts of
height $d$ can contribute to the sum. They are polynomials in
the ordinary jets at the limiting arguments. Since $N$ is
arbitrary, every Laurent coefficient of $F_d$ is polynomial
in these jets, including when the first reduction lost height.
Corollary~\ref{loc:exact-polynomiality} therefore gives polynomiality
of $F_d$ at the exact shifts. At $t=1$ it separates the arguments
$q^a e^{-b\epsilon}z$ with fixed $a$, and at $q=1$ it separates
$t^{-b}e^{a\epsilon}z$ with fixed $b$.

\smallskip
\noindent\textit{Descent over $K$.}
We now subtract from $F$ the finite $K$-linear combination of the
$L_M$ given by the polynomial $F_d$. Each nonzero remainder has
strictly smaller greatest height, still nonnegative by the same
reduction argument. This proves spanning in finitely many steps.
Independence follows by taking the greatest height in a finite
relation and comparing the distinct monomials $M$.
\end{proof}

\begin{lemma}[Passing the height bound to modes]\label{mq:height-modes}
For a field $F$ of greatest height $d$ in
Lemma~\ref{mq:finite-height}, any $n\in\Z$ and any $D\ge0$,
the truncation $\pi_D F[n]$ is a finite $K$-linear combination
of $\pi_D W$ with $\deg W=n$ and $H(W)\le d$. The factors of
$W$ need not be ordered.
\end{lemma}
\begin{proof}
By linearity it suffices to treat $L_M$. For $M=1$ the assertion
is immediate. For a nonempty list, $\mathcal N$ denotes the product
at independent arguments divided by the pairwise highest contractions.
We write $G_{ij}(r)$ for the radial contraction of the two
highest weight fields and
$G_{ij}(r)^{-1}=f_{ij}(r)=\sum_{\ell\ge0}f_{ij,\ell}r^\ell$.
In the radial coefficient of $\prod_a z_a^{-m_a}$ in
$\mathcal N$, the indices $\ell_{ab}\ge0$ come from the factors
$f_{i_ai_b}(z_b/z_a)$ for $a<b$. The corresponding word has
indices
\[
 n_a=m_a-\sum_{b>a}\ell_{ab}+\sum_{b<a}\ell_{ba},
 \qquad
 \sum_{a\ge j}n_a=\sum_{a\ge j}m_a+\sum_{a<j\le b}\ell_{ab}.
\]
For a word surviving through weight $D$, each suffix degree
is at most $D$ by Lemma~\ref{mq:lem:suffix}. Taking $j=b$ in
the second formula bounds $\ell_{ab}$ by $D-\sum_{c\ge b}m_c$,
so only finitely many choices remain. Euler differentiation of orders
$j_a$ multiplies the whole radial coefficient by
$\prod_a(-m_a)^{j_a}$.

Now we keep the total Fourier degree $n$ fixed. The
truncation vanishes if $D<n$. Otherwise the creation weight
is at most $D-n$. By Proposition~\ref{p:wick}, a single
Laurent polynomial $P$ in the ratios clears the denominators
of the differentiated normalized product. After truncation
its numerator at total degree $n$ is a finite Laurent polynomial
in the arguments. Indeed both oscillator weights are bounded
and there are only finitely many exponential monomials and
derivatives.

Each coefficient of this numerator is a finite linear combination
of the radial coefficients above, obtained by multiplying by $P$.
For a numerator monomial $\boldsymbol z^{\boldsymbol r}$ we
apply the extractions of Theorem~\ref{t:lift} to
$\boldsymbol z^{\boldsymbol r}/P$, even when a prescribed
argument lies on a pole. This is a scalar operation on its
coefficient. Since the evaluations are at monomial multiples of
$z$, simultaneous dilation gives the factor $z^{-n}$.
Consequently the extracted mode uses only finitely many truncated
words, each with the colors and multiplicities of $M$.
\end{proof}

\subsubsection{Interchanging adjacent modes}
We now order the words supplied by Lemma~\ref{mq:height-modes}.
When we interchange two modes, the polar coefficients give
words of smaller height. The other terms have the original
height. Their Fourier indices determine how many further
interchanges are needed at a given cutoff.

\begin{lemma}[Ordering at a finite cutoff]\label{mq:ordering}
For $n\in\Z$ and $d,D\in\Z_{\ge0}$ we consider the space
\[
 V_{n,d,D}=\operatorname{span}_K
      \{\pi_D W:\deg W=n,\ H(W)\le d\}.
\]
For any fixed total order with the positive modes last, a basis
of $V_{n,d,D}$ consists of the $\pi_D W$ for ordered words
satisfying the same two conditions and having positive-mode
weight at most $D$.
\end{lemma}
\begin{proof}
\noindent\textit{The identity for two modes.}
We first order by increasing index, breaking ties by a fixed
order of the colors. An adjacent pair $T_i[a]T_j[b]$ out of
order has $a>b$, or $a=b$ with the colors reversed.

We put $r=w/z$ and write $C_{\beta,k}(z)$ for the coefficient
of $(1-r/\beta)^{-k}$, $k\ge1$, at each finite nonzero pole
of the normalized product of $T_i(z)$ and $T_j(w)$.
By the reciprocity following \eqref{quant:relprod}, its two
radial expansions are those of the same rational coefficients
at zero and infinity. At zero the normalizing series is $f_{ij}(r)$ of Lemma~\ref{mq:height-modes}, and in
the expansion at infinity it is $f_{ji}(r^{-1})$. Subtracting the second
expansion from the first and taking the coefficient of
$z^{-(a+b)}r^{-b}$ gives
\begin{equation}\label{mq:eq:ordering}
\begin{aligned}
 T_i[a]T_j[b]={}&T_j[b]T_i[a]+C_{ij;b}[a+b]\\
 &+\sum_{\ell>0}f_{ji,\ell}T_j[b-\ell]T_i[a+\ell]
  -\sum_{\ell>0}f_{ij,\ell}T_i[a-\ell]T_j[b+\ell],\\
 C_{ij;b}={}&\sum_{\beta,k}\beta^b
           \binom{k-1-b}{k-1}C_{\beta,k}.
\end{aligned}
\end{equation}
The Laurent-polynomial parts cancel. For a pole of order $k$,
the coefficient of $r^{-b}$ in the difference of expansions is
$\beta^b\binom{k-1-b}{k-1}$, with the binomial interpreted
polynomially. For $b\le0$ this comes from the expansion at zero.
For $1\le b<k$ both coefficients vanish, and for $b\ge k$ the
expansion at infinity contributes
$(-1)^{k+1}\beta^b\binom{b-1}{k-1}$ after subtraction.
In particular a double pole contributes $(1-b)\beta^b$.
Since $f_{ij,0}=f_{ji,0}=1$, the two terms with $\ell=0$
give the two unshifted products. Only the relative contractions
require rational continuation. This identity holds in
$\mathcal H_K$ before we insert the pair into a longer word.
Indeed the right indices $a+\ell$ and $b+\ell$ eventually
exceed any given cutoff, so both series converge by
Lemma~\ref{mq:lem:suffix}.

By Lemma~\ref{qsc:principal}, each $C_{\beta,k}$ is doubly
screened. The pole bound in Proposition~\ref{p:wick} ensures that
only finitely many derivatives enter its normally ordered
expression, and all its arguments are monomial shifts.
If $C_{\beta,k}\ne0$, its greatest height is
strictly less than $\mathrm{ht}(\omega_i)+\mathrm{ht}(\omega_j)$,
since the full part of this height after normalization is
$\nn{Y_i(z)Y_j(w)}$ and has no polar part.
By Lemma~\ref{mq:height-modes}, at any cutoff the polar term
is therefore a finite combination of words of strictly smaller
height and the same degree $a+b$.

\smallskip
\noindent\textit{Replacement inside a word.}
Suppose the pair occurs in $L\,T_i[a]T_j[b]\,R'$ with
$\deg R'=s$. The empty suffix has degree zero. If $s>D$ the
word vanishes through weight $D$. Otherwise continuity allows
us to multiply \eqref{mq:eq:ordering} on the left by $L$ and
on the right by $R'$ before applying $\pi_D$. The two sums
then require only $\ell\le D-s-a$ and $\ell\le D-s-b$,
respectively, by the bound on suffix degrees.

The cutoff for the polar term in the middle is $D-s$.
Indeed a term of $R'$ of annihilation weight $u\le D$
has creation weight $u-s$. A discarded term of the middle
factor has annihilation weight $v>D-s$. Contracting it with
the suffix can remove at most $u-s$ units of weight, so the
remaining annihilation weight is at least
\[
                      v+u-(u-s)=v+s>D .
\]
Terms of $R'$ of weight greater than $D$ cannot contribute,
and multiplication by $L$ cannot remove any remaining
annihilation variables. Thus we may use
Lemma~\ref{mq:height-modes} at $D-s$ inside the word.

When $s<0$ the larger cutoff is essential. Already in rank
one, $\pi_0 T[1]=0$ whereas $\pi_0(T[1]T[-1])\ne0$.
Here $T[-1]$ raises the energy of the constant polynomial
$1$ by one. With the momentum character left independent, the
coefficient of $\varkappa_1^2$ in $T[1]T[-1]\cdot 1$ comes from the
two highest terms and equals $b_1^2[y_1[1],y_1[-1]]\ne0$ by
\eqref{quant:yy}.

\smallskip
\noindent\textit{Termination and independence.}
For a word $W$ with indices $n_1,\ldots,n_l$ we put
$u_j=\sum_{k=j}^l n_k$. We discard words for which some
$u_j>D$. On the remaining words we use induction in
lexicographic order on
\[
    \left(H(W),\ \sum_{j=1}^l(D-u_j),\ I(W)\right),
\]
where $I(W)$ counts pairs of equal indices whose colors are
in reverse order. These are nonnegative integers. The words
from the polar term have smaller first entry, regardless of
their length. In every other term only the suffix starting at
the second position of the pair can change degree. Its old
degree $b+s$ becomes
\[
 a+s,\qquad a+s+\ell,\qquad b+s+\ell
\]
for the interchange and the two sums, respectively. A strict
increase decreases the second entry. Equality occurs only for
the interchange with $a=b$, which decreases $I(W)$ by one.
Each step has finitely many surviving terms, so the induction
ends with ordered words. Their positive modes form a suffix
of degree at most $D$.

If $n>D$ the space is zero. Otherwise the ordered list is
finite. The length is at most $d/\min_i\mathrm{ht}(\omega_i)$,
the positive indices sum to at most $D$ and the absolute values
of the negative indices sum to at most $D-n$. By
Lemma~\ref{mq:lem:rational-map} the truncations of these ordered
words are independent.

Finally we change the total order within either group of modes.
The defining span $V_{n,d,D}$ is independent of the order, and
the same multisets of pairs $(i,a)$ index the new list.
Lemma~\ref{mq:lem:rational-map} applies to the new order
separately, since the positive modes still come last and the
reduced products commute. Thus the new list is independent
in $V_{n,d,D}$ and has exactly $\dim_K V_{n,d,D}$ elements.
\end{proof}

\begin{theorem}[Rational generation and the topological PBW basis]\label{mq:thm:generic}
We work in finite simple type over $K=\mathbb C(q,t)$ with
independent momentum characters. The space $\mathscr F_K$ uses
the chosen spectral component. Part~\textup{(3)} also allows
fields involving several components.
\begin{enumerate}
\item \textup{\textbf{Generation.}}
The modes of the fundamental currents $T_i$ topologically generate
the algebra of modes of all doubly screened fields in $\mathscr F_K$.
Thus
\[
 \mathcal B_K=\overline{K\langle F[n]: F\in\mathscr F_K
       \text{ doubly screened},\ n\in\mathbb Z\rangle}.
\]

\item \textup{\textbf{Ordered products.}}
The ordered map $S_K:P_K\xrightarrow{\sim}\mathcal B_K$ is a
$K$-linear homeomorphism. Every element of $\mathcal B_K$ has a
unique expansion in ordered products of the $T_i[n]$, with
finitely many terms at each positive-mode weight.

\item \textup{\textbf{Either family suffices.}}
Let $F$ admit a finite normally ordered expression over $K$ as
in Definition~\ref{qsc:fieldclass}, with arbitrary shifts
$q^at^{-b}$, $a,b\in\Z$. If $F$ is $Q^+$-screened or
$Q^-$-screened, then $F[n]\in\mathcal B_K$ for every $n\in\Z$.
\end{enumerate}
\end{theorem}

\begin{proof}
We first prove (2). For a word $W$ of degree $n$ and height
$d$, Lemma~\ref{mq:ordering} gives a unique ordered expansion
of $\pi_D W$ in $V_{n,d,D}$ for each $D$. If $D'<D$, every
basis word of positive-mode weight greater than $D'$ vanishes
under $\pi_{D'}$ by Lemma~\ref{mq:lem:suffix}. The remaining
words give exactly the basis of $V_{n,d,D'}$. Uniqueness at
$D'$ therefore identifies the surviving coefficients. This
defines an element of $P_K$ with finitely many monomials at
each weight and image $W$.

The image of $S_K$ is a closed linear space by
Lemma~\ref{mq:lem:rational-map}. Since it contains every word,
it contains $\mathcal B_K$. Conversely every ordered series is
a limit of finite linear combinations of words. The cutoff
equivalence in that lemma proves continuity of $S_K$ and of
its inverse.

For (3), Lemmas~\ref{mq:finite-height} and~\ref{mq:height-modes}
give, at every cutoff, a finite linear combination of words
agreeing with $F[n]$. This puts $F[n]$ in $\mathcal B_K$.
In particular we obtain one inclusion in (1). For the other,
we shift each $T_i$ so that its highest term has an allowed
label. By Lemma~\ref{mq:fund-component} the entire shifted
field belongs to the chosen component. It is doubly screened,
and the shift multiplies each mode by a nonzero scalar in $K$.
\end{proof}

\subsubsection{Passage to the formal branches}
To pass from $S_K$ to the formal ordered map $S$, we must show
that integral symbols have integral ordered coordinates. We begin
on each branch with the original $U_i=T_i$ of
Theorem~\ref{loc:fundamental-existence}(2).

\begin{lemma}[Integral ordered coefficients and screened lifts]\label{mq:product}
If $B\in\mathcal B_K$ is integral at the chosen divisor
coefficient by coefficient in its normal symbol, then every
coefficient of $S_K^{-1}(B)$ is integral there. The expansion
of $B$ thus belongs to $\operatorname{im} S$, and
$\operatorname{im} S=\mathcal B$. Moreover, every differential
polynomial in the allowed shifts of the $\bar U_i$ has a
screened lift in $\mathscr F_R$ whose modes belong to
$\mathcal B$.
\end{lemma}
\begin{proof}
For a fixed cutoff $D$ the rational ordered expansion has
only finitely many terms of positive-mode weight at most $D$.
No other terms contribute to the truncation. If the minimum
valuation among these coefficients were $-r<0$, multiplying
the truncated equality by $h^r$ and reducing would give zero on
the left. On the right at least one coordinate would survive,
contradicting Lemma~\ref{mq:lem:initial}. Thus all coordinates
are integral. For each $D$ the ordered coefficients through
weight $D$ are the same as those retained from any higher
cutoff, and only finitely many of them are nonzero. Expanding
them in $h$ therefore gives an element of $P[[h]]$. This
argument uses the same $U_i=T_i$ on both sides of the
specialization.

In particular, every finite word in these modes belongs to
$\operatorname{im} S$. This image is closed by
Lemma~\ref{mq:strict}, so it contains their closed $R$-linear
span $\mathcal B$. Conversely, each ordered series is a limit
of finite linear combinations of words.

The final assertion concerns fields on one component.
To keep all arguments on that component after reduction,
we separate them temporarily by a variable $u$. For a monomial
$\prod_a D_z^{j_a}\bar U_{i_a}(\bar\sigma_a z)$, we choose
monomial shifts $\sigma_a$ reducing to the allowed shifts
$\bar\sigma_a$ and pairwise distinct $c_a\in k$. We denote
the normalized product of the $U_{i_a}$ at independent arguments
by $\mathcal N$ and put
\begin{equation}\label{mq:integral-lift}
 L(z)=[u^0]\,\left.
    \left(\prod_a (z_a\partial_{z_a})^{j_a}\right)
       \mathcal N(\boldsymbol z)
        \right|_{z_a=\sigma_a(1+c_au)z}.
\end{equation}
We first expand in $h$, then take $[u^0]$ at each order.
The order matters when poles coalesce, as in
Example~\ref{laurent:colliding-example}.
Lemma~\ref{atlas:lem:cleared-integral} gives a common product
of spectral binomials clearing the differentiated denominators
at independent arguments. The cleared numerator is integral for the
sum of the normally ordered terms. If a factor
$1-\lambda z_b/z_a$ vanishes at the prescribed point after
reduction, its reduction on the chosen path is
$(c_a-c_b)u/(1+c_au)$. Since $c_a\ne c_b$, the reduced
denominator is invertible in $k((u))$. Its inverse thus
expands in $k((u))[[h]]$. The normally ordered factors have
Taylor expansions in $u$ at the chosen arguments. At each order
of $h$ the scalar pole order in $u$ is finite, so $[u^0]$ uses
only finitely many derivatives at these same arguments.
By Lemma~\ref{mq:fund-component}, their labels belong to the
chosen component. Thus $L\in\mathscr F_R$.
Proposition~\ref{p:wick} identifies
the normalized product modulo $h$ with the product of the
reductions. At that order the constant term is ordinary evaluation.
Different choices of the $c_a$ may change the lift, but give
the same reduction.

To check that $L[n]\in\mathcal B$, we work modulo $h^N$
through annihilation weight $D$ in degree $n$. As in
Lemma~\ref{mq:height-modes}, the radial coefficients are finite
linear combinations of words at these cutoffs. Their coefficients
are integral since \eqref{quant:yy} makes every coefficient
of the inverse highest contractions integral in radial order.
Clearing the differentiated
denominators gives a finite Laurent numerator with coefficients
in the truncated image of $\mathcal B$. On the above path the
denominator reduces to a nonzero element of $k((u))$, so its
inverse modulo $h^N$ is defined over $k((u))[h]/(h^N)$.
For each monomial of the finite numerator we now take the
constant Laurent coefficient of its scalar multiplier. This
gives a polynomial in the modes over $R/(h^N)$ agreeing with
$L[n]$ through weight $D$. Lifting its coefficients to $R$ and
using closedness gives $L[n]\in\mathcal B$. The polynomial can
be chosen homogeneous of Fourier degree $n$. On an input of
energy $e$, the regular charge maps into energy $e-1$ on the
target. Taking $D\ge e$ therefore tests both sides of the
intertwining equation modulo $h^N$ with the same polynomial.
The polynomial intertwines the charge, so $L$ does as well. Linearity
gives the assertion for every differential polynomial.
\end{proof}

\begin{lemma}[Generation of screened modes]\label{mq:localgen}
Every mode of a field in $\mathscr F_R$ screened for the
regular family lies in $\mathcal B$.
\end{lemma}
\begin{proof}
For a screened field $F$, Lemma~\ref{mq:faithjets} and
Theorem~\ref{loc:fundamental-existence}(2) show that its reduction is a
polynomial in shifted jets of the $\bar U_i$. Subtracting the
lift of Lemma~\ref{mq:product} leaves a multiple of $h$.
By Lemma~\ref{mq:ambient} the quotient is again screened.
Iterating, we obtain screened lifts $L_r$ such that for every
$N\ge1$ the difference
$F-\sum_{r=0}^{N-1}h^r L_r$ belongs to $h^N\mathscr F_R$.
Every mode of the finite sum belongs to $\mathcal B$.
Closedness gives the assertion without a uniform bound on
the heights of the coefficients of $F$.
\end{proof}

\begin{theorem}[Generation and the topological PBW basis]\label{quant:local}
In every finite type we work over $R=k[[h]]$ on either formal
branch of Section~\ref{mq:sec:fields}. We write $\varepsilon=+$
at $t=1$ and $\varepsilon=-$ at $q=1$.
\begin{enumerate}
\item \textup{\textbf{Generation.}}
Every mode of a $Q^\varepsilon$-screened field in $\mathscr F_R$
belongs to the closed $R$-algebra $\mathcal B$ generated by the
fundamental modes $U_i[n]$.

\item \textup{\textbf{Ordered products.}}
The map sending each mode monomial to the corresponding ordered
product of the $U_i[n]$ is an $R$-linear homeomorphism
\[
 S:P[[h]]\xrightarrow{\sim}\mathcal B.
\]
Each element of $\mathcal B$ has a unique ordered expansion.
At each fixed positive-mode weight only finitely many terms
survive modulo any given $h^N$.

\item \textup{\textbf{Prescribed classical characters.}}
The ordered products of the modes of $\widetilde U_i$ also give
an $R$-linear homeomorphism $S_R:P[[h]]\xrightarrow{\sim}\mathcal B$.
At $t=1$ the fields $\widetilde U_i=U_i=T_i$ reduce to the
fundamental $q$-characters $\chi_i$. At $q=1$ the corrected
fields $\widetilde U_i$ of Theorem~\ref{loc:fundamental-existence}(3)
reduce to the folded fundamental characters $\chi_i$.
Reduction induces an isomorphism of algebras
\[
 \mathcal B/h\mathcal B \simeq
 \overline{k\langle\chi_i[n]:i\in I,\ n\in\mathbb Z\rangle}
 \ \subseteq\ \mathcal H_0.
\]
\end{enumerate}
\end{theorem}
\begin{proof}
Parts~\textup{(1)} and~\textup{(2)} follow from
Lemmas~\ref{mq:localgen}, \ref{mq:product} and~\ref{mq:strict}.
In particular $[U_i[n],U_j[m]]\in h\mathcal B$ follows from
commutativity after reduction in the ambient symbols and
$h$-saturation of the ordered image.

For part~(3) we first check membership of the corrected modes
in $\mathcal B$. On the $q=1$ branch the fields $\widetilde U_i$
of Theorem~\ref{loc:fundamental-existence}(3) are doubly screened
and admit finite normally ordered expressions over $K$.
By Theorem~\ref{mq:thm:generic}(3) their modes belong to
$\mathcal B_K$, even if the construction uses shifts from
several components. Regularity at $q=1$ and
Lemma~\ref{mq:product} then put their expansions in
$\mathcal B$. At $t=1$ we already have $\widetilde U_i=U_i$.

We next compare the two families on the classical fiber.
The $\chi_i$ and the $\bar U_i$ generate the same differential
algebra after the allowed shifts, by
Theorems~\ref{loc:finite-input}(5) and~\ref{loc:fundamental-existence}(2).
These substitutions give convergent expansions in modes in both
directions. Indeed, on the commutative fiber we can place all
positive modes on the right. At total degree \(n\) and with
annihilation weight at most \(D\), their indices sum to at
most \(D\) by
Lemma~\ref{mq:lem:suffix}. The absolute values of the negative
indices therefore sum to at most $D-n$. Each differential
monomial has fixed length, so only finitely many index tuples
contribute. Thus the two families of reduced modes generate the
same closed algebra in $\mathcal H_0$.

Saturation identifies $\mathcal B/h\mathcal B$ with the
image of $\mathcal B$ in $\mathcal H_0$. By part~(2) this
image is exactly $S_0(P)$, since each series in $P$ has a
lift with the same coefficients. This space is closed by
Lemma~\ref{mq:strict} with $N=1$ and is the closure of the
polynomials in the $\bar U_i[n]$. The preceding comparison
therefore proves the displayed algebra isomorphism.

The ordered map $S_R$ for the corrected fields takes values
in $\mathcal B$ by closedness. Lemmas~\ref{mq:lem:initial}
and~\ref{mq:strict} apply to $S_R$ as well, since each
$\chi_i$ has a unique highest term $Y_i$ with coefficient one.
Its reduction consequently has closed image, which equals
$S_0(P)$ by the same comparison. Given $b\in\mathcal B$, we
can thus choose $f_0\in P$ with $b-S_R(f_0)\in h\mathcal B$.
Applying the same step to the quotient by $h$ gives
$f_1,f_2,\ldots\in P$ with
\[
 b-S_R\!\left(\sum_{r=0}^{N-1}h^rf_r\right)\in h^N\mathcal B
 \qquad(N\ge1).
\]
The series $\sum_{r\ge0}h^rf_r$ belongs to $P[[h]]$, so
$S_R$ is surjective. Strictness gives injectivity and
continuity of the inverse.
\end{proof}

\Needspace{12\baselineskip}
The initial fields intertwine both screening families. To
extend this property to limits of mode polynomials, we need
one approximation that works both on a polynomial vector and
on its image under a screening charge. This is where we use
the independence of the momentum characters.

\begin{corollary}[The two screening families]\label{mq:frsandwich}
Consider the fields admitting a finite normally ordered expression
over $K=\C(q,t)$ with shifts $q^at^{-b}$, $a,b\in\Z$, on the
full spectral lattice. On the sectors of
Definition~\ref{qsc:fieldclass}, the $Q^+$ and $Q^-$ equations
define the same subspace, namely the doubly screened fields
in this class.

On either formal branch, every field in $\mathscr F_R$ screened
for the regular family also intertwines the opposite family,
with the latter equations read at each fixed energy.

For the assertion about the closed algebra over $R$, we return
to fields admitting a finite normally ordered expression over
$K$. We require their shifts to lie on the chosen component and
the fields to be regular at the corresponding divisor.
We denote by $\mathcal F_{\mathrm{reg}}^{\mathrm{rat}}$
those screened for the regular family and by
$\mathcal F_{\mathrm{both}}^{\mathrm{rat}}$ those screened for both
families. Both classes allow logarithmic weight derivatives. Then
\[
 \mathcal F_{\mathrm{reg}}^{\mathrm{rat}}
   =\mathcal F_{\mathrm{both}}^{\mathrm{rat}},
\]
and their modes generate the closed algebra
\[
 \begin{aligned}
 \mathcal B
 &=\overline{\operatorname{Alg}_R
    \{F[n]:F\in\mathcal F_{\mathrm{both}}^{\mathrm{rat}},\ n\in\mathbb Z\}}\\
 &=\overline{\operatorname{Alg}_R
    \{F[n]:F\in\mathcal F_{\mathrm{reg}}^{\mathrm{rat}},\ n\in\mathbb Z\}}.
 \end{aligned}
\]
Here $\operatorname{Alg}_R$ denotes the $R$-algebra generated by the indicated modes. The closures use the $h$-adic and annihilation-weight cutoffs in
$\mathcal H_h$ specified above.
\end{corollary}
\Needspace{5\baselineskip}
\begin{proof}
Over $K$ the two kernels have the common basis of
Lemma~\ref{mq:finite-height}. We give a second argument that
extends to formal limits. For an elementary charge $Q=Q_i^\pm$
and a homogeneous polynomial vector $w$ of energy $e$ in the
zero-momentum sector, $Qw$ is a polynomial vector in the translated
sector. Indeed, in \eqref{qsc:Splus}--\eqref{qsc:Sminus} the
zero-mode factor on this input is $z^0=1$. A term of annihilation weight
$b\le e$ in the residue must have creation weight $b-1$, so
$Qw$ has energy $e-1$ if nonzero.

For $A\in\mathcal B_K$ there is a finite polynomial $P$ over $K$
in the fundamental modes agreeing with $A$ through annihilation
weight $e$. This agreement holds in the universal normal symbol,
before evaluation of the momentum characters. It therefore holds
both at $\varkappa_j=1$ on the source and at
$\varkappa_j=t^{-2\delta_{ij}}$ for $Q_i^+$ or
$\varkappa_j=q_i^{2\delta_{ij}}$ for $Q_i^-$ on the target.
Terms of annihilation weight greater than $e$ kill both vectors,
so this one polynomial agrees with $A$ on $w$ and on $Qw$.
Since every fundamental mode intertwines $Q$, we obtain
\[
 Q A_{\rm in} w=Q P_{\rm in} w
              =P_{\rm out}Qw=A_{\rm out}Qw.
\]
This also gives the rational assertion directly from
Theorem~\ref{mq:thm:generic}(3).

On a formal branch, Lemma~\ref{mq:localgen} gives $A=F[n]\in\mathcal B$.
The initial modes $U_i[m]$ intertwine both families by
Theorem~\ref{loc:fundamental-existence}(2).
By Lemma~\ref{mq:ambient} the pole order of the opposite charge
is bounded by some $L$ on the spaces of energies $e$ and $e-n$,
where a space of negative energy is zero.
For each $N\ge1$ we choose a polynomial in the initial modes over
$R$ agreeing with $A$ through weight $e$ modulo $h^{N+L}$.
We may retain only words of total Fourier degree $n$. Indeed,
a term of creation weight $a$ and annihilation weight $b$ has
degree $b-a$, so this projection preserves the agreement. Both evaluations of the
momentum characters are at units of $R$. In the first equality
above, $Q$ acts on vectors of energy $e-n$. In the last, it acts
on $w$ of energy $e$. In each case applying $Q$ lowers the $h$-adic order
by at most $L$. Thus the two outer equalities hold modulo $h^N$,
while the middle one is exact. Since $N$ is arbitrary, the
intertwining equation follows for $F[n]$.

For fields regular on either branch the equality of the two
classes now follows. Their modes lie in $\mathcal B$ by
Lemma~\ref{mq:localgen}, and the initial $U_i$ themselves belong
to the doubly screened class. This proves both equalities of
closed algebras.
\end{proof}

\begin{example}[The rank-one exchange and the momentum character]\label{mq:ex:vir-mode-exchange}
In rank one we can see both the cancellation of an apparent pole
in the normalized product and the role of the momentum in the
ordered basis argument. In this example we write $p=q/t$ and
$P=p^2$. For the current
$T(z)=Y(z)+:\!Y(P^{-1}z)^{-1}\!:$ of \cite[\S5.1.1]{FR},
the inverse contraction of
the highest monomials $Y(z)$ and $Y(w)$ is $f(w/z)$, where
\[
 f(u)=\exp\!\left(-\sum_{j>0}
 \frac{(q^j-q^{-j})(t^j-t^{-j})}{j(p^j+p^{-j})}u^j\right).
\]
For $u=w/z$ the mixed terms of $f(u)T(z)T(w)$ have relative
factors $S(u)$ and $S(u^{-1})$, where
\[
 S(u)=\frac{(1-q^2u)(1-t^{-2}u)}{(1-u)(1-Pu)},\qquad
 \kappa=\frac{(1-q^2)(1-t^{-2})}{1-P}.
\]
At $u=1$ the mixed normal products agree and their pole
coefficients cancel. At $u=P^{-1}$ and $u=P$ the corresponding
normal products are the identity, and the coefficients of
$(1-Pu)^{-1}$ and $(1-u/P)^{-1}$ are $-\kappa$ and $\kappa$,
respectively. With $\delta(u)=\sum_{r\in\mathbb Z}u^r$, the
difference of the radial expansions gives the deformed Virasoro
exchange relation \cite{FR,Shiraishi}
\[
 f(w/z)T(z)T(w)-f(z/w)T(w)T(z)
 =\kappa\bigl(\delta(w/(Pz))-\delta(Pw/z)\bigr)\mathbf1 .
\]
Writing $T(z)=\sum_m\mathsf T_mz^{-m}$ and
$f(u)=\sum_{j\ge0}f_ju^j$, we take the coefficient of
$z^{-m}w^{-n}$ to obtain
\begin{equation}\label{intro:virasoro-modes}
 \sum_{j\ge0}f_j
   \bigl(\mathsf T_{m-j}\mathsf T_{n+j}-\mathsf T_{n-j}\mathsf T_{m+j}\bigr)
       =\kappa(P^{-m}-P^m)\delta_{m,-n}.
\end{equation}
Fix a vector in the algebraic Fock module. Its energy components
are bounded in degree, so the rightmost mode in each product
annihilates it for all sufficiently large $j$. Thus only finitely
many summands act nontrivially on the vector.

\Needspace{5\baselineskip}
We now keep the momentum character independent. We write
$a=(b_1\varkappa_1)\bmod h$ for the oscillator-free factor of
$Y(z)$ after reduction and $P_0$ for the reduction of $P$.
The creation and annihilation variables are rescaled to equal the linear coefficients
of $\log Y$ at the corresponding positive and negative powers
of $z$. The initial form of $T[0]$ is $a+a^{-1}$. For $n>0$ the
linear coefficients of the initial forms of $T[-n]$ and $T[n]$
are respectively
\[
 (a-a^{-1}P_0^{-n})x_n,\qquad
 (a-a^{-1}P_0^{n})p_n .
\]
All other initial terms at those indices use lower indices.
The three nonvanishing tests in Lemma~\ref{mq:lem:initial} reduce to
these factors and $a\partial_a(a+a^{-1})=a-a^{-1}$.
Specializing $a^2=P_0^n$ kills the coefficient of $p_n$.
The generic inversion argument therefore gives no independence
statement in that specialized sector.
\end{example}

\subsection{Faithfulness of the Fock representation and recovery of normal symbols}
On either formal branch we use the $h$-adically completed Fock
module
\[
 \mathcal V_R=A[x_{i,n}:i\in I,\ n>0][[h]],
 \qquad A=k[\varkappa_i^{\pm1}:i\in I].
\]
Each coefficient of a vector in $\mathcal V_R$ is a polynomial
in the creation variables. The energies of these coefficients
may grow with the order in $h$. The variable $x_{i,n}$ acts by multiplication and
$p_{i,n}$ acts by $\sum_j c_{ij,n}\partial_{x_{j,n}}$.
On a polynomial of energy at most $E$, terms of annihilation
weight greater than $E$ act by zero. Modulo any $h^N$ we can
choose a common bound $E$ for the first $N$ coefficients of a
given vector. Hence every symbol in $\mathcal H_h$ acts on
$\mathcal V_R$ by $h$-adic continuity.

We recover the symbol from the images of the monomials $x^\gamma$,
which we call the \emph{columns} of the operator. Each coefficient
of the symbol in the annihilation variables is determined by
finitely many columns.

\begin{proposition}[Faithfulness and recovery of normal symbols]\label{mq:faithfock}
On either branch the oscillator action of $\mathcal H_h$ on
$\mathcal V_R$ is faithful and has closed image among continuous
$A[[h]]$-linear endomorphisms. The symbol topology agrees with
the topology of $h$-adic agreement on finite sets of input
monomials, with the entire output retained for each input.
The columns of input energy at most $E$, known modulo $h^{N+E}$,
determine the symbol through annihilation weight $E$ modulo $h^N$.
\end{proposition}
\begin{proof}
As shown in Lemma~\ref{mq:ambient}, $c_n/h$ is invertible
over $R$ for every $n>0$. For the column vector $p_n=(p_{i,n})_i$
we put $\widehat p_n=(c_n/h)^{-1}p_n$. The entries of $\widehat p_n$
act by $h\partial_{x_{i,n}}$. For a single oscillator,
$T=\sum_{j\ge0} f_j(x)(h\partial_x)^j$ satisfies
$T(x)-xT(1)=h f_1(x)$. Higher finite differences recover the
remaining coefficients.

In general a single index $j$ records both color and oscillator
index $n(j)$. For a multi-index $\beta$ we use the length
$|\beta|=\sum_j\beta_j$, the weighted degree
$\mathrm{wt}(\beta)=\sum_j n(j)\beta_j$ and the componentwise
conventions for $\gamma\le\beta$, $\beta!$, $x^\beta$ and
$\binom{\beta}{\gamma}$. For $T=\sum_\beta f_\beta(x)\widehat p^\beta$
the corresponding formula is
\[
 \sum_{\gamma\le\beta}(-1)^{|\beta-\gamma|}
 \binom{\beta}{\gamma}x^{\beta-\gamma}T(x^\gamma)
       = h^{|\beta|}\beta!\,f_\beta(x).
\]
The left side is the iterated commutator with multiplication by
the $x_j$, evaluated on $1$. Terms with too few annihilation
variables disappear under commutation, and any remaining derivative
kills $1$. Thus only the term indexed by $\beta$ survives. Since
the module has no $h$-torsion, the formula proves injectivity.

If $\mathrm{wt}(\beta)\le E$, then $|\beta|\le E$ and all columns
on the left have input energy at most $E$. Knowing these columns
modulo $h^{N+E}$ therefore recovers the symbol through weight $E$
modulo $h^N$, even after division by $h^{|\beta|}$. Conversely,
computing those columns modulo $h^N$ uses only the symbol through
weight $E$ at that same parameter order. This proves equality of
the two topologies. It also proves closedness among continuous
$A[[h]]$-linear maps with polynomial outputs at each order. A
convergent net of operators has Cauchy symbol coefficients by the
displayed identity, and their limit has the prescribed columns. These columns
determine the continuous operator on $\mathcal V_R$ because
$A[[h]][x_{i,n}:i\in I,\ n>0]$ is $h$-adically dense there.
In particular the ordered integral algebra acts faithfully with
closed image.
\end{proof}

\subsection{Finite interpolation on the algebraic Fock module}
We return to the algebraic Fock module $V$ of
Section~\ref{qsc:free-bosons} at generic momentum. We will show
that polynomials in the fundamental modes realize every $L$-linear
map from a finite-dimensional subspace of $V$ to $V$. Here
$L=K(\boldsymbol\varkappa)$ with the momentum characters
algebraically independent over $K=\mathbb C(q,t)$. We use the
polynomial realization
\[
 V=L[x_{i,r}:i\in I,\ r>0]=\bigoplus_{e\ge0}V_e,\qquad
 \deg x_{i,r}=r.
\]
Since this is a direct sum, a single energy bound suffices for
all vectors in any fixed finite-dimensional subspace of $V$. For each $r>0$ the matrix
$([y_i[r],y_j[-r]])_{i,j\in I}$ in \eqref{quant:yy} is nonsingular
over $L$. Consequently the modes $y_i[r]$ span the partial
derivatives in the variables $x_{j,r}$. In the topology on
$\End_L(V)$, agreement through energy $E$ means exact agreement
on every input
column of energy at most $E$. Each output has finite energy support.

The proof first passes to a formal branch. Over
$k'=k(\boldsymbol\varkappa)$ the matrices of linear terms of the
initial forms of the nonzero modes are invertible by
Lemma~\ref{mq:lem:initial}. Passing to $L_h=k'((h))$ also allows
us to divide $h\partial_{x_{i,n}}$ by $h$.

\begin{lemma}[Restrictions to finite energy subspaces over the formal field]
\label{mq:lem:finite-columns}
Here $V_e$ denotes the energy-$e$ space after extending scalars
from $L$ to $L_h$ on the chosen branch. A product with mode
indices $n_1,\ldots,n_r$ has displacement
$d=-\sum_a n_a$, the output energy minus the input energy.
For every input cutoff $E\ge0$ and $d\in\mathbb Z$, the restrictions
of finitely many products of fundamental modes of displacement $d$
span
\[
 \bigoplus_{e=0}^E\operatorname{Hom}_{L_h}(V_e,V_{e+d}),
\]
where $V_{e+d}=0$ if $e+d<0$.
\end{lemma}
\begin{proof}
The normal symbols $x^\alpha p^\beta$ with
$\mathrm{wt}(\beta)\le E$ and
$\mathrm{wt}(\alpha)=\mathrm{wt}(\beta)+d$
form a finite set. Over $k'$ the triangular initial forms in
Lemma~\ref{mq:lem:initial} give all oscillator polynomials in
each initial weight using only nonzero fundamental modes. Indeed
each matrix of the linear terms at index $n$ is invertible over
$k'$, and the terms involving smaller indices are eliminated by
induction. These coordinate changes preserve displacement.
We match the lowest weight of each indicated symbol by a
homogeneous polynomial in the initial forms, and subtract the
corresponding polynomial in the full classical modes. The lowest
remaining weight strictly increases, while the displacement stays
fixed. At each weight the displacement determines the creation
energy. The procedure stops at the cutoff $E$, so finitely many
homogeneous products span the truncated symbol space over $k'$.

Their coefficient matrix has a square minor using every row with
nonzero determinant. The corresponding quantum products have
integral normal symbols and reduce to these classical products.
The determinant is therefore a unit, so the quantum products span
the truncated symbol space over $L_h$. On the scalar extension of $V$ to $L_h$ the
variables $\widehat p_n$ of Proposition~\ref{mq:faithfock} act by
$h\partial$, with $h$ invertible in $L_h$. The operators
$x^\alpha\partial^\beta$ of the indicated weights form a basis
of
\[
 \bigoplus_{e=0}^E\operatorname{Hom}(V_e,V_{e+d}).
\]
Indeed, we order the inputs by increasing energy. For
$\mathrm{wt}(\beta)=e$ the operator vanishes below $e$, and on
$V_e$ it sends $x^\beta$ to $\beta!x^\alpha$ and kills the other
monomials. These diagonal blocks supply every matrix unit up to a
nonzero scalar. The contributions on larger inputs form a triangular
change of basis, since the displacement is always $d$.
\end{proof}

\Needspace{5\baselineskip}
\begin{proposition}[Prescribing the action on finite-dimensional subspaces]\label{quant:rationalmodes}
Over $L=K(\boldsymbol\varkappa)$ we use the Fourier modes of
the rational fundamental currents $T_i$. For every finite-dimensional subspace
$W\subset V$ and every $L$-linear map $f:W\to V$ there is a
polynomial $P$ over $L$ in these modes such that $P|_W=f$.
Consequently their $L$-algebra, and any larger $L$-algebra
of operators on $V$, is dense in $\End_L(V)$ for the topology
of agreement on finite input subspaces.
\end{proposition}
\begin{proof}
At fixed displacement and input cutoff, Lemma~\ref{mq:lem:finite-columns}
gives finitely many products whose restricted actions span the
required space over $L_h$. Their matrix in monomial input and
output bases has a nonzero maximal minor. The mode indices of
each product determine
a finite list of intermediate energy spaces. Each current admits a finite normally
ordered expression over $K$. Between fixed energy spaces only
finitely many oscillator monomials contribute to a mode, so all
matrix entries lie in $L$. Since the specialization embedding
$L\hookrightarrow k'((h))$ is injective, the minor is already
nonzero over $L$. Thus finite $L$-linear combinations of products
realize all displacement-$d$ maps on this cutoff.

An arbitrary prescribed map on the finite input space uses only
finitely many output energies, because the images of its finitely
many basis vectors belong to the algebraic direct sum. We can
therefore realize the map by adding the realizations for its
finitely many displacements. Every finite-dimensional $W$ lies in
some $\bigoplus_{e=0}^E V_e$, and $f$ extends to this finite sum.
This proves the assertion.
\end{proof}

The proposition describes the closure of the represented mode algebra
after adjoining generic momenta. It uses a finite input cutoff and
algebraic direct-sum outputs. Over the universal
Laurent polynomial ring in the momentum variables, the determinant
inverses used in the argument need not be scalars of the screened
algebra. The integral Fock action also retains the powers of $h$
in its finite differences. Even for a single oscillator, plain
differentiation fails that integral test. If the output space is
completed by energy, a prescribed vacuum column can have infinitely
many nonzero energy components, beyond what finitely many products
can realize on that column. Integral normal symbols and prescribed
current products at fixed spectral arguments therefore require
their own comparisons.

\subsection{Formal expansions retaining prescribed fields}
\label{marked:sec:formal}

The polynomial in Proposition~\ref{quant:rationalmodes} can depend
on the input subspace and can have coefficients in
$K(\boldsymbol\varkappa)$. For a Laurent coefficient of a current
product we seek a single expansion as a field, with prescribed
representatives at fixed arguments. In this subsection we construct
such an expansion on each formal branch after clearing any pole
in the branch parameter.

\subsubsection{Choosing the differential monomial representatives}

In this subsubsection we choose representatives for a basis of the
classical screening kernel. We begin with differential monomials.
To retain certain prescribed fields we will allow a triangular
change of this basis.

On the chosen branch we work with the fields in $\mathscr F_R$
screened for the regular family. By Theorem~\ref{loc:finite-input}(4)--(5)
their reductions belong to the polynomial algebra
\[
 k\bigl[D^r\chi_i(\alpha z)\mid
          i\in I,\ \alpha\in L_i,\ r\in\mathbb Z_{\ge0}\bigr],
 \qquad D=z\partial_z,
\]
where $L_i$ is the set of allowed shifts on the chosen component.
Conversely, the shifted $\bar U_i$ and their derivatives generate
this algebra by Theorem~\ref{loc:fundamental-existence}(2).
Thus each differential monomial $m$ in the $\chi_i$ can be
expressed as a differential polynomial in shifts of the
$\bar U_i$. Applying \eqref{mq:integral-lift} to each term
gives a screened lift $S_m$ by Lemma~\ref{mq:product}. We
expand first in $h$ and then take the constant Laurent coefficient
in $u$, so the construction also applies when the prescribed
arguments lie on a pole of the normalized product.

For an undifferentiated monomial
$m=\prod_{i,\alpha}\chi_i(\alpha z)^{P_{i,\alpha}}$ we write
$P=(P_{i,\alpha})$ for its finitely supported exponent array,
indexed by the corresponding spectral labels. We may replace $S_m$
by a prescribed regular screened field $W_P$ under two conditions.
After projection to the spectral lattice of the branch its highest
term must have exponent array $P$, coefficient one and no derivatives.
Every other normally ordered monomial must have strictly lower
finite weight.

For example, the integral right inverse $\sigma_{\boldsymbol b}$
of the discrete projection $\pi$ in Theorem~\ref{atlas:thm:main}
gives a possible representative $\sigma_{\boldsymbol b}(L_v(P))$.
On the $q=1$ branch we may also use $\iota_\pi(L_v(P))$ when
Theorem~\ref{ex:ordinary} applies. In each case the representative
must satisfy the two conditions above.
We keep each field at its assigned
spectral arguments. When a change of chart relates several
prescriptions, we use the one for the chart under consideration. A sum of these representatives is
$h$-adically finite if only finitely many coefficients survive
modulo each power of $h$.

We measure the height of a differential monomial by the sum of
$2\langle\omega_i,\rho^\vee\rangle$ over its factors
$D^r\chi_i(\alpha z)$, counted with multiplicity.

\Needspace{6\baselineskip}
\begin{lemma}[A basis adapted to the prescribed fields]\label{marked:lem:topological-basis}
After all the chosen replacements we write $r_m=\overline{S_m}$.
Then $r_m-m$ is a linear combination of differential monomials
of strictly smaller height, and the $r_m$ form a $k$-basis of the
classical polynomial algebra above. Every screened field in
$\mathscr F_R$ has a unique $h$-adically finite expansion
in the $S_m$.
\end{lemma}

\begin{proof}
This height is twice the pairing of the highest finite weight
with $\rho^\vee$ and decreases strictly under any root lowering. The part of greatest height of a polynomial
in the classical current jets is detected by substituting
the corresponding derivatives of the highest Miura monomials.
The substitution is injective at that height. After
inverting the highest Miura monomials their logarithmic jets
and their Euler derivatives are related by a triangular
polynomial change with invertible diagonal. Thus
\(\overline{W_P}\) has the prescribed undifferentiated
monomial at its greatest height, and any other differential
monomial in its reduction has strictly smaller height.
Replacing the selected basis members is a unitriangular
change for a nonnegative integral filtration. For each
polynomial its inverse is finite, by descending in height.

The reduction of an integral screened field $U$ has a finite
expansion in the basis $r_m$. Subtracting the same combination of chosen
representatives gives a field divisible by \(h\) in the specified
field space. The quotient is screened because the target of the
screening equation is torsion free by Lemma~\ref{mq:ambient}.
Repeating the subtraction and division by \(h\) gives a finite classical
polynomial at each order. The resulting series converges in the separated
\(h\)-adic completion of the field space. Conversely, an \(h\)-adically finite series in these
representatives converges there and is screened. In a nontrivial
relation the first nonzero \(h\)-order would contradict the
independence of the reductions.
\end{proof}

\subsubsection{The Laurent coefficients in these representatives}

In this subsubsection we express a Laurent coefficient in the chosen
basis. Successive reduction and division by the branch parameter
give a unique formal expansion and allow us to compare different
choices of representatives.

We consider a rational Laurent coefficient $C$ reconstructed by
\eqref{marked:eq:formula} in the prescribed chart and screened
for the regular family. The input symbols and scalar denominators
bound its pole order in $h$, so $U_0=h^a C$ belongs to
$\mathscr F_R$ for some $a\ge0$.

The $k$-linear lift $\ell$ of reduction modulo $h$ is defined on
the basis of Lemma~\ref{marked:lem:topological-basis} by
$\ell(r_m)=S_m$. In particular, $\overline{\ell(u)}=u$ even
when a prescribed representative has introduced terms of lower
height. At step $n$ we expand $u_n=\overline{U_n}$ in the basis
$r_m$ and obtain
\begin{equation}\label{marked:eq:iteration}
 U_{n+1}=h^{-1}\bigl(U_n-\ell(u_n)\bigr),
   \qquad C=h^{-a}\sum_{n\ge0}h^n\ell(u_n).
\end{equation}
The numerator has zero reduction, and division by $h$ preserves
the screening equations by Lemma~\ref{mq:ambient}.
Thus the expansion retains the prescribed arguments and determines
all derivative corrections coefficient by coefficient.
Expanding the same field in two choices of representatives gives
the change of basis. These changes compose by uniqueness.

For a proposed finite rational formula we can compare its field
with $C$ before formal specialization.
Theorem~\ref{marked:thm:probes} and Proposition~\ref{marked:prop:interp}
give a finite test using the union of the two supports and common
bounds on the derivatives in the two expressions.

\subsection{Minimal generating families and optimal word lengths}
\label{gen:sec:fundamental-generation}

In this subsection we determine the fewest prescribed fundamental
currents whose modes generate the generic screened mode algebra. We
first recover the modes of a Laurent coefficient from products
of input modes under usual operator composition, with a bound on the number of factors.
We then determine minimal sets and sharp word degrees in each simple
type, for both the completed mode algebra and the generic discrete algebras on the two branches. Finally, we prove finite interpolation for the selected modes
on the algebraic Fock module at generic momentum.

In type $A_{N-1}$ the discussion following (6.2) in
\cite[\S6.1]{FFell} expresses $T_i$ in degree $i$ in the modes
of $T_1$. Can even one mode $T_i[n]$ be recovered as a limit
of linear combinations of shorter products?

\textbf{Word length in the fundamental modes.}
On the $t=1$ branch we measure word length in the modes of the
rational fields $T_i=U_i$ of
Theorem~\ref{loc:fundamental-existence}(1)--(2). Each field admits a finite normally ordered
expression with root derivatives, intertwines both screening
families and reduces at $t=1$ to its fundamental character. Their normalized
products satisfy Proposition~\ref{p:wick}. By
Theorem~\ref{mq:thm:generic}, their modes generate $\mathcal B_K$
under usual operator composition and closure. Throughout,
$K=\C(q,t)$, the momentum characters remain independent, and closure refers to
the annihilation-weight topology of $\mathcal H_K$.

For $S\subseteq I$ and $d\in\Z_{\ge0}$, the closed space of words of degree at most $d$ is
\begin{equation}\label{gen:eq:word-filtration}
 \mathcal B_{S,\le d}=
 \overline{\operatorname{span}_K
 \left\{T_{i_1}[n_1]\cdots T_{i_r}[n_r]:
       0\le r\le d,\ i_a\in S,\ n_a\in\Z\right\}}.
\end{equation}
The product in this formula is usual operator composition, and
the empty word is $1$. Thus the degree counts occurrences of modes
of the selected currents. All Fourier modes of a selected current
are available. We write $\pi_M$ for truncation through annihilation
weight $M$ in $\mathcal H_K$.

\begin{lemma}[Multiplication of closed word-degree spaces]
\label{gen:lem:degree-product}
For all $d,e\ge0$,
\begin{equation}\label{gen:eq:degree-product}
       \mathcal B_{S,\le d}\mathcal B_{S,\le e}
                 \subseteq\mathcal B_{S,\le d+e}.
\end{equation}
\end{lemma}
\begin{proof}
By Lemma~\ref{mq:lem:rational-map}, multiplication in
$\mathcal H_K$ is jointly continuous. The product of two finite
linear combinations of words of lengths at most $d$ and $e$,
respectively, is a linear combination of words of length at
most $d+e$. Passing to the two closures proves
\eqref{gen:eq:degree-product}.
\end{proof}

\Needspace{6\baselineskip}
\begin{lemma}[Laurent coefficients from products of modes]
\label{gen:lem:mode-extraction}
For finite normally ordered expressions $F,G$ with root derivatives
as in Proposition~\ref{p:wick}, we can recover each mode of a Laurent
coefficient of the normalized product by composing pairs of input
modes whose indices sum to the desired mode index.
More precisely, for the inverse contraction $f(u)\in K[[u]]$
of the reference monomials we write
\[
 \mathcal N(z,uz)=f(u)F(z)G(uz)
\]
in radial order. For $B\in K^\times$ and $r\in\Z$, the Laurent
coefficient of the rational normal symbol in the local coordinate
$\xi=1-u/B$ is
\[
 C_r(z)=[\xi^r]\mathcal N(z,B(1-\xi)z).
\]
Every mode $C_r[n]$ belongs to the closed $K$-linear span of the
usual operator compositions $F[a]G[b]$ with $a+b=n$. If all modes of
$F$ lie in $\mathcal B_{S,\le d}$ and all modes of $G$ lie in
$\mathcal B_{S,\le e}$, then every $C_r[n]$ lies in
$\mathcal B_{S,\le d+e}$.
\end{lemma}
\begin{proof}
The relative Wick factors have a common polynomial denominator
$D(u)\in K[u]$ with $D(0)=1$. Indeed the finite expression in
Proposition~\ref{p:wick} has finitely many binomial spectral
divisors and a uniform finite bound on their orders, also after
the finitely many root derivatives. The denominator clears the
relative contractions. The reference-monomial contraction itself need not
be rational. We use its inverse only through the radial series, writing
\[
                    D(u)f(u)=\sum_{\ell\ge0}b_\ell u^\ell,
                    \qquad b_\ell\in K.
\]
For fixed total Fourier degree $n$ and $s\in\Z$, radial
coefficient extraction gives
\begin{equation}\label{gen:eq:radial-mode-coefficient}
 \begin{split}
 P_{n,s}&=[z^{-n}u^s]D(u)\mathcal N(z,uz)\\
        &=\sum_{\ell\ge0}b_\ell F[n+s-\ell]G[\ell-s].
 \end{split}
\end{equation}
The suffix-product estimate in Lemma~\ref{mq:lem:suffix}
makes every term with $\ell-s>M$ vanish after $\pi_M$. Thus the
sum in~\eqref{gen:eq:radial-mode-coefficient} converges in
$\mathcal H_K$, and through weight $M$ it is the finite sum
over $0\le\ell\le M+s$.

At fixed $n,M$, a normal monomial of annihilation weight
$w\le M$ has creation weight $w-n$. Hence only finitely many
oscillator monomials remain. The finite normal expression also
has finite momentum support. After multiplication by $D(u)$,
each of these coefficients is a Laurent polynomial in $u$ by
Proposition~\ref{p:wick}. Therefore
\begin{equation}\label{gen:eq:finite-relative-numerator}
 \pi_M[z^{-n}]D(u)\mathcal N(z,uz)
       =\sum_{s\in J_{n,M}}\pi_M(P_{n,s})u^s
\end{equation}
for a finite set $J_{n,M}\subset\Z$.

After truncation we can therefore substitute $u=B(1-\xi)$ in
each monomial of this numerator and divide by $D(B(1-\xi))$
before taking the Laurent coefficient. The scalar multiplying
the term of exponent $s$ is
\[
 \lambda_s^{(r)}=[\xi^r]
              \frac{B^s(1-\xi)^s}{D(B(1-\xi))}\in K.
\]
Only a finite Taylor calculation is needed. If
$D(B(1-\xi))=\xi^m\widetilde D(\xi)$ with $\widetilde D(0)\ne0$,
the scalar is the Taylor coefficient of degree $m+r$ in
$B^s(1-\xi)^s/\widetilde D(\xi)$, or zero when $m+r<0$.
Applying the linear functional $u^s\mapsto\lambda_s^{(r)}$ to the finite
Laurent polynomial
\eqref{gen:eq:finite-relative-numerator} gives
\begin{equation}\label{gen:eq:finite-mode-approximation}
 \pi_MC_r[n]=\pi_M
 \sum_{s\in J_{n,M}}\lambda_s^{(r)}
       \sum_{0\le\ell\le M+s}b_\ell F[n+s-\ell]G[\ell-s],
\end{equation}
where an inner sum with negative upper bound is empty. The
right side is a finite linear combination of length-two products
of modes. These combinations agree with $C_r[n]$ through every
prescribed cutoff, so they converge to it. This proves the first
assertion without evaluating the formal series $f$ at $B$.

Under the degree hypotheses, each operator product in
\eqref{gen:eq:finite-mode-approximation} belongs to
$\mathcal B_{S,\le d+e}$ by Lemma~\ref{gen:lem:degree-product}.
Finite sums and limits remain in that closed space, proving the
second assertion.
\end{proof}

\Needspace{5\baselineskip}
\begin{corollary}[The mode degree of a fundamental residue]
\label{gen:cor:mode-channel}
For the prescribed pair $T_i,T_j$ and an integer $a>0$ we write
$H=e_i+X^ae_j$. For some $k\in I$ and $c\in\mathbb Z$ we assume
the two conditions of Theorem~\ref{qsc:isolated}.
Either $\mathcal D(H)=\{H,X^ce_k\}$ or these are exactly the
dominant arrays on the projected support of the exact pair as
defined after \eqref{qsc:test}. In either case $Y_k(q^cz)$
must occur in $\chi_i(z)\chi_j(q^az)$ with positive coefficient.

If every mode of $T_i$
lies in $\mathcal B_{S,\le d}$ and every mode of $T_j$ lies in
$\mathcal B_{S,\le e}$, then every mode of $T_k$ lies in
$\mathcal B_{S,\le d+e}$.
\end{corollary}
\begin{proof}
Theorem~\ref{qsc:isolated} gives nonzero $B,E,\kappa_{ij;k}\in K$
such that
\[
 [\xi^{-1}]\mathcal N_{ij}(z,B(1-\xi)z)
               =\kappa_{ij;k}T_k(Ez).
\]
By Lemma~\ref{gen:lem:mode-extraction} with $r=-1$, the $n$th
mode of this coefficient lies in $\mathcal B_{S,\le d+e}$. It
equals $\kappa_{ij;k}E^{-n}T_k[n]$. Since the scalar
$\kappa_{ij;k}E^{-n}$ is invertible in $K$, the same bound holds
for $T_k[n]$ with the momentum characters still independent.
\end{proof}

In a sequence of fundamental residue extractions, the word-degree
bound at each step is the sum of the two input bounds. If the sequence
recovers every fundamental family from $S$, then the modes
$\{T_i[n]:i\in S,\ n\in\Z\}$ generate $\mathcal B_K$ as a closed algebra,
by Theorem~\ref{mq:thm:generic} with $U_i=T_i$. This argument uses
$K$ to invert residue scalars, which may vanish on a classical
parameter divisor.

\textbf{The generic discrete algebra and the node labels.}
We now ask the same question for the discrete fundamental elements
on each branch. Here we count factors in finite products under
$\star$ over the scalar extension
\[
 \mathcal K_{\mathrm{gen}}
   =\mathcal K_v\otimes_{\mathbb Z[v^{\pm1/2}]}\mathbb C(v^{1/2}).
\]
For \(S\subseteq I\), the space \(\mathcal K_{S,\le d}\) is the
\(\mathbb C(v^{1/2})\)-linear span of products of at most \(d\)
fundamental elements \(F_v([e_{i,r}])\), with \(i\in S\) and
all allowed translates \(r\) on the chosen spectral component.
We take the algebraic span, without completion.

For \(A_n,B_n,C_n,D_n\), the chain labels are the usual increasing
ones. Node \(n\) is short in \(B_n\), long in \(C_n\), and
\(n-1,n\) are the two spinor nodes in \(D_n\).
For \(E_n\) we use the Bourbaki chain
\(1,3,4,5,\ldots,n\), with node \(2\) attached to \(4\).
For \(F_4\) the chain is \(1,2,3,4\), with \(1,2\) long.
In the short-first numbering of the endpoint calculations in
Section~\ref{ex:exceptional-edge} and Appendices~\ref{fund:interior-four}
and~\ref{st:short-four}, these nodes are numbered \(4,3,2,1\),
respectively. Thus the generating short endpoint \(4\) here is
node \(1\) in those calculations.
In \(G_2\) the long node is \(1\) and the short node is \(2\).
These labels refer to the current Cartan matrix on both branches.

\Needspace{35\baselineskip}
\begin{theorem}[Minimal fundamental families and sharp word degrees]
\label{gen:fundamental-generation}
Among the prescribed fundamental families, the minimum number
needed for generation is one in every finite simple type except
$D_{2m}$, where it is two. This minimum holds for the mode algebra
and for the generic discrete algebra on either branch.
The table gives a set $S$ of minimum cardinality in each type.
For this choice of $S$ the same integers $d_S(j)$ give the least
word degrees in both settings.
\begin{enumerate}
\item \textup{\textbf{Modes.}}
Over $K=\mathbb C(q,t)$, with independent momentum characters,
the modes of $T_i$, $i\in S$, topologically generate $\mathcal B_K$
under operator composition in the annihilation-weight topology.
For every $j\in I$ and $n\in\mathbb Z$,
\[
 T_j[n]\in\mathcal B_{S,\le d_S(j)}
          \setminus\mathcal B_{S,\le d_S(j)-1}.
\]
\item \textup{\textbf{Discrete elements.}}
On either branch the allowed translates of $F_v([e_{i,r}])$,
$i\in S$, generate $\mathcal K_{\mathrm{gen}}$ under $\star$.
For every $j\in I$ and every allowed translate $r$,
\[
 F_v([e_{j,r}])\in\mathcal K_{S,\le d_S(j)}
          \setminus\mathcal K_{S,\le d_S(j)-1}.
\]
\end{enumerate}

\Needspace{17\baselineskip}
The ranges are $n\ge1$ for $A_n$, $n\ge2$ for $B_n,C_n$ and
$n\ge4$ for $D_n$. Each tuple gives the degrees in increasing
node order.

\begin{center}
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}p{0.16\linewidth}p{0.20\linewidth}p{0.57\linewidth}@{}}
\toprule
Type&Nodes \(S\)&Least degrees \(d_S(j)\)\\
\midrule
\(A_n,C_n\)&\(\{1\}\)&\(d_S(j)=j\).\\
\(B_n\)&\(\{n\}\)&\(d_S(j)=2\) for \(j<n\), and \(d_S(n)=1\).\\
\(D_n,\ n\) even&\(\{n-1,n\}\)&\(d_S(j)=2\) for \(j\le n-2\), and \(1\) for the two spinors.\\
\(D_n,\ n\) odd&\(\{n\}\)&For \(j\le n-2\), \(d_S(j)=2\) if \(j\) is odd and \(4\) if \(j\) is even.\newline
\(d_S(n-1)=3,\ d_S(n)=1\).\\
\(E_6\)&\(\{1\}\)&\((1,3,2,3,4,2)\).\\
\(E_7\)&\(\{7\}\)&\((2,3,4,4,3,2,1)\).\\
\(E_8\)&\(\{8\}\)&\((2,3,4,5,4,3,2,1)\).\\
\(F_4\)&\(\{4\}\)&\((2,3,2,1)\).\\
\(G_2\)&\(\{2\}\)&\((2,1)\).\\
\bottomrule
\end{tabular}
\end{center}
\end{theorem}
\begin{proof}
The products in Proposition~\ref{gen:classical-upper} and
Lemma~\ref{gen:exceptional-channels} of Appendix~\ref{app:minimal-generation}
start from the indicated families and reach every fundamental
node. For each of these products on the $t=1$ branch, the set
$\mathcal D(H)$ consists of the two indicated arrays and the
lower monomial has positive coefficient in the character product,
as required in \eqref{qsc:test}. By
Corollary~\ref{gen:cor:mode-channel}, the sum of the two input
degree bounds is an upper bound for every mode of the recovered
fundamental current. Iterating along the sequences in that
appendix gives the upper bounds displayed in the table.
The choice \(U_i=T_i\) and
Theorem~\ref{mq:thm:generic} then identify the resulting
closed algebra with \(\mathcal B_K\).

For \(\mathcal K_{\mathrm{gen}}\) the same finite calculations
apply with the root matrix of the chosen branch. Lemma~\ref{gen:based-recovery}
expresses each required fundamental element as a linear combination
of two products under \(\star\) with coefficients in \(\mathbb C(v^{1/2})\).
The word basis of Proposition~\ref{atlas:prop:source-bases}
therefore proves generation of \(\mathcal K_{\mathrm{gen}}\).

For the lower bounds we track the momentum weights of each
word. A word containing \(a_i\) factors of color \(i\in S\)
has support in \(\sum_{i\in S}a_i\omega_i-Q_+\), where
\(Q_+=\sum_i\mathbb Z_{\ge0}\alpha_i\). Contractions preserve
these weights. For a fixed degree bound \(d\), there are only
finitely many possible multiplicity vectors \((a_i)\). The union
of their allowed supports still bounds the momentum support
after taking closure in \(\mathcal H_K\). Indeed, at each
annihilation weight the coefficient space is discrete and the
momentum monomials are independent.

Every mode of \(T_j\) contains a nonzero term of momentum weight
\(\omega_j\). For the zero mode this is the constant oscillator
term of \(Y_j\), and for a nonzero mode it is a linear creation
or annihilation term of \(Y_j\). The highest monomial has
coefficient one, and all other monomials have smaller finite
weight, so this term cannot cancel. The same highest-weight
test applies to each fundamental element of the discrete algebra. Consequently
at least one multiplicity vector must satisfy
\begin{equation}\label{gen:degree-obstruction}
 \sum_{i\in S}a_i\omega_i-\omega_j\in Q_+,\qquad
 a_i\in\mathbb Z_{\ge0},\qquad \sum_{i\in S}a_i\le d.
\end{equation}
Proposition~\ref{gen:classical-lower} and
Lemma~\ref{gen:exceptional-degrees} show that this condition
first becomes possible at the displayed value $d_S(j)$.
This proves every degree lower bound.

When \(n\) is even, the quotient of the weight lattice by the
root lattice in type \(D_n\) is \((\mathbb Z/2)^2\). The weights in words from any single fundamental
family have classes in the cyclic subgroup generated by that
family's class. They cannot contain all fundamental classes.
The same closed momentum-support test excludes generation
after taking the mode closure. Thus two families are necessary
in this type, and the two spinors suffice. In every other type one
fundamental family suffices in both algebras, and a scalar algebra cannot
contain a fundamental highest term. This proves minimality.
\end{proof}

\begin{example}[The adjoint current in type $E_8$]
\label{gen:adjoint-example}
The modes of the adjoint current $T_8$ generate the entire generic
screened mode algebra in type $E_8$. Every mode of $T_4$ at the
branching node requires five factors from the adjoint family.
Indeed, the coefficients of $\alpha_4$ in $\omega_8$ and $\omega_4$
are $6$ and $30$, respectively, so \eqref{gen:degree-obstruction}
requires at least five factors. The pairs $(8,8)$, $(7,8)$,
$(6,8)$ and $(5,8)$ successively produce nodes $7,6,5,4$
by Lemma~\ref{gen:exceptional-channels}, attaining this bound.
\end{example}

\begin{corollary}[Irreducibility and finite interpolation for the selected modes]
\label{gen:fock-density}
Let $V$ be the algebraic Fock module at generic momentum over
$L=K(\boldsymbol\varkappa)$, as in Proposition~\ref{quant:rationalmodes}.
For the set \(S\) in Theorem~\ref{gen:fundamental-generation},
the Fourier modes of \(T_i\), \(i\in S\), act irreducibly on
\(V\), and their commutant in \(\End_L(V)\) consists of scalars.
More precisely, their \(L\)-algebra realizes any prescribed
linear map from a finite-dimensional input subspace to \(V\).
\end{corollary}
\begin{proof}
We first prove the finite interpolation assertion directly over
$L$. Irreducibility and the scalar commutant will follow from it.
Terms of annihilation weight greater than \(M\) act by zero
on inputs of energy at most \(M\). Thus agreement in all terms
of annihilation weight at most \(M\) gives exact agreement on
those inputs. Theorem~\ref{gen:fundamental-generation} and
Lemma~\ref{gen:lem:degree-product} replace each finite product
of fundamental modes by a polynomial in the selected modes
with the same columns through any prescribed cutoff.
Proposition~\ref{quant:rationalmodes} supplies arbitrary columns
through each finite input cutoff over \(L\). A basis of a
finite-dimensional input subspace involves only finitely many
energies, and a prescribed linear map on that subspace extends
to the corresponding finite energy range. This proves the
interpolation property.

It follows that any nonzero vector can be sent to any chosen
vector, so the selected modes act irreducibly on \(V\). For an operator \(A\)
commuting with the selected modes, if \(v\) and \(Av\) were
linearly independent, interpolation would give a polynomial
\(P\) in those modes with \(Pv=0\) and \(PAv\ne0\). This
contradicts \(PAv=APv\). Hence \(Av\) is proportional to \(v\) for every
nonzero $v$. Linearity makes the proportionality scalar independent
of $v$. Thus the action has the interpolation property of the
density theorem~\cite{Jacobson}.
\end{proof}

\subsection{The quantum vertex algebra of screened fields}
\label{qva:finite}

So far we have composed Fourier modes to recover operators on
the Fock module. Retaining the spectral arguments allows us to
take local coefficients of products of the fields themselves.
In type $A_2$, for example, a polar coefficient of the
normalized product of two copies of $T_1$ gives a scalar
multiple of $T_2$ at a shifted argument
(Remark~\ref{qva:rank-two-coefficient}). Do local coefficients
and shifts in $q^\Z t^\Z$ suffice to generate every doubly
screened field admitting a finite normally ordered expression
with shifts in this lattice?

To iterate the construction we need a product defined on
the fields obtained at each step. We retain the full scalar
contraction and shift the first field so that the expansion
is at $x=0$ in a logarithmic coordinate. This requires
meromorphic scalars. Normalized products will still provide
a basis defined over $\C(q,t)$.

\subsubsection{The state space and local products}
As in Lemma~\ref{mq:finite-height} we use the full lattice
$\Gamma=q^\Z t^\Z$. For $\alpha=(i,a)\in I\times\Gamma$ we write
$X_\alpha=Y_i(az)$ and $D=z\partial_z$.
The ambient space of normal symbols over $K=\C(q,t)$ is
\[
 \mathcal H^{\rm fin}_K
  =K[X_\alpha^{\pm1},J_{\alpha,j}\mid
      \alpha\in I\times\Gamma,\ j\ge1],\qquad J_{\alpha,j}=D^j\log X_\alpha.
\]
The superscript $\mathrm{fin}$ refers to the normally ordered
expression. Each element is a Laurent polynomial in finitely many
$X_\alpha$ with coefficients polynomial in finitely many
$J_{\alpha,j}$. The corresponding field can have infinitely
many nonzero Fourier modes.
Products in this ring are normally ordered. In particular
$DX_\alpha=X_\alpha J_{\alpha,1}$ and $DJ_{\alpha,j}=J_{\alpha,j+1}$.
The subspace $\mathcal W^{\rm fin}_K$ consists of the fields
satisfying both screening families on the sectors of
Definition~\ref{qsc:fieldclass}. By Lemma~\ref{mq:finite-height},
either family defines the same subspace. The part of greatest
height of any nonzero element is a polynomial in the ordinary
jets $D^jX_\alpha$, $j\ge0$.

In this subsection $h$ is the Coxeter number and $h^\vee$ is
the dual Coxeter number. We set
\[
 H=(\max_i d_i)h^\vee,\qquad P=q^Ht^{-h}.
\]
Fix one of the domains $|P|<1$ and $|P|>1$ in $(\C^\times)^2$.
Each is connected, since the logarithms of the moduli range over
an open half-plane and the phases over a torus. Let $\mathbb M$
be the field of meromorphic functions on the chosen domain. We
denote the two spaces after scalar extension by $\mathcal H^{\rm fin}$
and $\mathcal W^{\rm fin}$. The screening kernel commutes with
this extension. Indeed, on any finite list of normal monomials
the matrix entries of the screening equations span a finite
row space over $K$. A basis of these rows cuts out the kernel
over both fields. The same argument applies to a list restricted
by height, so the basis of Lemma~\ref{mq:finite-height} respects
the same height bounds over $\mathbb M$. All arguments also
apply on the finite cover obtained by adjoining the square root
of a torus parameter.

We write the ratio of the first argument to the second as $e^x$. In the local
expansion at $x=0$ we retain the regular terms as well as the
singular ones. The resulting operation must account both for
iteration of products and for reversal of their order. We recall
the corresponding axioms, following
\cite[Definition~3.1 and Proposition~3.2]{LiQVA}.

\begin{definition}[Quantum vertex algebras and nondegeneracy]
\label{qva:def}
All tensor products are over $\mathbb M$. We write $V((x))$
for formal Laurent series with coefficients in $V$ and only
finitely many negative powers of $x$. On a vector space $V$
with vacuum $\mathbf1$, a vertex product is a linear map
\[
 \mathcal Y(x)\colon V\otimes V\longrightarrow V((x)),\qquad
 a\otimes b\longmapsto\mathcal Y(a,x)b.
\]
We call $[x^j]\mathcal Y(a,x)b$, $j\in\Z$, its vertex coefficients.
The vacuum and creation identities are
\[
 \mathcal Y(\mathbf1,x)a=a,\qquad
 \mathcal Y(a,x)\mathbf1\in a+xV[[x]].
\]
A \emph{weak quantum vertex algebra} satisfies these identities
and the following two conditions. In a sum or difference of formal
variables we expand in nonnegative powers of the second variable.
\begin{enumerate}
\item \emph{Weak associativity.} For every $a,b,c\in V$ there is
an integer $l\ge0$ such that
\[
 (u+y)^l\mathcal Y(a,u+y)\mathcal Y(b,y)c
 =(u+y)^l\mathcal Y(\mathcal Y(a,u)b,y)c .
\]
\item \emph{$\mathcal S$-locality.} We allow a finite sum
of products in the opposite order. More precisely, for each
pair $a,b\in V$ there must be a sum
$\sum_i b_i\otimes a_i\otimes f_i(x)\in V^{\otimes2}\otimes\mathbb M((x))$
and an integer $k\ge0$ such that
\[
 (x-y)^k\mathcal Y(a,x)\mathcal Y(b,y)
  =(x-y)^k\sum_i f_i(y-x)\mathcal Y(b_i,y)\mathcal Y(a_i,x).
\]
The same $k$ works on every third state.
\end{enumerate}
Translation is given by $Da=[x^1]\mathcal Y(a,x)\mathbf1$. It
satisfies
$[D,\mathcal Y(a,x)]=\mathcal Y(Da,x)=\partial_x\mathcal Y(a,x)$.

A \emph{quantum vertex algebra} has, in addition, a braiding
$\mathcal S(x)\colon V^{\otimes2}\to V^{\otimes2}\otimes\mathbb M((x))$.
The sum in (2) can be taken to be $\mathcal S(x)(b\otimes a)$.
Superscripts indicate the ordered tensor positions on which
$\mathcal S$ acts. Unitarity and the Yang--Baxter equation read
\[
 \begin{aligned}
 \mathcal S(x)\mathcal S^{21}(-x)&=\id,\\
 \mathcal S^{12}(x)\mathcal S^{13}(x+y)\mathcal S^{23}(y)
 &=\mathcal S^{23}(y)\mathcal S^{13}(x+y)\mathcal S^{12}(x).
 \end{aligned}
\]
The braiding fixes $\mathbf1\otimes a$ and satisfies
$[D\otimes1,\mathcal S(x)]=-\partial_x\mathcal S(x)$. Its
compatibility with the vertex product is expressed by
\[
 \begin{aligned}
 \mathcal Y(a,x)b
  &=e^{xD}\mathcal Y(-x)\mathcal S(-x)(b\otimes a),\\
 \mathcal S(w)(\mathcal Y(u)\otimes1)
  &=(\mathcal Y(u)\otimes1)\mathcal S^{23}(w)\mathcal S^{13}(w+u).
 \end{aligned}
\]
The first identity expresses $\mathcal S$-locality for the
specified sum in the equivalent form of skew-symmetry
\cite[(3.5), Definition~3.8]{LiQVA}.

Finally, for $s\ge1$ we put $F_s=\mathbb M((x_1))\cdots((x_s))$,
taking Laurent series in $x_s$ last. Following \cite{EKQVA}
and \cite[Definition~3.9]{LiQVA}, we call the algebra
\emph{nondegenerate} if for every $s$ the map
\[
 \begin{aligned}
 Z_s\colon V^{\otimes s}\otimes F_s&\longrightarrow
                  V((x_1))\cdots((x_s)),\\
 a_1\otimes\cdots\otimes a_s\otimes f
    &\longmapsto f\mathcal Y(a_1,x_1)\cdots\mathcal Y(a_s,x_s)\mathbf1
 \end{aligned}
\]
is injective.
\end{definition}

In our realization a state is itself a field in $z$.
Translation in $x$ therefore acts on states by dilation of $z$,
with infinitesimal generator $D=z\partial_z$.
\begin{theorem}[The quantum vertex algebra of screened fields]
\label{qva:thm}
For every finite simple type, $\mathcal W^{\rm fin}$ is a
nondegenerate quantum vertex algebra in the sense of
Definition~\ref{qva:def}. Its vacuum is $1$, its translation is
$D$, and its vertex product $\mathcal Y(A,x)B$ is the
Laurent expansion at $x=0$ of the full product $A(e^xz)B(z)$
continued from radial order. The braiding is unique.

The shifts $\tau_c X_{i,a}=X_{i,ca}$, extended to jets by
commuting with $D$, act by automorphisms for all $c\in\Gamma$.
The smallest $\mathbb M$-subspace containing $1$ and the $T_i$
and closed under these shifts and all vertex coefficients is
$\mathcal W^{\rm fin}$.
\end{theorem}

\subsubsection{The full contraction}
The local product in the theorem retains the highest contraction
removed in Proposition~\ref{p:wick}. With $H(q,t)$ denoting
the matrix in \eqref{quant:frkernel}, we write
\[
 \Phi=(t-t^{-1})H(q,t),\qquad
 G_{ij}(u)=\exp\left(\sum_{n\ge1}\Phi_{ij}(q^n,t^n)\frac{u^n}{n}\right).
\]
For the scalar period we put $Q=P^2$ on $|P|<1$ and $Q=P^{-2}$
on $|P|>1$. By \cite[Theorem~3.13, formula~(3.14)]{fujitam},
$(1-P^2)C^{-1}$ has integral
Laurent polynomial entries. The same is true of $(1-P^{-2})C^{-1}$
since $1-P^{-2}=-P^{-2}(1-P^2)$. Hence on either domain
\begin{equation}\label{qva:product}
 (1-Q)\Phi_{ij}=\sum_{\gamma\in\Gamma}m_\gamma\gamma,\qquad
 G_{ij}(u)=\prod_{\gamma}\prod_{\ell\ge0}
            (1-\gamma Q^\ell u)^{-m_\gamma},
\end{equation}
where the sum is finite. Taking logarithms proves the product
formula near zero. The tails converge normally on compact sets
away from the divisors of the factors. This gives the meromorphic
continuation in the parameters and $u$. For $\alpha=(i,a)$,
$\beta=(j,b)$ we set
\[
 K_{\alpha\beta}(x)=
       \operatorname{Laur}_{x=0}G_{ij}((b/a)e^{-x})
                \ \in\mathbb M((x))^\times .
\]
Only finitely many factors have $\gamma Q^\ell b/a=1$
identically in the parameters. Each of these contributes a
power of $1-e^{-x}$, which has a simple zero. The other factors
give a unit over $\mathbb M$ by normal convergence of the tail.
This defines the Laurent germ without any pointwise regularity
assumption on the exceptional parameter divisors.

For exponential monomials $E,F$ in the $X_\alpha$, the
multiplicative extension of $K_{\alpha\beta}$ in both indices gives
\begin{equation}\label{qva:wick}
 \begin{aligned}
 \mathcal Y(E,x)F&=K_{E,F}(x)(e^{xD}E)F,\\
 \mathcal S(x)(E\otimes F)&=
       \frac{K_{F,E}(-x)}{K_{E,F}(x)}E\otimes F.
 \end{aligned}
\end{equation}
These formulas determine the operations on jets as well.
For two translated factors $e^{a'D}X_\alpha$ and $e^{b'D}X_\beta$
the scalar in the first formula is $K_{\alpha\beta}(x+a'-b')$,
expanded in $a',b'$ with $x$ independent. For example,
\[
 \mathcal Y(J_{\alpha,1},x)X_\beta
   =\big(e^{xD}J_{\alpha,1}+\partial_x\log K_{\alpha\beta}(x)\big)
       X_\beta .
\]
Indeed, the normal symbol $X_\alpha^{-1}e^{a'D}X_\alpha$
has expansion $\exp(\sum_{j>0}J_{\alpha,j}(a')^j/j!)$, and its
contraction with $X_\beta$ is the quotient
$K_{\alpha\beta}(x+a')/K_{\alpha\beta}(x)$.

The coefficient of $(a')^j$ in this normal symbol is
$J_{\alpha,j}/j!$ plus a polynomial in lower jets. Thus the
coefficients of products with independent displacements span
all jet polynomials. The contraction depends only on those
polynomials. Indeed, in its logarithm a jet of order $j$ pairs
with a weight by $\partial_x^j\log K_{\alpha\beta}$ in the
first slot and $(-\partial_x)^j\log K_{\alpha\beta}$ in the
second. Pairing jets of orders $j,k$ gives
$(-1)^k\partial_x^{j+k}\log K_{\alpha\beta}$. These pairings
come from taking the difference of the logarithms at the
displaced and undisplaced arguments in each slot. Exponentiating
the resulting linear and bilinear expressions gives the same
operation on the polynomial generators for any presentation.
Only positive derivatives of logarithms occur, so no choice of
a logarithm is involved. The rule applies also to the ratio
in the braiding. For fixed inputs the pole order is finite.
In the braiding only finitely many tensors occur, since each
auxiliary coefficient uses finitely many jets.

\subsubsection{A basis of normalized local products}
Division by the highest contractions isolates the contribution
of greatest height. For each ordinary jet monomial
$M=\prod_{\nu=1}^s D^{j_\nu} X_{\alpha_\nu}$ we choose an order
of its factors. With $T_{(i,a)}=\tau_a T_i$ we define
\begin{equation}\label{qva:basis}
 B_M=\left(\prod_\nu j_\nu!\right)
 [x_1^{j_1}\cdots x_s^{j_s}]
 \frac{\mathcal Y(T_{\alpha_1},x_1)\cdots
       \mathcal Y(T_{\alpha_s},x_s)1}
      {\prod_{\nu<\mu} K_{\alpha_\nu,\alpha_\mu}(x_\nu-x_\mu)} .
\end{equation}
Here $B_1=1$ and the expansion order is $|x_1|>\cdots>|x_s|$.

\begin{proposition}[Screening and a basis of local products]
\label{qva:basis-prop}
The space $\mathcal W^{\rm fin}$ is stable under the shifts
$\tau_c$, $c\in\Gamma$, and all coefficients of the full
vertex product. For any choice of the orders in \eqref{qva:basis},
the fields $B_M$ form a $K$-basis of $\mathcal W^{\rm fin}_K$
and an $\mathbb M$-basis of $\mathcal W^{\rm fin}$. The part
of greatest height of $B_M$ is $M$. Each $B_M$ is a finite
$\mathbb M$-linear combination of iterated vertex coefficients
of shifted fundamental currents applied to the vacuum.
\end{proposition}

\begin{proof}
For screened $A,B$ the two intertwining equations compose at
independent arguments. On the prescribed sectors we obtain
\[
 Q_i^\pm A_{\rm in}(z_1)B_{\rm in}(z_2)
   =A_{\rm out}(z_1)B_{\rm out}(z_2)Q_i^\pm .
\]
Between fixed energy spaces the normal parts have Laurent
polynomial entries. The contractions are finite products of the
meromorphic factors above, their reciprocals and derivatives.
The charge lowers energy by one on the specified source, so
its composition requires only the corresponding finite-dimensional
energy spaces. The radial identity thus continues meromorphically.
Expansion at $z_1=e^xz_2$ gives the intertwining equation for
every coefficient. A common shift preserves the screening equations
and leaves the contractions unchanged, since they depend only
on ratios. In particular the germ at $z_1=ce^xz_2$ is
$\mathcal Y(\tau_c A,x)B$.

In the iterated Laurent field each factor of the denominator
is invertible. At the innermost variable $x_s$ both the scalar
inverse and the ordered product are bounded below. Only finitely
many pairs of powers can give $j_s$. Repeating this argument for
each of the resulting coefficients in the next variable proves
that $B_M$ is a finite linear combination of iterated vertex
coefficients.

By Proposition~\ref{p:wick} the relative contractions left after
division are rational, so $B_M$ is defined over $K$. The highest
product reduces to $\prod_\nu e^{x_\nu D}X_{\alpha_\nu}$ under
normal multiplication. This accounts for the factorials and gives
$M$ in greatest height. All other terms have strictly smaller
height. The screening equations for the resulting rational field
hold over $K$, since they hold after extension to $\mathbb M$.
By Lemma~\ref{mq:finite-height}, the part of greatest height of
any nonzero field in $\mathcal W^{\rm fin}_K$ is a polynomial in
ordinary jets. In particular, this height is nonnegative.
Subtracting the corresponding linear combination of $B_M$ lowers
that height strictly, so this procedure terminates. Distinct
leading monomials give independence. Extension of scalars proves
the assertion over $\mathbb M$.
\end{proof}

The two lifts $L_M$ and $B_M$ have the same leading monomial.
Their lower terms may depend on the choice of expansion.
Proposition~\ref{qva:basis-prop} gives the generation assertion in
Theorem~\ref{qva:thm}. It remains to verify the vertex identities,
the restriction of the braiding and nondegeneracy.

\subsubsection{Vertex identities and nondegeneracy}
\begin{proof}[Proof of Theorem~\ref{qva:thm}]
\noindent\textit{Products in the ambient space.}
The vacuum and translation identities follow by setting one
monomial equal to $1$ and differentiating the translation formula.
In particular $\mathcal Y(A,x)1=e^{xD}A$.
On a third monomial $L$ the product $\mathcal Y(E,x)\mathcal Y(F,y)L$ expands for
$|x|>|y|$ as
\[
 K_{E,F}(x-y)K_{E,L}(x)K_{F,L}(y)(e^{xD}E)(e^{yD}F)L.
\]
In the opposite order the factor $K_{F,E}(y-x)$ is multiplied
by $K_{E,F}(x-y)/K_{F,E}(y-x)$ from $\mathcal S(y-x)$ on
$F\otimes E$. Clearing the pair pole by a power of $x-y$
therefore makes the two expansions agree. The exponent can be
chosen independently of $L$, since the contractions with $L$
have poles only at $x=0$ and $y=0$. This is $\mathcal S$-locality.

For weak associativity we substitute $x=u+y$ in the product.
The contractions in $\mathcal Y(\mathcal Y(E,u)F,y)L$ are
$K_{E,F}(u)$, $K_{E,L}(y+u)$ and $K_{F,L}(y)$. Only the
middle factor can have different expansions. The product
expands it in nonnegative powers of $y$ and the iterate in
nonnegative powers of $u$. A power of $u+y$ clears its pole,
so the two expansions agree after multiplication. For jets the
same calculations
hold with independent auxiliary displacements. Each prescribed
derivative increases the required power by at most its order.
For locality only derivatives in the first two inputs can affect
the pair pole. In particular, the exponent in the second condition
of Definition~\ref{qva:def} is uniform in the third state.

\smallskip
\noindent\textit{The braiding on the ambient space.}
For exponential monomials the two ratios in the unitarity
identity are reciprocal. The Yang--Baxter equation has the same
three scalar factors in either order. The ratio for the vacuum
is one. Displacing the first input by $v$ replaces the ratio at
$x$ by the ratio at $x+v$. Differentiation at $v=0$ gives
$[D\otimes1,\mathcal S(x)]=-\partial_x\mathcal S(x)$.
In skew-symmetry the factor $K_{F,E}(-x)$ cancels the denominator
of the ratio for $F\otimes E$ at $-x$, leaving $K_{E,F}(x)$.

To braid a product with a third state, the two factors of the
product cross that state at arguments differing by $u$. This
gives the last compatibility identity of Definition~\ref{qva:def}
when the product is in the first slot. In the second slot it gives
\[
 \mathcal S(w)(1\otimes\mathcal Y(u))
   =(1\otimes\mathcal Y(u))\mathcal S^{12}(w-u)\mathcal S^{13}(w).
\]
Indeed, in the first case the two arguments are $w+u,w$ and in
the second they are $w-u,w$. The internal contraction is unchanged.
All these identities hold with independent displacements of the
exponential factors. Expanding first in those displacements
gives the identities for jets, including derivatives of the
scalar factors.

A common spectral shift commutes with $D$ and preserves every
pairwise contraction. By \eqref{qva:wick} it therefore preserves
the product and the braiding.

\smallskip
\noindent\textit{Restriction of the braiding.}
For two fundamental fields every term differs from its highest
term by roots and logarithmic root derivatives. By the reciprocity
following \eqref{quant:relprod}, all relative factors cancel in
the ratio of opposite contractions. This identity holds with
independent root shifts and hence after differentiation. Thus
$\mathcal S(x)$ acts on $T_\alpha\otimes T_\beta$ by the scalar
$K_{\beta,\alpha}(-x)/K_{\alpha,\beta}(x)$.

To pass to all screened fields, we count the number of factors
in an iterated vertex product. A word of length one is the
vacuum or a shifted fundamental current. If $A,B$ have lengths
$a,b$, we count $[u^j]\mathcal Y(A,u)B$ as a word of length
$a+b$ for every $j\in\Z$. By Proposition~\ref{qva:basis-prop}
such words span $\mathcal W^{\rm fin}$.

For words of lengths $m,n$ we claim that $\mathcal S(w)$ gives
a finite $\mathbb M((w))$-linear combination of tensors of words
of lengths at most $m$ and $n$, respectively. We need the bound
in each slot to iterate the compatibility identities. We argue
by induction on $m+n$. The scalar formula and the vacuum identity
give the case $m=n=1$.

If the first word is $[u^j]\mathcal Y(A,u)B$ with $a+b=m$,
the compatibility identity in Definition~\ref{qva:def} first applies
$\mathcal S^{13}(w+u)$ to inputs of lengths $a,n$. Each
resulting third factor has length at most $n$. Thus
$\mathcal S^{23}(w)$ acts on words of total length at most
$b+n<m+n$, and both steps use the induction hypothesis.
Taking the coefficient of the vertex product in the first
two slots gives a word of length at most $a+b$ on the left.

If only the second word is composite, we write its length
as $n=c+d$. The identity for $1\otimes\mathcal Y(u)$ first
crosses words of lengths $m,d$. The first output has length
at most $m$, so the next crossing involves total length at
most $m+c<m+n$. The product in the last two slots now gives
a word of length at most $c+d$ on the right.

At either step the substitution $w\mapsto w\pm u$ expands only
the scalar coefficients, in nonnegative powers of $u$. The
finitely many internal vertex products have a common lower
bound on their powers of $u$. Hence only finitely many Taylor
terms contribute to $[u^j]$, even for a singular product.
This proves the claim. The braiding therefore restricts to
the screened space, and unitarity supplies its inverse.

\smallskip
\noindent\textit{Nondegeneracy.}
We verify injectivity of $Z_s$ in Definition~\ref{qva:def}
first on the ambient space. Over $F_s$ the Wick formula factors
$Z_s$ into contraction on tensors followed by normal multiplication
of the translated factors. At fixed exponential labels the
contraction is triangular in total polynomial degree in the
logarithmic jets. Its diagonal is a product of nonzero kernels.
Each other term removes at least one jet. On the span of the
monomials dividing any fixed jet monomial the inverse is thus
a finite triangular calculation.

It remains to show that normal multiplication of the translated
factors is injective. In a proposed relation we pass to ordinary
jets and clear the finitely many powers of undifferentiated
weights in the denominators. This multiplies each tensor by
the same invertible monomials in its respective slots.
At each exact site we keep ordinary jets only through order
$N$, setting the higher ones to zero. The translated jets
become derivatives of $\sum_{j=0}^N X^{(j)}v^j/j!$ evaluated
at the distinct $x_\nu$. We choose $N+1$ at least the total
number of conditions at that site, counting all orders from
zero through the largest one used in each slot. Hermite
interpolation makes these values algebraically independent over the iterated
field. Distinct sites have independent variables. The cleared
relation is therefore trivial. This proves injectivity in the
ambient space and on the screened subspace.

For uniqueness, suppose two braidings satisfy skew-symmetry.
For fixed inputs let $R(v)$ be their difference on that tensor.
Then $\mathcal Y(v)R(v)=0$. Substituting $v=x_1-x_2$ and
translating by $e^{x_2D}$ gives $Z_2(R(x_1-x_2))=0$.
Here we expand in $x_2$ and use
$e^{x_2D}\mathcal Y(a,x_1-x_2)b
=\mathcal Y(a,x_1)\mathcal Y(b,x_2)1$.
Injectivity of $Z_2$ gives $R(x_1-x_2)=0$, whose constant
term in $x_2$ is $R(x_1)$. This proves uniqueness directly
over $\mathbb M$ (cf.~\cite[Proposition~3.10]{LiQVA}).
\end{proof}

\begin{remark}[Recovering the normalized coefficient in type $A_2$]
\label{qva:rank-two-coefficient}
For $p=q/t$ and $w=p^2e^xz$, the product in the order
$T_1(z)T_1(w)$ is $e^{xD}\mathcal Y(T_1,-x)\tau_{p^2}T_1$.
By Theorem~\ref{qsc:isolated} and \eqref{qsc:kappa}, with
$\kappa=(q^2-1)(t^2-1)/(q^2-t^2)$, we have
\[
 \frac{e^{xD}\mathcal Y(T_1,-x)\tau_{p^2}T_1}{G_{11}(p^2e^x)}
     =\frac{\kappa T_2(pz)}{1-e^x}+O(1).
\]
Its $x^{-1}$ coefficient is $-\kappa T_2(pz)$ because
$1-e^x=-x+O(x^2)$. Division by the scalar Laurent germ uses
only finitely many vertex coefficients at each specified order.
This also recovers the finite part.
\end{remark}

Proposition~\ref{qva:basis-prop} uses a fundamental current of
each color. Appendix~\ref{qva:app} shows how to recover these
currents from the ordered representatives of one seed. Once the
representatives have been chosen, the only products needed are
the local products of Theorem~\ref{qva:thm}.
\section{Poisson and conformal limits}\label{sec:limits}
Section~\ref{sec:reconstruction} describes the algebra generated by the
fundamental modes at generic parameters. In this section we study what
happens to the currents and their cluster exchanges under specialization.
In each of the two Poisson limits the currents satisfy multiplicative
difference equations. In the conformal limit both parameters tend to
one, the spectral shifts coalesce and the currents give differential
fields. We first determine which operator product coefficients have a
regular limit. We then ask whether the same rescaling preserves the
quantum cluster exchange. In rank one, a flat specialization of the
exchange in the two rescaled coordinates requires the torus parameter
to approach one to order at least five in the conformal parameter.
Finally, we construct quantum cluster coordinates directly from the
Taylor coefficients of a differential oper.

At $t=1$ and at $q=1$, the parameter left unspecialized governs
the spectral shifts. The nonzero-mode commutator in
\eqref{quant:aa} contains the factor
\((q^n-q^{-n})(t^n-t^{-n})\), and the deformed Cartan matrix is
invertible at the generic point of each specialization. The unscaled
commutator vanishes there. As in Theorem~\ref{thm:qcomparison}, we
divide it by $h$ before specializing, with $t=e^{h/2}$ at fixed $q$
or $q=e^{h/2}$ at fixed $t$, to obtain the Poisson bracket.
The twists and identifications
of simple roots are those of Sections~\ref{sec:torus} and~\ref{sec:exchange}.
Explicit generators and Poisson brackets at $t=1$ in types
$D_n,E_6,G_2$ are given in \cite{Kogan}.

On the conformal path $q=e^\varepsilon$, $t=e^{\beta\varepsilon}$,
spectral arguments coalesce and the same scalar factor vanishes to
second order. Dividing each oscillator by $q-q^{-1}$ keeps the
oscillator bracket finite in the limit. With finite additive zero
modes and the normalization of
\cite[Section 4.1, Theorem 2]{FR}, the limiting screenings define the
principal quantum $W$-algebra at generic coupling. Its fields have
vertex-algebra operator products.

Throughout, $k=\mathbb C(\beta)$, $R=k[[\varepsilon]]$, and
\[
 q=e^\varepsilon,\qquad t=e^{\beta\varepsilon},\qquad \mathsf D=z\partial_z.
\]
The formal calculation takes place over $k$. In particular, we can
use the rational identities of Section~\ref{sec:rational} along this
path. Indeed, distinct monomials $q^a t^b$ give exponentials with
distinct exponents $a+\beta b$ over $k$. For any finite set of these
exponentials, the matrix of initial Taylor coefficients is a
Vandermonde matrix up to nonzero row factors. Thus the exponentials
are linearly independent, and the rational parameter field embeds in
$k((\varepsilon))$. Each finite calculation can also be specialized
wherever its finitely many denominators are nonzero.

For $n\ne0$ we use $y_i[n]/\varepsilon$ to expand the weight
exponentials. For the limiting root modes in
Section~\ref{sec:conf-screenings} we use $a_i[n]/(q-q^{-1})$ as in
\cite[\S4.1]{FR}. The ratio of the two rescaling factors is
$(q-q^{-1})/\varepsilon=2+O(\varepsilon^2)$.
The additive zero modes $y_i[0]$, acting by $(\omega_i,\mu)$ on the sector
of momentum $\mu$, remain finite. Hence $q^{2y_i[0]}$ tends to $1$. The plane stress
tensor is denoted by $L_\beta(z)$, and spectral shifts act by
$F(q^a t^b z)=e^{\varepsilon(a+\beta b)\mathsf D}F(z)$.

Two products enter the argument. The cluster product is induced
by the quantum torus via the current realization of
Section~\ref{sec:exchange}. Operator products and compositions of
Fourier modes are taken in the rescaled free fields. Regularity
of the operator coefficients alone does not imply that the
rescaled coordinates are closed under the cluster product.

We use the Li filtration to distinguish the stress tensor from its
derivative and to test whether normal ordering can realize the torus
multiplication. For a vertex algebra $V$ we denote by $a_{(m)}$ the
coefficient of $z^{-m-1}$ in the field of $a\in V$.
The \textbf{Li filtration} \cite{LiFiltration} is defined by taking
$F^pV$ to be the span of the products
$a^1_{(-n_1-1)}\cdots a^m_{(-n_m-1)}b$ with $n_j\ge0$ and
$\sum_j n_j\ge p$. For a principal triple $(e,h,f)$, the
\textbf{Slodowy slice} is $\mathcal S=f+\ker\operatorname{ad}e$,
and $J_\infty\mathcal S$ denotes its space of formal arcs.
We use the following associated-graded theorem
\cite[Theorem 4.5.9(i)]{lim-Arakawa}.

\Needspace{6\baselineskip}
\begin{theorem}[Associated graded of the universal principal $W$-algebra]
\label{conf:thm:Li}
For a complex simple Lie algebra, principal nilpotent $f$, and level
$\kappa$, the universal principal $W$-algebra satisfies
\[
 \operatorname{gr}^{F}\mathcal W^{\kappa}(\mathfrak g,f)
       \simeq\mathbb C[J_\infty\mathcal S]
\]
as vertex Poisson algebras. In particular this is a polynomial
differential algebra on the coordinate functions of $\mathcal S$.
\end{theorem}

At generic coupling the intersection of the conformal screening
kernels realizes the universal principal $W$-algebra
by \cite{FFIM} and \cite[Theorem~3.9]{GenraScreen}, so the theorem
applies. The slice is an affine
space, hence its arc ring is a domain. In particular, a product of
nonzero leading symbols of normally ordered factors remains nonzero.
In rank one the arc ring is the polynomial algebra in the
stress-tensor symbol and all its derivatives.

\subsection{Regularity in the scaled spectral coordinate}

In this subsection we prove regularity of the contraction factors as
spectral arguments coalesce. Equal numerator and denominator degrees
in the scaled differences cancel any negative powers of
\(\varepsilon\). This gives the needed regularity for fundamental
fields and string coefficients. We use the fundamental fields of
Theorem~\ref{loc:fundamental-existence} and the rational products of
Section~\ref{sec:rational}. A root derivative is
$\mathsf D^r\log A_i$ for a simple-root exponential $A_i$ and $r\geq1$.
We write the arguments as $e^{\varepsilon s_a}z$ and keep the $s_a$
independent until taking the prescribed value or residue. We multiply
the $r$th logarithmic derivative at each argument by $\varepsilon^r$.

\begin{lemma}\label{conf-lem:scaled}
We assume that each input is a finite sum of products of a chosen reference
weight exponential with root monomials, with coefficients in $R$
when written using the scaled root derivatives
$\varepsilon^r\mathsf D^r\log A_i$. At independent arguments $z_a=e^{\varepsilon s_a}z$, we divide
the ordered product by the contractions of the reference monomials.
Each oscillator coefficient of this normalized product is a
formal power series in $\varepsilon$ whose coefficients are
rational functions of the $s_a$.
A denominator binomial $1-q^At^Bz_b/z_a$ gives
the possible affine pole hyperplane
\[
                         s_b-s_a+A+\beta B=0.
\]
Near a prescribed specialization we keep the $s_a$ independent.
If the full normalized product has zero principal part along every
candidate divisor through that specialization, its restriction there
is regular coefficientwise in $\varepsilon$.

A simple residue with respect to the unscaled
logarithmic differential $du/u$ at $u=e^{\varepsilon s_0}$ equals
$\varepsilon$ times the residue in $s-s_0$ when
$u=e^{\varepsilon s}$.
\end{lemma}
\begin{proof}
After the common reference-monomial contractions are divided out, the commutation formulas of \cite[Equations (3.1)--(3.3)]{FR} give root--weight or root--root factors of the form
\[
 \prod_{\lambda}(1-q^{a_\lambda}t^{b_\lambda}u)^{m_\lambda},
 \qquad \sum_\lambda m_\lambda=0.
\]
The sum of the exponents vanishes because the Laurent commutator polynomial is zero when its two arguments are both $1$. Signs of root exponents and spectral shifts preserve this property.
With $u=e^{\varepsilon(s_b-s_a)}$ each binomial is $-\varepsilon(s_b-s_a+a_\lambda+\beta b_\lambda)$ times a formal unit. The zero sum now ensures that the powers of $\varepsilon$ cancel. For $z_a=e^{\varepsilon s_a}z$ we have
$\partial_{s_a}=\varepsilon z_a\partial_{z_a}$ with the other $z_b$
fixed. Thus scaled root derivatives introduce no further inverse
powers of $\varepsilon$.

Near an intersection of spectral divisors, each remaining affine
factor that vanishes there is prime in the local power series ring
in the spectral variables and $\varepsilon$. None divides
$\varepsilon$. Consequently, if the numerator is divisible by the
required powers of these factors after inverting $\varepsilon$, it
was already divisible by those powers in the local ring. We may
therefore make exact regular restrictions coefficientwise, even at
intersections, once the full principal parts have canceled. The
residue formula follows from $du/u=\varepsilon\,ds$.
\end{proof}

\begin{proposition}\label{conf-prop:fund}
In every finite type, the fundamental fields $T_i$ of
Theorem~\ref{loc:fundamental-existence}\textup{(1)} and the initial
fields $U_i$ of part~\textup{(2)} used in Theorem~\ref{ex:KR}
satisfy the scaled root-derivative hypothesis of
Lemma~\ref{conf-lem:scaled}.
\end{proposition}
\begin{proof}
For the derivative-free initial fields, the coefficient recursions in \cite[Theorem 1 and Section 5]{Assakaf} use ratios with equal numbers of binomials in numerator and denominator. Every nonzero binomial $1-q^a t^b$ in these ratios has order one on the diagonal over $k$. The resulting scalars are therefore regular. The type-$A$ fundamental Miura expressions have unit scalar coefficients.

The exceptional adjoint fields contain a term
$-\kappa_i\mathsf D\log A_i$ at the prescribed spectral shift. Their
scalar coefficients involve the same contractions and
$2-\kappa_i(1+P)/(1-P)$, where $P=(q_i/t)^2$.
Here $\kappa_i$ is the elementary residue scalar
\[
 \kappa_i=\frac{(1-q_i^2)(1-t^{-2})}{1-q_i^2t^{-2}},
 \qquad \left.\frac{\kappa_i}{\varepsilon}\right|_{\varepsilon=0}
  =\frac{2d_i\beta}{d_i-\beta},\qquad q_i=q^{d_i}.
\]
Thus the derivative occurs with a factor of $\varepsilon$, and
$\kappa_i/(1-P)$ is regular. The other fusion constructions in
Appendix~\ref{sec:fundamental} successively take simple residues and
divide each by $\kappa_i$ times a product of elementary contractions.
The other nonzero contraction factors in these divisors are units on the diagonal by the binomial count. For example, the spinor fusions divide additionally by a product of $S(P^{2j})$, and the nonadjacent $E_8$ fusion divides additionally by $S(P^5)$, with $S(u)=(1-q_i^2u)(1-t^{-2}u)/((1-u)(1-Pu))$.

For the choices used on the \(q=1\) branch in Theorem~\ref{ex:KR}, the spinor, endpoint, and minuscule fusion constructions divide by one elementary residue scalar per independent simple divisor and products of regular nonzero root--weight contractions. The logarithmic derivative in the exceptional adjoint field used for the \(q=1\) branch has one elementary residue scalar in its coefficient as well.

For the induction step we assume that the inputs to a fusion
satisfy the hypothesis of Lemma~\ref{conf-lem:scaled}. At
independent arguments we factor out the normally ordered product
of their reference exponentials. By that lemma the remaining
contractions are regular in $\varepsilon$ over the field of
rational functions of the scaled arguments. Taylor expansion
in $s$, where $u=e^{\varepsilon s}$,
preserves the required powers of $\varepsilon$. Indeed, on a
root factor at $uz$ the operator $\partial_s$ acts as
$\varepsilon\mathsf D$, and
\[
 \partial_s\bigl(\varepsilon^r\mathsf D^r\log A_j(uz)\bigr)
  =\varepsilon^{r+1}\mathsf D^{r+1}\log A_j(uz).
\]

The pole of the sum is simple, so only the value of the common
reference exponential at the pole enters the residue. By the
highest-term identity for this fusion, that value is the output
reference exponential times a finite root monomial. If the
normalizing scalar is $\kappa_i c$ with $c\in R^\times$, then
$du/u=\varepsilon\,ds$ gives the unit
$\varepsilon/(\kappa_i c)$ multiplying the residue in $s$.
Thus the coefficient of every product of root derivatives of
total order $J$ remains divisible by $\varepsilon^J$. This proves
the induction step for each successive fusion.
\end{proof}

\begin{theorem}[Regularity of the scaled string coefficients]\label{conf-thm:all}
In any finite type, for a color $i$ and a length $k_0\ge1$, we
consider the normalized product of the two strings on the $q=1$
branch in Theorem~\ref{ex:KR}. The strings start at $X$ and
$\xi t^{-2}X$, where $\xi=e^{\varepsilon s}$ is the parameter
$\lambda$ of that theorem. Along $q=e^\varepsilon$,
$t=e^{\beta\varepsilon}$ the following assertions hold.
\begin{enumerate}
\item The value at $s=0$ and the coefficient of $(2d_i-s)^{-1}$
at $s=2d_i$ have expansions in nonnegative powers of $\varepsilon$.
\item In the latter coefficient the scalar multiplying the
neighboring product is $C_{i,k_0}/\varepsilon$, with $C_{i,k_0}$
as in \eqref{ex:constant}. It is a unit of $R$ with limit
\begin{equation}\label{conf-eq:scalar}
 (-1)^{k_0-1}2d_i k_0\beta\,
 \frac{\prod_{a=1}^{k_0-1}(d_i+a\beta)}{\prod_{a=1}^{k_0}(d_i-a\beta)}.
\end{equation}
The field obtained by dividing out this scalar is therefore regular.
\item The same conclusions hold for the additional insertions of
Section~\ref{ex:sec:folded-fusion} that satisfy the scaled hypotheses
of Lemma~\ref{conf-lem:scaled}. Their scaled arguments remain
independent, and the contraction quotients in \eqref{ex:lower}
are retained in the neighboring product.
\end{enumerate}
\end{theorem}
\begin{proof}
We first keep the spectral arguments of the fundamental factors of each string independent. Lemma~\ref{conf-lem:scaled} and Proposition~\ref{conf-prop:fund} give regularity. The restrictions defining the strings and the resulting fields are jointly regular by Section~\ref{sec:exchange}. Divisibility in Lemma~\ref{conf-lem:scaled} permits these restrictions on the diagonal. For part~(3) the same lemma applies to the inserted fields.
The additional contraction quotients in \eqref{ex:lower} are
products of balanced root--weight contractions, regular in
$\varepsilon$ at independent scaled arguments.

At the pole, the original coordinate is $1-e^{\varepsilon(s-2d_i)}=\varepsilon(2d_i-s)+O((s-2d_i)^2\varepsilon^2)$. Thus the scalar in the coefficient of $(2d_i-s)^{-1}$ is
$C_{i,k_0}/\varepsilon$. In the formula
\[
 C_{i,k_0}=(1-q_i^2)(1-t^{2k_0})
       \frac{\prod_{a=1}^{k_0-1}(1-q_i^2t^{2a})}
            {\prod_{a=1}^{k_0}(q_i^2-t^{2a})},
\]
replacing each binomial by its linear term gives
\eqref{conf-eq:scalar} after division by $\varepsilon$. Since this
limit is nonzero in $k$, the scaled scalar is a unit in $R$. Both
the scaled residue and the field obtained by dividing out the
scalar are therefore regular.
\end{proof}

\subsection{The stress tensor at order two}

In this subsection we determine the first possible field-dependent
term of a screened one-point field by computing the joint screening
kernel in weights one and two. At a single point, the vacuum scalar of a field is its
normally ordered value at zero momentum and zero boson fields.
Subtracting this full $q,t$-dependent scalar accounts for the vacuum
shifts of the weight exponentials and the scalar contractions in the
current product used to define the field.

Here screening refers to the limiting charges. We fix one family
of screening momenta, one for each simple root. The argument
applies to either family separately. A screened state lies in the
joint kernel of the charges of that family.

\begin{lemma}\label{conf-lem:spin}
For either family of conformal screenings at generic coupling,
the common kernel in the neutral Heisenberg vacuum module has zero
weight-one subspace. Its weight-two subspace is spanned by the
conformal vector.
\end{lemma}
\begin{proof}
The Heisenberg pairing identifies the momenta of the limiting screenings with vectors $\lambda_i$. They span the Cartan space and their nonorthogonality graph is connected, since they are nonzero multiples of simple roots or simple coroots. For a screening of momentum $\lambda$, its action on $h[-1]|0\rangle$ is $-(\lambda,h)|\lambda\rangle$. This follows by moving $h[-1]$ to the left of the exponential and taking its residue. For a screened state, $h$ is therefore orthogonal to every $\lambda_i$. Since they span, $h=0$.

For dual bases $h_a,h^a$ of the Heisenberg space, a weight-two
state has the form
\[
 \tfrac12\sum_a (Ah_a)[-1]\,h^a[-1]|0\rangle+b[-2]|0\rangle,
 \qquad A=A^*,
\]
where the adjoint is taken for the Heisenberg pairing.
Moving the modes past the screening exponential gives the vector
\[
       -A\lambda+\bigl(\tfrac12(\lambda,A\lambda)-(b,\lambda)\bigr)\lambda
\]
at oscillator weight one in the target Fock module of the screening. The terms with one contraction contribute $-A\lambda$ and the double contraction contributes $\tfrac12(\lambda,A\lambda)\lambda$.

Thus every $\lambda_i$ is an eigenvector of $A$ for a screened state. Self-adjointness forces the eigenvalues on nonorthogonal pairs to agree. The graph is connected, so all eigenvalues agree. Since the $\lambda_i$ span, $A$ is scalar and the remaining equations determine $b$ uniquely. The conformal vector is screened, giving the asserted one-dimensional space.
\end{proof}

\begin{lemma}[Conformal weight of an expansion coefficient]\label{conf:lem:weight}
In a scaled normally ordered expression formed by the regular
operations of Lemma~\ref{conf-lem:scaled}, we write all arguments
as $e^{\varepsilon s_a}z$. The coefficient of $\varepsilon^n$ is
a sum $\sum_{h=0}^n z^h U_h(z)$, where $U_h$ is a plane field of
conformal weight $h$.
\end{lemma}
\begin{proof}
To count derivatives we first express the oscillators in a fixed
limiting Heisenberg basis. For $n_0\ne0$ the commutator matrix of
the rescaled weight modes at $n_0$ and $-n_0$ is
$n_0H_{\mathrm{sc}}(\varepsilon n_0)$. The matrix
$H_{\mathrm{sc}}(u)$ is symmetric and even, with
$H_0=H_{\mathrm{sc}}(0)$ nondegenerate. Hence
$G(u)=H_{\mathrm{sc}}(u)H_0^{-1}$ satisfies
$G(u)H_0=H_0G(u)^{\mathsf T}$. The binomial series for
$B(u)=G(u)^{1/2}$ about the identity gives the same relation
for $B(u)$. Since $B$ is even,
\[
 B(u)H_0B(-u)^{\mathsf T}=B(u)^2H_0=H_{\mathrm{sc}}(u).
\]
Thus applying $B(\varepsilon n_0)$ to the fixed boson modes
at each $n_0$ gives precisely the required commutators.

In this basis each additional power of $\varepsilon n_0$ amounts, up to sign, to an Euler derivative. The logarithm of a weight exponential starts with $\varepsilon$ times a boson and a scalar. The root logarithm has the same property by the deformed Cartan relation. Every subsequent logarithmic derivative or derivative of a moved argument carries a matching power of $\varepsilon$. Contractions and the extraction of Laurent coefficients supply scalar coefficients regular in $\varepsilon$ by Lemma~\ref{conf-lem:scaled}. Thus uncontracted fields in coefficient $n$ have weight at most $n$. The zero-mode normalization is the neutral free-field one.
\end{proof}

\begin{theorem}[The stress-tensor term in screened strings]\label{conf-thm:stress}
\leavevmode
\begin{enumerate}
\item We consider the strings of Theorem~\ref{conf-thm:all},
the regular value of a pair at $s=0$ and its normalized polar
coefficient at $s=2d_i$, all without extra insertions.
For each of these one-point fields $F(z)$ we have $F(z)-F^{\rm vac}=O(\varepsilon^2)$, and its coefficient of
$\varepsilon^2$ is a scalar multiple of $z^2L_\beta(z)$.
\item In particular, for the string $K_{i,\ell}$ on the $q=1$
branch starting at $z$, there is $a_{i,\ell}\in k$ such that
\begin{align}
 K_{i,\ell}(z)-K_{i,\ell}^{\mathrm{vac}}
    &=\varepsilon^2 a_{i,\ell}z^2 L_\beta(z)+O(\varepsilon^3),\label{conf-eq:universalT}\\
 K_{i,\ell}(t^{-2}z)-K_{i,\ell}(z)
    &=-2\beta\varepsilon^3 a_{i,\ell}\mathsf D(z^2 L_\beta(z))+O(\varepsilon^4).\label{conf-eq:universaldiff}
\end{align}
The scalar $a_{i,\ell}$ may vanish.
\item For finite normalized products on the $t=1$ branch,
the weight bound in Lemma~\ref{conf:lem:weight} holds for the
Laurent coefficients whenever the prescribed scalar divisions
preserve the hypotheses of Lemma~\ref{conf-lem:scaled}.
\end{enumerate}
\end{theorem}
\begin{proof}
The strings intertwine the screenings $Q_j^-$ by
Theorem~\ref{ex:KR}. Composition at independent arguments, scalar
normalization, regular evaluation and extraction of polar coefficients
preserve these equations. Thus each field in part~(1) is screened.
The same vacuum scalar acts on both sectors of each screening
equation. After its subtraction, if the field first has a nonzero
coefficient in order $m$, the equation in order $m$ involves only
that coefficient and the limiting screening, since the screenings
have a regular limit \cite[Theorem 2]{FR}. Hence the coefficient
lies in the limiting kernel. Lemma~\ref{conf:lem:weight} bounds
its weights.

The screening equation also holds separately in each weight. In the plane realization, the coefficient $\sum_h z^h U_h(z)$ acts on the vacuum by $U_h(z)|0\rangle=e^{zL_{-1}}u_h$. A screening commutes with translation and kills the vacuum, so removing the common translation gives $\sum_h z^h Q_i u_h=0$. Comparing powers of $z$ gives $Q_i u_h=0$ for each weight $h$ and every screening $Q_i$. The vacuum term is removed exactly. Lemma~\ref{conf-lem:spin} therefore kills the coefficient of $\varepsilon$ and identifies the coefficient of $\varepsilon^2$.

A string and its translation have the same vacuum scalar. Applying $e^{-2\beta\varepsilon\mathsf D}-1$ to \eqref{conf-eq:universalT} gives \eqref{conf-eq:universaldiff}.
For part~(3) only the weight estimate is needed. It follows by
applying Lemma~\ref{conf:lem:weight} after the specified divisions.
\end{proof}

\begin{corollary}\label{conf-cor:jets}
For a fixed string on the $q=1$ branch and $r\ge1$, the
order-$r$ finite difference at the successive starting points
$z,t^{-2}z,\ldots,t^{-2r}z$ satisfies
\[
 \varepsilon^{-2-r}\sum_{j=0}^r(-1)^{r-j}\binom rj K_{i,\ell}(t^{-2j}z)
 \longrightarrow (-2\beta)^r a_{i,\ell}\mathsf D^r(z^2 L_\beta(z)).
\]
\end{corollary}
\begin{proof}
The difference operator is $(e^{-2\beta\varepsilon\mathsf D}-1)^r$. It kills the vacuum scalar and raises the order of every nonconstant term by at least $r$. Its leading coefficient is $(-2\beta\mathsf D)^r$. Equation~\eqref{conf-eq:universalT} gives the stated limit.\end{proof}

\subsection{The stress-tensor coefficient of regular products in rank one}
\label{conf:sec:rank-one}

In this subsection we compute the stress-tensor coefficient of
normalized rank-one products at every string length. The screening
equations identify the possible field, leaving its scalar coefficient
to be determined by the normally ordered terms and their mixed
contractions. In type $A_1$ we put $p=q/t$ and write
$P=p^2=e^{d\varepsilon}$, so $d=2(1-\beta)$ is the exponent of
the shift $P$. The fundamental current is
\[
 T(z)=Y(z)+:Y(P^{-1}z)^{-1}:,
 \qquad Y(z)=:\exp(\varepsilon J_\varepsilon(z)):,\qquad Y^{\mathrm{vac}}=p^{-1}.
\]
The formula for $Y$ and the two terms is in \cite[Sections 3.1 and 5.1.1]{FR}. Its limiting boson and vacuum value are $J=J_\varepsilon|_{\varepsilon=0}$ and $J^{\mathrm{vac}}=-d/2$. Expanding the two terms gives
\begin{equation}\label{conf-eq:frvir}
 T(z)-(p+p^{-1})
   =\varepsilon^2\bigl(:J^2:+d\mathsf D J-d^2/4\bigr)+O(\varepsilon^3)
   =4\beta\varepsilon^2 z^2 L_\beta(z)+O(\varepsilon^3).
\end{equation}
For the second equality, $j=z^{-1}(J+d/2)$ has Heisenberg contraction $2\beta/(z-w)^2$. Hence the field in parentheses is $z^2(:j^2:+d\partial_zj)$, giving the Virasoro normalization $c=1-6(1-\beta)^2/\beta$, as in \cite[Equations (8)--(10)]{Shiraishi} after identifying their $q$ with the square of the present $q$.

For $\rho=t^{-2}$ or $q^2$, we denote the normalized product of
$\ell$ copies of $T$ at $z,\rho z,\ldots,\rho^{\ell-1}z$ by
$K_\ell^\rho$. The first choice gives the string on the $q=1$
branch. The second gives the analogous regular product with spacing
$q^2$. In $\rho=e^{s\varepsilon}$ we have $s=-2\beta$ or $s=2$,
respectively. We write $\nu=d/s$. The ratio of the stress-tensor
coefficient for a string of length $\ell$ to that for a single
current will be $c_\ell(\nu)$. In terms of the rising factorial
$(a)_0=1$, $(a)_m=a(a+1)\cdots(a+m-1)$ for $m\ge1$, it is given by
\[
 c_\ell(\nu)=\ell\frac{(2\nu+2)_{\ell-1}}{(\nu+1)_{\ell-1}}.
\]

\begin{lemma}[Nonzero summands of the rank-one product]\label{conf:lem:rankone-runs}
For either spacing $\rho=t^{-2}$ or $\rho=q^2$, we write $+$
for $Y$ and $-$ for the shifted inverse term of $T$. In order of
increasing position, the nonzero summands of $K_\ell^\rho$ have
signs $\underbrace{-\cdots-}_{m}\underbrace{+\cdots+}_{\ell-m}$,
where $0\le m\le\ell$. Their scalar coefficients are
\[
 B_m=\frac{a_m(\varepsilon)a_{\ell-m}(\varepsilon)}{a_\ell(\varepsilon)},
 \qquad a_n(\varepsilon)=\prod_{h=1}^n\frac{1-(P/\rho)\rho^h}{1-\rho^h}.
\]
They satisfy $B_m=B_{\ell-m}$ and $a_n(0)=(\nu)_n/n!$.
\end{lemma}
\begin{proof}
The relative Wick factor of equal signs is one. For a ratio $u=w/z$ the factor for $+,-$ is
\[
 \frac{(1-t^2u)(1-q^{-2}u)}{(1-u)(1-P^{-1}u)},
\]
and for $-,+$ it is
\begin{equation}\label{conf-eq:reverse}
 \frac{(1-q^2u)(1-t^{-2}u)}{(1-u)(1-Pu)}.
\end{equation}
These are the root--weight contractions, using $A(z)=:Y(pz)Y(p^{-1}z):$.
For either spacing the $+,-$ factor vanishes at $u=\rho$, so no
positive term can immediately precede an inverse term. This gives
the indicated order of signs. With $\rho'=P/\rho$, we write
$R_h=(1-\rho'\rho^h)/(1-\rho^h)$. An inverse factor at
position $i<m$ pairs with a positive factor at $j\geq m$ through
\eqref{conf-eq:reverse} at $u=\rho^{j-i}$. This gives the quotient
$R_{j-i}/R_{j-i+1}$. The product over $j=m,\ldots,\ell-1$ telescopes
to $R_{m-i}/R_{\ell-i}$. Multiplication over $i$ gives the displayed
formula. In particular $B_m=B_{\ell-m}$ and $a_n(0)=(\nu)_n/n!$.
\end{proof}

\begin{theorem}[The stress tensor for rank-one strings]\label{conf-thm:rankone}
For every $\ell\ge1$ both regular rank-one products have a nonzero
stress-tensor coefficient over $k$. With $\nu=1-1/\beta$ for
$\rho=t^{-2}$ and $\nu=1-\beta$ for $\rho=q^2$, the expansion is
\begin{equation}\label{conf-eq:explicit}
 K_\ell^\rho-(K_\ell^\rho)^{\mathrm{vac}}
   =4\beta c_\ell(\nu)\varepsilon^2 z^2 L_\beta(z)+O(\varepsilon^3).
\end{equation}
In particular $c_1=1$ and $c_2=4$, so the coefficient for a pair
is $16\beta$ for both spacings. For the rank-one mutation on the \(q=1\) branch that translates a string by $t^{-2}$,
the string representatives at $z$ and $t^{-2}z$ give the same
leading renormalized Virasoro field. Their first difference is \eqref{conf-eq:universaldiff} with $a_{1,\ell}=4\beta c_\ell(1-1/\beta)$.
\end{theorem}
\begin{proof}
Lemma~\ref{conf:lem:rankone-runs} gives the summands and their coefficients.
For the term indexed by $m$, the total exponent is $r_m=\ell-2m$. The normally ordered exponential for the term, through order two in its exponent, is
\[
 :\exp\!\left(\varepsilon r_m J_\varepsilon+\varepsilon^2 d_m\mathsf D J_\varepsilon+O(\varepsilon^3)\right):,
 \qquad d_m=s\bigl(\ell(\ell-1)/2-m(m-1)\bigr)+d m.
\]
All sums over $m$ below run from $0$ to $\ell$. The vacuum
scalar is $\sum_m B_m p^{-r_m}$. Under $m\mapsto\ell-m$, the
coefficient $B_m$ stays fixed and $r_m$ changes sign. Thus the
term linear in $\varepsilon J_\varepsilon$ cancels in the sum.
At order two, $:J^2:$ has coefficient
$\tfrac12\sum_m B_m(0)r_m^2$. The generating function
$(1-x)^{-\nu}$ and its first two derivatives give
\[
 v_\ell:=\sum_m B_m(0)=\frac{(2\nu)_\ell}{(\nu)_\ell},\qquad
 \frac1{v_\ell}\sum_m B_m(0)r_m^2
 =\frac{\ell(\ell+2\nu)}{1+2\nu}.
\]
We write $\langle f(m)\rangle=v_\ell^{-1}\sum_m B_m(0)f(m)$ for the weighted mean. In particular, $\langle m(m-1)\rangle$ equals $\ell(\ell-1)(\nu+1)/(2(2\nu+1))$. By symmetry the weighted mean of $d_m$ is $s(\ell^2-\langle r_m^2\rangle)/4+d\ell/2$. Using $d=s\nu$, this equals $(d/2)\langle r_m^2\rangle$. Hence the coefficient after vacuum subtraction is
\[
 \frac12 v_\ell\langle r_m^2\rangle\bigl(:J^2:+d\mathsf D J-d^2/4\bigr).
\]
The prefactor simplifies to $c_\ell(\nu)$. Equation~\eqref{conf-eq:frvir} identifies the remaining factor with the stress tensor.
\end{proof}

\subsection{Relative spectral shifts in the differential Miura operator}

In this subsection we derive the differential Miura coefficients
from cancellations in the Miura difference operator. We characterize
the relative spectral shifts that preserve the required orders of
vanishing, and compute their effect on the differential coefficients.
In type $A_{N-1}$, the parameters are $p=q/t$, $P=p^2$, and
$d=2(1-\beta)$. In the convention of \cite[\S5.1.1]{FR}, the Miura
factors are
\[
 \Lambda_j(z)=:Y_j(p^{1-j}z)Y_{j-1}(p^{-j}z)^{-1}:,
 \qquad 1\leq j\leq N,\qquad Y_0=Y_N=1.
\]
We label the Miura current $U_j(z)$ by the initial argument of the
tuple of factors, so that its highest term is $Y_j(p^{j-1}z)$.
Normal ordering acts on the boson fields. The shift operator
$E=e^{d\varepsilon\mathsf D}$ acts on the factors to its right by
$Ef(z)=f(Pz)E$. With these conventions we have
\begin{equation}\label{conf-eq:Miura}
 \mathcal M_\varepsilon=:\prod_{j=1}^N(1-\Lambda_j(z)E):
        =\sum_{j=0}^N(-1)^j U_j(z)E^j,\qquad U_0=U_N=1.
\end{equation}
Thus $U_j$ uses all increasing $j$-tuples of Miura factors evaluated at $z,Pz,\ldots,P^{j-1}z$. The full determinant term telescopes. This is the type-$A$ screened Miura formula of \cite[Equation (4)]{lim-AKOS}, written using \cite[Section 5.1.1]{FR} and the forward shift. The expansion in powers of $E-1$ is
\[
 A_m=\sum_{j=m}^N(-1)^j\binom{j}{m}U_j,
 \qquad \mathcal M_\varepsilon=\sum_{m=0}^N A_m(E-1)^m.
\]

\begin{lemma}\label{conf-lem:Miura}
In the normalization of \eqref{conf-eq:Miura}, one has
$A_{N-s}=O(\varepsilon^s)$ for $0\le s\le N$. The limits
$V_s=\lim_{\varepsilon\to0}\varepsilon^{-s}A_{N-s}$ satisfy \(V_0=(-1)^N\), \(V_1=0\), and \(\mathsf D V_2\ne0\). In the normally ordered Miura operator of \(\mathfrak{sl}_N\),
the coefficient of \(\mathsf D^{N-s}\) is \(d^{N-s}V_s\),
where \(d=2(1-\beta)\).
\end{lemma}
\begin{proof}
For $J_j=\left.\varepsilon^{-1}\log\Lambda_j\right|_{\varepsilon=0}$, the first-order expansion of each factor in \eqref{conf-eq:Miura} is $-\varepsilon(d\mathsf D+J_j)+O(\varepsilon^2)$. The normally ordered product is $O(\varepsilon^N)$.

To bound the individual coefficients, we consider the lowest power of $\varepsilon$ attained by any summand. Each summand $A_m(E-1)^m$ has leading differential monomial of order $m$ with coefficient $d^m$ times the leading coefficient of $\varepsilon^m A_m$. At the lowest power these monomials have distinct differential orders, so their coefficients cannot cancel. Hence $\operatorname{ord}_\varepsilon A_m+m\geq N$. Therefore
\begin{equation}\label{conf-eq:diffMiura}
 \sum_{s=0}^N d^{N-s}V_s\mathsf D^{N-s}
      =(-d)^N:\prod_{j=1}^N(\mathsf D+J_j/d):.
\end{equation}
The plane Heisenberg field $h_j(z)$ is obtained by subtracting
the vacuum constant from $J_j$ and dividing by $z$. Thus
$J_j=zh_j+d(j-(N+1)/2)$ with $\sum_j h_j=0$. Indeed the vacuum factor of $Y_j$ is $p^{-j(N-j)}$ by \cite[Section 3.1]{FR}. Moving the factors of $z$ left in the product gives
\[
 :\prod_{j=1}^N(\mathsf D+J_j/d):
   =z^{(N+1)/2}:\prod_{j=1}^N(\partial_z+h_j/d):z^{(N-1)/2}.
\]
For factor $j$, the $N-j$ factors of $z$ to its right change its constant $j-(N+1)/2$ to $(N-1)/2$, yielding the displayed conjugation. This proves the differential Miura identification. We have $V_0=(-1)^N$, $V_1=0$. The coefficient $V_2$ has a nonzero quadratic part, proportional to $\sum_{i<j}:J_iJ_j:\,=-\frac12\sum_j:J_j^2:$, so $\mathsf D V_2\ne0$.
\end{proof}

Which independent shifts of the fundamental arguments preserve all
these bounds? For $1\le j<N$ we replace $U_j(z)$ by
$U_j(e^{c_j\varepsilon}z)$ with $c_j\in k$. We denote the resulting
coefficients of $(E-1)^m$ by $\widetilde A_m$.

\begin{lemma}\label{conf-lem:shift}
The bounds $\widetilde A_{N-s}=O(\varepsilon^s)$ hold for every
$0\le s\le N$ if and only if $c_j=a+bj$ on the fundamental indices. For an
affine sequence of shifts the limiting coefficients satisfy
\begin{equation}\label{conf-eq:Affine}
 \widetilde V_s=\sum_{r=0}^s\binom{N-r}{N-s}b^{s-r}\mathsf D^{s-r}V_r.
\end{equation}
\end{lemma}
\begin{proof}
The inverse binomial change of coordinates is
\[
 U_j=\sum_{l=j}^N(-1)^l\binom{l}{j}A_l.
\]
Substituting this expression into the shifted combination gives
\begin{equation}\label{conf-eq:GeneralShift}
 \widetilde A_m=\sum_{l=m}^N\binom{l}{m}\sum_{h=0}^{l-m}(-1)^{l-m-h}
       \binom{l-m}{h}e^{c_{m+h}\varepsilon\mathsf D}A_l.
\end{equation}
The values $c_0,c_N$ do not affect the left side since $U_0,U_N$ are constant. For an affine shift $c_j=a+bj$ we may therefore extend this formula to both endpoints. The inner operator is $e^{(a+bm)\varepsilon\mathsf D}(e^{b\varepsilon\mathsf D}-1)^{l-m}$. This finite difference supplies the missing $l-m$ powers of $\varepsilon$, and the leading coefficient gives \eqref{conf-eq:Affine}.

For necessity, the nontrivial case is $N\geq4$. The relation $U_0=1$, the order bounds, and $A_N=(-1)^N$ imply $A_{N-1}=\varepsilon^2V_2+O(\varepsilon^3)$, while $A_{N-2}=\varepsilon^2V_2+O(\varepsilon^3)$. It follows that
\[
 [\varepsilon^2]U_j=(-1)^{N-1}\binom{N-2}{j-1}V_2\qquad(1\leq j<N),
\]
and the fundamental coefficient of $\varepsilon$ is zero. For $\widetilde A_m$ to remain $O(\varepsilon^{N-m})$ for $m=0,\ldots,N-4$, its new order-three term must vanish. Since $\mathsf D V_2\ne0$, this vanishing is equivalent to the linear system
\[
 \sum_{j=1}^{N-1}(-1)^j\binom{N-2}{j-1}\binom{j}{m}c_j=0,
 \qquad m=0,\ldots,N-4.
\]
After dividing out the nonzero weight common to each column, the
rows are the evaluations of the polynomials $\binom{j}{m}$ at
$j=1,\ldots,N-1$. They are independent, since a polynomial of
degree at most $N-4$ vanishing at all these points is zero.
The solution space therefore has dimension two and is exhausted
by the affine shifts. For $N=2,3$ every assignment on the
fundamental indices is affine.
\end{proof}

\begin{theorem}[Miura limit and admissible shifts]\label{conf-thm:Miura}
In type $A_{N-1}$ the coefficients of $(E-1)^{N-s}$ in
\eqref{conf-eq:Miura} satisfy $A_{N-s}=O(\varepsilon^s)$ for
$0\le s\le N$. The limits
$V_s=\lim_{\varepsilon\to0}\varepsilon^{-s}A_{N-s}$ give the
principal differential Miura operator \eqref{conf-eq:diffMiura},
with coefficient $d^{N-s}V_s$ at $\mathsf D^{N-s}$.

After the shifts $U_j(z)\mapsto U_j(e^{c_j\varepsilon}z)$, all
these bounds hold simultaneously if and only if $c_j=a+bj$ for
$1\le j<N$. The new limits are given by \eqref{conf-eq:Affine}
and depend only on the slope $b$.
\end{theorem}
\begin{proof}
Lemma~\ref{conf-lem:Miura} identifies the differential limit and its first nonconstant coefficient. Lemma~\ref{conf-lem:shift} then proves the stated criterion and transformation formula.
\end{proof}

In $A_2$ the two fields in \eqref{conf-eq:Miura} are $U_1=3+\varepsilon^2S+O(\varepsilon^3)$ and $U_2=3+\varepsilon^2S+O(\varepsilon^3)$, with $S=V_2$. The spin-three Miura coefficient is $V_3=\lim\varepsilon^{-3}(U_2-U_1)$. Shifting the two arguments independently gives $V_3+(c_2-c_1)\mathsf D S$. In particular, if a comparison moves just the second current from $z$ to $t^{-2}z$, the correction is $-2\beta\mathsf D S$. In $A_3$, shifting only the middle current by $e^{c\varepsilon}$ produces $-2c\varepsilon^3\mathsf D V_2$ in $A_0$, whose unshifted order is four. These formulas refer to the displayed Miura coefficients. A different choice of primary fields can change the lower differential terms.

\subsection{A mutation in the type-\texorpdfstring{\(A_3\)}{A3} chart of the \texorpdfstring{\(t=1\)}{t=1} branch}

In the preceding example we changed the argument of the middle
current by hand. In this subsection we show that a cluster mutation
on the $t=1$ branch in type $A_3$ changes just the first argument.
We first verify that the chosen fields represent the required
cluster variables. We then locate the five mutations of a rank-two
face in the full word chart. The shift criterion of
Theorem~\ref{conf-thm:Miura} determines the order-three term
introduced by the first mutation and the correction that restores
the order-four limit.

We now use $\nu=t^{1/2}$. To label a current by the argument of
its highest term we write $W_j(z)=U_j(p^{1-j}z)$. At a fixed
base point $Z$ the five prescribed fundamental fields are
\[
 x=W_1(Z),\quad y=W_1(p^{-2}Z),\quad
 z_2=W_2(p^{-1}Z),\quad w_2=W_2(p^{-3}Z),\quad s_3=W_3(p^{-2}Z).
\]
The argument $p^{-h}Z=q^{-h}t^hZ$ has spectral index $-h$ on the
$t=1$ branch, so that $W_i(p^{-h}Z)$ has label $(i,h)$ in
Section~\ref{atlas:sec:depth}. Its remaining argument is
$t^hZ=v^{-h}Z$, where $v=t^{-1}$. For this assignment
$\boldsymbol b$ we choose a section $\sigma$ as in
Corollary~\ref{atlas:cor:retention}. We use the ordered basis,
which contains the unit and the five distinct fundamental elements,
and retain the corresponding fields at the displayed arguments.
With the section product of \eqref{atlas:eq:product} we have
\[
  \sigma(f)\star_\sigma\sigma(g)=\sigma(f\star g).
\]
On the left we multiply the chosen representatives as in
Section~\ref{sec:exchange}. On the right we first multiply in the discrete algebra $\mathcal K_v$. For the rest of this calculation we write \(\star\) for both products.

Here this choice retains the original normalization in
\eqref{conf-eq:Miura}, with no rescaling of the five fields.
For this check, we use \(e_i(h)\) for the exact weight
\(Y_i(p^{-h}Z)\). The two symmetric forms \(L,B\) of
Section~\ref{atlas:sec:gauge} vanish on the subgroup generated by
\(e_1(0),e_2(-1),e_3(0)\). The root array of
\(A_i(p^{-(h+1)}Z)\) is
\[
 a_i=e_i(h)+e_i(h+2)-\sum_{j\sim i}e_j(h+1).
\]
For either symmetric form \(K=L,B\), the root--weight identities give
\(K(a_i,e_j(h+1))=0\) for \(j\ne i\), and root reciprocity gives
\(K(a_i,a_i)=2K(a_i,e_i(h))\).
Consequently replacing \(e_i(h)\) by \(e_i(h+2)\), with its neighbors at
height \(h+1\), preserves the vanishing of \(K\) on the subgroup
generated by the three arrays. The successive height triples
\[
 (0,-1,0),\quad(0,1,0),\quad(2,1,0),\quad
 (2,1,2),\quad(2,3,2)
\]
contain all five highest weights. Thus
\(\SymbolChange(e_i(h))=1\) for their labels, and
Proposition~\ref{atlas:prop:fund} shows that their projections
are exactly the corresponding fundamental elements. The section $\sigma$
therefore preserves the five fields used in the subsequent differential
Miura calculation. Their images under $\pi$ have the following finite
formula. The bracket \([m]\) denotes the based monomial
of the discrete exponent array \(m\), as in
Section~\ref{atlas:sec:source-charts}. We also write $e_i(h)$
for the image of the exact weight in this lattice, with
$e_0(h)=e_4(h)=0$. The sums are
\[
 \mathsf T_{j,h}=
 \sum_{1\le i_1<\cdots<i_j\le4}
 \left[\sum_{a=1}^j
   \bigl(e_{i_a}(h+i_a+j-2a)
        -e_{i_a-1}(h+i_a+j+1-2a)\bigr)\right].
\]
These are the four, six, and four Miura summands for \(j=1,2,3\).
For example, at $(j,h)=(1,0)$ we obtain
\[
 \mathsf T_{1,0}=[e_1(0)]+[e_2(1)-e_1(2)]
                  +[e_3(2)-e_2(3)]+[-e_3(4)].
\]
Adding the highest exponent $e_1(2)$ of $y$ to the exponent of
the second summand gives $e_2(1)$, the highest exponent of $z_2$.
This is the first lowering that enters the exchange of $x$ and $y$.
For a tuple \(S=\{i_1,\ldots,i_j\}\), we write
\(N_c=\#(S\cap\{1,\ldots,c\})\). Its monomial is
\[
 m_S=\sum_{c=1}^3
   \bigl(\mathbf1_{\{c\in S\}}-\mathbf1_{\{c+1\in S\}}\bigr)
       e_c(\eta_c),
 \qquad \eta_c=h+j+c-2N_c.
\]
Adjacent heights \(\eta_c\) differ by one. For the five labels in
this subsection, the height triple has the same parity as
\((0,-1,0)\) and is componentwise no smaller. To reach the
target by root replacements, we raise a color of smallest current
height among those still below their targets. A lower neighbor
would also be below its target, by parity and the unit steps in
the target triple. This would contradict minimality. Every neighbor
is therefore one step higher, so the chosen color can be raised by two.
Iteration reaches the target. Thus both forms vanish on the subgroup
generated by the three arrays \(e_c(\eta_c)\) of each complete tableau
monomial, and its factor in the change of normal symbols is one. It follows that
\(\pi(W_j(p^{-h}Z))=\mathsf T_{j,h}\) at the labels used here.
Products of these complete sums use
\([m]\star[n]=\nu^{b(m,n)}[m+n]\), with \(b\) specified below.
They provide the projected identities before application of
\(\sigma\).

For \(i\le j\), the fields contributing to the coefficient of
the first pole in the Miura exchange of \((i,h),(j,h+j-i+2)\)
have labels
\[
 (i-1,h+1),\qquad (j+1,h+j-i+1).
\]
A label of color zero or four denotes the unit. This is the first
summand of the type-\(A\) current exchange
\cite[(10), (15)]{lim-Odake}, after dividing the product by the
contraction of its highest monomials. In the transverse coordinate
\(u=1-x_b/x_a\), where \(x_a,x_b\) perturb the two specified
arguments, its common scalar is the coefficient of \(u^{-1}\) in
\[
 g((1-u)/p^2),\qquad
 g(v)=\frac{(1-q^2v)(1-t^{-2}v)}{(1-v)(1-p^2v)} .
\]
The scalar expansion is \(g((1-u)/p^2)=-c/u+L_0+O(u)\), where
\(c=(q^2-1)(t^2-1)/(q^2-t^2)\). Here \([u^m]F\) denotes the coefficient of \(u^m\) in the local Laurent expansion of \(F\). We use two local functionals
\[
 \mathcal A_\delta F=[u^0]F+
       (L_0-t^{-\delta})[u^{-1}]F/c,\qquad \delta=1,-1 .
\]
Their values on the scalar factor are \(t^{-1}\) and \(t\).
To retain the motion of the resulting fields, we write the complete
local expression as
\(F(u)=g((1-u)/p^2)H(u)+R(u)\), with
\(H(u)=H^{[0]}+uH^{[1]}+O(u^2)\) and \(R\) regular. Then
\[
 \mathcal A_\delta F
   =t^{-\delta}H^{[0]}-cH^{[1]}+R(0),
 \qquad
 (\mathcal A_{+1}-\mathcal A_{-1})F
   =(t^{-1}-t)H^{[0]}.
\]
Thus the difference of the two finite parts removes the derivative
of the moving field and isolates $H^{[0]}$. To recover the chosen
representatives in the section product we first project the full
identities by $\pi$ and then apply $\sigma$. With the quantum torus
normalization the forward difference
has coefficient \(-(t-t^{-1})\nu^b\), where \(b\) is the half
commutation exponent. Explicitly, for
positive label separation \(m\), the exponent is
\(b=(C_{m-1}-C_{m+1})_{ij}\), with \(C_0=0\), \(C_1=I\), and
\(C_{n+1}=A C_n-C_{n-1}\) for the adjacency matrix \(A\) of \(A_3\).
At separation zero, $b=0$. Antisymmetry determines the values at
negative separations. The six pairs used below give
\[
\begin{array}{c|rrrrrr}
 (a,b')&(x,y)&(x,w_2)&(z_2,w_2)&(y,w_2)&(y,s_3)&(z_2,s_3)\\ \hline
 b&1&1&0&-1&0&-1\\
 \text{output at the pole}&z_2&s_3&(y,s_3)&\text{regular}&\text{regular}&\text{regular}
\end{array}
\]
For the first three pairs the label separation is \(j-i+2\),
so the displayed output gives the labels of the fields in
the pole coefficient. For the other three pairs the separation
is zero or one and the Miura exchange is regular.
The two factors in the third output have independent labels. Their
normalized product is regular when both arguments equal \(p^{-2}Z\). We
denote its value there by \(R_{ys}\). Both highest indices are \(-2\). A nonempty
inverse-root array has two distinct extreme indices, so those
highest inputs cannot cancel both extremes. Thus the product has
only the dominant array \(e_1(2)+e_3(2)\), with coefficient one.
The vanishing on the subgroup generated by \(e_1(2),e_2(1),e_3(2)\) also gives
\(\SymbolChange(e_1(2)+e_3(2))=1\), so this coefficient is
unchanged by \(\pi\). The same extreme-index argument and
Lemma~\ref{qsc:dominant} exclude a principal part at this
equal-index configuration. The full sums above give
that same sole dominant array in
\(\mathsf T_{1,2}\star\mathsf T_{3,2}\). Uniqueness from dominant
coefficients in \(\mathcal K_v\) therefore gives
\[
 \pi(R_{ys})=\mathsf T_{1,2}\star\mathsf T_{3,2},
 \qquad
 \sigma\pi(R_{ys})=y\star s_3.
\]
Thus $\sigma$ represents the discrete product by $y\star s_3$ and retains
the other two outputs as prescribed fundamental fields. To pass from the
pole calculation to the field identities below, we apply $\sigma\pi$ to
each output, including the two-field product.

In the next lemma and its proof, juxtaposition denotes the
section product $\star$. We put
\[
 H_0=\nu^{-1}xy-\nu^{-2}z_2,\qquad
 H_1=z_2w_2-\nu^{-2}ys_3,\qquad U=\nu w_2x-\nu^2s_3 .
\]
We use the following exchange and commutation matrices in the
order $(x,z_2,H_0,H_1,s_3)$.
\[
 B=\begin{pmatrix}
 0&-1\\1&0\\-1&1\\0&-1\\0&1
 \end{pmatrix},\qquad
 M=\begin{pmatrix}
 0&-1&1&0&-1\\
 1&0&0&0&-1\\
 -1&0&0&0&-1\\
 0&0&0&0&0\\
 1&1&1&0&0
 \end{pmatrix},\qquad
 B^{\mathsf T}M=(2I_2\ \ 0).
\]
\begin{lemma}[Five mutations in the $A_3$ word chart]\label{conf-lem:pentagon}
The seed $(x,z_2,H_0,H_1,s_3)$ with matrices $(B,M)$ occurs in the
chart for the word $213213$ after freezing its third mutable
position and omitting the inactive frozen row. With $H_0,H_1,s_3$
fixed, mutations at positions $1,2,1,2,1$ give the following
successive mutable pairs, starting with the initial pair.
\[
 (x,z_2),\ (y,z_2),\ (y,w_2),\ (U,w_2),\ (U,x),\ (z_2,x).
\]
\end{lemma}
\begin{proof}
\textit{The two length-two variables.}
We write $\phi=\nu^{-1}-\nu^3$ and $\kappa=\nu^{-2}-\nu^2$.
Expansion of the full sums \(\mathsf T_{j,h}\) above, followed
by the same section \(\sigma\), gives
\begin{align*}
 xy-\nu^2yx&=\phi z_2,& xw_2-\nu^2w_2x&=\phi s_3,\\
 z_2w_2-w_2z_2&=\kappa ys_3,& yw_2&=\nu^{-2}w_2y,\\
 ys_3&=s_3y,& z_2s_3&=\nu^{-2}s_3z_2 .
\end{align*}
The elements $H_0$ and $H_1$ represent the exchange summands with
highest arrays \(e_1(0)+e_1(2)\) and \(e_2(1)+e_2(3)\), respectively.
Their full projected expansions have ten and twenty terms,
respectively. In each expansion the displayed highest array is
the unique dominant array and has coefficient one.

\textit{Recovery from the operator products.}
The projected sums already determine $H_0,H_1$. We next verify that
the prescribed operator products recover these same representatives.
The subtraction depends on whether we divide by the moving highest
coefficient before or after extracting the finite part.

The symbols \(\mathcal N_0(\lambda)\) and \(\mathcal N_1(\lambda)\) denote
the operator products of \(W_1(Z)\) with \(W_1(p^{-2}Z\lambda)\)
and of \(W_2(p^{-1}Z)\) with \(W_2(p^{-3}Z\lambda)\), respectively.
Each product is divided by the Heisenberg contraction of its highest monomials.
The first argument is fixed, and \(u=1-\lambda\). The resulting
representatives and the projected elements are
\[
 \mathcal O_0=z_2,\qquad \mathcal O_1=R_{ys},\qquad
 \mathsf H_\alpha=\pi(H_\alpha),\qquad
 \mathsf O_\alpha=\pi(\mathcal O_\alpha)\quad(\alpha=0,1).
\]
Both normalized operator products are screened over the coefficient
field extended by \(\lambda\). Lemma~\ref{atlas:lem:intertwine}
therefore places their projections in \(\mathcal K_v\) over that field.
The full tableau formula above has precisely two dominant arrays
among its sixteen pairings for \(\mathcal N_0\), and likewise among
its thirty-six pairings for \(\mathcal N_1\):
\[
 \begin{array}{c|cc}
  &\text{highest array}&\text{resulting array}\\ \hline
  \mathcal N_0&e_1(0)+e_1(2)&e_2(1)\\
  \mathcal N_1&e_2(1)+e_2(3)&e_1(2)+e_3(2).
 \end{array}
\]
Each highest array comes only from the two highest terms. Each
resulting array comes only from the first lowering of the left term
paired with the highest right term.

To calculate their scalar coefficients with the full arguments
retained, we write \(e_i(h;\lambda)\) for
\(Y_i(p^{-h}Z\lambda)\). The preceding vanishing calculation for \(L,B\)
remains valid when the remaining spectral scales are independent: under a root replacement,
the two mixed root--weight pairings cancel the root--root pairing
by reciprocity. For \((i,h)=(1,0),(2,1)\), the highest array
\(E=e_i(h;1)+e_i(h+2;\lambda)\) consequently satisfies
\[
 L(E,E)/2=L(a_i(h+1;\lambda),e_i(h;1)),\qquad
 B(\bar E,\bar E)/2=1.
\]
Here \(a_i(h+1;\lambda)\) is the exact positive root centered at
\(p^{-(h+1)}Z\lambda\). The root--weight factors
\eqref{atlas:eq:J}--\eqref{atlas:eq:J0}, at index difference
\(-1\) and residual ratio \(t\lambda\), are
\[
 \gamma(\lambda):=g(\lambda/p^2)
  =\frac{(1-t^2\lambda)(1-q^{-2}\lambda)}
         {(1-\lambda)(1-p^{-2}\lambda)},\qquad
 J_i^0(-1,t\lambda)=t^{-2}\frac{1-t^2\lambda}{1-\lambda}.
\]
Thus \eqref{atlas:eq:gauges} gives the same highest coefficient
for both products:
\[
 D_{\mathrm{top}}(\lambda)=\SymbolChange(E)
   =t^{-1}\frac{\gamma(\lambda)}{J_i^0(-1,t\lambda)}
   =t\frac{1-q^{-2}\lambda}{1-p^{-2}\lambda}.
\]
The exact symbol of the unique pairing contributing the resulting array is
\[
 \sum_{j\sim i}e_j(h+1;1)-e_i(h+2;1)+e_i(h+2;\lambda).
\]
For the displayed exponent array \(m\), the preceding calculation gives
\(L(m,m)=B(\bar m,\bar m)=0\), even while \(\lambda\) varies. The factor for this monomial in the change of normal symbols is
therefore identically one. Its relative contraction before the change of normal symbols is \(\gamma(\lambda)\). Since \(\mathsf H_\alpha\)
and \(\mathsf O_\alpha\) have just their respective dominant
arrays with coefficient one, uniqueness from dominant coefficients
in Proposition~\ref{atlas:prop:source-bases} proves the full identity
\[
 \pi(\mathcal N_\alpha(\lambda))
  =D_{\mathrm{top}}(\lambda)\mathsf H_\alpha
     +\gamma(\lambda)\mathsf O_\alpha,\qquad \alpha=0,1.
\]
In particular this determines every lower coefficient as well.

With \(\mathcal F_\alpha=[u^0]\mathcal N_\alpha(1-u)\) and
\(d_{\mathrm{top}}=D_{\mathrm{top}}(1)\), the coefficient
extraction argument of Lemma~\ref{atlas:lem:local-extraction}
shows that each $\mathcal F_\alpha$ is screened and admits a
finite normally ordered expression. This expression includes the
derivatives arising from higher-order poles of individual terms. The change of normal
symbols \(\SymbolChange\) of Section~\ref{atlas:sec:gauge},
extended to logarithmic derivatives, commutes with this local
coefficient extraction.
Since
\[
 \gamma(1-u)=-c/u+L_0+O(u),\qquad
 L_0=\frac{q^4t^2-3q^2t^2+q^2+t^4}{(q^2-t^2)^2},
\]
where \(c=(q^2-1)(t^2-1)/(q^2-t^2)\), the precise finite-part
formulas are
\[
 \pi(\mathcal F_\alpha)
   =d_{\mathrm{top}}\mathsf H_\alpha+L_0\mathsf O_\alpha,
 \qquad
 H_\alpha=\sigma\pi\!\left(
       \frac{\mathcal F_\alpha-L_0\mathcal O_\alpha}
            {d_{\mathrm{top}}}\right).
\]
If the moving highest coefficient is divided out before extraction,
the corresponding finite part is
\[
 \mathcal F_\alpha^\flat
   =[u^0]\bigl(D_{\mathrm{top}}(1-u)^{-1}
                     \mathcal N_\alpha(1-u)\bigr).
\]
The identity
\(\gamma(1-u)/D_{\mathrm{top}}(1-u)=(t^{-1}-t)/u+t\)
then gives
\[
 \pi(\mathcal F_\alpha^\flat)=\mathsf H_\alpha+t\mathsf O_\alpha,
 \qquad H_\alpha=\sigma\pi(\mathcal F_\alpha^\flat-t\mathcal O_\alpha).
\]
Thus applying $\pi$ and then $\sigma$ gives the two identities for the
Laurent coefficients of the prescribed operator products, with the
normalizations applied in the indicated order.

\textit{The five mutations.}
Expansion of the same complete sums gives the matrix $M$ displayed
above. More precisely, for $(X_1,\ldots,X_5)=(x,z_2,H_0,H_1,s_3)$
one obtains $X_iX_j=\nu^{2M_{ij}}X_jX_i$. This computation
uses every lower monomial in the fundamental and frozen sums.
The five highest arrays are
\(e_1(0),e_2(1),e_1(0)+e_1(2),e_2(1)+e_2(3),e_3(2)\).
Their linear independence implies that the ordered monomials
are linearly independent,
so these verified relations define an embedded quantum torus.
The definitions of \(H_0,H_1\) and \(U\) give the first,
second, and fourth equations in the following calculation.
\begin{align*}
 xy&=\nu H_0+\nu^{-1}z_2,& z_2w_2&=H_1+\nu^{-2}ys_3,\\
 yU&=H_1+\nu^{-2}w_2H_0,& w_2x&=\nu^{-1}U+\nu s_3,\\
 Uz_2&=\nu^{-1}xH_1+\nu^2H_0s_3 .
\end{align*}
For the third equation, substitution of \(U,H_0,H_1\) and the identity \(\nu yw_2x=\nu^{-3}w_2xy-\nu^{-3}\phi w_2z_2\) reduces the comparison to the initial relations. The difference between the two sides becomes \(w_2z_2-z_2w_2+\kappa ys_3=0\). For the last equation, the required substitution is \(\nu w_2xz_2=\nu^{-1}xw_2z_2-\nu^{-1}\phi s_3z_2\). The difference between the two sides becomes
\[
 \nu^{-1}x(w_2z_2-z_2w_2)
       +(\nu^{-3}-\nu)xys_3+z_2s_3-\nu^{-2}s_3z_2=0 .
\]
Mutating the displayed pair \((B,M)\) at positions
\(1,2,1,2,1\) gives these five quantum exchange relations, with the indicated
order of the factors. The final two matrices are the initial ones
with the two mutable positions interchanged. The power \(\nu^2\)
in the last summand includes the commutation of its frozen factors.
In the division ring we solve each equation by dividing on the
side occupied by the old mutable generator. This gives the
asserted sequence.

\textit{Identification of the chart.}
It remains to locate this sequence in the chart for the \(t=1\) branch in
Section~\ref{atlas:sec:source-charts}. The height datum
\(\xi=(2,3,2)\) admits the adapted reduced word \(213213\). Its
spectral labels and full interval variables, represented by the
fixed section \(\sigma\), are
\[
\begin{array}{c|rrrrrr}
 a&1&2&3&4&5&6\\ \hline
 i_a&2&1&3&2&1&3\\
 r_a&3&2&2&1&0&0\\
 \sigma(\text{interval variable})&w_2&y&s_3&H_1&H_0&H_3 .
\end{array}
\]
Here \(H_3\) is the color-three length-two interval, with highest
array \(e_3(0)+e_3(2)\). The complete expansions already used
above show that \(\pi(H_0)\) and \(\pi(H_1)\) have the sole
dominant arrays \(e_1(0)+e_1(2)\) and \(e_2(1)+e_2(3)\),
respectively, each with coefficient one. Truncation at \(\xi\)
leaves exactly these based monomials. Uniqueness from dominant
coefficients, together with the full interval identification of
\cite[Theorem~8.1 and Corollaries~8.7 and~8.11]{FHOO}, therefore
identifies these two entire sums with the indicated interval
variables. The first three entries are the prescribed full
fundamental variables.

The mutable positions of the full word seed are \(1,2,3\).
We freeze position \(3\), retaining the coefficient row of \(s_3\).
The row of \(H_3\), at position \(6\), is zero in both remaining
exchange columns. It stays zero under mutations in these two
positions, so every exchange in this face uses only the other
five variables. In their order \((y,w_2,H_0,H_1,s_3)\), the
successor rule and compatible form of the word chart restrict to
\(-B^{(2)}\) and \(-M^{(2)}\), where
\[
 B^{(2)}=\begin{pmatrix}
 0&-1\\1&0\\1&0\\-1&1\\0&-1
 \end{pmatrix},\qquad
 M^{(2)}=\begin{pmatrix}
 0&-1&-1&0&0\\
 1&0&0&0&1\\
 1&0&0&0&-1\\
 0&0&0&0&0\\
 0&-1&1&0&0
 \end{pmatrix}.
\]
The first two mutations of $(B,M)$ give $(B^{(2)},M^{(2)})$.
The two minus signs in the restricted word data account for the
parameter and exchange conventions. Indeed $v=t^{-1}=\nu^{-2}$
gives $v^{-M^{(2)}_{ab}}=\nu^{2M^{(2)}_{ab}}$, and reversing an
exchange column interchanges the two exchange summands. Thus the
full variables and the quantum exchange relations agree on this face.
Two inverse mutations recover the initial seed
\((x,z_2,H_0,H_1,s_3)\), locating the entire displayed sequence
in the chart for the \(t=1\) branch.
\end{proof}

\begin{proposition}\label{conf-prop:A3}
The first mutation of Lemma~\ref{conf-lem:pentagon} retains the two fields \(W_2(p^{-1}Z)\) and \(W_3(p^{-2}Z)\) and replaces \(W_1(Z)\) by \(W_1(p^{-2}Z)\). The alternating coefficient \(A_0\) of the original Miura combination changes by
\[
 -2(1-\beta)\varepsilon^3\mathsf D V_2+O(\varepsilon^4).
\]
The original combination has order at least four. Applying
$e^{d\varepsilon\mathsf D}$ to the new first current restores the
original argument and hence the full expression and its order-four
limit.
\end{proposition}
\begin{proof}
In \(U_j\) coordinates, the initial shifts have exponents \(d(1-j)\), which are affine. The first exponent decreases by \(d\), while the other two are fixed. Thus the change in \(A_0\) is \(-\bigl(U_1(e^{-d\varepsilon}Z)-U_1(Z)\bigr)\). The order-two coefficient of \(U_1\) is \(-V_2\) by Lemma~\ref{conf-lem:shift}, so Taylor expansion gives the stated coefficient. The inverse shift is $e^{d\varepsilon\mathsf D}$.
\end{proof}

\subsection{The stress tensor and its derivative at independent arguments}

In Section~\ref{conf:sec:rank-one} we fixed the spacing of a
rank-one string before taking the limit. We now keep the scaled
separation $s$ of two currents free. At order two the result is
independent of $s$, while the term of order three records how
the stress tensor changes under translation.

We write $T_\varepsilon$ and $Y_\varepsilon$ for the rank-one
fields of Section~\ref{conf:sec:rank-one} to emphasize their
dependence on $\varepsilon$. Thus
\[
 T_\varepsilon(z)=Y_\varepsilon(z)+:Y_\varepsilon(P^{-1}z)^{-1}:,
 \qquad Y_\varepsilon(z)=:\exp(\varepsilon J_\varepsilon(z)):,
 \qquad Y_\varepsilon^{\rm vac}=p^{-1} .
\]
The scalar term of $J_\varepsilon$ is $-d/2$, where $d=2(1-\beta)$
and $P=e^{d\varepsilon}$. We use the normalization of
Example~\ref{mq:ex:vir-mode-exchange} and
\cite[Sections~3.1 and~5.1.1]{FR}.

Dividing the Wick expression for $T_\varepsilon(z)T_\varepsilon(w)$
by the contraction of $Y_\varepsilon(z)Y_\varepsilon(w)$ and
continuing rationally in $w/z$ gives $\mathcal N_\varepsilon(z,w)$.
Here $K_\varepsilon(z;s)$ denotes the vacuum-subtracted pair
\[
 K_\varepsilon(z;s)=\mathcal N_\varepsilon(z,e^{\varepsilon s}z)
   -\mathcal N_\varepsilon^{\rm vac}(z,e^{\varepsilon s}z).
\]
Its coefficients are rational in $s$.

\begin{lemma}[Quadratic coefficient of the rank-one product at independent arguments]
\label{conf:lem:rankone-quadratic}
In $u=w/z$ the normalized product $\mathcal N_\varepsilon(z,w)$
has simple poles at $u=P^{\pm1}$ with scalar coefficients. The
apparent pole at $u=1$ cancels. Vacuum subtraction therefore
removes both principal parts, and the quadratic coefficient is
\[
 [\varepsilon^2]K_\varepsilon(z;s)=16\beta z^2L_\beta(z).
\]
\end{lemma}
\begin{proof}
The symbols \(+\) and \(-\) denote \(Y_\varepsilon(z)\) and \(:Y_\varepsilon(P^{-1}z)^{-1}:\), respectively. If \(u=w/z\), the equal-sign terms have normalized contraction one. The mixed terms have factors
\[
 R_{+-}(u)=\frac{(1-t^2u)(1-q^{-2}u)}{(1-u)(1-P^{-1}u)},\qquad
 R_{-+}(u)=\frac{(1-q^2u)(1-t^{-2}u)}{(1-u)(1-Pu)}.
\]
These follow from the root--weight contraction \cite[(3.2)]{FR} using \(A(z)=:Y(pz)Y(p^{-1}z):\). At \(u=e^{\varepsilon s}\) the constant terms in $\varepsilon$ of these factors are \(1-4\beta/(s(s-d))\) and \(1-4\beta/(s(s+d))\). At \(u=P\) or \(P^{-1}\) the remaining mixed normally ordered exponential in the residue is one because its two weight factors have the same argument. At \(u=1\) the two mixed residues cancel since \(R_{+-}(u^{-1})=R_{-+}(u)\), and the two mixed normally ordered numerators agree there. This also verifies the assertions about the principal parts.

The limiting boson is \(J=J_\varepsilon|_{\varepsilon=0}\). At order \(\varepsilon^2\), the two equal-sign terms give \(4(:J^2:-d^2/4)+2d\mathsf D J\) after vacuum subtraction. The two mixed exponentials start at order two, with coefficients \((d-s)\mathsf D J\) and \((d+s)\mathsf D J\). The combined coefficient of \(\mathsf D J\) from the mixed terms is
\[
 (d-s)\left(1-\frac{4\beta}{s(s-d)}\right)
 +(d+s)\left(1-\frac{4\beta}{s(s+d)}\right)=2d.
\]
The total is \(4(:J^2:+d\mathsf D J-d^2/4)\). In plane normalization \(j=z^{-1}(J+d/2)\) has contraction \(2\beta/(z-w)^2\), and \(4\beta L_\beta=:j^2:+d\partial_zj\). This proves the order-two term.
\end{proof}

\begin{theorem}[The stress tensor and its Euler derivative]\label{ope-thm:ope}
For generic $\beta$ the terms of orders two and three in the
vacuum-subtracted rank-one pair at scaled separation $s$ are given by
\begin{equation}\label{ope-eq:ope}
 K_\varepsilon(z;s)=16\beta\varepsilon^2 z^2L_\beta(z)
       +8\beta(s-d)\varepsilon^3\mathsf D\bigl(z^2L_\beta(z)\bigr)+O(\varepsilon^4).
\end{equation}
Both coefficients extend to $s=-2\beta$ and $s=2$, the two
spacings of Theorem~\ref{conf-thm:rankone}. At either spacing
the quadratic coefficient divided by $16\beta$ gives
$S(z)=z^2L_\beta(z)$. The difference of the cubic coefficients at
two distinct regular values $s_2,s_1$, divided by $8\beta(s_2-s_1)$,
gives $\mathsf D S(z)$.
\end{theorem}

\begin{proof}
Lemma~\ref{conf:lem:rankone-quadratic} gives the order-two coefficient and the principal parts. For the next order, the nonzero modes of \(J_\varepsilon\) are identified with those at \(\varepsilon=0\) by an even series. This is possible because their commutator is even in \(\varepsilon\) after division by \(\varepsilon^2\), has nonzero leading coefficient at each nonzero mode, and its ratio to that leading coefficient has an even square root. The scalar term is independent of \(\varepsilon\).

The centered current is \(\widehat T_\varepsilon(z)=T_\varepsilon(P^{1/2}z)\). The normalized product of the centered currents at \(ze^{-\varepsilon s/2},ze^{\varepsilon s/2}\) is even in \(\varepsilon\). Indeed, reversing the sign of \(\varepsilon\) interchanges the two arguments and changes both signs of the weight exponentials. The factors \(R_{+-}(e^{\varepsilon s})\) and \(R_{-+}(e^{\varepsilon s})\) are even in \(\varepsilon\) because the sums of their two binomial exponents agree in the numerators and denominators. The equal-sign terms interchange, and each mixed term is fixed. The same equality holds after vacuum subtraction.

Moving this center from \(z\) to \(z e^{\varepsilon(s-d)/2}\) recovers \(K_\varepsilon(z;s)\). Its order-three term is therefore \((s-d)/2\) times the Euler derivative of the order-two term. For generic \(\beta\) neither of the two specified values of \(s\) is a pole, so we can substitute both into the rational coefficients. In particular, for \(s_1\ne s_2\),
\[
 \left.\frac{K_\varepsilon(z;s_2)-K_\varepsilon(z;s_1)}{8\beta(s_2-s_1)\varepsilon^3}\right|_{\varepsilon=0}
       =\mathsf D(z^2L_\beta(z)).
\]
Since $\mathsf D S-2S=z^3\partial_z L_\beta$, the two fields
recover the stress tensor and its derivative. Their Li symbols
are algebraically independent by Theorem~\ref{conf:thm:Li}.
\end{proof}

\subsection{A fifth-order condition for a flat limit of the rank-one exchange}

The preceding calculation uses the normalized Wick product.
In this subsection we ask whether the original cluster exchange
can hold in an algebra containing both rescaled coordinates.
Here juxtaposition denotes the cluster product. We orient the
adjacent rank-one exchange so that $xy=1+v^{-1}H$ and $yx=1+vH$.
Eliminating $H$ gives
\begin{equation}\label{ope-eq:boson}
 xy-v^{-2}yx=1-v^{-2}.
\end{equation}
On the \(q=1\) branch the torus parameter is \(v=q\).
We write \(Z_x=z\) and \(Z_y=t^2z\) for the arguments of the
chosen field representatives,
so that \(Z_x/Z_y=t^{-2}\). Thus, in the prescribed section
normalization, \(x\) is represented by \(T(z)\) and \(y\) by
\(T(t^2z)\). They are the two consecutive layer generators of the
rank-one word chart in the order fixed by
\eqref{ope-eq:boson}. On the \(t=1\) branch the same relation
holds with \(v=t^{-1}\). The rank-one exchanges and their
current normalizations are established in Section~\ref{sec:exchange}.

The current for \(x\) has the expansion \(a_\varepsilon+4\beta\varepsilon^2z^2L_\beta(z)+O(\varepsilon^3)\), with \(a_\varepsilon=p+p^{-1}\). We write
$Z_y/Z_x=e^{\varepsilon s}$, so $s=2\beta$ for this pair on the
$q=1$ branch. The spacing $s=-2\beta$ in
Section~\ref{conf:sec:rank-one} uses the reverse ratio. For $s\ne0$
the current for $y-x$ has leading term
$4\beta s\varepsilon^3\mathsf D(z^2L_\beta(z))$.
The divided differences that retain the two independent fields are
\[
 U=\frac{x-a_\varepsilon}{\varepsilon^2},\qquad J_1=\frac{y-x}{\varepsilon^3}.
\]

\begin{theorem}[Order of specialization of the rank-one exchange]\label{ope-thm:threshold}
We work over $R=\mathbb C(\beta)[[\varepsilon]]$, with
$v\in1+\varepsilon R$ and $a_\varepsilon=p+p^{-1}$.
\begin{enumerate}
\item \textup{\textbf{Necessity.}}
In any flat unital $R$-algebra with nonzero special fiber,
if $x,y$ satisfy \eqref{ope-eq:boson} and
\[
 x=a_\varepsilon+\varepsilon^2U,\qquad y=x+\varepsilon^3J_1
\]
for elements $U,J_1$ of the algebra, then $v-1\in\varepsilon^5R$.
\item \textup{\textbf{Sufficiency for the two-generator algebra.}}
If $v-1\in\varepsilon^5R$, the algebra over $\operatorname{Frac}(R)$
on $x,y$ with sole relation \eqref{ope-eq:boson} admits a free
$R$-form with basis $U^aJ_1^b$ for $a,b\ge0$. Its special fiber satisfies
\[
 [U,J_1]=3\left.\frac{v^{-2}-1}{\varepsilon^5}\right|_{\varepsilon=0}.
\]
\item \textup{\textbf{Conformal specialization.}}
Along $q=e^\varepsilon$, $t=e^{\beta\varepsilon}$, both $v=q$
and $v=t^{-1}$ make $v-1$ vanish to first order for generic $\beta$.
Thus neither branch admits a flat realization with nonzero special
fiber that retains the original exchange and both divided differences.
\end{enumerate}
\end{theorem}

\begin{proof}
The definitions give \([x,y]=\varepsilon^5[U,J_1]\).
Rewriting the exchange relation \eqref{ope-eq:boson} then gives the exact identity
\begin{equation}\label{ope-eq:threshold}
 \varepsilon^5[U,J_1]=(v^{-2}-1)(yx-1).
\end{equation}
In an algebra containing \(U,J_1\) regularly, \(x,y\) both reduce to \(2\), so \(yx-1\) reduces to \(3\). If \(v^{-2}-1\) has order \(m<5\), flatness permits cancellation of \(\varepsilon^m\) before reduction. After reduction the left side vanishes and the right side is a nonzero scalar.

For sufficiency, the element \(h=(v^{-2}-1)/\varepsilon^5\) belongs to the coefficient ring. Equation \eqref{ope-eq:threshold} is equivalent to
\[
 J_1 U=v^2(U-ha_\varepsilon\varepsilon^3)J_1-v^2h\bigl((a_\varepsilon+\varepsilon^2 U)^2-1\bigr).
\]
This is an Ore extension of the polynomial algebra in \(U\). The affine coefficient of \(J_1\) defines an automorphism, and the constant term specifies the associated skew derivation on the polynomial generator. The monomials \(U^iJ_1^j\) are a free basis.

After inverting \(\varepsilon\), substituting \(x=a_\varepsilon+\varepsilon^2U\), \(y=x+\varepsilon^3J_1\) identifies it with \eqref{ope-eq:boson}. Its reduction has the stated commutator.

Along the stated conformal path, \(v^{-2}-1\) has linear term
\(-2\varepsilon\) for \(v=q\) and \(2\beta\varepsilon\) for
\(v=t^{-1}\). Since \(yx-1\) reduces to \(3\), the leading term of
\([U,J_1]\) in \eqref{ope-eq:threshold} would be
\(-6\varepsilon^{-4}\) for \(v=q\) and \(6\beta\varepsilon^{-4}\)
for \(v=t^{-1}\).
The obstruction uses the exact relation \eqref{ope-eq:boson}, so changing the order of operator product expansion extractions or keeping extra spectral labels cannot remove the contradiction while retaining that relation and the two field orders.
\end{proof}

The first-order obstruction has an analogue in every finite type on a localized chart. If all torus variables reduce to nonzero scalars in a regular form of its current realization, then at any mutable position \(k\), the monomials of exponents \(b_k\) and \(e_k\) reduce to nonzero scalars. Their commutator is divisible by \(\varepsilon^2\) because both elements are scalars modulo \(\varepsilon\). But the torus relation gives the commutator as \((v^{2d_{i_k}}-1)M(e_k)M(b_k)\), which has order one when \(v-1\) does. This test applies on every torus chart with such vacuum scalar specializations, irrespective of the residue prescriptions used to represent its monomials, with the other spectral arguments kept independent.

\subsection{The leading exchange as spectral arguments coalesce}
\label{conf:sec:leading}

In this subsection we pass to commuting geometric coordinates.
When the two exchange monomials have the same order and their
leading terms do not cancel, both survive in the limit. A separate
question is whether the leading coefficients still give independent
cluster coordinates.

\begin{lemma}\label{conf-lem:valuation}
For an extended seed with exchange matrix $B$, we consider
nonzero Laurent series $X_a\in F((\varepsilon))$ over a field
extension $F$ of $k$. We write $d_a=\operatorname{ord}_\varepsilon X_a$
at every position, including the frozen ones. At a mutable position
$j$ we put $u_\pm=\sum_a[\pm b_{aj}]_+d_a$. If the leading terms
of the exchange sum do not cancel, then
\[
 d_j'=\min(u_+,u_-)-d_j .
\]
Under the same noncancellation hypothesis, both summands
survive in the exchange relation among leading coefficients
if and only if \(u_+=u_-\). If \(B^{\mathsf T}d=0\),
the balance persists after mutation. If in addition the leading
coefficients of the entire initial extended cluster are algebraically
independent over $k$, every finite sequence induces ordinary
binomial mutations in their rational function field.
\end{lemma}
\begin{proof}
Substituting \(X_a=\varepsilon^{d_a}(x_a+O(\varepsilon))\),
with \(x_a\ne0\), gives the two terms of the exchange numerator
at orders \(u_+\) and \(u_-\). At order \(\min(u_+,u_-)\) only
one term contributes if the orders differ. If they agree, the
hypothesis excludes cancellation. Dividing by \(X_j\) gives the
formula for \(d_j'\).

In the balanced case, \(E\) is the identity with \(j\)th column replaced by \(-e_j+\sum_a[-b_{aj}]_+e_a\), and \(F_j\) is the corresponding elementary matrix on the mutable indices in the factorization of exchange matrix mutation \(B'=EBF_j\). The balance gives \(d'=E^{\mathsf T}d\), and \(E^2=I\) gives
\[
 (B')^{\mathsf T}d'=F_j^{\mathsf T}B^{\mathsf T}d=0.
\]
In a rational function field on independent coordinates the two exchange monomials have a nonzero sum, and mutation is birational with inverse the mutation at the same position. Thus the new leading coordinates are independent. Induction proves the assertion for every finite sequence.
\end{proof}

For example, for a two-entry column $\mathbf s(z)$ regular at the
expansion point and four distinct scalars $a_i\in k$, we put
\[
 P_{ij}=\det\bigl(\mathbf s(e^{a_i\varepsilon}z),
                  \mathbf s(e^{a_j\varepsilon}z)\bigr),\qquad 1\le i<j\le4.
\]
If $\Delta=\det(\mathbf s,\mathsf D\mathbf s)\ne0$, then
$P_{ij}=\varepsilon(a_j-a_i)\Delta+O(\varepsilon^2)$.
All three products in $P_{13}P_{24}=P_{12}P_{34}+P_{14}P_{23}$
have order two. Thus the leading Pl\"ucker relation survives,
although its six entries depend on a single differential determinant.
To obtain independent coordinates we retain higher Taylor
coefficients in Section~\ref{sec:lim-jets}.

\subsection{The conformal screening operators}\label{sec:conf-screenings}
Before constructing the differential charts, we identify the
symmetry of the limiting screening equations. We realize the dual
roots $\alpha_i^\vee=\alpha_i/d_i$ in the common root space with
form $r(\ ,\ )$, where $r=\max_i d_i$. Then $d_i^\vee=r/d_i$
and the dual coupling is $\beta^\vee=r/\beta$. In the normalization
of \cite{FR}, we now denote the limiting modes of
$a_i[n]/(q-q^{-1})$ by $a_i[n]$ for $n\ne0$. Their brackets and
the map from the dual Heisenberg algebra are
\[
 [a_i[n],a_j[m]]=\beta n(\alpha_i,\alpha_j)\delta_{n,-m},\qquad
 a_i^\vee[n]\longmapsto-\frac{r}{\beta d_i}a_i[n].
\]
Substitution gives the required bracket since
$(\alpha_i^\vee,\alpha_j^\vee)^\vee=r(\alpha_i,\alpha_j)/(d_i d_j)$.
In the two screening exponents of \eqref{qsc:Splus} and
\eqref{qsc:Sminus} the oscillator coefficients, apart from $z^{-n}/n$,
transform as
\[
 \frac{a_i^\vee[n]}{d_i^\vee}\longmapsto-\frac{a_i[n]}{\beta},
 \qquad -\frac{a_i^\vee[n]}{\beta^\vee}\longmapsto\frac{a_i[n]}{d_i}.
\]
The corresponding Fock momenta satisfy $\mu=-\beta\mu^\vee$.
Under this map the two momentum shifts become
\[
 -\frac{\beta^\vee\alpha_i^\vee}{d_i^\vee}\longmapsto\alpha_i,
 \qquad \alpha_i^\vee\longmapsto-\frac{\beta\alpha_i}{d_i}.
\]
The zero-mode powers of $z$ interchange by the same pairing
identity. Thus the two screening integrands are exchanged. The
duality isomorphism identifies the screening kernels and their
vertex products \cite{FF,FR}, hence all conformal operator product
coefficients. Compatibility with quantum torus multiplication is
a separate question, as the rank-one obstruction in
Theorem~\ref{ope-thm:threshold} shows.

\subsection{Quantum cluster coordinates on local differential oper jets}\label{sec:lim-jets}
The screening limit identifies a vertex algebra, while the leading
minors in Section~\ref{conf:sec:leading} can lose independence. In
this subsection we construct independent coordinates directly from
a differential oper. We use the Taylor coefficients of a normalized
solution to separate derivative orders. The orders recovered at each
finite stage depend on the principal exponents. We equip the resulting
chart with a Poisson bracket and then quantize its algebra of minors.

The relation between differential opers on the projective line,
Wronskians and the Bethe ansatz is developed in
\cite{BSZ,ZWronskians}.\footnote{The corresponding questions
on supercurves and for Lie superalgebras are studied in
\cite{SuperOp,SuperRevisited}.}
Here the construction is local. We prescribe a finite jet at
one point and impose no global conditions on the solutions.

\subsubsection{Independent coordinates from the normalized solution}

In this subsubsection we associate to a differential oper a sequence
of upper unipotent elements $P_1,P_2,\ldots$ whose coordinates
generate the polynomial algebra of oper jets. We use a coordinate
$z$ on the disk, a pinning and a principal $\mathfrak{sl}_2$-triple
$(e,h,f)$. In principal Drinfeld--Sokolov gauge the oper is
$\partial_z+f+U(z)$, where
\[
 U(z)=\sum_i u_i(z)b_i,\qquad b_i\in\ker\operatorname{ad}e .
\]
The $b_i$ form a homogeneous basis of principal degrees $m_i$,
counted with multiplicity. The variables
$u_i^{(k)}=\partial_z^ku_i(0)$ are algebraically independent since
polynomials in $z$ realize any finite list of Taylor coefficients.

For the solution of $g^{-1}\partial_zg=f+U(z)$ with $g(0)=1$,
writing $g(z)=S(z)e^{zf}$ removes the constant nilpotent term.
Indeed, logarithmic differentiation gives the following equation
for $S$ in the construction of \cite{CW}.

\begin{lemma}[Independent coordinates on oper jets]\label{qjet:transport}
The normalized solution $S(z)$ and the series $H(z)$ are given by
\[
 S^{-1}\partial_zS=\operatorname{Ad}_{e^{zf}}U(z),\qquad S(0)=1,
 \qquad H(z)=\log [S(z)]_+,
\]
where \([\cdot]_+\) is the upper unipotent factor in the Gauss
decomposition at the identity. For each distinct principal exponent $m$, the map $\pi_m$ projects
onto the positive-degree part of the full isotypic summand of
highest weight $2m$ for the principal $\mathfrak{sl}_2$. These data define the elements
\[
  X_\ell=\sum_m\pi_m[z^{\ell m}]H(z),\qquad
  P_\ell=\exp X_\ell\in N_+ .
\]
The map \((P_1,\ldots,P_L)\) induces an embedding of
\(\mathcal J_L=\mathbb C[(N_+)^L]\) in the oper jet algebra.
The images increase with \(L\), and their union is the whole
polynomial jet algebra.
\end{lemma}

\begin{proof}
The vectors \((\operatorname{ad}f)^a b_i\), \(0\le a<m_i\),
give a basis of \(\mathfrak n_+\). Taylor recursion for \(S\),
Gauss factorization at the identity, and the logarithm express each
coefficient of \(H\) polynomially in finitely many jets.
At linear order in \(U\), one integrates
\(e^{z\operatorname{ad} f}U(z)\) and projects to
\(\mathfrak n_+\). Hence the component of \([z^M]H\) along
\((\operatorname{ad}f)^a b_i\), for \(M>a\), has linear term
\[
   \frac{u_i^{(M-1-a)}}{M\,a!\,(M-1-a)!}.
\]
The weight of \(u_i^{(k)}\) is \(m_i+1+k\). Rescaling all jets by
their weights transforms \(S(z)\) into
$\operatorname{Ad}_{\rho^\vee(c)}S(cz)$, as follows by
substitution into the initial value equation. Here the grading
automorphism acts by $c^a$ on principal degree $a$ and can be
taken in the adjoint group. Thus a component
of degree \(m_i-a\) at Taylor order \(M\) has weight
\(M+m_i-a\). Every factor of a nonlinear monomial in this
component has strictly smaller weight, so induction on weight
recovers the linear part. At \(M=\ell m_i\) the linear indices
run from $(\ell-1)m_i$ to $\ell m_i-1$. For instance, when
$m_i=2$, block $\ell$ contains linear terms in $u_i^{(2\ell-1)}$
and $u_i^{(2\ell-2)}$, so the first two blocks detect the pairs
of orders $(1,0)$ and $(3,2)$. For each $i$ the intervals
partition all derivative orders as $\ell$ varies. The induction
therefore gives a polynomial inverse on the union of the
$X_\ell$-coordinates.
The exponential and logarithm are polynomial inverses on the
unipotent group, proving the assertion for \(P_\ell\).
\end{proof}

\subsubsection{Seeds attached to positive braid words and integral forms}

In this subsubsection we express the independent unipotent coordinates
through generalized minors and give their integral quantization.
Repeating a reduced word for the longest element orders the minors
and supplies the exchange matrix. The results for positive braid words give the
commutation form, frozen variables, and scalar normalization.

For a fixed reduced word $\mathbf w_0$ for the longest Weyl
element $w_0$, we write $\mathbf i_L=(\mathbf w_0)^L$. The pinning
determines the representatives $\dot s_i$ and their product
$\dot w_0$ along $\mathbf w_0$. In block $j$ the coordinates
$x_s$ are determined by factoring $P_j\dot w_0$ as the product of
$g_s=\exp(x_s e_{i_s})\dot s_{i_s}$ in the prescribed order.
Moving all reflection representatives to the right leaves the
ordered positive-root subgroups, one for each positive root. Their
parameters give polynomial coordinates on $N_+$.

The classical initial variables are the prefix minors of \cite{CW},
with the scalar normalization of the classical seed understood.
We denote these minors by
\[
 Y_s=\Delta_{\omega_{i_s},\omega_{i_s}}(g_1\cdots g_s).
\]
The standard Poisson structure on the Bott--Samelson variety for
$\mathbf i_L$ \cite[\S\,2.2]{EL} induces a bracket on $\mathcal J_L$
in these coordinates. We call it the \emph{Bott--Samelson bracket}.

The results used here concern a finite positive braid word in a finite
Cartan datum, without inverting the frozen variables. The normalized
quantum algebra attached to this braid word has an ordered Poincar\'e--Birkhoff--Witt basis over
$\mathbb Z[v^{\pm1/2}]$, and its compatible quantum seed has the
successor--predecessor exchange matrix and the following commutation
form. The upper cluster algebra formed without inverting the
frozen variables is this quantum algebra. This is the partially
compactified convention used here. For the quantum algebra of
a positive braid word in this convention we use the results of
Bi \cite[Corollary~5.5 and Appendix~A.2]{lim-Bi} and
Qin \cite[Theorem~3.6]{Qin}.

The classical and quantum charts have the same successor and
predecessor exchange matrix for $\mathbf i_L$
\cite[Proposition~6.2.3]{lim-LM}. We write
$w_{<s}=s_{i_1}\cdots s_{i_{s-1}}$, with $w_{<1}=1$, and
$w_s=w_{<s}s_{i_s}$. For $s<t$ the commutation exponents are
\begin{equation}\label{qjet-eq:lambda}
 \Lambda_{st}=\big((1-w_s)\omega_{i_s},(1+w_t)\omega_{i_t}\big),\qquad
 (\alpha_i,\omega_j)=d_i\delta_{ij}.
\end{equation}
Here \(d_i\) symmetrizes the Cartan matrix, and \(\Lambda\)
is extended by skew symmetry. For a positive braid word,
\cite[Corollary~5.5 and Appendix~A.2]{lim-Bi} gives this seed
on the normalized integral form of the corresponding bosonic
braid subalgebra.

The quantum lift of the prefix minor $Y_s$ is the interval
minor $W_{[s_{\min},s]}$, where $s_{\min}$ is the first occurrence
of color $i_s$. Its leading exponent vector in the initial quantum
torus is $e_s$ (the pointed degree in \cite{Qin}). The
single-position generator $W_s=W_{[s,s]}$ has leading vector $e_s-e_{s^-}$,
where $s^-$ is the preceding occurrence of $i_s$ and
$e_{s^-}=0$ when there is no such occurrence
\cite[Section~3.3]{Qin}. The identity
\[
 e_s=\sum_{\substack{a\le s\\i_a=i_s}}(e_a-e_{a^-})
\]
relates the leading exponent vectors. The corresponding product
of single-position generators need not equal the interval minor.
The braid realization of the seed attached to this word sends the
single-position fundamental generator at position $s$ of a finite positive braid word
$(i_1,\ldots,i_N)$ to
\[
 T_{i_1}\cdots T_{i_{s-1}}(f_{i_s,0}).
\]
Here $f_{i,0}$ is the normalized simple generator in layer zero,
and $T_i$ is the braid automorphism of the bosonic presentation.
For finite Cartan type these assignments identify the seed attached to that word
with its image in the algebra defined by the screenings for the \(q=1\) branch,
compatibly with seeds attached to braid-related words
\cite[Theorems 6.4--6.6]{Qin}. The finite word can be enlarged to
a prefix of a sufficiently high power of the longest braid, so
this result applies to every word $(\mathbf w_0)^L$ used here.

\subsubsection{Specialization and current representatives}

In this subsubsection we identify the seed of the positive braid word with the geometric
chart by matching its special fiber and Poisson bracket to the
prefix minors. The commutation form and the inclusions of words
identify each longest-word block with a layer of the current algebra associated with the \(q=1\)
branch. On these layers the section of the discrete projection realizes
finite sequences of mutations by screened fields.

\begin{lemma}[Pairing in the realization attached to a positive braid word]
\label{qjet:lem:pairing}
The realization of the seed attached to the positive braid word in the algebra defined by
the screenings for the \(q=1\) branch has commutation form
\eqref{qjet-eq:lambda}.
\end{lemma}
\begin{proof}
We use the realization of the seeds for positive braid words in the algebra
$\mathcal K_v$ associated with the $q=1$ branch
\cite[Theorem~6.6]{Qin}. To verify \eqref{qjet-eq:lambda}, we first
compute the pairings of the leading exponents of the fundamental
generators.

The leading vector of $W_s$ is $e_s-e_{s^-}$, with the convention
$e_{s^-}=0$ for a first occurrence. Its image is the braid root
vector of degree $\gamma_s=w_{<s}\alpha_{i_s}$ in the root lattice.
Comparing the straightening laws in \cite[Theorem~3.6]{Qin}
and \cite[Lemma~5.5]{lim-OP} gives
\[
 \Lambda(e_a-e_{a^-},e_b-e_{b^-})=-(\gamma_a,\gamma_b)\qquad(a<b).
\]
In both straightening laws the correction terms involve only
ordered monomials in the intervening root vectors. The product
of the two endpoint vectors is independent of these terms by
the Poincar\'e--Birkhoff--Witt basis theorem, so its coefficients
in the two laws agree. Multiplying a root vector by a scalar unit
leaves that coefficient unchanged.

Summing over the occurrences of $i_s$ up to $s$ and of $i_t$
up to $t$ recovers $\Lambda(e_s,e_t)$. For $s<t$ we put
$A_j=(1-w_j)\omega_{i_t}$ and
$A_{<j}=(1-w_{<j})\omega_{i_t}$, so $A_{<1}=0$.
Since $A_j=\sum_{b\le j,\,i_b=i_t}\gamma_b$, the contribution
with first index $a\le s$ is $(\gamma_a,A_{<a}+A_a-A_t)$.

The reflection in $\gamma_a$ exchanges $w_{<a}\omega_{i_t}$ and
$w_a\omega_{i_t}$ and fixes their sum. Thus their sum is orthogonal
to $\gamma_a$, leaving $(\gamma_a,(1+w_t)\omega_{i_t})$.
Summing in $a$ gives \eqref{qjet-eq:lambda}.
\end{proof}

\begin{lemma}[Special fiber of the algebra attached to a positive braid word]
\label{qjet:lem:specialization}
The quantum algebra attached to the positive braid word is flat over $\mathbb Z[v^{\pm1/2}]$.
Its specialization at $v^{1/2}=1$ embeds in the classical Laurent
algebra of the initial seed. After extension of scalars to $\mathbb C$
its image is $\mathcal J_L=\mathbb C[(N_+)^L]$.
\end{lemma}
\begin{proof}
We first work over \(\mathbb A=\mathbb Z[v^{\pm1/2}]\).
The ordered Poincar\'e--Birkhoff--Witt basis gives freeness and
hence flatness. We use both conclusions of
\cite[Section~3.3 and Theorem~3.6(1)]{Qin}. The upper cluster
algebra with this frozen-variable convention has a basis of normalized ordered monomials
in the single-position variables \(W_s=W_{[s,s]}\), and it equals
the cluster algebra formed without inverting the frozen variables.
In particular, each \(W_s\) is a cluster variable reached by
the interval mutations.

To prove injectivity on the special fiber we use \(\varpi=v^{1/2}-1\). A quantum mutation reduces to the ordinary mutation in the classical rational function field, since the reduced exchange variables are independent in each chart. More explicitly, the minimum \(\varpi\)-valuation of coefficients on the initial quantum torus extends to its fraction division ring by additivity of valuations, which follows from the fact that the reduced torus is a domain. Residues of the variables of every mutated seed are the corresponding classical rational functions.

If an element of the upper cluster algebra reduces to zero in the initial torus, then its reduction vanishes in the common rational function field. Independence of the reduced seed variables therefore makes every Laurent coefficient divisible by \(\varpi\) in every Laurent chart. Dividing by \(\varpi\) still gives an element of the upper cluster algebra, with the polynomial convention at every frozen variable. This proves injectivity.

It remains to determine the image. Every classical cluster
variable lifts by the same sequence of mutations, so the image
contains the classical cluster algebra. Conversely, the basis
above expresses every element of this quantum algebra as a finite
linear combination of ordered products of the \(W_s\), up to
powers of \(v^{1/2}\). Each such product reduces to a product
of classical cluster variables. This proves the reverse inclusion
without inverting a frozen variable.

To identify this classical algebra over $\C$, we consider each
prefix $g_1\cdots g_s$ in turn. Its principal minors for the
colors that have occurred are, up to scalars, precisely the
torus eigenvectors that generate nonzero Poisson prime ideals
in $\C[x_1,\ldots,x_s]$ \cite[Lemma~2.12, Proposition~2.13 and
Remark~2.14]{lim-LuMi}. For a color other than $i_s$, the
factor $g_s$ fixes the highest vector, so its minor is
independent of $x_s$. The minor of color $i_s$ is linear in
$x_s$ and hence gives the new prime $Y_s$. In the normalization
of the classical seed the coefficient of $x_s$ is $Y_{s^-}$,
or $1$ if this is the first occurrence of $i_s$ \cite[(4.31)--(4.32)]{lim-LM}.

For the Bott--Samelson bracket the exchange matrix of these
primes is the successor--predecessor matrix above
\cite[Theorem~6.3.1 and Proposition~6.2.3]{lim-LM}.
The diagonal entries in the compatibility relation are
proportional to $d_{i_s}$ with a common factor, so these
positive integers give the required symmetrizer. Thus
\cite[Theorem~4.6.1]{lim-LM} identifies the classical cluster
algebra, with no frozen variables inverted, with the polynomial
ring in all the word parameters. Grouping the factors into $L$
copies of $\mathbf w_0$ identifies this ring with
$\C[(N_+)^L]=\mathcal J_L$.
\end{proof}

\Needspace{5\baselineskip}
\begin{lemma}[Poisson brackets and prefixes]\label{qjet:lem:prefix}
The divided commutator specializes to the Bott--Samelson bracket
on $\mathcal J_L$. Under inclusion of a word as a prefix, the
commutation form restricts to the original one. Each position
mutable in the shorter word keeps its exchange column, extended by
zeros. A frozen position may become mutable in the longer word.
\end{lemma}
\begin{proof}
Dividing the commutator by \(v-1\) near \(v=1\) gives the bracket \(\{Y_s,Y_t\}=\Lambda_{st}Y_sY_t\). This is the bracket of the prefix minors by \cite[Lemma~2.21]{lim-LuMi}, with both left endpoints equal to~1. On an inclusion of word prefixes, \eqref{qjet-eq:lambda} restricts to the original commutation matrix. An existing mutable column of the exchange matrix also stays the same, since its successor was already in the smaller word. The quantum exchange rule therefore commutes with inclusion.

\end{proof}

\begin{lemma}[Identification of the word blocks with layers]
\label{qjet:lem:layers}
The normalized quantum algebra attached to $(\mathbf w_0)^L$ is the algebra
of layers $0,\ldots,L-1$ in the bosonic presentation associated with the \(q=1\) branch.
Its quantum seed, including the frozen variables, belongs to the
cluster pattern associated with the \(q=1\) branch in the prescribed spectral component.
\end{lemma}
\begin{proof}
The positive braid lift of \(w_0\) is denoted by \(\Delta\), and the simple generators in layer \(k\) of the bosonic presentation by \(f_{i,k}\). The generators associated with the first \(\mathbf w_0\) form the root Poincar\'e--Birkhoff--Witt generators for layer zero. The longest braid has the action
\begin{equation}\label{qjet-eq:longest}
 T_\Delta(f_{i,k})=f_{i^*,k+1},\qquad \alpha_{i^*}=-w_0\alpha_i
\end{equation}
by \cite[Lemma~4.4]{lim-OP}. Numbering the blocks from zero,
the root generators of block $k$ form a Poincar\'e--Birkhoff--Witt
system for layer $k$ with colors permuted by $*^k$.
The integral Poincar\'e--Birkhoff--Witt
basis identifies the quantum algebra attached to \(\Delta^L\) with the
normalized algebra of these \(L\) layers.

The embedding of these layers in $\mathcal K_v$ is determined
by the Coxeter word and height function $\xi$ of the spectral
component for the $q=1$ branch. In the spectral convention of
\cite[Sections~5.3 and~6.1]{Qin}, the bijection $\phi_\xi$
assigns a positive root and an integer layer to each label.
For a simple root, $\phi_\xi(a,p)=(\alpha_i,l)$ implies
$\phi_\xi(a^*,p+h_{\mathfrak g})=(\alpha_i,l+1)$, where
$h_{\mathfrak g}$ is the Coxeter number.

If $\phi_\xi^{-1}(\alpha_i,0)=(a_i,p_i^0)$, the correspondence
with the bosonic presentation of
\cite[Theorem~7.2]{JLO-braid} takes the form
\[
 \begin{gathered}
 f_{i,k}=y_{i,-k},\qquad
 \phi_\xi^{-1}(\alpha_i,-k)
   =\bigl((*^k)(a_i),p_i^0-kh_{\mathfrak g}\bigr),\\
 X_{a,p}\longleftrightarrow [e_{a,-p}].
 \end{gathered}
\]
Thus $f_{i,k}$ maps to the simple-root generator with spectral
label $(a,p)=\phi_\xi^{-1}(\alpha_i,-k)$. The sign in $-k$
reverses the layer index, whereas $-p$ converts the spectral
label to our index for a weight monomial.
For this label,
the element \(L_v(X_{a,p})\) of the bosonic presentation is
\(F_v([e_{a,-p}])\) in Proposition~\ref{atlas:prop:fund}.
Indeed its lower monomials are below a single weight monomial in the
spectral root order. The two extremal negative endpoint
entries of any nonempty collection of inverse root factors cannot be
canceled by a single weight monomial, so the canonical element
has just the one dominant monomial.
The identity for the interval generators in \cite[Theorem~6.6]{Qin}, applied to the prefix
\((\mathbf w_0)^L\) of a word for \(\Delta^{4m}\), uses precisely
these layer generators and their braid action. In particular it
identifies the normalized quantum seed associated with the word, including its frozen variables, in this spectral component. The braid moves to a
power of a Coxeter word are the mutation and relabeling of
\cite[Section~6.3]{Qin}. This places the finite chart in the
cluster pattern associated with the \(q=1\) branch.
\end{proof}

\Needspace{7\baselineskip}
\begin{theorem}[Quantum cluster coordinates on oper jets]\label{qjet-thm:jet}
For every finite type and $L\ge1$, the seed for
$\mathbf i_L=(\mathbf w_0)^L$ defines a quantum cluster algebra
$\mathcal J_{L,v}$ flat over $\mathbb Z[v^{\pm1/2}]$, without
inverting the frozen variables.
\begin{enumerate}
\item \textup{\textbf{Specialization.}}
At $v^{1/2}=1$, extension of scalars to $\mathbb C$ recovers
the subalgebra $\mathcal J_L$ of oper jets in
Lemma~\ref{qjet:transport}, with its Bott--Samelson bracket.
\item \textup{\textbf{Inclusions.}}
The prefix inclusions for successive $L$ commute with quantum
mutation at each position mutable in the smaller word. The union
of the classical images is the full polynomial algebra of oper jets.
\item \textup{\textbf{Current realization.}}
On the $q=1$ branch, $\mathcal J_{L,v}$ identifies integrally
with the normalized algebra of layers $0,\ldots,L-1$ in
$\mathcal K_v$. After scalar extension along $v\mapsto q$ to
$R_-=\mathbb C(t)[[q-1]]$, with the chosen square root of $q$,
the section product of Theorem~\ref{atlas:thm:main} gives a
faithful current realization.
\end{enumerate}
\end{theorem}

\begin{proof}
Lemmas~\ref{qjet:lem:pairing}--\ref{qjet:lem:layers} give the
flat specialization, bracket, prefix inclusions, and identification
with the normalized layers. The assertion about the union follows
from Lemma~\ref{qjet:transport}. Since $q=e^{\hbar/2}$, the parameters
$q-1$ and $\hbar$ give the same complete local ring $R_-$.
For a fixed allowed assignment of the remaining arguments, we denote the
discrete projection on the $q=1$ branch by $\pi_-$ and its section from
Theorem~\ref{atlas:thm:main} by $\sigma_-$. For chart elements $F,G$ the
section product satisfies
\[
 \sigma_-(F)\star_-\sigma_-(G)
   =\sigma_-\pi_-\mu\bigl(\sigma_-(F),\sigma_-(G)\bigr)
   =\sigma_-(F\star G).
\]
The identity $\pi_-\sigma_-=\mathrm{id}$ gives faithfulness on the
whole chart. The finite exchange identity and the localization
statement of the same theorem identify the mutations in the current
realization. Using the same assignment on each prefix gives the
stated inclusions.
\end{proof}

On the $t=1$ branch the construction uses $v=t^{-1}$ and the root datum
of the simply laced group $\widetilde G$ with Lie algebra
$\widetilde{\g}$. The bosonic presentation of the screened algebra
on this branch uses the simple roots of $\widetilde{\g}$ and
the same bosonic relations
\cite[Theorems~10.4 and 10.6]{FHOO}. Its charts for positive braid words specialize
to jet charts of $\widetilde G$. For a nonsimply laced root datum, the
passage from those charts to the fixed group takes place on the
commutative special fiber.

The realization in Theorem~\ref{qjet-thm:jet} uses the section
product. Could the normally ordered product at a single point
serve the same purpose?

\begin{proposition}\label{qjet:prop:normal}
For every finite type and \(L\geq2\), at generic \(v\) a faithful realization of \(\mathcal J_{L,v}\) by fields of a generic principal quantum \(W\)-algebra cannot take the multiplication of the chart algebra to the normally ordered product at a single point.
\end{proposition}
\begin{proof}
When \(L\geq2\) there is a mutable vertex. Hence
\(B^\intercal\Lambda=2(d_{i_k}\delta_{ks})\) gives an initial
pair with \(\Lambda_{st}\ne0\). If its images are the fields
of nonzero states \(a,b\), preservation of the quantum torus relation
under normal ordering at a single point would give
\(a_{(-1)}b=v^{\Lambda_{st}}b_{(-1)}a\).

By Theorem~\ref{conf:thm:Li}, the associated graded for the Li
filtration is the arc ring of the principal Slodowy slice. This
is a commutative domain because the slice is an affine space.
Nonnegative conformal weights make the filtration separated,
so \(a,b\) have nonzero leading symbols. Both products have the
same leading symbol, namely the product of these symbols, which
is nonzero. Thus \(v^{\Lambda_{st}}=1\), contrary to genericity.
\end{proof}

\section{Duality of charts and currents}\label{sec:lim-dual}

In this section we compare the cluster charts of universal
$q$-Wronskians for Langlands-dual root data. The lengths of the
simple roots relate the exchange matrices and commutation forms
of the two word seeds. How far does this comparison extend to the
currents representing the cluster variables? In simply laced type,
an inverse interchange of the parameters identifies the free fields.
At a multiple bond we compare specific exchange coefficients by
replacing a target current with a product of source currents.
The comparison succeeds at a long root and fails at the adjacent
short root.

The table records the parameters for the different comparisons.
Here $r=\max_i d_i$ is the lacing number. In the first row
$\hbar>0$ denotes a numerical coupling with $v=e^{\pi i\hbar}$.
The second row recalls Section~\ref{sec:conf-screenings}.
The last two rows use independent multiplicative parameters.
\[
\begin{array}{c|c|c}
\text{objects}&\text{parameter change}&\text{comparison}\\\hline
\text{word charts}&\hbar^\vee=(r\hbar)^{-1}&\text{paired quantum mutations}\\
\text{conformal screenings}&\beta^\vee=r/\beta&\text{screening kernels}\\
\text{simply laced currents}&(q',t')=(t^{-1},q^{-1})&\text{free fields and coefficients}\\
\text{multiple-bond currents}&(q^\vee,t^\vee)=(t^{-1},q^{-r})&\text{long-root coefficients}
\end{array}
\]

\subsection{Langlands dual root data in the exchange matrices}

In this subsection we compare the exchange matrices and commutation
forms for the two root data by rescaling each simple-root direction
by its symmetrizer. The rescaling also relates the matrices after
mutation. For each finite root system we normalize the invariant
form by \((\alpha_i,\alpha_i)=2d_i\), with $d_i=1$ at a short root and
\(r=r^\vee=\max_i d_i\). The dual root datum has the transposed Cartan
matrix and symmetrizers \(d_i^\vee=r/d_i\). The two instances of a
positive braid word have the same color labels $i_s$. On the word positions,
\(D=\operatorname{diag}(d_{i_s})\), and \(D_{\rm mut}\) is its restriction
to the mutable positions. We write $B$ for the extended exchange
matrix and $\Lambda$ for the quantum commutation form. Our convention
for based monomials is \(M(a)M(b)=v^{\Lambda(a,b)/2}M(a+b)\).

\begin{theorem}[Dual word seeds]\label{ope-thm:matrix}
For the same positive braid word in the two root data, the initial seeds
and the seeds obtained by any common sequence of mutations satisfy
\begin{equation}\label{ope-eq:dual}
 B^\vee=D B D_{\rm mut}^{-1},\qquad
 \Lambda^\vee=rD^{-1}\Lambda D^{-1}.
\end{equation}
On the mutable positions the first formula reads
$B_{\rm prin}^\vee=-B_{\rm prin}^{\mathsf T}$.
For any such pair of seeds with nonzero commutation form, one
rescaling of the formal logarithmic parameter matches all
commutation exponents if and
only if $d_{i_s}d_{i_t}$ is constant on pairs with
$\Lambda_{st}\ne0$.
\end{theorem}

\begin{proof}
The predecessor and successor entries of the word exchange matrix join positions of the same color. Interlacing intervals of different colors contribute a signed Cartan entry \(c_{i_s i_t}\). Its transpose changes it by \(d_{i_s}/d_{i_t}\), with the signs unchanged \cite[Appendix~A.2]{lim-Bi}. This proves the first formula. We write \(w_{\le s}=s_{i_1}\cdots s_{i_s}\) for the prefix Weyl group element. For \(s<t\), the word form is
\[
 \Lambda_{st}=\big((1-w_{\le s})\omega_{i_s},(1+w_{\le t})\omega_{i_t}\big).
\]
On the same real vector space, the dual simple roots are represented by \(\alpha_i/d_i\), the dual weights by \(\omega_i/d_i\), and the dual form by \(r(\ ,\ )\). The Weyl group acts by the same reflections. Substituting gives the second formula.

Matrix mutation commutes with positive diagonal conjugation, since both the linear terms and the products of positive and negative parts acquire the same row and column factors. For the commutation form, the matrix \(E\) acting on the monomial exponents satisfies \(E^\vee=DED^{-1}\). Thus \((E^\vee)^{\mathsf T}\Lambda^\vee E^\vee=rD^{-1}(E^{\mathsf T}\Lambda E)D^{-1}\). This proves the formulas for every common sequence of mutations.

For each nonzero pairing the ratio of the dual exponent to the original exponent is \(r/(d_{i_s}d_{i_t})\), which proves the criterion.
\end{proof}

We illustrate this criterion with the longest word \(ijij\) in \(B_2\). Here \(w_0=-1\) and \(w_{\le3}\omega_i=w_0\omega_i\) since the last reflection fixes \(\omega_i\). Formula~\eqref{qjet-eq:lambda} makes positions three and four commute with the whole seed. Its only nonzero pairing is between positions one and two, of different lengths, so the two skew forms agree on this seed. The exchange matrices still distinguish the two root data.

\subsubsection{A common quantum dilogarithm for paired mutations}

In this subsubsection we use the noncompact quantum dilogarithm
to implement both mutations by the same conjugation in a
meromorphic difference algebra. This is the modular double
construction \cite{FaddeevDouble} in the setting of dual
cluster varieties \cite{FG}. For $\hbar>0$, the parameter
$v=e^{\pi i\hbar}$ and the Weyl logarithms $u_s$ with
$[u_s,u_t]=\pi i\hbar\Lambda_{st}$ determine the dual data
\begin{equation}\label{ope-eq:modular}
 \hbar^\vee=\frac1{r\hbar},\qquad v^\vee=e^{\pi i\hbar^\vee},\qquad
 u_s^\vee=\frac{u_s}{\hbar d_{i_s}} .
\end{equation}
They satisfy $[u_s^\vee,u_t^\vee]=\pi i\hbar^\vee\Lambda^\vee_{st}$,
so exponentiating gives the dual quantum torus. For column $b_k$
of $B$ we put $Z_k=b_k\cdot u$ and $d_k=d_{i_k}$, and similarly
for the dual data.

We compare the two mutations in a single algebra of difference
operators with meromorphic coefficients. For real exponents $c$
the Weyl symbols $M(c)=\exp(c\cdot u)$ satisfy
\[
 M(c)M(c')=e^{\pi\mathrm i\hbar\Lambda(c,c')/2}M(c+c'),
 \qquad M(sb_k)=e^{sZ_k}.
\]
We choose a linear complement to $\mathbb R b_k$ in the real
exponent space and form finite sums of its Weyl symbols with
meromorphic coefficients in $Z_k$. Multiplication uses the Weyl
law and the translation rule
\[
 f(Z_k)M(c)=M(c)f\bigl(Z_k+\pi\mathrm i\hbar\Lambda(b_k,c)\bigr).
\]
The translations add under addition of exponents, so this rule
is compatible with the Weyl law. Both quantum tori lie in this
algebra. The conjugation below is an identity in it and requires
no choice of Hilbert-space domain.

The noncompact quantum dilogarithm in the normalization of
\cite{FG} satisfies the two identities
\[
 \Phi_\tau(Z+2\pi\mathrm i\tau)
   =(1+e^{\pi\mathrm i\tau}e^Z)\Phi_\tau(Z),\qquad
 \Phi_\tau(Z)=\Phi_{1/\tau}(Z/\tau),\qquad \tau>0.
\]
The first identity gives the same rational conjugation formula as
the difference equation for the formal series $\Psi_Q$ in
Proposition~\ref{quant:dilog-conjugation}, now with
$Q=e^{\pi i\tau}$ and $y=e^Z$. The second allows us to use one
meromorphic function for the two tori \cite[Proposition~4.2]{FG}.

\begin{theorem}[A common conjugation for dual mutations]\label{ope-thm:modular}
For $\hbar>0$ and the paired Weyl logarithms of \eqref{ope-eq:modular},
the two word mutations at $k$ admit a common conjugation in
the meromorphic difference algebra defined above. After their
respective monomial changes of coordinates, both mutations are
given by conjugation with
\[
 \Phi_{\hbar d_k}(Z_k)=\Phi_{\hbar^\vee d_k^\vee}(Z_k^\vee).
\]
For positive numerical couplings $\beta=1/\hbar$ and
$\beta^\vee=1/\hbar^\vee$ this gives $\beta^\vee=r/\beta$,
as in Section~\ref{sec:conf-screenings}.
\end{theorem}

\begin{proof}
The dual column in \eqref{ope-eq:dual} gives
\[
 Z_k^\vee=\frac{Z_k}{\hbar d_k},\qquad
 (\hbar^\vee d_k^\vee)(\hbar d_k)=1.
\]
The monomial substitution using the negative part of \(b_k\) sends the mutated generator to \(M(a)\) with \(a=-e_k+[-b_k]_+\). On the scaled logarithms the dual monomial map has the same form by \eqref{ope-eq:dual}. The compatibility relation gives \(\Lambda(b_k,a)=-2d_k\) and \(\Lambda(b_k,e_s)=0\) for \(s\ne k\).

Here $\tau=\hbar d_k$ is the parameter of the quantum dilogarithm
at vertex $k$.

The difference equation for \(\Phi_\tau\) yields
\begin{align*}
 \Phi_\tau(Z_k)^{-1}M(a)\Phi_\tau(Z_k)
   &=M(a)(1+e^{-\pi i\tau} e^{Z_k})\\
   &=M(a)+M(a+b_k),
\end{align*}
which is exactly the quantum exchange. The other generators commute with the conjugating function. The reciprocity identity \(\Phi_\tau(Z)=\Phi_{1/\tau}(Z/\tau)\) identifies this function with \(\Phi_{\hbar^\vee d_k^\vee}(Z_k^\vee)\). It therefore effects both exchanges. By
Theorem~\ref{ope-thm:matrix} the same calculation applies
after any common sequence of mutations.
\end{proof}

Theorem~\ref{ope-thm:modular} applies to the charts for positive
braid words of \(\g\) and \(\g^\vee\) on the \(q=1\) branch.

\subsubsection{A power map at a root of unity}

In this subsubsection we specialize the two quantum tori
algebraically. At the chosen root of unity the intermediate
quantum binomial coefficients vanish, so taking the appropriate
powers of the cluster variables commutes with mutation.

\begin{proposition}\label{ope-prop:frob}
We choose $v_0$ such that $v_0^2$ has order $r$ and set
$p_0=v_0^r$, with $p_0^{1/2}=(v_0^{1/2})^r$. The assignment
\[
 M^\vee(c)\longmapsto M(rD^{-1}c)
\]
from the dual torus at $p_0$ to the torus at $v_0$ is compatible
with every paired mutation. It sends a dual cluster variable of
color $i$ to the $(r/d_i)$-th power of the corresponding variable.
For every mutable position $k$, the image of the dual exchange
monomial $M^\vee(b_k^\vee)$ is $M(b_k)^{r/d_{i_k}}$, which is
central in the specialized torus.
\end{proposition}

\begin{proof}
The exponent map is injective and transforms the pairing into \(r\Lambda^\vee\). Thus \(p_0=v_0^r\) makes the power map compatible with multiplication in the two quantum tori. In a mutation at \(k\), the two summands have commutation ratio \(v_0^{\pm 2d_k}\), a primitive \((r/d_k)\)-th root. The quantum binomial identity therefore eliminates all mixed terms in the \((r/d_k)\)-th power of their sum. Also \(rD^{-1}b_k^\vee=(r/d_k)b_k\), so both terms are precisely the images of the two dual summands.

The specialized quantum tori are twisted group algebras of free abelian lattices and hence domains. Mutated torus generators are defined in their fraction division rings by the usual two distinct exchange monomials. Thus the homomorphisms agree under the changes of torus generators and restrict to the cluster algebras generated inside these specialized division rings. Centrality follows from \(\Lambda(b_k,e_j)=2d_k\delta_{kj}\). Since \(p_0\) can be \(-1\), multiplication in the dual quantum torus uses the stated square-root convention.
\end{proof}
Section~\ref{sec:lim-rootunity} examines centrality for the images
of the fundamental generators themselves.

\subsection{Folding the classical charts of the \texorpdfstring{\(t=1\)}{t=1} branch}
\label{ope-sec:fold}

The comparison of word charts on the $q=1$ branch uses the two
finite root data directly. In nonsimply laced type the $t=1$
branch uses the simply laced group $\widetilde G$. In this
subsection we fold its charts after classical specialization by
restricting to the connected fixed-point subgroup
$G_0=(\widetilde G^\varsigma)^\circ$ of the pinning-preserving
diagram automorphism $\varsigma$.
We calculate the resulting bracket in the root normalization of
\(G_0\). In the convention of the companion paper~\cite{CW},
\(G_0\) has type \(\g^\vee\). In these foldings,
the simple reflections in an orbit $O_i$ commute, and we write
\(n_i=|O_i|\). Each fixed-group simple reflection lifts to the product
of the reflections in its orbit. A reduced word for the longest
element of the Weyl group of \(G_0\) lifts to a reduced word
for the longest element of the Weyl group of \(\widetilde G\)
\cite[Corollary~2.5]{lim-JO}, since the latter element is fixed
by \(\varsigma\). The same replacement lifts every positive braid word
formed by repeating that longest-element word.

\begin{proposition}[Classical folding and the Poisson bracket]\label{ope-prop:fold}
For a word formed by repeating a reduced word for the longest
element of the Weyl group of $G_0$, we denote by $\operatorname{res}$
the restriction of the lifted classical jet chart to the fixed locus.
The normalized prefix minors in each orbit block restrict to the
same $G_0$-minor. On the seeds paired by the positive-braid folding
theorem \cite[Theorems~6.4 and~8.18]{lim-JO}, restriction of cluster
variables realizes the classical folding map of type $\g^\vee$.

For invariant lifts $F,H$ of functions $f,h$ on the fixed locus,
the Bott--Samelson brackets in the short-root normalization satisfy
\[
 \operatorname{res}\{F,H\}_{\widetilde G}=\frac1r\{f,h\}_{G_0}.
\]
\end{proposition}

\begin{proof}
Each occurrence of the simple reflection indexed by \(i\) lifts
to a block of commuting reflections indexed by \(O_i\). All root
coordinates in this block restrict to a common value \(x\). The
product of the corresponding factors \(x_a(x)\dot s_a\) is the
pinned simple factor of \(G_0\). For the prefix minor of ambient
weight \(\omega_a\), \(a\in O_i\), all factors following \(a\)
in the same block fix the highest vector of weight \(\omega_a\).
We may therefore extend the prefix to the end of the block. The
highest weight restricts to the fundamental weight of \(G_0\)
indexed by \(i\), since its pairing with
\(\sum_{b\in O_j}\alpha_b^\vee\) is \(\delta_{ij}\). The matrix
coefficient restricts to the corresponding minor of \(G_0\).
With compatible scalar normalizations of the two seeds, this
identifies the initial variables within each block of lifted
positions.

The positive-braid folding theorem extends this identification of
initial variables to the entire classical algebra and to every pair of
seeds covered by the theorem \cite[Theorems~6.4 and 8.18]{lim-JO}. It applies here because the orbit Cartan entry is the sum of the ambient row entries over \(O_i\) against a fixed column in \(O_j\), which is the fixed-group Cartan matrix.

For the Poisson bracket, we lift each minor to the average over
the corresponding block of positions. The ambient Poisson structure is invariant
under \(\varsigma\). At a fixed point, the differential of an
invariant function that vanishes on the fixed locus annihilates
the invariant tangent space. Its value on any tangent vector
equals its value on the group average of that vector, hence is
zero. The bracket of two invariant lifts is therefore independent
of the lifts after restriction.

In the word formula for \(\Lambda\) we may extend both prefixes to
the ends of their blocks, as above. Averaging the pairings replaces
the weights by \(n_i^{-1}\sum_{a\in O_i}\omega_a\), the fundamental
weights of the fixed group in the invariant space. The restricted
ambient form gives the simple roots squared lengths \(2/n_i\).
Multiplication by \(r=\max_i n_i\) gives the asserted short-root
normalization, so the restricted bracket carries a factor \(1/r\).
\end{proof}

The pinned principal triple is invariant under $\varsigma$ and
is principal in the fixed group. For an invariant oper, uniqueness
of the normalized solution in Lemma~\ref{qjet:transport} makes
$S(z)$ invariant. Gauss decomposition and projection onto principal
$\mathfrak{sl}_2$-isotypic summands are equivariant. Thus the jet
coordinates of Section~\ref{sec:lim-jets} restrict to those of $G_0$
on the commutative special fiber.

The folding of \(A_3\) to \(C_2\) shows why this identification fails on generic quantum tori. We use the prefix \((1,3,2,1)\) of the lifted longest-element word. Positions 1 and 2 form the block corresponding to the orbit \(\{1,3\}\). The word form gives \(\Lambda_{1,4}=1\) and \(\Lambda_{2,4}=-1\), by pairing \(\alpha_1\) and \(\alpha_3\) with \((1+w_{\le4})\omega_1\). Identifying the two invertible variables would force \(v=v^{-1}\) through their commutations with the fourth variable. This illustrates why Proposition~\ref{ope-prop:fold} is applied after the commutative specialization.

\subsection{The simply laced free-field isomorphism under \texorpdfstring{$(q,t)\mapsto(t^{-1},q^{-1})$}{(q,t) to (1/t,1/q)}}

In this subsection we construct the generic free-field isomorphism
in simply laced type. We first match the nonzero-mode brackets
and then specify the isomorphism on zero modes and screening
charges. Its action on zero modes determines the change of Fock
momentum. We keep $q,t$ independent in the rational oscillator
identities and put $p=q/t$. For translations and spectral powers
we choose logarithms as in Section~\ref{sec:screenings} and write
$\beta=\log t/\log q$. In simply laced type $e^{\gamma Q_i}$
denotes the translation $E_{\gamma\beta\alpha_i}$, whereas
$Q_i^\pm$ denote screening residues. We use primes for the second
realization and compatible logarithms in the substitution
\begin{equation}\label{swap-eq:par}
 (q',t')=(t^{-1},q^{-1}),\qquad
 p'=p,\qquad \beta'=\beta^{-1}.
\end{equation}
Under the direct swap $(q',t')=(t,q)$ the primed torus parameter
$q'=t$ is the inverse of the unprimed parameter $t^{-1}$. The
presentations are then related by the bar anti-isomorphism, which
fixes based monomials and reverses multiplication. The inverse
interchange \eqref{swap-eq:par} gives the same torus
parameter $q'=t^{-1}$ on the $q'=1$ and $t=1$ branches.

\begin{lemma}\label{swap-lem:swap}
In simply laced type the assignment
\[
 a'_i[n]\longmapsto a_i[n]\quad(n\ne0),\qquad
 a'_i[0]\longmapsto -a_i[0]/\beta,\qquad
 e^{\gamma Q'_i}\longmapsto e^{-\gamma Q_i/\beta}
\]
defines an isomorphism $\mathcal D$ from the primed free-field
realization to the unprimed one after \eqref{swap-eq:par}.
It identifies the primed Fock module of momentum $\mu$ with the
unprimed module of momentum $-\beta\mu$ and satisfies
\[
 \mathcal D(Y'_i(z))=Y_i(z),\qquad
 \mathcal D(A'_i(z))=A_i(z),\qquad
 \mathcal D(S_i^{\pm\prime}(z))=S_i^\mp(z).
\]
\end{lemma}

\begin{proof}
For types $A$, $D$, and $E$, the deformed Cartan matrix is
\((p^n+p^{-n})\delta_{ij}-I_{ij}\) on mode \(n\), where \(I\) is
the adjacency matrix of the Dynkin diagram. It is preserved by \eqref{swap-eq:par}. The two
factors \(q^n-q^{-n}\) and \(t^n-t^{-n}\) of the oscillator
commutator are exchanged with two minus signs. Thus the nonzero-mode
commutators, and the linear change between roots and weights, are
preserved.

For the zero modes, \([a_i[0],e^{\gamma Q_j}]
=\gamma\beta C_{ij}e^{\gamma Q_j}\), where \(C\) is the finite
Cartan matrix. Scaling both the zero mode and the charge by
\(-1/\beta\) gives the primed constant \(\gamma\beta'C_{ij}\).
The weight zero mode scales by the same factor as the root zero
mode. In \(Y'_i(z)\) the scalar prefactor is $(p')^{-2(\rho,\omega_i)}$, where $\rho$ is half
the sum of the positive roots, and
\((q')^{2y'_i[0]}\) maps to \(t^{2y_i[0]/\beta}=q^{2y_i[0]}\).
The same calculation applies to \(A'_i(z)\).

The exponent in \(S_i^{+\prime}\) has denominator
\((q')^n-(q')^{-n}=-(t^n-t^{-n})\). Its charge and zero-mode
factors then give exactly \(S_i^-\). For \(S_i^{-\prime}\), the corresponding identities are
\((t')^n-(t')^{-n}=-(q^n-q^{-n})\) and \(\beta'=1/\beta\).
These checks use the screening and zero-mode conventions of
\cite[(3.1)--(3.12)]{FR}. The free-field isomorphism $\mathcal D$
preserves the weighted degree of polynomials
and pairs the Fock module of primed momentum \(\mu\) with the
unprimed module of momentum \(-\beta\mu\). In particular it
intertwines the two screening-kernel conditions coefficientwise.
\end{proof}

\subsection{Current coefficients and paired exchanges}

In this subsection we compare two consequences of the free-field
isomorphism. First we show that it identifies regular string
products and all Laurent coefficients of their exchanges. We then
construct paired sections for the discrete quantum cluster exchanges.

We use the doubly screened fields $T_i$ of
Theorem~\ref{loc:fundamental-existence}\textup{(1)} and their
primed counterparts $T'_i$. By part~\textup{(2)} these fields
are regular on the $t=1$ and $q'=1$ branches, respectively.
We use them before any corrections of part~\textup{(3)}.
We write $\mathcal N[F_1(z_1),\ldots,F_s(z_s)]$ for the ordered
operator product divided by the contractions of the reference
monomials. For the fundamental fields these are the highest
exponentials.
The arguments remain independent until the prescribed regular
evaluation or Laurent coefficient extraction.

\begin{lemma}\label{swap-lem:germ}
In simply laced type $\mathcal D(T'_i(z))=T_i(z)$.
For paired inputs at independent arguments, $\mathcal D$ commutes
with normalization by highest-monomial contractions, spectral
differentiation, regular evaluation and Laurent coefficient
extraction. We substitute \eqref{swap-eq:par} in both the extraction
point and the local coordinate.
\end{lemma}

\begin{proof}
We first compare the fundamental fields by their dominant terms.
By Lemma~\ref{swap-lem:swap}, the primed $Q_j^-$ equation from
$\F'_0$ to $\F'_{\alpha_j}$ becomes the $Q_j^+$ equation from
$\F_0$ to $\F_{-\beta\alpha_j}$, since $d_j=1$. Hence the finite
normal symbol
\[
               H(z)=\mathcal D(T'_i(z))-T_i(z)
\]
satisfies all the intertwiner equations of
Lemma~\ref{qsc:dominant}. Its two highest terms cancel, since
$\mathcal D(Y'_i(z))=Y_i(z)$ and both coefficients are one.

For the other terms, the substitution
$(q')^a(t')^{-b}=q^bt^{-a}$ interchanges the two indices of
each root factor. Thus the $t=1$ projection of the transformed
root counts is the $q'=1$ projection of the primed counts, with
the variable renamed. By Proposition~\ref{qsc:primitives}, every
remaining term on either side has nonnegative, nonzero projected
inverse-root counts.

In such a projection the least left endpoint and the greatest
right endpoint of the inverse-root intervals are distinct. Each
carries a negative weight exponent from the inverse roots, since
their positive entries lie strictly inside their intervals. The
single factor $Y_i(z)$ can cancel at most one of these extremes.
The polynomial in logarithmic derivatives does not affect the
exponent array. Thus $\Pi_{\rm dom}H=0$, and
Lemma~\ref{qsc:dominant} gives $H=0$.

For products, Lemma~\ref{swap-lem:swap} preserves the splitting
into positive and negative modes and hence the contractions of
ordered weight and root exponentials. Spectral differentiation
preserves these identities. In particular, $\mathcal D$ commutes
with division by the highest-monomial contractions. At independent
arguments each oscillator coefficient of the resulting normalized
product is rational in the spectral variables. Regular evaluation
and Laurent coefficient extraction therefore commute with
$\mathcal D$ when both the point and the local coordinate are
transformed by \eqref{swap-eq:par}. The same argument applies with
paired external fields at independent arguments and to any fixed
ordered sequence of these operations.
\end{proof}

\begin{lemma}[Regular strings and their poles under parameter interchange]
\label{swap:lem:strings}
Under \eqref{swap-eq:par}, the map $\mathcal D$ identifies the
strings for the primed \(q'=1\) branch of spacing $(t')^{-2}$ with the strings
for the unprimed \(t=1\) branch of spacing $q^2$ formed by the same normalized regular prescription.
It identifies their regular values and principal-part coefficients
at every length. For starts $X$ and $\xi(t')^{-2}X$ the pole at
$\xi=(q')^2=t^{-2}$ has ratio of starts $p^2$ and local coordinate
$1-\xi/(q')^2$. The assertion includes paired external inputs at
independent arguments with the normalizations and coordinates of
Lemma~\ref{swap-lem:germ}.
\end{lemma}
\begin{proof}
For \(k\geq1\), the unprimed string is
\[
 K^{+}_{i,k}(X)=
 \mathcal N[T_i(X),T_i(q^2 X),\ldots,T_i(q^{2(k-1)} X)],
 \qquad K^{+}_{i,0}=1.
\]
The string for the \(q'=1\) branch in the primed realization has \((t')^{-2}\)
in place of \(q^2\). This is the independently prescribed regular
string of Section~\ref{sec:exchange}. The tuples of spectral arguments agree
by \eqref{swap-eq:par}. Regularity and equality of the strings then
follow from Lemma~\ref{swap-lem:germ}. In the paired string product,
the relative displacement \(\xi\) remains free, so the first primed
argument in the second string is \(\xi(t')^{-2}X\). Its regular
restriction at \(\xi=1\) gives the union and intersection
strings. At $\xi=(q')^2$ the ratio of starts is
$(q')^2(t')^{-2}=p^2$, and the neighbor strings start at
$(q'/t')X=pX$. Thus the arguments, the local coordinate and the
normalization agree under $\mathcal D$. The compared
fields in this step are the regular strings and the residue of
their actual operator product expansion, so the equality includes every logarithmic-derivative contribution.
For the finite universal $q$-Wronskian charts, the grid of assigned spectral indices for the primed \(q'=1\) branch
\((q')^{j\bmod 2}(t')^{-j}X\) has image
\(t^{-(j\bmod 2)}q^jX\) under the parameter substitution.
Their reductions give the same labeled spectral grid.
\end{proof}

\begin{lemma}[Equivariance of the screened sections]
\label{swap:lem:sections}
Under \eqref{swap-eq:par}, the projections of
Theorem~\ref{atlas:thm:main} satisfy
$\pi_+(\mathcal D W')=\pi'_-(W')$ for every field $W'$ in the
domain of the primed projection. There are paired integral sections
such that
\[
 \mathcal D\bigl(\sigma'_-(f)\bigr)=\sigma_+(f)
\]
for every $f\in\mathcal K_{v,R}$, where $R$ denotes the common
coefficient ring after identifying the two branch completions. These identities persist on the
allowed rational localizations and under paired changes of
spectral-argument assignment.
\end{lemma}
\begin{proof}
A spectral index $k$ on the $t=1$ branch gives the same argument
$q^ka=(t')^{-k}a$ as on the $q'=1$ branch, with the remaining
argument $a$ fixed. In simply laced type one has
\(\ell_i=\nu_i=1\) on both sides and the same parameter
\(v=t^{-1}=q'\). The two Cartan matrices determined by the spectral indices are the
same. The formula for the skew form in
Section~\ref{sec:minor-kernels} uses the same inverse Cartan
series in the reversed spectral labels on both sides. For each simple root, \eqref{atlas:eq:Omega}
and the corresponding root monomials identify the screening
subalgebras on the two branches.
Their intersections therefore give the same algebra $\mathcal K_v$,
with identical seeds for each positive braid word.

We next compare the projections. Since $\ell_i=1$, both sides
use the same complement in Lemma~\ref{atlas:lem:split}. For
each color it contains the weight generators at indices $0,1$
that belong to the chosen spectral component.
The substitution \eqref{swap-eq:par} interchanges the numerator
factors in \eqref{atlas:eq:J} and fixes the denominator factors.
The leading factors in \eqref{atlas:eq:J0} agree because the
spectral index and $v$ agree. The substitution thus
preserves each of the forms $L$ and $B$ on pairs containing a
root. Both forms vanish on pairs of complement vectors. Hence
\eqref{atlas:eq:gauges} identifies the changes of symbols
$\SymbolChange$, including their Taylor action on logarithmic
derivatives. Finally, $\rho$ retains the same indices and sets
the same positive-order derivatives to zero. It follows that $\pi_+\mathcal D=\pi'_-$.

To construct the paired sections we use one ordered basis of
the common discrete algebra. For each basis word we match the
remaining spectral arguments and the order of extraction in
Lemma~\ref{atlas:lem:extract}. Lemma~\ref{swap-lem:germ} identifies
the normalized products at independent arguments. After the
common change of symbols, each Laurent-polynomial extraction and
evaluation commutes with $\mathcal D$, as does the inverse change
of symbols. The normalizing power of $v$ in
\eqref{atlas:eq:section-proj} is the same on both sides. Hence
\[
                       \mathcal D\,\sigma'_-(f)=\sigma_+(f)
\]
on the basis and therefore on the common algebra by linearity. The product
formula and Ore localizations in Theorem~\ref{atlas:thm:main} give
equality of the polynomial exchanges and rational mutation maps.
For new paired assignments with sections \(\widetilde\sigma_+\) and
\(\widetilde\sigma'_-\), the transition maps are
\(\widetilde\sigma_+\pi_+\) and \(\widetilde\sigma'_-\pi'_-\),
respectively. These maps preserve the equality under \(\mathcal D\).

In the formal comparison \(q'=1\) corresponds to \(t=1\), so the
sections reduce to the same classical simply laced universal
$q$-Wronskian charts. Lemma~\ref{swap-lem:germ} gives the
operator comparison for each pair of regular evaluations or local Laurent coefficient extractions at the prescribed arguments and scalar normalization.
\end{proof}

\begin{theorem}[Simply laced currents and exchanges]\label{swap-thm:ADE}
For the same positive braid word in simply laced type we pair the
$t=1$ and $q'=1$ branches of the universal $q$-Wronskian
construction by \eqref{swap-eq:par}. The free-field isomorphism
$\mathcal D$ identifies their prescribed string coefficients and
quantum cluster exchanges as follows.
\begin{enumerate}
\item \textup{\textbf{Operator coefficients.}}
At every length $\mathcal D$ sends the primed string of spacing
$(t')^{-2}$ to the unprimed string of spacing $q^2$. It identifies
the regular values and all Laurent coefficients of their exchanges,
with extraction points, local coordinates, normalizations and
external insertions paired as in Lemmas~\ref{swap-lem:germ}
and~\ref{swap:lem:strings}.
\item \textup{\textbf{Cluster exchanges.}}
For every finite quantum cluster exchange we can choose integral
sections satisfying $\mathcal D\sigma'_-=\sigma_+$. If prescribed
representatives on one side satisfy the basis, projection and
common-scale conditions of Corollary~\ref{atlas:cor:retention},
the paired sections can retain them and their images on the other
side. For representatives obtained by regular coefficient extraction
we use the same prescription with the paired spectral normalizations.
\end{enumerate}
\end{theorem}

\begin{proof}
Lemma~\ref{swap:lem:strings} gives the independently prescribed
current coefficients. Lemma~\ref{swap:lem:sections} identifies
the products in the discrete algebras, their finite exchanges, and
their rational mutation maps.
For prescribed representatives we apply
Corollary~\ref{atlas:cor:retention} on one side and use
$\mathcal D$ to identify the sections. Lemma~\ref{swap-lem:germ}
then identifies the two extraction prescriptions.
\end{proof}

\begin{remark}\label{swap:rem:finite-parts}
Equality with a finite part chosen at different spectral arguments
requires a separate calculation. For example, if a type-$A$
representative is obtained from a pole of a $p$-spaced pair,
\eqref{swap-eq:par} applies both to the arguments and to the local
coordinate at the pole. For two factors of the same color, the
pole separation $p^{-2}$ and the regular spacing $q^2$ are
generically distinct even up to inversion. The highest normally
ordered terms thus have different relative arguments even after
a common translation and reordering.
\end{remark}

On the conformal path \(q=e^\varepsilon\), \(t=e^{\beta\varepsilon}\),
\eqref{swap-eq:par} has \(\varepsilon'=-\beta\varepsilon\) and
\(\beta'=\beta^{-1}\). If \(\widetilde a_i[n]=a_i[n]/(q-q^{-1})\)
for \(n\ne0\), then
\[
 \mathcal D(\widetilde a'_i[n])=
 -\frac{q-q^{-1}}{t-t^{-1}}\widetilde a_i[n].
\]
Its leading map is \(-1/\beta\) on the simply laced conformal
oscillators, with the corresponding zero-mode action from
Lemma~\ref{swap-lem:swap}. The conformal coefficients of the paired
operator product expansions at independent spectral arguments are therefore compared by the free-field
isomorphism of Section~\ref{sec:conf-screenings} whenever the coefficients are defined
in the scaled local coordinates. In higher orders the change
$\varepsilon'=-\beta\varepsilon$ must also be included.

\subsection{Comparison at a long simple root}
\label{long:sec:comparison}

In this subsection we pass to root systems with a multiple bond.
Our rule replaces each fundamental current of the target by a
normalized product of source currents. We ask whether this
replacement commutes with taking the regular value and the first
polar coefficient of a string exchange. We can first extract the
coefficient in the target and then replace its fields, or we can
replace the input fields and then extract the same coefficient.

At a long source root each input current is replaced by a single
current. A short neighbor in the output is replaced by several
shifted currents, so the order of their spectral restrictions
matters.

In the normalization of \cite[\S3.1]{FR}, the fundamental fields
\(T_j(z)\) of \(\W_{q,t}(\g)\) have highest exponential \(Y_j(z)\).
We use the finite normally ordered expressions with root
derivatives of Theorem~\ref{loc:fundamental-existence}\textup{(1)} and the
coefficientwise rational products of Section~\ref{sec:rational}.
We denote by \(\mathcal N\) the product at independent spectral arguments divided by the
pairwise contractions of its highest exponentials. Inserting a
Laurent coefficient into a new product requires adjusting this
normalization to the new highest monomials.
We take $q,t$ algebraically independent.

\textbf{Dual parameters and substitution by products.} The source symmetrizers \(d_j\) have short-root value \(1\), with \(r=\max_j d_j\) and \(m_j=r/d_j\).
The target is the finite coroot diagram with these \(m_j\) as
symmetrizers and parameters
\begin{equation}\label{long-eq:par}
 (q^\vee,t^\vee)=(t^{-1},q^{-r}).
\end{equation}
For a normalized product in target fields, with the arguments initially
independent, the field of color \(j\) at \(Z\) is replaced by the product
\begin{equation}\label{long-eq:block}
 T_j^\vee(Z)\ \longmapsto\
 \mathcal N\big[T_j(q_j^{1-m_j}Z),T_j(q_j^{3-m_j}Z),\ldots,
                   T_j(q_j^{m_j-1}Z)\big],\qquad q_j=q^{d_j}.
\end{equation}
In a product we keep the outer arguments independent and normalize
by all contractions of the highest monomials. Within a single
block of \eqref{long-eq:block} all fields have the same spectral
index on the $q=1$ branch. Lemma~\ref{ordinary:equal-depth}
therefore gives regularity of the full block. For $r=3$ two
adjacent short-root fields have argument ratio $q^2$. At generic
$q$ individual terms can have poles there. Their cancellation
in the sum can leave derivatives in the regular value. When we
subsequently specialize the outer arguments, regularity of the
product of blocks requires a separate check.

For a long simple root indexed by \(i\) in the source, the relevant parameters are
\[
  Q=q^{2r},\qquad \tau=t^{-2},\qquad b=q^r/t.
\]
We use the source strings $K_{j,k}$ of
Section~\ref{ex:sec:folded-fusion}. For every target color $j$
we write
\[
 K^\vee_{j,k}(Z)=\mathcal N[T^\vee_j(Z),T^\vee_j(\tau Z),
                   \ldots,T^\vee_j(\tau^{k-1}Z)],\qquad K^\vee_{j,0}=1 .
\]
The spacing $\tau=(q^\vee)^2=t^{-2}$ is common to all these
strings, including those at long target roots. In both systems
we compare the normalized products of two strings of color $i$
and length $k$ starting at $X$ and $\xi\tau X$. We take the
regular value at $\xi=1$ and the coefficient of $u^{-1}$ at
$\xi=Q$, where $u=1-\xi/Q$.

The source neighbor product is
\begin{equation}\label{long-eq:low}
 \mathcal N\big[K_{j,k}(q^\mu bX):
       j\sim i,\ \mu\in M_{ji}\big],\qquad
 M_{ji}=\{-c_{ji}-1,-c_{ji}-3,\ldots,1+c_{ji}\},
\end{equation}
and the target neighbor product is
$\mathcal N[K^\vee_{j,k}(bX):j\sim i]$. We will show that, before
external fields are inserted, the scalar multiplying each neighbor
product in the polar coefficient is
\begin{equation}\label{long-eq:scalar}
 C_{i,k}=(1-Q)(1-t^{2k})
          \frac{\prod_{a=1}^{k-1}(1-Q t^{2a})}
               {\prod_{a=1}^{k}(Q-t^{2a})}.
\end{equation}

\subsection{The two ordered products at a long root}

In this subsection we compute the target string coefficients from
the first pole of a fundamental pair. A successor contraction
vanishes on the pole of each interior pair. Bounds on the possible
pole arguments justify these cancellations in both orders and
leave only the terminal pole.

For the prescribed fundamental pair $T_i(A),T_i(B)$ we use
Proposition~\ref{ord:primitive-test}. At $B=p_i^2 A$, with
$p_i=q_i/t$, the coefficient of $(1-B/(p_i^2A))^{-1}$ is
\begin{equation}\label{long-eq:first}
 c_i\,\mathcal N[T_j(q^\mu p_i A):j\sim i,\ \mu\in M_{ji}],
 \qquad c_i=\frac{(q_i^2-1)(t^2-1)}{q_i^2-t^2}.
\end{equation}
An external fundamental current $T_h(Z)$ contributes the contraction
quotient $1$ for $h\ne i$. For $h=i$ its contribution is
\begin{equation}\label{long-eq:J}
 J_i(Z/(p_i A)),\qquad
 J_i(v)=\frac{(1-q_i t v)(1-q_i^{-1}t^{-1}v)}
              {(1-q_i t^{-1}v)(1-q_i^{-1}t v)} .
\end{equation}
For a list $S$ of insertions as in Section~\ref{ex:sec:folded-fusion}
the corresponding quotient is $\Gamma_i(p_i A;S)$, computed with the
exponents of the designated highest monomials.
The rational form of Theorem~\ref{ex:KR} supplies the source calculation, including \eqref{long-eq:scalar}.
For the target we use the following consequences of the fundamental-pair
pole tables.

\begin{lemma}\label{long-lem:band}
In types $B_n,C_n,F_4,G_2$ we write $B/A=q^at^{-g}$ for a pole
of the normalized pair $\mathcal N[T_i(A),T_j(B)]$. There are
no poles for $g=0$ or $g=1$. Every pole with $g>0$ has $a\ge2d_i$. For $j=i$ the
only pole with $g=2$ is the simple pole at $B/A=p_i^2$.
\end{lemma}

\begin{proof}
Proposition~\ref{ord:sheet-bounds} excludes $g=0$ and gives the
bound on $a$ for $g>0$. At $g=1$ a nonzero polar coefficient
would satisfy both screening equations by Lemma~\ref{qsc:principal}.
It is a finite rational expression with bounded pole orders at the
two parameter divisors. By Lemma~\ref{ord:two-axes} each exponential
whose finite weight has maximal height would therefore be dominant on the
$q=1$ branch. Lemma~\ref{ord:endpoints} places each inverse-root
interval inside $[0,1]$, whereas every such interval has length
two. Only the two highest terms could contribute, and their
normalized contraction is one.

For $g=2$ and $j=i$, the endpoint test leaves a single lowering
root in any nonhighest contribution to a dominant monomial.
As in the proof of Proposition~\ref{ord:primitive-test}, its
argument forces $B=p_i^2A$. That proposition gives the simple
pole and its coefficient \eqref{long-eq:first}.
\end{proof}

\begin{lemma}[String coefficients in the target for a long root of the source]
\label{long:lem:target-string}
For a long source root $i$ and $k\ge1$, the normalized target
product $\mathcal N[K^\vee_{i,k}(X),K^\vee_{i,k}(\xi\tau X)]$
has regular value
\[
 \mathcal N[K^\vee_{i,k+1}(X),K^\vee_{i,k-1}(\tau X)]
 \qquad\text{at }\xi=1.
\]
At $\xi=Q$ its coefficient of $(1-\xi/Q)^{-1}$ is
$C_{i,k}\mathcal N[K^\vee_{j,k}(bX):j\sim i]$.
If we insert target fundamental fields at independent arguments,
their contraction quotients agree with the corresponding source
quotients at every root center after \eqref{long-eq:block}.
\end{lemma}
\begin{proof}
For this short root in the target,
\eqref{long-eq:par} gives \(p_i^\vee=b\), \(c_i^\vee=c_i\),
and \(J_i^\vee=J_i\). The last equality is immediate from
\eqref{long-eq:J} on replacing \((q_i,t)\) by
\((t^{-1},q_i^{-1})\). Every target neighbor of this short
color has multiplicity one in \eqref{long-eq:first}.

In the target calculation, the arguments are
\[
 A_a=\tau^a X\quad(0\le a<k),\qquad
 B_s=\xi\tau^s X\quad(1\le s\le k).
\]
We first keep the $B_s$ independent. At $\xi=Q=(t^\vee)^{-2}$
the stationary arguments have a common $t^\vee$-exponent and
the moving arguments are two spectral indices away. Since $i$
is short in the target and $b^2=Q\tau$, Lemma~\ref{long-lem:band}
leaves only the pair divisors $B_{a+1}=b^2A_a$. As in
Lemma~\ref{ex:KRinterior}, we examine the interior pairs first.
For $a<k-1$ the residue inserts the neighbors at $bA_a$.
The stationary successor contributes
\(J_i(\tau/b)=J_i(q^{-r}t^{-1})=0\).
Its insertion and those of the other stationary factors are
regular because the neighbors are only one \(t^\vee\)-spectral index
away. The other denominators in \eqref{long-eq:J} are units when
the stationary factor is different from \(A_a\).
Cancellation of the corresponding prime factors leaves only the terminal pole.
This argument also applies with independent external fundamental fields.

At the terminal pole, the root center is \(R=b\tau^{k-1}X\). After taking
the residue of the fundamental pair, the scalar against the remaining factors is
\[
 \prod_{a=0}^{k-2}J_i(A_a/R)
 \prod_{s=1}^{k-1}J_i(\xi\tau^s X/R).
\]
For \(k=1\) both products are empty. For \(k\ge2\) the last
factor of the second product is \(J_i(q^rt(1-u))\). Its simple
zero at \(u=0\) cancels the first pole of the shortened two-string
product. The other factors are units. The spectral indices of the
neighbor fields in this residue differ by one from those of each
input string and agree with those of the neighbor fields produced
by the preceding residues. Lemma~\ref{long-lem:band} permits their joint
restriction. This gives the same recursion for the scalar
as on the source side, since it uses only \(b,\tau,Q,c_i,J_i\),
and the initial scalar is \(c_i\). It therefore gives
\eqref{long-eq:scalar} and one factor \(J_i\) against every
external field of color \(i\) at each of the \(k\) root centers.
At \(\xi=1\) the lists of actual arguments on the two sides of
the regular identity are the union and intersection of the
two strings, with their multiplicities. All target arguments
then have equal spectral indices. This proves the two target formulas.

\end{proof}

\subsection{Compatibility of the two restrictions in the long-root exchange}
\label{long-sec:rectangle}

In this subsection we compare the two orders of spectral
restriction at a short source neighbor. In the target coefficient,
substitution \eqref{long-eq:block} puts $r$ fields in each of $k$
rows. In the source coefficient \eqref{long-eq:low} these same
$rk$ arguments occur in $r$ strings of length $k$, one in each
column. To identify the resulting fields we must compare the
row-first and column-first restrictions.

We first justify reordering at independent arguments. After division
by the contractions of the highest monomials, the rational germs are invariant under
permutations of the independent factors. Indeed, after factoring
out the highest weight, each normally ordered exponential is a
product of root exponentials. A remaining elementary
cross-contraction has a Laurent-polynomial mode kernel invariant
under interchanging the fields or inverting all scalar shifts.
The coefficients at opposite shifts agree and their sum over
all shifts is zero. Thus inversion of the relative argument
leaves the finite binomial product unchanged.
The two claims about the mode kernel follow respectively
from the symmetry of the oscillator pairings in \cite[\S3.1]{FR}
and the factor \((q^n-q^{-n})(t^n-t^{-n})\), with the
reciprocal deformed Cartan factors. They also follow from \eqref{long-eq:J} and the expression of each
root monomial in the weight variables. Differentiating
the identity in independent arguments gives the same
statement for logarithmic derivatives already present in the fields.
This symmetry concerns the rational germ, before any choice of
radial expansion.

There is at most one short neighbor replaced by several fields in \eqref{long-eq:low}.
Its color is denoted by \(j\). Ignoring a common scale, its
\(r\) columns and \(k\) rows have spectral arguments
\[
 Z^0_{a,p}=q^{1-r+2a}\tau^p,\qquad
                  0\le a<r,\quad 0\le p<k .
\]
The column-first restriction fixes the vertical \(t^{-2}\)
ratios first, and the row-first restriction fixes the horizontal
\(q^2\) ratios first. Long neighbors represented by single fields at the row
centers can be included as external fields.
\Needspace{7\baselineskip}
For $r=k=2$ the array is, up to a common factor,
\[
 \begin{pmatrix}A&B\\ C&D\end{pmatrix}
    =\begin{pmatrix}A&q^2 A\\ t^{-2} A&q^2t^{-2}A\end{pmatrix}.
\]
The only candidate pole lies on the diagonal $D=q^2t^{-2}A$.
Its coefficient introduces the root center $R=(q/t)A$. The
other two entries give $B/R=qt$ and $C/R=q^{-1}t^{-1}$, both
zeros of $J_j$ in \eqref{long-eq:J}. Fixing the first row
forces the first zero, and fixing the first column forces the
second. We now examine the same cancellation in a general array.

\begin{lemma}[Pair divisors through the rectangular configuration]
\label{long:lem:rectangle-divisors}
The candidate pair divisors through the rectangle are the simple
divisors attached to edges $(a,p)\to(a+1,p+1)$. They form independent
local coordinates after one base coordinate per diagonal path is added.
Every neighbor field appearing in these pair residues is regular
against the remaining original factors and the other neighbor
fields in the residues at this configuration.
\end{lemma}
\begin{proof}
For an edge $e:(a,p)\to(a+1,p+1)$ we use the local equation
\begin{equation}\label{long-eq:delta}
 \delta_e=1-\frac{Z_{a+1,p+1}}{q^2t^{-2}Z_{a,p}} .
\end{equation}
For a ratio $q^{a'}t^{-g}$ with $g>0$, the only positive $q$-exponents
across columns are $a'=2$ and, when $r=3$, $a'=4$.
Proposition~\ref{ord:sheet-bounds} excludes $a'=4$ for a short pair
in $G_2$ and forces $g=2$ when $a'=2$ for a short pair. It also
excludes $g=0$. Thus \eqref{long-eq:delta} lists all candidate
divisors, and the poles are simple by Lemma~\ref{long-lem:band}.
Since the edges on the positions form disjoint diagonal paths, one
base coordinate on each path suffices to recover all positions
by solving \eqref{long-eq:delta} successively. In particular the
\(\delta_e\)'s are independent local coordinates.

The root argument introduced by extracting the residue along
the divisor indexed by \(e\) is \(R_e=(q/t)Z_{a,p}\).
The two other factors of its elementary square,
\((a+1,p)\) and \((a,p+1)\), each give a simple zero of
the quotient \eqref{long-eq:J} at their prescribed arguments. They
have ratios \(qt\) and \(q^{-1}t^{-1}\) to \(R_e\).
No other original factor can give a pole of this quotient
at the rectangle. Indeed the two denominator equalities
require exactly one of the removed endpoints of \(e\).

The neighbor fields produced by the residues introduce no further
pair poles. Indeed, a nonzero polar coefficient would have a
maximal-height exponential with dominant $t=1$ projection, by
Lemmas~\ref{qsc:principal} and~\ref{ord:two-axes}. The two highest
terms have normalized contraction one, so such a pole would
require a nonempty collection of inverse-root intervals. By
Lemma~\ref{ord:endpoints} these must fit between the two input
indices, with the prescribed colors at the endpoints.

For $r=2$ the absolute difference of the $q$-indices is one
against a short-root factor and zero against another produced
field or a long neighbor at a row center. Even the shortest
interval has width two. For $r=3$ the new long-root field has
separation at most three from a short-root factor and at most
two from another produced long-root field. At the long endpoint
an interval of width six would be required. This also rules out
poles after further disjoint extractions, since each new argument
is still given by the same formula for $R_e$.
\end{proof}

\begin{lemma}[Regular row and column restrictions]
\label{long:lem:rectangle-regular}
The column-first and row-first restrictions of the product at the rectangular array
are regular in their remaining scales, also with independent
external insertions.
\end{lemma}
\begin{proof}
For the row-first restriction we evaluate the full normalized
product in the earlier row, keeping the other arguments
independent. In particular, for $r=3$ the cancellations within
that row precede the next restriction. On the divisor of the edge
$(a,p)\to(a+1,p+1)$ the factor at $(a+1,p)$ contributes a zero
of \eqref{long-eq:J}. By Lemma~\ref{long:lem:rectangle-divisors}
the neighbor fields produced by the residue are regular against
the fixed row. The residue therefore vanishes at the generic point
of the candidate divisor. Its defining prime factor divides the
numerator before we restrict the remaining rows, so the cancellation
persists at intersections.

For the column-first restriction we fix the earlier column and
use the other companion of the same diagonal, at $(a,p+1)$.
It supplies the second zero of \eqref{long-eq:J} and gives the
same divisibility with the remaining arguments independent.
The argument applies with external fields at independent arguments.
\end{proof}

A curve through the rectangle is \emph{transverse} if every
$\delta_e$ of \eqref{long-eq:delta} vanishes to order one. For
example, multiplying column $a$ by $1+c_a h$, with
$c_a\ne c_{a+1}$ for adjacent columns, preserves all vertical
ratios and gives a transverse curve. Scaling the rows with
distinct adjacent coefficients gives such a curve for the
row-first restriction.

\begin{lemma}[Vanishing of terms containing extracted poles]
\label{long:lem:rectangle-polar}
We take Laurent projections in the independent coordinates
$\delta_e$ of \eqref{long-eq:delta}, holding one base argument
fixed on each diagonal path during projection. Along any transverse
curve through the rectangle, every term containing an extracted
pole tends to zero. This holds coefficientwise for the normally
ordered fields with finitely many logarithmic derivatives and
with external fields at independent spectral arguments.
\end{lemma}
\begin{proof}
For each edge $e$ the Laurent projection $P_e$ takes the
coefficient of $\delta_e^{-1}$, extends it constantly in $\delta_e$
and divides it by $\delta_e$. The projections commute. The regular
part of a product $F$ is $\prod_e(1-P_e)F$. Expanding this product
expresses $F$ as its regular part plus an alternating sum of
$\prod_{e\in S}P_eF$ over nonempty sets $S$ of edges.

After each extraction we keep the analytic contraction quotients
as factors and apply the same decomposition to the normalized
product of the remaining fields. This process terminates because
each extraction removes two original factors.

Only disjoint edges contribute. Indeed, if two edges share an
endpoint, extracting the first removes an input of the second.
The bounds above show that the field obtained by the first
extraction is regular with the remaining endpoint, so the second extraction gives zero.

We consider a term obtained by taking residues along the divisors
\(\delta_e=0\) for \(s>0\) pairwise disjoint edges \(e\). Each
edge has two companion factors in its square, each of which
contributes a zero of the contraction quotient unless an earlier
extraction has removed it. Two selected edges can interfere in
this way only when their starting squares share a side. In that
case each edge uses an endpoint of the other as a companion.
The first extraction still sees its companion. Only the later
one can lose that zero, so each adjacency costs at most one zero.

We form a graph whose vertices are these \(s\) edges. Two vertices
are joined when taking the residue for one edge can remove a
companion factor of the other.
This graph is a forest. For \(r=2\) it is a subgraph
of a path. For \(r=3\) it lies in a two-column ladder, where a
cycle would contain two horizontal rungs and both vertical
paths between them. The lower rung and the next step in the
opposite column would then share an endpoint, contradicting
the disjointness of the selected edges. A forest on $s$ vertices
has at most $s-1$ edges. Thus the analytic multiplier retains at
least $2s-(s-1)=s+1$ zeros counted with multiplicity.

In each final term the remaining normalized product is regular,
since we have separated off all its polar parts.
Evaluation at a pole coordinate equal to zero preserves vanishing
at the rectangle, since it fixes that point. The multiplier is
therefore $O(h^{s+1})$ along a transverse curve with parameter $h$,
whereas the product of the $s$ pole coordinates has order $s$.
The quotient is $O(h)$. This estimate applies coefficientwise,
including the logarithmic derivatives in the prescribed fields.
\end{proof}

\begin{lemma}\label{long-lem:rectangle}
The row-first and column-first restrictions to the array
\(Z^0_{a,p}\) give the same full normalized field. Both iterated restrictions are
regular in the remaining row or column scales. This remains
true with external fields at independent spectral arguments.
\end{lemma}

\begin{proof}
By Lemma~\ref{long:lem:rectangle-regular}, both restrictions are
regular. Along a transverse curve every term containing an extracted pole
vanishes by Lemma~\ref{long:lem:rectangle-polar}, so each restriction
has the value of the common regular part at the rectangle. This gives
the same value for both orders, with all retained external fields.
\end{proof}

The source and target calculations agree on the scalar and
the contraction quotient contributed by the external fields.
The rectangular restriction identifies the neighbor products
and retains all logarithmic derivatives in the fields. Together
these facts give the following comparison.

\begin{theorem}[Exchange coefficients at a long source root]\label{long-thm:compare}
In types $B_n,C_n,F_4,G_2$ we consider a long source root $i$
and a length $k\ge1$. With the parameters \eqref{long-eq:par},
we put $\tau=t^{-2}$, $Q=q^{2r}$ and $b=q^r/t$.
For the two target strings of length $k$ starting at $X$ and
$\xi\tau X$, the substitution \eqref{long-eq:block} gives the
same field whether performed before or after either of the
following operations.
\begin{enumerate}
\item \textup{\textbf{Regular value.}}
At $\xi=1$ the common result is
$\mathcal N[K_{i,k+1}(X),K_{i,k-1}(\tau X)]$.
\item \textup{\textbf{Polar coefficient.}}
At $\xi=Q$ the coefficient of $u^{-1}$ in $u=1-\xi/Q$ is
$C_{i,k}$ of \eqref{long-eq:scalar} times the source neighbor
product \eqref{long-eq:low}, ordered by increasing $\mu$ when
an order is required. Before substitution the target neighbor
product is $\mathcal N[K^\vee_{j,k}(bX):j\sim i]$.
\end{enumerate}
Both comparisons hold with additional target fundamental fields
at independent arguments when we replace these fields by
\eqref{long-eq:block} as well. In the polar coefficient we include
the corresponding quotients of highest-monomial contractions at
every root center. All logarithmic derivatives in the prescribed
fields are retained.
\end{theorem}
\begin{proof}
The source coefficients are the rational string coefficients already
proved in Theorem~\ref{ex:KR}. Lemma~\ref{long:lem:target-string}
gives their target counterparts with the same scalar and contraction
quotients contributed by the external fields.

For the regular value, each input and output current of color $i$
is replaced by a single source current at the same argument.
For the pole, \eqref{long-eq:block} preserves the contraction
quotient from external fundamental fields. Indeed, an external
field of color $i$ becomes a single source field, and every other
color contributes $1$ to the quotient. The target neighbor fields
at $b\tau^a X$
expand to the source factors at \(q^\mu b\tau^a X\) in
\eqref{long-eq:low}. If a short neighbor occurs,
Lemma~\ref{long-lem:rectangle} identifies the two orders of
restriction. Otherwise all ratios on the grid are powers of \(t\),
and regularity there gives the same conclusion.
\end{proof}

\subsection{Failure of the substitution at the first pole of a short-root exchange}
\label{long-sec:failure}

At a long source root each target input was replaced by a
single source current. At the adjacent short root each of the
two target inputs becomes a block of $r$ source fields. In this
subsection we compare the coefficient extracted from these $2r$
factors with the field obtained by replacing the neighbors in
the target coefficient. We distinguish them by the exponents
of their weight monomials modulo shifted root exponents.

\textbf{Exponents of weight and root monomials.}
For this calculation $u,v$ are formal variables recording the
$q,t$ shifts only. The operator parameters remain generic.
We encode $Y_k(q^at^bZ)$ by $u^av^be_k$ in
$\mathscr L=\bigoplus_k\mathbb Z[u^{\pm1},v^{\pm1}]e_k$.
The submodule \(\mathscr Q\subset\mathscr L\) is generated
by the columns of \(C(u,v)\) in \eqref{quant:frkernel}. Its elements
are exactly the exponent arrays of products of integer powers of
shifted simple-root monomials. The common center \(Z\) is fixed.
Thus two monomials have the same exponent class precisely when
their exponents differ by an element of $\mathscr Q$.

\begin{lemma}[Exponent classes of Laurent coefficients]\label{long:coset}
For a product of fundamental fields at monomial shifts of $Z$,
we write $m\in\mathscr L$ for the sum of their highest exponents.
Every normally ordered exponential in a Laurent coefficient at
that configuration has exponent in $m+\mathscr Q$. The same
conclusion holds for successive coefficient extractions at the
specified shifts, with $m$ computed from the original input
factors evaluated at the final configuration.
\end{lemma}

\begin{proof}
Each summand of a fundamental field is its highest monomial times
a product of shifted roots, possibly multiplied by a polynomial in
Heisenberg modes and their derivatives. For fields obtained by fusion,
this property follows inductively by the same calculation, since the
ratio of the highest terms of the input product and the assigned
resulting expression is a root
monomial. Wick contraction multiplies normally ordered terms by scalars or
contracts their polynomial factors. Extracting a Laurent coefficient
also differentiates a moving normally ordered exponential. Each such derivative
is a polynomial in Heisenberg modes multiplying the same exponential
at the prescribed point. Thus contraction, restriction and extraction of Laurent coefficients preserve the stated coset.

To distinguish cosets we use the finite separation argument in
the proof of Lemma~\ref{app:sc-independent}. We need independence
of the normally ordered exponentials with distinct finite exponent
arrays over the polynomials in Heisenberg modes and their derivatives.
On the universal Fock module, the power sums of the creation
modes in each color determine the multiplicities at the distinct
spectral arguments by Vandermonde inversion. A sufficiently large
finite set of creation variables thus separates the arrays.
We restrict these variables to a line through a generic base point,
leaving the other variables as parameters. A generic direction gives
distinct exponential rates, and the choice of base point ensures
that no nonzero polynomial multiplier vanishes identically on the
line. Successive powers of the corresponding first-order
differential operators annihilate all but one exponential-polynomial
term at a time, proving independence. This argument applies to
each finite Laurent coefficient.
\end{proof}

We now apply the lemma to the first pole of the target pair at a
short source vertex $j$. We denote its long neighbor by $i$ and the
set of its short neighbors by $S_j$. The center $Z$ is the root
center of that pole. We write
$[m]_u=u^{m-1}+u^{m-3}+\cdots+u^{1-m}$.

Each input contributes $r$ factors with successive ratio $q^2$,
giving the sum $[r]_u$ of their shifts. The two block centers
relative to $Z$ are $(q^rt^{-r})^{\pm1}$. In the target coefficient
given by \eqref{long-eq:first} for the coroot datum, the long
source neighbor contributes $r$ factors with successive ratio
$t^2$, while each short neighbor becomes one $q^2$-spaced block.
Subtracting the resulting highest exponent from the input
exponent gives
\[
 D_j=[r]_u(u^rv^{-r}+u^{-r}v^r)e_j
       -[r]_v e_i-[r]_u\sum_{l\in S_j}e_l .
\]
To separate the two classes we evaluate the formal Cartan matrix
at a point where it has a positive left null vector.

\begin{lemma}[A functional on the exponent lattice]\label{long:lem:functional}
There is a $\mathbb Z$-linear functional $\ell:\mathscr L\to\mathbb C$
with $\ell(\mathscr Q)=0$ and $\ell(D_j)\in\mathbb R_{<0}$.
\end{lemma}
\begin{proof}
The matrix $A$ has off-diagonal entries $-c_{kl}$ and diagonal
zero. By Perron--Frobenius there are a
strictly positive vector \(w\) and a number \(x>0\) with
\(w^{\mathsf T}A=xw^{\mathsf T}\). The symmetrization of the finite
Cartan matrix is positive definite, so \(2I-A\) is similar to a
positive definite symmetric matrix and \(x<2\). A solution \(y\) of
\(y+y^{-1}=x\) defines the functional
\(\ell(f)=w^{\mathsf T}f(1,y)\) on formal exponent arrays.
Since \(C(1,y)=xI-A\), one has \(\ell(\mathscr Q)=0\).
This evaluation concerns only the formal monomial labels in \(\mathscr L\).
The operator coefficients throughout the proof are at generic
parameters.

Evaluating the three contributions to $D_j$ gives
\[
 \ell(D_j)=r(y^r+y^{-r})w_j-[r]_y w_i-r\sum_{l\in S_j}w_l.
\]
The \(j\)th column gives
\(xw_j=w_i+\sum_{l\in S_j}w_l\), so \(w_i\le xw_j\).
Using \(y^2+y^{-2}=x^2-2\) and \(y^3+y^{-3}=x^3-3x\) gives
\[
 \ell(D_j)=
 \begin{cases}
  (x-2)\bigl(2(x+1)w_j-w_i\bigr),&r=2,\\
  (x^2-4)\bigl(3xw_j-w_i\bigr),&r=3 .
 \end{cases}
\]
Both numbers are strictly negative. The two highest exponent arrays
therefore represent different cosets of \(\mathscr Q\).

\end{proof}

\begin{theorem}[Failure at the short end of a multiple bond]\label{long-thm:failure}
For generic $q,t$ in types $B_n,C_n,F_4,G_2$, substitution
\eqref{long-eq:block} does not commute with taking the first
simple-pole coefficient of the length-one target exchange at a
short source vertex $j$ incident to the multiple bond.
The substituted target coefficient is nonzero. The coefficient
extracted after substitution is either zero or supported in a
different class in $\mathscr L/\mathscr Q$.
\end{theorem}

\begin{proof}
We first verify that the neighbor product in the substituted target
coefficient is regular at the specified arguments. Within a short
block the indices coincide, so Lemma~\ref{ordinary:equal-depth}
applies. Ratios between long factors are powers of $t$, which
Proposition~\ref{ord:sheet-bounds} excludes as poles. For $r=2$
a mixed pair differs by one spectral index, so
Lemma~\ref{long-lem:band} excludes a pole. For $r=3$ there is
no other short neighbor. By Lemma~\ref{ex:context-regular} these
pairwise cancellations persist in the product at independent
arguments. Thus the corresponding denominator factors cancel
before the simultaneous restriction.

After normalization by the highest-monomial contractions the highest
term of this product has coefficient one. The target scalar at its
first pole is nonzero. Lemma~\ref{long:lem:functional} separates
the highest exponents of the substituted input and output products.
By Lemma~\ref{long:coset} every exponential in each coefficient
stays in its respective class. Thus the coefficient extracted from
the input cannot contain the highest exponential of the output.
\end{proof}

\begin{example}\label{long:rank-two-obstruction}
For this matrix calculation only we order the vertices as
(short, long). The subsequent pole calculation uses the current
labels of Section~\ref{qsc:types-and-nodes}, with vertex $2$ short
in \eqref{loc:eq:B2-spinor}. For $r=2,3$ we obtain $x=\sqrt r$,
$w=(1,x)$ and
\[
 C(1,y)=\begin{pmatrix}x&-r\\-1&x\end{pmatrix},
 \qquad (1,x)C(1,y)=(0,x^2-r)=(0,0).
\]
Thus every shifted root monomial has zero exponent pairing. The choices are
\(y=e^{\pi\mathrm i/4}\) in \(B_2\) and
\(y=e^{\pi\mathrm i/6}\) in \(G_2\). In both cases \(y^r+y^{-r}=0\).
The two values of the pairing on \(D_j\) are \(-2\) and
\(-2\sqrt3\), respectively.
In these two types we can say more. The substituted input product
is regular at the first target pole, so its polar coefficient there
is zero.
\end{example}

\begin{proof}[Pole calculation for Example~\ref{long:rank-two-obstruction}]
In $G_2$ the only pole of the product of two short-root currents
at spectral index six is $q^{12}t^{-6}$
\cite[(A.37)]{bp}. At the target first pole, the ratios across
the two blocks have form \(q^a t^{-6}\), with
\(a=2,4,6,8,10\). All cross pairs are regular.
In $B_2$ a candidate pole requires a cancellation. The four
arguments are $A,q^2A,q^{-2}B,B$, with $B=q^6t^{-4}A$.
Of the four terms of the short current, only
\(Y_2(t^4q^{-6}B)^{-1}\) has a single negative short weight at
spectral index four. The outermost-root criterion therefore
leaves only the simple pole of the outer pair \((A,B)\).
Its residue is scalar because the unit is its only dominant
monomial. The product of the highest
weight monomials of this pair equals the product of
\(A_2(qt^{-1}A), A_1(q^3t^{-2}A), A_2(q^5t^{-3}A)\), as
one sees by cancelling the two intermediate weight factors
in each color.

Against the external field at \(q^2A\) the first root contributes
\(J_2(qt)=0\), and the other short-root factor is regular. The
second external field contributes a further zero
\(J_2(q^{-1}t^{-1})\). Since the scalar residue acquires no
poles from either external field, the candidate outer pole cancels.

\end{proof}

\begin{proposition}\label{long:spinor-regular}
For the short vertex of \(B_n\) the substituted input product is
regular at the target first pole, for every \(n\ge2\).
\end{proposition}
\begin{proof}
The case \(n=2\) was proved above. For \(n>2\), a subset
in the spinor formula \eqref{loc:eq:Bn-spinor} has indicators
$\varepsilon_1,\ldots,\varepsilon_n$. Its exponent at long color
$a$ is $\varepsilon_{a+1}-\varepsilon_a$ and its short exponent
is $1-2\varepsilon_n$.
A dominant residue against an earlier short highest monomial
requires a single negative short-weight factor and no negative long-weight
factor. Hence the last \(k\) indicators are one and the rest
are zero. The short denominator is at \(q^{2-4k}t^{2k}B\).
At spectral index four only \(k=2\) contributes, at
\(B=q^6t^{-4}A\). The remaining positive weight factor has
color \(n-2\) and argument \(R_0=q^3t^{-2}A\). There is only
one root factor responsible for the pole, so the residue is simple. The dominant-monomial
criterion of Appendix~\ref{sec:fundamental} identifies the
residue, up to its nonzero scalar, with \(T_{n-2}(R_0)\).

For the four arguments in Example~\ref{long:rank-two-obstruction},
the two external fields differ by two spectral indices from
the output. If a long input of color $a$ is earlier and a spinor
is later, a negative weight factor of color $a$ occurs precisely
at a descent $\varepsilon_a=1$, $\varepsilon_{a+1}=0$.
With $u_a=\sum_{h=1}^a\varepsilon_h$ as in \eqref{loc:eq:Bn-spinor},
its relative $t$-degree is $n-a+2u_a\ge n-a+2$. If the spinor
is earlier, the first negative short weight in the vector alphabet
has degree $n+1$. The least shift among the $a$ positions of a
long column is $1-a$,
by the column formula \cite[(36)]{Assakaf}. Thus both mixed
orders have first possible positive relative spectral index at least \(n-a+2\).
For \(a=n-2\) this is four. The field obtained by the residue extraction is regular
with both external fields. The quotient of the highest terms of the
input product and the resulting expression is the same three-root monomial as in rank two, now
with colors \(n,n-1,n\). The zero contributed by an external field on the outer
divisor cancels its pole, proving the assertion.
\end{proof}

\begin{corollary}\label{long:cor:forced}
In $B_2$ and $G_2$ we consider assignments of target fundamental
fields to source expressions at \eqref{long-eq:par}, extended
to normalized products at independent arguments by the prescription
of Section~\ref{long:sec:comparison}. If the target field paired
with the long source root maps to the long source current with
its spectral normalization fixed, preservation of the first
long-root pole coefficient forces \eqref{long-eq:block} on the
other color. At generic \(q,t\), no such assignment preserves
the coefficients at the first poles of both colors.
\end{corollary}
\begin{proof}
At the first long-root pole there is only one target neighbor
field. Since the nonzero scalars agree, the comparison forces
the image of that field to be the source product in
\eqref{long-eq:block} at the prescribed center. The center is
arbitrary, so this determines the assignment on the entire
neighboring current. Theorem~\ref{long-thm:failure} then applies.
\end{proof}

\subsection{An obstruction in the deformed Cartan matrix}

In this subsection we detect an obstruction to matching both root and
weight modes at a multiple bond. The test uses a ratio that is
invariant under diagonal rescaling. For a fixed $n\ne0$ we
compare the matrices at $q^n,t^n$ and at $(q^\vee)^n,(t^\vee)^n$.
In this calculation alone we abbreviate $q^n,t^n$ by $q,t$.
In the relation
\(a=C^{\mathsf T}y\), the deformed Cartan matrix \(C\) has diagonal
entries \(q_i/t+t/q_i\). The off-diagonal entries across a mixed
bond, with long color \(l\) and short color \(s\), have product
\([r]_q=(q^r-q^{-r})/(q-q^{-1})\).

\begin{proposition}\label{long:prop:diagonal}
At a fixed nonzero mode number, each weight mode and each
root mode may be multiplied by its own nonzero scalar, which
may depend on the mode number and the parameters. For generic
parameters related by \eqref{long-eq:par}, no such rescaling
preserves \(a=C^{\mathsf T}y\) at both vertices of a multiple bond.
\end{proposition}
\begin{proof}
Diagonal left and right multiplication preserve
\(\dfrac{C_{ls}C_{sl}}{C_{ll}C_{ss}}\).
The long source diagonal agrees with the corresponding
target diagonal. The remaining equality of invariants
would require
\[
 \frac{[r]_q}{q/t+t/q}
  =\frac{[r]_t}{q^r/t^r+t^r/q^r}.
\]
After cross multiplication, the coefficients of \(t^r\)
are \([r]_q q^{-r}\) and \(q^{-1}\), respectively.
Their difference is \(q^{-3}+q^{-5}+\cdots+q^{1-2r}\),
which is nonzero for generic \(q\) and \(r>1\).
\end{proof}

The two obstructions at a multiple bond concern different
operations. Theorem~\ref{long-thm:failure} concerns the effect of
the shifted products \eqref{long-eq:block} on a local exchange
coefficient. Proposition~\ref{long:prop:diagonal} shows that
under \eqref{long-eq:par} no separate rescalings of the
individual modes identify the two systems of root and weight
modes simultaneously. The existence of a more general
isomorphism is a separate question. For the broader duality
problems we refer to \cite{FR} and \cite[Section~5]{lim-AFO}.

\subsection{A charged field at an independent spectral argument}

The preceding comparisons concern neutral currents. In this
subsection we ask how a charged insertion changes the polar
coefficients of a screened product. We first compute the effect
of the insertion at a single pole and then compare the resulting
coefficients under $\mathcal D$ in simply laced type.

The coefficients of a normally ordered charged vertex $V(w)$
map the Fock module $\mathcal F_\mu$ to $\mathcal F_\nu$.
We specify its Wick contractions and keep $w$ independent of
the arguments in the screened product. We write $G(u)$ for the
normalized product near a pole, $\mathcal I(u)$ for insertion of
$V(w)$ by Wick's rule and $\chi(u)$ for the change of scalar
normalization. We assume that $A(u)=\chi(u)\mathcal I(u)$ is
analytic at the pole as a linear map on the coefficient space in
question.

In a local coordinate $\zeta$ vanishing at the pole, the operator
$\operatorname{pp}_\zeta$ retains the negative Laurent powers.
Since an analytic insertion takes a regular term to a regular term,
we have
\[
 \operatorname{pp}_{\zeta}\bigl[\chi(u)\mathcal I(u)G(u)\bigr]
 =
 \operatorname{pp}_{\zeta}\bigl[\chi(u)\mathcal I(u)\operatorname{pp}_{\zeta} G(u)\bigr].
\]
More explicitly, if $A(u)=\sum_{a\ge0}A_a\zeta^a$ and
$G(u)=\sum_{j\ge-m}G_j\zeta^j$, then
\[
 [\zeta^{-b}]\,A(u)G(u)
   =\sum_{a=0}^{m-b}A_a(G_{-b-a}),\qquad 1\le b\le m .
\]
At a simple pole the new coefficient is $A_0(G_{-1})$. A common
scalar contraction can be factored out when it is the same on all
contributing terms. The inserted field still acts between the two
Fock sectors. At a double pole the residue also involves the first
Taylor coefficient and equals $A_0(G_{-1})+A_1(G_{-2})$.

In simply laced type, Lemma~\ref{swap-lem:swap} identifies the
primed sectors of momenta $\mu,\nu$ with the unprimed sectors of
momenta $-\beta\mu,-\beta\nu$. Conjugating the vertex by these
identifications carries any screening intertwining equations it
satisfies to the corresponding equations with the two families
interchanged. For the paired Wick contractions and normalizations,
$\mathcal D$ preserves the principal-part identity under
\eqref{swap-eq:par} and commutes with each prescribed formal
residue, by the coefficient argument of Lemma~\ref{swap-lem:germ}.
Identifying a braid or exchange matrix of integrated intertwiners
also requires a choice of contours and a normalization of each
intertwiner \cite{lim-AFO}.

We now return to the power map of Proposition~\ref{ope-prop:frob}
and ask what its specialization means for the fundamental currents
themselves.

\section{Twisted \texorpdfstring{$t$}{t}-characters and current products at a root of unity}\label{sec:lim-rootunity}

In this section we consider a nonsimply laced root system of lacing
number $r$. We specialize $q$ to $q_0=e^{\pi\mathrm i/r}$ and keep
$t$ generic. At this value of $q$ the long weight fields and the
products of short weight fields over complete rotation orbits are
central in the neutral oscillator algebra.
Central elements at roots of unity were studied for the deformed
Virasoro algebra in \cite{BProots} and in higher rank in
\cite[\S5]{bp}. We ask which specialized currents can be expressed
in these central fields and which twisted characters they represent.

We first establish the joint regularity needed to specialize products
of currents. We then identify fundamental twisted $t$-characters and
study the first long-root exchange. A moving pole reaches the evaluation
point in this exchange. We compute its contribution explicitly in
type $B_2$. Finally, we ask whether the power map on the quantum torus
realizes multiplication in the same center.

The character comparison covers every fundamental color in $B_n$
and $G_2$ and both endpoints of $C_n$. The exchange comparison
covers the first long-root exchange in $B_n$ and $G_2$. Interior
$C_n$ colors, type $F_4$, and longer coincident strings require
additional coefficient calculations.

\subsection{The regularity of specialized products}

In this subsection we establish when parameter specialization
commutes with evaluation of the spectral arguments. Products of
individually regular fields can acquire a vanishing denominator at
coincident arguments. We check cancellation of the relevant pair
divisors with the arguments independent before forming the central
products. As usual, $d_j=1$ at a short root and $d_j=r$ at a long root.

Here a \emph{twisted $t$-character} is the $q$-character of a
finite-dimensional representation of the relevant twisted quantum
affine algebra, with its quantum parameter denoted by $t$, as in
\cite[Section~3.1]{lim-FH}. It is a Laurent polynomial in the
$\ell$-weight variables $Z_{j,a}$ whose coefficients are their
multiplicities. Its parameter $t$ is the parameter left unspecialized in
the current algebra.
At generic $q,t$ the fundamental field $T_j(z)$ intertwines both
families of screening operators and has highest term $Y_j(z)$.
We use the tableau and finite exponential
formulas of \cite{FR,Assakaf,bp}. The normalized ordered Wick
product is denoted by \(\mathcal N\). It is the product at independent spectral arguments divided by the
contraction of its designated highest terms. All symbols in Laurent
field expressions in this section are normally ordered.

\textbf{Central products of weight fields.} At a long node we specialize
the weight field directly, \(L_j(z)=Y_j(z)|_{q_0}\). At a short
node the rotation $z\mapsto q_0^2z$ has order $r$. We form $H_j$
by normal ordering the weight fields over this orbit. For the
screened currents we first normalize their ordered product at
generic $q$ and then specialize, obtaining $\mathcal C_j$ whenever
the specialization exists. Thus
\[
 H_j(z)=:\!\prod_{a=0}^{r-1}Y_j(q_0^{2a}z)\!:\bigg|_{q_0},
 \qquad
 \mathcal C_j(z)=
 \mathcal N[T_j(z),T_j(q^2z),\ldots,T_j(q^{2(r-1)}z)]\big|_{q_0}.
\]
A negative simple root of color \(j\) contracts with a
weight of the same color through
\begin{equation}\label{cycl-eq:j}
 J_j(v)=\frac{(1-q^{d_j}t v)(1-q^{-d_j}t^{-1}v)}
               {(1-q^{d_j}t^{-1}v)(1-q^{-d_j}t v)},
 \qquad J_j(v^{-1})=J_j(v).
\end{equation}
For different colors this contraction is one. We write two monomials as
$M=Y_i(X)U$ and $N=Y_k(w)V$ of two fundamental fields, where
$U$ and $V$ are products of inverse root fields. The
normalization divides out the contraction of the two highest
monomials \(Y_i(X)\) and \(Y_k(w)\).
By bilinearity the remaining scalar is the product of the contractions
of $Y_i(X)$ with $V$ and of $U$ with the whole of $N$.

The \(L_j\) and \(H_j\) are central in the neutral oscillator
algebra at \(q_0\). For a long node the factor
\(q^{d_j m}-q^{-d_j m}\) in the root--weight commutator vanishes
for every mode \(m\). For a short node the sum over rotations
in the logarithm of \(H_j\) contributes
\(\sum_{a=0}^{r-1}q_0^{-2am}\). Since \(q_0^2\) has order \(r\),
only modes with \(r\mid m\) survive, and the same commutator
factor vanishes on all of them. Thus by \eqref{quant:ay} the Fourier
coefficients of $L_j$ and $H_j$ commute with every root oscillator.
For $m\ne0$, the matrix $C(q_0^m,t^m)$ is invertible at generic $t$,
since the highest $t$-degree in its determinant comes from the
diagonal. The root oscillators therefore span the weight oscillators
in each nonzero mode. This proves centrality in the neutral algebra.
We interpret the rational Wick calculations coefficientwise in the
completed algebra.

For the normalized product of $T_i(X)$ and $T_i(w)$ we use the
length-one case of Theorem~\ref{ex:KR} on the $q=1$ branch at
generic parameters.
The first same-color pole, in the coordinate
\(u=1-w/(q^{2d_i}t^{-2}X)\), has coefficient
\begin{equation}\label{cycl-eq:generic}
 \frac{(q^{2d_i}-1)(t^2-1)}{q^{2d_i}-t^2}\,
 \mathcal N[T_j(q^\mu R):j\sim i,\ \mu\in
       \{m_{ji}-1,m_{ji}-3,\ldots,1-m_{ji}\}].
\end{equation}
Here \(R=q^{d_i}t^{-1}X\) and \(m_{ji}=-c_{ji}\).
For a pair of fundamental fields the regularity at ratios \(q^a\) follows from
Lemma~\ref{long-lem:band}. For external fields at independent arguments,
Lemma~\ref{ex:normal-cov} gives the principal part along the
pair divisor after Wick insertion and normalization by the
contractions of the highest monomials.

For simultaneous specialization we must distinguish two situations.
A pair pole may cancel in the sum while the arguments are still
independent. The first part of the following lemma then
applies to the full sum. If a moving pole reaches the
point of specialization, the second part applies to the remainder
after subtraction of its principal part.

\begin{lemma}\label{cycl:localization}
Here $F$ is an oscillator coefficient of a finite product of fundamental
fields normalized by the contractions of their highest monomials.
We consider two local situations.
\begin{enumerate}
\item We assume the fields are regular at $q=q_0$ and the prescribed
pair ratios there are roots of unity independent of $t$. For generic
$t$ each divisor $z_b/z_a=q^u t^v$ with $v\ne0$ misses this point.
If all pair divisors with $v=0$ cancel at independent arguments,
evaluation at the prescribed ratios commutes with specialization of $q$.
\item For a varying spectral ratio $\xi$ and a unit $Q(q)$ at $q_0$,
we set $\xi_0=Q(q_0)$. We assume that $F$ has no parameter pole at the generic
point of the fiber $q=q_0$ and its only spectral pole through
$(q_0,\xi_0)$ is simple along $u=1-\xi/Q(q)=0$.
If the coefficient $P(q)$ of $u^{-1}$ is regular at $q_0$, then
\[
 F(q,\xi)-\frac{P(q)}{1-\xi/Q(q)}
\]
is regular at $(q_0,\xi_0)$.
\end{enumerate}
\end{lemma}

\begin{proof}
For each oscillator coefficient we work in the Laurent polynomial
ring over \(\mathbb C(t)\) in \(q\) and the independent spectral
ratios, localized at the specified point. This ring is a unique
factorization domain. Wick contraction produces two kinds of
denominator factors, parameter factors and binomials in pair
ratios. If the principal part vanishes at the generic point of
a pair divisor, its entire denominator power cancels before
we specialize any other ratio. Regularity at the generic point
of \(q=q_0\) likewise cancels the factor \(q-q_0\). The remaining
denominator factors are units at the specified point.

For the second assertion we first subtract the given fraction.
Its coefficient in the transverse coordinate agrees with the
prescribed simple-pole coefficient, so this subtraction removes
the only nonunit spectral prime. The same argument now applies.
Both conclusions hold with additional fields at independent spectral
arguments under the same regularity hypotheses.
\end{proof}

\begin{proposition}\label{cycl-prop:root}
In the simply laced diagram used for folding, a long color indexes
an orbit of size $r$ and a short color a fixed vertex. We choose
adjacent representatives for adjacent long colors and identify
the weight variables by
\[
 L_i(a)\mapsto Z_{i,\eta_i a}\quad(i\text{ long}),\qquad
 H_j(a)\mapsto Z_{j,\theta_j a^r}\quad(j\text{ short}).
\]
The phases are opposite on equal-length edges and satisfy
$\theta_j=-\eta_i^r$ on each mixed edge with $i$ long and $j$ short.
Under this identification the long root symbols $A_i(a)|_{q_0}$
and the short root products
$:\!\prod_{\theta^r=1} A_j(\theta a)\!:\,|_{q_0}$
give the twisted affine root monomials in every nonsimply laced
finite type.
\end{proposition}

\begin{proof}
The long subdiagram is a chain or a singleton, so the required
representatives exist. Since the finite diagram is a tree, the
choice of one long phase determines all the others consistently.

For a long root the self factors are \(L_i(-a/t)L_i(-at)\).
The long neighbors contribute \(L_j(a)^{-1}\). At a short
neighbor the \(r\) shifted weights give
\(H_j(q_0^{r-1}a)^{-1}\). In the dual variables the self
root argument is \(B=-\eta_i a\). Its long neighbors have spectral value
\(B\), and its fixed neighbors have spectral value \(B^r\), since
\((q_0^{r-1})^r=(-1)^{r-1}\).
For a short root orbit the self factors are
\(H_i(q_0a/t)H_i(q_0^{-1}at)\).
Its short neighbors contribute \(H_j(a)^{-1}\), and each
long neighbor contributes \(\prod_{\xi^r=1}L_j(\xi a)^{-1}\).
The dual self argument is \(B=-\theta_i a^r\), with shifts
\(t^{\pm r}\). The other fixed nodes have spectral value \(B\),
and the long neighbors have the \(r\) spectral arguments above \(B\).
These are the images of the simply laced root monomials
under the folding of \cite[Section 8.1]{lim-H}.
\end{proof}

\subsection{Fundamental twisted \texorpdfstring{$t$}{t}-characters and the first long-root exchange}
In this subsection we identify the fundamental $t$-characters by
specializing the long-root currents directly and taking full
rotation products for short roots. The phases fix the highest
monomial and thus the spectral coordinate of each character. These
identifications also give the first long-root exchange in the
cases stated below.
\[
\begin{array}{c|c|c}
\text{source} &\text{twisted affine type}&\text{fundamental currents compared}\\
\hline
 B_n&A_{2n-1}^{(2)}&1,\ldots,n\\
 C_n&D_{n+1}^{(2)}&1,n\\
 G_2&D_4^{(3)}&\text{both simple roots}
\end{array}
\]
For $B_n$ the labels of $A_{2n-1}^{(2)}$ use
\begin{equation}\label{cycl-eq:bphase}
 L_j(a)\longleftrightarrow Z_{j,(-1)^{j-1}a}\quad (j<n),
 \qquad H_n(a)\longleftrightarrow Z_{n,-a^2}.
\end{equation}
For $C_n$ the labels of $D_{n+1}^{(2)}$ use
\begin{equation}\label{cycl-eq:cphase}
 H_j(a)\longleftrightarrow Z_{j,(-1)^{j-1}a^2}\quad(j<n),
 \qquad
 L_n(a)\longleftrightarrow Z_{n,(-\mathrm{i})^{-(n-1)}a}.
\end{equation}
In $G_2$, the short and long colors are denoted by $s,l$. In $D_4^{(3)}$,
color $1$ labels the orbit of the three outer nodes of $D_4$ under
triality and color $2$ the fixed central node. The phases are
\begin{equation}\label{cycl-eq:gphase}
 L_l(a)\longleftrightarrow Z_{1,a},\qquad
 H_s(a)\longleftrightarrow Z_{2,-a^3}.
\end{equation}

The character identifications use the folding theorem of
\cite[Theorem 8.1]{lim-H}. For an automorphism $\varsigma$ of order
$r$ of the simply laced Dynkin diagram, $j$ denotes an orbit
representative and also labels the corresponding folded vertex.
Here $Y_{\varsigma^a(j),b}$ is a Laurent variable in the simply laced
character ring. With $\omega=e^{2\pi\mathrm i/r}$, we set $\delta_j=1$
on an orbit of size $r$ and $\delta_j=r$ at a fixed vertex.
For the three foldings in the table the map
\[
 Y_{\varsigma^a(j),b}\longmapsto Z_{j,(\omega^a b)^{\delta_j}}
\]
takes each untwisted Kirillov--Reshetikhin $t$-character to the twisted
$t$-character whose highest monomial is the image of the untwisted
highest monomial. This holds at generic $t$ for every positive string
length. The constant phases account for the choices of representatives.

\begin{theorem}[Fundamental twisted $t$-characters]
\label{cycl-thm:b}\label{cycl-thm:c}\label{cycl-thm:g}
With the phases in \eqref{cycl-eq:bphase}--\eqref{cycl-eq:gphase},
the following fields give the fundamental twisted $t$-characters.
For a short color $j$, $\mathcal C_j$ denotes the ordered product
of $r$ currents with successive ratio $q^2$, normalized at generic
$q$ and then specialized at $q_0$.
\begin{enumerate}
\item For $B_n$, $n\ge2$, the fields $T_i(z)|_{q=\mathrm i}$,
$i<n$, and $\mathcal C_n(z)$ are the fundamental $t$-characters of
$A_{2n-1}^{(2)}$ with highest labels $Z_{i,(-1)^{i-1}z}$ and
$Z_{n,-z^2}$, respectively.
\item For $C_n$, $n\ge2$, all fundamental tableau fields are regular
at $q=\mathrm i$. The fields $\mathcal C_1(z)$ and
$T_n(z)|_{q=\mathrm i}$ are the vector and spinor $t$-characters of
$D_{n+1}^{(2)}$ with highest labels $Z_{1,z^2}$ and
$Z_{n,(-\mathrm i)^{-(n-1)}z}$.
\item For $G_2$, the specialization is $\zeta=e^{\pi\mathrm i/3}$. The fields
$T_l(z)|_{q=\zeta}$ and $\mathcal C_s(z)$ are the two fundamental
$t$-characters of $D_4^{(3)}$ with highest labels $Z_{1,z}$ and
$Z_{2,-z^3}$.
\end{enumerate}
\end{theorem}
\begin{proof}
For $B_n$ the spinor and long columns are treated in
Lemmas~\ref{cycl-lem:spinor-b} and~\ref{cycl-lem:long-b}.
In type $C_n$, Lemma~\ref{cycl-lem:long-c} proves regularity of
the column coefficients for every length and identifies the
length-$n$ character. Lemma~\ref{cycl-lem:vector-c} gives the
product at the short endpoint.
Lemmas~\ref{cycl-lem:short-g} and~\ref{cycl-lem:long-g}
treat the two triality cases. Each calculation keeps the exact
spectral arguments, so the highest monomial identifies the
target label with its prescribed shift.
\end{proof}

We also use the length-one twisted $T$-system
\cite[Theorem 4.2, Section 4.3]{lim-H}. The fundamental twisted $t$-character with highest monomial $Z_{i,a}$ is denoted by $\chi_i(a)$,
and the length-two $t$-character with highest
monomial $Z_{i,a}Z_{i,at^{-2}}$ by $\chi_{i,2}(a)$. In the long-root cases used here,
\[
 \chi_i(a)\chi_i(at^{-2})=\chi_{i,2}(a)+\mathcal N_i(a).
\]
For $A_{2n-1}^{(2)}$ and $i<n-1$, the neighbor term is
$\mathcal N_i(a)=\chi_{i-1}(at^{-1})\chi_{i+1}(at^{-1})$,
with $\chi_0=1$. At $i=n-1$ it is
$\chi_{n-2}(at^{-1})\chi_n(a^2t^{-2})$. For color $1$ of
$D_4^{(3)}$ it is $\mathcal N_1(a)=\chi_2(a^3t^{-3})$.

For a long color $i$ of $B_n$ or $G_2$ we have $d_i=r$. As
$q\to q_0$, the pole at $w=q^{2r}t^{-2}X$ approaches the point
$w=t^{-2}X$ where we evaluate the length-two current. The coefficient
in \eqref{cycl-eq:generic} vanishes in this limit. To see why the
pole still contributes, we keep the spectral ratio independent of
$q$ while subtracting the principal part.

\begin{theorem}[The first long-root exchange]\label{cycl-thm:exchange}
For a long color $i$ of $B_n$ or $G_2$ we write $(j,a)$ for the
corresponding twisted color and argument, namely
$(i,(-1)^{i-1}X)$ in $B_n$ and $(1,X)$ in $G_2$. With
$Q=q^{2r}$ and $\xi=w/(t^{-2}X)$, we set
\[
 F_i(q,\xi)=\mathcal N[T_i(X),T_i(w)],\qquad
 R_i(q,\xi)=F_i(q,\xi)-\frac{c_i(q)P_i(q)}{1-\xi/Q},
\]
where $c_i(q)$ and $P_i(q)$ are respectively the scalar and the
normalized neighbor product in \eqref{cycl-eq:generic}. The remainder
$R_i$ is regular at $(q_0,1)$ and
\[
 R_i(q_0,1)=\chi_j(a)\chi_j(at^{-2}),\qquad
 \left.\frac{c_i(q)P_i(q)}{1-Q^{-1}}\right|_{q=q_0}
      =-\mathcal N_j(a).
\]
At generic $q$ the evaluation of the full product at $\xi=1$
defines $K_{i,2}(X)=F_i(q,1)$. Its specialization is the length-two
twisted Kirillov--Reshetikhin $t$-character
\[
 \left.K_{i,2}(X)\right|_{q=q_0}
 =\chi_j(a)\chi_j(at^{-2})-\mathcal N_j(a)=\chi_{j,2}(a).
\]
The identities persist with additional fields inserted at independent
arguments, provided these fields are regular at $q_0$ and the additional
normalized contractions are regular at the indicated points. The
normalization includes the pairwise contractions of the
highest monomials of all factors in the product.
\end{theorem}

\begin{proof}
By Lemmas~\ref{cycl:lem:neighbor} and~\ref{cycl:lem:arriving} in
Appendix~\ref{cycl:app:long-exchange}, the displayed principal part
is the only one reaching $(q_0,1)$ and $P_i(q_0)=\mathcal N_j(a)$.
Lemma~\ref{cycl:localization}\textup{(2)} gives joint regularity
of the remainder $R_i$. At independent $\xi$ the principal part
vanishes on the fiber $q=q_0$, leaving the
product of the two central fields. Evaluating this product at $\xi=1$
gives the first identity. In the opposite order, the scalar
$c_i(q)/(1-Q^{-1})=Q(t^2-1)/(Q-t^2)$ tends to $-1$.
The twisted $T$-system now gives the last equality.
Appendix~\ref{cycl:app:long-exchange} also carries out the subtraction
in the presence of additional fields.
\end{proof}

\subsubsection{Normalization of the simple-pole coefficient in type \(B_2\)}
In this subsubsection we compute the long-root simple-pole
coefficient in $B_2$ after division by $1-q^{-4}$. Before
division its scalar has a simple zero at \(q=\mathrm i\).
After division six terms survive, involving the two opposite
short arguments. We label the long and short
nodes \(1,2\), respectively, and keep $t$ generic. The specialized
fields $L(a)=Y_1(a)\vert_{q=\mathrm i}$ and
$H(a)=:Y_2(a)Y_2(-a):\vert_{q=\mathrm i}$ lie in the central neutral
Heisenberg subalgebra. We use normal ordering for all field
products in the next formula.

\Needspace{6\baselineskip}
\begin{proposition}\label{cycl-prop:btwo}
We use the generic length-one relation associated with the $q=1$
branch. At the long node $1$ of $B_2$ the local coordinate is
$u_l=1-w/(q^4t^{-2}X)$. Dividing the coefficient of $u_l^{-1}$
by $1-q^{-4}$ before specializing at $q=\mathrm i$ gives
$-\mathcal C(z)$ with $z=\mathrm i\,t^{-1}X$, where
\[
\begin{split}
\mathcal C(z)={}&
 H(z)+\frac{L(-it z)L(it z)}{H(t^2z)}
 +\frac{L(-it z)}{L(it^3z)}
 +\frac{L(it z)}{L(-it^3z)}\\
 &+\frac{H(t^2z)}{L(-it^3z)L(it^3z)}
 +H(t^4z)^{-1}.
\end{split}
\]
Under \(H(a)\leftrightarrow Z_{2,-a^2}\) and
\(L(a)\leftrightarrow Z_{1,a}\), the field
$\mathcal C(z)=\mathcal C_2(z)$ is the fundamental twisted
$t$-character of the six-dimensional representation of $A_3^{(2)}$
in \cite[Section~3.4]{lim-FH}. Its highest monomial is
$Z_{2,-z^2}=Z_{2,t^{-2}X^2}$.
\end{proposition}

\begin{proof}
At generic parameters, the formula for the first pole of the exchange associated with the \(q=1\) branch in Section~\ref{sec:exchange}
identifies the coefficient with
\[
 \frac{(q^4-1)(t^2-1)}{q^4-t^2}
 \mathcal N[T_2(q^{-1}R),T_2(qR)],\qquad R=q^2t^{-1}X .
\]
This is the product of two short-root fields in the long-root pole coefficient, also
appearing in the rank-two current relations \cite[(A.24), (A.25)]{bp}.
Dividing the scalar by \(1-q^{-4}\) gives
\(q^4(t^2-1)/(q^4-t^2)\), with value \(-1\) at \(q=\mathrm i\).
It remains to specialize the regular two-field output at the
indicated spectral arguments.

By Lemma~\ref{cycl:lem:B2-pairs}, precisely four diagonal and
two middle off-diagonal pairs survive, each with coefficient
one. Multiplying these six terms by $-1$ gives the normalized
simple-pole coefficient. The phase substitution in
\eqref{cycl-eq:bphase} identifies $\mathcal C(z)$ with the indicated
fundamental twisted $t$-character.
\end{proof}

\subsection{The obstruction to a central realization of the power map in type \texorpdfstring{$B_3$}{B3}}

In this subsection we test the quantum-torus power map against
multiplication in the specialized neutral Heisenberg center. At
\(v_0=q_0\), the map in Proposition~\ref{ope-prop:frob} sends the
dual based monomial of exponent $a$ to the based monomial of
exponent \(rD^{-1}a\). Here $D$ is the diagonal matrix of
symmetrizers on the seed positions and the dual parameter is
\(v_0^r\). Quantum binomial cancellation makes the power map compatible
with paired mutations. To identify this map with the central current
products, the specialized torus commutation factors must
also agree with those of usual multiplication in the neutral oscillator
algebra.

\begin{proposition}\label{cycl-prop:obstruction}
In type $B_3$ at $v_0=q_0$, the image of the quantum-torus power
map of Proposition~\ref{ope-prop:frob} admits no unital algebra
homomorphism into the neutral Heisenberg center over $\C$.
\end{proposition}
\begin{proof}
We denote by \(i,j\) the two adjacent long nodes of \(B_3\).
The prefix \(ij\) extends to a reduced word for the longest
element. Repeating that word makes both positions mutable.
At the first two positions the word commutation form pairs
\((1-s_i)\omega_i=\alpha_i\) with \((1+s_i s_j)\omega_j\).
Since $s_i s_j\omega_j=\omega_j-\alpha_j-\alpha_i$, we have
$\Lambda_{12}=(\alpha_i,\alpha_j)=-2$.

Both coordinates have exponent \(r/d_i=r/d_j=1\), so at
\(v_0=\mathrm{i}\) their commutation factor is \(v_0^{-2}=-1\).
In the corresponding seed for the dual root datum the form
has entry \(-1\) and the
parameter is \(-1\), giving the same factor. The two invertible
coordinates therefore anticommute. If their images belonged to
the neutral center, they would also commute, forcing twice their
product to vanish. This contradicts invertibility in characteristic
zero. Rescaling either coordinate by a nonzero scalar leaves the
commutation factor unchanged.
\end{proof}

Thus the power map at $v_0=q_0$ cannot in general identify the two
multiplications, even in the cases where Theorems~\ref{cycl-thm:b}
and~\ref{cycl-thm:exchange} identify the characters.
The conformal screening isomorphism and the generic long-root
coefficient comparison use the parameter changes of
Section~\ref{sec:lim-dual}.

\appendix

\section{Fundamental fields in the finite root systems}\label{sec:fundamental}
In this appendix we construct the fields $T_i$ of
Theorem~\ref{loc:fundamental-existence}(1) and prove the support
bounds of Proposition~\ref{qsc:primitives}. We control the exponents
under both spectral projections. The character identification here
is at $t=1$. Appendix~\ref{app:screening-jet-test} shows that
the same fields are regular at $q=1$ and their reductions generate
the classical kernel there under shifts and differentiation.
We start with the
derivative-free fields of \cite[Theorem~4 and Section~5.2]{Assakaf}
and obtain the remaining fields from residues at end vertices and
from products of spinor and exceptional fields. The regularity
estimates allow division by the scalar normalization at
$t=1$. The support bounds then identify the limiting fields with
fundamental characters, which are the Miura pullbacks of the
Steinberg coordinates. We keep the spectral arguments independent
until taking the residues. The Taylor expansion of the Wick
formula in Proposition~\ref{p:wick} accounts for derivatives in
the inputs. Appendix~\ref{app:fundamental-residues} gives the
details for the exceptional residues.

The fundamental fields constructed here intertwine both $Q_i^+$
and $Q_i^-$ for every $i$. In a calculation confined to color $i$
we check the equations only for that root. For the classical
specialization at $t=1$ we use the $Q^+$ equations.

Throughout this appendix $D=z\partial_z$ and $\varepsilon=\log t$, with $q$ generic.
Each constructed representative has highest term $Y_i$ with
coefficient one and no derivatives, followed by finitely many
monomials obtained by simple-root lowering at shifted spectral
arguments, with polynomial derivative factors. A product of
logarithmic derivatives $D^{r_\nu}\log A_{i_\nu}$ has
\emph{total derivative degree} $j=\sum_\nu r_\nu$, and its
coefficient is $O(\varepsilon^j)$. Working with derivatives of
$\log A_i$ keeps the Laurent support finite. Starting instead
with derivatives of $\log Y_i$ and expressing them in terms of
roots would require the inverse Cartan matrix. Its rational
entries can have infinite Laurent expansions.

For each color, the parameters are $p_i=q_i/t$ and $P_i=p_i^2$.
The scalar contraction and its residue factor are
\[
 S_i(u)=\frac{(1-q_i^2u)(1-t^{-2}u)}{(1-u)(1-P_i u)},\qquad
 \kappa_i=\frac{(1-q_i^2)(1-t^{-2})}{1-P_i}.
\]
Here $Y_i$ includes the vacuum constant of \cite[\S3.1]{FR}.
In the rank-one notation of Section~\ref{sec:currents}, $B$ is
the weight field with vacuum value one and $Y=p^{-1}B$. The first
lowering has coefficient one in the present normalization and
$p_i^2$ in the vacuum-normalized charged test.

For a product of two fields we also divide by the contraction of
their highest monomials, multiplying by $f_{ij}=G_{ij}^{-1}$ with
$G$ as in \eqref{eq:G}. With the measure $du/u$, the residue of $S_i$ at
$P_i^{-1}$ is $\kappa_i=2\varepsilon+O(\varepsilon^2)$.
This simple zero in $\varepsilon$ explains why the divided
residues require a regularity argument.
\subsection{Regularity of residues at \texorpdfstring{$t=1$}{t=1}}
In this subsection we show that dividing a residue by its scalar
normalization preserves regularity at $t=1$. A scaled local
coordinate exhibits the required power of the parameter. We then
show that the estimate survives logarithmic differentiation of
root factors, so a residue can serve as an input to a second
residue construction.

\begin{lemma}[Regularity for derivative-free inputs]\label{lem:balance}
For derivative-free fields as in Proposition~\ref{p:wick}, we
divide the product by the contraction of the reference monomials.
For fixed shifts within each group, we write a summand as
$F(u,t)=R(u,t)B(u,t)$, where $u$ is the relative argument and
$R$ contains all moving scalar poles. We assume that
\[
 R(u,t)=\prod_{a,b}(1-uq^at^b)^{-c_{a,b}},\qquad
 c_{a,b}\in\mathbb Z,
\]
with finite support and $R(u,1)=1$. For $u_0=q^{-a_0}$, we also assume that
the normally ordered factor $B$ and its scalar coefficients are
regular at $(u_0,1)$ coefficientwise. Then for every integer $s$
the residue of $F(u,t)\,du/u$ at $u=u_0t^s$, divided by $\kappa_i$,
is regular at $t=1$. After expanding
the shifted normally ordered fields, a term of total derivative degree
\(J\) has coefficient \(O(\eps^J)\).
\end{lemma}

\begin{proof}
Distinct \(q^a\) give distinct factors \(1-uq^a\), so
\(\sum_b c_{a,b}=0\) for every \(a\).
The scaled local coordinate is \(u=u_0e^{\eps\xi}\). For \(a=a_0\),
\[
 1-uq^{a_0}t^b=-\eps(\xi+b)\,G(\eps(\xi+b)),\qquad
 G(x)=\frac{e^x-1}{x}\in 1+x\mathbb C[[x]].
\]
The factors with \(a=a_0\) contribute the net power
\(-\sum_b c_{a_0,b}=0\) of \(\eps\). All factors with \(a\ne a_0\)
are units at \(\eps=0\). Hence \(R(u_0e^{\eps\xi},e^\eps)\) is a
power series in \(\eps\) over \(\mathbb C(q)(\xi)\).
At each order its denominator in \(\xi\) divides the same fixed
product of powers of \(\xi+b\), since \(G\) has constant term one.
We may therefore extract a Laurent coefficient at \(\xi=s\)
coefficientwise. The change of variable supplies a further factor
of \(\eps\) in the residue measure,
\[
 \Res_{u=u_0t^s}F(u,t)\frac{du}{u}
 =\eps\Res_{\xi=s}F(u_0e^{\eps\xi},e^\eps)\,d\xi.
\]
Since \(\kappa_i/\eps\) is a unit, the divided residue is regular.
In the Taylor expansion in \(\xi\) of a field at \(we^{\eps\xi}\),
the coefficient of \(\xi^J\) contains the operator
\(\eps^J D_w^J/J!\). The powers of \(\eps\) multiply when derivatives
fall on several factors. Only finitely many Taylor terms contribute
at each order in \(\eps\), and the pole order bounds how many
derivatives at \(\xi=s\) are needed to compute the residue.
\end{proof}

\begin{proposition}[Preservation of weighted root derivatives]\label{prop:rees}
The inputs are finite normally ordered expressions in which
the coefficients of logarithmic root derivatives of total degree $j$
are $O(\eps^j)$. We assume the regularity hypotheses of
Lemma~\ref{lem:balance} and use the same finite contractions of
root factors, with $\sum_b c_{a,b}=0$ for each $a$. Then the
residue divided by $\kappa_i$ is regular at $t=1$. Its terms of
total derivative degree $J$ have coefficients $O(\eps^J)$.
\end{proposition}

\begin{proof}
An auxiliary shift produces a scaled logarithmic root derivative. For example,
\[
 \left.\partial_\eta
 \nn{M(z)A_i(we^{\eps\eta})A_i(w)^{-1}}\right|_{\eta=0}
 =\eps\nn{M(z)D_w\log A_i(w)}.
\]
At order \(d\) the derivative of the ratio gives the scaled
\(d\)th logarithmic derivative plus a polynomial in the lower ones.
Induction on \(d\) therefore gives every required logarithmic jet.
After the change of variable to \(\xi\), the scalar factors are
powers of \(1-q^A e^{\eps(\xi+B+\ell(\eta))}\), with
\(\ell(\eta)\) linear in the auxiliary parameters. The powers of
\(\eps\) cancel as before, now over
\(\mathbb C(q)(\xi,\eta)[[\eps]]\). Differentiation in \(\eta\)
can raise the pole order in \(\xi\) without introducing negative
powers of \(\eps\). Each derivative falling on a normally ordered
field retains its factor of \(\eps\). We differentiate and specialize
the auxiliary parameters \emph{before} extracting the residue, so
the pole is fixed at the extraction step.
\end{proof}

In the coordinate $u=u_0e^{\eps\xi}$ we have
$\eps u\partial_u=\partial_\xi$. Thus a derivative acting on a
contraction can contribute to the classical residue, whereas a
derivative left on the normally ordered field retains its factor
of $\eps$. This explains why the dominance test uses all projected
monomials, including those that vanish on specialization.

\begin{lemma}\label{lem:classical}
If a $Q^+$-screened field is regular at \(\eps=0\) for \(t=e^\eps\),
with every positive-degree jet weighted by its corresponding power
of \(\eps\), then its derivative-free classical symbol belongs to the classical
\(q\)-character screening kernel.
\end{lemma}

\begin{proof}
For the plus screening, \(q_i^n-q_i^{-n}\) is a unit at \(t=1\).
By the Heisenberg relations the commutator with a \(Y\)-field
starts in order \(\eps\). The same holds for a logarithmic
derivative, since spectral differentiation commutes with the
screening commutator. A jet term of degree \(J>0\) thus contributes
\(O(\eps^{J+1})\). After division by \(\eps\) and specialization,
the commutator reduces to the classical screening equation for
the derivative-free symbol. The classical screening-kernel theorem of \cite{FM,Assakaf}
identifies, in the Laurent ring of the chosen spectral component,
the common simple-root screening kernel with the ring of finite
$q$-characters. Dominant coefficients determine elements of this
kernel. By the level-one case of the Kirillov--Reshetikhin specialness
theorem \cite{Hernandez}, the fundamental $q$-character has $Y_i$ as
its only dominant monomial, with coefficient one. These data therefore
identify the character. This argument uses only the regular plus screening.
\end{proof}

\subsection{Support under the two spectral specializations}
\label{fund:sec:support}

In this subsection we use the screening equation for one simple
root to bound the support of a screened field, including terms
that disappear under specialization. The bounds control the
spectral indices and the signs at the last occupied index. The same
equation fixes the first monomial obtained by simple-root lowering of the normalized highest
term.

The two spectral projections in \eqref{qsc:spectralC} set \(V=1\) or
\(X=1\) in the exponent arrays. In this subsection the index increases
with the exponent of \(q\) in the first case and of \(t^{-1}\) in the
second. The projected weight and root variables are denoted
\(y_{i,r}\) and \(a_{i,r}\). The root \(a_{i,r}\) has two same-color endpoints \(r-\ell_i,r+\ell_i\), where
\(\ell_i=d_i\) on the $t=1$ branch and \(\ell_i=1\) on the $q=1$
branch. All neighboring weights of the root are strictly between its
endpoints. The projection associated with the $t=1$ branch uses the inequality
\(-c_{ji}-1<d_i\). For the projection associated with the $q=1$ branch, the neighboring
weights are at the center. An \(i\)-lowering of a monomial \(m\) with a positive
exponent at \(y_{i,r}\) replaces \(m\) by \(m a_{i,r-\ell_i}^{-1}\).
The new negative endpoint is $r-2\ell_i$. We also use the opposite
index $-r$, in which this endpoint lies $2\ell_i$ steps to the right.
For example, the argument $zp^{-s}$ with $p=q/t$ has index $-s$
relative to $z$ under either projection, and index $s$ in the
opposite convention.
The \emph{projected support} consists of the images of the exact
normally ordered monomials whose derivative polynomial has a nonzero
coefficient before specialization. Thus this is the image of the
support before specialization, and it can contain monomials whose
coefficients vanish after specialization. A projected
normally ordered monomial is \(i\)-dominant if all its exponents of color \(i\) are
nonnegative.

\begin{lemma}[Classical jets of characters for a single simple root]
\label{fund:classical-one-color}
We denote by $B$ the differential Laurent ring of the colors other than $i$.
On each chain of positions of color $i$ with spacing $2\ell_i$,
we define $b_r\in B^\times$ and the two-term character $\tau_{i,r}$ by
\[
 a_{i,r-\ell_i}=\frac{y_{i,r}y_{i,r-2\ell_i}}{b_r},\qquad
 \tau_{i,r}=y_{i,r}+\frac{b_r}{y_{i,r-2\ell_i}}.
\]
The classical screening kernel for color $i$ is freely generated over
$B$ by the $D^a\tau_{i,r}$ for $a\ge0$ and all positions $r$.
Highest-term substitution in this
polynomial ring is injective. In the normally ordered expansion of a
differential monomial in these generators, every monomial is
obtained from its highest monomial by $i$-lowerings.
\end{lemma}
\begin{proof}

This is the kernel of Lemma~\ref{app:chain-kernel} in the
opposite indexing. Here the index $r$ is $k_{\rm sp}$ and
the label of \eqref{app:chain-step} is $-r$ on both branches.
Thus $h=-r$, so $h+2s$ corresponds to $r-2\ell_i$
and $g_{i,h}^{-1}=b_r$.
Taking the union over the jet orders gives the asserted
polynomial algebra. Its two-term generator is the specialization
of \eqref{qsc:twoterm}.

For a monomial of this polynomial algebra, we expand its
coefficient in $B$ into Laurent monomials and logarithmic
derivatives, and replace each \(D^a\tau_{i,r}\) by
\(D^a y_{i,r}\). The resulting normally ordered monomial is
\(i\)-dominant. At each label the exponent counts all factors
there, while the Bell polynomials \(D^a y/y\) record the positive
derivative orders. These polynomials form triangular coordinates
in the logarithmic jets. Hence the different multisets of
derivative orders at a fixed highest monomial give independent
coefficients over \(B\).

Every other exponential monomial results from choosing the lower
term in some factors. We perform the corresponding \(i\)-lowerings
in increasing order of \(r\). Each move removes a positive factor
at its starting position and affects only smaller positions in
color \(i\). Thus the factor needed for each move is still present
when that move is made.
\end{proof}

To lift the one-color support calculation, we take normalized
products of the two-term solutions of a single screening equation.
Their formal parameter expansions give the required lifts before
any choice of fundamental fields.

\begin{lemma}[Normalized products for one screening color]
\label{fund:one-color-products}
For a fixed color $i$, a finite ordered list consists of the exact
two-term fields for color $i$ of \eqref{qsc:twoterm} and normally
ordered monomials in weight fields of colors $j\ne i$, at
independent arguments. Its product, normalized by the contractions
between its highest monomials, has rational normal coefficients
with finite spectral pole orders. Every argument derivative of the
complete normalized product intertwines both $Q_i^+$ and $Q_i^-$
and has the same rationality property. For each fixed list and
multi-index of derivatives the pole orders are bounded independently
of the input and output degrees. On either classical branch each
derivative reduces to the corresponding argument derivative of the
product of the classical factors.
\end{lemma}
\begin{proof}
Every nonhighest term differs from its highest term by one
inverse root of color $i$. The single-exponential factors in
other colors have themselves as highest terms. After the contractions between highest monomials are removed, every surviving cross factor
therefore has a root in at least one entry. Equations
\eqref{eq:finitekernel}--\eqref{quant:relprod} express it as a
finite rational product. These equations use only the
root--weight contractions, so the argument is independent of
any construction of the full fundamental fields.

The finite list of root arrays bounds the pole orders uniformly
in the input and output degrees. Each argument derivative acts on the rational
factors and on the normal symbols, raising the pole bound by at
most a finite amount. Every input intertwines the color-$i$
screening, so the product at independent spectral arguments, its scalar normalization,
and their argument derivatives intertwine it as well.
By \eqref{eq:finitekernel} the relative cross factors specialize
to one on either classical branch. Their positive-order argument
derivatives therefore vanish there, leaving the differentiated
product of the classical factors.
\end{proof}

\begin{lemma}[Formal lifts preserving support for a single simple root]
\label{fund:one-color-lifts}
On the chosen branch, every differential monomial in the classical
color-$i$ characters has a formal lift satisfying the screening
equation of color $i$ for the regular family. At every parameter
order, its projected monomials are obtained from the classical
highest monomial by $i$-lowerings.
\end{lemma}
\begin{proof}
The character factors are represented by their exact two-term
solutions. A coefficient in the differential Laurent ring of the other colors is a finite sum of weight monomials times polynomials in
logarithmic derivatives. For $j\ne i$, the auxiliary ratio
\[
 R_j(a,\eta)=\nn{Y_j(ae^\eta)Y_j(a)^{-1}}
\]
is a single-exponential color-$i$ screened input. Its derivatives
in the auxiliary variable $\eta$ at $\eta=0$ are the Bell polynomials in
$D^r\log Y_j(a)$. Their triangular change of variables generates
every required polynomial in the other-color logarithmic
derivatives. Thus the desired classical differential monomial
is obtained by a finite combination of argument derivatives
of the inputs in Lemma~\ref{fund:one-color-products}.
These derivatives are applied to their complete normalized
product, including the scalar factor that removes the contractions between highest monomials, before the
auxiliary variables are specialized.

The prescribed shifts are denoted $\sigma_a$, and generic
distinct constants $c_a$ define the transverse path
$z_a=\sigma_a(1+c_a u)z$. We first expand in a uniformizer $\varpi$
of the chosen branch and then take the constant Laurent coefficient
in $u$ at each order in $\varpi$.
At every parameter order, the rational denominator from
Lemma~\ref{fund:one-color-products} restricts to a finite
power of $u$ times a unit. Extracting a Laurent coefficient therefore uses
only finitely many derivatives of the normal factors and
produces an integral formal field. On the classical branch
all relative contractions are one, so its reduction is the
specified differential monomial.
The entire expression is color-$i$ screened. Coefficient
extraction preserves its equation on every fixed Fock input,
with the finite parameter-order allowance for the screening
intertwiner.

Before coalescence, each two-term input contributes its highest
term or its lower term. The latter choices give exactly the
$i$-lowerings of Lemma~\ref{fund:classical-one-color}.
Taylor expansion of the shifts and differentiation of the normal
factors change the jet polynomial attached to an exponential
but preserve its projected monomial. The auxiliary ratios supply
the prescribed coefficient in the other colors. Every order of
the lift therefore has the asserted support under simple-root lowering.
\end{proof}

\begin{lemma}[One-color support]\label{fund:one-color-support}
Here \(F\) is a rational field with a finite normally ordered
expression. We assume that \(F\) intertwines the screening of color
\(i\) before specialization and is regular on the chosen parameter
divisor. Then every monomial maximal in its projected support
under the order defined by \(i\)-lowerings is \(i\)-dominant. If the same hypotheses hold for every screening
color on the chosen branch, every
projected normally ordered monomial is reached from a dominant normally ordered monomial in its projected
support by successive lowerings.
\end{lemma}
\begin{proof}
We denote by \(S\) the downward closure of the finite projected support
of \(F\) under \(i\)-lowerings. After clearing any scalar parameter
pole, the divided equation and the independent charged test of
Lemmas~\ref{app:sc-free} and~\ref{app:sc-independent} place the
first classical reduction in the classical kernel.

In its polynomial expansion in the preceding generators, every
highest monomial lies in \(S\). Indeed, if some lie outside \(S\),
one of them is maximal among those outside. It cannot arise by
lowering a monomial of \(S\), since \(S\) is downward closed.
Maximality also excludes a contribution from a strictly higher
monomial outside \(S\). Independence of the highest terms then
forces a nonzero coefficient outside \(S\) in the reduction,
a contradiction. We subtract the corresponding finite sum of
screened lifts and divide by the uniformizer. The result is again
screened and supported in $S$ at every parameter order. Iterating
this step through order $d$ recovers $F$ modulo $\varpi^{d+1}$ as a sum
of lifts multiplied by powers of the uniformizer $\varpi$.

If a maximal monomial \(m\) in the original projected support
failed to be \(i\)-dominant, any lift contributing at \(m\) would
start at an \(i\)-dominant highest monomial in \(S\) and reach \(m\)
by a nonempty sequence of lowerings. By definition of \(S\), some
original monomial would then reach \(m\) by a nonempty sequence,
contradicting maximality. Thus the entire formal expansion of the
terms projecting to \(m\) would vanish. Faithfulness of rational
normal symbols, Corollary~\ref{app:sc-faithful-generic}, rules
this out.

For the second assertion, a monomial that fails dominance in
some color is reached by a nonempty sequence of lowerings from
another monomial in the original support. Reversing the sequence
increases finite weight by a nonzero sum of simple roots. Since
the support is finite, repetition ends at a monomial dominant
in every color.
\end{proof}

\Needspace{5\baselineskip}
\begin{corollary}[Bounds on spectral indices and signs]\label{fund:depth-support}
If \(F\) satisfies the all-color hypotheses of
Lemma~\ref{fund:one-color-support} on the chosen parameter divisor
and its only dominant projected normally ordered monomial is \(y_{i,0}\),
every other projected monomial has a unique expression
\[
 y_{i,0}\prod_{j,s}a_{j,s}^{-n_{j,s}},
\]
where $(n_{j,s})$ is a nonzero, finitely supported array of
nonnegative integers and $s+\ell_j\le0$ whenever $n_{j,s}>0$.

In the opposite index convention, where indices increase in the
lowering direction, the last occupied index of a nonhighest
monomial is at least $2\ell_i$. All nonzero exponents there are
negative. The same sign assertion holds at the last occupied index
of the product of two such monomials at any relative shift.
\end{corollary}
\begin{proof}
Along the lowering path from Lemma~\ref{fund:one-color-support},
no move introduces a weight variable beyond the current largest index in
the convention of that lemma. Each inverse root is centered
\(\ell_j\) to the left of the positive factor it removes, proving
the bound. For uniqueness, a nonzero finite signed difference
of two root arrays would have a largest right endpoint. At that
endpoint only the same-color endpoint terms can contribute,
so the corresponding weight arrays would differ.

In the opposite convention, the first move introduces a negative
exponent at \(2\ell_i\), beyond all its new positive factors.
At every later move the new positive factors again lie before
the new negative endpoint. If that endpoint precedes the old
last index, the latter persists. Otherwise the new last index
has only negative nonzero entries. In a product, the larger of
the two last indices therefore retains a negative exponent,
even if the two indices coincide.
\end{proof}

\begin{lemma}[The first simple-root lowering]\label{fund:first-descendant}
If a doubly screened finite normally ordered expression has highest term \(Y_i(z)\)
with coefficient one and no derivatives, and all its other finite
weights are \(\omega_i-\sum_j n_j\alpha_j\) with
\(n_j\ge0\), \(\sum_jn_j>0\), then its component of weights in
\(\omega_i+\mathbb Z\alpha_i\) is the exact two-term field
\(Y_i(z)+:\!Y_i(z)A_i(p_i^{-1}z)^{-1}\!:\).
\end{lemma}
\begin{proof}
The screening of color \(i\) preserves weight classes modulo
\(\mathbb Z\alpha_i\), up to the common weight of the charge.
Subtracting the displayed two-term solution in that class gives
a color-$i$ screened field. After clearing any scalar pole at $t=1$,
this difference satisfies the regularity hypothesis of
Lemma~\ref{fund:one-color-support}. Clearing the pole leaves its
projected support unchanged. Every remaining weight has $i$-coroot
pairing $1-2n_i<0$, so no projected monomial can be $i$-dominant.
The lemma forces the difference to vanish.
\end{proof}

\subsection{The fundamental field at the neighbor of an end node}

In this subsection we construct the fundamental field at the
neighbor of an end vertex of the same root length. The four-term
product identifies a candidate pole. The dominance test determines
which pairs can contribute to the complete principal part, and so
fixes the pole order and its scalar normalization.

The end vertex \(i\) has unique neighbor \(j\), and its edge is
simple with \(d_i=d_j\). The first \(i\)-lowering of the highest term gives the monomial
\[
 M_i(x)=\nn{\frac{Y_j(p_i^{-1}x)}{Y_i(p_i^{-2}x)}}.
\]
For the local pair \(Y_i+M_i\), the normalized two-current expression has
the four terms
\begin{equation}
 \nn{Y_i(x)Y_i(ux)}
 +S_i(u)\nn{Y_i(ux)M_i(x)}
 +S_i(u^{-1})\nn{Y_i(x)M_i(ux)}
 +\nn{M_i(x)M_i(ux)}.
 \label{eq:fourterm}
\end{equation}
This is the normalized product of two screened rank-one expressions
\cite{FR,KP,Fractional}. At $u=P_i^{-1}$ the mixed term with
$M_i(x)$ on the left has logarithmic residue $\kappa_iY_j(z)$
for $x=p_i z$. We show that no other pair contributes a dominant
polar term.

\begin{theorem}[The field at the neighbor of an end node]\label{thm:leaf}
Here \(i\) is an end vertex joined by a simple edge to a vertex \(j\)
of the same root length. We assume that the fundamental field $T_i$
is doubly screened and admits a finite normally ordered expression
involving only root derivatives. At \(t=e^\varepsilon\), every coefficient of total derivative
degree \(J\) is \(O(\varepsilon^J)\). The highest term \(Y_i\) has
coefficient one and no derivatives. Under each spectral projection
its image is the only dominant monomial in the projected support.
Then the normalized product $f_{ii}(u)T_i(p_i z)T_i(up_i z)$
has a simple pole at $u=p_i^{-2}$. Its divided logarithmic residue
\begin{equation}
 T_j(z)=\kappa_i^{-1}
 \Res_{u=p_i^{-2}}f_{ii}(u)\,
 T_i(p_i z)T_i(up_i z)\frac{du}{u}
 \label{eq:leaf}
\end{equation}
is doubly screened and admits a finite normally ordered expression
in weight monomials and logarithmic root derivatives. It has the
following properties.
\begin{enumerate}
\item The field $T_j$ is regular at $t=1$ and reduces to the
fundamental $q$-character at $j$. Each coefficient of total derivative
degree $J$ is $O(\varepsilon^J)$.
\item Under either spectral projection its only dominant monomial
is the image of $Y_j(z)$, with coefficient one and no derivatives.
\end{enumerate}
\end{theorem}

\begin{proof}
In either spectral projection we measure indices from the first
input and replace the index $k$ of
Corollary~\ref{fund:depth-support} by $-k$. Indices then increase
in the lowering direction. At the pole the two inputs start at
$0$ and $2\ell_i$, respectively. By the same corollary,
two nonhighest terms have a nondominant product. A highest left
term cannot cancel the last negative exponent of a nonhighest
right term either, since that exponent occurs strictly beyond
zero. Thus only the right highest term can occur in a dominant
pair.

On the left, the first lowering produces one positive factor
of color \(j\) at \(\ell_i\) and one negative factor of color
\(i\) at \(2\ell_i\). A second lowering would have to start at
the color-\(j\) factor. Since the roots have equal length, its
endpoint would be \(3\ell_i\). Thereafter the last occupied
index stays strictly beyond \(2\ell_i\), with only negative
nonzero exponents. The right highest term can therefore cancel only the negative
part of the first monomial obtained by simple-root lowering.
Lemma~\ref{fund:first-descendant} fixes its exact coefficient.
This pair contributes the simple pole of \(S_i(u)\) in
\eqref{eq:fourterm}, and its normally ordered product at the
pole equals \(Y_j(z)\). The pair of highest terms has relative
factor one.

Taylor expansion preserves the projected normally ordered
monomial, including for terms with higher scalar pole order.
Every polar coefficient is doubly screened by Lemma~\ref{qsc:principal}.
Lemma~\ref{fund:dominant-test} forces all coefficients of order
greater than one to vanish. Thus the complete pole is simple, and
the highest term in \eqref{eq:leaf} is the sole dominant projected
normally ordered monomial and is derivative-free.
The relation between the input and output highest monomials is
\[
 :\!Y_i(p_i z)Y_i(p_i^{-1}z)\!:
                      =:\!Y_j(z)A_i(z)\!: .
\]
Factoring out the product of the original highest monomials before taking the simple
residue therefore leaves a finite expression in roots and their logarithmic derivatives for the
new field. The input hypothesis weights a coefficient of derivative
degree \(J\) by \(O(\eps^J)\). Lemma~\ref{lem:balance} gives the
derivative-free case, and Proposition~\ref{prop:rees} preserves this
estimate for the logarithmic root derivatives already present.
The divided residue is therefore regular and has a derivative-free
reduction at $t=1$. The resulting screened Laurent polynomial has one dominant monomial with
coefficient one. The classical screening identity of
Lemma~\ref{lem:classical} identifies it with the fundamental
character. Corollary~\ref{fund:depth-support} gives the support
bounds of the output after both spectral specializations.
\end{proof}

\subsection{The interior nodes of \texorpdfstring{\(F_4\)}{F4}}
\label{fund:interior-four}

In this subsection we construct both interior fields of $F_4$
from the two endpoint fields by the end-node residue formula.
We specify the spectral shifts and inverse Cartan entries for the
two products. Counting the scalar poles of the individual
monomial pairs then bounds the order of derivatives in each
residue.

Here we number the short roots first, so node $i$ corresponds
to node $5-i$ in Section~\ref{qsc:types-and-nodes}. In this order
the Cartan matrix and symmetrizers are
\[
 C=\begin{pmatrix}
 2&-1&0&0\\ -1&2&-2&0\\ 0&-1&2&-1\\ 0&0&-1&2
 \end{pmatrix},
 \qquad(d_1,d_2,d_3,d_4)=(1,1,2,2).
\]
The derivative-free formulas for the endpoint currents at nodes
\(1,4\) are given in \cite[Theorem~4 and Appendix~A]{Assakaf}.
Both are leaves with a
same-length neighbor. Consequently
\begin{align}
 T_2(z)&=\kappa_1^{-1}\Res_{u=q^{-2}t^2}
 f_{11}(u)T_1(p_1z)T_1(up_1z)\frac{du}{u},\label{eq:F42}\\
 T_3(z)&=\kappa_4^{-1}\Res_{u=q^{-4}t^2}
 f_{44}(u)T_4(p_4z)T_4(up_4z)\frac{du}{u}.\label{eq:F43}
\end{align}
For explicit evaluation of \eqref{eq:G},
\[
 C(q,t)^{-1}_{11}
 =\frac{qt(q^{10}+t^6)}{q^{12}-q^6t^4+t^8},\qquad
 C(q,t)^{-1}_{44}
 =\frac{q^2t(q^8+t^6)}{q^{12}-q^6t^4+t^8}.
\]

\begin{corollary}\label{fund:f4-counts}
Every fundamental node of \(F_4\) has a doubly screened lift with a finite normally ordered expression regular at
\(t=1\). In \eqref{eq:F42}--\eqref{eq:F43} only first derivatives are needed,
and their coefficients vanish at \(t=1\).
\end{corollary}

\begin{proof}
We expand the two endpoint arrays of \cite[Appendix A]{Assakaf}
using the contractions and Taylor expansions of Proposition~\ref{p:wick}.
The end of Appendix~\ref{fund:mixed-table} gives the computation of
the pole orders directly from the weight exponents.
The pole counts below refer to individual ordered pairs before
summation. The last two columns record the classical result after
the contributions to each monomial have been combined.
\[
\begin{array}{c|r|r|r|r|r}
\text{input}&\text{ordered pairs}&
\text{simple poles}&\text{double poles}&
\text{classical monomials}&\text{coefficient sum}\\ \hline
T_1T_1&676&269&32&283&299\\
T_4T_4&2809&1405&254&1532&1703
\end{array}
\]
For the first residue, \(267\) classical monomials have
coefficient \(1\) and \(16\) have coefficient \(2\). For the
second, the corresponding counts are \(1361\) and \(171\).
By Theorem~\ref{thm:leaf} the summed product has a simple pole.
An individual ordered pair can have a double pole, so its residue
can involve the first derivative of the normally ordered factor.
No higher derivatives occur, and the theorem gives the vanishing
of the derivative coefficients at $t=1$.
\end{proof}

\subsection{The adjoint formula in \texorpdfstring{\(E_6,E_7,E_8\)}{E6, E7 and E8}}

In this subsection we construct the adjoint fields in $E_6,E_7,E_8$.
The root monomials come from a finite reflection rule. The local
screening equations then determine the zero-weight terms, including
the logarithmic derivative at the branch vertex.

The Bourbaki diagrams have edges
\[
 1-3-4-5-\cdots-r,\qquad 2-4,
 \qquad r=6,7,8.
\]
The branch vertex is \(c=4\). The highest root is a fundamental weight
\(\theta=\omega_k\), where
\[
\begin{array}{c|c|c|c|c}
\mathfrak g&k&h&L=h/2-1&|\Phi|\\ \hline
E_6&2&12&5&72\\
E_7&1&18&8&126\\
E_8&8&30&14&240
\end{array}
\]
Here \(h\) is the Coxeter number and \(\Phi\) is the finite root system. The scalar
parameters and shifted fields are
\begin{gather*}
 p=q/t,\qquad P=p^2,\qquad a=q^2,\qquad b=t^{-2},\\
 Y_{i,r}=Y_i(zp^{-r}),\qquad
 A_{i,r}=\nn{\frac{Y_{i,r-1}Y_{i,r+1}}
 {\prod_{j\sim i}Y_{j,r}}}.
\end{gather*}
Here the subscript \(r\) corresponds to spectral index \(-r\)
in Section~\ref{atlas:sec:depth}.
In this simply laced setting, \(S=S_i\), \(\kappa=\kappa_i\), and
\[
 c_0=2-\kappa\frac{1+P}{1-P}.
\]

For each finite root $\beta\in\Phi$, we denote by $M_\beta$ the
weight monomial of weight $\beta$ in the adjoint formula.
Starting at $M_\theta=Y_{k,0}$, we obtain these monomials by
the finite reflection rule
\begin{equation}
 M_{s_i\beta}
 =
 \nn{M_\beta\prod_r A_{i,r+1}^{-u_{i,r}}},
 \qquad
 M_\beta=\prod_{j,r}Y_{j,r}^{u_{j,r}},\quad
 \langle\beta,\alpha_i^\vee\rangle>0.
 \label{eq:rootrec}
\end{equation}
The braid relations give independence of the descent path.
With this independence established, the rule determines the
simple-root arrays needed in the screening calculation.

\begin{lemma}[Braid operators on the root monomials]
\label{fund:braid-arrays}
Rule~\eqref{eq:rootrec} gives one array for each root. In the
array for $\beta$, a color $i$ with
$\langle\beta,\alpha_i^\vee\rangle=0$ has zero row. If the pairing
is $1$, the entire $i$-row is a single monomial $X^a$ with coefficient one.
\end{lemma}

\begin{proof}
In this proof $X$ records the index $r$ of $zp^{-r}$.
Multiplication by $X$ increases the index by one and multiplies
the argument by $p^{-1}$. In terms of the row polynomials
$m_i(X)=\sum_r u_{i,r}X^r$, the lowering step uses the operators
\[
 r_i(X)=(1+X^2)e_i-X\sum_{j\sim i}e_j,\qquad
 R_i=r_i(X)e_i^{\mathsf T}.
\]
The operator for one step of \eqref{eq:rootrec} is $1-R_i$.
For nonadjacent $i,j$ both $R_iR_j$ and $R_jR_i$ vanish.
For adjacent $i,j$ one has $R_i^2=(1+X^2)R_i$ and
$R_iR_jR_i=X^2R_i$. Hence both three-factor braid words
expand to $1-R_i-R_j+R_iR_j+R_jR_i$. The operator is
invertible over the Laurent ring because its determinant is
$-X^2$.

The stabilizer of $\theta=\omega_k$ is the parabolic subgroup
generated by the colors other than $k$. For a root $\beta$, $w$ denotes the shortest coset representative with $w\theta=\beta$.
If $\langle w\theta,\alpha_i^\vee\rangle>0$, then
$w^{-1}\alpha_i$ is positive and lies outside the parabolic root
subsystem. Thus $s_iw$ has length one greater than $w$. It is
still the shortest representative in its coset, since $s_i$ can
reverse the sign of a positive root only at $\alpha_i$, which is
outside the image under $w$ of the parabolic subsystem. All roots
are reached by these descents. Indeed, in the reverse direction,
reflection at a negative simple-coroot pairing increases height
until the unique dominant root is reached. Every descent to
$\beta$ thus gives a reduced word for the same $w$. The Coxeter
word property and the braid identities prove path independence.

If $\langle w\theta,\alpha_i^\vee\rangle=0$,
$w^{-1}\alpha_i$ is a positive parabolic root. It is simple
there, because otherwise its image would express the simple
root $\alpha_i$ as a sum of positive roots. It is therefore
$\alpha_j$, with $j\ne k$. The two reduced words in
$s_iw=ws_j$ give the same operator. Since $1-R_j$ fixes $e_k$,
$1-R_i$ fixes the array of $w\theta$. This proves that its
$i$-row is zero.

When a descent has coroot pairing one, each adjacent color
whose new pairing is one previously had pairing zero. Its new
row is $X$ times the row used for the descent. Nonadjacent
rows keep their pairings and their entries. This proves the
assertion about a single positive entry on the positive roots by induction.
A descent with pairing two goes from $\alpha_i$ to $-\alpha_i$.
For a neighbor $j$, the positive root $\alpha_i+\alpha_j$ has
one positive entry in each of the row polynomials $a$ and $b$ in colors
$i$ and $j$, respectively. Applying first $1-R_j$ and then $1-R_i$
sends the $j$-row to $-X^2b+X(a+Xb)=Xa$. This checks the
new positive rows at $-\alpha_i$, which occur exactly at its
neighbors. All subsequent steps with pairing one use the
same induction as for the positive roots.
\end{proof}

The diagram is oriented away from \(c\), with
graph distance \(d(i)=\dist(i,c)\), parent \(\pi(i)\) for \(i\ne c\), and
set of children \(\ch(i)\). The zero-weight monomials are
\begin{equation}
 Z_i=
 \nn{\frac{Y_{i,L-d(i)}}{Y_{i,L+d(i)+2}}
 \prod_{j\in\ch(i)}
 \frac{Y_{j,L+d(i)+1}}{Y_{j,L-d(i)+1}}},
 \qquad
 Z_c=\nn{\frac{Y_{c,L}}{Y_{c,L+2}}}.
 \label{eq:Zi}
\end{equation}

\begin{lemma}[Simple-root arrays]
\label{fund:simple-root-arrays}
The monomial at $\alpha_i$, for $i\ne c$, is
\[
 M_{\alpha_i}
   =\frac{Y_{i,L-d(i)}Y_{i,L+d(i)}}
          {Y_{\pi(i),L+d(i)+1}\prod_{j\in\ch(i)}Y_{j,L-d(i)+1}}.
\]
For $i=c$ it is $Y_{c,L}^2/\prod_{j\sim c}Y_{j,L+1}$.
The monomial at $-\alpha_i$ is the image of this array under \eqref{eq:rootrec}.
\end{lemma}

\begin{proof}
Each descent word starts at $e_k$ and is read from left to right.
A step in color $i$ adds $Xm_i$ to each neighboring row and
replaces the current row $m_i$ by $-X^2 m_i$. These descents
give the three central arrays.
\[
\begin{array}{c|l}
E_6&2\,4\,3\,1\,5\,4\,2\,3\,6\,5\\
E_7&1\,3\,4\,2\,5\,4\,3\,1\,6\,5\,4\,2\,3\,7\,6\,5\\
E_8&8\,7\,6\,5\,4\,2\,3\,1\,4\,3\,5\,4\,2\,6\,
    5\,4\,3\,1\,7\,6\,5\,4\,2\,3\,8\,7\,6\,5
\end{array}
\]
The row used at each step has value one at $X=1$.
The final nonzero rows are $2X^L$ at $c$ and $-X^{L+1}$
at its neighbors. This determines the central array for each diagram by
a single descent.

The remaining arrays follow by induction on the distance from
the branch vertex. For a child $j$ of $i$, the inverse operator
in color $j$ first moves $\alpha_i$ back to $\alpha_i+\alpha_j$.
A descent in color $i$ then gives $\alpha_j$. The inverse operator
changes the $j$-row from $-X^{L-d(i)+1}$ to $X^{L-d(i)-1}$. In the $i$-row it
cancels $X^{L-d(i)}$, leaving $X^{L+d(i)}$. The next step
adds $X^{L+d(i)+1}$ at $j$ and changes the $i$-row to
$-X^{L+d(i)+2}$. The parent row of $i$, if present, cancels.
The children of $j$ have entries $-X^{L-d(i)}$ from the
inverse step. When $i=c$ its other child rows cancel because
$d(i)=0$. Every noncentral vertex has at most one child,
so there are no further rows. This is the claimed formula
with $d(j)=d(i)+1$. The final assertion is the descent
with pairing two in \eqref{eq:rootrec}.
\end{proof}

The candidate adjoint field is the finite normally ordered expression
\begin{equation}
 \boxed{\begin{aligned}
 T_k(z)={}&
 \sum_{\beta\in\Phi}\nn{M_\beta}
 +\sum_{i\ne c}S(P^{d(i)})\nn{Z_i}\\
 &+c_0\nn{Z_c}
 -\kappa\nn{Z_c\,\D\log A_{c,L+1}} .
 \end{aligned}}
 \label{eq:adj}
\end{equation}
Its coefficients at the zero-weight normally ordered monomials must satisfy a local
screening identity at every vertex. We verify these identities before
identifying the classical specialization.

\subsubsection{The four local screening configurations}

In this subsubsection we check the adjoint field against the
screening of each color. Factoring out the common normally
ordered monomial in the other colors reduces the check to four
configurations. These are root strings not containing zero, vertices
away from the branch vertex, its neighbors, and the branch vertex
itself.

\begin{lemma}[A common factor in other colors]\label{fund:adjoint-spectators}
Normally ordered multiplication of a color-$i$ screened block by a
factor using only other colors preserves its screening equation whenever the
members of the block differ by products of root fields of color $i$. This remains
true for derivatives of those roots and for the prescribed regular
evaluations or Laurent coefficients.
\end{lemma}
\begin{proof}
A field built from \(Y_j\) with \(j\ne i\) commutes with the
color-\(i\) screening. At independent arguments its contraction
with a member of the block is the same for every member. Indeed,
each member differs from a fixed one by root factors of color
\(i\), and the root--weight pairing \eqref{quant:ay} of these
factors with the other colors is zero. Dividing the product by
this common contraction gives its normally ordered form.
Differentiating at independent root arguments gives the same
conclusion for derivatives of the color-\(i\) roots. Regular
evaluation and extraction of Laurent coefficients therefore preserve the
screening equation.

\end{proof}

At any simply laced vertex in this calculation the first lowering is
\[
 M_i(x)=\nn{Y_i(x)A_i(p^{-1}x)^{-1}}
       =\nn{\frac{\prod_{j\sim i}Y_j(p^{-1}x)}{Y_i(p^{-2}x)}}.
\]
The relative contractions depend only on the pairing of the
color-$i$ root with its own weight field. Thus the four coefficients
in \eqref{eq:fourterm} apply also at interior vertices, for either
screening sign.

\begin{lemma}[Root strings not through zero]\label{fund:adjoint-root-strings}
Every root-string block of \eqref{eq:adj} not containing
$\alpha_i,0,-\alpha_i$ intertwines $Q_i^+$ and $Q_i^-$.
\end{lemma}
\begin{proof}

Lemma~\ref{fund:braid-arrays} gives a zero $i$-row on each
one-element string. On a two-element string the member with
$i$-coroot pairing one has a single $Y_i$-factor. Dividing by
its first lowering root gives the other member by
\eqref{eq:rootrec}. After removing the common other-color
factor, the two terms form the two-term screening identity.
\end{proof}

It remains to check $M_{\alpha_i}$, $M_{-\alpha_i}$ and the
weight-zero terms involving color $i$. For $d(i)\ge2$ the two
such zero-weight monomials are $Z_i$ and $Z_{\pi(i)}$. When
$d(i)=1$ the derivative at the branch vertex $c$ also contributes.
\begin{lemma}[A nonbranch vertex at distance at least two]
\label{fund:adjoint-distant}
At a nonbranch vertex $i$ with $d(i)\ge2$, the remaining
color-$i$ block of \eqref{eq:adj} intertwines $Q_i^+$ and $Q_i^-$.
\end{lemma}
\begin{proof}
With \(d=d(i)\), for \(x=zp^{-(L-d)}\) and \(u=P^{-d}\), we multiply
\eqref{eq:fourterm} by the common factor
\[
 \left(
 Y_{\pi(i),L+d+1}
 \prod_{j\in\ch(i)}Y_{j,L-d+1}
 \right)^{-1}.
\]
Its four normally ordered monomials become
\[
 M_{\alpha_i},\qquad Z_{\pi(i)},\qquad Z_i,\qquad M_{-\alpha_i}.
\]
The first equality follows from Lemma~\ref{fund:simple-root-arrays}.
The two mixed terms divide its first or second $Y_i$ by the
corresponding lowering root. The latter division leaves the
child ratios in $Z_i$. The former gives the parent ratio in
$Z_{\pi(i)}$ and the one child factor supplied by $i$.
Dividing both gives $M_{-\alpha_i}$.
The scalar identity
\[
 S(P^{-d})=S(P^{d-1})
\]
gives exactly their coefficients in \eqref{eq:adj}. Thus this entire
remaining \(i\)-string is screened.

\end{proof}

For a neighbor of the branch vertex the required finite part is
the constant Laurent coefficient in $\delta$ at $u=P^{-1}e^\delta$.

\begin{lemma}[A neighbor of the branch]\label{fund:adjoint-neighbor}
At a vertex $i$ with $d(i)=1$, the remaining color-$i$ terms of
\eqref{eq:adj} form a block intertwining $Q_i^+$ and $Q_i^-$.
The relevant family is \eqref{eq:fourterm} with
\(x=zp^{-(L-1)}\) and \(u=P^{-1}e^\delta\), multiplied in normal order by
\[
 \left(Y_{c,L+2}\prod_{j\in\ch(i)}Y_{j,L}\right)^{-1}.
\]
The coefficient of \(\delta^0\) in this family is
\[
 \nn{M_{\alpha_i}}+S(P)\nn{Z_i}+\nn{M_{-\alpha_i}}
 +\kappa\nn{Z_cD\log Y_{i,L+1}}+\frac{c_0}{2}\nn{Z_c}.
\]
\end{lemma}
\begin{proof}
At distance one the ratio \(u=P^{-1}\) is a pole of the
second term of the four-term formula. In the stated logarithmic
coordinate,
\[
 S(P^{-1}e^\delta)=\frac{\kappa}{\delta}+\frac{c_0}{2}+O(\delta).
\]
Indeed
$S(u)=1+\kappa((1-u)^{-1}-(1-Pu)^{-1})$.
The singular denominator has expansion
$(1-e^\delta)^{-1}=-1/\delta+1/2+O(\delta)$, and the
other denominator has value $(1-P^{-1})^{-1}$.
The normally ordered exponential multiplying the pole tends
to \(Z_c\). Its moving factor is \(Y_i(ux)\), so the linear term
of its expansion supplies the logarithmic derivative below.
Adding the constant terms of all four summands gives the
screened block
\[
 \nn{M_{\alpha_i}}+S(P)\nn{Z_i}+\nn{M_{-\alpha_i}}
 +\kappa\nn{Z_c\,\D\log Y_{i,L+1}}
 +\frac{c_0}{2}\nn{Z_c}.
\]
In \eqref{eq:adj}, the term
\(-\kappa Z_cD\log A_{c,L+1}\) contains precisely the displayed
\(+\kappa Z_cD\log Y_{i,L+1}\). Its remaining logarithmic factors,
and the remaining multiple of \(Z_c\), commute with the \(i\)-screening.

\end{proof}

At the branch vertex itself the expansion is at $u=e^\delta$.
The two principal parts cancel, leaving the difference of the
derivatives of their moving factors in the constant term.

\begin{lemma}[The branch vertex]\label{fund:adjoint-center}
The color-$c$ block
\[
 \nn{M_{\alpha_c}}+\nn{M_{-\alpha_c}}+c_0\nn{Z_c}
       -\kappa\nn{Z_cD\log A_{c,L+1}}
\]
intertwines $Q_c^+$ and $Q_c^-$.
\end{lemma}
\begin{proof}
We multiply \eqref{eq:fourterm} by
\((\prod_{j\sim c}Y_{j,L+1})^{-1}\) at \(x=zp^{-L}\) and
expand in \(u=e^\delta\) near one. The mixed coefficients have
principal parts $-\kappa/\delta$ and $\kappa/\delta$, with
constant term $c_0/2$ in each case. Their normally ordered
monomials coincide at $\delta=0$, so the poles cancel. Their
first derivatives need not coincide. The moving field is
$Y_c(ux)$ in the first mixed term and $M_c(ux)$ in the second.
The two principal parts thus contribute $Z_c$ times
$\kappa D\log(M_c(x)/Y_c(x))=-\kappa D\log A_{c,L+1}$
to the finite part.
The resulting finite part is
\[
 \nn{M_{\alpha_c}}+\nn{M_{-\alpha_c}}
 +c_0\nn{Z_c}
 -\kappa\nn{Z_c\,\D\log A_{c,L+1}}.
\]
This is exactly the block at the branch vertex in \eqref{eq:adj}. All other zero-weight
terms use only colors different from \(c\).

\end{proof}

\begin{theorem}\label{thm:adj}
In types $E_6,E_7,E_8$, we use $k=2,1,8$, respectively, so that
$\omega_k$ is the highest root. The field $T_k$ in \eqref{eq:adj}
intertwines both screening families. Under either spectral
projection its only dominant monomial is the image of $Y_{k,0}$,
with coefficient one and no derivatives. The field is regular at
$t=1$ and reduces to the $k$th fundamental quantum affine $q$-character.
\end{theorem}
\begin{proof}
Lemmas~\ref{fund:adjoint-root-strings}--\ref{fund:adjoint-center} cover every screening color and show that both screening commutators vanish. At $t=1$,
\[
 S(P^d)\longrightarrow1\ (d\ge1),\qquad
 c_0\longrightarrow2,\qquad\kappa\longrightarrow0.
\]
The finite root orbit contains just one dominant root, namely
\(\theta\), and no \(Z_i\) in \eqref{eq:Zi} is dominant. Because
all shifts are powers of \(p\), the unique dominant projected normally ordered monomial
after either spectral specialization is \(Y_{k,0}\), with coefficient one and no derivatives. The classical screening
theorem identifies the result with the fundamental \(q\)-character.
There are $|\Phi|$ root terms and one zero-weight monomial per
vertex. The coefficient at $Z_c$ tends to two, giving a total
multiplicity of $|\Phi|+\operatorname{rank}\mathfrak g+1$, namely
$79,134,249$, respectively.

\end{proof}

\subsubsection*{The eight zero-weight monomials in \(E_8\)}

In this subsubsection we list the eight zero-weight normally
ordered monomials of the $E_8$ adjoint. The list identifies the
monomial at the branch vertex carrying the derivative in the adjoint square.

In the fixed numbering, \eqref{eq:Zi} gives
\[
\begin{array}{ll}
Z_1=Y_{1,12}/Y_{1,18},&
Z_2=Y_{2,13}/Y_{2,17},\\[2pt]
Z_3=Y_{1,16}Y_{3,13}/(Y_{1,14}Y_{3,17}),&
Z_4=Y_{4,14}/Y_{4,16},\\[2pt]
Z_5=Y_{5,13}Y_{6,16}/(Y_{5,17}Y_{6,14}),&
Z_6=Y_{6,12}Y_{7,17}/(Y_{6,18}Y_{7,13}),\\[2pt]
Z_7=Y_{7,11}Y_{8,18}/(Y_{7,19}Y_{8,12}),&
Z_8=Y_{8,10}/Y_{8,20}.
\end{array}
\]
Normal ordering is understood. The logarithmic correction is
\[
 -\kappa\nn{
 \frac{Y_{4,14}}{Y_{4,16}}\,
 \D\log\frac{Y_{4,14}Y_{4,16}}
 {Y_{2,15}Y_{3,15}Y_{5,15}}}.
\]
The reflection rule \eqref{eq:rootrec} determines all the root monomials.
Their classical specialization agrees with the formulas in \cite[Section 7.5]{DM}
after converting their labels by
\((1,\ldots,8)\mapsto(8,7,6,5,4,3,1,2)\).

\subsubsection{Checking the exponent arrays}\label{fund:weight-exponent-arrays}
In this subsubsection we express the reflection rule
\eqref{eq:rootrec} in terms of the weight exponents in the adjoint
field. For the $E_8$ adjoint square we test the two separations
$N=2,12$ used to construct $T_7$ and $T_1$. Adding the shifted
arrays tests dominance of the exponentials. Lemma~\ref{fund:adjoint-dominants}
also treats the other separations used below.

A weight is represented by $w=(\langle\beta,\alpha_i^\vee\rangle)_i$
and its monomial by a finitely supported array $m_{j,r}$. We start
with $w=e_k$ and an array whose only nonzero entry is $m_{k,0}=1$.
For each weight already obtained and each $i$ with $w_i>0$, the
next weight is $w'=w-w_i C_{\bullet i}$. Its array $m'$ is obtained from $m$
by adding, for each $r$ in the support of the original $i$th row
and $u=m_{i,r}$, the entries
\[
 -u\text{ at }(i,r),(i,r+2),\qquad
 u\text{ at }(j,r+1)\quad (j\sim i).
\]
Zero entries are omitted. Each descent decreases finite root
height, and the root system is finite. The first time we reach
$w'$, we assign it the array $m'$. Whenever another descent path
reaches $w'$, we compare the new array with the one already
assigned. These comparisons verify path independence at every
root reached from the highest root. The repeated-array column
counts additional descents reaching an already assigned weight.
\[
\begin{array}{c|r|r|r}
 &\text{distinct weights and arrays}&\text{equal repeated arrays}&
       \text{steps with }w_i=2\\\hline
 E_6&72&55&6\\ E_7&126&106&7\\ E_8&240&217&8
\end{array}
\]
On every array, a color with $w_i=0$ has empty $i$th row.
At each downward step with $w_i=1$, that row has one positive
entry. These are the two tests used for root strings not containing zero.

For the two specified poles of the $E_8$ adjoint square, we
adjoin the eight $Z_i$ arrays to the $240$ root arrays. At relative
argument $p^{-N}$, a pair $(m,n)$ has dominant product exactly when
$m_{j,r}+n_{j,r-N}\ge0$ at every position. At $N=2$ the products
passing this test are $Y_{8,0}Y_{8,2}$ and $Y_{7,1}$. At $N=12$
they are $Y_{8,0}Y_{8,12}$ and $Y_{1,6}$. Each occurs in a single
ordered pair. This calculation tests the exponential alone.
Different pairs giving the same nondominant exponential can
carry different jet polynomials. Both extraction of the full
Laurent coefficients and projection onto dominant terms as in
Lemma~\ref{qsc:dominant} retain these polynomials.

\subsection{Four spectral ratios for the adjoint product in type \texorpdfstring{\(E_8\)}{E8}}

In this subsection we bound the poles of the complete two-adjoint
product at the four ratios that occur among five consecutive
adjoints. At $z_a=p^{-2a}z_0$ for $0\le a\le4$, the ratio
$z_b/z_a$ for $a<b$ is $p^{-2(b-a)}$. We include the derivative at
the branch vertex in the contraction and use the dominant coefficients
to show that only adjacent pairs give poles in the full product.

In the numbering used here, the adjoint is \(T_8\).
The scalar notation is \(P=p^2\), \(D_u=u\partial_u\), and
\[
 S(v)=1+\frac{\kappa(1-P)v}{(1-v)(1-Pv)} .
\]
Two adjoint normally ordered monomials have the form
\(m=Y_{8,0}\prod_{i,r}A_{i,r}^{-h_{i,r}}\) and
\(n=Y_{8,0}\prod_{i,s}A_{i,s}^{-g_{i,s}}\). The index
\(r\) denotes evaluation at \(zp^{-r}\), as in
\eqref{eq:Zi}. We write $u_{i,s}(m)$ and $u_{i,s}(n)$ for the
exponents of $Y_{i,s}$ in $m$ and $n$, respectively.

\begin{lemma}\label{fund-lem:eight-scalar}
Here \(u\) is the second spectral argument divided by the first. The scalar contraction of the ordered pair \((m,n)\), divided by
the contraction of the two highest monomials, is \(\prod_k S(up^k)^{a_k}\), where
\[
 a_k=\sum_s g_{8,s}\mathbf 1_{k=-s-1}
       +\sum_{i,r,s}h_{i,r}u_{i,s}(n)\mathbf 1_{k=r-s-1}.
\]
The monomial $Z_c$ at the branch vertex carries the derivative
$J=D\log A_{4,15}$. For $J$ in the left input, $g_L$ records
its contraction with the right exponential. Similarly $g_R$ pairs
the left exponential with a right $J$. When both occur, $g_{LR}$
records their mutual contraction. Explicitly,
\begin{align*}
 g_L(u)&=\sum_s u_{4,s}(n)D_u\log S(up^{14-s}),\\
 g_R(u)&=-\sum_s u_{4,s}(m)D_u\log S(up^{s-16}),\\
 g_{LR}(u)&=D_u^2\log\bigl(S(u)S(u/P)\bigr).
\end{align*}
When both inputs have monomial $Z_c$, the polynomial multiplying the scalar product is
\[
 (c_0-\kappa(J_L+g_L))
 (c_0-\kappa(J_R+g_R))+\kappa^2g_{LR},
\]
where \(J_L\) and \(J_R\) are the logarithmic derivative \(J\) in the left and right factors, respectively, and \(c_0=2-\kappa(1+P)/(1-P)\) is the coefficient in \eqref{eq:adj}.
\end{lemma}
\begin{proof}
Removing the contraction of the two highest monomials leaves two pairings. The
left highest factor pairs with the right inverse roots, giving
the first sum in \(a_k\). The left inverse roots pair with the
entire right monomial, giving the second sum.

For each differentiated root we introduce an independent scale,
differentiate both its contraction and its normally ordered
factor, and then set the scale to one. The relative argument
is the right argument divided by the left, so its Euler
derivatives on the two sides have opposite signs. In the mutual
root contraction, only the two same-color weight factors of
the second root pair with the first. They account for the two
factors in \(g_{LR}\). The product rule gives the stated
polynomial, including the mutual contraction when both
derivatives act on it.
\end{proof}

\begin{lemma}\label{fund-lem:eight-certificate}
The complete product \(G_{88}(u)^{-1}T_8(x)T_8(ux)\) has at most a simple pole at \(u=p^{-2}\) and is regular at \(u=p^{-4},p^{-6},p^{-8}\).
\end{lemma}

\begin{proof}
By Lemma~\ref{fund:adjoint-dominants}, the contraction of the
two highest monomials is regular at all four ratios.
The only other dominant contribution occurs at \(p^{-2}\).
It comes from a derivative-free pair whose scalar factor has
a simple pole. Taylor expansion
of every other pair preserves its nondominant exponential.
Consequently all polar coefficients above the asserted bounds
have zero projection onto dominant terms. Each is screened, so
Lemma~\ref{fund:dominant-test} forces each to vanish.
\end{proof}

\subsection{Residues of mixed products at exceptional nodes}\label{fund:exceptional-residues}
In this subsection we give the pole and scalar normalization for
each mixed-product residue and use the end-node formula wherever
it applies. For the consecutive $E_8$ constructions, the bounds on
the adjoint square leave only adjacent-pair poles. The resulting
joint residue is independent of the extraction order.

For a pair $T_i(x)T_k(ux)$ we take the residue of
$f_{ik}(u)T_i(x)T_k(ux)\,du/u$ at $u=p^{-N}$. In the mixed
products in the table of Appendix~\ref{fund:mixed-table} we divide by
$\kappa$, except for $(i,k,N)=(8,8,12)$ in $E_8$, where the
divisor is $\kappa S(P^5)$.

In Bourbaki numbering, applying the leaf formula to nodes
\(1,6,2\) of \(E_6\) gives \(3,5,4\), respectively. In \(E_7\)
the adjoint \(T_1\) and minuscule \(T_7\) give the neighbors
\(3\) and \(6\). For node \(2\), the relevant product is
$f_{71}(u)T_7(p^4z)T_1(up^4z)$ at $u=p^{-7}$. The minuscule term $Y_{2,4}/Y_{1,7}$
has the sole relevant color-one root, with factor \(S(up^5)\).
For node $5$ the product is $f_{76}(u)T_7(p^2z)T_6(up^2z)$
at $u=p^{-3}$. Each divided residue has a unique dominant monomial
with coefficient one and no derivatives, by
Lemma~\ref{fund:mixed-channels}. The resulting \(T_2\) supplies
node \(4\) by the end-node residue formula.
Lemma~\ref{fund:first-descendant} determines its first monomial
obtained by simple-root lowering, including its coefficient.

In $E_8$ the residue of the adjoint square at $p^{-2}$ gives
node $7$. A second pole of the same product, at $u=p^{-12}$,
gives node $1$. With the left field at $p^6z$, the denominator
of $Y_{1,6}/Y_{8,12}$ cancels the undifferentiated highest term
on the right. The two left root factors of color eight have
indices $1,11$, giving the relative contraction $S(u)S(up^{10})$.
The normalized output coefficient is
\[
 (\kappa S(P^5))^{-1}\!\Res_{u=p^{-12}}S(u)S(up^{10})\,du/u=1.
\]
Here $S(P^{-6})=S(P^5)$ and the second factor has residue $\kappa$. An end-node residue of the resulting $T_1$ gives $T_3$ at $p^{-2}$. The fields at nodes $7,6,5,4$ respectively obey
\[
 T_{9-r}(z)=\kappa^{-1}\Res_{u=p^{-r}}
 f_{8,10-r}(u)T_8(p^{r-1}z)T_{10-r}(up^{r-1}z)\,du/u,
 \quad 2\le r\le5.
\]
The remaining $T_2$ is the logarithmic residue of
$f_{81}(u)T_8(p^5z)T_1(up^5z)$ at $p^{-8}$ divided by $\kappa$.
The four pair bounds needed for the iteration are those of
Lemma~\ref{fund-lem:eight-certificate}.

For the longer strings, we use the product of $r\le5$ adjoints
at independent positions $z_0,\ldots,z_{r-1}$, divided by all
pairwise contractions of their highest monomials.
Its only possible pole divisors are pair divisors by
\eqref{quant:relprod}. Rational reciprocity puts a chosen pair
next to one another without changing the complete normalized product.
Lemma~\ref{ex:context-regular} then bounds its pole order with
all other arguments independent by the two-field pole order.
Each pair divisor is prime in the ring of independent Laurent
arguments. Canceling its factors at the generic point therefore
cancels them before any intersection is taken.

At $z_{a+1}=p^{-2}z_a$, each nonadjacent pair has one of the
three regular ratios. The only possible local denominators are
therefore the adjacent factors $\delta_a=1-p^2v_a$, each to the
first power, where $v_a=z_{a+1}/z_a$. These $\delta_a$ form
independent local coordinates. The coefficient of
$\prod_{a=0}^{r-2}\delta_a^{-1}$ is the cleared numerator at the
intersection. Since
\[
 \frac{dv_a}{v_a}=-\frac{d\delta_a}{1-\delta_a},
\]
the iterated logarithmic residue in the ratios $v_a$ is this
value times $(-1)^{r-1}$, in every order of extraction.

This order independence concerns the fixed normalization by
the pairwise contractions of the original highest monomials.
When a pair is replaced by its residue, the next two-field
product uses the new highest monomial.
The change contributes the scalar of Lemma~\ref{ex:normal-cov}.
For example, replacing the last two of three adjoints by their
residue changes the normalization by the ratio
\[
 \frac{f_{88}(u)f_{88}(p^{-2}u)}{f_{87}(p^{-1}u)}
   = S(up^{-2}),\qquad u=z_1/z_0 .
\]
Indeed the product of their highest monomials in normal order is
$\nn{Y_7(p^{-1}z_1)A_8(p^{-1}z_1)}$, so the quotient is the
inverse contraction with the extra root. Its value at $u=p^{-2}$
is $S(P^{-2})=S(P)$.

Since each adjacent divisor occurs at most once, the common highest exponential
enters only through its value at the intersection. Its quotient
by the output highest field is a finite product of roots, as
expressed by the identity
\[
 \nn{\prod_{a=0}^{r-1}Y_8(zp^{r-1-2a})}
 =\nn{Y_{9-r}(z)\prod_{a=1}^{r-1}\prod_{b=0}^{r-a-1}
 A_{9-a}(zp^{r-a-1-2b})}.
\]
The identity telescopes along the simply laced chain from its
endpoint. It allows us to take all derivatives in the root factors
at each successive residue along the chain. For nodes $1$ and $2$,
Lemma~\ref{fund:mixed-channels} identifies the unique dominant
contributions and computes their scalar factors. The resulting
classical symbol is screened and has one dominant monomial of
coefficient one. By Lemma~\ref{lem:classical} and the uniqueness
of the dominant monomial of a fundamental character, this symbol
is the corresponding fundamental character.

\subsection{The nonspinor fields of \texorpdfstring{\(D_n\)}{Dn} from spinor products}
In this subsection we construct each nonspinor fundamental field
of $D_n$ from spinor currents. The left input is fixed, and the
parity of the half-separation determines the right input. The unique
nonhighest dominant pair determines the residue normalization
in every rank and identifies the classical specialization as the
required fundamental character.

The Dynkin diagram has chain \(1-2-\cdots-(n-2)\) and leaves
\(n-1,n\) attached to \(n-2\), with \(n\ge4\). Parameters are generic,
and the classical limit means \(t=e^\varepsilon\to1\) with \(q\) fixed.
We use
\[
 p=q/t,\qquad P=p^2,\qquad
 S(u)=\frac{(1-q^2u)(1-t^{-2}u)}{(1-u)(1-Pu)},\qquad
 \kappa=\frac{(1-q^2)(1-t^{-2})}{1-P}.
\]
The scalar \(f_{ab}(u)\) is fixed by
\[
 f_{ab}(u)Y_a(x)Y_b(ux)=\nn{Y_a(x)Y_b(ux)}.
\]

The two spinor currents \(T_n,T_{n-1}\) have the minuscule
spinor monomials with \(q\) replaced by \(p\), each with coefficient
one. They commute with both families of
screening charges by the spinor formulas and screening result of
\cite[Section~5.2.4, formula~(38), and Proposition~10]{Assakaf}.
The monomial recursion gives their finite expansions. These two
derivative-free currents suffice for the interior construction.

We take products and Laurent coefficients in the
normally ordered Fock completion of \cite{FR}.
By Lemma~\ref{qsc:principal} each polar coefficient of the
normalized product intertwines both screening families. The
logarithmic residue is a linear combination of these coefficients.
The pole order bounds the number of Taylor terms required.

For \(0\le k\le n-2\), the parameters are
\[
 s_k=n-1-k,\qquad
 b_k=\begin{cases}n,&s_k\text{ odd},\\n-1,&s_k\text{ even},\end{cases}
 \qquad
 N_s=\kappa\prod_{r=1}^{\lfloor(s-1)/2\rfloor}S(P^{2r}).
\]
The empty product is one. The two arguments are separated by $2s_k$
steps of $p^{-1}$, so the right current is $T_n$ for $s_k$ odd
and $T_{n-1}$ for $s_k$ even. The case $k=0$ is auxiliary in
Lemma~\ref{dn:lem:selected}. For $1\le k\le n-2$ the field is
\begin{equation}
 \boxed{\displaystyle
 T_k(z)=\frac1{N_{s_k}}
 \Res_{u=p^{-2s_k}}
 f_{n,b_k}(u)T_n(p^{s_k}z)T_{b_k}(up^{s_k}z)\frac{du}{u}}
 \label{dn:eq:construction}
\end{equation}

The inputs in each product are derivative-free spinor currents.
The residue can contain root derivatives, of order bounded by the
scalar pole order.

\subsubsection{The two dominant monomial products}

In this subsubsection we determine which pairs of spinor
monomials give a dominant exponential. Besides the product of
the two highest monomials, a lowering path gives a second such
product. The finite spinor weights show that there are no others.

The shifted fields are \(Y_{i,r}=Y_i(xp^{-r})\), and the root monomials are
\[
 A_{i,r}=\frac{Y_{i,r-1}Y_{i,r+1}}{\prod_{j\sim i}Y_{j,r}}.
\]
The known minuscule monomials are generated from \(Y_{n,0}\) or
\(Y_{n-1,0}\) by replacing a positive factor \(Y_{i,r}\) through
multiplication by \(A_{i,r+1}^{-1}\). Every weight occurs once. All spectral indices are nonnegative. A monomial is \emph{right-negative} in this indexing convention
if all its nonzero exponents at its greatest spectral index are negative.

\begin{lemma}\label{dn:lem:negative}
Every nonhighest monomial of either spinor current is right-negative.
The product of two right-negative monomials is right-negative.
\end{lemma}
\begin{proof}
The first lowering of a highest monomial has a negative factor at index
two and positive factors at index one. If the current greatest index is \(R\), with only negative
exponents there, lowering a positive factor at index \(r\)
requires \(r\le R-1\). If \(r\le R-2\), the newly
added positive factors have index \(r+1<R\), so the old negative highest
index persists. If \(r=R-1\), the newly added factor \(Y_{i,r+2}^{-1}\)
is negative at the strictly larger index \(R+1\), while every new
positive factor has index \(R\). This proves the first assertion by
induction along any lowering path. The product assertion follows by
taking the larger of the two greatest indices; at that index no positive
exponent is available to cancel a negative one.
\end{proof}

\begin{lemma}\label{dn:lem:selected}
The spinor current \(T_n(x)\) contains, for every \(0\le k\le n-2\),
the monomial
\[
 m_k=\frac{Y_{k,s_k}}{Y_{b_k,2s_k}},\qquad Y_{0,r}=1.
\]
Its inverse-root factors at color \(b_k\) occur exactly at indices
\[
 2s_k-1,\ 2s_k-5,\ 2s_k-9,\ldots>0,
\]
each with multiplicity one.
\end{lemma}
\begin{proof}
The first lowering, at node \(n\), gives
\(m_{n-2}=Y_{n-2,1}/Y_{n,2}\). For a term \(m_k=Y_{k,s}/Y_{b,2s}\), where \(s=n-1-k\),
the other spinor node is denoted \(b'\). The lowering sequence is
\[
 k,k+1,\ldots,n-2,b'.
\]
The successive root factors on the chain have indices
\(s+1,s+2,\ldots,2s\), and the last spinor factor has index \(2s+1\).
The intermediate positive factors telescope, giving
\[
 m_k\left(\prod_{i=k}^{n-2}A_{i,s+1+i-k}^{-1}\right)
 A_{b',2s+1}^{-1}
 =\frac{Y_{k-1,s+1}}{Y_{b',2s+2}}=m_{k-1}.
\]
Each lowering is admissible because the preceding step supplies
the required positive \(Y\)-factor. At \(k=1\) the numerator
disappears, giving \(m_0\).

The spinor lowerings alternate between \(n,n-1,n,n-1,\ldots\)
at indices \(1,3,5,7,\ldots\). Reading the occurrences of
the final spinor color backward from the last step gives the
stated progression with spacing four.
\end{proof}

For example, in $D_5$ the first three selected terms of $T_5$ are
\[
 m_3=\frac{Y_{3,1}}{Y_{5,2}},\qquad
 m_2=\frac{Y_{2,2}}{Y_{4,4}},\qquad
 m_1=\frac{Y_{1,3}}{Y_{5,6}}.
\]
For $m_1$ the lowerings in color $5$ occur at indices $1,5$.
The corresponding normalization is $N_3=\kappa S(P^2)$.

\begin{proposition}\label{dn:prop:dominance}
For \(1\le k\le n-2\), \(s=s_k\), and \(b=b_k\), exactly two ordered
pairs of monomials in \(T_n(x)T_b(xp^{-2s})\) have dominant
product. Their products are
\[
 Y_{n,0}Y_{b,2s},\qquad
 m_kY_{b,2s}=Y_{k,s}.
\]
In both pairs the input monomials have coefficient one before
the contraction factor is included.
\end{proposition}
\begin{proof}
By Lemma~\ref{dn:lem:negative} the product of two nonhighest
spinor monomials is right-negative. If the left monomial is highest and the
right is nonhighest, the latter's greatest index is strictly greater
than zero after the positive shift \(2s\), and its negative exponents
cannot be canceled by \(Y_{n,0}\). Consequently the right monomial of
every dominant product must be its highest term \(Y_{b,2s}\).

Dominance at every spectral position implies dominance of the sum
of the finite weights. This gives a short list of left weights
$\lambda$ for which $\lambda+\omega_b$ lies in the dominant
$D_n$ chamber. Cancellation at position $2s$ will select one of
the nonhighest candidates.
In orthonormal coordinates \(e_1,\ldots,e_n\), the weights of
the left spinor are
\[
 \lambda=\tfrac12\sum_{r=1}^n\sigma_re_r,\qquad
 \sigma_r\in\{1,-1\},\quad\prod_r\sigma_r=1.
\]
A vector \(\sum_r x_r e_r\) is dominant precisely when
\(x_1\ge x_2\ge\cdots\ge x_{n-1}\ge|x_n|\).
For \(b=n\), the coordinates of \(\lambda+\omega_n\) are zero or one.
Apart from the highest sum \(2\omega_n\), they must be a prefix of
ones followed by zeros, yielding \(\omega_j\) for \(0\le j\le n-2\)
with \(n-j\) even. Here \(\omega_0=0\). The excluded prefix of length
\(n-1\) has the wrong spinor parity.

For \(b=n-1\), the first \(n-1\) coordinates are zero or one and the
last is zero or minus one. A last coordinate minus one would force all
earlier coordinates to be one, again giving the wrong spinor parity.
With last coordinate zero, one obtains the highest sum
\(\omega_n+\omega_{n-1}\), or \(\omega_j\) with \(n-j\) odd.

Every allowed nonhighest left weight occurs in a single
spinor monomial. Lemma~\ref{dn:lem:selected} identifies this
monomial as \(m_j=Y_{j,s_j}/Y_{b,2s_j}\). Its denominator
cancels \(Y_{b,2s}\) exactly when \(s_j=s\), or equivalently
\(j=k\). Both input monomials have coefficient one.
\end{proof}

\subsubsection{The quantum coefficient and the classical limit}

In this subsubsection we compute the scalar residue of the
selected spinor pair and show that the divided residue is regular
at $t=1$. The dominant term identifies its classical
specialization with the required fundamental character.

\begin{lemma}[The selected spinor coefficient]\label{dn:contact-scalar}
For the pair \(m_k,Y_{b,2s}\) of
Proposition~\ref{dn:prop:dominance}, with $s=s_k$ and $b=b_k$,
the relative factor is
\[
 R_k(u)=\prod_{a=0}^{\lfloor(s-1)/2\rfloor}S(up^{2s-2-4a}),
\]
and its residue with measure $du/u$ at $u=p^{-2s}$ is $N_s$. This pole
is simple. The selected highest coefficient after division by $N_s$
is one and has no derivative.
\end{lemma}
\begin{proof}
The contraction of a left root-lowered monomial
\(m=Y_n\prod A_{i,r}^{-h_{i,r}}\) with the highest right field \(Y_b\),
normalized by \(f_{nb}\), is
\[
 \prod_r S(up^{r-1})^{h_{b,r}}.
\]
This is the root--weight contraction obtained from \eqref{quant:ay} and \eqref{quant:relprod}.
For \(m_k\), Lemma~\ref{dn:lem:selected} therefore gives
\[
 R_k(u)=\prod_{h=0}^{\lfloor(s-1)/2\rfloor}
 S(up^{2s-2-4h}).
\]
At \(u=p^{-2s}\), only the factor \(h=0\) has a pole. Since
\[
 \Res_{v=P^{-1}}S(v)\frac{dv}{v}=\kappa,
 \qquad S(P^{-1-2h})=S(P^{2h}),
\]
we obtain the exact normalization
\[
 \Res_{u=p^{-2s}}R_k(u)\frac{du}{u}
 =\kappa\prod_{h=1}^{\lfloor(s-1)/2\rfloor}S(P^{2h})=N_s.
\]
This pole is simple, so the selected highest term carries no derivative.
The relative contraction of the two highest terms is one and has zero residue.

\end{proof}

\begin{lemma}[Regularity of the spinor residue]\label{dn:contact-regularity}
The field in \eqref{dn:eq:construction} is regular at $t=1$.
A derivative of total order $J$ in its normally ordered expansion has
coefficient $O(\varepsilon^J)$ for $t=e^\varepsilon$.
\end{lemma}
\begin{proof}
The normalized contractions of individual monomial pairs are
finite products
\[
 R(u)=\prod_{a,b}(1-uq^at^b)^{-c_{a,b}},\qquad
 \sum_b c_{a,b}=0.
\]
In the coordinate \(u=q^{-2s}e^{\varepsilon\xi}\), the pole
\(u=p^{-2s}\) lies at \(\xi=2s\). Only the factors with
\(a=2s\) can vanish as \(\varepsilon\to0\). Their leading terms
are \(-\varepsilon(\xi+b)\), and their total power of
\(\varepsilon\) is zero. The measure \(du/u=\varepsilon\,d\xi\)
supplies the factor needed for division by
\(N_s=2\varepsilon+O(\varepsilon^2)\). At each parameter order
only finitely many Taylor terms enter the residue. A derivative
of total order \(J\) has coefficient \(O(\varepsilon^J)\) by
the same calculation as in Lemma~\ref{lem:balance}.

\end{proof}

\begin{theorem}[Fundamental fields from the two spinor currents]\label{dn:thm:allD}
For every $n\ge4$ the two spinor currents give all the remaining
fundamental fields of $D_n$ by \eqref{dn:eq:construction}.
For $1\le k\le n-2$ the normalized product in that formula has a
simple pole at $u=p^{-2s_k}$. The resulting $T_k$ is a finite sum
of shifted normally ordered monomials and spectral derivatives.
It intertwines both screening families and has highest term
$Y_k(z)$ with coefficient one and no derivatives. It is regular at
$t=1$ and reduces to the fundamental quantum affine $q$-character
with highest monomial $Y_k(z)$.
\end{theorem}
\begin{proof}
Lemma~\ref{dn:contact-scalar} gives a simple pole for the selected
pair. By Proposition~\ref{dn:prop:dominance} the only other dominant
pair is regular. Taylor expansion preserves the exponential of
each pair at the prescribed ratio. Thus every coefficient of pole
order at least two of the full product has zero dominant projection.
It is screened by Lemma~\ref{qsc:principal} and hence vanishes by
Lemma~\ref{qsc:dominant}. The selected pair has nonzero residue,
so the full pole is simple. The finite rational contractions require
only finitely many Taylor coefficients, and
Lemma~\ref{dn:contact-regularity} gives regularity and the
derivative estimate.

Both spinor inputs commute with the screening charges, so the
residue does as well. Dividing the plus-screening commutator by
\(\varepsilon\) and specializing places the derivative-free
limit in the classical screening kernel. Positive-order derivative
terms already carry a factor of \(\varepsilon\) and disappear
in this calculation.

Of the two dominant pairs in Proposition~\ref{dn:prop:dominance},
the pair of highest terms has zero residue. The other contributes
$Y_k$ with coefficient one after division. To apply the classical
screening-kernel theorem of \cite{FM} over $\C(q)$, we regard
the spectral shifts as labels. The maps $\mathsf d_i^0$ of
Proposition~\ref{atlas:prop:classical-one-color} are then defined
over $\C$. Their common kernel is the kernel of the map to the
direct sum of their targets. Flatness of scalar extension gives
\[
 \bigcap_i\ker\bigl(\mathsf d_i^0\otimes 1\bigr)
   =\left(\bigcap_i\ker\mathsf d_i^0\right)\otimes_{\C}\C(q).
\]
Thus the dominant coefficients still determine an element of
the classical screening kernel over $\C(q)$. The fundamental
character has
the same single dominant term by the level-one case of the
Kirillov--Reshetikhin specialness theorem \cite{Hernandez}.
This identifies the classical symbol. The selected simple pole
also gives the asserted highest term without derivatives.

\end{proof}

\subsection{Root derivatives in successive residue constructions}
In this subsection we locate the derivatives produced by a
residue. Factoring out the common highest exponential reduces the
calculation to root factors. For $E_8$, the relative spectral
indices show that the differentiated factors remain inverse
roots after the output field is normalized.

For two fundamental fields with finite expressions in roots and
their logarithmic derivatives, we write the normalized product as
$\nn{H(u)G(u)}$. Here $H(u)$ is the product of the two highest
exponentials in normal order and $G(u)$ is a finite meromorphic
expression in root fields and their jets. At the prescribed ratio
$u=b$, the factor $H(u)$ is regular and invertible in the algebra
of normal symbols. Thus a simple pole of the full product, as in
Theorem~\ref{dn:thm:allD}, is a simple pole of $G(u)$, with
\[
 \Res_{u=b}\nn{H(u)G(u)}\,\frac{du}{u}
   =\nn{H(b)\,\Res_{u=b}G(u)\,\frac{du}{u}}.
\]
If $H(b)$ equals the new highest monomial
$Y_{\rm out}$ times a finite product of root fields, every
derivative in the residue after factoring out $Y_{\rm out}$ is
a root derivative.

For an end-node residue this quotient is given by the definition of $A_i$.
For the consecutive exceptional residues it is the product following
Lemma~\ref{fund-lem:eight-certificate}. For the other mixed rows, the quotient is obtained by dividing
the product of the highest monomials by the product of the selected
lowered term and the right highest term.
The quotient is the product of the root fields of the lowered
input. The selected term, centered at the output argument, is
the required highest monomial. The full Taylor expansion of the
Wick formula in Proposition~\ref{p:wick} gives the pole order.
Equivalently, the dominant terms identified by
Lemma~\ref{fund:mixed-channels}, together with screening and
Lemma~\ref{qsc:dominant}, exclude higher polar coefficients.
For the spinor products the highest and selected terms and their
contractions are computed in Proposition~\ref{dn:prop:dominance}
and the proof of Theorem~\ref{dn:thm:allD}. The dominant terms of these tests use the projected normally ordered monomials of
the full inputs. Thus every constructed fundamental field admits
the required expression with logarithmic root derivatives only.

\begin{lemma}[Spectral separation of root factors]
\label{fund:reference-disjointness}
All indices are measured from the left highest argument $x$.
In every mixed or end-node residue constructing the $E_8$
fundamental fields, the roots with positive exponent in
$H|_{u=p^{-N}}/Y_{\rm out}$ have indices at most $N-1$, where
the pole is at relative argument $p^{-N}$. All root factors
differentiated in the moving right input have indices at least
$N+1$, and no differentiated root factor already present in the
left input occurs with positive exponent in this quotient.
\end{lemma}
\begin{proof}
In each mixed row of Lemma~\ref{fund:mixed-channels}, the
quotient records the positive root multiplicities of the
selected left term. This term has last occupied index $N$. For a
nonnegative inverse-root array the largest center produces a
negative exponent one step beyond that center, so the centers
in the quotient are at most $N-1$. In a leaf exchange the
quotient is a single root at index $1$ and $N=2$.

On the right, Corollary~\ref{fund:depth-support} places the
inverse-root centers at positive indices relative to the
right highest term. Their absolute indices are therefore at
least $N+1$, even after differentiation.

It remains to check derivatives already present on the left.
In the mixed rows the left field is the adjoint. Its only
derivative occurs at index $15$, whereas $N\le12$. The
remaining leaf step has $T_1$ on the left. In its construction
at $N=12$ the output is centered at index $6$, so the left
derivative has relative index $15-6=9$ and all right
derivatives have relative indices at least $12+1-6=7$.
Both bounds exceed the quotient index $1$ in the leaf step.

\end{proof}

\Needspace{5\baselineskip}
\begin{lemma}[Derivatives of inverse-root factors in type $E_8$]
\label{fund:inverse-root-derivatives}
In each of the constructed fundamental fields of type $E_8$,
every normally ordered term after its highest monomial is factored out can
be written as a scalar combination of products of factors
$D^a(A_j(w)^{-1})$, $a\ge0$. All $w$ are on its exact $p$-lattice.
\end{lemma}

\begin{proof}

For the adjoint every differentiated term is on $Z_c$. By
Lemma~\ref{fund:simple-root-arrays},
$Z_c=M_{\alpha_c}A_{c,L+1}^{-1}$. Since $D(A^{-1})=-A^{-1}D\log A$,
the derivative correction is
$\kappa\nn{M_{\alpha_c}D(A_{c,L+1}^{-1})}$. Thus the derivative
acts on an inverse-root factor still present in the term.
The other terms have nonnegative
arrays of inverse-root multiplicities by the descent and the two-term
formulas for the zero-weight monomials.

In a residue construction, the left argument is $x$ and the
right argument is $p^{-N}x$ at the pole. We first factor out the
moving highest monomial $H$ as above, and differentiate each
prescribed root factor at its own independent argument. After Wick
expansion the Laurent operation acts on rational scalars and
on Taylor coefficients of the root factors in the moving
right input. The latter are again derivatives of their
individual inverse-root factors, by Leibniz. Because the
complete pole is simple, $H$ enters only by its value at
the pole. To express the output relative to its own
highest monomial we multiply the residue by the
quotient $H|_{u=p^{-N}}/Y_{\rm out}$.

We collect terms with the same exact exponential before
canceling any root factors. For each surviving monomial,
Corollary~\ref{fund:depth-support} and the dominant-monomial
calculation for its residue give a nonnegative array of
inverse-root multiplicities. All shifts are powers of $p$,
so setting $t=1$ preserves each index and the same conclusion
holds for the exact array. Thus the positive root factors of
the quotient must all cancel. By
Lemma~\ref{fund:reference-disjointness} only undifferentiated
inverse roots occur at their positions. The remaining derivatives
therefore still act on inverse-root factors. Induction in the
construction order proves the assertion for all eight fields.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{qsc:primitives}]
For the derivative-free inputs of types \(A,B,C,G_2\), the
\(D\) spinors, the \(E_6,E_7\) minuscule inputs and the
\(F_4\) endpoints, the lowering construction starts at \(Y_i(z)\). In the known lowering
formulas the root step on a positive \(Y_j(Z)\) divides by
\(A_j(Zq_j^{-1}t)\), as in \cite[Section~4.1 and
Theorem~4]{Assakaf}. Under both spectral projections, at \(t=1\) and at
\(q=1\), this root has
right endpoint at the starting weight factor and introduces weights
only at or below that index. Applying this observation to the
actual two-parameter steps gives nonnegative projected root
counts with right endpoint at most zero, including when several
exact labels coalesce. The sole dominant projected normally ordered monomial is the
highest, since the leftmost endpoint of any nonempty array of root multiplicities
has a negative entry strictly below zero.

For the exceptional adjoints, the root arrays in
\eqref{eq:rootrec} have distinct finite weights. Only the
highest root is dominant among roots of these simply laced
irreducible systems, and the explicit \(Z_i\) in \eqref{eq:Zi}
are nondominant. All exact arguments are powers of \(p\)
times the common argument, so a normally ordered monomial is dominant in
the spectral projection at \(t=1\) if and only if it is dominant in the
projection at \(q=1\). The support statement now follows
from Corollary~\ref{fund:depth-support}, including on the
monomial at the branch vertex carrying the derivative correction. For the $D$ spinor products
Proposition~\ref{dn:prop:dominance} identifies the sole dominant
normally ordered monomial of the residue, with coefficient one and no derivatives. The
mixed exceptional rows of Lemma~\ref{fund:mixed-channels} do
the same in their construction order. Every same-length leaf
step preserves the assertion by Theorem~\ref{thm:leaf}.
This covers the remaining \(E_6,E_7,E_8\) fields and both
interior \(F_4\) fields. The pole calculations and derivative arguments above
give the exact rational products of root fields and derivative polynomials, and the
regularity estimate gives their reductions at $t=1$.

Finally, the projections of each exact array $n$ agree with the
nonnegative arrays obtained by lowering, by uniqueness in
Corollary~\ref{fund:depth-support}. The right endpoint bound is
$r+d_l\le0$ at $t=1$ and bounds the center by $-1$ at $q=1$.
For each color the total root count in either projection is the
corresponding entry of $n(1,1)$. This vector is nonzero for
every nonhighest term, since the finite weight decreases by a
nonzero sum of simple roots. Thus both projections are nonzero.
\end{proof}

\section{Residues of products of exceptional fundamental fields}\label{app:fundamental-residues}

In this appendix we compute the Laurent coefficients used to
construct the exceptional fundamental fields in
Appendix~\ref{sec:fundamental}. For each pair of terms we expand
the scalar contraction and the normally ordered factor at the
pole. The screening equations then allow us to use the dominant
monomials to identify coefficients of the complete product,
where higher poles of individual pairs can cancel.

In this appendix an index $s$ on a weight or root field denotes the
argument $p^{-s}z$ in simply laced type, where $p=q/t$, and $D=z\partial_z$ denotes Euler differentiation. The two independent parameters
$q,t$ are generic. The \emph{finite support} of a normally ordered expression is the set of
its exponential monomials. The coefficient at each monomial is a
polynomial in logarithmic derivatives. We retain these polynomials
in the Laurent expansion and compute their contributions together
with those of the scalar contractions.

\subsection{Expansion at a pole of two fields}

In this subsection we compute the scalar contraction and the
Taylor expansion at a fixed ratio of spectral arguments. The
coefficient of a normally ordered monomial is the sum over all
pairs producing it. This sum accounts for cancellation between
different pairs.

Two exponential terms have the form
$m=Y_{i,0}\prod A_{j,s}^{-h_{j,s}}$ and
$n=Y_{l,0}\prod A_{j,s}^{-g_{j,s}}$, where $u_{j,s}(m)$
denotes the exponent of $Y_{j,s}$ in $m$.
The inverse-root multiplicities $h$ can be recovered directly
from these weight exponents. For the difference
$\Delta_{j,s}=\mathbf1_{(j,s)=(i,0)}-u_{j,s}(m)$, the finite array
$h$ is zero if $\Delta=0$. Otherwise, if $s_0$ is the first occupied
index of $\Delta$, we have $h_{\bullet,s_0-1}=h_{\bullet,s_0}=0$.
For $s\ge s_0$ all colors at the next spectral index are determined by
\begin{equation}\label{fund:lower-array}
 h_{j,s+1}=\Delta_{j,s}-h_{j,s-1}+\sum_{a\sim j}h_{a,s}.
\end{equation}
Indeed, the exponent of $Y_{j,s}$ in $\prod A_{a,r}^{h_{a,r}}$
is $h_{j,s-1}+h_{j,s+1}-\sum_{a\sim j}h_{a,s}$. Solving
for $h_{j,s+1}$ gives \eqref{fund:lower-array}. Once two successive
indices beyond the support of $\Delta$ have zero entries in every
color, all subsequent entries vanish. For the $E_8$ adjoint all
nonzero entries of the root arrays lie in $1\le s\le29$.

\begin{lemma}\label{fund:laurent-rule}
For the ordered pair $(m,n)$ with inverse-root multiplicities
$h$ and $g$, respectively, we write $u=p^{-N}(1+w)$. Thus
$1-u/p^{-N}=-w$ and $du/u=dw/(1+w)$. The logarithmic residue of
a summand $F(w)$ is $[w^{-1}](F(w)/(1+w))$. For a double pole, for
example, this is $F_{-1}-F_{-2}$, where $F_j=[w^j]F(w)$.
The relative contraction is
\[
 R(w)=\prod_k S\bigl(p^{k-N}(1+w)\bigr)^{a_k},\qquad
 a_k=\sum_s g_{i,s}\mathbf1_{k=-s-1}
       +\sum_{j,r,s}h_{j,r}u_{j,s}(n)\mathbf1_{k=r-s-1}.
\]
The variables $E_{j,s}^{(d)}$ represent $D^d\log Y_{j,s}$ in a
normal symbol, and $L_d(n)=\sum_{j,s}u_{j,s}(n)E_{j,s+N}^{(d)}$.
In the normally ordered factor, $n_{[N]}$ denotes the monomial
obtained by adding $N$ to each index of $n$. After removal of
$m\,n_{[N]}$, the normally ordered factor has Taylor series
\begin{equation}\label{fund:taylor-rule}
 V_n(w)=\exp\left(\sum_{d\ge1}
       \frac{(\log(1+w))^d}{d!}L_d(n)\right).
\end{equation}
For each occurrence of a logarithmic derivative we introduce a
separate multiplicative scale. We apply the corresponding Euler
derivatives to the Wick factors before setting the auxiliary scales
to one. When we use a neutral ratio of root fields to represent a
logarithmic derivative, we subtract the polynomial in lower
derivatives recursively. The resulting Laurent coefficient is a
polynomial in the $E_{j,s}^{(d)}$.
\end{lemma}

\begin{proof}
The left highest monomial paired with the right inverse
roots gives the first sum in $a_k$. The left inverse roots
paired with the entire right monomial give the second.
Taylor expansion of $\log n(p^{-N}(1+w)z)$ in $\log(1+w)$
and exponentiation in normal order give
\eqref{fund:taylor-rule}. In particular, the first terms are
\[
 V_n(w)=1+wL_1(n)+\tfrac12w^2
 \bigl(L_2(n)-L_1(n)+L_1(n)^2\bigr)+O(w^3).
\]

The derivative $D^d\log A_j(bz)$ is obtained by applying
$\partial_v^d$ to $\log A_j(e^v bz)$ at $v=0$. Equivalently,
the $d$th derivative of the neutral ratio
$A_j(e^v bz)/A_j(bz)$ gives this term plus a polynomial in
lower derivatives, which we subtract recursively. A distinct
auxiliary variable for each occurrence lets the product rule
retain contractions between derivatives from different inputs.
We differentiate the rational germ before specializing the
scales. Each term then has exponential $m\,n_{[N]}$ and a
polynomial coefficient of the stated form.
\end{proof}

To compute the scalar part to any prescribed Laurent order, we
use $x=p^{k-N}$, $P=p^2$, and $U=1+P-\kappa(1-P)$. The numerator and
denominator of $S(x(1+w))$ have coefficient lists
\[
 (1-Ux+Px^2,-Ux+2Px^2,Px^2),\quad
 (1-(1+P)x+Px^2,-(1+P)x+2Px^2,Px^2).
\]
If the denominator starts in degree $b$, we write
$S(x(1+w))=w^{-b}\sum_{j\ge0}s_jw^j$. For $x=p^{k-N}$
the numerator has nonzero constant term at generic $q,t$, so
$s_0\ne0$. With $b_0+b_1w+b_2w^2$ the denominator after removal
of $w^b$, and $c_0+c_1w+c_2w^2$ the numerator, the coefficients are
\[
 s_j=\frac{c_j-\sum_{d=1}^{\min(j,2)}b_ds_{j-d}}{b_0},
 \qquad c_j=0\quad(j>2).
\]
Missing list entries are zero. We collect all powers of $w$ first.
The binomial expansion then gives each integer power of the remaining
units, including negative powers. Convolution through the required
degree gives the desired Laurent coefficient.

\subsection{Bounding pole orders by dominant monomials}

In this subsection we use the screening equations to test the
Laurent coefficients of an exceptional product. A coefficient can
survive only if its projected support contains a dominant
monomial. The adjoint arrays then give bounds on the poles of
the complete product.

\begin{lemma}[A pole bound from the dominant terms]\label{fund:dominant-test}
In the charged realization of Theorem~\ref{loc:finite-input},
a $Q^+$-screened Laurent coefficient admitting a finite normally
ordered expression in weight fields and their jets is determined
by its dominant projection. This projection retains
the full jet polynomial at each exact exponential whose weight labels
become dominant at $t=1$.

In particular, if every polar coefficient of a normalized screened
product has this form and the coefficients of order $-j$ for $j>d$
have zero dominant projection, then the pole order is at most $d$.
It suffices that no dominant exponential occur at these orders.
\end{lemma}

\begin{proof}
The first assertion is Lemma~\ref{qsc:dominant}. As in
Appendix~\ref{fund:sec:support}, the projection tests the exact
support before combining terms whose labels coincide at $t=1$ or
specializing their coefficients. Indeed, $T(z)-T(tz)$ can vanish at
$t=1$ and have a nonzero first Taylor coefficient.
Lemma~\ref{qsc:principal} gives the screening equation separately at
each polar order. Applying injectivity at every order $-j$ with
$j>d$ proves the bound.
\end{proof}

The \(E_8\) adjoint has just one dominant projected normally ordered monomial.
By Corollary~\ref{fund:depth-support}, all its nonhighest normally ordered monomials
have only negative nonzero exponents at their largest occupied
spectral index in the convention \(Y_{i,r}\).
Thus for any \(N>0\) a dominant product must use the right
highest monomial, and the test needs only the left adjoint arrays.
The first four separations below occur in consecutive strings of
adjoints. The separation $N=12$ gives $T_1$, and $N=14$ provides
an additional regularity check.

\begin{lemma}\label{fund:adjoint-dominants}
For \(N=2,4,6,8,12,14\), the contraction of the two highest
monomials in the \(E_8\) adjoint square is regular. The only
other dominant pairs are
\[
 (Y_{7,1}/Y_{8,2},\ Y_{8,2})\quad(N=2),\qquad
 (Y_{1,6}/Y_{8,12},\ Y_{8,12})\quad(N=12).
\]
Both have no derivative factors. Their relative factors are $S(u)$ and
$S(u)S(up^{10})$, respectively.
\end{lemma}

\begin{proof}
The root arrays from \eqref{eq:rootrec}, together with
\eqref{eq:Zi}, determine the calculation. After the highest
array is excluded, each remaining array has a list of positions
with negative exponent. An array can
contribute for $N$ precisely when that list is the singleton $(8,N)$
with exponent $-1$. For $N$ in the order of the statement, the resulting
numbers of arrays are \(1,0,0,0,1,0\). At the two successful indices
the sole positive entries are $(7,1)$ and $(1,6)$, with exponent
one. Equivalently these checks can be performed during the root
recursion by adding $1$ at $(8,N)$ and retaining an array exactly
when its smallest exponent is nonnegative. Neither entry comes
from a zero-weight array. Equation~\eqref{fund:lower-array} gives
the color-eight lowering indices $1$ and $1,11$, respectively,
each with multiplicity one. Lemma~\ref{fund:laurent-rule} now gives
the claimed factors.
\end{proof}

The two highest monomials have relative contraction one.
The two other dominant pairs each have a simple pole at the
indicated ratio.
Lemma~\ref{fund:dominant-test} therefore gives simple poles at
$N=2,12$ and regularity at $N=4,6,8,14$. The test applies to
the \emph{complete} Laurent coefficient. Higher poles in the
individual pair contributions cancel on summation.

\subsection{Dominant monomials in the mixed exceptional products}
\label{fund:mixed-table}

In this subsection we compute the dominant monomials in mixed
exceptional products. We test which left monomials have all their
negative exponents canceled by the right highest monomial.
Lemma~\ref{fund:mixed-array-certificate} identifies the only
such pair besides the two highest monomials.
Lemma~\ref{fund:mixed-channels} uses screening to show how
this second pair determines the full residue.
In the convention $Y_{i,r}=Y_i(zp^{-r})$, the indices increase in
the lowering direction.

For $T_i(x)T_k(ux)$ the last column gives the relative contraction
as a function of $u$ near $p^{-N}$. In each row the left term
$Y_{j,l}/Y_{k,N}$ pairs with the right highest term $Y_{k,N}$.
Thus $j$ is the output color and choosing $x=p^lz$ centers the
output at $z$.
\[
\begin{array}{c|r|r|r|l|l}
 &i&k&N &\text{left monomial}&\text{relative factor}\\\hline
 E_7&7&1&7 &Y_{2,4}/Y_{1,7}&S(up^5)\\
 E_7&7&6&3 &Y_{5,2}/Y_{6,3}&S(up)\\
 E_8&8&8&12&Y_{1,6}/Y_{8,12}&S(u)S(up^{10})\\
 E_8&8&8&2 &Y_{7,1}/Y_{8,2}&S(u)\\
 E_8&8&7&3 &Y_{6,2}/Y_{7,3}&S(up)\\
 E_8&8&6&4 &Y_{5,3}/Y_{6,4}&S(up^2)\\
 E_8&8&5&5 &Y_{4,4}/Y_{5,5}&S(up^3)\\
 E_8&8&1&8 &Y_{2,5}/Y_{1,8}&S(up^6)
\end{array}
\]

\begin{lemma}[Dominant monomials in the mixed products]
\label{fund:mixed-array-certificate}
For the $E_7$ minuscule and $E_8$ adjoint arrays, the test on
negative exponents at the eight pairs $(k,N)$ in the displayed
table selects exactly one nonhighest array in each row. Its
positive part is the single weight variable listed there. The
relevant color-$k$ root indices, in the row order of the table,
are $6,2,\{1,11\},1,2,3,4,7$, each with multiplicity one.
\end{lemma}
\begin{proof}
We apply the rule for updating the weight exponents in
Section~\ref{fund:weight-exponent-arrays} to the graph with edges
\(1-3-4-\cdots-r\) and \(2-4\). For the \(E_7\) minuscule
orbit the initial array has \(m_{7,0}=1\) and weight \(e_7\).
For the \(E_8\) adjoint root orbit it has \(m_{8,0}=1\) and
weight \(e_8\). The eight zero-weight arrays \eqref{eq:Zi} are
adjoined to the latter orbit. The following calculation omits
zero entries.
\begin{enumerate}
\item Each array \(m\) already obtained has weight
\(w_j=\sum_r m_{j,r}\). For \(w_j>0\), the new array is
formed from \(m\) by adding, for each entry \(m_{j,r}=u\) of
its original \(j\)-row, \(-u\) at \((j,r),(j,r+2)\), and
\(u\) at \((l,r+1)\) for each \(l\sim j\). Its row sum is
\(w-w_j C_{\bullet j}\). When that weight has already
occurred, the two arrays are compared.
\item After the initial array is excluded from the \(56\)
minuscule or \(248\) adjoint arrays, each remaining array has
a list of all \((j,r,u)\) with \(u<0\). For a row of the
table, an array contributes precisely when this list is
\(((k,N,-1))\). Each row retains one
array. Its positive part consists of the one entry of exponent one
shown in the table. No retained adjoint array has zero finite weight.
\item For each retained array, recurrence~\eqref{fund:lower-array}
starts with two zero rows at indices \(-1,0\). The nonzero
indices in its color-\(k\) row are respectively
\(6,2,\{1,11\},1,2,3,4,7\), with count one. These are the only
root factors pairing with the right highest monomial, and each contributes
\(S(up^{r-1})\) for its index \(r\).
\end{enumerate}
\end{proof}

\begin{lemma}\label{fund:mixed-channels}
In each mixed product in the table the contraction of the two
highest monomials is regular. The only other dominant pair
consists of the indicated left normally ordered monomial and
the right highest monomial \(Y_{k,N}\). Each indicated left term
is undifferentiated
and has coefficient one. The last column gives the relative contraction of this pair
in \(T_i(z)T_k(uz)\) for the expansion at \(u=p^{-N}\).
The full normalized product has a simple pole there. After the
divisions in Appendix~\ref{fund:exceptional-residues}, the residue
has a single dominant monomial with coefficient one and no derivatives.
\end{lemma}

\begin{proof}

We proceed in the order in which the exceptional fields are obtained by
residues. The
minuscule inputs have a single dominant projected monomial by
their lowering formulas, and the adjoint inputs have this
property by the calculation following \eqref{eq:adj}. The
\(E_7\) field \(T_6\) is the leaf residue of \(T_7\). At
each mixed step we show that the two highest monomials
contribute zero residue and that the selected derivative-free pair gives
the unique dominant term of the output. This supplies the
hypothesis whenever that output is used as an input. Since
all shifts are powers of \(p\), the same argument applies to the spectral
projections at \(t=1\) and \(q=1\).

For \(N>0\) a nonhighest right normally ordered monomial has only negative exponents at
its largest occupied spectral index, which is strictly beyond zero after translating
by \(N\). It gives a nondominant product even if the left input is
highest. If both inputs are nonhighest,
Corollary~\ref{fund:depth-support} gives the same conclusion. Thus a nonhighest left array can
contribute only if its entire negative part is the single entry
\(-1\) at \((k,N)\). This uses no information about the coefficients
or jets of the lower right terms.

The finite test in Lemma~\ref{fund:mixed-array-certificate}
selects the displayed arrays and gives their relative factors.
Each retained term from the minuscule or adjoint orbit has
coefficient one and no derivative. Its scalar factor has a
simple pole at the prescribed ratio. No dominant monomial
therefore contributes to a higher polar coefficient, and
Lemma~\ref{fund:dominant-test} forces every such coefficient to
vanish. The residue has precisely the selected dominant
monomial and carries no derivative on that monomial. The scalar
residue is $\kappa$ in every row except the $E_8$ row with
$N=12$, where it is $\kappa S(P^5)$. The divisions in
Appendix~\ref{fund:exceptional-residues} therefore give dominant
coefficient one.
\end{proof}

The end-node argument also applies when the input is itself a
residue. For \(T_2\) in \(E_7\) and \(T_1\) in \(E_8\),
Lemma~\ref{fund:first-descendant} determines the monomial
after the first simple-root lowering.
That term and the highest term suffice for the end-node test.

\textbf{Pole orders for the two $F_4$ residues.}
To count the individual simple and double poles in
Corollary~\ref{fund:f4-counts}, we keep the $q$-degree and the
$t^{-1}$-degree in \eqref{qsc:spectralC} separate.
For each ordered pair of the arrays in \cite[Appendix A]{Assakaf},
the array of root multiplicities of an input exponent \(m\) is
\(C(X,V)^{-1}(e_i-m)\), where $X,V$ record these two degrees,
respectively, and $e_i$ records the highest weight monomial at the base argument.
The result is a finite Laurent array by the endpoint lowering
formulas. For the left
highest against the right inverse roots and the left inverse
roots against the entire right monomial, the contraction is computed from \eqref{atlas:eq:J} and its
inverses. At \(u=p_i^{-2}\), the pole order is the sum of
the multiplicities of denominator factors \(1-\gamma u\) with
\(\gamma p_i^{-2}=1\), minus the corresponding numerator
multiplicities.
The resulting positive orders \(1,2\) have counts \(269,32\)
at $i=1$, and $1405,254$ at $i=4$. All other orders
are nonpositive. A double pole of an individual pair needs at most one Taylor
derivative for its residue. The proof of the support inequalities
in Theorem~\ref{thm:leaf} applies to either of the specified \(F_4\) poles.

\section{Screening equations for normally ordered fields on a Fock module}
\label{app:screening-jet-test}

We prove the assertions about the classical screening kernel
in Theorem~\ref{loc:finite-input}. First we show that evaluation
on the source vacuum detects all the screening parameters and
their derivatives. This reduces the operator equations to
equations in a Laurent polynomial ring. We solve them one color
at a time and identify their common solutions by their highest
terms. We then use these solutions to study the regular screened
families of Theorem~\ref{loc:fundamental-existence}.

We write $D=z\partial_z$ and express the shifted argument as
$v_{\mathrm{sp}}^rz$. In terms of the spectral index $k_{\rm sp}$
of Section~\ref{atlas:sec:depth}, the parameter, index and half-step
for color $i$ are
\[
 (v_{\mathrm{sp}},r,s)=
 \begin{cases}
 (q,k_{\rm sp},d_i),&t=1,\\
 (t,-k_{\rm sp},1),&q=1.
 \end{cases}
\]
Consecutive screening parameters in the same chain differ by
$2s$ in the index $r$.

\subsection{The module of screening parameters}

In this subsection we construct the differential module of
screening parameters from the shift relations for the two
classical screenings at $t=1$ and $q=1$.
The module records the independent coefficients of the divided
screening on the Miura variables and their logarithmic jets.

We write $y_{j,r}=Y_j(v_{\mathrm{sp}}^rz)$.
Over $k=\mathbb C(v_{\mathrm{sp}})$ the ring $\mathcal Y$ is
Laurent polynomial in the $y_{j,r}$ and polynomial in the
independent logarithmic jets $J_{j,r,a}=D^a\log y_{j,r}$,
$a\ge1$. Every element has finite support. The derivation
satisfies $Dy_{j,r}=y_{j,r}J_{j,r,1}$ and
$DJ_{j,r,a}=J_{j,r,a+1}$. On a parity component we restrict
the indices to its allowed pairs $(j,r)$.

For the regular screening field $S_i^+$ at $t=1$ or $S_i^-$
at $q=1$, the symbol $s_{i,r}$ is the classical value of
$v_{\mathrm{sp}}^rz S_i^\pm(v_{\mathrm{sp}}^rz)$.
The prefactor $v_{\mathrm{sp}}^rz$ comes from
the residue with respect to $dw$. Its change under a shift
cancels the vacuum normalization of the root field. With $A_i$
the resulting classical root monomial, the shift relations for
the screening parameters in Section~\ref{sec:screenings} become
\begin{equation}\label{app:sc-orbits}
 s_{i,r+2s}=a_{i,r}s_{i,r},\qquad
 a_{i,r}=
 \begin{cases}
 A_i(v_{\mathrm{sp}}^{r+d_i}z)^{-1},&t=1,\\
 A_i(v_{\mathrm{sp}}^{r+1}z),&q=1 .
 \end{cases}
\end{equation}
Since $a_{i,r}$ is a unit in $\mathcal Y$, we can iterate
\eqref{app:sc-orbits} in both directions along each orbit without
imposing any relation on the initial parameter or its derivatives.

\begin{lemma}\label{app:sc-free}
The differential $\mathcal Y$-module on the symbols $s_{i,r}$
subject to \eqref{app:sc-orbits} is free as a $\mathcal Y$-module
on $D^b s_{i,\rho}$, $b\ge0$, with one representative $\rho$ for
each allowed congruence class modulo $2s$. For the regular family
we divide the difference of the target and source actions
$X_{\rm t}Q_i^\pm-Q_i^\pm X_{\rm s}$ by $\phi_i^\pm-1$ before
reduction, with $\phi_i^+=t^{-2}$ and $\phi_i^-=q_i^2$ as in
Section~\ref{sec:screenings}. The resulting classical screening
is the derivation into this module determined by
\begin{equation}\label{app:sc-diff}
 y_{j,r}\longmapsto\delta_{ij}y_{j,r}s_{i,r},\qquad
 J_{j,r,a}\longmapsto\delta_{ij}D^a s_{i,r}.
\end{equation}
\end{lemma}

\begin{proof}
For $r$ in the class of $\rho$, $a_{i;\rho,r}$ denotes the finite
product of the successive units in \eqref{app:sc-orbits}, using
their inverses for steps to the left. The orbit is an infinite
line, so the product is uniquely determined by its value $1$ at
$r=\rho$.  Then
\[
 D^b s_{i,r}
 =\sum_{c=0}^b\binom bc (D^{b-c}a_{i;\rho,r})D^c s_{i,\rho}.
\]
These expressions recover every jet from the prescribed
generators and respect the orbit relations. At $r=\rho$ they
are the identity, proving freeness.

To compute the screening on products, we divide the charge itself
on $\F_0$. This permits the arguments of the factors to coincide.
We write $Q=Q_i^\pm$ for the charge regular on the chosen branch
and $\tau=\phi_i^\pm-1$. We identify the oscillator polynomials
in the source and target, keeping the target momentum as a label.
By \eqref{quant:ay} and \eqref{qsc:Splus}--\eqref{qsc:Sminus},
the annihilation part of $S_i^\pm(w)$ acts by
\[
 \exp\!\left(\sum_{n>0}c_n w^{-n}\frac{\partial}{\partial x_{i,n}}\right),
 \qquad
 c_n=\begin{cases}
 (t^n-t^{-n})/n &\text{for }Q_i^+,\\
 -(q_i^n-q_i^{-n})/n &\text{for }Q_i^- .
 \end{cases}
\]
In both cases $c_n/\tau$ is regular and reduces to $-1$.
On $\F_0$ the zero mode contributes $w^0$, and the creation
exponential contains only nonnegative powers of $w$. Hence every
term contributing to the residue contains at least one annihilator.
It follows that $Q/\tau$ is integral on $\F_0$, and only the
linear term of the annihilation exponential survives in its
reduction. With $C_i(w)$ denoting the reduced creation exponential,
we obtain
\[
 \overline{Q/\tau}=-V_i,\qquad
 V_i=\sum_{n\ge1}\bigl([w^{n-1}]C_i(w)\bigr)
                  \frac{\partial}{\partial x_{i,n}} .
\]
Only finitely many summands act on each polynomial.

For a regular neutral normal symbol $X$ the source and target
actions both reduce to multiplication by its creation part $f$.
Indeed, the weight annihilators vanish on reduction by
\eqref{quant:yy}, and the relative zero-mode phases reduce to one.
Writing $M_f$ for multiplication by $f$, we find
\[
 \overline{(X_{\rm t}Q-QX_{\rm s})/\tau}
       =[M_f,-V_i]=M_{V_i f}.
\]
Thus the divided screening obeys the product rule. On creation
parts, with $a=v_{\rm sp}^rz$, we have
\[
 \frac{\partial y_{j,r}}{\partial x_{i,n}}=\delta_{ij}a^n y_{j,r},
 \qquad V_i y_{j,r}=\delta_{ij}y_{j,r}\,a C_i(a).
\]
Here $a C_i(a)$ represents $s_{i,r}$.
The product rule gives the action on inverses, and $V_i$ commutes
with $D=z\partial_z$. Applying it to $D\log y=y^{-1}Dy$ and then
differentiating gives the second formula of \eqref{app:sc-diff}.
This verifies the formulas on the entire differential Laurent ring.
Lemma~\ref{app:sc-independent} below proves that evaluation detects
all the resulting module coefficients.
\end{proof}

\subsection{Injectivity of evaluation in the target Fock module}

In this subsection we show that evaluating the formal generators
of Lemma~\ref{app:sc-free} on the source vacuum introduces no further
relations in the target Fock module, whose momentum is shifted by
the screening charge. For a given relation we first bound the
oscillator indices needed to distinguish its exponentials and
logarithmic derivatives. We then bound the total degree of the
coefficients to be tested. Since a creation variable $x_{j,n}$ has
weight $n$, the two bounds together give a bound on the output weight.

There is one creation variable $x_{j,n}$ per color $j$ and positive
oscillator index $n$. Rescaling separately at each oscillator index allows the creation
part of $\log y_{j,r}$ to be written
$\sum_{n>0}v_{\mathrm{sp}}^{rn}x_{j,n}z^n$.  The corresponding part of
$\log S_i^\pm(v_{\mathrm{sp}}^\rho z)$ for the regular sign is
\[
 \sum_{n>0}\sum_j v_{\mathrm{sp}}^{\rho n} e_{ji}(v_{\mathrm{sp}}^n)x_{j,n}z^n.
\]
For $X=v_{\mathrm{sp}}^n$, mode $-n$ in
\eqref{qsc:Splus}--\eqref{qsc:Sminus} gives the following multiples
of the root column of \eqref{qsc:spectralC},
\[
 e_{\bullet i}(X)=
 \begin{cases}
 -C(X,1)_{\bullet i}/(X^{d_i}-X^{-d_i}),&t=1,\\
 C(1,X^{-1})_{\bullet i}/(X-X^{-1}),&q=1 .
 \end{cases}
\]
In particular, with the minus sign at $t=1$ and the plus sign at $q=1$,
the diagonal entry is
\begin{equation}\label{app:sc-diagonal}
 e_{ii}(X)=\pm\frac{X^{2s}+1}{X^{2s}-1}.
\end{equation}
The extra monomial $v_{\mathrm{sp}}^\rho z$ in $s_{i,\rho}$ contributes a
constant to its first logarithmic derivative.  Nonzero momentum
characters at the source multiply the neutral exponentials by
scalars.  These constants will be retained in evaluating the
fields.

\begin{lemma}[Separation of charged exponents and logarithmic derivatives]
\label{app:sc-logarithmic-independence}
For a fixed screening color $i$, the creation-variable linear parts
of any finite collection of distinct forms $D^a\log y_{j,r}$ and
$D^a\log s_{i,\rho}$, with $a\ge1$ and allowed representatives
$0\le\rho<2s$, are linearly independent over $k(z)$.
The creation exponent of a neutral monomial determines that monomial.
For a neutral monomial multiplied by the charged exponential at
$\rho$, the creation exponent determines both the monomial and
the representative $\rho$.
\end{lemma}
\begin{proof}

The creation variables are independent, so their coefficients can be
compared separately. On any finite set of indices, $z^n$ can be absorbed
into $x_{j,n}$ over $k(z)$. Neutral logarithmic derivatives at a fixed color
then have coefficient sequences $n^a v_{\mathrm{sp}}^{rn}$. For any finite
set of distinct exponents $r$, these sequences, including $a=0$,
are independent over $k(z)$. Indeed the shift in $n$ has the
distinct generalized eigenvalues $v_{\mathrm{sp}}^r$, and a polynomial in $n$
which vanishes at every positive integer is zero.

Logarithmic differentiation of the charged exponentials gives
linear forms in the creation variables. A relation among finitely
many positive-order neutral and charged logarithmic derivative
forms would, on the diagonal color $i$, yield
\[
 \sum_a n^a\big(e_{ii}(v_{\mathrm{sp}}^n)P_a(v_{\mathrm{sp}}^n)+R_a(v_{\mathrm{sp}}^n)\big)=0 .
\]
The allowed representatives restrict $P_a$ to powers
$0,\ldots,2s-1$. The neutral contribution $R_a$ is a Laurent
polynomial. Clearing the denominator $v_{\mathrm{sp}}^{2sn}-1$
and using sequence independence gives, for each $a$,
\[
 \pm(X^{2s}+1)P_a(X)+(X^{2s}-1)R_a(X)=0 .
\]
The two displayed binomials are coprime in characteristic zero.
Divisibility by $X^{2s}-1$ and the degree bound force $P_a=0$.
The remaining neutral derivative coefficients vanish on each color by
the same sequence argument. Thus every finite set of these
linear forms is independent; adjoining their constant terms
preserves algebraic independence.

A neutral monomial is an exponential of a linear form whose
coefficients at color $j$ are given by a Laurent polynomial in
$v_{\mathrm{sp}}^n$. Distinct monomials give distinct forms. Multiplying this
exponential by the charged exponential at $\rho$ adds
$X^\rho e_{ji}(X)$ on color $j$. Equality of two resulting
exponents at $\rho,\sigma$ would require the function
$(X^\rho-X^\sigma)e_{ii}(X)$ to be Laurent polynomial.
Equation~\eqref{app:sc-diagonal} then makes
$X^\rho-X^\sigma$ divisible by $X^{2s}-1$. The range of
representatives gives $\rho=\sigma$, after which the two neutral
monomials must agree.

\end{proof}

\begin{lemma}\label{app:sc-independent}
Evaluation of normal symbols on the source vacuum with the
prescribed target translation is injective on the neutral ring
$\mathcal Y$.  For each $i$ its extension to the
free module of Lemma~\ref{app:sc-free}, sending its generators to
the corresponding Euler derivatives of the charged symbols, is
also injective.
\end{lemma}

\begin{proof}
Lemma~\ref{app:sc-logarithmic-independence} separates the required
exponents and linear jet forms. We make that separation finite and
then compare the polynomial coefficients of the exponentials.

A proposed relation involves only finitely many exponents and
jet forms. We first bound the number of creation variables
needed to distinguish them. After clearing the common denominator
$X^{2s}-1$ in all colors, we denote by $E$ the set of powers of $X$
in the resulting coefficient sequences, including the differences
of exponents. Here $a_0$ is the largest jet order present.
The operator $\mathsf T$ shifts the positive oscillator index by one.
The operator $\prod_{b\in E}(\mathsf T-v_{\mathrm{sp}}^b)^{a_0+1}$
annihilates each of these coefficient sequences. The resulting
monic recurrence determines any linear combination of the sequences
from its first $N=(a_0+1)|E|$ entries. Restriction to
the first $N$ creation variables of each color thus preserves
both the distinct exponents and the ranks of the jet forms.

On this finite-dimensional space we choose a vector $v_0$ outside
the finitely many hyperplanes where two of the distinct linear
forms $L_1,\ldots,L_h$ agree. In an identity $\sum_c P_c\exp L_c=0$,
the operator
\[
 \prod_{c\ne b}(\partial_{v_0}-L_c(v_0))^{1+\deg P_c}
\]
isolates a fixed summand $b$, with zero polynomials omitted.
After division by $\exp L_b$ the factors acting on $P_b$ are
powers of $\partial_{v_0}+L_b(v_0)-L_c(v_0)$. Each factor is
injective on polynomials by comparison of the highest degree.
Thus $P_b=0$.

The same restriction gives a uniform bound on the target
energy needed for the test. If $d_0$ bounds the total degrees
of the polynomials in the creation variables, restriction to
a line $x=\tau v$ gives an exponential polynomial annihilated by
$\prod_c(\partial_\tau-L_c(v))^{d_0+1}$. This equation has
order $h(d_0+1)$, so vanishing of all Taylor coefficients below
that order forces vanishing on the line. The multivariate
coefficients of total degree below $h(d_0+1)$ suffice for every
line and hence for the whole space. Each variable has energy
at most $N$, so the target energies needed are at most
$N\bigl(h(d_0+1)-1\bigr)$.

For a neutral relation this proves the assertion directly.
In a charged relation at a fixed exponential, we divide by the
undifferentiated charged symbol. For $b>0$ its $b$th derivative
then has highest logarithmic jet $D^b\log s_{i,\rho}$ with
coefficient one; the other terms use lower jet orders. The
coefficients multiplying these derivatives contain only neutral
logarithmic derivatives. Comparing the greatest charged jet order and descending to
zero proves that every coefficient vanishes.
\end{proof}

The order of these operations matters. We form the source--target
difference \emph{before} evaluating on the vacuum, since identifying
the momenta earlier would erase the zero-mode contribution. After
this subtraction, every required coefficient in the finitely many
creation variables is a finite-energy output coordinate. The
charged vacuum series therefore detects each independent
screening parameter and all its jets through the chosen order.

\Needspace{6\baselineskip}
\begin{corollary}\label{app:sc-faithful-generic}
Evaluation on the Fock module is injective on finite neutral normal
symbols in shifted weight monomials and logarithmic jets over
$\mathbb C(q,t)$. After clearing a scalar pole at either classical
divisor, the full Taylor expansion of this evaluation is also injective.
\end{corollary}

\begin{proof}
For the neutral assertion at generic parameters the sequences at
the distinct spectral arguments $\alpha=q^at^b$ are $n^j\alpha^n$.
The same shift argument gives independent logarithmic jet forms
and separates distinct exponent monomials, after identical arguments
are collected. The argument with finitely many creation variables in
Lemma~\ref{app:sc-independent} proves faithfulness.  Each matrix
coefficient between fixed finite-energy vectors is rational in
the parameters. Its Laurent expansion at the generic point of a
parameter divisor is injective. If all expanded coefficients vanish, every
generic coefficient vanishes. For a finite expression the scalar
coefficients have a common lower valuation bound. Taylor expansion
of a shifted weight field introduces only finitely many Euler jets
at each parameter order.
\end{proof}

\subsection{The classical screening kernel on jets}
\label{app:classical-miura-kernel}

We have seen that the charged Fock module detects every
coefficient of the classical screening equations. We now solve
these equations at a fixed jet order $m$. In rank one the
invariant at two consecutive sites is the sum of one weight
and the inverse of the next. For a single screening in higher
rank the other colors enter this sum only as coefficients.
The main point is to show that solving for the weights introduces
no denominators in the invariants.

We use ordinary jets $D^a y_{i,r}$, $0\le a\le m$, with the
zeroth jets inverted. These generate the same ring as the
logarithmic jets and the invertible weights. Indeed,
$D^a y/y$ for $a>0$ equals $D^a\log y$ plus a polynomial in
the lower logarithmic jets. Under $z\mapsto ze^u$ the
coefficient of $u^a$ is $D^a y/a!$.

To put the two steps in \eqref{app:sc-orbits} in the same
direction, we use the spectral label $h$ of
Section~\ref{atlas:sec:depth}. We put
\[
 \eta=\begin{cases}-1,&t=1,\\ 1,&q=1,\end{cases}
 \qquad Z_{i,h}=y_{i,\eta h},\qquad b_{i,h}=s_{i,\eta h}.
\]
Thus $h=-k_{\rm sp}$ on both branches. For color $i$ we keep
$s=d_i$ at $t=1$ and $s=1$ at $q=1$. In these labels the step is
\begin{equation}\label{app:chain-step}
 b_{i,h+2s}=A_{i,h+s}(Z)b_{i,h},\qquad
 A_{i,h+s}(Z)=Z_{i,h} Z_{i,h+2s}\,g_{i,h}.
\end{equation}
Here $g_{i,h}$ is a Laurent monomial in the other colors.
At $t=1$ we have solved the inverse step for the preceding
parameter. The offsets in the root column are symmetric about
its center, so reversing the labels preserves the root formula.
At $q=1$ the step already has the required direction.

\begin{lemma}[The kernel for one color]\label{app:chain-kernel}
We write $B_i$ for the ring of jets of the other colors through
order $m$, with the zeroth jets inverted. The kernel of the
prolonged screening of color $i$ is a polynomial algebra over
$B_i$ in the generators
\[
 D^a\left(Z_{i,h}+\frac{g_{i,h}^{-1}}{Z_{i,h+2s}}\right),
 \qquad 0\le a\le m,
\]
for all allowed $h$.
\end{lemma}

\begin{proof}
A given Laurent polynomial uses only finitely many sites.
On each chain meeting its support we include all intermediate
sites and write the weights
in order as $y_0,\ldots,y_n$. With the same local indices the
step is $b_{j+1}=y_jy_{j+1}g_j b_j$. The screening sends
$y_j$ to $y_j b_j$ and kills $g_j$. Hence it kills
\[
 z_j=y_j+g_j^{-1}/y_{j+1},\qquad 0\le j<n,
\]
and all their derivatives, since it commutes with $D$.

We retain $T=y_n$ as the last variable of the chain. The
inverse change of coordinates is particularly simple if we put
\[
 P_{n+1}=1,\qquad P_n=T,\qquad
 P_j=z_j P_{j+1}-g_j^{-1}P_{j+2}\quad(0\le j<n).
\]
Then $y_j=P_j/P_{j+1}$ and $P_j=y_j\cdots y_n$.
We write $B$ for the polynomial ring over $B_i$ in the jets of
the $z_j$ through order $m$ on all the chosen chains. The
original ring is the polynomial ring over $B$ in the jets of
the last variable of each chain, localized at all the $P_j$.
Indeed the formulas in the two directions are inverse, and
differentiation uses only powers of these same denominators.
For $n=0$ the change merely inverts $T$.

On each chain we may take the last parameter $b_n$ as the
free representative in Lemma~\ref{app:sc-free}. The screening
sends $D^aT$ to $D^a(Tb_n)$. The matrix of coefficients of
$D^c b_n$, $0\le a,c\le m$, is triangular with diagonal $T$.
It follows that an invariant has zero partial derivatives
with respect to all the last variables and their jets. Since
the characteristic is zero, it belongs to $\operatorname{Frac}B$.

It remains to intersect this field with the localization.
The ring $B$ is factorial, being a
polynomial ring over a field with some variables inverted. For each irreducible $d\in B$,
every $P_j$ remains nonzero modulo $d$ as a polynomial in $T$.
Indeed the coefficient row of $P_j$ in $(T,1)$ is a row of
a product of matrices
\[
 \begin{pmatrix}z_j&-g_j^{-1}\\1&0\end{pmatrix}
\]
with unit determinants. Its entries generate the unit ideal.
Thus no product of the inverted polynomials vanishes modulo $d$,
even with several chains, since $B/(d)$ is a domain. If $d$
divided the denominator of a reduced fraction in
$\operatorname{Frac}B$ in the localization, clearing
denominators and reducing modulo $d$ would give a contradiction.
The intersection is therefore $B$. Enlarging the intervals
exhausts the kernel and preserves the independence of the
displayed generators.
\end{proof}

\begin{lemma}[The highest part of a common invariant]
\label{app:joint-highest}
The part of greatest height of a nonzero common invariant
is a polynomial in the ordinary jets $D^aZ_{i,h}$, $0\le a\le m$,
without inverse weights. In particular its height is nonnegative.
\end{lemma}

\begin{proof}
As in Section~\ref{mq:sec:generic}, height is
$2\langle\mu,\rho^\vee\rangle$ for a finite weight $\mu$.
Differentiation preserves weight. The two terms in the
parentheses in Lemma~\ref{app:chain-kernel} differ in weight
by the simple root $\alpha_i$, so the highest part of the
$a$th derivative is $D^aZ_{i,h}$. Substitution of these highest
parts is injective over $B_i$ because the ordinary jets of
color $i$ are algebraically independent over $B_i$.

Expanding the coefficients in $B_i$ by height, we see that the
terms of greatest height cannot cancel under this substitution.
Thus the highest part has no negative powers of zeroth jets of
color $i$. This holds for every color in the same Laurent
monomial expansion. Only polynomials in the ordinary jets remain.
Every fundamental weight has positive height, proving the bound.
\end{proof}

We now use the fundamental characters in the labels of
\eqref{app:chain-step}. We denote by $F_{i,r}$ the character
whose highest term is $y_{i,r}=Z_{i,\eta r}$. Each screening kills $F_{i,r}$, and every term other than
$y_{i,r}$ has strictly lower finite weight. At $t=1$ these are the character properties of
\cite[Theorems~4.1 and~5.1]{FM} in the conventions of
\cite[Sections~17.2--17.3]{CW}.

At $q=1$ we use the folded characters of
\cite[Theorem~4.3]{FHR}. In the simply laced character we
identify the variables at the same label in each orbit. The
vertices in an orbit are pairwise nonadjacent. For a vertex
in the orbit of $i$, the number of neighbors in the orbit
of $j\ne i$ is $-c_{ji}$. Thus the projected root is
$Z_{i,h-1}Z_{i,h+1}\prod_{j\ne i}Z_{j,h}^{c_{ji}}$, as required
in \eqref{app:chain-step}. The sum of the screenings in the
orbit of $i$ descends on identifying their parameters at each
label. Indeed the step factors have the same image for all vertices
of the orbit, and on a single weight of that orbit only one
summand acts. Thus the derivation respects the identifications
and introduces no orbit-size factor. Each inverse root still lowers
the weight, and the highest term retains coefficient one.

\begin{lemma}[The common kernel at finite jet order]\label{mq:geojets}
At order $m$ the common kernel is freely generated by
$D^a F_{i,r}/a!$ for the allowed sites and $0\le a\le m$.
\end{lemma}
\begin{proof}
These divided jets are invariant. Their highest parts are the
independent variables $D^a y_{i,r}/a!$, so substitution of
the highest parts proves algebraic independence. Conversely,
by Lemma~\ref{app:joint-highest} the highest part of a common
invariant is a polynomial in these variables. Replacing the
weight jets in this polynomial by the corresponding character
jets gives an invariant of the same highest part. Subtracting
it lowers the greatest height strictly. This process terminates
because the height of every nonzero remainder is a nonnegative
integer. The argument works on a single spectral component and
on their union, since the step stays in its component.
\end{proof}

The Miura map identifies these generators geometrically.
In the labels $h=\eta r$, the fundamental characters are the
Steinberg coordinates of the discrete universal $q$-Wronskian
under the Miura substitution \cite[Section~17.3]{CW}. Expanding
at $ze^u$ identifies the generators of Lemma~\ref{mq:geojets}
with their Taylor coefficients. The kernel calculation above
uses only the screening and highest-term properties of the
characters.

\begin{lemma}[The leading coefficient of a screened field]\label{mq:faithjets}
On the chosen branch we consider a nonzero field $U$ of bounded
valuation with a finite normally ordered expression as in
Definition~\ref{qsc:fieldclass} at each parameter order.
If $U$ intertwines every charge of the regular family, its first
nonzero coefficient in the uniformizer is a differential polynomial
in finitely many shifted classical fields $F_{i,r}$. The shifted
arguments are expanded before this coefficient is taken.
\end{lemma}
\begin{proof}
We first suppose that $U$ is integral with nonzero reduction.
We expand all shifted arguments and collect the terms with the
same limiting monomial before reducing. By Lemma~\ref{app:sc-free}
the divided charge $Q_i^\pm/(\phi_i^\pm-1)$ is integral on $\F_0$.
Consequently
$(U_{\rm t}Q_i^\pm-Q_i^\pm U_{\rm s})/(\phi_i^\pm-1)$ reduces to
the derivation \eqref{app:sc-diff} applied to the leading symbol,
even if individual summands of $U$ have poles.
For a screened field the divided equation vanishes, in
particular on the source vacuum. By Lemma~\ref{app:sc-independent}
the evaluation there detects every coefficient of the free
screening parameters and their jets. The reduction thus belongs
to the common kernel of Lemma~\ref{mq:geojets}. This proves the
claim for integral fields with nonzero reduction. In general we
first multiply by the power of the uniformizer that brings the
leading term to order zero. The screening equations are preserved
because the target lattice at each fixed energy is torsion-free.
\end{proof}

\subsection{Regular screened families on the two branches}
We show that the fundamental currents constructed in
Appendix~\ref{sec:fundamental} also give regular generators on
the $q=1$ branch. We first check regularity of the starting fields
and the two $F_4$ residues. We then compare highest weights to
prove generation and to determine the corrections needed for
the prescribed folded characters.

\Needspace{6\baselineskip}
\begin{lemma}[Regularity of the nonsimply laced starting fields]
\label{app:ordinary-starting-fields}
The derivative-free fundamental fields of types $B_n,C_n,G_2$ and
the endpoint fields of $F_4$ are regular at $q=1$. Every nonhighest
finite weight of the field at $i$ is strictly below $\omega_i$.
\end{lemma}
\begin{proof}
The derivative-free formulas cover all vertices of $B,C,G_2$
and the endpoints of $F_4$
\cite[Theorem~4 and Section~5.2]{Assakaf}. The coefficient rule
and the exclusions for nonzero transitions are given in
\cite[formula~(23), Proposition~5 and the proof of Theorem~1]{Assakaf}.
The nontrivial factors are $J_i(p_i^{-1}x)$ and their inverses.
In the notation of \eqref{qsc:J}, \eqref{cycl-eq:j} and
Appendix~\ref{sec:fundamental},
\[
 J_i(p_i^{-1}x)=S_i(x/P_i)
     =\frac{(1-q^{-2d_i}x)(1-t^2x)}
              {(1-x)(1-q^{-2d_i}t^2x)},\qquad x=q^at^b.
\]
Admissible nonzero transitions omit identically zero factors
and undefined ratios. For $b\notin\{0,-2\}$ the value at $q=1$
is one. When $b=0$ the factors $1-q^{a-2d_i}$ and $1-q^a$
vanish to first order for admissible $a$, giving
$(a-2d_i)/a$ after cancellation. For $b=-2$ the roles of
these factors reverse and the value is $a/(a-2d_i)$. In
both cases $a=0,2d_i$ would give an identically zero or
undefined factor. All actual factors are therefore units at the
generic point of $q=1$. Adding contributions that coincide in
a folded string preserves regularity. Each nonhighest monomial
arises by root lowerings, so its finite weight stays strictly
below $\omega_i$ even when spectral labels coalesce.

\end{proof}

\begin{lemma}[Regularity at $q=1$ of the $F_4$ leaf residues]
\label{app:ordinary-F4-leaves}
The two complete endpoint residues defining the interior fundamental
fields of $F_4$ are regular at $q=1$ and have derivative-free
specializations. They retain their finite expression with root derivatives only,
and each has its prescribed highest weight with coefficient one
and all other finite weights strictly lower.
\end{lemma}
\begin{proof}
The two interior nodes of $F_4$ each require just one application
of the leaf construction \eqref{eq:leaf} to a derivative-free
endpoint. For $q=e^{h/2}$ the quotient $\kappa_i/h$ is a unit
since $t$ is generic. The pole is $p_i^{-2}=t^2e^{-d_i h}$.
Thus $u_0=t^2$ and in the coordinate $u=u_0e^{h\xi/2}$ the pole
is at $\xi=-2d_i$. For a scalar contraction
$\prod(1-q^at^bu)^{m_{a,b}}$ its reduction is one as a rational
function of the independent $u$, so $\sum_a m_{a,b}=0$ at each
$t$-degree $b$. The factors for which $t^bu_0=1$ therefore have
net $h$-order zero, with leading linear factors in $\xi$. The other factors
are units. The measure
$d\log u$ contributes $h/2$, while Taylor degree $j$ in a spectral argument of a normally ordered
factor contributes $h^j$. With the uniform bound on pole order,
the divided residue is regular and its special fiber is derivative
free. Its expression with root derivatives only follows from the
complete simple pole proved in Theorem~\ref{thm:leaf}. The
common highest factor is evaluated without differentiating it,
and the remaining polynomial factors contain logarithmic root derivatives.
This regularity argument uses the generic factorization and does
not require a separate support assertion after the spectral
variables are specialized. For the finite-weight assertion,
the two highest endpoint monomials have regular relative contraction.
The product of the first lowering in color $i$ with the highest monomial, in either
order, has finite weight $2\omega_i-\alpha_i=\omega_j$.
Of these two mixed terms only the one with factor $S_i(u)$
has the selected pole, with coefficient one after division.
All further lowerings have strictly smaller weight since each
nonhighest endpoint monomial starts by lowering at $i$.

\end{proof}

\begin{lemma}[Generation by triangular reductions]
\label{app:triangular-primitive-generation}
For the doubly screened fields $U_i$ regular at $q=1$, we assume
$\bar U_i$ and $F_i$ have the same derivative-free highest term
with the same spectral shift and coefficient one, and every
weight of $\bar U_i-F_i$ is strictly below $\omega_i$. Then the
reductions $\bar U_i$ and their allowed spectral shifts generate
the classical screening kernel as a differential algebra.
Moreover, $F_i-\bar U_i$ is a polynomial in the ordinary jets
of these translates in which every monomial has highest weight
strictly below $\omega_i$.
\end{lemma}
\begin{proof}
By Lemma~\ref{mq:faithjets} the reductions are common invariants.
Every ordinary jet of a translated $\bar U_i$ has the same
highest part as the corresponding jet of the translated $F_i$.
By Lemma~\ref{app:joint-highest}, we can therefore subtract a
polynomial in the jets of the translated reductions to cancel
the highest part of any common invariant. As in
Lemma~\ref{mq:geojets}, the height decreases strictly until
the remainder is zero. Here we work in the union over jet orders,
since the lower terms of $\bar U_i$ may involve derivatives.
For $F_i-\bar U_i$ all weights are initially strictly below
$\omega_i$. At each step the monomials in the highest part have
weights present in the remainder. Replacing the weight jets by
jets of the translated reductions introduces only those weights
and lower ones. This proves the last assertion.
\end{proof}

\begin{proposition}\label{mq:raw}
The doubly screened fields $T_i$ of Appendix~\ref{sec:fundamental}
are regular at the generic points of both classical divisors.
Their finite normally ordered expressions involve only logarithmic
root derivatives, and their normalized products at independent
arguments satisfy Proposition~\ref{p:wick}.
\begin{enumerate}
\item At $t=1$ the reductions are the fundamental $q$-characters.
Together with their allowed spectral translates they generate
the classical screening kernel as a differential algebra.
\item At $q=1$ the reductions and their allowed spectral translates
generate the classical screening kernel as a differential algebra.
In nonsimply laced type this is the differential algebra generated
by the folded fundamental characters and their allowed translates.
\end{enumerate}
\end{proposition}
\begin{proof}

At $t=1$ Appendix~\ref{sec:fundamental} identifies the reductions
with the fundamental $q$-characters. Taking the union over jet
orders in Lemma~\ref{mq:geojets} proves generation.

In simply laced type the change of parameters
$(q',t')=(t^{-1},q^{-1})$ fixes $q'/t'=q/t$, preserves the root
columns and the oscillator pairing, and exchanges the two screening
steps up to sign and the corresponding charge convention. It takes
the representatives regular at $t=1$ to representatives regular at
$q=1$. In the prescribed simply laced constructions, this substitution
fixes $p$, $S$, $\kappa$, and the highest-term contractions.
It therefore fixes the minuscule starting fields, the adjoint
formula and their normalized residues. Thus the original $T_i$
are regular at $q=1$ and the same generation argument applies
with remaining spectral parameter $t^{-1}$.

For the nonsimply laced types,
Lemmas~\ref{app:ordinary-starting-fields} and
\ref{app:ordinary-F4-leaves} give regularity at $q=1$ and the
required highest-weight property. Lemma~\ref{app:triangular-primitive-generation}
then gives generation. In all types the original fields involve
only root derivatives, so Proposition~\ref{p:wick} applies to
their normalized products at independent arguments.
\end{proof}

We now prescribe the individual reductions at $q=1$. Set
$U_i=T_i$ and write $\bar U_i$ for its reduction. By
Lemma~\ref{app:triangular-primitive-generation} the difference
$F_i-\bar U_i$ is a differential polynomial in allowed shifts
of the $\bar U_j$. Each monomial has highest weight strictly
below $\omega_i$. Since the generators have positive height,
only $j$ with $\mathrm{ht}(\omega_j)<\mathrm{ht}(\omega_i)$ occur.

We lift each monomial using the original $T_j$ at independent
arguments, as in Theorem~\ref{t:lift}. The allowed shifts at
$q=1$ lift to powers of $t$, which are units at both divisors.
We differentiate the full normalized product before ordered
extraction. The scalar contractions have weight zero, and neither
differentiation nor extraction raises the finite weight. By
Lemma~\ref{atlas:lem:local-extraction} the lift intertwines both
families of charges. We lift the coefficients in $\mathbb C(t)$
as functions independent of $q$. The resulting correction is
doubly screened and regular at $q=1$. Adding it to $T_i$ gives
$\widetilde U_i$ of Theorem~\ref{loc:fundamental-existence}(3)
with reduction $F_i$.

The distinction between the original and corrected fields matters
for multiplication. The elementary lift uses complete normalized
products of the original \(U_j\), to which Proposition~\ref{p:wick}
applies. The corrections may introduce logarithmic weight
derivatives. The multiplication of
\eqref{atlas:eq:modified-word} includes the complementary
contraction in its derivative rule and therefore also applies to
the corrected fields. On the original \(U_j\) it agrees with
the initial normalized product by
Proposition~\ref{atlas:prop:normalized-modified-product}.

\section{Current relations and injectivity on the \texorpdfstring{$t=1$}{t=1} branch}
\label{app:standard-local}

In this appendix we test the root and layer relations for the
currents on the $t=1$ branch. For an edge $a\sim b$, under the
hypotheses of Lemma~\ref{ex:height-two} the divided commutator
is $P(D)Z$, where $D=z\partial_z$ and $Z$ is the current assigned
to $\alpha_a+\alpha_b$. Does $P(D)$ contain positive powers of $D$?
To decide this we compute the coefficient of the highest exponential
of $Z$ before specialization, retaining its full derivative polynomial.
Appendix~\ref{st:binary} relates these calculations to the defining
relations. Appendix~\ref{st:boundary} gives an injectivity criterion for
the integral representation.

\subsection{The root factor at the last spectral index}

In this subsection we compute the pole of a lower monomial
paired with the highest term of the next field. The recursion
for the inverse-root multiplicities identifies the factor that
produces the pole and fixes the residue.

For the contraction we list the field at the tail of an oriented
edge first and call it the source. The field at the head is the
sink. The commutation form $\Omega$ separately fixes the order
in the divided commutator.

In simply laced type $p=q/t$ and $e_{i,r}$ is the unit exponent
of $Y_i(p^{-r}z)$. We write $S=S_i$ and $\kappa=\kappa_i$ as in
Appendix~\ref{sec:fundamental}. The function $S$ has simple poles at
$1,p^{-2}$ and satisfies $S(p^{2j})=S(p^{-2-2j})$.
For $j\in\mathbb Z\setminus\{0,-1\}$ these values are units of
$\mathbb C(q)[[\eta]]$ with $t=e^{\eta/2}$ and constant term one.
For a normally ordered monomial with exponent array $m$ and highest weight factor
$Y_a(z)$, its factorization into inverse roots has the form
\[
 \prod_{i,r}Y_i(p^{-r}z)^{m_{i,r}}
       =Y_a(z)\prod_{i,r}A_i(p^{-r}z)^{-h_{i,r}} .
\]
Here multiplication means addition of the Heisenberg exponents,
and both arrays have finite support. We solve \eqref{fund:lower-array}
from the opposite end. If $R$ is the largest occupied index of
$e_{a,0}-m$, then $h_{\bullet,R}=h_{\bullet,R+1}=0$ and for
$r\le R$ we have
\begin{equation}\label{st:backward}
 h_{i,r-1}=\mathbf1_{(i,r)=(a,0)}-m_{i,r}
          +\sum_{j\sim i} h_{j,r}-h_{i,r+1}.
\end{equation}
It determines the root exponents uniquely. For fusion of two fields, the recursion applies to the quotient by the chosen highest exponential of the resulting field.

\begin{lemma}\label{st:terminal}
The source has highest term $Y_a(z)$. We consider a lower exponential
$Y_c(p^{-l}z)/Y_b(p^{-H}z)$ with $0\le l<H$. Here $b$ is the
color of the sink field. If every occupied center $r$ of an
inverse root of color $b$ in this term satisfies
$r\equiv H-1\pmod 2$, then its contraction with the highest sink
term $Y_b(uz)$, divided by the contraction of the two highest
monomials, has a simple pole at $u=p^{-H}$. The residue with
measure $du/u$ is $\kappa U$
with $U\in\mathbb C(q)[[\eta]]^\times$.
At this ratio the sink term cancels the denominator, leaving
$Y_c(p^{-l}z)$.
\end{lemma}
\begin{proof}
Descending from the largest occupied index in
\eqref{st:backward} gives zero for $r>H$. At $r=H$ the
only nonzero entry is $h_{b,H-1}=1$. Against $Y_b(uz)$ a root
of color $b$ and center $r$ contributes $S(up^{r-1})$. At
$u=p^{-H}$, the two possible poles of $S$ would require centers
$H-1$ and $H+1$. The first occurs once and the second is absent.
By parity, every other factor and its inverse are regular units.
The unique singular factor has residue $\kappa$ with respect to
$du/u$. The sink highest factor cancels the denominator of the
source monomial, leaving $Y_c(p^{-l}z)$.
\end{proof}

When the source is itself obtained by a residue, we compute the
contraction of its two inputs before taking that residue.
We denote their weight exponent arrays by $m,n$ and their
inverse-root multiplicities by $h,k$, respectively. Thus $n_{i,s}$
is a weight exponent and $k_{i,s}$ a root multiplicity. With $a$
the highest color of the left input, the relative scalar kernel is
$\prod_d S(up^d)^{E_d}$,
where
\begin{equation}\label{st:pair-e}
 E_d=\sum_s k_{a,s}\mathbf1_{d=-s-1}
       +\sum_{i,r,s}h_{i,r}n_{i,s}\mathbf1_{d=r-s-1}.
\end{equation}
The first term is the pairing of the highest weight factor of the left input with the inverse roots on the right. The second pairs the inverse roots of the left input with the entire right exponential.
Contractions between the two highest weight factors have already been
divided out. For fields at positions $b_1,b_2$, meaning arguments
$p^{b_1}z,p^{b_2}z$, the substitution is $u=p^{b_2-b_1}$. Formula
\eqref{st:pair-e} applies to each pair of fields before taking a
joint residue.

\subsection{Two spinor inputs in type \texorpdfstring{$D_n$}{D n}}
\label{st:spinors}
In this subsection we select the spinor pair producing each
required lower monomial of a chain current in type $D_n$. The first
contraction gives the coefficient in that source current and
determines whether it contains a derivative. The calculation at
the last spectral index then gives the residue against the sink.

The chain is numbered $1,\ldots,n-2$ and the fork $n-1,n$. The odd
chain vertices are sources. For an edge $a\to b$ the source is
$T_a(z)$ and the sink is $T_{b^*}(p^{-H}z)$, where $H=2n-3$ and
$*$ denotes opposition. In odd rank it interchanges the two spinor
labels. These assignments follow by applying the bipartite Coxeter
element $c$ to $(1-c)\omega_i$. For an odd chain
source $a$ opposite a chain neighbor $b$, the height-two weight factor
is $Y_1(p^{a-H}z)$ for $b=a+1$ and $Y_1(p^{1-a}z)$ for $b=a-1$.
For odd $n$ the edges from $a=n-2$ to $b=n-1,n$ have height-two
weight factors $Y_b(p^{-1}z)$. For even $n$ a fork source $a$ has
height-two weight factor $Y_a(p^{1-H}z)$. The sign calculation below
recovers these labels and fixes their multiplicities.

For a chain source $1\le a\le n-2$, formula \eqref{dn:eq:construction}
first constructs $T_a(z)$ from the spinors at $p^sz$ and $p^{-s}z$,
where $s=n-1-a$. The first spinor is $T_n$. The second is $T_n$
for $s$ odd and $T_{n-1}$ for $s$ even. We then pair the selected
term of $T_a(z)$ with the highest term of the sink at $p^{-H}z$.
A fork source is already a spinor.

For a spinor sign vector $\epsilon=(\epsilon_1,\ldots,\epsilon_n)$,
with entries $\pm1$, we write $N_i(\epsilon)$ for the number of
negative signs through position $i$. Its parity is $N_n(\epsilon)\bmod2$.
At a chain color $i\le n-2$ its only possible weight factor has
exponent and index
\[
 u_i=(\epsilon_i-\epsilon_{i+1})/2,\qquad
 r_i=n-i-1+2N_i(\epsilon).
\]
At the fork the exponents are
$(\epsilon_{n-1}-\epsilon_n)/2$ and
$(\epsilon_{n-1}+\epsilon_n)/2$, both at index $2N_{n-1}(\epsilon)$.
A zero exponent contributes no weight factor.
These expressions give the two highest spinor monomials. A chain
lowering exchanges $+,-$ with $-,+$ and increases just $N_i$.
The displayed monomial changes by $A_i(p^{-r_i-1}z)^{-1}$ as required.
At the fork a lowering changes $N_{n-1}$ by one and preserves the
parity of the total number of minus signs. This proves the formula
on the two sign crystals. In particular the chain root centers are
\[
 n-i+2k,\qquad 0\le k<N_i(\epsilon).
\]
The fork centers are $2k+1$, $0\le k<N_{n-1}(\epsilon)$, with color
$n$ when $k$ is congruent to the spinor parity and color $n-1$
otherwise. Indeed the fork weight factor with positive exponent encountered at the
$k$th lowering has index $2k$ and its color is determined by the
last sign.

\begin{lemma}[Selection of the spinor pair]
\label{st:spinor-selection}
For an edge $a\to b$ with height-two weight factor $Y_c(p^{-l}z)$,
the required source monomial is
\[
 \frac{Y_c(p^{-l}z)}{Y_{b^*}(p^{-H}z)}.
\]
For a chain source exactly one ordered pair in the spinor construction
gives this monomial. For an even-rank fork source it occurs once in
the minuscule field, with coefficient one.
\end{lemma}
\begin{proof}
The inputs at $p^sz,p^{-s}z$ have sign vectors $\epsilon,\tau$,
respectively. The vector $\epsilon$ has even parity. The parity of
$\tau$ is even for $s$ odd and odd for $s$ even, by
\eqref{dn:eq:construction}. For a chain sink $b$ the quotient has
finite weight $-e_2-\cdots-e_b$. Thus both signs are negative
at $2,\ldots,b$ and opposite elsewhere. The positive factor
of color one has index $H-a$ for a right edge and $a-1$ for a
left edge. In the first case it must come from the right input,
so $\epsilon_1=-$. In the second it comes from the left input,
so $\epsilon_1=+$. A change from $-$ at position $b$ to $+$
at $b+1$ on the left would place the inverse factor at
$n-b-1+2N_b(\epsilon)-s<H$. Hence $\epsilon_{b+1}=-$, and
the right input supplies the inverse factor at $H$.

Beyond $b$, a switch in the opposite signs could leave no weight factor
at color $i$ only if $N_i(\epsilon)-N_i(\tau)=s$. As long as the
signs have not switched this difference is $i-a$ in both cases.
It first equals $s$ at $i=n-1$. Thus all remaining chain signs
are fixed. The parity of each spinor fixes its last sign.

For an odd-rank fork edge $s=1$ and the signs are opposite through
position $n-1$. A switch that leaves its chain color empty requires
$N_i(\epsilon)-N_i(\tau)=1$. The only possible first switch is
after an initial minus at position one; after this switch the
difference decreases. If the left sign sequence begins and stays positive
through $n-1$, the fork at its highest weight factor has index $-1$ and
cannot occur. The remaining two left sign sequences, written through $n-1$,
are $(-,+,\ldots,+)$ and $(-,\ldots,-)$. Parity fixes the last sign,
and the positive fork color at index one assigns the former to
$b=n-1$ and the latter to $b=n$.

For an even-rank fork source the field is minuscule. The sign
formula gives the required monomial directly, with multiplicity
and coefficient one.
\end{proof}

\begin{lemma}[Contraction of the selected spinors]
\label{st:spinor-contraction}
For a chain source, the pair in Lemma~\ref{st:spinor-selection}
has a simple scalar pole at $u=p^{-2s}$. Its logarithmic residue
divided by $N_s$ is a unit and involves no derivative of the
normally ordered numerator.
\end{lemma}
\begin{proof}
The required exponent set is $E_s^0=\{2s-2-4k:0\le k\le\lfloor(s-1)/2\rfloor\}$.
The scalar kernel of the selected spinors uses the following multisets
of exponents $d$ in $S(up^d)$:
\[
\begin{array}{c|l}
 b=a+1\text{ on the chain}&E_s^0\\
 b=a-1\text{ on the chain}&E_s^0\sqcup\{-2\}\\
 b=n-1\text{ at the odd fork}&
 \{0\}\sqcup\{-2-4j:0\le j\le(n-5)/2\}\\
 b=n\text{ at the odd fork}&
 \{4j:0\le j\le(n-3)/2\}.
\end{array}
\]
The entries follow from the generating functions $H_i(x)=\sum_r h_{i,r}x^r$ for the left sign sequence and $K_i(x)=\sum_r k_{i,r}x^r$ for the right sign sequence.
For $i\le n-2$ one has
$H_i(x)=x^{n-i}(1-x^{2N_i(\epsilon)})/(1-x^2)$; the fork contribution uses the two parity classes of $2k+1$ above. Formula~\eqref{st:pair-e}
now reads
\[
 x\sum_d E_dx^d=K_n(x^{-1})+
       \sum_{i=1}^n H_i(x) u_i(\tau)x^{-r_i(\tau)} .
\]
Only changes of sign in the right sign sequence contribute to the chain sum.
For a right chain edge its only changes through the chain are at
$1,b$; on a left chain edge its only change is at $b$. Substitution
gives $\sum_{d\in E_s^0}x^d$ and
$x^{-2}+\sum_{d\in E_s^0}x^d$, respectively. For the two fork sign sequences
the same sum uses only the fork and, in the sign sequence with a switch,
color one, giving the two displayed progressions.

At $u=p^{-2s}$ a factor $S(up^d)$ can be singular only for
$d=2s-2$ or $d=2s$. Each multiset contains the first exponent once
and omits the second. The other factors are units at $t=1$, so
division of the logarithmic residue by $N_s$ in
\eqref{dn:eq:construction} leaves a unit.
\end{proof}

\begin{lemma}\label{st:spinor-pair}
For a chain source $a$ each height-two lower exponential is
supplied by one ordered spinor pair. Its coefficient in $T_a$
is a unit with no derivative of the normally ordered numerator.
\end{lemma}
\begin{proof}
By Lemma~\ref{st:spinor-selection} exactly one pair produces the
specified quotient. Its pole is simple by
Lemma~\ref{st:spinor-contraction}, so the residue evaluates the
normally ordered numerator and division by $N_s$ leaves a unit.
\end{proof}

For a fork source the minuscule formula supplies the required
term directly. For both chain and fork sources the
inverse weight factor at index $H$ produces a simple pole against
the highest term of the sink by Lemma~\ref{st:terminal}.

\subsection{The simply laced exceptional diagrams}
\label{st:exceptional}

In this subsection we compute the lower coefficients of the
exceptional source fields that enter the edge test. We first
recover the target exponents from the bipartite Coxeter element
and then identify the input tuples that produce them. The final
contraction against the sink is given by
Lemma~\ref{st:terminal}.

We use the Bourbaki chain $1,3,4,5,\ldots$, with vertex $2$
attached to $4$. The sources are $1,4,6$ and, in type $E_8$,
also $8$. The values of $H$ are $11,17,29$ in types $E_6,E_7,E_8$,
respectively. For an edge $a\to b$ the source is $T_a(z)$ and the
sink is $T_{b^*}(p^{-H}z)$, where $*$ denotes opposition.
The table gives the label $(c,l)$ of the height-two weight factor
$Y_c(p^{-l}z)$.

We take $\xi_i=0$ on sources and $\xi_i=-1$ on sinks. In the
Coxeter element $c_{\mathrm{Cox}}$ the source reflections stand
to the left of the sink reflections, so the sinks act first.
In the labeling formula
\[
 c_{\mathrm{Cox}}^{(\xi_i-r)/2}(1-c_{\mathrm{Cox}})\omega_i
\]
$r$ is the signed spectral power. Thus $(c,l)$ means $i=c$ and
$r=-l$. For instance, $(2,1)$ on $4\to2$ gives
$(1-c_{\mathrm{Cox}})\omega_2=\alpha_4+\alpha_2$ in all three diagrams.
\[
\begin{array}{c|ccccccc}
 &1\to3&4\to3&4\to2&4\to5&6\to5&6\to7&8\to7\\\hline
 E_6&(6,10)&(1,2)&(2,1)&(6,2)&(1,10)&-&-\\
 E_7&(1,16)&(1,2)&(2,1)&(7,3)&(7,15)&(7,1)&-\\
 E_8&(1,28)&(1,2)&(2,1)&(8,4)&(8,26)&(8,2)&(8,28)
\end{array}
\]
The required normally ordered monomial is
$Y_c(p^{-l}z)/Y_{b^*}(p^{-H}z)$. We denote its exponent array by $L$.
The scalar factors are values $S(p^{2j})$, with each repeated
index contributing its stated multiplicity.
The inputs with a minuscule highest weight have scalar coefficients
one. Their arrays are generated from the highest weight by
\eqref{eq:rootrec}, lowering when the coroot pairing is one.
For the adjoint, every positive downward pairing is used, and the list includes the zero-weight arrays \eqref{eq:Zi}, with the term involving the
logarithmic derivative retained on its own zero array.

\textbf{Translation of exponent arrays.} Evaluation at $p^jz$
translates an array by $(\tau_jm)_{i,r}=m_{i,r+j}$. For $e$
inputs, each with a finite list of monomials, we seek the
ordered tuples giving the target array $L$,
\begin{equation}\label{st:lookup}
          L=\tau_{j_1}m_1+\cdots+\tau_{j_e}m_e
\end{equation}
in additive exponent notation. We form lists of partial sums for
the first and last blocks of inputs, each of length at most two.
The empty tuple has sum zero, and appending $m$ at position $j$
changes the sum $v$ to $v+\tau_jm$. When $e=5$, we fix the
middle term separately and subtract its contribution from $L$.
For each tuple from the last block, we compute its sum $v$
and pair it with every tuple from the first block whose sum is
$L-v$, using the adjusted target when necessary. The comparison
uses the full integer arrays and retains all tuples sharing a
sum, so it preserves ordered multiplicities.

For each retained tuple we next compute its scalar contraction and
any contribution from derivatives, including derivatives introduced
by earlier residues. For a tuple of scalar-coefficient terms selected by
\eqref{st:lookup}, we compute the pair contractions by
\eqref{st:pair-e}. At positions $j_a,j_b$ the pole order is
$E_{j_a-j_b-2}+E_{j_a-j_b}$. Every other factor contributes
$S(p^{j_b-j_a+d})^{E_d}$, with $S(p^{2x})=S(p^{-2-2x})$.
In the tuples below every adjacent order is one and every
nonadjacent order is zero. Thus no transverse derivative of the
normally ordered exponential enters these coefficients. For a
simultaneous product we use the same pairwise normalization for
the selected tuple and the tuple producing the highest monomial
of the output. Dividing their joint residues cancels the common
change in the contraction of the highest monomials described in
Appendix~\ref{fund:exceptional-residues}, as well as the common
sign from the residue coordinates.

In type $E_6$ the two minuscule sources $T_1,T_6$ each give one
required entry of coefficient one. The source $T_4$ uses two
adjoints $T_2$ at $(1,-1)$. In order of edges $4\to3,4\to2,4\to5$
the entries of \eqref{st:lookup}, the kernel exponents $d$ in
$S(up^d)$, and the resulting coefficients are
\[
\begin{array}{c|c|c}
 \text{ordered pair}&\{d\}&\text{coefficient}\\\hline
 (Z_1,M_{-\gamma_3})&-2,0&S(p^2)S(p^{4})\\
 (M_{-\theta},M_\theta)&0,4,6,10&S(p^2)S(p^{4})S(p^{8})\\
 (Z_6,M_{-\gamma_5})&-2,0&S(p^2)S(p^{4})
\end{array}
\]
Here $\theta$ is the highest root, $\gamma_3=(0,1,1,2,2,1)$ and
$\gamma_5=(1,1,2,2,1,0)$ in the simple-root basis. Each block
in \eqref{st:lookup} consists of the 72 root arrays and the six
zero-weight arrays. The multiplicities are $1,1,1$ and none of these
entries uses the derivative on $Z_4$.
In the first row $d=0$ supplies the residue $\kappa$ at $u=p^{-2}$,
which cancels the divisor $\kappa$. The factor with $d=-2$ gives
$S(p^{-4})=S(p^2)$. The remaining $S(p^4)$ is the coefficient
of $Z_1$ in \eqref{eq:adj}.

In type $E_7$ the source $T_1$ uses one adjoint root monomial without derivative factors.
The source $T_6$ uses two 56-term minuscule fields at $(1,-1)$.
At $6\to5$ and $6\to7$ the unique kernels are $S(u)$ and
$S(u)S(up^8)S(up^{16})$, giving coefficients $1,S(p^{6})S(p^{14})$.
The construction of $T_4$ first forms $T_2$ from $T_7,T_1$ at $(4,-3)$ and then forms $T_4$ from two copies of $T_2$ at $(1,-1)$. At its own
argument $z$, the six required terms of $T_2$ are
\[
\begin{array}{c|c|c}
 m&\{d\}\text{ in the mixed kernel}&\text{coefficient in }T_2\\\hline
 Y_1(p^{-3}z)/Y_7(p^{-14}z)&5,11&S(p^{4})\\
 Y_7(p^{-12}z)/Y_3(p^{-16}z)&5&1\\
 Y_2(p^{-18}z)^{-1}&5&1\\
 Y_2(z)&5&1\\
 Y_7(p^{-4}z)/Y_1(p^{-15}z)&5&S(p^{4})\\
 Y_1(p^{-13}z)/Y_5(p^{-16}z)&5&1
\end{array}
\]
The fifth coefficient includes that of $Z_1$ in the adjoint.
To exclude other pairs, we first test the minuscule and adjoint
pairs for a scalar pole. The condition $E_5+E_7>0$ gives $915$
distinct sums of arrays. Differentiating a contraction can also
produce a pole. Including all pairs involving the derivative on
$Z_4$ gives $967$ candidate sums. Applying \eqref{st:lookup} to
two copies of this enlarged list leaves one pair for each edge
from vertex $4$. For $4\to3$, $4\to2$ and $4\to5$ the pairs
of rows in the preceding table are $(1,2)$, $(3,4)$ and $(5,6)$,
respectively. Each of these six arrays comes from one scalar
pair and has no logarithmic contribution.
Their kernels and the resulting coefficients in $T_4$ are
\[
\begin{array}{c|c|c}
4\to3&-12,-8,-6,-2,0&\prod_{j\in\{1,2,3,4,6\}}S(p^{2j})\\
4\to2&0,4,6,8,10,12,16&\prod_{j\in\{1,2,3,4,5,7\}}S(p^{2j})\\
4\to5&-10,-6,-2,0&\prod_{j\in\{1,2,3,5\}}S(p^{2j})
\end{array}
\]
For example, after the shifts the first pair gives
$Y_1(p^{-2}z)/Y_3(p^{-17}z)$. Only $d=0$ gives a pole at $u=p^{-2}$.
Its coefficient includes the $S(p^{4})$ of its first input.

In type $E_8$ the source $T_8$ is the adjoint itself. The sources
$T_1,T_6,T_4$ use the adjoint positions $(6,-6)$, $(2,0,-2)$ and
$(4,2,0,-2,-4)$, respectively. The normalizing factors
$\kappa S(p^{10})$, $\kappa^2S(p^2)$ and
$\kappa^4S(p^2)^3S(p^{4})^2S(p^{6})$ come from
\eqref{st:pair-e} applied to the tuples producing the respective
fused highest monomials.

We number the root arrays from 0 in the order of their first
appearance in a breadth-first application of \eqref{eq:rootrec}
to the highest root, trying colors $1,\ldots,8$ in order at
each root. We append $Z_1,\ldots,Z_8$ as entries $240,\ldots,247$,
keeping the derivative term on entry 243. The unique tuples from
\eqref{st:lookup} are as follows. The last column gives the
multiset for the normalized coefficient $\prod_{j\in J}S(p^{2j})$.
Repeated entries count with their multiplicities and $J=\varnothing$
gives coefficient one.
\[
\begin{array}{c|l|l}
 a\to b&\text{tuple for } L&J\\\hline
 1\to3&(239,215)&\varnothing\\
 4\to3&(23,247,219,231,233)&1,2,3,4,4,5,6,7,7,8,9,10,12\\
 4\to2&(9,23,247,219,231)&1,2,3,4,4,5,6,6,7,8,8,9,10,11,13\\
 4\to5&(239,238,237,236,0)&1,2,3,4,5,6,7,8,10\\
 6\to5&(238,237,236)&\varnothing\\
 6\to7&(239,238,0)&3,4,7,8,12\\
 8\to7&(238)&\varnothing
\end{array}
\]
For example, the target for $4\to3$ is $e_{1,2}-e_{3,29}$.
The two pairs of positions $(4,2)$ and $(-2,-4)$ determine
their finite lists of sums. Matching these sums after subtracting
the entry at position zero implements \eqref{st:lookup}.
The unique tuple $(23,247,219,231,233)$ lists the array numbers
at positions $(4,2,0,-2,-4)$, respectively. Thus $247$ is $Z_8$
at $p^2z$, with coefficient $S(p^8)$. The derivative on $Z_4$
at array number $243$ is absent. Substitution of the five arrays
into \eqref{st:pair-e} gives order
one on the four adjacent divisors and zero on the other six.
Lemma~\ref{st:terminal} applies at the outer index $H=29$.
Applying the same integer recursion to the other targets gives
the remaining entries of the table.

\subsection{The five edges of the \texorpdfstring{$E_6$}{E6} Dynkin diagram in the folding to \texorpdfstring{$F_4$}{F4}}
\label{st:short-four}

In this subsection we compute the poles on the five edges of
the $E_6$ Dynkin diagram used in the folding to $F_4$.
The root centers fix the spectral argument and scalar
coefficient of the current obtained from each edge.

The diagram involution of $E_6$ is $\varsigma=(1\,6)(3\,5)$.
With $s_i$ the simple reflections and $c=s_1s_2s_3s_4$, a pair
$(i,k)$ labels the root $(c\varsigma)^k(1-c)\omega_i$ at $q$-power
$\xi_i-2k$. For representatives $i=1,2,3,4$ and $0\le k\le8$
these are the $36$ positive roots of $E_6$. In representative
order the heights $\xi_i$ are $(0,-2,-2,-3)$ and the orbits are
$\{1,6\},\{2\},\{3,5\},\{4\}$.
In the orbit-sum numbering of \cite[Table~2]{CW}, the $F_4$ chain
runs from the long end to the short end in the order $1,3,4,2$.
Thus the four orbits in representative order have current colors
$(4,1,3,2)$ in our short-first numbering.

The six simple-root pairs $(i,k)$ in vertex
order are $(1,0),(2,0),(1,2),(4,8),(2,7),(1,1)$. The height-two
pairs in edge order $13,34,54,65,24$ are
$(3,0),(2,6),(3,8),(2,2),(2,8)$. Each of the five endpoint monomials in
Section~\ref{sec:exchange} fixes the relative $t$-shift along
one edge. Fixing the argument at vertex one therefore fixes every
argument on the tree.

The numerator of $A_i(w)$ is $Y_i(p_iw)Y_i(p_i^{-1}w)$,
$p_i=q^{d_i}/t$. Its denominator for $i=1,2,3,4$ is respectively
\[
 Y_2(w),\quad Y_1(w)Y_3(w),\quad
 Y_2(qw)Y_2(q^{-1}w)Y_4(w),\quad Y_3(w).
\]
Relative to the source argument, the pair $(u,v)$ denotes the
center $q^ut^v$. The ratio of the source highest weight factor
to its listed lower term gives the centers below. The edges
are labeled by vertices of $E_6$. The middle column gives the
$F_4$ color of the sink current.
\[
\begin{array}{c|c|l}
 a\to b&i&\text{centers of color }i\\\hline
1\to3&4&(-2,1)\\
3\to4&2&(-14,9),(-12,7),(-10,7),(-8,5),(-6,3),(-6,5),(-4,3)\\
5\to4&2&(-2,2)\\
6\to5&1&(-13,8),(-7,4)\\
2\to4&2&(-16,10),(-12,8),(-10,6),(-8,6),(-6,4),(-2,2)
\end{array}
\]
This list is recovered by successive cancellation of the weight factors of least $q$-power in the ratio, using their powers of $Y_i(p_i^{-1}w)$
in $A_i(w)$. In each root all the other $q$-powers are larger;
on a long row its shift by two exceeds the neighboring shift by
one. Thus cancellation determines a unique factorization.
We express the sink argument $y$ from
Section~\ref{ex:exceptional-edge} and the center $w$ in the same
units. For example, on $3\to4$ we have $y=q^{-15}t^{10}$ and
$w=q^{-14}t^9$ for the first center in units of the source
argument. Hence $y/(p_2w)=q^{-2}t^2=p_2^{-2}$. In each row
exactly one value $y/(p_iw)$ is $p_i^{-2}$, none is one and the
other factors are regular units.

In the endpoint formula of \cite{Assakaf}, entry 29 is the $T_4$
term for $6\to5$ and entry 49 is the $T_4$ term for $3\to4$
computed in Section~\ref{ex:exceptional-edge}. Entry 29 has coefficient
\[
 \frac{(q^{10}-t^4)(q^8-t^6)(q^2+1)(q^2-t^2)}
 {(q^{10}-t^6)(q^4+t^2)(q^4-t^2)^2}.
\]
It reduces to one at $t=1$, as does the coefficient of entry 49
in Section~\ref{sec:exchange}. The other three coefficients are
one. A competing term from the highest monomial at the source and a lower monomial at the sink would require an
inverse weight factor of the source color at relative $q$-shift $4,15,3,14,17$ in the
five sinks, respectively. The endpoint formulas have all shifts
nonpositive and the two $T_1$ inputs to $T_2$ are shifted by
$1,-1$, so its largest shift is at most one. These bounds exclude
all five competitors. The product of two right-negative normally ordered monomials
is right-negative because the exponents at the last occupied
position cannot cancel. This completes the dominant coefficient
calculation on the stated triangular support.

\subsection{Two-current relations and the completed layer algebra}
\label{st:binary}

In this subsection we give finite support tests for the
commutation and Serre relations on the $t=1$ branch. In type $A$
we verify the support and residue calculations for the Miura
fields. We then give an injectivity criterion for the completed
algebra using the integral lattice of divided root vectors.

We work over $R_+=\C(q)[[\eta]]$ with $t=e^{\eta/2}$ and
$v=t^{-1}$. For two selected fields $A,B$ we write $\mathcal P(A,B)$
for the prescribed ordered evaluation at their two-parameter spectral
arguments. We compare the two orders by forming
\[
 \Delta_{AB}=\mathcal P(A,B)-\lambda_{AB}\mathcal P(B,A).
\]
For different layers, $\lambda_{AB}$ is the factor in
\eqref{ex:boson} or \eqref{ex:distant}. In one layer it is one
for a nonedge and $v^{-1}$ for an edge in the order specified below.
Both products use the same output normalization. We may clear
common scalar denominators in the calculation, restoring the
original factors before comparing the integral products. We retain
the full polynomial in logarithmic derivatives at each exponential.
\begin{enumerate}
\item\label{st:binary-test}\textbf{Pair condition.}
After the contributions from the two highest monomials cancel
between the two orders, the complete coefficients of
all exponent monomials that become dominant after their spectral labels
are specialized at $t=1$ vanish for a nonedge, an off-diagonal
consecutive pair or a distant pair. This vanishing is required before
specialization, with all exact arguments and logarithmic derivatives
retained. For a diagonal
consecutive pair the only allowed dominant exponential is $1$.
The derivative-free coefficient $c_{a,r}$ of $1$ in the
difference has zero constant term and nonzero linear term in
$\eta$.
\item\label{st:edge-test}\textbf{Edge condition.}
Within a single layer each ordered product has the prescribed
highest monomial with the coefficient specified by the torus
multiplication law. Every array is at or below the highest
monomial in the root order. Every dominant array is supported
on the labels of this layer and has the assigned $Q$-weight.

For an edge we use the order $\Omega(m_a,m_b)=-1$. The currents
$X,Y,Z$ represent $\alpha_a,\alpha_b,\alpha_a+\alpha_b$,
respectively, in this layer. Under the support, integrality,
screening and common-reduction hypotheses of
Lemma~\ref{ex:height-two-support}, the divided commutator is
\[
 U=\frac{\mathcal P(X,Y)-v^{-1}\mathcal P(Y,X)}{1-v^{-2}}.
\]
We require the full dominant part of $Z$ to be its assigned
highest monomial with coefficient one, and that of $U$ to be
a unit times the same exact monomial, without derivatives.
This unit must reduce to one. As in the edge condition preceding
Theorem~\ref{ex:standard}, we compare the two orders of $(X,Z)$
and of $(Z,Y)$ at their exact arguments. For each pair the
highest array carries just one derivative-free exponential,
the same in both orders, with the prescribed torus coefficients.
\end{enumerate}
Lemma~\ref{st:terminal} and the preceding calculations determine
the simple residues in types $D,E,F$. For a given prescription the
comparison with $\mathcal P(X,Y)-v^{-1}\mathcal P(Y,X)$ includes
the scalar converting that residue to the ordered difference,
as in Section~\ref{ex:exceptional-edge}.
For any family with scalar exponential coefficients the same test
can be performed by finding all pairs whose product collapses to
the target consisting of one weight factor. If each surviving term has a simple pole,
the residue of its scalar contraction times its evaluated
exponential gives the complete coefficient. Exact arguments must
be retained when adding these terms.

\Needspace{6\baselineskip}
\begin{lemma}[From the pair and edge conditions to the relations]\label{st:binary-criterion}
We assume that the prescribed products are integral
$Q^+$-screened fields on the domain of Definition~\ref{qsc:fieldclass}
and Theorem~\ref{loc:finite-input}.
\begin{enumerate}
\item The pair condition gives the nonedge, off-diagonal consecutive
and distant relations. On the diagonal it gives
\[
 \Delta_{X_{a,r},X_{a,r+1}}=c_{a,r}\,1,\qquad
 c_{a,r}\in\eta R_+^\times.
\]
The given normalization satisfies \eqref{ex:boson} exactly when
$c_{a,r}=1-v^{-2}$ for all $a,r$.
\item The edge condition gives both Serre relations on the edge
provided the substitution property stated before
Theorem~\ref{ex:standard} holds, including its requirement on
insertions into complete Laurent germs.
\end{enumerate}
\end{lemma}
\begin{proof}
Both oriented products satisfy the screening equations on the
common domain. When the projection of their difference onto dominant terms vanishes, Lemma~\ref{qsc:dominant} gives the first assertion.

On the diagonal we also rule out polynomials in derivatives
multiplying the exponential $1$. The classical reduction is a
polynomial in characters and their derivatives by
Theorem~\ref{loc:finite-input}. If a nonconstant part were
present, a maximal weight among its terms would be positive.
At that weight the substitution $D^j\chi_i\mapsto D^jY_i$ is
injective, as in the proof of Lemma~\ref{qsc:dominant}. It
would produce a dominant exponential other than $1$, contrary to the
test. Thus the reduction is scalar.

After subtracting this scalar times the identity we divide by
$\eta$. The target modules of the screening equations are torsion-free, so the quotient
is screened. Neither subtraction nor division introduces a new
exponential other than $1$. Repeating the argument at every order leaves only
a scalar series, necessarily the coefficient $c_{a,r}$ specified
in the test. The identity field is nonzero, so comparison with
\eqref{ex:boson} gives the criterion for the given normalization.
The simultaneous change of generators is described in the proof
of Theorem~\ref{ex:standard}.

For the edge we write $\alpha=\alpha_a+\alpha_b$, with $X,Y,Z$
representing $\alpha_a,\alpha_b,\alpha$, respectively. By
Lemma~\ref{ex:height-two-support} and the edge condition,
$U$ and a unit multiple of $Z$ have identical dominant parts,
including every derivative coefficient. Their difference is
screened, so Lemma~\ref{qsc:dominant} identifies the two fields.

For the reorderings of $X$ and $Z$, the partitions of
$2\alpha_a+\alpha_b$ are $\alpha_a+\alpha$ and
$\alpha_a+\alpha_a+\alpha_b$. The monomial of the latter lies
strictly above $m_a m_\alpha$, since $m_\alpha$ is a strict
lowering of $m_a m_b$. Only the first partition remains.
By the edge condition the two orders give the same exponential
at this array, with coefficients $v^{1/2}$ and $v^{-1/2}$.
Their contributions to $\mathcal P(X,Z)-v\mathcal P(Z,X)$
therefore cancel before specialization. The same argument at
$m_\alpha m_b$ applies to $\mathcal P(Z,Y)-v\mathcal P(Y,Z)$.
Both differences vanish by injectivity of the projection onto
dominant terms.

The substitution property allows us to replace $U$ by the same
multiple of $Z$ in both orderings. In each ordering we apply the
insertion and the change of normalization to the full Laurent
germ as in Lemma~\ref{ex:normal-cov} before extracting the
coefficient. By \eqref{ex:serre} the two cubic differences are
$\delta(\mathcal P(X,U)-v\mathcal P(U,X))$ and
$\delta(\mathcal P(U,Y)-v\mathcal P(Y,U))$, where $\delta=1-v^{-2}$.
Both are zero.
\end{proof}

A finite weight monomial is \textbf{right-negative} if every
nonzero exponent at its greatest occupied spectral index is
negative. Every nonhighest monomial of a fundamental $q$-character
is right-negative. In simply laced type with highest weight factor
$Y_i(z)$ its greatest occupied index is at least two
\cite[Lemma~6.5 and Remark~6.6]{FM}. These assertions concern the
commutative character support.

There is a simple bound on the two-current test. Two nonhighest
right-negative arrays have right-negative product: at the greatest
occupied index a negative exponent persists. In a pair with one
highest weight factor, the other array can contribute to a dominant
product only if its whole negative part is the inverse of that factor, with
multiplicity one at the same color and index. Thus for a list
of shifted fields the only relative shifts requiring inspection
are the finitely many differences between a highest index and an
index in the negative support of an input array. Differential
contractions change the coefficient on such a normally ordered monomial, and their
Taylor terms must be included there.
For a deformed realization the test uses every normally ordered monomial,
including terms whose scalar specialization vanishes. Thus an
algebraic commutation relation determines the required comparison
but still leaves the support and polar coefficients to be checked.

Theorem~\ref{qsc:isolated} gives a uniform edge test for screened
fields admitting finite normally ordered expressions with root
derivatives and having the prescribed highest terms, support
bounds and classical reductions. For hypothesis
\textup{(i)} we use the projected support of the exact input pair,
with the nonnegative root multiplicities of
Proposition~\ref{qsc:primitives}. Among dominant arrays,
the $Q$-datum interval and weight leave only the highest product
and the monomial for
$\alpha_a+\alpha_b$, as in Lemma~\ref{ex:height-two-support}.
For hypothesis \textup{(ii)}, the product of the two simple-root
factors in this convex order at $v=1$ has a positive coefficient
on the root element for $\alpha_a+\alpha_b$ in the fixed layer
\cite[Secs.~8--10]{FHOO}. Its highest weight factor therefore
occurs with positive multiplicity in the classical product.

Theorem~\ref{qsc:isolated} now gives a unique simple moving pole
above the classical value and determines the argument of the
fundamental current in its coefficient. Dividing the scalar
multiplying this field by $1-v^{-2}$ gives a unit of $R_+$.
Within one layer the edge ratios fix the arguments of all simple
vertices up to a common dilation, since the diagram is a tree.
A prescribed realization must use these ratios and match the
coefficient in the oriented difference. This test also applies
when other monomials of the fundamental current carry logarithmic
derivatives.

A positive null vector of the spectral Cartan matrix bounds the
possible separations independently of the width of the individual
fundamental fields.

\begin{lemma}[No nontrivial dominant lowering beyond the Coxeter separation]
\label{st:large-gap}
For $R=r_{\mathfrak g}h^\vee$ and any integer $a>R$, the only
finite nonnegative Laurent arrays $m,n\in\Z_{\ge0}[X^{\pm1}]^I$
satisfying
\[
 m=e_i+X^ae_j-C_q(X)n
\]
are $n=0$ and $m=e_i+X^ae_j$. This holds for all colors $i,j$.
\end{lemma}
\begin{proof}
In rank one each column of $C_q=X+X^{-1}$ contributes two positive
endpoints and has no neighboring terms. With only two available input
factors a nonzero $n$ must consist of one root, whose endpoints
have separation $2=R$. This excludes $a>R$.

In rank at least two, for $\theta=\pi/R$,
Lemma~\ref{bin:lem:positive-row} gives a
positive left null vector $w$ of $C_q(e^{\mathrm i\theta})$.
For each real $s\in[0,a-R]$, the function $f_s(x)=\sin(\theta(x-s))$
on $[s,s+R]$ is extended by zero elsewhere.
For a root center $x$ of color $j$ the pairing with
$w_i f_s$ of its Cartan column is nonnegative. Its extreme
interval $[x-d_j,x+d_j]$ has length $2d_j<R$.
On that interval $f_s$ lies below the solution $g$ of
$g''+\theta^2g=0$ with the same endpoint values. Indeed
$f_s''+\theta^2 f_s$ consists of positive point masses at its
cutoffs, and the Dirichlet Green function of
$-\partial_x^2-\theta^2$ is positive on an interval of this
length. All the neighbor offsets are strictly interior.
The pairing on $g$ is zero by the null-vector identity and
translation of sines and cosines. Replacing it by $f_s$ keeps
the two positive extremal terms and can only decrease the terms
being subtracted. The inequality is strict when a cutoff is
strictly inside the root interval.

Both highest weight factors have zero pairing with $f_s$.
Since the output and root multiplicities are nonnegative, every
term in the pairing must vanish. Thus no output can lie in
$(s,s+R)$ and no root interval can cross either cutoff.
Sliding $s$ excludes all output in $(0,a)$. If any root occurs,
the endpoint argument of Proposition~\ref{qsc:poles} shows that
the inverse root factors cancel the input weights at both
endpoints, so the output is zero.

At $s=0$ no root interval crosses $R$. An interval ending or
beginning at $R$ would contribute a positive endpoint there,
with neither an input nor a crossing interval to cancel it.
We denote by $n_{\rm L}$ the root array of the intervals strictly
to the left of $R$. They must account for the input at $0$.
Since the output vanishes and all other intervals lie strictly
to the right of $R$, we obtain $C_q n_{\rm L}=e_i$.
Evaluation at $X=e^{\mathrm i\theta}$
and multiplication by $w$ give $0=w_i$, a contradiction.
\end{proof}

At the boundary $a=R$, Lemma~\ref{bin:dual-balance} shows that
a lower dominant array is possible exactly when $j=i^*$. In that
case the unique lower array is zero and represents the monomial $1$.
For $0<a<R$ an inverse Cartan coefficient can sometimes rule out a lowering.
In a nontrivial relation $m=e_i+X^ae_j-C_qn$ with nonnegative
arrays, an inverse root must cancel the input at index $a$, so
$[X^{a-d_j}]n_j=1$. Here $G=C_q^{-1}$ denotes the inverse spectral
Cartan matrix, distinct from the Wick contraction in \eqref{eq:G}.
It has a power-series expansion at zero. Since
$n=G(e_i+X^ae_j-m)$, if the coefficients of $G$ in the
relevant range are nonnegative, then
\[
 1\le [X^{a-d_j}]G_{ji}.
\]
Indeed the second input contributes only at larger degrees and
the contribution of $Gm$ is subtracted. Reversal gives the
second necessary inequality $1\le [X^{a-d_i}]G_{ij}$. Both
coefficients are computed by ordinary series inversion of the
displayed finite matrix \eqref{qsc:spectralC}. A zero in either
place proves the required absence of a lower dominant normally ordered monomial.
A positive value leaves the actual coefficient to be tested.

\textbf{A sufficient support condition in simply laced type.}
For a bipartite orientation and Coxeter number $h$, we assume that
all arguments lie on the $p$-lattice and that the full support of
each fundamental current at index zero lies in $[0,h]$. We also
assume that only the derivative-free lowest monomial
$Y_{i^*}(p^{-h}z)^{-1}$ reaches index $h$ and that every other
nonhighest monomial is right-negative with last occupied index at
least two.

Relative to a common origin, the two classes of simple generators
in one layer occur at $p$-powers $0$ and $1-h$. In the next layer
the powers decrease by $h$ and the colors are replaced by their
opposites. Thus the absolute separations in a consecutive pair
are $1,h,2h-1$. At separation one the last
negative exponent in a nonhighest array is beyond the other
highest weight factor. Beyond $h$ the intervals are disjoint. At
separation $h$ only the inverse factor in the lowest monomial of the earlier
factor can be canceled, and the later highest color matches
it precisely on the diagonal. Under the stated projected-root
multiplicity hypotheses, Proposition~\ref{bin:boson} gives
$c_{\log}=\eta+O(\eta^2)$ for the logarithmic residue of the
product normalized by the contraction of its highest monomials.
If the prescribed
oriented difference extracts this residue up to a scalar unit,
then $c_{a,r}$ has a simple zero. Since
$\delta=1-v^{-2}=-\eta+O(\eta^2)$, the converting unit must have
constant term $-1$ for the original fields to satisfy the diagonal
relation. This comparison includes the orientation and the
highest-monomial coefficient in the chosen order. The full
identity $c_{a,r}=\delta$ still has to hold.
Distant layers have separation at least
$h+1$. For two distinct nonadjacent vertices \(a,b\) in the
same layer, the root-lattice degree \(\alpha_a+\alpha_b\)
in that layer has only the partition into
its two simple roots. Strict lowering excludes any second product
on their highest normally ordered monomial. These arguments give
the pair condition with the stated support, root-lattice degree
and residue prescriptions.

\textbf{Verification in type $A_n$.}
The type-$A$ exponentials allow us to check the support bounds
and to identify the term contributing to the edge residue.
Here $h=n+1$ and $Y_0(w)=Y_h(w)=1$.
The summand of $T_a$ indexed by $1\le j_1<\cdots<j_a\le h$ is
\[
 \prod_{k=1}^a
 \frac{Y_{j_k}(p^{-a+2k-j_k}z)}{Y_{j_k-1}(p^{-a-1+2k-j_k}z)} .
\]
All coefficients are one. This is the type-$A$ Miura formula
with arguments on the $p$-lattice. The highest subset
$\{1,\ldots,a\}$ telescopes to $Y_a(z)$. The inequalities
$k\le j_k\le h-a+k$ give spectral bounds $[0,h]$.
A factor at $h$ forces $k=1$, $j_1=h-a+1$ and the consecutive
lowest subset, whose product is $Y_{h-a}(p^{-h}z)^{-1}$.
Right-negativity and the lower bound two for nonhighest arrays
also follow from \cite[Lemma~6.5 and Remark~6.6]{FM} applied
with parameter $p$.

For a chain source $a$ and sink $b=a+1$ the required inverse weight
factor is $Y_{h-a-1}(p^{1-h}z)^{-1}$. It forces $j_1=h-a$.
Any gap before the last entry leaves another inverse weight factor at
the start of the next block. The unique allowed subset is therefore
$h-a,\ldots,h-1$, and its term is
$Y_{h-1}(p^{a+1-h}z)/Y_{h-a-1}(p^{1-h}z)$.
For $b=a-1$ the inverse weight factor is $Y_{h-a+1}(p^{1-h}z)^{-1}$.
It forces $j_2=h-a+2$ and $j_2,\ldots,j_a$ form the block
ending at $h$. Cancellation of a second denominator while retaining
the prescribed inverse weight factor requires $j_1=1$. This gives
$Y_1(p^{1-a}z)/Y_{h-a+1}(p^{1-h}z)$. More generally an inverse weight factor of index $h-1$ forces
$j_k=h-a+2k-2$. As $j_k\le h-a+k$, this requires $k=1,2$
and gives precisely the two sink colors just found. Hence two
nonadjacent vertices in opposite halves of the same layer
cannot give a lower dominant product. The two weight factors
with positive exponent have the bipartite Coxeter labels of
the corresponding height-two roots.
Lemma~\ref{st:terminal} gives a simple pole in both cases.
Thus the Miura formulas determine the support and the edge
residue for these choices of arguments. For any prescribed product
the remaining tests concern the two highest coefficients, the
conversion of the residue to the oriented difference and the
diagonal scalar. Theorem~\ref{ex:typeA-words} verifies these tests
for the linear orientation and the product of
Section~\ref{ex:typeA}.

The Poincar\'e--Birkhoff--Witt specialization in
Theorem~\ref{ex:standard} requires a separate injectivity test.
For a fixed convex order, each step in the construction of divided root
vectors has the form
$(AB-v^mBA)/d$, where $d/\eta$ is a unit. On an integral
deformation with commutative reduction, we write $a=A\bmod\eta$ and $b=B\bmod\eta$. The bracket is $\{a,b\}=([A,B]/\eta)\bmod\eta$. The reduction of the step is
\begin{equation}\label{st:pbw-symbol}
 \left.(\eta/d)\right|_{\eta=0}
 \left(\{a,b\}+\left.(1-v^m)/\eta\right|_{\eta=0}ab\right).
\end{equation}
Adding and subtracting $BA$ gives this formula. Thus agreement
of the semiclassical products and brackets at each successive pair,
starting with the simple generators, identifies the reduced root
vectors. If the resulting ordered Poincar\'e--Birkhoff--Witt
products have distinct highest monomials with unit coefficients, a finite linear combination with at least one nonzero reduced
coefficient has nonzero leading symbol. For an element of
the $\eta$-adic completion, we first divide out its least power
of $\eta$. Only finitely many basis coefficients survive at
that order, so the same argument detects the element. This
last step uses independence of the reduced symbols as well as
integrality of the divisions.
\subsection{An injectivity criterion using the preceding layer}
\label{st:boundary}

In this subsection we prove the alternative injectivity criterion
in Theorem~\ref{ex:standard}(2)(a). The independence argument
following \eqref{st:pbw-symbol} gives the criterion in (2)(b).
Here the divided commutator with a generator in the preceding
layer reduces to a derivation on the first layer of a finite
interval. Repetition on shorter intervals reduces a hypothetical
relation to a nonzero scalar. The argument also covers divided
root vectors represented at several spectral arguments.

We use $k=\C(q)$, $R=k[[\eta]]$, $v=e^{-\eta/2}$ and
$\delta=1-v^{-2}$. The algebra $A_R$ is the normalized layerwise
integral form before completion. Here $y_{i,r}$ denotes the
generator $x_{i,r}$ of Proposition~\ref{ex:root-layer-source}.
These simple generators over $k((\eta))$ have degree
$(-1)^r\alpha_i$ in the root lattice of $\Delta$. The same
notation in Appendix~\ref{app:screening-jet-test} denotes a
commutative Miura variable. The product of the one-layer lattices
in their layer order identifies
the lattice on a finite interval $[a,b]$, as an $R$-module, with their
tensor product. At $\eta=0$ the algebra of layers $[a,b]$ specializes to
the tensor product of $b-a+1$
copies of $k[N_-]$, where $N_-$ is the negative maximal unipotent
subgroup of the simply laced group with Dynkin diagram $\Delta$.
Indeed, the standard basis factors by layers, the special
fiber is commutative, and each layer is the integral quantum unipotent
coordinate ring \cite[Secs.~7, 8 and 10]{FHOO}.

\begin{lemma}\label{st:boundary-action}
For a fixed interval $[a,b]$ we define $D_i$ on a homogeneous
element $x$ of its lattice by means of the generator in layer $a-1$,
\begin{equation}\label{st:boundary-formula}
 c_i(x)=((-1)^{a-1}\alpha_i,\deg x),\qquad
 D_i x=\frac{y_{i,a-1}x-v^{c_i(x)}x y_{i,a-1}}{\delta},
\end{equation}
and extend it by linearity. This operator preserves the interval lattice.
On its special fiber $D_i=\partial_i\otimes 1$, where $\partial_i$
on the factor at $a$ is precomposition with left multiplication by
$F_i$ on $U(\mathfrak n_-)$. Here $F_i$ is the Chevalley generator
paired to the simple coordinate in that factor. Explicitly,
$(\partial_i f)(u)=f(F_i u)$.
\end{lemma}

\begin{proof}
On $y_{j,a}$ the exponent in \eqref{st:boundary-formula} is
$-(\alpha_i,\alpha_j)$. Relation~\eqref{ex:boson} therefore gives
$D_i y_{j,a}=\delta_{ij}$. For $l>a$ the exponent is
$(-1)^{a-1+l}(\alpha_i,\alpha_j)$, and \eqref{ex:distant} gives
$D_i y_{j,l}=0$. Expanding the numerator on a product gives
\[
 D_i(xw)=(D_i x)w+v^{c_i(x)}xD_i w .
\]
In the fraction field this determines the action on the whole interval,
since its layer algebras there are generated by their simple elements.
It is the extreme-layer skew derivation of \cite[Cor.~6.8]{lim-OP}, in
the order of \eqref{ex:boson}.

For integrality, the first layer is realized as the restricted graded dual
of the divided-power form of $U_v(\mathfrak n_-)$
\cite[Sec.~3]{st-KKOP}. Its simple coordinates are normalized by evaluation on $F_j$. The coordinate paired to $F_i$ has
value $\delta_{ij}$ on $F_j$.
For the twisted coproduct $r$ we use the positive root grading
$\deg_+ F_j=\alpha_j$. In \eqref{st:boundary-formula} the two
successive layers have opposite signs, so on the first layer
$c_i(x)=-(\alpha_i,\deg_+ x)$. In the coproduct the product of
$u_1\otimes u_2$ and $w_1\otimes w_2$ has twist
$v^{-(\deg_+ u_2,\deg_+ w_1)}$. Writing
$r(u)=\sum u_1\otimes u_2$, we obtain
\[
 r(F_i u)=\sum F_i u_1\otimes u_2+
              \sum v^{-(\alpha_i,\deg_+ u_1)}u_1\otimes F_i u_2 .
\]
Thus $f\mapsto [u\mapsto f(F_i u)]$ satisfies the same product rule on
the first layer and has the stated values on simple coordinates. The two
operators agree over the fraction field in this normalization. If
the simple coordinate is rescaled by a unit $\lambda_i$ with
$\lambda_i\bmod\eta=1$, the corresponding operator is rescaled
by $\lambda_i^{-1}$ and has the same reduction. The
graded-dual operator preserves the lattice because $F_i$ preserves the
divided-power form by left multiplication. Moving the other layer factors
past this calculation introduces at most a power of $v$ on each
homogeneous tensor, which specializes to one. The classical graded dual
is $k[N_-]$ with its pairing against $U(\mathfrak n_-)$. Reducing the
operator gives the assertion.
\end{proof}

\begin{lemma}[Stability under the first-layer derivations]
\label{st:kernel-stability}
For a unital $R$-algebra homomorphism $\Phi:A_R\to E$ into a torsion-free $R$-algebra with nonzero special fiber $E_0=E/\eta E$, the reduction is $\Phi_0:A_R/\eta A_R\to E_0$.
If the images of the simple generators are central in $E_0$ and
either $\ker\Phi_0$ is root-lattice homogeneous or
multiplication by each $\Phi_0(y_{i,r})$ is injective on $E_0$,
then on every finite interval $[a,b]$ the kernel $\ker\Phi_0$
is stable under the first-layer derivations
$\partial_i\otimes 1$ of Lemma~\ref{st:boundary-action}, which
act on the factor at $a$.
\end{lemma}
\begin{proof}
In the case of a homogeneous kernel, a homogeneous member has a homogeneous lift $x$ supported in $[a,b]$. Then
$\Phi(x)=\eta h$ with $h\in E$. Application of $\Phi$ to \eqref{st:boundary-formula} and torsion freeness give
\[
 \Phi(D_i x)=\frac{\eta}{\delta}
       \bigl(\Phi(y_{i,a-1})h-v^{c_i(x)}h\Phi(y_{i,a-1})\bigr).
\]
The factor $\eta/\delta$ is a unit. Centrality in $E_0$ makes this
expression zero modulo $\eta$, so the reduced kernel is stable under
each $D_i$ at the first layer of its interval.

Under the other hypothesis we use the linear map $\sigma_i$ that
multiplies each homogeneous component $x$ by $v^{c_i(x)}$.
For an arbitrary lift $x$ of a kernel element in $[a,b]$ we also
use $f=y_{i,a-3}$. Layer $a-3$ has the parity of $a-1$ and is
distant from every layer in the interval. Thus \eqref{ex:distant}
gives $fx=\sigma_i(x)f$ without an additive term.
Since $\Phi(x)=\eta h$ and $\Phi_0(f)$ is central, the
image of $[f,x]/\eta$ reduces to zero. As
\[
 [f,x]/\eta=((\sigma_i(x)-x)/\eta)f,
\]
injectivity of multiplication by $\Phi_0(f)$ gives
$\Phi((\sigma_i(x)-x)/\eta)\equiv0\pmod\eta$. The same calculation of
the commutator with $y_{i,a-1}$, now using
\eqref{st:boundary-formula}, gives
$\Phi((\delta/\eta)D_i x)\equiv0\pmod\eta$. Since $\delta/\eta$ is a
unit, $\ker\Phi_0$ is again stable under the first-layer derivations.
\end{proof}

\begin{lemma}[Detection by successive first-layer derivations]
\label{st:layer-detection}
The kernel of a unital $k$-algebra homomorphism from the layer
special fiber to a nonzero $k$-algebra $E_0$ is zero if it is stable
under the first-layer derivations $\partial_i\otimes 1$ on
every finite interval $[a,b]$.
\end{lemma}
\begin{proof}
We assume for contradiction that a nonzero kernel element is supported on $[a,b]$.
Here $d$ denotes the largest root height occurring in its first layer
and $V$ the tensor product of the other layers. The height-$d$
part defines a nonzero $V$-valued functional on
$U(\mathfrak n_-)_{d}$. Words of length $d$ in the simple $F_i$
span that space, since the $F_i$ generate the algebra and each
has height one. The functional is therefore nonzero on some
such word.

If the chosen word is $F_{i_1}\cdots F_{i_d}$,
Lemma~\ref{st:boundary-action} shows that
$(\partial_{i_d}\cdots\partial_{i_1})\otimes 1$ evaluates the
functional on this word, leaving its nonzero value in $V$ and
annihilating every lower height. For $d=0$ the word is empty.
Stability now gives a nonzero kernel element supported on
$[a+1,b]$. Repetition through the interval produces a nonzero
scalar in the kernel, contradicting unitality and $E_0\ne0$.
\end{proof}

\begin{proposition}[Injectivity from a neighboring layer]\label{st:boundary-faith}
For a unital $R$-algebra homomorphism $\Phi:A_R\to E$, we assume
that $E$ is associative and $\eta$-torsion-free, that $E_0=E/\eta E$
is nonzero and that every $\Phi_0(y_{i,r})$ is central in $E_0$.
Here $\Phi_0:A_R/\eta A_R\to E_0$ denotes the reduction of $\Phi$.
Either of the following additional hypotheses suffices.
\begin{enumerate}
\item The kernel of $\Phi_0$ is homogeneous for the root-lattice grading.
\item Multiplication by each $\Phi_0(y_{i,r})$ is injective on $E_0$.
\end{enumerate}
In either case $\Phi_0$ and the induced map of $\eta$-adic
completions $\widehat\Phi:\widehat A_R\to\widehat E$ are injective.
\end{proposition}

\begin{proof}
Lemma~\ref{st:kernel-stability} gives stability of
$\ker\Phi_0$ under the first-layer derivations.
Lemma~\ref{st:layer-detection} then proves that
$\Phi_0$ is injective.

Every element of the algebraic special fiber is supported on a finite
interval. At any fixed parameter order a completed Poincar\'e--Birkhoff--Witt expansion has
only finitely many coefficients, so its first nonzero coefficient lies
in such an interval. Multiplication by $\eta^n$ identifies $E_0$ with
$\eta^n E/\eta^{n+1}E$ by torsion freeness. Thus an element with first
nonzero coefficient at order $n$ has nonzero image modulo $\eta^{n+1}$.
\end{proof}

On a symbol space specialized to the divisor $t=1$, the grading
in the first hypothesis assigns the weight variable $Y_{j,p}$
at spectral label $(j,p)$ the degree
$(-1)^r\beta$ when its Q-datum label is $(\beta,r)$. Every root
monomial has degree zero \cite[Prop.~5.2]{FHOO}. A logarithmic derivative
does not change the degree of its exponential. Consequently a map into the direct sum of independent normally ordered monomials at specified arguments, carrying these degrees, has
homogeneous kernel. Alternatively, a nonzero simple field over a
commutative symbol domain satisfies the second hypothesis. In applying
the proposition to a prescribed limiting operation, centrality concerns
its product on the ambient special fiber, including the reductions of
elements $h=\Phi(x)/\eta$ used in the proof. Commutativity restricted
to the unscaled products of inputs establishes only their mutual commutation.

\section{The scalar residue for opposite colors in consecutive layers}
\label{app:diagonal-support}

In this appendix we compute the scalar logarithmic residue that
enters the diagonal test of Lemma~\ref{st:binary-criterion}.
A generator and its translate to the next layer have opposite
colors $a$ and $a^*$. We first allow an arbitrary second color $b$
and show why only $b=a^*$ can give a scalar term at the dual
separation. We do this by projecting the spectral labels at $t=1$
while retaining the coefficients of the original fields.
For opposite colors we then recover the exact ratio
$q^{-H}t^h$ from the exponents of the root factors and compute the
term linear in $\eta$ in the residue, with $t=e^{\eta/2}$.

We write $h$ for the Coxeter number and $H=r_{\mathfrak g}h^\vee$
for the separation of the dual labels at $t=1$, where
$r_{\mathfrak g}$ is the lacing number and $h^\vee$ the dual
Coxeter number. This $H$ is the number denoted by $R$ in
Lemma~\ref{st:large-gap}. In simply laced type it equals $h$.
The separation of a source and a sink \emph{within} one layer,
denoted by $H$ in Appendices~\ref{st:spinors} and~\ref{st:exceptional},
was $h-1$.
In this appendix $Y_j(q^{-r}t^s z)$ has exponent $X^rV^s e_j$.
We reverse both indices of Proposition~\ref{qsc:primitives}, so
negative $q$-degrees and negative $t^{-1}$-degrees become positive
indices. The spectral root matrix $C(X,V)$ has diagonal
$X^{d_j}V+X^{-d_j}V^{-1}$ and entries $-[-c_{ij}]_X$ for $i\ne j$.
The specialization at $V=1$ is $C_q(X)=C(X,1)$.

\subsection{Dominant exponents at the dual separation}

In this subsection we determine the dominant exponents at the
classical dual separation. A positive linear functional rules out
any remaining weight factors between the two endpoints once
both input weights have been canceled. The inverse spectral
Cartan matrix then determines the second color and all root
multiplicities from the first color.

\begin{lemma}[A positive left null vector of $C_q(e^{\mathrm i\pi/H})$]
\label{bin:lem:positive-row}
For $\theta=\pi/H$, the matrix $C_q(e^{\mathrm i\theta})$
has a left null vector with strictly positive entries.
\end{lemma}
\begin{proof}
In simply laced type, $H=h$ and a positive eigenvector of
the Dynkin adjacency matrix for $2\cos(\pi/h)$ gives the
required left null vector. For the other four types we compute
the leading principal determinants $D_k$ in chain order.
We place the $n-1$ long vertices first in $B_n$ and the $n-1$
short vertices first in $C_n$. In $F_4$ the symmetrizers are
$2,2,1,1$, reversing the order used in the endpoint calculation.
In $G_2$ we use $1,3$, with the short vertex first. The full determinants are
\[
\begin{array}{c|c|c}
 &H& D_{\operatorname{rank}}\\ \hline
 B_n&4n-2&2\cos((2n-1)\theta)\\
 C_n&2n+2&2\cos((n+1)\theta)\\
 F_4&18&2\cos(6\theta)-1\\
 G_2&12&2\cos(4\theta)-1 .
\end{array}
\]
The initial values are $D_0=1$ and $D_1=2\cos(d_1\theta)$.
For $k\ge2$, expansion along the last row gives
\[
 D_k=2\cos(d_k\theta)D_{k-1}
       -C_{k,k-1}C_{k-1,k}D_{k-2},
\]
with matrix entries evaluated at $e^{\sqrt{-1}\theta}$.
In $B_n,C_n$ the proper leading determinants are respectively
$\sin((k+1)2\theta)/\sin(2\theta)$ and
$\sin((k+1)\theta)/\sin\theta$. In $F_4$, setting
$A=2\cos\theta$ and $B=2\cos(2\theta)$ gives
$B,B^2-1,A(B^2-B-1)$ for the proper determinants. In $G_2$ the
proper determinant is $2\cos\theta$. At the listed angle all
proper leading determinants are positive, the full determinant
vanishes, and the off-diagonal entries on every bond are
negative. We set $x_1=1$ and solve
$C_q(e^{\mathrm i\theta})^{\mathsf T}x=0$ successively along the
chain. For each proper leading determinant $D_k$ this gives
$x_{k+1}=D_k/\prod_{j=1}^k |C_{j+1,j}|>0$. The last equation holds
because the full determinant vanishes.
\end{proof}

\begin{lemma}[Dominant arrays at the dual separation]\label{bin:dual-balance}
For any colors $a,b$ and $H=r_{\mathfrak g}h^\vee$, the equation
\[
 m=e_a+X^H e_b-C_q(X)n,\qquad
 m,n\in\mathbb Z_{\ge0}[X^{\pm1}]^I
\]
has the solution $n=0$, $m=e_a+X^H e_b$.
A solution with $n\ne0$ exists if and only if $b=a^*$.
In that case the unique solution with $n\ne0$ is
\[
 m=0,\qquad n=P(X)e_a,\qquad P(X)=[C_q(X)^{-1}]_{<H},
\]
where the truncation retains the terms of degree less than $H$
in the expansion at zero.
\end{lemma}

\begin{proof}
We assume $n\ne0$. A root of color $j$ centered at $r$
contributes positive exponents at $r-d_j$ and $r+d_j$ in its own
color. All neighboring factors lie strictly between them, since
$-c_{ij}-1<d_j$ whenever $c_{ij}<0$. At the leftmost and rightmost
endpoints of all root intervals, no negative term of $C_qn$ can
therefore cancel a positive one. Since $m\ge0$, these two distinct
endpoints must be $0$ and $H$, and each input weight is canceled
exactly once. Both the remaining weight factors and all root
centers lie strictly between $0$ and $H$.

We write $m_{j,r}=[X^r]m_j$. With $\theta=\pi/H$ and the positive row $w$ of
Lemma~\ref{bin:lem:positive-row}, we have
\[
 \sum_{j,r} w_j\sin(r\theta)m_{j,r}
   =\operatorname{Im}\bigl(wm(e^{\mathrm i\theta})\bigr)=0.
\]
Indeed, the two endpoint contributions are real and
$wC_q(e^{\mathrm i\theta})=0$. Every coefficient $w_j\sin(r\theta)$
in the open interval is positive, so $m=0$.

It remains to determine when the two input weights can cancel
completely. Since $C_q(X)\operatorname{diag}(X^{d_j})=I+O(X)$
over $\mathbb Z[[X]]$, the expansion of $C_q^{-1}$ has integral
coefficients and starts in positive degree. All root centers
lie below $H$, so truncating $n=C_q^{-1}(e_a+X^H e_b)$ below
degree $H$ gives $n=Pe_a$.

For the permutation matrix $I_*e_j=e_{j^*}$, the proof of
Lemma~\ref{qsc:evaluations} gives
\[
 (1-X^{2H})C_q^{-1}=P(I-X^H I_*).
\]
Since $I_*^2=I$, multiplication on the left by $C_q$ and on
the right by $I+X^H I_*$ gives, after cancellation of $1-X^{2H}$,
\[
 C_q P=I+X^H I_*,\qquad C_q n=C_q P e_a=e_a+X^H e_{a^*}.
\]
Comparison at degree $H$ forces $b=a^*$.

Conversely, $P$ has nonnegative integral coefficients and
$P_{aa}$ has leading term $X^{d_a}$, as in the proof of
Lemma~\ref{qsc:evaluations}. Hence $Pe_a$ is a nonzero admissible
root array and the same identity gives $m=0$ for $b=a^*$.
\end{proof}

\subsection{Separation of moving poles}

In this subsection we return to opposite colors $b=a^*$.
Lemma~\ref{bin:dual-balance} determines the root multiplicities
after projection at $t=1$. To distinguish poles with the same
projected spectral value, we retain both spectral variables.
The screening equations force the polar coefficients to be
scalar, and the two-variable root array determines the possible
pole and the root factor responsible for the linear term of its
residue.

At $t=e^{\eta/2}$ we form the product $T_a(z)T_b(uz)$ and divide
by the contraction of its highest monomials. For the screened
inputs we use the finite normally ordered expressions with root
derivatives of Appendix~\ref{sec:fundamental} and the support
bounds of Proposition~\ref{qsc:primitives}.
Explicitly, a term with generic highest
weight factor $e_j$ has exponent $e_j-C(X,V)k$, with finite integral
$k$. Its specialized arrays $k(X,1)$ and $k(1,V)$ are nonnegative.
For a nonhighest term the first is nonzero, all its root intervals
start at nonnegative spectral index, and the second is supported at strictly
positive indices. The highest monomial has coefficient one. We use
$Q^+$-screened fields regular at $t=1$ whose classical symbols
are the corresponding fundamental characters. In these characters
the extremal dual
weight factor $Y_b(q^{-H}z)^{-1}$ has coefficient one. The argument
below permits generic coefficients or derivatives at a nonhighest
monomial which disappear on specialization.

\begin{lemma}[Scalar polar coefficients at the dual spectral value]
\label{bin:lem:scalar-principal}
For every integer $l$, each polar coefficient of the normalized
product at $u=q^{-H}t^l$ is a scalar multiple of the identity over
$\C(q,t)$. Any pair contributing to an exponent that projects to
zero at $t=1$ uses the highest term of $T_b$ as its second factor.
\end{lemma}
\begin{proof}
All possible locations have the form $q^{-H}t^l$ for integers $l$,
by Proposition~\ref{p:wick}. At each such location the
contraction of the two highest monomials is regular.
The specialized monomials contributing to a polar
coefficient have a nonnegative total inverse-root array. The same
is true after any finite number of Taylor differentiations of a
normally ordered exponential, since differentiation preserves its exponent.
The product of the two highest terms is regular, so the first
solution in Lemma~\ref{bin:dual-balance} cannot contribute to the
principal part. The only remaining dominant monomial is $1$.
Its projected root array is $Pe_a$, whose intervals lie in $[0,H]$.
A nonhighest term of $T_b$ would contribute an interval starting
at or beyond $H$ and ending strictly past $H$. Thus the second
factor must be the highest term of $T_b$.

At this stage the exponential $1$ could still carry a polynomial
in logarithmic derivatives. Each polar coefficient is screened by
Lemma~\ref{qsc:principal}, so the diagonal argument of
Lemma~\ref{st:binary-criterion} applies. After clearing any parameter
pole by a power of $\eta$, the reduction is a polynomial in the
classical character jets. A nonconstant part would have a maximal
component of positive weight. By the proof of Lemma~\ref{qsc:dominant},
substitution of highest monomials and their derivatives would give
a dominant monomial other than $1$. Thus the reduction is scalar.

Subtracting that scalar and dividing by $\eta$ allows us to
repeat the argument. Taylor expansion changes only the jets at
each specialized monomial, so the support restriction persists.
All coefficients in the parameter expansion are therefore scalar.
To recover the scalar over the rational parameter field, we take
the vacuum matrix coefficient at fixed momenta. The difference
from that rational value has zero expansion and vanishes by
Corollary~\ref{app:sc-faithful-generic}.

\end{proof}

\begin{lemma}\label{bin:terminal-dual}
Over the spectral value $u=q^{-H}$ in the special fiber, the normalized
product can have a moving pole only at $u_0=q^{-H}t^h$. Every
coefficient of the principal part there is scalar.
\end{lemma}

\begin{proof}
For a nonzero polar coefficient at $u=q^{-H}t^l$,
Lemma~\ref{bin:lem:scalar-principal} gives scalarity. Independence
of distinct exact exponentials over polynomials in their logarithmic
derivatives implies that at least one contributing pair has exact
product $1$. The same lemma shows that its second factor is the
highest term of $T_b$. Thus the first factor has exact exponent
$-X^HV^l e_b$, and its root array $k$ satisfies
\begin{equation}\label{bin:exact-dual}
 C(X,V)k=e_a+X^H V^l e_b .
\end{equation}
To determine $l$ we need a positive left eigenvector of the valued
Dynkin adjacency matrix $A=2I-C$ for the eigenvalue $2\cos(\pi/h)$.
In the simply laced diagram used on the $t=1$ branch, the positive
adjacency eigenvector for this eigenvalue is constant on each
orbit $O_i$ of the diagram automorphism. We denote its common value
there by $x_i$. In the orbit-sum convention of Section~\ref{sec:torus},
each vertex of $O_i$ has $-c_{ij}$ neighbors in $O_j$ for $j\ne i$.
Thus the orbit values form a right eigenvector,
$Ax=2\cos(\pi/h)x$. With $D_{\mathrm{sym}}=\operatorname{diag}(d_i)$,
the symmetrizing identity gives
\[
 D_{\mathrm{sym}}A=A^{\mathsf T}D_{\mathrm{sym}},\qquad
 w'=x^{\mathsf T}D_{\mathrm{sym}},\qquad
 w'A=2\cos(\pi/h)w'.
\]
In particular $w'_i=d_i x_i>0$.

At $X=1$ the projected root array $k(1,V)$ is nonnegative and
supported in positive degrees. The same holds for $N(V)=w'k(1,V)$.
Since
$C(1,V)=(V+V^{-1})I-A$, the polynomial $N(V)$ satisfies
\[
 (V+V^{-1}-2\cos(\pi/h))N(V)=w'_a+w'_bV^l .
\]
The support on the left excludes $l<0$. At
$V=e^{\sqrt{-1}\pi/h}$ the two terms on the right must cancel.
Since both weights are positive, their magnitudes agree and
their phases differ by $\pi$. Hence $w'_a=w'_b$ and
$l\equiv h\pmod{2h}$. If $l>h$, then $l\ge3h$. Comparison below
degree $l$ gives $[V^r]N=w'_a\sin(r\pi/h)/\sin(\pi/h)$ for
$1\le r\le h+1$. In particular $[V^{h+1}]N=-w'_a<0$, a contradiction.
Thus $l=h$ is the only possible exponent for a moving pole.
\end{proof}

\begin{lemma}[The root multiplicity at the last spectral index]\label{bin:lem:terminal-root}
We use the coefficient notation $k_j(X,V)=\sum_{r,s}k_{j,r,s}X^rV^s$. If the finite root array $k$ satisfies \eqref{bin:exact-dual}, then
$k_{j,r,s}=0$ for $r+d_j>H$, and
\begin{equation}\label{bin:last-root}
 [X^{H-d_j}]k_j=\delta_{jb}V^{l-1}.
\end{equation}
\end{lemma}
\begin{proof}
For the finite array $k$ in \eqref{bin:exact-dual},
$C(X,V)\operatorname{diag}(X^{-d_j})$ has leading coefficient
$VI$ at $X=\infty$. Indeed every neighboring root shift has
$X$-degree smaller than $d_j$ in column $j$. Writing
$\beta_j=X^{d_j}k_j$, we can therefore solve for $\beta$ over
$\C(V)((X^{-1}))$. Its $X$-degree is at most $H$ and in degree
$H$ the equation is $V[X^H]\beta=V^l e_b$. This gives
\eqref{bin:last-root}. The only root reaching the last index has
color $b$, center $H-d_b$, $V$-degree $l-1$ and multiplicity one.

\end{proof}

We distinguish the logarithmic residue $c$ of the product
normalized by the contraction of its highest monomials from the further
normalization that sets the residue equal to $1-t^2$. The factor
relating them depends on the choice of orientation.

\Needspace{18\baselineskip}
\begin{proposition}[The scalar residue at the dual separation]\label{bin:boson}
We assume that the $Q^+$-screened fields $T_a,T_b$, with $b=a^*$,
are regular at $t=1$ in the finite root-derivative realization of
Appendix~\ref{sec:fundamental}. We also assume the projected
support bounds of Proposition~\ref{qsc:primitives}, derivative-free
highest terms with coefficient one and reductions equal to the
classical fundamental characters. We write
\[
 H=r_{\mathfrak g}h^\vee,\qquad t=e^{\eta/2},\qquad
 u_0=q^{-H}t^h .
\]
The product $\mathcal N_{ab}(z,uz)$ of $T_a(z)$ and $T_b(uz)$
is normalized by dividing by the contraction of the highest terms.
\begin{enumerate}
\item Its logarithmic residue at $u_0$ is the scalar
\[
 c=\operatorname{Res}_{u=u_0}\mathcal N_{ab}(z,uz)\,\frac{du}{u}
   =\eta+O(\eta^2).
\]
In particular $(1-t^2)/c$ is a unit of $\C(q)[[\eta]]$ with
constant term $-1$. Multiplying $\mathcal N_{ab}$ by this unit
gives logarithmic residue $1-t^2$.
\item If the exact extremal monomial $Y_b(u_0z)^{-1}$ in $T_a$
has a scalar unit coefficient with no logarithmic derivatives,
the pole at $u_0$ is simple. In this case the coefficient of
$(1-u/u_0)^{-1}$ is $-c$.
\end{enumerate}
\end{proposition}

\begin{proof}
In the coordinate $w=q^Hu-1$ we have $du/u=dw/(1+w)$.
We apply Lemma~\ref{l:packing} at $w=0$ to the coefficient of
$w^{-1}$ in $\mathcal N_{ab}(z,uz)/(1+w)$. Expanding first in
$\eta$ and then taking this coefficient gives the expansion of
the sum of the generic logarithmic residues over the common
specialized value. By Lemma~\ref{bin:terminal-dual},
only $c$ can contribute to the sum. At independent arguments
the product is regular in $\eta$ and its reduction has no pole.
Thus $c$ is integral with zero constant term.

At first order, variations of the inputs enter the normally
ordered product, which is regular in the relative argument.
The singular term comes from a single oscillator contraction
of the classical inputs, with the contraction of their highest
monomials subtracted. This contraction acts as a biderivation on the
classical normally ordered exponentials. We compute it at
independent arguments before expanding at the common spectral
value. Since $c$ is scalar, only the exponential monomial $1$ can contribute. The second input must be its highest term, so
the first must be the lowest Miura monomial
$Y_b(q^{-H}z)^{-1}$, whose coefficient is one.

Lemma~\ref{bin:lem:terminal-root} at $V=1$ applies directly to the classical
lowest monomial. Against a highest weight factor of color $b$, its scalar Wick
variation is the sum, with these classical root multiplicities, of
the first variations of $J_b(x)$ from \eqref{qsc:J}, at
$x=q^ru$. These are
\[
 [\eta]J_b(x)=-\frac{q_bx}{1-q_bx}
                  +\frac{q_b^{-1}x}{1-q_b^{-1}x}.
\]
Only $r=H-d_b$ gives a pole at $q^{-H}$, with multiplicity one by
\eqref{bin:last-root}. The logarithmic residue of the first
fraction with its minus sign is $+1$. The normally ordered exponential at the
spectral value is the identity. This proves the stated expansion.

Under the additional hypothesis on the exact extremal
monomial, the exponential monomial $1$ comes from the single extremal
pair with no logarithmic-derivative factors. Its relative factor is
$\prod_{r,s}J_b(uq^rt^{-s})^{k_{b,r,s}}$. At $u=u_0$ the terminal
factor has argument $q_b^{-1}t$ and logarithmic residue
\[
 -\frac{(1-t^2)(1-q_b^{-2})}{1-q_b^{-2}t^2}.
\]
Every other factor is a unit specializing to one by
\eqref{bin:last-root}. Thus the extremal pair has a simple
pole. By Lemma~\ref{bin:terminal-dual}, a higher polar coefficient
of the complete product would have to be scalar and hence would
require a contribution from the same pair. This proves
simplicity under the additional hypothesis.
\end{proof}

The sign relating the logarithmic residue to the simple-pole coefficient
comes from the change of differential.
In the coordinate $w=1-u/u_0$ we have $du/u=-dw/(1-w)$.
At a simple pole the logarithmic residue is therefore the
negative of the coefficient of $w^{-1}$. For the mixed term in
the rank-one product, we have
\[
 P=q^2/t^2,\qquad
 S(u)=\frac{(1-q^2u)(1-t^{-2}u)}{(1-u)(1-Pu)},\qquad
 \kappa=\frac{(1-q^2)(1-t^{-2})}{1-P}.
\]
At $u=P^{-1}$ the residue of $S(u)\,du/u$ is $\kappa$.
The corresponding pole coefficient and its normalization are
\[
       \left.(1-Pu)S(u)\right|_{u=P^{-1}}=-\kappa,\qquad
       \frac{-\kappa}{1-t^2}=\frac{q^2-1}{q^2-t^2}.
\]
The quotient specializes to one at $t=1$ but depends on $t$.
Thus the pole coefficient and the scalar $\delta=1-v^{-2}=1-t^2$
in \eqref{ex:boson} can agree to first order and differ at higher
orders. The scalar $c_{a,r}$ in Theorem~\ref{ex:standard}(1) is
obtained by restoring the highest coefficients in both orders
and taking the prescribed oriented difference. Under the other
hypotheses of that theorem, a simple zero of $c_{a,r}$ suffices
for rescaling by units. Keeping the original fields requires
the exact identity $c_{a,r}=\delta$.

\section{Pole bounds and normalization on the \texorpdfstring{$q=1$}{q=1} branch}
\label{app:ordinary-proofs}

In this appendix we compare exchange relations in \(\mathcal K_v\)
on the $q=1$ branch with products of currents at independently prescribed
arguments. A discrete exchange gives exponent arrays and their
algebraic coefficients. To recover a current identity we also need
the exact spectral arguments, the normalization and, at higher
poles, derivatives with respect to those arguments.

We first use the two classical screening kernels to determine
which terms can contribute to a polar coefficient. For two currents
of the same color this gives the first pole and the arguments of
the neighboring currents. We then compare polar coefficients with
prescribed fields, first along paths in simply laced diagrams and
then for minuscule and adjoint fields. The fifth-order pole in
type $E_8$ illustrates how the derivatives enter the comparison.

We write the spectral ratio at a prospective pole as \(B/A=q^at^{-g}\).
The variables \(X,V\) in \eqref{qsc:spectralC} record the degrees
\(a,g\), respectively. On the $q=1$ branch, relative to $A$,
the spectral index of $B$ is \(g\) and its weight label is \(-g\).
We call the difference of two such indices their spectral-index separation.

\subsection{Dominance at \texorpdfstring{$t=1$ and $q=1$}{t=1 and q=1}}

In this subsection we apply the two classical screening kernels to
the normally ordered monomials of greatest height in a
polar coefficient. Dominance after each of the specializations
$t=1$ and $q=1$ restricts the root factors of those monomials
and hence the possible pole ratios. The resulting bounds also
determine which divisors must be removed
before evaluating a proposed output.

For a normally ordered exponential $M$, the subscript in $M_q$
or $M_t$ records the parameter that remains. In $M_q$ we set
$t=1$ and collect equal $q$-shifts. In $M_t$ we set $q=1$ and
collect equal $t$-shifts. In either projection, dominance means
that every weight exponent is nonnegative.
Euler derivatives of the weight and root factors of $M$ give the logarithmic
derivatives in its coefficient. As in Section~\ref{qsc:fusions},
a monomial with exponent array \(m\) has finite weight
\(\sum_l m_l(1,1)\omega_l\). In this appendix the \emph{height}
of a weight is its pairing with \(\rho^\vee\), so lowering by
\(\alpha_i\) decreases the height by one.

\begin{lemma}\label{ord:two-axes}
We consider a nonzero finite rational normally ordered expression
$U$ intertwining all $Q_i^+$ and all $Q_i^-$. Its coefficients
have bounded pole order at the generic points of $t=1$ and $q=1$.
After terms with equal exponentials at the exact arguments are
combined, every exponential \(M\) of maximal height has
dominant projections \(M_q\) and \(M_t\).
\end{lemma}
\begin{proof}
At either parameter divisor we denote its uniformizer by $h$ and
the greatest height in $U$ by $H$. After multiplication by
a scalar power of $h$, the field is integral. By
Lemma~\ref{mq:faithjets}, its reduction is a differential
polynomial in the classical fundamental characters at independent
arguments. We first check that the highest terms of distinct
differential monomials cannot cancel. The highest substitution
replaces a character by $Y_i(Z)$ and its Euler derivatives by
$D_Z^rY_i(Z)$, where $D_Z=Z\partial_Z$.
For $r>0$, the latter is $Y_i(Z)D_Z^r\log Y_i(Z)$ plus
$Y_i(Z)$ times a polynomial in lower logarithmic derivatives.
After inversion of the weight variables this change of variables
is triangular and invertible. The component of greatest height of a
nonzero polynomial therefore has nonzero highest substitution.
In particular, no monomial of the reduction has height above $H$.

Before lifting a differential monomial we express its fundamental
characters in terms of the reductions of the original fields
$U_j=T_j$ of Theorem~\ref{loc:fundamental-existence}(2), their
shifts and their Euler derivatives. At $t=1$ the reductions are
already the prescribed characters. At $q=1$ we use the triangular
substitution following Proposition~\ref{mq:raw}. We expand the derivatives by
the product rule and apply the lifting construction of
Theorem~\ref{t:lift} for the chosen branch alone to the
resulting products of the original fields. Thus only root
derivatives occur in the inputs, even
though the lifts may contain weight derivatives.

The triangular corrections have strictly lower height. At the
greatest height of each lift, the normalized product therefore
contains only the product of the highest weight factors and their
prescribed derivatives. Its matrix coefficients are Laurent
polynomials, so extraction there reduces to evaluation.
At height $H$ each coefficient in the expansion of a lift
is thus a sum of dominant specialized exponentials multiplied by
polynomials in logarithmic derivatives. Higher powers of $h$
can change the polynomials while leaving the exponentials fixed.
Subtracting the lifts of the reduction leaves a multiple of $h$. The quotient
by $h$ is again an integral screened field of height at most $H$,
so we may repeat the argument. At every order the coefficient
of each nondominant specialized exponential of height $H$ vanishes.

It remains to separate terms whose exponentials coincide under
specialization. Before expanding \(U\), we group its terms according
to their common specialized exponential. Each exponential
in a given group expands as
the common specialized exponential times a series of logarithmic
derivatives. For a nondominant group of height \(H\), the preceding
induction makes that series zero. Parameter expansion is injective on
rational finite-energy matrix entries. The distinct exponentials at
the prescribed arguments are also independent over the polynomials
in logarithmic derivatives in the universal normal-symbol space.
Indeed, the oscillator sequences \(n^r\lambda^n\) separate the
finitely many shifts and derivative orders, as in
Proposition~\ref{qsc:poles}. Thus every coefficient in the
nondominant group vanishes. Applying the same argument to the
original field at the other parameter divisor proves both claims.
\end{proof}

In either projection, the \emph{interval} of an inverse root of
color $l$ centered at $r$ joins the two indices at which it
contributes a negative weight exponent. Its endpoints are
$r\pm d_l$ at $t=1$ and $r\pm1$ at $q=1$.

\Needspace{5\baselineskip}
\begin{lemma}\label{ord:endpoints}
In one of the two projections the highest spectral indices of
the two fundamental fields are $0,b$, with $b\ge0$.
If a term of their product projects to a dominant monomial,
every inverse-root interval in the projection lies in $[0,b]$.
If any inverse root occurs, the extremal intervals begin at $0$
and end at $b$, respectively, in the colors of the two inputs.
For $b>0$ the earlier fundamental field contributes its highest term.
\end{lemma}
\begin{proof}
By Proposition~\ref{qsc:primitives} the projected inverse-root
counts are nonnegative. The positive contributions of each
inverse root lie strictly between its endpoints. Indeed, at $t=1$
each neighboring weight is displaced by less than $d_l$ from
the center, and at $q=1$ the neighboring weights occur at the center.
Thus no positive contribution from a root can reach the least
left or greatest right endpoint of a nonempty array. Only the two
inputs can cancel the negative entries there. In particular
a nonempty array at $b=0$ is impossible. In either specialization a lower
term of the earlier input has an interval strictly to its left
by Proposition~\ref{qsc:primitives}. Its counts cannot cancel with
those of the second input. The two projected root arrays of a
nonhighest term, obtained at $t=1$ and $q=1$, are nonempty because
they are nonnegative and their total root counts agree.
\end{proof}

\begin{proposition}\label{ord:sheet-bounds}
For $g>0$, a pole of $\mathcal N[T_i(A),T_j(B)]$ at
$B/A=q^at^{-g}$ requires $a\ge 2d_i$. If $j=i$ and $a=2d_i$,
then $g=2$. If both inputs have the short color in $G_2$,
then $a\ne4$.

For $g=0$, the two spectral indices on the $q=1$ branch
coincide and the normalized pair is regular for every $a$.
\end{proposition}
\begin{proof}
The radial-difference argument of Lemma~\ref{qsc:principal}
shows that a nonzero polar coefficient satisfies both families
of screening equations. After clearing scalar poles at both divisors
we may apply Lemma~\ref{ord:two-axes}. Each exponential $M$ of maximal
height in the coefficient has dominant specializations $M_q$ and $M_t$.
Taylor expansion changes its derivative polynomial but preserves
the exponential at the selected arguments, so every contribution
to that exponential must pass both endpoint tests.

If $g=0$, the test at $q=1$ leaves only the two highest weight
factors, whose normalized contraction is one. The test at $t=1$
gives the same conclusion when $a=0$. For $a<0<g$, the order
of the inputs by spectral index reverses between the two
specializations. The tests again force both inputs to be highest.

For $a,g>0$, the root interval beginning at $q$-degree zero
has color $i$, center $d_i$ and right endpoint $2d_i$, whence
$a\ge2d_i$. At equality every color-$i$ interval would have
these endpoints. The left input supplies only one weight factor,
so there is exactly one such interval. The total number of
color-$i$ roots is the same in both specializations. If $j=i$, the first
and last roots projected to the $q=1$ branch must therefore coincide. Their centers
are $1$ and $g-1$, so $g=2$.

For $G_2$ and $a=4$ there is no room for a long-root interval,
whose width is six. Short roots starting at $0$ and ending at $4$
are both required. Their other ends meet at $2$, where the short
entry is negative and no input or long root supplies a short-root weight factor.
\end{proof}

The largest $q$-exponent among the neighboring argument shifts is
$d_i+(-c_{ji})-1<2d_i$. The proposition therefore excludes poles at all
positive separations on the $q=1$ branch with these $q$-exponents.
This includes both orientations of the multiple edge of $F_4$.
The proof allows the root derivatives in the fundamental fields
of Proposition~\ref{qsc:primitives}. It applies to the complete
polar coefficients since Taylor expansion at a prescribed argument
preserves the exponential.

\subsection{The first pole of two fundamental currents of the same color}

In this subsection we compute the first pole of a same-color fundamental pair.
At spectral-index separation two on the \(q=1\) branch, the
endpoint test permits only one lowering of the finite weight.
The screening equation for that color determines the argument
and coefficient of the resulting term in the normalization of
Appendix~\ref{sec:fundamental}. Contracting that term with the earlier
input gives both the residue scalar and the individual spectral
arguments of the neighboring currents.

We use the notation of Theorem~\ref{ex:KR}. \(p_i\) is the elementary
spectral step, \(c_i\) is the residue scalar, and \(L_{i,1}\) is the
neighboring product. The factor \(\Gamma_i\) records the change in
normalization when other fields are inserted.

\begin{lemma}\label{ord:first-string}
In the normalization of \cite[\S3.1]{FR}, the sum of the terms of
$T_i(B)$ of finite weights $\omega_i-m\alpha_i$, $m\ge0$, is
\[
 Y_i(B)+\nn{Y_i(B)A_i(B/p_i)^{-1}} .
\]
Both terms have coefficient one and neither contains derivatives.
\end{lemma}
\begin{proof}
Up to the fixed weight of the screening charge, the color-$i$
screening preserves finite weights modulo $\mathbb Z\alpha_i$.
Indeed, shifting the charged vertex by one screening step multiplies
its monomial by a root of color $i$. We can thus treat the class of
$\omega_i$ separately in the intertwining equation. The two
displayed monomials satisfy this equation by the rank-one
cancellation in Section~\ref{sec:screenings}. Subtracting them
from the component under consideration leaves a color-$i$ screened
field with weights $\omega_i-m\alpha_i$, $m\geq1$.

At $t=1$ the one-color kernel is the polynomial algebra
of Lemma~\ref{app:chain-kernel}. The other colors and their
jets have color-$i$ coroot weight zero. The two terms of each
generator have coroot weights $1$ and $-1$, and the highest
substitution is injective over the other colors. Thus every
nonzero invariant has nonnegative maximal color-$i$ coroot
weight. If the difference were nonzero, we could multiply it by a power of $t-1$
to obtain a nonzero constant term at $t=1$. This constant term would
belong to the classical screening kernel for color $i$. Every term has coroot weight
$1-2m<0$, which is impossible.
\end{proof}

\begin{proposition}\label{ord:primitive-test}
With $p_i=q_i/t$, $\rho_i=q_i^2$ and $u=1-B/(p_i^2 A)$,
the normalized pair $\mathcal N[T_i(A),T_i(B)]$ has a simple
pole at $u=0$. For any allowed list $S$ of insertions at
independent arguments as in Section~\ref{ex:sec:folded-fusion},
its polar coefficient in the normalization determined by the
highest input monomials is
\[
 [u^{-1}]\mathcal N[T_i(A),T_i(B),S]
 = c_i\Gamma_i(p_i A;S)\,\mathcal N[L_{i,1}(A),S],
 \qquad c_i=\frac{(\rho_i-1)(t^2-1)}{\rho_i-t^2}.
\]
For the empty list $\Gamma_i=1$, so the coefficient is $c_iL_{i,1}(A)$.
\end{proposition}
\begin{proof}
At indices $0,2$ on the $q=1$ branch, a nonempty dominant root array has exactly
one root, of color $i$ at index one. Indeed the two ends force its
color and multiplicity. The earlier input must be highest. At that
finite weight Lemma~\ref{ord:first-string} gives the entire
contribution with its exact argument. The local ratio is $x=B/(p_i^2A)$. Its
scalar contraction is
\[
 J_i(p_i x)=
 \frac{(1-\rho_ix)(1-t^{-2}x)}
      {(1-\rho_it^{-2}x)(1-x)}.
\]
Its coefficient of $(1-x)^{-1}$ is
$(\rho_i-1)(t^2-1)/(\rho_i-t^2)$. At $x=1$ the two color-$i$ weight factors
cancel, leaving the individual $Y_j(q^\mu p_i A)$ for $j\sim i$,
$\mu\in M_{ji}$. Their product is the highest monomial of
$L_{i,1}(A)$. All its inputs have the same spectral index on the $q=1$ branch, so
every lower monomial has a negative entry at its least root
endpoint.

Any nonzero higher polar coefficient would have a dominant
monomial of maximal height. The only candidate just found has a
simple pole, which excludes every higher order. By
Lemma~\ref{qsc:principal} and regular restriction, both the
residue and $c_iL_{i,1}(A)$ intertwine all $Q_l^-$.
Their difference has no term dominant at $q=1$. The argument
of Lemma~\ref{ord:two-axes} at this divisor alone therefore
gives equality.

The quotient of the input and resulting products of highest monomials is
$A_i(p_iA)$. Its contraction with the highest monomials at independent spectral arguments
gives $J_i$ in color $i$ and one in the other colors. Restoring
the output normalization gives the stated insertion factor.
\end{proof}

\subsection{Taylor expansion in the shifts of neighboring currents}

In this subsection we express the shifted neighboring arguments as
an expansion about their common argument on the special
fiber at $q=1$. Each Euler derivative acts in its own spectral variable
before restriction, so the expansion retains derivatives in relative
displacements.

The shift of each neighboring factor in Theorem~\ref{ex:KR} is fixed
before specialization. We first express its effect on the highest
monomial and then give the regularity condition for using the same
formula on the whole field. We write \(D_A=A\partial_A\),
\(B=t^{-1}z\), \(\tau=t^{-2}\), and \(q=e^{\hbar/2}\).

\begin{lemma}\label{ord:split-jets}
In the neighboring product $L_{i,k}(z)$ of Theorem~\ref{ex:KR}
we index the factors by $e=(j,\mu,r)$, where $j\sim i$,
$\mu\in M_{ji}$ and $0\le r<k$. The argument of factor $e$ is
\[
 q^\mu p_i\tau^r z=q^{m_e}B_e,\qquad
 m_e=d_i+\mu,\qquad B_e=\tau^rB.
\]
If a field $F(q;(A_e)_e)$ is jointly regular in $\hbar$
and in the independent logarithmic displacements of $A_e$ from
$B_e$, then for $q=e^{\hbar/2}$ and every $n\ge0$ we have
\begin{equation}\label{ord:jet-translation}
 [\hbar^n]F(q;(q^{m_e}B_e)_e)
   =\sum_{a=0}^n\frac{1}{2^a a!}
        \left.\left(\sum_e m_eD_{A_e}\right)^a
        \bigl([\hbar^{n-a}]F(q;(A_e)_e)\bigr)\right|_{A_e=B_e}.
\end{equation}
Each $D_{A_e}=A_e\partial_{A_e}$ acts before the restriction.
The formula always applies to the highest normally ordered exponential.
For a meromorphic field we apply it to the jointly regular
numerator obtained by clearing denominators. Division after
restriction is possible if the restricted denominator is nonzero
as a series. A divisor vanishing identically under restriction
must first be canceled or treated by Laurent extraction.
\end{lemma}
\begin{proof}
In the complete local ring, the shift of the $e$-th argument
acts by $\exp(\hbar m_eD_{A_e}/2)$. The derivations commute
because the arguments are independent. Multiplying these
exponentials modulo $\hbar^{n+1}$ gives the formula. For the
highest term the scalar is one, so the substitution acts directly
on the normally ordered exponentials.

For a meromorphic field, clearing the denominators of
Proposition~\ref{p:wick} reduces the calculation to the regular
case. A restricted denominator of positive finite order in
$\hbar$ is invertible in the Laurent series field. If the
restriction vanishes identically, the cancellation or coefficient
extraction of Lemma~\ref{ex:KRinterior} precedes restriction.
\end{proof}

For example, on a double bond the two short factors adjacent
to a long color have $m_1=1,m_2=3$. Relative to the common center
$q^2B$ their arguments have multipliers $q^{-1},q$. With this
center fixed, symmetry of the two highest factors $Y_j$ makes
the first derivative in the relative displacement vanish on the
diagonal. Writing $D_a=A_a\partial_{A_a}$ before restriction
and $D=A\partial_A$ afterwards, we obtain the following
contribution to the coefficient of $\hbar^2$ from the relative
displacement alone:
\[
 \tfrac18(D_2-D_1)^2\nn{Y_j(A_1)Y_j(A_2)}\big|_{A_1=A_2=A}
 =\tfrac14\nn{Y_j(A)D^2Y_j(A)-(DY_j(A))^2}.
\]
In the original \(B\) coordinate the motion of the center already
contributes at first order. If fields at independent spectral arguments are inserted into a
residue, the same derivatives also act on their contractions. Thus
the exponent at a repeated index on the $q=1$ branch records its multiplicity,
while the expansion records how the corresponding arguments separate.

\subsection{Comparing a Laurent coefficient with a prescribed field}

In this subsection we compare a Laurent coefficient of an operator
product with a prescribed expression in other fields. The expansion in the monomial basis of the weight
torus gives the coefficient of each discrete exponent array. The current
calculation assigns to each normally ordered monomial at its
exact arguments a polynomial in logarithmic derivatives. Comparing
these polynomials in the same highest-monomial normalization gives a
finite test for equality of the fields.

Using spectral indices, we write $a=(i,0)$ and $b=(j,d)$, $d>0$, with
exponent vectors $e_a,e_b$. The form $\Omega$ in \eqref{atlas:eq:Omega}
already accounts for the discrete label $-k$ of a weight at spectral
index $k$. Thus $[x]\star[y]=q^{\Omega(x,y)/2}[x+y]$.
For the corresponding fundamental elements $F_a,F_b$ of
$\mathcal K_v$, we use the \emph{normalized commutator}
with the earlier spectral index first,
\[
 q^{-\Omega(e_a,e_b)/2}F_a\star F_b
       -q^{\Omega(e_a,e_b)/2}F_b\star F_a .
\]
The normalizing factors cancel the highest monomial. If $c_b(m)$ denotes the coefficient of $[m]$ in $F_b$,
then for each dominant exponent array $P$ the coefficient of
$[P]$ in the normalized commutator is
\begin{equation}\label{ord:weyl-test}
 c_b(P-e_a)
 \bigl(q^{\Omega(e_a,P-e_a-e_b)/2}
                -q^{-\Omega(e_a,P-e_a-e_b)/2}\bigr).
\end{equation}
Here $c_b(m)=0$ for an absent monomial. Indeed, the earlier
fundamental element must contribute its highest weight factor.
The endpoint argument of Lemma~\ref{ord:endpoints} applies to
the inverse-root support of the fundamental elements
of \(\mathcal K_v\) on the $q=1$ branch by their extremal monomial property
\cite[Propositions~5.20 and~5.23]{JLO}. Thus the exponent
array of the later term must be $P-e_a$. Multiplication in the
two orders gives the two scalar factors in \eqref{ord:weyl-test}.

For the same ordered labels, we hold $A$ fixed and choose the
exact pole $B_0=q^\alpha t^{-d}A$. We put $B=B_0(1-u)$.
The projection at $q=1$ records $d$ but no longer distinguishes
different values of $\alpha$. To compute the coefficient at $B_0$
we write a term of the later fundamental current as
\[
 c_M\nn{M(B)P_M((D^n\log A_l(\lambda B))_{l,\lambda,n})},
 \qquad M(B)=Y_j(B)\prod_{l,\lambda} A_l(\lambda B)^{-n_{l,\lambda}} .
\]
The coefficient $c_M$ is scalar and $P_M$ is a polynomial in the
indicated logarithmic derivatives. The counts retain both spectral
parameters. With $D_B=B\partial_B$ and
$J_{i,\lambda}=J_i(\lambda B/A)$, the contribution to a monomial dominant
on the $q=1$ branch is the sum, over the corresponding terms of the
right field, of
\begin{equation}\label{ord:physical-test}
 c_M\prod_{\lambda}J_{i,\lambda}^{n_{i,\lambda}}\,
 \nn{Y_i(A)M(B)
 P_M\big((D^n\log A_l(\lambda B)
              -\delta_{il}D_B^n\log J_{i,\lambda})_{l,\lambda,n}\big)} .
\end{equation}
Each inverse root of color $i$ supplies one contraction with the
left highest weight. The logarithm in $P_M$ is that of the root
itself, which accounts for the minus sign in
\eqref{ord:physical-test}. We Taylor expand both the scalar and
the normally ordered factors at $B=B_0$.

Only finitely many derivatives enter a prescribed Laurent
coefficient. We first expand the polynomial substitution in
\eqref{ord:physical-test}, since a differentiated contraction
can change the scalar pole order. For each resulting scalar
factor \(f(u)=u^\nu a(u)/b(u)\), with \(\nu\in\mathbb Z\),
\(a,b\) polynomials and \(b(0)\ne0\), we write
\(a_j=[u^j]a(u)\) and \(b_j=[u^j]b(u)\). The Taylor coefficients
\(g_j\) of \(u^{-\nu}f\) satisfy
\[
 g_0=a_0/b_0,\qquad
 g_j=b_0^{-1}\left(a_j-\sum_{\ell=1}^j b_\ell g_{j-\ell}\right)\quad(j>0).
\]
A term with \(\nu>-r\) contributes zero to \([u^{-r}]\). Otherwise
only degrees through \(-r-\nu\) are needed in the scalar division and in
\(\exp(\log(1-u)D_B)\) applied to the normally ordered factor.
We then multiply the truncated series and combine
terms with the same exponential, derivatives and arguments.
The bound is independent of the two Fock vectors used to test
the coefficient.

\Needspace{10\baselineskip}
\begin{proposition}\label{ord:prescribed-test}
We compare a prescribed Laurent coefficient $U$ of the input
product with a finite linear combination $W$ of regular restrictions
and Laurent coefficients of products of screened fields with root
derivatives. The pole and transverse coordinate are fixed, and we
express both sides in the normalization of the highest input
monomials. We assume that $U,W$ are finite rational normal symbols
intertwining all $Q_i^-$, with bounded pole order at the generic
point of $q=1$.

For an exponential $M$ at the exact arguments we write
$p_M(U),p_M(W)$ for its full coefficient polynomials in
logarithmic derivatives, using zero for an absent term. Then
\[
 U=W\quad\Longleftrightarrow\quad
 p_M(U)=p_M(W)\quad\text{for every $M$ with dominant projection $M_t$.}
\]
Distinct exponentials with the same $M_t$ are compared separately.
\end{proposition}
\begin{proof}
For the ordered fundamental pair above, Lemma~\ref{ord:endpoints}
forces the earlier field to contribute its highest term on each
monomial dominant at $q=1$. Thus \eqref{ord:physical-test}
computes the required polynomials of $U$ in this case. For a
general product and for the proposed
expression, the individual field arguments enter the pair
factors of Proposition~\ref{p:wick}. Each Euler derivative acts
on the entire expression, including the normalizing contraction,
before specialization.

For weight derivatives the calculation uses the full contraction
operators of \eqref{frm:eq:mixed-transport}. For a logarithmic
root derivative we differentiate the logarithm of the auxiliary
ratio $A_l(Ze^y)/A_l(Z)$ at $y=0$. The triangular Bell-polynomial
conversion expresses the result in logarithmic derivatives.
When we extract a Laurent coefficient, the same finite Taylor rule applies
to the fields and their cross contractions with any fixed product
of highest monomials. The other arguments remain independent
until the prescribed restriction, even if their spectral indices on the $q=1$ branch
coincide.

If the fields differed, a maximal-height term of their difference
would be dominant at $q=1$ by the argument of
Lemma~\ref{ord:two-axes} at that divisor. Its logarithmic derivative polynomial
at the exact arguments would detect the difference. Conversely,
equality of the fields forces agreement of these polynomials
by uniqueness of normal symbols.
\end{proof}

For an insertion at an independent spectral argument we first restore the cross contraction
of the highest monomials of the resulting expression and then convert to the
normalization of the input product.
If $C(u)$ is the inserted product before conversion and
$h(u)=\sum_{b\ge0}h_bu^b$ is the conversion factor, then
\[
 [u^{-r}]\bigl(h(u)C(u)\bigr)=
 \sum_{b\ge0}h_b[u^{-r-b}]C(u).
\]
Only finitely many terms contribute. The coefficients on the
right include the expansion of the insertion in its moving
arguments. Restricting the arguments before
this expansion would omit the derivatives of the normally ordered
factors.

\subsection{Representatives of canonical basis elements in a fixed chart}

In this subsection we characterize the current representing a
canonical basis element in a fixed realization. Under the comparison
assumptions of Section~\ref{exchange:comparison-assumptions},
bar invariance and a one-sided triangular condition determine
that representative over the integral Laurent-polynomial ring,
before completion at $q=1$.

On this branch $v=q$. We normalize the ordered product $E_P$ to have highest
coefficient one. Its factors occur in increasing order of the
presentation labels $-k$, hence in decreasing order of the actual
indices $k$. Ties are resolved by the color order of
Proposition~\ref{atlas:prop:source-bases}. In the chosen current chart
$S_P$ represents the ordered product $E_P$ and $C_P^0$ represents the corresponding
canonical element $L_v(P)$. On the integral span of the $S_P$, the bar operation
reverses words, sends $v^{1/2}$ to $v^{-1/2}$ and sorts the result.

For example, on a rank-one component of the $q=1$ branch, we use
\(P=e_{i,0}+e_{i,2}\) and \(F=F_v([P])\). The order of these labels gives
\[
 E_P=F+q\,1,\qquad
 \overline{E_P}-E_P=(q^{-1}-q)\,1.
\]
The positive Laurent part in \eqref{ex:bar} is $-q\,1$, so the
canonical correction gives $F$. In the normalized commutator
whose coefficients are given by \eqref{ord:weyl-test}, the product
$F_a\star F_b$ places the smaller spectral index first, reversing the
order used in $E_P$.

\begin{proposition}\leavevmode\label{ord:fixed-section}%
We assume that the chosen current chart satisfies the three
comparison assumptions of Section~\ref{exchange:comparison-assumptions}.
Thus pair straightening agrees with that in $\mathcal K_v$,
the identities hold for the full currents at every Laurent order
with arbitrary allowed independent insertions, and the highest
monomials fix a common normalization.

For $W_P$ in the $\mathbb Z[v^{\pm1/2}]$-span of the ordered
representatives $S_Q$, the equality $W_P=C_P^0$ is equivalent to
\[
 \overline{W_P}=W_P,\qquad
 W_P-S_P\in\sum_{Q\prec P}
    v^{1/2}\mathbb Z[v^{1/2}] S_Q .
\]
Here $Q\prec P$ means that $P-Q$ is a nonzero sum of simple-root
exponent arrays with nonnegative integral multiplicities on the
$q=1$ lattice.
\end{proposition}
\begin{proof}
The full current identities allow us to sort the reversed word.
Sorting preserves its highest monomial and produces only terms
of smaller height in the correction. The finite induction of
Lemma~\ref{ex:barnormal} therefore constructs a bar-fixed element
with the required difference. In the triangular change from
$S_Q$ to $C_Q^0$, every lower coefficient involves only positive
powers of $v^{1/2}$. The finite triangular inverse has the same
property. In the bar-fixed basis $C_Q^0$ the difference of two
solutions thus has coefficients supported on strictly positive
powers. Bar invariance reverses the exponents, so every such
coefficient must vanish.
\end{proof}

To see why the one-sided condition matters, we consider the
bar-fixed term $(v+v^{-1}-2)^m C_Q^0$ with $Q\prec P$ and
$m\in\mathbb Z_{>0}$. Its expansion near $q=1$ starts in order $\hbar^{2m}$.
By choosing $m$ sufficiently large we can add this term to
$C_P^0$ while preserving the highest exponent array and any
prescribed finite Taylor jet at $q=1$. The negative Laurent
powers in the correction violate the one-sided condition,
which detects the change even when the entire fiber at $q=1$
and the chosen derivatives agree.

\subsubsection{Overlaps between independently normalized interval charts}

In this subsubsection we compare independently assigned interval
currents on finite chart overlaps. The multiplicity of each
fundamental factor on the common spectral grid determines the
regular normalized product and its contractions with fields at independent spectral arguments.

For the chart families of Section~\ref{atlas:sec:source-charts}
we assign the fused currents of Theorem~\ref{ex:KR} on a common
spectral grid. The question here is whether the assignments agree
on overlaps. Identifying each normalized discrete projection with
a prescribed interval element also requires the coefficient
comparison explained in Section~\ref{ex:sec:folded-fusion}.

\begin{proposition}\label{ord:prop:interval-overlap}
On the $q=1$ branch in any finite type we use the grid
$Z_r=q^{r\bmod 2}t^{-r}z$. To the interval of color $i$ with
spectral indices $r,r+2,\ldots,r+2(k-1)$ we assign $K_{i,k}(Z_r)$.
The corresponding labels have left endpoint $-r-2(k-1)$, so the
discrete interval element in Section~\ref{atlas:sec:source-charts}
is $T^{(i)}_{k,-r-2(k-1)}$.

A based cluster monomial has nonnegative exponents, including at
frozen vertices. To such a monomial in the interval variables of
one chart we assign the regular ordered product of their fields,
divided by all contractions of the highest monomials.
If two such monomials in interval charts are equal in $\mathcal K_v$,
their normalized fields agree on the overlap. The equality persists
with allowed insertions at independent arguments in the common
highest-monomial normalization.

This applies to the initial interval seeds of
\eqref{atlas:eq:ordinary-interval}, their finite sets of
coefficient vertices and all translations for which the
variables are the stated interval elements.
\end{proposition}

\begin{proof}
The grid gives $Z_{r+2a}=\tau^aZ_r$, so the given interval
assignment is the regular fused current of Section~\ref{sec:exchange}.
For any two grid arguments of different indices the $q$-exponent
of their ratio in increasing order of spectral indices is one of $-1,0,1$.
Proposition~\ref{ord:sheet-bounds} excludes a pole at these
arguments and also at equal indices. The normalized product
of any concatenated list of fundamental fields is therefore
jointly regular. Indeed, Lemma~\ref{ex:context-regular} cancels
the pair divisors before restriction. Bilinearity of contractions
and the common highest-monomial normalization give the same germ
for every factorization of this list into intervals. We order the
list by index and then by color, keeping repeated occurrences
independent until evaluation. Rational reciprocity of the
normalized contractions allows this reordering in every chart.

In the algebra \(\mathcal K_v\), every interval variable has a highest
monomial indexed by its interval, with coefficient one, and all other terms
have smaller finite weight. Thus the unique highest monomial of a normalized product of interval variables records the number of occurrences
of every color at every index. Equality of the products
implies equality of these multiplicities, denoted by \(m_i(r)\)
for color \(i\) at index \(r\). In each initial interval seed
for a cutoff \(s\), the endpoints in \eqref{atlas:eq:ordinary-interval}
move outwards alternately as the length increases. Hence the
intervals of one color are nested, and the nonempty sets
$\{r:m_i(r)\ge a\}$ recover them with multiplicities. For
the comparison of normalized products, the multiplicities alone
suffice. Both prescriptions use $m_i(r)$ copies of each
fundamental factor at its assigned $Z_r$. An insertion at an independent spectral argument
has the same contraction with these factors in either
factorization, which proves the result with insertions as well.
\end{proof}

\subsection{The first pole between two simply laced colors}
\label{ord:path-section}

In this subsection we determine the first pole between two colors
in a simply laced Dynkin tree. At the smallest possible separation
of the spectral indices, the path
joining the colors forces a unique root array, which fixes the
highest monomial of the resulting product. We prove that the
neighboring currents in this product are jointly regular and compute
the operator residue and the corresponding coefficient of the normalized commutator.

The scalar parameters are $s=q/t$ and $c=(q^2-1)(t^2-1)/(q^2-t^2)$. The unique simple path from $i$ to $j$ is $i=i_0,i_1,\ldots,i_L=j$, and $N_k$ is the set of neighbors of $i_k$ outside this path.

\begin{lemma}[The root multiplicities at the smallest spectral separation permitting dominance]
\label{ord:path-inventory}
For the ordered colors $i,j$ at distance $L$, a nonhighest
dominant term requires a spectral-index separation of at least $L+2$ on the $q=1$ branch.
At equality its array of root multiplicities consists of one root at
each successive vertex of the path, at indices $1,\ldots,L+1$.
The corresponding monomial in the right fundamental field is unique, has
coefficient one, and has no logarithmic derivatives.
\end{lemma}
\begin{proof}
The adjacency matrix is $A_\Delta$, and $n_k$ is the vector of inverse-root counts at spectral index $k$ on the $q=1$ branch for a dominant term at spectral-index separation $d$. If there are any roots, Lemma~\ref{ord:endpoints} gives
$n_0=n_d=0$, $n_1=e_i$, $n_{d-1}=e_j$. At each intervening
index nonnegativity of the weight monomial gives
\[
 n_{k+1}+n_{k-1}\le A_\Delta n_k,\qquad 0<k<d .
\]
Starting with $n_1=e_i$ and applying this inequality successively,
we obtain $\operatorname{dist}(i,v)\le k-1$ for every
$n_{v,k}>0$. Starting with $n_{d-1}=e_j$ gives
$\operatorname{dist}(v,j)\le d-k-1$. The triangle inequality
therefore gives $d\ge L+2$. At equality both bounds are sharp,
so only the path vertex $i_{k-1}$ can occur at index $k$.
Its multiplicity is bounded by the number of shortest walks to
it from $i$, namely one. Backward propagation from $n_{d-1}$
forces every one of these vertices to occur.

To establish occurrence and uniqueness in the right field,
we follow the path from $Y_j(B)$ back to $i$. At each step we
fix the lowering counts of the other colors to be one at the
vertices already traversed and zero elsewhere. With no lowering
in the new color, the induction hypothesis leaves exactly the
previous monomial. It has a single positive weight factor of
the new color, since the new vertex is adjacent to exactly one
of the vertices already traversed. Factors of the other colors
pass through this screening equation. By the argument of
Lemma~\ref{ord:first-string}, subtracting the two-term rank-one
character leaves only terms of strictly negative coroot weight
in the new color, so the remainder vanishes. At step $r$, for $0\le r\le L$, the divisor is
$A_{i_{L-r}}(s^{-r-1}B)$. We begin with $A_j(s^{-1}B)$ and
end with $A_i(s^{-L-1}B)$. At each step the coefficient
is one and the same argument excludes additional derivatives.
\end{proof}

\begin{lemma}[Joint regularity of the currents at the neighbors off the path]
\leavevmode\label{ord:path-output}%
The product of fields $T_v(s^{k+1}A)$, with $0\le k\le L$
and $v\in N_k$, is jointly regular. Its only dominant
normally ordered monomial is its product of highest monomials.
\end{lemma}
\begin{proof}
For two distinct output factors at indices $k+1,k'+1$, the
separation is $|k-k'|$ and the distance in the tree is $|k-k'|+2$.
At positive separation Lemmas~\ref{ord:two-axes} and
\ref{ord:path-inventory} exclude a nonzero polar coefficient.
At separation zero Proposition~\ref{ord:sheet-bounds} applies.
With the other arguments generic, pairwise regularity cancels each
divisor through the point, giving joint regularity by
Lemma~\ref{ex:context-regular}.

For the whole product we write $E_r$ for the vector of
multiplicities of the highest inputs at index $r$.
Then $n_{r+1}\le E_r+A_\Delta n_r$ and
$n_{r-1}\le E_r+A_\Delta n_r$. From any root $(w,r)$ these bounds,
iterated in both directions, give two inputs $(u,p),(v,p')$ with
$p<r<p'$,
$\operatorname{dist}(u,w)\le r-p-1$ and
$\operatorname{dist}(w,v)\le p'-r-1$. The triangle inequality
would give $\operatorname{dist}(u,v)\le p'-p-2$, contrary to the
separation of the resulting factors. Hence the only dominant
monomial is the product of the highest terms.
\end{proof}

\begin{theorem}[The first pole along a path]\label{ord:path-first}
In a simply laced finite Dynkin tree, $i=i_0,\ldots,i_L=j$ denotes
the path between the inputs. The set $N_k$ consists of the
neighbors of $i_k$ outside the path. We allow $i=j$, in which
case $L=0$. We use $s=q/t$ and $c=(q^2-1)(t^2-1)/(q^2-t^2)$.
\begin{enumerate}
\item On the $q=1$ branch, $\mathcal N[T_i(A),T_j(B)]$ has
no pole at positive spectral-index separations smaller than $L+2$.
At separation $L+2$ it has a single simple pole at $B=s^{L+2}A$.
With $u=1-B/(s^{L+2}A)$ and the highest input normalization,
\[
 [u^{-1}]\mathcal N[T_i(A),T_j(B)]
 = c\,\mathcal N\bigl[T_v(s^{k+1}A):
                    0\le k\le L,\ v\in N_k\bigr].
\]
The product on the right is jointly regular at these arguments.
An empty product is the identity.
\item The highest monomial on the right gives the unique lower
dominant array for the discrete input pair. Its coefficient in
the normalized commutator \eqref{ord:weyl-test} in $\mathcal K_v$
is $q^{-1}-q$.
\end{enumerate}
\end{theorem}
\begin{proof}
Lemma~\ref{ord:path-inventory} excludes every smaller separation
of the spectral indices and identifies the unique possible dominant
lowering at separation $L+2$.
Only the last inverse root contracts with the earlier highest
weight factor. The relevant scalar is $J_i(s^{-L-1}B/A)$. At the indicated
separation of the spectral indices on the $q=1$ branch its simple pole is the one at $s^{-L-1}B/A=s$,
of coefficient $c$. Multiplying the weight monomials at this ratio
cancels both endpoint weight factors and the successive weight factors along the
path. The surviving monomial is exactly the product of the highest
weight factors displayed in the theorem.

The jointly regular product of Lemma~\ref{ord:path-output} has
the same unique dominant exponent array. Subtracting its displayed
multiple from the input polar coefficient leaves a screened
difference with zero dominant normal symbols at the specified
arguments. It vanishes by Lemma~\ref{ord:two-axes}. The same
argument excludes every higher pole.

In the algebra $\mathcal K_v$, the same path lies in the single-color rings of
\cite[Definitions~4.9--4.10]{JLO}. Their generator with one weight factor
of the distinguished color is the two-term rank-one character. Both coefficients are one in the monomial basis of the weight
torus. The factor
$q_i^{-1}$ in its ordered lower term cancels the normalization factor of the
based monomial. Weight factors of the other colors have zero pairing with
the distinguished root, so multiplication by them preserves the
relative coefficient. In a fixed coset modulo the distinguished
simple root, the rank-one ordered basis is triangular by its
nonnegative distinguished-color highest degree. The same successive
two-term calculation therefore gives coefficient one for the path monomial in the algebra \(\mathcal K_v\). Its root array contains one $i$ root at index
one and no other $i$ root. For the lower exponent array $P$,
\eqref{atlas:eq:Omega} therefore gives
\[
 \Omega(e_{i,0},P-e_{i,0}-e_{j,L+2})
       =-\Omega(e_{i,0},\mathbf a_{i,1})=-2.
\]
Substitution in \eqref{ord:weyl-test} gives $q^{-1}-q$.
The scalar $c$ in the operator identity comes from the
local expansion of $J_i$ in the prescribed pole coordinate.
\end{proof}

There are $7^2=49$ such ordered first poles in $E_7$ and
$8^2=64$ in $E_8$. The $E_8$ numbering used on the $q=1$ branch has chain
$1-2-3-4-5-6-7$, with node $8$ attached to $3$. For example, the path
from $2$ to $4$ is $2,3,4$. At $B=s^4A$ its three resulting factors
are $T_1(sA)$, $T_8(s^2A)$ and $T_5(s^3A)$. Their regular product
is fixed before evaluating the input pair.

\subsection{A minuscule or adjoint second field in exceptional type}
\label{ord:exceptional-thin}

In this subsection we enumerate the poles when the later input is
minuscule in \(E_7\) or adjoint in \(E_8\). A dominant term requires
the later monomial to have exactly one inverse weight factor, so the
fundamental expansions give a finite list. Its singleton groups
determine the simple residues. The unique group of four terms yields
a double pole and a correction involving derivatives.

We use the transverse coordinate and the node numbering of
Section~\ref{ex:higher-ordinary}. The branching node is $3$ in
both diagrams. The later field is $T_6$ in $E_7$ and $T_7$ in
$E_8$. We write all arguments on the lattice \(s^{\mathbb Z}A\).
In simply laced type the function \(J_i\)
is independent of the color, so we write \(J\). In the later
field $T_j(z)$ we group the monomials with a single inverse
factor $Y_i(s^{-d}z)^{-1}$ by $(i,d)$. At $z=B=s^d A$ this
factor becomes $Y_i(A)^{-1}$ and cancels the earlier highest
weight factor. Each term retains its own polynomial in logarithmic
derivatives.

\begin{lemma}[Enumeration of monomials with one inverse weight factor]
\label{ord:exceptional-enumeration}
Retaining monomials with exactly one negative weight exponent, equal
to $-1$, in the two fundamental expansions gives 27 singleton groups in type $E_7$ and
56 singleton groups and one group of four monomials in type
$E_8$. The singleton groups have scalar coefficients, with no logarithmic derivatives.
\end{lemma}
\begin{proof}
By Lemma~\ref{ord:endpoints}, only the highest weight factor
of the left field contributes to a term dominant on the $q=1$ branch.
Apart from the all-highest product, it must cancel the unique
inverse weight factor in the right monomial.

The enumeration starts at $Y_j(z)$ in either root system.
For a monomial $m$ we record the exponents $m_{a,r}$ of
$Y_a(s^rz)$ and the inverse-root counts $n_{a,r}$ at the same
relative indices. For each color $h$ with $\sum_r m_{h,r}>0$ we obtain
\[
     m'=m\prod_r A_h(s^{r-1}z)^{-m_{h,r}},
     \qquad n'_{h,r-1}=n_{h,r-1}+m_{h,r}.
\]
The other root counts are unchanged, and each exponent array occurs once in the list.
For the minuscule case this is the weight-string rule for the
56 terms, all with coefficient one \cite[Appendix~A]{Assakaf}.
The distinguished color in an applicable move has a single weight factor
with positive exponent. In the adjoint case it is \eqref{eq:rootrec}, producing
240 nonzero weights. The list is completed by the eight zero-weight monomials of
\eqref{eq:Zi} with their coefficients from \eqref{eq:adj},
using $1,3,4,5,6,7,8,2$ for the Bourbaki labels of the
vertices $1,2,\ldots,8$ in the chain numbering, respectively. For a zero-weight term
the quotient $Y_7(z)/m$ determines the counts recursively.
At its greatest remaining index $r$ we divide by each
$A_h(s^{r-1}z)$ raised to the current exponent of $Y_h(s^rz)$.
This removes the entire row at $r$ and leaves only smaller indices.

We retain the monomials whose sole inverse weight factor is
$Y_i(s^{-d}z)^{-1}$. Grouping them by $(i,d)$ and translating
their indices by $d$ gives the following counts.
\[
\begin{array}{c|c|c|c}
 &\text{input monomials}&\text{groups of size one}&
                      \text{groups of size four}\\ \hline
 E_7&56&27&0\\
 E_8&248&56&1
\end{array}
\]
In each retained inverse-root array the least translated index
of color $i$ is one, with multiplicity one.
All groups of size one have scalar coefficients without derivatives.
The group of four monomials is the only one containing a logarithmic derivative in the input coefficient.
\end{proof}

A selected normally ordered monomial, expressed relative to its own argument $z$, has the form
\[
 m=Y_i(s^{-d}z)^{-1}\prod_{a,r}Y_a(s^rz)^{u_{a,r}},
 \qquad u_{a,r}\in\mathbb Z_{\ge0}.
\]
The list $L_m$ of resulting factors contains $u_{a,r}$ occurrences
of $(a,r+d)$ for every $a,r$. Thus the inverse weight factor is removed
and every remaining argument is translated by $d$, with multiplicities
retained. This definition fixes the resulting product of highest monomials before
the two fields are multiplied.

\begin{lemma}[Dominant exponent arrays of the resulting products]
\label{ord:exceptional-output-test}
For every group of size one, the list $L_m$ admits only the zero
inverse-root array producing a dominant monomial, and the resulting
product is jointly regular.

The group of four occurs for $(i,d)=(3,16)$ in the adjoint of
$E_8$. Its lists, in the notation (color, translated index), are
\[
 ((2,1),(1,4)),\qquad ((4,1),(7,6)),\qquad
 ((8,1),(8,3)),\qquad ((3,2)).
\]
Each two-factor list admits two nonnegative inverse-root arrays
producing dominant monomials. The one-factor list admits only
the zero array.
\end{lemma}
\begin{proof}
For a list $L_m$ supported on $[l,b]$, we write $E_r$ for
its multiplicity vector at index $r$. We enumerate the root
arrays from right to left. The initial state
$(n_{b+1},n_b)=(0,0)$ has multiplicity one. At index $r$ a
state $(v,w)=(n_{r+1},n_r)$ contributes its multiplicity to
each state $(w,u)$ with $0\le u\le E_r+A_\Delta w-v$.
This inequality says precisely that the output at $r$ is
dominant. A negative upper bound in any coordinate ends the
path. After the step $r=l$ we retain only the state $(0,0)$.
The empty list has count one.

The count is one for each of the $27+56$ singleton groups.
In the group of four it is two for each ordered pair of
fields and one for the single field. Deleting highest weight
factors can only tighten the inequalities. Thus in a singleton
group every sublist also has only the zero root array.
In particular each pair is regular with the other arguments
generic. Cancellation of the pair divisors gives joint
regularity of the product.
\end{proof}

\begin{lemma}[The common lower monomial in the exceptional lists]
\label{ord:exceptional-inventory}
For $T_6$ in $E_7$ and $T_7$ in $E_8$ the $27$ and $56$ groups
of size one, respectively, have no derivative terms. Their
output products are jointly regular and have only their highest
dominant array. In the remaining group $(3,7;16)$ of $E_8$ the
three two-field products have the same additional dominant
monomial $Y_3(s^2A)$. It is the highest monomial of the
one-field product.
\end{lemma}
\begin{proof}
Lemma~\ref{ord:exceptional-enumeration} gives the complete
filtered lists, including their coefficients and
derivative polynomials. Lemma~\ref{ord:exceptional-output-test}
computes the dominant arrays of their resulting products
and proves regularity for every group of size one. In the three
two-field lists the paths between the colors are $(2,1)$,
$(4,5,6,7)$ and $(8)$. In each case the only edge leaving the
path joins its first vertex to $3$. The first input is at index
one, so Theorem~\ref{ord:path-first} gives the common factor at
index two.
\end{proof}

\begin{proposition}\label{ord:specified-sectors}
We consider $\mathcal N[T_i(A),T_j(B)]$ with $j=6$ in $E_7$
or $j=7$ in $E_8$.
\begin{enumerate}
\item Row $i$ lists all positive spectral-index separations $d$
on the $q=1$ branch at which this
product has a pole. The pole occurs at $B/A=s^d$, where $s=q/t$.
All these poles are simple except the double pole for
$(i,j;d)=(3,7;16)$ in $E_8$.
\[
\begin{array}{c|l|l}
 i& E_7,\quad j=6&E_8,\quad j=7\\ \hline
1&7,13&8,14,18,24\\
2&6,8,12,14&7,9,13,15,17,19,23,25\\
3&5,7,9,11,13,15&6,8,10,12,14,16,18,20,22,24,26\\
4&4,8,10,12,16&5,9,11,13,15,17,19,21,23,27\\
5&3,9,11,17&4,10,12,14,18,20,22,28\\
6&2,10,18&3,11,13,19,21,29\\
7&6,10,14&2,12,20,30\\
8& &7,11,15,17,21,25
\end{array}
\]
\item For a listed simple pole at separation \(d\), \(m(z)\) denotes the
unique monomial of \(T_j(z)\) whose full negative part is
\(Y_i(s^{-d}z)^{-1}\). At \(B=s^dA\), this factor in \(m(B)\) is
\(Y_i(A)^{-1}\). The resulting list \(L_m\) consists of the factors
obtained from the positive part of \(m(z)\) by translating its
indices by \(d\). The inverse-root counts
after translation by \(d\) are denoted by \(n_{a,r}\), and the scalar
coefficient of \(m\) is \(a_m\). The coefficient of
\((1-B/(s^d A))^{-1}\) is
\begin{equation}\label{ord:thin-value}
 c\,a_m\prod_{r>1}J(s^r)^{n_{i,r}}\,
       \mathcal N[T_a(s^kA):(a,k)\in L_m].
\end{equation}
For the exponent array of \(L_m\), formula~\eqref{ord:weyl-test}
gives the coefficient $q^{-1}-q$ in the normalized commutator.
\end{enumerate}
\end{proposition}
\begin{proof}
Lemma~\ref{ord:exceptional-inventory} supplies the complete
finite list and the dominant-monomial test for each output.
Its inverse-root arrays give the spectral-index separations in the table and
identify the unique matching root at index one in each group of
size one. With $u=1-B/(s^d A)$ this root contributes
$J(s(1-u))=c/u+O(1)$. All other matching roots have larger indices.
Multiplying their scalar values yields \eqref{ord:thin-value}.
Changing the $q$-exponent at the same separation of the spectral indices on the $q=1$ branch cannot
make any of these factors singular. For the single logarithmic
derivative in the input, the only additional candidate is a
zero of $J$ at a pole of $D\log J$. Their product is $DJ$,
which is regular there. Injectivity on dominant normal symbols
now gives the identity of full screened fields.

In the algebra \(\mathcal K_v\) the minuscule terms have
coefficient one, as follows by single-color lowering. For the
adjoint the analogous nonzero weight terms again have coefficient
one. Expanding the two factors of each rank-one character at their
independent arguments gives the middle coefficients. In the product of two rank-one factors at coincident arguments,
the two contributions to the central zero-weight monomial have
coefficients $q$ and $q^{-1}$ by the torus multiplication law.
Their sum is $q+q^{-1}$. Each of the other seven zero-weight monomials has coefficient
one. On the rank-one subalgebra for the neighboring color there is also the central
zero-weight monomial, which is free of that color, and in the other rank-one products the
arguments are separated by at least four. Equivalently these statements
follow by expansion in the single-color generators of
\cite[Definition~4.9]{JLO} and uniqueness from the dominant
coefficient \cite[Section~5]{JLO}. Among the zero-weight
monomials, only the central one belongs to the group of four.
In each simple case exactly one root pairs with the left
highest weight factor in \eqref{ord:weyl-test}. The pairing
with that inverse root is $-2$, giving $q^{-1}-q$.
Since the output product has no lower dominant array, this
determines its full coefficient in \(\mathcal K_v\).

\medskip
\noindent\textbf{The row $(3,7;16)$ in $E_8$.}
The earlier argument $A$ remains fixed and $Z=s^2A$.
The common lower current is $T_3(Z)$.
The remaining regular contractions and their logarithmic
derivative sum are, with $D=x\partial_x$ on the scalar function $J(x)$,
\[
 E=\prod_{a=3,5,7,9,11}J(s^a),\qquad
 L=\sum_{a=3,5,7,9,11}(D\log J)(s^a).
\]
The constant term of $J(s(1-u))$ is
$j_0=1-c/(1-s^2)$. These three scalars determine the correction to the coefficient of
$u^{-1}$ in the input product, where $u=1-B/(s^{16}A)$.
For each of the three pairs in Lemma~\ref{ord:exceptional-output-test}
we hold the first argument fixed and multiply the second by
$1-\varepsilon$. We write $U_2,U_4,U_8$ for the respective
constant Laurent coefficients. For example,
\[
 U_2=[\varepsilon^0]\mathcal N[T_2(sA),T_1(s^4A(1-\varepsilon))].
\]
Each pair has a pole, so the choice of the moving argument matters.
The single logarithmic derivative in the adjoint term differentiates
at most one simple pole. Hence the input product has order at most
two. We write its principal part as $P_2u^{-2}+P_1u^{-1}$ and claim
\begin{align}
 P_2&=c^2E\,T_3(Z),\notag\\
 P_1&=cE(U_2+U_4+U_8)+c^2E\,D_ZT_3(Z)
                      -c^2E(j_0/c+L)T_3(Z) .\label{ord:double-adj}
\end{align}
By Theorem~\ref{ord:path-first}, the coefficient of $\varepsilon^{-1}$
in each of the three resulting products is $cT_3(Z)$. On the exponent
array common to the three products,
the finite part is $Y_{3}(s^{2}A)$ times
$j_0+c(D\log Y_{j}(s^{1}A)-D\log Y_{3}(s^{2}A))$ in normal symbols,
$j=2,4,8$. This follows by expanding its moving ratio
$Y_{3}(s^{2}A)/Y_{j}(s^{1}A)$ before contracting.

For the input product the moving adjoint argument is
$B=s^{16}A(1-u)$. Its differentiated inverse root is
\[
 A_3(s^{-15}B)^{-1}=A_3(s(1-u)A)^{-1}.
\]
The term $-cD_B\log A_3(s^{-15}B)$ in \eqref{eq:adj} is
$cD_B\log A_3(s^{-15}B)^{-1}$. Thus its coefficient is $+c$,
and contraction contributes $+c(D\log J)(s(1-u))$. In particular,
\[
 J(s(1-u))=c/u+j_0+O(u),\qquad
 (D\log J)(s(1-u))=u^{-1}-1-j_0/c+O(u).
\]
The scalar $c_0$ of \eqref{eq:adj} satisfies $c_0-c=2j_0$.
We write $Y=Y_3(Z)$, $\ell_3=D\log Y_3(Z)$,
$\ell_*=D\log Y_3(A)$, and
$\ell_\Sigma=\sum_{j=2,4,8}D\log Y_j(sA)$.
The normally ordered exponential on this array of the input product is
\[
 H(u)=\nn{\frac{Y_3(A)Y_3(Z(1-u))}{Y_3(A(1-u))}}
      =\nn{Y\bigl(1-u(\ell_3-\ell_*)\bigr)}+O(u^2),
\]
while the uncontracted inverse-root logarithmic derivative has
value $\ell_\Sigma-\ell_*-\ell_3$ at $u=0$.
The remaining five factors give
$\prod_{a=3,5,7,9,11}J(s^a(1-u))=E(1-uL+O(u^2))$.
On this exponent array, the coefficient of $u^{-2}$ is $c^2EY$, and the
coefficient of $u^{-1}$ is
\[
 cEY(2j_0-cL)+c^2E\nn{Y(\ell_\Sigma-2\ell_3)}.
\]
The moving exponential and the inverse-root derivative contribute
opposite $\ell_*$ terms. On the common array the weighted sum of the
three resulting finite parts gives
$cE\nn{Y(3j_0+c(\ell_\Sigma-3\ell_3))}$. Subtracting it leaves
$c^2E D_ZY-c^2E(j_0/c+L)Y$.
On each of the three other arrays the coefficient of $u^{-1}$
is $cE$ times the corresponding product of highest monomials.
The three finite parts therefore account for these arrays in
full. Proposition~\ref{ord:prescribed-test} now gives
\eqref{ord:double-adj}. Since $c^2E$ is nonzero at generic
parameters and $T_3(Z)$ has highest coefficient one, the pole
has order exactly two.
\end{proof}

For the normalized commutator, \eqref{ord:weyl-test} gives the
coefficient $q^{-1}-q$ at each of the three resulting exponent
arrays and $(q^{-1}-q)(q+q^{-1})$ at the common array.
For the current representatives we multiply the later argument
of each pair by $q^{-2}$. The contraction on its unique lower
dominant array then vanishes because $J(sq^{-2})=0$. Each pair
is regular at the new arguments by Theorem~\ref{ord:path-first}.

\subsection{A fifth-order pole in a product of two \texorpdfstring{$E_8$}{E8} currents}
\label{oe:triangle}

In this subsection we prove that the normalized product of two
$E_8$ currents of color $3$ has a pole of order five at $B=s^{10}A$.
We use $s=q/t$ and the chain $1,\ldots,7$ with vertex $8$ attached
to $3$. Thus the spectral-index separation on the $q=1$ branch is ten.

To bound the order we fuse five adjoint fields in each input.
To find the leading coefficient it suffices to compare dominant
terms. The left input then contributes its highest term, so we
need only fuse the right input. We use $\epsilon$ for this
fusion and $u=1-B/(s^{10}A)$ for the pole of the original pair.
We also isolate a three-field contribution to the coefficient of
$u^{-1}$ and compute how its argument derivatives enter after
an additional insertion.

\subsubsection{The pole order and fusion normalization}

In this subsubsection we express each color-\(3\) current as a
residue of five adjoint fields. This bounds the pole order by
counting the possible pair divisors through the fusion configuration.
Before taking residues we track the change from the normalization
of the adjoint product to the normalization determined by the
highest monomials of the two fused currents.

The normally ordered product
\(E(A)\) and Laurent polynomial \(F(s)\) are
\[
 E(A)=\nn{\prod_{a=-2}^{2}Y_7(s^{2a}A)},\qquad
 F(s)=s^{-4}+s^{-2}+1+s^2+s^4.
\]
For a spectral ratio $v=B/A$, $G_{33}(v)$ denotes the contraction
of $Y_3(A)$ with $Y_3(B)$. The contraction $G_{EE}(v)$ of $E(A)$
with $E(B)$ is the product of the twenty-five contractions
between their weight factors.

\begin{lemma}[Normalization of the product of five adjoint fields]
\label{e8:lem:five-adjoint-normalization}
For generic \(q,t\), the quotient of highest-term contractions is
\[
 \Xi(v)=\frac{G_{EE}(v)}{G_{33}(v)}
       =\prod_{k\in\{-7,-5,-3,-1,1,3,5,7\}}
                    J(s^k v)^{-c_k},
 \qquad c_k=\frac{9-|k|}{2},
\]
where
\[
 J(x)=\frac{(1-q^2s^{-1}x)(1-q^{-2}sx)}
              {(1-s^{-1}x)(1-sx)}.
\]
The rational function \(\Xi\) is a unit at
\(v=s^{10}\) and \(v=s^{-10}\).
\end{lemma}

\begin{proof}
The matrix \(C(s)=(s+s^{-1})I-A_\Delta\) uses the
numbering with chain \(1,\ldots,7\) and vertex \(8\)
attached to \(3\).
The identity
\[
 F(s)e_7-e_3=C(s)h(s)
\]
has the finite solution
\[
 h_4=1,\quad h_5=s+s^{-1},\quad
 h_6=s^2+1+s^{-2},\quad
 h_7=s^3+s+s^{-1}+s^{-3},
\]
with all other components zero.  Multiplication by \(C(s)\)
verifies the identity in each row.  It is the exponent-array
identity expressing \(E(A)/Y_3(A)\) as a product of root fields.
Every component of \(h\) is invariant under \(s\mapsto s^{-1}\).

For $C=C(s)$ the weight-pairing matrix $H$ in the logarithmic
contraction satisfies $HC=C^{\mathsf T}H=(q-q^{-1})I$.
Subtracting the logarithmic contraction of $Y_3,Y_3$ from
that of $E,E$ therefore gives the finite numerator
\[
 (q-q^{-1})(t-t^{-1})
       \bigl(2h_3+h^{\mathsf T}Ch\bigr)
 = (q-q^{-1})(t-t^{-1})F(s)h_7(s).
\]
The last equality uses \(h_3=0\) and \(Ch=F e_7-e_3\).
The Laurent polynomial in the last factor is
\[
 Fh_7=s^7+2s^5+3s^3+4s+4s^{-1}
                  +3s^{-3}+2s^{-5}+s^{-7}.
\]
Since
\[
 (q-q^{-1})(t-t^{-1})
   =q^2s^{-1}+q^{-2}s-s-s^{-1},
\]
exponentiation of its contribution at each positive Fourier
index gives the stated product of inverse \(J\)-factors.

At \(v=s^{10}\), the arguments of these factors are
\(s^r\) with \(r=3,5,\ldots,17\).  At \(v=s^{-10}\)
their exponents are \(-17,-15,\ldots,-3\).  Neither list
contains \(1\) or \(-1\), the exponents at which a denominator
of \(J\) vanishes.  Its numerator also remains nonzero over
\(\mathbb C(q,s)\).  The quotient is consequently a unit at
both points.
\end{proof}

\begin{proposition}[An upper bound at spectral-index separation ten]
\label{e8:prop:gap-ten-upper-bound}
For \(T_3\) constructed from five adjoint fields, the full
normalized product \(\mathcal N[T_3(A),T_3(s^{10}Ax)]\)
has pole order at most five at $u=1-x=0$. The bound persists for a finite list of insertions
at independent spectral arguments with regular cross contractions
at the fusion and pole configurations. We retain the normalization
by the highest monomials of all inputs.
\end{proposition}

\begin{proof}
We apply the consecutive five-adjoint construction of
Appendix~\ref{sec:fundamental} to both inputs. Before taking
residues, the ten arguments \(A_a,B_b\), \(-2\le a,b\le2\),
are independent. We divide by every pairwise contraction of
the ten highest monomials. The two fusion configurations are
\[
 A_a=s^{2a}A,\qquad B_b=s^{2b}B.
\]
Each block has four adjacent simple fusion divisors.
Its six nonadjacent ratios are regular by
Lemma~\ref{fund-lem:eight-certificate} and reciprocity.
The eight internal divisor equations are independent local
coordinates after the two centers are retained.

By Proposition~\ref{ord:specified-sectors}, the complete
adjoint pair has only simple poles at positive gaps
\(2,12,20,30\). At \(B/A=s^{10}\) the gaps between blocks
are \(10+2(b-a)\). Only \(2\) and \(12\) occur in the pole
list. The first requires \(b-a=-4\), which gives one ordered
pair. The second requires \(b-a=1\), which gives four.
Thus five possible simple divisors between the blocks pass
through the fusion point.

Rational reciprocity allows us to place any selected pair
next to each other. With the other eight arguments independent,
Lemma~\ref{ex:context-regular} then bounds the pole order of
the ten-field product at that prime divisor by the pole order
of the pair. Proposition~\ref{p:wick} allows no other spectral
divisors. The local ring of the independent spectral torus at
the fusion point is factorial. In the reduced denominator of
a finite-energy coefficient, the multiplicity of each prime
factor is its pole order at the generic point of that divisor.
The eight internal and five external equations define distinct
prime divisors while the arguments are independent. Each can
therefore occur at most once. Their product clears the denominators uniformly
in the complete normal-symbol expansion.

We take the eight internal residues while \(B/A\) is generic.
All eight poles are simple, so the residue operation evaluates
the cleared numerator and the factors between blocks at the
fusion configuration without differentiating them. There each
of the five remaining divisor equations becomes a unit multiple
of \(1-B/(s^{10}A)\). This gives the bound five in the
normalization inherited from the ten adjoints.

The normalizing factor of each internal fusion is nonzero over
\(\mathbb C(q,t)\) and independent of \(B/A\). Passing from the
normalization by contractions between the two blocks to the
prescribed \(G_{33}^{-1}\) therefore multiplies the coefficient
by \(\Xi(B/A)\). Indeed, at generic \(B/A\) the contraction
between the highest terms of the blocks is regular in the internal
coordinates, so taking the internal residues evaluates it without
differentiation. By Lemma~\ref{e8:lem:five-adjoint-normalization},
\(\Xi(B/A)\) is a unit at spectral-index separation ten and hence preserves the order
bound. With independent insertions, the regular cross contractions
preserve this bound by Lemma~\ref{ex:context-regular}.
\end{proof}

\subsubsection{The fifth-order coefficient of the input product}

In this subsubsection we compute the coefficient of $u^{-5}$.
The endpoint test allows only the highest term of the left input
on a dominant array. Thus the contraction quotient for the fusion
of the right input is now $G_{3E}/G_{33}$, where $G_{3E}$ pairs
$Y_3$ with $E$. We show that this quotient is one and then sum
the leading rational factors of the contributing adjoint tuples.

In the chain numbering used here the adjoint and branching nodes are $7$ and $3$,
respectively. They are nodes \(8\) and \(4\) in
Section~\ref{gen:sec:fundamental-generation}. The notation in this calculation is
\[
 Y_{i,r}=Y_i(s^rZ),\qquad J_r=J(s^r),\qquad
 c=[u^{-1}]J(s(1-u))
   =\frac{(q^2-1)(t^2-1)}{q^2-t^2}.
\]
Here the subscript \(r\) is the spectral index on the \(q=1\)
branch, so the corresponding weight label in
Section~\ref{atlas:sec:depth} is \(-r\).
We now denote the fixed left argument by $Z$ and write $x=1-u$.
The polar coefficients of the input product are defined by
\[
 \mathcal N[T_3(Z),T_3(s^{10}(1-u)Z)]
       =\sum_{r\ge1}u^{-r}P_r(Z)+O(1).
\]

\begin{lemma}[Normalization and local extraction of the five-field product]
\label{oe:five-adjoint-extraction}
The five adjoint arguments
\[
 z_a=s^{14-2a}xZ(1+\epsilon)^a,\qquad 0\le a\le4,
\]
give the prescribed field at the branch vertex by
\begin{equation}
 T_3(s^{10}xZ)
  =\frac{1}{C_5}\lim_{\epsilon\to0}
          \epsilon^4\mathcal N[T_7(z_0),\ldots,T_7(z_4)],
 \qquad C_5=c^4J_3^3J_5^2J_7.
 \label{oe:five-adjoint-limit}
\end{equation}
For an additional highest field \(Y_3(Z)\), the quotient of
the five cross highest-term contractions by
\(G_{33}(s^{10}x)\), after the internal fusion, is one.
\end{lemma}

\begin{proof}
The consecutive adjoint construction in
Appendix~\ref{sec:fundamental} has four adjacent simple
fusion divisors.  Their equations on the displayed curve are
\(1-s^2z_{a+1}/z_a=-\epsilon\).  Their product is
\(\epsilon^4\).  The complete product is regular after these
four divisors are cleared, since the nonadjacent adjoint ratios
have gaps \(4,6,8\).  Its joint residue is consequently the
displayed limit, up to the scalar fixing its highest coefficient.

At position $a$ the starting index is $k_a=14-2a$. At $x=1$ and
$\epsilon=0$ a lowering index $r$ in Appendix~\ref{sec:fundamental}
gives the weight variable $Y_{i,k_a-r}$. For instance, at position
zero the relative monomial $Y_{3,-4}/Y_{4,-5}$ becomes
$Y_{3,10}/Y_{4,9}$. The unique tuple giving $Y_{3,10}$ consists
of the following five terms in order of their arguments.
\[
 \frac{Y_{3,10}}{Y_{4,9}},\quad
 \frac{Y_{4,9}}{Y_{5,8}},\quad
 \frac{Y_{5,8}}{Y_{6,7}},\quad
 \frac{Y_{6,7}}{Y_{7,6}},\quad Y_{7,6}.
\]
Every term has coefficient one in the adjoint.  The
root--weight contraction rule gives its leading scalar
\(\epsilon^{-4}c^4J_3^3J_5^2J_7\).  Division by \(C_5\)
therefore gives the prescribed highest term with coefficient one.

The product of the five highest weight fields at the fusion
configuration is
\[
 E(s^{10}xZ)=\nn{\prod_{a=-2}^{2}Y_7(s^{2a+10}xZ)}
            =\nn{Y_3(s^{10}xZ)Q(s^{10}xZ)},
\]
where \(Q\) is the root product in
Lemma~\ref{e8:lem:five-adjoint-normalization}.  All its root
colors are \(4,5,6,7\).  A root of any of these colors has
trivial contraction with \(Y_3\). Thus
\(G_{3E}/G_{33}=1\) at the fusion configuration. To justify
using just this value, we first sum the complete fusion at
generic \(x\), before removing the common contraction with the
extra highest term. Its pole order in \(\epsilon\) is at most
four. After multiplication by \(\epsilon^4\), only nonnegative
powers remain, so only the constant coefficient of the common
contraction enters the limit. Higher Taylor coefficients could
contribute to individual summands before this cancellation.
\end{proof}

\begin{lemma}[Dominant arrays and adjoint tuples at spectral-index separation ten]
\label{oe:gap-ten-inventory}
For every dominant symbol of the input pair, the left input
is its highest term.  There are \(56\) possible dominant
exponent arrays, including the highest array of the input product.  Their
right symbols arise from exactly \(428\) five-tuples of
adjoint root terms. All adjoint input terms used in these tuples
are derivative-free. Extracting Laurent coefficients during fusion can produce
derivatives in the resulting \(T_3\) symbols.
At the five starting indices \(14,12,10,8,6\), the numbers
of permitted adjoint root terms are \(84,49,22,13,6\),
respectively.
\end{lemma}

\begin{proof}
The endpoint argument of Lemma~\ref{ord:endpoints} makes
the left field highest in a dominant nonhighest symbol.
The inverse-root rows \(n_k\) have \(n_k=0\) outside
\(1\le k\le9\).  Their output exponents satisfy
\begin{equation}\label{oe:dominant-recurrence}
 p_k=\delta_{k0}e_3+\delta_{k,10}e_3
              -n_{k-1}-n_{k+1}+A_\Delta n_k\ge0.
\end{equation}
Propagation of a pair of consecutive rows \((v,w)\) at
index \(k\) permits precisely the next rows
\[
 0\le z_i\le (\delta_{k0}+\delta_{k,10})\delta_{i3}
                      +\sum_{j\sim i}w_j-v_i.
\]
The numbers of distinct states after propagation from either
endpoint through its first five indices are
\(2,9,34,124,384\).  The corresponding numbers of predecessor
paths, before paths with the same last two rows are merged,
are $2,9,34,147,534$. The two enumerations end at
$(n_4,n_5)$ and $(n_6,n'_5)$. They match precisely when
\[
 n_5=n'_5,\qquad n_4+n_6\le A_\Delta n_5
\]
componentwise. For each of the $42$ compatible triples
$(n_4,n_5,n_6)$ we multiply the two predecessor counts.
Their sum gives $56$ arrays in \eqref{oe:dominant-recurrence}.
Each permissible array occurs once since the two paths share
only the middle row and the inequality there is exactly dominance.

The adjoint root terms are generated by
\eqref{eq:rootrec} after conversion to the chain numbering used here.
For an adjoint exponent array \(m=(m_{i,r})\), where \(r\) is its
nonnegative lowering index, a descent in color \(i\) adds
\(-m_{i,r}\) at \((i,r),(i,r+2)\) and
\(m_{i,r}\) at \((j,r+1)\) for each \(j\sim i\).
This gives \(240\) arrays, with \(217\) repeated paths
agreeing.  Every nonhighest adjoint term has only negative
entries at its greatest lowering index. Since $r$ corresponds
to exponent $k_a-r$ in position $a$, if the product is supported at
spectral exponents \(0,\ldots,10\), the greatest lowering index of each
factor is at most its starting index. Otherwise a weight variable at the
smallest spectral exponent would occur with negative multiplicity and
could not cancel.
The permitted root-term counts at starting indices
\(14,12,10,8,6\) are respectively \(84,49,22,13,6\).
The zero-weight adjoint arrays have greatest lowering index at
least \(16\), so none contributes to a tuple here. In particular,
the logarithmic derivative term in the zero-weight part of the
adjoint current does not contribute.

The $56$ arrays concern the original pair. Removing the left
highest factor $Y_{3,0}$ from each fixes the target monomial for
the right field. Several choices of the five adjoint terms can
give that monomial. The first two adjoint positions give
\(84\cdot49\) partial sums of translated arrays and the last
three give \(22\cdot13\cdot6\). For each first sum we count
all occurrences of its complement in the second list.
Keeping these multiplicities gives exactly \(428\) tuples
across the \(56\) targets.
The tuples of internal pole order eight and their rational weights are listed in
Appendix~\ref{app:e8-exact-data}.
\end{proof}

\begin{lemma}[The scalar contribution of an adjoint tuple]
\label{oe:tuple-scalar-rule}
For adjoint exponent arrays \(m,n\) with inverse-root arrays \(h,g\),
\(d\) denotes the second starting spectral exponent minus the first.
The variables \(y_a,y_b\) are independent multiplicative perturbations
of the two arguments. The exponent of
\(J(s^k y_b/y_a)\) in their relative contraction is
\begin{equation}\label{oe:finite-J-exponents}
 e_k=\sum_r g_{7,r}\,\mathbf1_{k=d-r}
       +\sum_{i,r,r'}h_{i,r}n_{i,r'}\,
                                      \mathbf1_{k=d+r-r'}.
\end{equation}
For a five-tuple, the ten pair exponent lists are denoted
by \(e_{ab,k}\), with \(0\le a<b\le4\).
On \(y_a=(1+\epsilon)^a\), its internal scalar has pole
order and reduced rational leading factor
\begin{equation}\label{oe:finite-leading-weight}
 \nu=\sum_{a<b}(e_{ab,1}+e_{ab,-1}),\qquad
 w=\prod_{a<b}\prod_{k=\pm1}
                    \left(\frac{-k}{b-a}\right)^{e_{ab,k}}.
\end{equation}
The complete leading coefficient is \(c^\nu w\) times the
product of \(J_{|k|}^{e_{ab,k}}\) over the remaining indices.
All occurring indices \(k\) are odd.
\end{lemma}

\begin{proof}
Contraction of the right inverse roots against the left
highest monomial gives the first summand of
\eqref{oe:finite-J-exponents}.  Contraction of the left
inverse roots against the full right monomial gives the second.
Formula~\eqref{fund:lower-array} recovers the inverse-root arrays
from the weight arrays, so the powers $e_k$ are integers.
The bipartite supports of the adjoint arrays and the even
differences of starting indices imply that every index $k$
with $e_k\ne0$ is odd.

A factor with \(k=1\) has leading value
\(-c/((b-a)\epsilon)\), and a factor with \(k=-1\)
has leading value \(c/((b-a)\epsilon)\).
Every other factor has value \(J_{|k|}\), by reciprocity.
Multiplication gives \eqref{oe:finite-leading-weight} and
the asserted regular factor, including negative powers.
\end{proof}

\begin{lemma}[Tuples of scalar pole order eight]
\label{oe:gap-ten-certificate}
The internal scalar pole orders of the \(428\) tuples of
Lemma~\ref{oe:gap-ten-inventory} are distributed as follows:
\begin{equation}\label{oe:internal-order-table}
\begin{array}{c|rrrrr|r}
 \nu&4&5&6&7&8&\text{total}\\ \hline
 \text{number of tuples}&16&81&150&129&52&428.
\end{array}
\end{equation}
The \(52\) tuples of order eight all yield the same dominant
symbol of the input product \(H_5=Y_{4,5}Y_{6,5}Y_{8,5}\).
For each such tuple the coefficient of $\epsilon^{-8}$ in its
internal scalar is $w\,c^8J_3^5J_5^2J_7$, with $w$ as in
\eqref{oe:finite-leading-weight}. The inverse root $A_3(sZ)^{-1}$
responsible for the external pole occurs in a single adjoint
position $a\in\{0,1,2,3,4\}$. Summing $w$ at each position gives
\begin{equation}\label{oe:fourth-difference-weights}
\begin{array}{c|rrrrr}
 a&0&1&2&3&4\\ \hline
 w_a&\frac1{24}&-\frac16&\frac14&-\frac16&\frac1{24}.
\end{array}
\end{equation}
Their other root factors contracting with \(Y_3(Z)\)
give \(J_3^2J_5^3J_7^2J_9\) at the pole.
\end{lemma}

\begin{proof}
The orders in \eqref{oe:internal-order-table} count poles in
the fusion parameter \(\epsilon\) of individual tuples. The order
in the external coordinate \(u\) is computed after fusion and
summation.
The tuples from Lemma~\ref{oe:gap-ten-inventory}, evaluated
by \eqref{oe:finite-J-exponents} and
\eqref{oe:finite-leading-weight}, give
\eqref{oe:internal-order-table}.  Tuples of scalar pole order eight
all have regular powers \((5,2,1)\) at \((J_3,J_5,J_7)\).
Their unique root of color three at spectral exponent one
identifies its adjoint position \(a\).  Summation of the
reduced rational factors \(w\) in each of the five groups
is exactly \eqref{oe:fourth-difference-weights}.
The total inverse-root counts of color three, at actual
indices \(1,3,5,7,9\), are \((1,2,3,2,1)\).
The integer descents, finite matching test, and displayed rational
products give these values. Appendix~\ref{app:e8-exact-data}
records every one of the \(52\) tuples and its rational factor.
The counts at indices greater than one give the asserted
external regular factor.
\end{proof}

Under the change of labels in Section~\ref{ex:higher-ordinary},
the input and ordered outputs \(3\mapsto(4,6,8)\) here become
\(4\mapsto(5,7,2)\) in the numbering of
Section~\ref{gen:sec:fundamental-generation}.

\begin{theorem}[The full fifth-order coefficient at spectral-index separation ten]
\label{oe:gap-ten-exact-order}
In type $E_8$ we use the chain $1,\ldots,7$ with vertex $8$
attached to $3$. We write
\[
 s=q/t,\qquad J_r=J(s^r),\qquad c=\frac{(q^2-1)(t^2-1)}{q^2-t^2}.
\]
At spectral-index separation ten on the $q=1$ branch,
$\mathcal N[T_3(Z),T_3(w)]$ has a pole of order exactly five at
$w=s^{10}Z$. In the coordinate $u=1-w/(s^{10}Z)$, the coefficient
of $u^{-5}$ is
\begin{equation}
 \boxed{
 P_5(Z)=c^5J_3^4J_5^3J_7^2J_9\,
  \mathcal N[T_4(s^5Z),T_6(s^5Z),T_8(s^5Z)] .}
\label{oe:actual-fifth-coefficient}
\end{equation}
The normalized product of $T_4,T_6,T_8$ is regular at the common argument
$s^5Z$ and has highest coefficient one.  The displayed scalar is nonzero
over \(\mathbb C(q,s)\).
\end{theorem}

\begin{proof}
Proposition~\ref{e8:prop:gap-ten-upper-bound} bounds the full
pole order by five. To compute the coefficient at that order
it suffices to compare dominant symbols. Along the curve of
\eqref{oe:five-adjoint-limit}, the clearing factor
\(\epsilon^4\) leaves a tuple of internal order \(\nu\)
with at most \(\nu-4\) Taylor degrees available for the
constant term.

At $k=0$, \eqref{oe:dominant-recurrence} permits at most one
root of color $3$ at index one. The endpoint test forces this
root in every nonhighest dominant array. The quotient $E/Y_3$
in Lemma~\ref{e8:lem:five-adjoint-normalization} contains no
root of color $3$, so the remaining roots of this color in the
adjoint tuple have larger indices. Only the contraction
$J(sx(1+\epsilon)^a)$ with the root at index one can therefore
produce the external pole. Here $x=1-u$, and the coefficient of
\(\epsilon^d\) has pole order at most \(d+1\) in \(u\).
Thus order five requires an internal pole of order eight and
all four Taylor degrees must come from this one factor.
Any derivative falling on the normal exponential or another
scalar factor would lower the pole order.

The singular part is \(c/(1-x(1+\epsilon)^a)\).
In its geometric expansion in powers of
\(x((1+\epsilon)^a-1)/u\), the fourth power is the only
one contributing to \(\epsilon^4u^{-5}\). This coefficient
is \(ca^4\). The weights in \eqref{oe:fourth-difference-weights}
satisfy
\[
 \sum_{a=0}^{4}w_a a^d=0\quad(0\le d<4),\qquad
 \sum_{a=0}^{4}w_a a^4=1.
\]
It follows that the coefficient at the only possible dominant
fifth-order monomial \(H_5\) is
\[
 \frac{c^8J_3^5J_5^2J_7}{c^4J_3^3J_5^2J_7}
       \,cJ_3^2J_5^3J_7^2J_9
   =c^5J_3^4J_5^3J_7^2J_9.
\]
This calculation includes the sum of all contributing
tuples, and all its factors are nonzero at generic parameters.

Proposition~\ref{ord:sheet-bounds} excludes a pole at equal
spectral indices. By Proposition~\ref{p:wick}, the denominator
is a product of factors that each depend on a pair of arguments.
The pairwise exclusions above and Lemma~\ref{ex:context-regular}
therefore give joint regularity of the product in
\eqref{oe:actual-fifth-coefficient}. Its only dominant exponent
array is \(H_5\). Indeed, by
Lemma~\ref{fund:inverse-root-derivatives} all inverse-root
counts are nonnegative. A nonempty array would have negative
entries at two distinct extreme endpoints. The highest inputs
are all at index five and could cancel at most one of them.
The product of highest terms has coefficient one and no
derivatives. Both sides are doubly screened. Their exact arguments
lie on $s^{\mathbb Z}Z$, whose distinct indices remain distinct
at $t=1$ and at $q=1$. Thus the dominant arrays just compared
are also those tested by Lemma~\ref{qsc:dominant}. Agreement of
their full derivative polynomials identifies the fields.
\end{proof}

\subsubsection{The coefficient of \texorpdfstring{$u^{-1}$}{u to the power -1} at the fifth-order pole}

In this subsubsection we isolate the contribution with highest
monomial \(Y_{2,1}Y_{8,5}Y_{2,9}\) in the coefficient of \(u^{-1}\).
The coefficient of this monomial fixes the scalar of the corresponding
representative obtained by the prescribed constant Laurent coefficient.
The highest monomial and the prescribed finite part are
\begin{equation}\label{oe:282-lift}
\begin{aligned}
 M_{282}&=Y_{2,1}Y_{8,5}Y_{2,9},\\
 \mathcal U_{282}(Z)
  &=[(\varrho-1)^0]\,
    \mathcal N[T_2(sZ),T_8(s^5\varrho Z),T_2(s^9\varrho^2Z)].
\end{aligned}
\end{equation}
Here \(\varrho\) is an auxiliary parameter independent of \(q\) and \(t\).
We first form the normalized product
\(\mathcal N[T_2(sZ),T_8(s^5aZ),T_2(s^9bZ)]\) with independent
multipliers \(a,b\). We then restrict it to the curve
\((a,b)=(\varrho,\varrho^2)\) and take the constant term of its
Laurent expansion at \(\varrho=1\). In this order the finite part
retains all derivative terms arising from the restriction.

\begin{lemma}[Integrality of the prescribed constant Laurent coefficient]
\label{oe:282-integral-lift}
The field $\mathcal U_{282}$ is $Q^-$-screened and integral
at $q=1$. It admits a finite normally ordered expression. Its highest monomial $M_{282}$ has coefficient one and carries no
derivatives. In the family defined before
Proposition~\ref{ex:high-equality}, we may replace the lift
indexed by the highest symbol $M_{282}$ without derivatives by
$\mathcal U_{282}$. Consider a $Q^-$-screened symbol given by a finite
normally ordered expression in the weight fields at $s^k Z$,
$k\in\mathbb Z$, and their logarithmic derivatives, with rational
scalar coefficients. It still has a unique finite expansion
in this family. Its expansion coefficients are integral at $q=1$
whenever the symbol is integral there.
\end{lemma}

\begin{proof}
In the normalized product of $T_2,T_8,T_2$ at independent arguments, the
highest term has scalar one. On the prescribed curve this term is regular
at $\varrho=1$ with constant term \(M_{282}\). Every other exponential
is lower in the root order. Extracting a Laurent coefficient changes only its
derivative polynomial. The complete product is screened, and the
finite pole bound makes its prescribed finite part a finite normal
symbol.

The clearing argument of Lemma~\ref{e8:lem:integral-lifts}
applies with \(\varrho=1+\delta\). Each remaining pair divisor
is a power of \(\delta\) times a unit whose leading coefficient
is independent of the uniformizer for the $q=1$ branch. Thus the finite part
is integral at \(q=1\). By Theorem~\ref{e8:thm:triangular},
its expansion in the fixed integral lifts has coefficient one
at the derivative-free highest symbol \(M_{282}\). All
remaining components have strictly smaller height. Replacing
that lift by \(\mathcal U_{282}\) is an integral triangular
change of basis with diagonal one. Its inverse is finite at
each height, proving the asserted preservation of the expansion
and its integrality.
\end{proof}

\begin{proposition}[The contribution of the three-field product to $P_1$]
\label{oe:282-incoming-component}
Among the polar coefficients $P_1,\ldots,P_5$ of the input pair,
only $P_1$ contains $M_{282}$. Its coefficient there involves
no logarithmic derivatives and equals
\begin{equation}
 \beta_{282}=cJ_3^3J_5^2J_7J_9.
\label{oe:282-normalization}
\end{equation}
In the family obtained in Lemma~\ref{oe:282-integral-lift},
the coefficient of the entire lift $\mathcal U_{282}$ in $P_1$
is the same $\beta_{282}$. The full regular Taylor germ of the three-field product at
\((a,b)=(q^{-2},q^{-4})\) determines this prescribed screened representative by rational reconstruction
of the constant Laurent coefficient.
\end{proposition}

\begin{proof}
Matching the complementary sums in Lemma~\ref{oe:gap-ten-inventory}
for the target $M_{282}/Y_{3,0}$ gives exactly one tuple.
In order of starting indices $14,12,10,8,6$ its entries are
\[
 \frac{Y_{2,9}}{Y_{8,7}},\quad
 \frac{Y_{8,7}}{Y_{1,4}},\quad
 \frac{Y_{1,4}Y_{8,5}}{Y_{2,3}},\quad
 \frac{Y_{2,3}}{Y_{8,1}},\quad
 \frac{Y_{2,1}Y_{8,1}}{Y_{3,0}}.
\]
Equations~\eqref{oe:finite-J-exponents} and
\eqref{oe:finite-leading-weight} give $\nu=4$, $w=1$ and
internal leading coefficient
\(c^4J_3^5J_5^3J_7\).  After division by \(C_5\), the
coefficient in \(T_3(s^{10}Z)\) is \(J_3^2J_5\), with no
derivative.  Its roots of color three have spectral exponents
\(1,3,5,7,9\), each once.  Against \(Y_3(Z)\) they give
\(\prod_{r=1,3,5,7,9}J(s^rx)\). Its coefficient of $u^{-1}$ is
\eqref{oe:282-normalization}, and it has no higher polar
coefficient at this monomial.

The root array below the highest term of the input product for
\(M_{282}\) is supported on
\[
\begin{array}{c|ccccccccc}
 r&1&2&3&4&5&6&7&8&9\\ \hline
 \text{colors}&3&4,8&3,5&2,4,6&1,3,5,7&2,4,6&3,5&4,8&3 .
\end{array}
\]
Each listed multiplicity is one. Among the subarrays of the
displayed array, only the zero array and the full array satisfy
the dominance inequalities \eqref{oe:dominant-recurrence}.
Thus no dominant array lies strictly
between \(M_{282}\) and the highest monomial of the input product in
the root order. An incomparable highest monomial cannot
reach \(M_{282}\) by lowering, and the highest
monomial of the input product has no polar coefficient. The coefficient of
\(M_{282}\) consequently passes unchanged to its lift in
the triangular expansion.

Lemma~\ref{oe:282-integral-lift} supplies the finite expansion
with this prescribed screened representative and preserves integrality. Its coefficient
is \(\beta_{282}\) by the maximality just proved.

The product is formed with independent arguments before the
specified curve is imposed.  Its rational germ is jointly
regular at \((a,b)=(q^{-2},q^{-4})\), by
Lemmas~\ref{e8:lem:pure} and~\ref{ex:context-regular}.
Indeed, the ratios in increasing index order are $s^4q^{-2}$
and $s^8q^{-4}$, neither of which is a power of $s$ at generic
parameters. Rational reconstruction in
Section~\ref{ex:higher-ordinary} uses its full regular Taylor
germ to determine the finite part on
\((a,b)=(\varrho,\varrho^2)\). In particular,
\eqref{oe:282-normalization} gives the generic coefficient
of the full lift before any further degeneration.
\end{proof}

\subsubsection{A test with an independent argument for the three-field component}

In this subsubsection we insert a fourth highest weight factor
into two terms of the normalized three-field product in
\eqref{oe:282-lift}. We retain the formal weight labels and take
the limit $s\to0$ at fixed $q$ only in the scalar contractions.
The two exponentials coincide on the diagonal $a=b$. Cancellation
of the opposite scalar poles then leaves a derivative in the
relative argument. The insertion detects this derivative.
Equation~\eqref{oe:282-normalization} gives the coefficient of
the full lift before this degeneration.

The scalar parameters for this calculation are
\[
 \vartheta=q^2,\qquad
 \delta=1-\vartheta,\qquad f(x)=\frac{1-\vartheta x}{1-x}.
\]
For a simply laced root monomial at index \(d\) we use
\[
 A_{i}(s^{d}xZ)=
 \frac{Y_{i}(s^{d-1}xZ)Y_{i}(s^{d+1}xZ)}{\prod_{j\sim i}Y_{j}(s^{d}xZ)} .
\]
Products and inverses of weight variables inside normal-ordering signs refer
to their Heisenberg exponents. At relative index $r$ the
root--weight factor before taking the limit is
\[
 J(s^r x)=\frac{(1-\vartheta s^{r-1}x)(1-\vartheta^{-1}s^{r+1}x)}
                  {(1-s^{r-1}x)(1-s^{r+1}x)}.
\]
The factors at indices \(1,-1,0\) are then \(f(x),f(x^{-1}),\vartheta\),
respectively, and the other factors are one. For generic \(s\)
the omitted regular factors and their derivatives are evaluated at
the same spectral arguments.

The common weight monomial at \(a=b=1\) is
\(Y_{1}(s^{2}Z)Y_{6}(s^{5}Z)Y_{8}(s^{5}Z)Y_{8}(s^{7}Z)\). The three inputs have
highest colors \(2,8,2\) at indices \(1,5,9\). The quotient of their
product of highest monomials by the displayed monomial has the following simple-root
multiplicities. Each entry represents one root of each listed color.
\[
\begin{array}{c|rrrrrrr}
 \text{index}&8&7&6&5&4&3&2\\ \hline
 \text{colors}&2&1,3&2,4&3,5&4,8&3&2
\end{array}
\]
Indeed, one recovers the roots in descending index by removing the
weight factor at the greatest remaining index and expanding the corresponding
\(A_i\). The input at index one stays highest. The middle input can
take a prefix of the roots \(A_8(s^4Z),A_3(s^3Z),A_2(s^2Z)\), in that order.
For a prefix of length one, the remaining roots for the last input
would require lowering at \(A_3(s^3Z)\) with zero exponent of
\(Y_3(s^4Z)\). For a prefix of length two they would require lowering
at \(A_2(s^2Z)\) with zero exponent of \(Y_2(s^3Z)\).
The empty and full prefixes give the two terms with coefficient one
displayed below. In each
case the successive lowerings cancel one copy of the required
weight factor with positive exponent. The one rank-one monomial with two weight factors encountered by this
calculation has color eight and indices five and seven. The lowering
at index four takes its endpoint term, of coefficient one. Each
other lowering acts on a single weight factor with positive exponent, and the two
colors listed at the same index are nonadjacent. Their normally ordered expressions are
\begin{align*}
 U(a,b)&=\nn{
  \frac{Y_{2}(sZ)}{Y_{2}(sbZ)}\,
  Y_{8}(s^{5}aZ)Y_{1}(s^{2}bZ)Y_{6}(s^{5}bZ)Y_{8}(s^{7}bZ)},\\
 V(a,b)&=\nn{
  \frac{Y_{2}(sZ)}{Y_{2}(saZ)}\,
  Y_{1}(s^{2}aZ)\frac{Y_{4}(s^{3}aZ)}{Y_{4}(s^{3}bZ)}\,
  Y_{6}(s^{5}bZ)Y_{8}(s^{5}bZ)Y_{8}(s^{7}bZ)}.
\end{align*}
For \(U\), the last input supplies the root \(A_2(s^2Z)\) against the
first input and \(A_8(s^4Z)\) against the middle input. These give
\(f(b)\) and \(f(a/b)\). For \(V\), the middle input supplies
\(A_2(s^2Z)\) against the first input. Its root \(A_8(s^4Z)\) contracts
with the weight \(Y_{8}(s^{5}bZ)\) of the last input. The two factors
are now \(f(a)\) and \(f(b/a)\). All other root--weight
contractions between these inputs have difference of spectral indices of absolute value greater than one or involve different colors. The contribution is
therefore
\begin{equation}
 f(b)f(a/b)U(a,b)+f(a)f(b/a)V(a,b).
 \label{oe:two-words}
\end{equation}

At the independent regular configuration \(a=\vartheta^{-1}\),
\(b=\vartheta^{-2}\), the second term vanishes and
\[
 f(\vartheta^{-2})f(\vartheta)=\frac{\vartheta}{1+\vartheta}(1+\vartheta)=\vartheta.
\]
The surviving field is \(\vartheta U(\vartheta^{-1},\vartheta^{-2})\). Its two weight factors of
color two have different arguments. Their ratio is one on \(b=1\).

We now insert $Y_2(s\xi Z)$ on the left of \eqref{oe:two-words},
keeping the highest input normalization.
The required root monomial is
\[
 R(\zeta)=\bigl(A_{8}(s^{4}\zeta Z)A_{3}(s^{3}\zeta Z)A_{2}(s^{2}\zeta Z)\bigr)^{-1}
   =\frac{Y_{1}(s^{2}\zeta Z)Y_{4}(s^{3}\zeta Z)}
          {Y_{2}(s\zeta Z)Y_{8}(s^{5}\zeta Z)} .
\]
In the two paths this monomial belongs to the last or the middle
input, respectively. There is one inverse root of color two at
index two in \(R\). Against the new highest weight factor its factor is
\(f(\zeta/\xi)\). The other color-two roots have indices six and
eight. For independent $a,b,\xi$, the normally ordered field is
\[
 N(\zeta;a,b,\xi)=\nn{
   Y_{2}(s\xi Z)\,
   \frac{Y_{2}(sZ)Y_{8}(s^{5}aZ)Y_{6}(s^{5}bZ)Y_{8}(s^{5}bZ)Y_{8}(s^{7}bZ)}{Y_{4}(s^{3}bZ)}
   R(\zeta)}.
\]
Then \(N(b;a,b,\xi)\) and \(N(a;a,b,\xi)\) are the normally ordered products
of the two inserted terms. To include the scalar contractions we put
\[
 P(\zeta;a,b,\xi)=f(\zeta)f(\zeta/\xi)N(\zeta;a,b,\xi).
\]

\begin{proposition}[Insertion of a color-two highest term at an independent argument]
\label{oe:section-test}
In the scalar limit $s\to0$ at fixed $q$, the insertion of
$Y_2(s\xi Z)$ into \eqref{oe:two-words} has the following two
specializations.
\begin{enumerate}
\item At $a=\vartheta^{-1}$ and $b=\vartheta^{-2}$, its coefficient
of $(1-b/\xi)^{-1}$ is
\[
 \vartheta \delta N(b;a,b,b)=\vartheta \delta\,\nn{Y_2(sbZ)U(a,b)} .
\]
The normal ordering on the right includes all exponents of $U$.
\item At generic $x$ the sum restricts regularly to $a=b=x$.
Before extraction in $\xi$, the result is
\begin{equation}
 \left.(1+\vartheta+\delta D_\zeta)
 P(\zeta;x,x,\xi)\right|_{\zeta=x},\qquad
 D_\zeta=\zeta\partial_\zeta .
 \label{oe:diagonal}
\end{equation}
At $x=\vartheta^{-1}$ only the derivative of $f(\zeta)$
contributes, giving $\vartheta f(x/\xi)N(x;x,x,\xi)$.
\end{enumerate}
\end{proposition}

\begin{proof}
The contribution of the two terms is
\[
 f(a/b)P(b;a,b,\xi)+f(b/a)P(a;a,b,\xi).
\]
For \(b=a(1+u)\) we have \(f(a/b)=1+\delta/u\) and
\(f(b/a)=\vartheta-\delta/u\). The two polar terms combine into
\(\delta(P(b;a,b,\xi)-P(a;a,b,\xi))/u\). Since the last
three arguments of \(P\) are identical in the two evaluations,
this difference quotient differentiates only the first.
This gives \eqref{oe:diagonal}.
In particular \(D_\zeta\) differentiates \(R(\zeta)\)
inside \(N\), as well as the scalar factors. At \(x=\vartheta^{-1}\)
one has \(f(x)=0\) and \(D_x f(x)=\vartheta/\delta\). Formula
\eqref{oe:diagonal} becomes
\(\vartheta f(x/\xi)N(x;x,x,\xi)\).

At the unequal argument multipliers \(a=\vartheta^{-1},\ b=\vartheta^{-2}\) the same
calculation uses \(\vartheta f(b/\xi)N(b;a,b,\xi)\), by
\eqref{oe:two-words}. Since
\(f(b/\xi)=\vartheta+\delta/(1-b/\xi)\), its polar coefficient is
\(\vartheta \delta N(b;a,b,b)\), as asserted. The inserted
\(Y_{2}(sbZ)\) cancels the denominator \(Y_{2}(sbZ)\) of \(U\).
The remaining color-two weight factor is \(Y_{2}(sZ)\).
\end{proof}

Both specializations give the scalar \(\vartheta \delta\) in this
rational degeneration. The remaining weight factors retain the
absolute arguments specified by each specialization.
Proposition~\ref{oe:282-incoming-component} identifies the
corresponding generic contribution to the coefficient of \(u^{-1}\)
through its scalar \(\beta_{282}\) and its prescribed screened
representative obtained from the constant Laurent coefficient.
The full regular Taylor germ determines that representative. The two
terms computed here show how an insertion depends on the
separate arguments and their derivatives.

\section{Twisted \texorpdfstring{$t$-characters}{t-characters} at \texorpdfstring{$q=e^{\pi\mathrm i/r}$}{q=exp(pi i/r)}}
\label{app:lim-cycl}
In this appendix we prove the twisted \(t\)-character identifications of
Section~\ref{sec:lim-rootunity} by evaluating the operator products at
the specified root of unity. We keep $t$ generic and put
$q_0=e^{\pi\mathrm i/r}$, where $r$ is the lacing number.
A $t$-character here is a quantum affine $q$-character with
quantum parameter $t$. We start with the untwisted characters
and use the folding conventions of Section~\ref{sec:lim-rootunity}.

At a long vertex we write $L_i(z)=Y_i(z)|_{q=q_0}$.
At a short vertex we compare
\[
 H_i(z)=\left.\nn{\prod_{a=0}^{r-1}Y_i(q^{2a}z)}\right|_{q=q_0},
 \qquad
 \mathcal C_i(z)=\left.\mathcal N[T_i(z),\ldots,T_i(q^{2(r-1)}z)]
                       \right|_{q=q_0}.
\]
The weight product $H_i(z)$ is the highest monomial of
$\mathcal C_i(z)$. Lower terms of the current product may
use different monomials at different rotations. The pair
contraction \eqref{cycl-eq:j} determines which terms survive
specialization and gives their coefficients in the folded
\(t\)-character.

\subsection{Spinor products and columns in type \texorpdfstring{\(B_n\)}{Bn}}

In this subsection we evaluate the short-node spinor product and
the long-node column fields of \(B_n\). The spinor contractions
select pairs of subsets of equal cardinality, which give the
length-\(n\) columns of type \(A_{2n-1}\). At a long node,
the terms containing a zero letter vanish, leaving the same
column alphabet. The short node is \(n\). We use
\(q_0=\mathrm{i}\), \(x=q^{-2}t\), \(p=q^{-1}t\), and \(s=x^2\).
The labels \(Z_{j,a}\) of \(A_{2n-1}^{(2)}\) use the phases of
\eqref{cycl-eq:bphase}.

\begin{lemma}\label{cycl-lem:spinor-b}
At the short node of \(B_n\), the normalized product
\(\mathcal N[T_n(z),T_n(q^2z)]\) is regular at \(q=\mathrm i\).
Its specialization is the image of the length-\(n\) column $t$-character
of \(A_{2n-1}\) with phases \eqref{cycl-eq:bphase}.
\end{lemma}
\begin{proof}
We use the factorization \eqref{loc:eq:Bn-roots} of the
spinor expression \eqref{loc:eq:Bn-spinor} into inverse root
monomials. For a subset $S$ we write
$\varepsilon_j=\mathbf1_{j\in S}$, $u_j=|S\cap\{1,\ldots,j\}|$
and $l=u_n$. Primes denote the corresponding data for $S'$.
The short roots in the first factor have arguments $p s^az$,
$0\le a<l$, where $p=q^{-1}t$ is the inverse of the short step
$p_n$ in Appendix~\ref{app:ordinary-proofs}. The second argument
is $hz$.

At \(q=\mathrm{i}\), with the relative argument \(h\) still independent,
every long contraction in \eqref{cycl-eq:j} is one. The remaining factors can be written using
\(g(v)=(1-v)/(1+v)\) and \(T=t^2\). The short factor against the
\(a\)-th root in the right monomial is
\[
 J_n(hp\,s^a)\big|_{q=\mathrm{i}}
   =\frac{g(hT^{a+1})}{g(hT^a)} .
\]
The product of these factors over the right roots telescopes
to \(g(hT^{l'})/g(h)\). The left roots contract with the
right short weight. For a positive right weight the argument of
\(J_n\) is \(-hp T^{u_{n-1}'-a-1}\). For a negative weight it is
\(hp T^{u_{n-1}'-a}\), with exponent \(-1\) on \(J_n\).
In both cases the product over the left roots telescopes to
\(g(hT^{l'-l})/g(hT^{l'})\). Combining the contractions from the right
and left roots gives
\begin{equation}\label{cycl-eq:btelescope}
 \frac{g(hT^{l'-l})}{g(h)}.
\end{equation}
When \(l'=l\) the quotient is identically one. Otherwise
\(g(h)\) has a pole at \(h=-1\) and the numerator is regular,
so the quotient vanishes there. By Lemma~\ref{cycl:localization}(1)
we may cancel with the arguments independent, specialize at
$q=\mathrm i$ and then evaluate at $h=-1$. This gives the
specialization of the generic product at $h=q^2$. In each surviving pair
the short weights form an orbit when their signs agree and
cancel when their signs differ.

For each surviving pair we select the complement of \(S\) in the
first half of the type \(A_{2n-1}\) alphabet and the reflection
of \(S'\) in the second half. Since \(l=l'\), this selects
exactly \(n\) letters. Reading the two halves recovers \(S,S'\),
so all \(\binom{2n}{n}\) columns occur once. In such a column
the exponent of \(Y_j\) is the
difference of the occupancies at \(j,j+1\), and its argument is
\(a\,t^{j+n-2k_j}\), where \(k_j\) is the number of selected
letters among the first \(j\). With \(a=(-1)^{n-1}\mathrm{i} z\),
the folds of these variables with their specified arguments agree with \eqref{cycl-eq:bphase}.
The second half gains the spectral sign of the diagram folding.
At the middle node the exponent is \(1-\varepsilon_n-\varepsilon'_n\), with
squared argument $a^2t^{4l}$. This is precisely the surviving
short contribution. The folding theorem of
\cite[Theorem 8.1]{lim-H} identifies the resulting polynomial with
the fundamental twisted $t$-character.
\end{proof}

\begin{lemma}[Columns without a zero letter in type $B_n$]
\label{cycl:lem:B-nozero}
For $i<n$, every length-$i$ column without a zero letter has
a coefficient regular at $q=\mathrm i$ whose specialization
there is one.
\end{lemma}
\begin{proof}
The column formula \cite[(36)]{Assakaf}, for \(i<n\),
uses length-\(i\) columns on \(1,\ldots,n,0,\bar n,\ldots,\bar1\),
with only \(0\) allowed to repeat. The spectral value in position \(\alpha\)
is \(x^{i+1-2\alpha}z\). The coefficients are determined by
the rank-one screening rule. For a single admissible lowering
of \(Y_j(a)\) with another factor \(Y_j(b)^e\), the coefficient
ratio contributed by that factor is \(f_j(a/b)^e\), where
\begin{equation}\label{cycl-eq:rankone}
 f_j(v)=\frac{(1-q^{-2d_j}v)(1-t^2v)}
              {(1-v)(1-q^{-2d_j}t^2v)} .
\end{equation}
This is the coefficient formula of \cite[(23)]{Assakaf}.

For a lowering of a long color $j$, $Y_j(a)$ denotes the factor being lowered.
Relative to this factor, a surviving factor on the opposite half
of the alphabet has ratio \(-t^b\) at \(q=\mathrm{i}\) for some
integer \(b\). On the half containing the letter being lowered,
consecutive letters cancel all other factors of this color.
The opposite-half contribution in \eqref{cycl-eq:rankone}
is a unit of value one. A transition \(n\to\bar n\) in a column
without zeros and with \(\bar n\) absent is the composite
\(n\to0\to\bar n\). Its two short screening ratios are
\(f_n(q^{-2})\) and \(f_n(q^4/t^2)^{-1}\). They multiply
to one over the generic parameter field, before specialization.
The columns without zeros are reached using these composites and
the long steps, since they are the usual type \(A\) columns
on $2n$ ordered letters. The long steps contribute one at
$q=\mathrm i$, whereas the two short steps together contribute
one already at generic $q$.
\end{proof}

\begin{lemma}[Columns containing a zero letter in type $B_n$]
\label{cycl:lem:B-zero}
For $i<n$, the coefficient of every length-$i$ column containing
a zero letter is regular and vanishes at $q=\mathrm i$.
\end{lemma}
\begin{proof}
In a column whose first zero is in
position \(\alpha\) and in which \(n\) is absent, replacement of this zero by
\(n\) gives a predecessor. The corresponding spectral argument is \(B=x^{n+i-2\alpha}z\), and
\(s_0\) denotes the number of zeros remaining to its right.
In the predecessor the short weight being lowered is \(Y_n(q^{-1}B)\).
The other short factor after cancellation along the consecutive zero entries is
\(Y_n(q x^{-2s_0}B)\) if \(\bar n\) is absent and
\(Y_n(q^3 x^{-2s_0}B)^{-1}\) if \(\bar n\) follows those entries.
This follows by cancelling \(Y_n(qB')\) against the negative
weight of the next zero, at its argument \(x^{-2}B'\).
The two ratios for adding the zero are therefore
\[
 \begin{cases}
 f_n(q^{-2}x^{2s_0}), & \bar n\text{ absent},\\
 f_n(q^{-4}x^{2s_0})^{-1}, & \bar n\text{ immediately after the zeros}.
 \end{cases}
\]
At $s_0=0$ the factor $1-q^{-4}$ occurs in the numerator
of $f_n(q^{-2})$ and in the denominator of $f_n(q^{-4})$.
All other factors are units for generic $t$. Thus both ratios
vanish to order one at $q=\mathrm i$ for the first zero added.
For $s_0\ge1$ both ratios are units, so further zeros preserve
the vanishing order.

If \(n\) occurs in the column, some letter in \(1,\ldots,n-1\)
is missing because \(i<n\). Shifting the consecutive entries
ending at \(n\) back into that gap gives a predecessor with the
same zeros and with \(n\) absent. Only long screening steps are
needed to return to the original column. Both reductions decrease
the sum of the letter positions, so induction proves regularity
and vanishing at \(\mathrm{i}\).
\end{proof}

\begin{lemma}\label{cycl-lem:long-b}
For $1\le i<n$, the field $T_i(z)$ is regular at $q=\mathrm i$.
Its specialization is the folded length-$i$ column $t$-character
with highest label $Z_{i,(-1)^{i-1}z}$. Exactly the columns
without a zero letter survive, each with coefficient one.
\end{lemma}
\begin{proof}
Lemmas~\ref{cycl:lem:B-nozero} and~\ref{cycl:lem:B-zero}
give precisely the stated surviving columns.
After removing \(0\), the specialized vector alphabet is the
folded \(A_{2n-1}\) vector alphabet. The unbarred letters use
\(x=-t\) with the arguments of the first half of the type \(A\)
vector. The barred letters carry the extra minus sign on the
second half. At the middle the two short arguments are the
orbit of \(\mathrm{i} x^{n-1}z\) in the unbarred letter, or its
inverse at the corresponding barred spectral value. Under
\eqref{cycl-eq:bphase} these have the squared arguments of the
middle color. With the column shifts \(x^{i+1-2\alpha}\),
the signs \((-1)^{j-1}\) on the \(L_j\) give the common
highest argument \((-1)^{i-1}z\) of the type \(A\) column.
Folding its $t$-character proves the claim.
\end{proof}

\subsection{The endpoints of \texorpdfstring{\(C_n\)}{Cn}}\label{cycl:app:vector-c}

In this subsection we compute the short vector product and the
long endpoint field in \(C_n\). The pair contractions determine the
two surviving off-diagonal pairs in the middle of the vector
alphabet. For the long endpoint, the valuation of each column
coefficient determines which spinor signs occur.
The long node is \(n\). We use \(q_0=\mathrm{i}\),
\(x=q^{-1}t\), and \(x_0=-\mathrm{i}t\).
The \(D_{n+1}^{(2)}\) variables use the phases of
\eqref{cycl-eq:cphase}.

The vector alphabet \(1,\ldots,n,\bar n,\ldots,\bar1\)
is the one in \cite[Section 5.1.3]{FR}. Its letters are numbered \(1,\ldots,2n\).
The letter in position $b$ is obtained after steps $1,\ldots,b-1$.
Its incoming and outgoing steps are $b-1$ and $b$, respectively,
with the missing step omitted at either end.
The step from position $a$ to position $a+1$ uses a root with center
\[
 r_a=
 \begin{cases}
 x^a,&a<n,\\
 q^{-1}x^n,&a=n,\\
 q^{-2}x^a,&a>n,
 \end{cases}
\]
times the spectral argument. The color at step \(a\) is
\(\min(a,2n-a)\). A letter contains only the weights of its
incoming and outgoing colors, with exponents \(-1\) and \(+1\),
respectively. For each color $i$, with $d=d_i$, the argument of
the incoming weight is its root center times \(t q^{-d}\), and
that of the outgoing weight is its root center times \(q^d/t\).

\begin{lemma}[Middle contractions in the type-$C_n$ vector pair]
\label{cycl:lem:C-middle}
For arguments $z,w$ we write $h=w/z$, $J=J_1$ and $x=q^{-1}t$.
For a right letter $b>1$ the left highest term contributes
$J(hx)$. On the diagonal, away from the middle, the matching
incoming step on the left supplies its inverse. Only for
$b=n,n+1$ can short roots on the opposite side of the alphabet
alter this cancellation. We keep $h$ independent until the factors
have been canceled. For $b=n+1$ their product is
\[
 J(hx)J(hq^{-2}x)
 =\frac{(1-hq^{-4})(1-ht^2)}
        {(1-h)(1-hq^{-4}t^2)}.
\]
It tends to one as \(q\to\mathrm i\) with \(h=q^2\).
For \(b=n\), the opposite incoming factor appearing from left letter
\(n+2\) onward is \(J(q^5/t)^{-1}\), which tends to zero.
The two long-root factors \(J_n(q^4/t)\) and \(J_n(t)\) tend to one.
\end{lemma}
\begin{proof}
For a right letter $b>1$, the contraction with the left
highest term contributes $A=J(hx)$. For $b=2n$ there is also
a factor $J(hq^{-2}x^{2n-1})$. When the incoming step $b-1$
is short and the left letter has reached position $b$, that
step supplies $A^{-1}$. The two factors cancel as rational
functions of $h$. An uncanceled $A$ vanishes at $h=q^2$.
An outgoing short step $b$ contributes $J(h/x)$,
which at $h=q^2$ has a factor $1-q^4$ and vanishes as
$q\to\mathrm i$.

An opposite-side occurrence of the same short color is at
step \(2n-a\). It can affect the cancellation at \(h=q^2\)
only if the \(t\)-degree difference between its root spectral value
and the right weight spectral value is \(1\) or \(-1\).
For the opposite outgoing and incoming roots, respectively,
this happens at \(b=n+1\) and \(b=n\). For \(b=n+1\), the
left root at step \(n-1\) replaces the incoming short
cancellation. The relevant product \(J(hx)J(hq^{-2}x)\)
after cancellation is
\[
 \frac{(1-hq^{-4})(1-h t^2)}
      {(1-h)(1-hq^{-4}t^2)},
\]
with value one as \(q\to\mathrm{i}\), \(h=q^2\).
For \(b=n\) the opposite incoming factor starts at left
letter \(n+2\). Its \(J\)-argument at the spectral value is \(q^5/t\),
so the inverse \(J\)-factor tends to zero. The long factors
at the two middle steps, \(J_n(q^4/t)\) and \(J_n(t)\),
both tend to one.
\end{proof}

\begin{lemma}[Surviving vector pairs in type $C_n$]
\label{cycl:lem:C-vector-pairs}
In the normalized pair of vector currents at relative argument
$q^2$, the surviving ordered pairs at $q=\mathrm i$ are
\[
 (a,a)\quad(1\le a\le 2n),\qquad(n,n+1),\qquad(n+1,n).
\]
All $2n+2$ coefficients are one.
\end{lemma}
\begin{proof}
We keep the ratio $h$ independent as in
Lemma~\ref{cycl:lem:C-middle}. For $n+2\le b<2n$, once the left
letter has reached $b$, the two opposite-side factors cancel
as rational functions. They have the same argument
$h q^{-2}x^{2(b-n)-1}$ and opposite exponents. At $b=2n$
the incoming factor instead cancels $J(hq^{-2}x^{2n-1})$
from the right root factorization. For $2\le b<n$ no
opposite-side factor occurs on the diagonal.

We now set $h=q^2$ and then let $q\to\mathrm i$. Outside
the two middle positions, a left letter before $b$ leaves
$J(hx)$ uncanceled and a left letter after $b$ contributes
the vanishing outgoing factor $J(h/x)$. For $b=1$ only the
latter case occurs off the diagonal. When $b=n$, the long
step allows the left letter $n+1$ to survive, but the opposite
incoming factor vanishes for all later letters. When $b=n+1$, the
middle product in Lemma~\ref{cycl:lem:C-middle} already has
value one for the left letter $n$. The next long step leaves
this value unchanged, and the following short step gives zero.
This leaves precisely the stated pairs, all with coefficient one.
\end{proof}

\begin{lemma}\label{cycl-lem:vector-c}
Under \eqref{cycl-eq:cphase} the $2n+2$ terms of
$\mathcal C_1(z)$ give the twisted vector $t$-character with
highest label $Z_{1,z^2}$.
\end{lemma}
\begin{proof}
Among the pairs of Lemma~\ref{cycl:lem:C-vector-pairs},
the diagonal pairs give the short orbits on the vector
alphabet. The pairs at \(n,\bar n\) give the two middle
weights of the folded \(D_{n+1}\) vector. For example,
one has normal symbol \(L_n(x_0^{n-1}z)/L_n(x_0^{n+1}z)\).
Under \eqref{cycl-eq:cphase} the two arguments are \(z t^{n-1}\)
and \(-z t^{n+1}\). This is the middle weight with the two
opposite spectral signs. The rest of the weights are the
diagonal orbit pairs with the squared short spectral arguments in
\eqref{cycl-eq:cphase}. They give the vector formula of
\cite[Proposition 11.1]{lim-H}.
\end{proof}

For the long endpoint we need to distinguish the exclusion of a
column in the generic formula from the vanishing of its
coefficient at specialization.

\Needspace{8\baselineskip}
\begin{lemma}[Valuation of a type-$C_n$ column]
\label{cycl:lem:C-valuation}
For a pair $k,\bar k$ in positions $\alpha<\beta$ of a
length-$i$ column $(j_1,\ldots,j_i)$, we write
$D_{\alpha\beta}=n+\alpha-\beta$. The $C_n$ formula
\cite[(35), Proposition~8]{Assakaf} excludes a column if such
a pair has $k=D_{\alpha\beta}+1$. For every admissible column
the coefficient is regular at $q=\mathrm i$ and satisfies
\begin{equation}\label{cycl-eq:cval}
 \operatorname{ord}_{q=\mathrm i}(c_{\rm column})
 =\#\{(\alpha,\beta):\alpha<\beta,\ j_\alpha=D_{\alpha\beta},\
               j_\beta=\overline{D_{\alpha\beta}}\}.
\end{equation}
\end{lemma}
\begin{proof}
For a short color $j$ the change of coefficient is given by
\eqref{cycl-eq:rankone}.
Any matched adjacent same-side letters have cancelled weight
factors. When we lower the unbarred letter \(j\) in position
\(\alpha\), a barred letter in position \(\beta\) contributes ratios
determined by \(D=n+\alpha-\beta\).
The possible ratios in \(f_j\) are \(q^2x^{2(j-D)}\)
for \(\overline{j+1}\) with exponent \(+1\), and
\(q^2x^{2(j-D-1)}\) for \(\bar j\) with exponent \(-1\).
When we lower the barred letter \(\overline{j+1}\), the
unbarred letters \(j\) and \(j+1\) give the ratios
\(q^{-2}x^{2(D-j)}\) and \(q^{-2}x^{2(D-j-1)}\),
with the same respective exponents.
For $v=q^{\pm2}x^{2d}$ the denominators of $f_j(v)$ are units
at $q=\mathrm i$. The two numerator factors in
\eqref{cycl-eq:rankone} give
\[
\begin{array}{c|cc}
 v &\text{identically zero}&\text{zero only at specialization}\\ \hline
 q^2 x^{2d} &d=0& d=-1\quad(1-q^4)\\
 q^{-2} x^{2d}&d=-1&d=0\quad(1-q^{-4}).
\end{array}
\]
An identically zero numerator corresponds to the excluded
pair at $k=D+1$ or to an inadmissible lowering. The last column
counts the creation or deletion of a pair at $k=D$, with the
sign reversed for an inverse factor. When both other letters
are present and cancel, the two changes in the pair count
also cancel since their positions are consecutive.
The long step \(n\to\bar n\) has unit ratio and leaves the
count unchanged, since the column cannot contain both.

For completeness, every admissible column can be reached from
the highest column. If $c_k$ counts the occurrences of $k,\bar k$,
we write
\[
 h_p=n-i+\sum_{k\le p}(c_k-1)
     =n-p-\sum_{k>p}c_k,\qquad 0\le p\le n .
\]
A step up at $k$ means that both $k$ and $\bar k$ occur, and
then $D_{\alpha\beta}=k+h_{k-1}$. Thus the excluded equality
$k=D_{\alpha\beta}+1$ is precisely a step from $-1$ to $0$.
If the path ever went below zero, it would have to make such
a step to end at $h_n=0$, since each increment is at most one.
Conversely a nonnegative path has no such step. This proves
that admissibility is equivalent to $h_p\ge0$ throughout.

If the unbarred letters have a gap, moving an unbarred letter
one place back into that gap can only increase the $h_p$.
Otherwise they form an initial segment. If a barred letter
remains, the first one, say $\bar k$, can be moved back to
$\overline{k+1}$ for $k<n$. Only $h_k$ decreases, by one,
and it was positive since all letters of colors greater than
$k$ are unbarred and the initial segment omits $n$.
For $k=n$ the move from $\bar n$ to $n$ changes no count.
These steps strictly decrease the sum of the positions in the
alphabet until the highest column is reached. Reversing them
and applying the coefficient calculation proves
\eqref{cycl-eq:cval}, since the highest coefficient is one.
This also proves regularity of every fundamental field in type $C_n$.
\end{proof}

\begin{lemma}[Surviving endpoint columns in type $C_n$]
\label{cycl:lem:C-signs}
In length $n$, a column has nonzero specialized coefficient exactly
when it contains one letter from each pair $k,\bar k$. Every such
column has coefficient one already at generic parameters.
\end{lemma}
\begin{proof}
With $c_k$ counting the letters from the pair $k,\bar k$ as
in the preceding proof, the path $h_p=\sum_{k\le p}(c_k-1)$
starts and ends at zero for a column of length $n$.
A nonconstant admissible path has an upward step from zero.
Such a step at $k$ gives $k=D_{\alpha\beta}$ and contributes to
\eqref{cycl-eq:cval}. Hence precisely the columns with $c_k=1$
for every $k$ survive.

These surviving columns have coefficient one before
specialization. Starting from the highest signs, the long step changes the last sign.
Interchanging unlike adjacent signs then moves a changed sign
to the left. The latter move
lowers two short weights whose arguments have ratio
\(q^2\). The allowed intermediate column and the next
lowering contribute \(f_j(q^{-2})\) and
\(f_j(q^4/t^2)^{-1}\), whose product is one. This produces
every sign choice.
\end{proof}

\begin{lemma}\label{cycl-lem:long-c}
The fundamental column coefficients are regular at $q=\mathrm i$.
In length $n$ the surviving columns choose exactly one of
$k,\bar k$ for each $k$. They give the twisted spinor $t$-character
with highest label $Z_{n,(-\mathrm i)^{-(n-1)}z}$.
\end{lemma}
\begin{proof}
Lemmas~\ref{cycl:lem:C-valuation} and~\ref{cycl:lem:C-signs}
give regularity and select the stated sign columns.
For a surviving column, \(e_j\) is the indicator of the occurrence of \(\bar j\),
\(u_j=\sum_{k\le j}e_k\), and \(b=(-\mathrm{i})^{-(n-1)}z\).
The short factor is
\(H_j(x_0^{n-j+2u_j}z)^{e_{j+1}-e_j}\). Under
\eqref{cycl-eq:cphase} its argument is \(b^2t^{2(n-j+2u_j)}\).
At the long node the argument is
\((-1)^{u_{n-1}}bt^{2u_{n-1}+2e_n}\) with exponent \(1-2e_n\).
These are the folded spinor monomials of \(D_{n+1}\).
Indeed, for the spinor with highest label at one of the
two end nodes, each of the first \(n-1\) sign changes flips
the choice of end node. The last sign gives the positive
weight there at \(bt^{2u_{n-1}}\), or the inverse there
at \(bt^{2u_{n-1}+2}\). The folding turns the end-node
choice into the phase \((-1)^{u_{n-1}}\) and squares the
short spectral arguments. This is the spinor sign formula
\cite[(38)]{Assakaf} followed by \cite[Theorem 8.1]{lim-H}.
\end{proof}

\subsection{The two triality \texorpdfstring{$t$}{t}-characters in type \texorpdfstring{\(G_2\)}{G2}}

In this subsection we evaluate the product of the three rotated
short currents and the long fundamental field in \(G_2\).
At \(q=e^{\pi\mathrm i/3}\) the pair contractions select constant
triples and three cyclic triples. Together these give the folded
central-node \(t\)-character of \(D_4\). The surviving terms of the
long field give the folded outer-node \(t\)-character.
We use subscripts \(s,l\) for the short and long nodes and write
\(q_0=\zeta=e^{\pi\mathrm i/3}\) and \(\omega=\zeta^2\).
In \(D_4^{(3)}\), label \(1\) denotes the orbit of the three
outer nodes and label \(2\) the fixed node. The phases are
those of \eqref{cycl-eq:gphase}.

The calculation uses \(T=t^2\), \(Y(a)=Y_s(a)|_\zeta\), \(H(a)=H_s(a)\), and
\(L(a)=L_l(a)\). The seven terms of the fundamental short
current \cite[(A.30), (A.32)]{bp} form five groups of terms
with the following noncentral short parts and central
multipliers at \(q=\zeta\).
\[
\begin{array}{c@{\qquad}c@{\qquad}c}
\toprule
\text{group of terms}&\text{short part at }z&\text{multiplier}\\
\midrule
 A&Y(z)&1\\
 B&Y(\omega^2Tz)^{-1}&b(z)=L(\zeta^{-1}tz)+H(Tz)/L(\zeta^{-1}t^3z)\\
 C&Y(\omega Tz)/Y(\omega^2T^2z)&\gamma\\
 D&Y(\omega T^2z)&d(z)=L(\zeta t^3z)/H(T^2z)+L(\zeta t^5z)^{-1}\\
 E&Y(T^3z)^{-1}&1\\
\bottomrule
\end{array}
\]
The coefficient is
\(\gamma=\zeta^{-1}(1-\omega^2T)/(1-\omega T)\).
All long contractions are one at independent spectral arguments at \(q_0\).
The short-weight factors of the two terms in each of \(B,D\) differ by
a full orbit and therefore have the same normalized contraction.

The order of evaluation matters for the individual terms. At
generic $q$ the normalized short pair has pole ratios
$q^2t^{-2},q^8t^{-4},q^{12}t^{-6}$ and their inverses
\cite[(A.37)]{bp}. In particular the full pair is regular at
argument ratio $h=q^2$. To see the cancellation, we denote the
two terms of $B$ and $D$ before specialization by $B_1,B_2$
and $D_1,D_2$, in the order of the summands in $b$ and $d$.
By \eqref{cycl-eq:j} the pairs $(C,C)$ and $(D_1,B_2)$ have
simple poles at $h=q^2$. Writing $Y_{a,b}=Y_s(q^at^bz)$ before
specialization, both pairs have the same exponential there,
\[
                 \frac{Y_{-4,2}Y_{-2,2}}{Y_{-8,4}Y_{-6,4}} .
\]
Their polar coefficients cancel. The moving exponentials are
different, so their first derivatives enter the regular value.

We therefore apply Lemma~\ref{cycl:localization}\textup{(1)}
to the full normalized triple at independent arguments. This
allows us to specialize $q=\zeta$ first and then evaluate the
ratios $\omega$ and $\omega^2$ term by term.

The groups $A,C,E$ have one term each and $B,D$ have two each.
A word such as $BCD$ specifies the groups chosen at
$z,\omega z,\omega^2z$ in that order, before the central
multipliers $b,d$ are expanded.

\begin{lemma}[Nonzero triality summands]\label{cycl:lem:G-words}
For the five groups of terms just defined, the normalized triple at
the arguments $z,\omega z,\omega^2z$ has only the five constant triples and the
three cyclic rotations of $BCD$ as potentially nonzero terms.
\end{lemma}
\begin{proof}
The contractions of the five groups follow from their successive root factors.
The factors are expressed in terms of \(g(v)=(1-v)/(1-\omega^2v)\). The relation
\(g(v)g(\omega v)g(\omega^2v)=1\) and \eqref{cycl-eq:j} give
\(J_s(\zeta^{-1}t v)=g(Tv)/g(v)\).
The short root lists for \(A,B,C,D,E\), after dropping the
common factor \(\zeta^{-1}t\), are the successive prefixes of
\((1,T,\omega T,\omega T^2)\).
Their lengths for $A,B,C,D,E$ are $0,1,2,3,4$, respectively.
For a group $M$, its prefix $P_M$ determines the functions
\[
 U_M(h)=\prod_{\rho\in P_M}\frac{g(Th\rho)}{g(h\rho)},
 \qquad V_M(h)=\prod_{\rho\in P_M}\frac{g(Th/\rho)}{g(h/\rho)}.
\]
For a right group \(N\) we write \(a\) for each short spectral
argument relative to its input and \(\epsilon\) for its exponent
in the table. The normalized contraction with the left group
\(M\) is
\[
 R_{MN}(h)=U_N(h)\prod_{(a,\epsilon)}
                            V_M(\omega h a/T)^\epsilon .
\]
Here $h$ is the second argument divided by the first. The only
pole of $g$ is at $\omega$ and its only zero is at $1$.
For example, $R_{AB}(h)=g(Th)/g(h)$ vanishes at $h=\omega$,
while $R_{BA}(\omega)$ is nonzero. With $q=\zeta$ already
imposed, counting the factors shows that every $R_{MN}$ is
regular at $h=\omega$. The vanishing pairs
are \(A\to B,C,D,E\), \(B,C,D\to E\), and
\(B\to D,\ D\to C,\ C\to B\). At \(h=\omega^2\) all pairs
are again regular and precisely the reversed pairs vanish.
The two adjacent ratios in an ordered triple are \(\omega\),
and the first-to-last ratio is \(\omega^2\). A triple survives only if
none of its three cyclic pairs follows a listed arrow. A triple
containing \(A\) or \(E\) must be constant. Among \(B,C,D\)
a change of letter can only follow the cycle \(B,C,D,B\),
so the surviving nonconstant triples are the three rotations
of \(BCD\).
\end{proof}

The resulting central expression is
\begin{align}\label{cycl-eq:Gshort}
 \mathcal P_s(z)={}&H(z)
 +H(Tz)^{-1}\prod_{j=0}^2 b(\omega^jz)
 +\sum_{j=0}^2 b(\omega^jz)d(\omega^{j+2}z)\\[-2pt]
 &-\frac{H(Tz)}{H(T^2z)}
 +H(T^2z)\prod_{j=0}^2 d(\omega^jz)+H(T^3z)^{-1}.\notag
\end{align}

\begin{lemma}[Coefficients of the triality summands]\label{cycl:lem:G-coefficients}
The constant $A,B,D,E$ triples and the three cyclic triples have
coefficient one after their displayed central multipliers are
included. The $CCC$ coefficient is $-1$. Their sum is $\mathcal P_s(z)$ in
\eqref{cycl-eq:Gshort}.
\end{lemma}
\begin{proof}
The contractions of \(AA,BB,DD,EE\) are identically one
by the orbit identity for \(g\). For \(CC\) the factor is
\(g(\omega^2Th)/g(\omega^2h/T)\).
At either \(\omega\) or \(\omega^2\) this is
\(\omega^2(1-\omega T)/(1-\omega^2T)\).
With its three multipliers the \(CCC\) coefficient becomes
\(-1\). For \(BCD\), the contraction factors are
\begin{align*}
 R_{BC}(h)=R_{CD}(h)&=\frac{g(\omega h)}{g(\omega Th)},
 &R_{DB}(h)&=\frac{g(\omega h)}{g(\omega h/T)},\\
 R_{CB}(h)=R_{DC}(h)&=\frac{g(h/T)}{g(h)},
 &R_{BD}(h)&=\frac{g(Th)}{g(h)}.
\end{align*}
For each rotation the product equals
\(g(\omega^2)/g(\omega^2T)=\gamma^{-1}\).
The mixed terms have coefficient one after the multiplier
of \(C\). Their three short parts cancel at the rotating
spectral arguments. Summing these contributions gives
\eqref{cycl-eq:Gshort}.
In particular the specialized product is central.
The minus sign from $CCC$ gives $-H(Tz)/H(T^2z)$.
Each of the three mixed products $b(\omega^jz)d(\omega^{j+2}z)$
contains one copy of $H(Tz)/H(T^2z)$, since the long factors
in that term cancel. Its multiplicity after collecting equal
monomials is therefore $3-1=2$.
\end{proof}

\begin{lemma}\label{cycl-lem:short-g}
In \(G_2\), the normalized product of three short currents at
\(z,q^2z,q^4z\) specializes at \(q=e^{\pi\mathrm i/3}\) to the
central-node \(t\)-character of \(D_4^{(3)}\) with highest label
\(Z_{2,-z^3}\).
\end{lemma}
\begin{proof}
Lemmas~\ref{cycl:lem:G-words} and~\ref{cycl:lem:G-coefficients}
give the actual specialized product.
To identify \eqref{cycl-eq:Gshort} we first check the four
screening equations in the independent variables of $D_4$.
We index the outer nodes by $j\in\mathbb Z/3\mathbb Z$.
At argument $at^k$, $y_k$ denotes the central variable, $x_{j,k}$
the outer variables and $X_k=\prod_j x_{j,k}$ their product.
With $B_j=x_{j,1}+y_2/x_{j,3}$ and
$D_j=x_{j,5}^{-1}+x_{j,3}/y_4$, the polynomial before folding is
\[
 P=y_0+y_2^{-1}\prod_j B_j+\sum_j B_jD_j
       -y_2/y_4+y_4\prod_j D_j+y_6^{-1}.
\]
In each outer direction, both \(B_j\) and \(y_4D_j\) are
rank-one screening generators. In the central direction, the corresponding combination is
\(C_k=y_k+X_{k+1}/y_{k+2}\).
The all-unshifted and all-shifted terms at the two ends
assemble into \(C_0\) and \(C_4/X_5\).
The terms containing \(y_2\) or \(y_4^{-1}\) assemble into
\[
 C_2\sum_j\left(
   \frac{x_{j,1}}{\prod_{h\ne j}x_{h,3}}
   +\frac1{x_{j,3}x_{j,5}}\right)
 +\frac{C_2^2}{X_3}.
\]
The remaining terms involve only outer variables. Thus \(P\)
belongs to every rank-one screening kernel. The displayed
products have a single dominant monomial \(y_0\), with
coefficient one. By the screening characterization and uniqueness
of the dominant monomial for the fundamental
Kirillov--Reshetikhin $t$-character, \(P\) is that character
\cite{FM,lim-H}. We now fold with \(a=\zeta^{-1}z\). The outer
variables become \(L(\omega^j a t^k)\) and \(y_{2k}\)
becomes $H(T^kz)$. Since $\zeta\omega^2=\zeta^{-1}$, the
factors $B_j,D_j$ become $b(\omega^jz),d(\omega^{j+2}z)$,
respectively.
Thus \eqref{cycl-eq:Gshort} is exactly the folded $t$-character
\cite[Theorem 8.1]{lim-H}.
\end{proof}

\begin{lemma}\label{cycl-lem:long-g}
In $G_2$, eight monomials of $T_l(z)$ survive at $q=\zeta$,
each with coefficient one. They consist of the six long-root
terms and two distinct monomials of weight zero for the finite root system.
They give the outer-node $t$-character of $D_4^{(3)}$ with
highest label $Z_{1,z}$.
\end{lemma}
\begin{proof}
In the long formula \cite[Appendix A.3]{Assakaf}, six
short-weight terms and one zero-weight term have coefficients
divisible by \(q^4+q^2+1\), with denominators units at
\(q=\zeta\). The six long-weight terms have coefficient one.
There are two remaining zero-weight terms. Both coefficients
tend to one, as follows also by lowering one of the two
long weights in the \(\alpha_l\)-term. The rank-one ratios
\eqref{cycl-eq:rankone} for the other weight factors have arguments
\(q^2,q^{-2}\) in the two lowerings, so the denominators
are units and the ratios tend to one.

The surviving field is
\begin{align*}
 L(z)&+\frac{H(-tz)}{L(t^2z)}
 +\frac{L(\omega t^2z)L(\omega^2t^2z)}{H(-t^3z)}\\
 &+\frac{L(\omega^2t^2z)}{L(\omega t^4z)}
 +\frac{L(\omega t^2z)}{L(\omega^2t^4z)}
 +\frac{H(-t^3z)}{L(\omega t^4z)L(\omega^2t^4z)}\\
 &+\frac{L(t^4z)}{H(-t^5z)}+L(t^6z)^{-1}.
\end{align*}
These are the eight terms in the folded outer-node
$t$-character of \(D_4\). Equivalently, they give the first
graph of \cite[Section 11.2]{lim-H} under
\(H(a)\leftrightarrow Z_{2,-a^3}\).
\end{proof}

\subsection{Proof of the first long-root exchange}
\label{cycl:app:long-exchange}
In this subsection we prove Theorem~\ref{cycl-thm:exchange} by
following the first long-root pole as \(q\) approaches \(q_0\).
The pole reaches the argument used for the regular
evaluation. Subtracting its full principal part before taking
the limit determines the correction to the product of the two
central fields.

\begin{lemma}[Specialized neighbor and scalar]\label{cycl:lem:neighbor}
At the first long-root pole in $B_n$ or $G_2$, with $(j,a)$
as in Theorem~\ref{cycl-thm:exchange}, we have
\[
 P_i(q_0)=\mathcal N_j(a),\qquad
 \lim_{q\to q_0}\frac{c_i(q)}{1-q^{-2r}}=-1 .
\]
Here $\mathcal N_j(a)$ is the product of twisted neighbor
$t$-characters at the prescribed arguments.
\end{lemma}
\begin{proof}
The parameters are \(Q=q^{2r}\) and \(\xi=w/(t^{-2}X)\), and \(P_i(q)\)
denotes the neighbor field in \eqref{cycl-eq:generic}. By
\eqref{cycl-eq:generic} the pole at \(\xi=Q\) has coefficient
\(c_i(q)P_i(q)\), with
\[
 c_i(q)=\frac{(Q-1)(t^2-1)}{Q-t^2},
 \qquad \left.\frac{c_i(q)}{1-Q^{-1}}\right|_{q_0}=-1 .
\]
All neighbor arguments have the same \(t\)-spectral index.
The long factors specialize to central fundamental fields,
and the short factors form a full orbit. By joint regularity
and Theorem~\ref{cycl-thm:b}, \(P_i(q_0)\) is therefore the
usual product of the corresponding twisted
neighbor $t$-characters. At the short endpoint of \(B_n\)
the initial argument of the two-field product tends to \(\mathrm{i} t^{-1}X\),
which has \(Z_n\) spectral value \(t^{-2}X^2\).
In $G_2$ the long input has twisted color $j=1$ and the neighbor
has twisted color $2$. The short orbit starts at $q^{-2}R$ with
\(R=q^3t^{-1}X\). Its \(Z_2\) spectral value tends to
\(t^{-3}X^3\). The signs in \eqref{cycl-eq:bphase} make
every single long neighbor use the center spectral value
\((-1)^{i-1}t^{-1}X\) of its \(B_n\) long exchange.
These are the prescribed twisted spectral arguments \cite[Section 4.2]{lim-H}.
\end{proof}

\begin{lemma}[The unique pole reaching the regular evaluation point]\label{cycl:lem:arriving}
For the first long-root pair in $B_n$ or $G_2$, the only spectral
divisor through $(q,\xi)=(q_0,1)$ is the simple first pole
$1-\xi/q^{2r}=0$.
\end{lemma}
\begin{proof}
In \(G_2\), the other positive \(t\)-spectral indices in the
long--long pole list \cite[(A.37)]{bp} are four and six.
For $B_n$ we use Lemma~\ref{long-lem:band}. At
$w=q^at^{-2}X$ the two inputs have spectral-index separation
two on the $q=1$ branch. By Lemma~\ref{ord:endpoints}, every
nonhighest dominant contribution has the left factor highest
and just one inverse root of the input color at index one.
Lemma~\ref{ord:first-string} fixes its exact argument.
The contraction in Proposition~\ref{ord:primitive-test} then
requires $a=2d_i=2r$. Any other polar coefficient would have
no dominant term, contrary to Lemma~\ref{ord:two-axes}.
At this positive separation the same argument also excludes the
candidate poles obtained by replacing the spectral ratio by
its reciprocal.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{cycl-thm:exchange}]
By Lemmas~\ref{cycl:lem:neighbor} and~\ref{cycl:lem:arriving},
the only principal part reaching the evaluation point is
\(c_i(q)P_i(q)/(1-\xi/Q)\). We subtract it before evaluating at
$\xi=1$, as in Lemma~\ref{cycl:localization}. This cancels
the sole spectral divisor through $(q_0,1)$. Together with
regularity at the generic point of $q=q_0$, this gives the
regular remainder $R_i(q,\xi)$ of Theorem~\ref{cycl-thm:exchange}.
On the fiber $q=q_0$ its value at
independent spectral arguments is the usual central product of the two
specialized long fields. The principal part vanishes on this
fiber at independent spectral arguments, but its value at \(\xi=1\) tends
to \(-P_i(q_0)\). Restoring that contribution gives
\[
 \mathcal N[T_i(X),T_i(t^{-2}X)]\big|_{q_0}
    =:\!\left.T_i(X)\right|_{q=q_0}
           \left.T_i(t^{-2}X)\right|_{q=q_0}\!:-P_i(q_0).
\]
The twisted \(T\)-system \cite[Theorem 4.2]{lim-H} identifies
this difference with the length-two $t$-character. With
additional fields the same subtraction uses the full generic simple-pole coefficient and the analytic contraction with the external fields.
At \(q_0\) the central fields contract trivially with
the external fields, and the color-\(i\) normalization factor from contractions of highest monomials with root factors also tends to one by \eqref{cycl-eq:j}. This gives
the same specialization with the scalar normalization of
the full product, including the external fields.
\end{proof}

\subsection{The six surviving pairs in type \texorpdfstring{$B_2$}{B2}}
\label{cycl:app:B2-pairs}

In this subsection we check the specialization directly in
the matrix of contractions. The four spinor subsets in $B_2$
have sizes $0,1,1,2$. Lemma~\ref{cycl-lem:spinor-b} therefore
predicts $1^2+2^2+1^2=6$ surviving ordered pairs. Computing
their coefficients at independent arguments lets us see how
a zero and a pole cancel before evaluation.

\begin{lemma}[The specialized short-current pair]\label{cycl:lem:B2-pairs}
The normalized pair of short $B_2$ currents at ratio $q^2$ specializes
to the four diagonal pairs and the two ordered pairs between the middle
monomials. Each surviving pair has coefficient one. Their sum is
$\mathcal C(z)$ in Proposition~\ref{cycl-prop:btwo}.
\end{lemma}
\begin{proof}
The four monomials and the lowering roots in
\eqref{loc:eq:B2-spinor} are ordered from highest to lowest.
The contraction of a negative simple root of color \(j\) against a weight
of color \(j\) is the scalar
\[
 J_j(v)=
 \frac{(1-q^{d_j}tv)(1-q^{-d_j}t^{-1}v)}
 {(1-q^{d_j}t^{-1}v)(1-q^{-d_j}tv)}
 \quad(d_1=2,\ d_2=1).
\]
We start with independent short-current arguments $z_0,w$ and
write $h=w/z_0$. For Proposition~\ref{cycl-prop:btwo} we then
take $R=q^2t^{-1}X$, $z_0=q^{-1}R$, $w=qR$, giving $h=q^2$.
We compute each normalized entry in two steps by bilinearity
of Wick contraction. We contract the left highest weight with the negative
roots on the right, then the negative roots on the left with
the entire right monomial.
At \(h=q^2\) the possible arguments of the long-root fields are \(q^4/t\)
and \(t\). Their factors tend to one.

For the short factors, the notation \(J=J_2\) gives
\[
\begin{aligned}
 A&=J(ht/q), & B&=J(ht/q^3), & C&=J(hq/t),\\
 D&=J(ht^3/q^5),& E&=J(hq^3/t),& F&=J(hq^5/t^3).
\end{aligned}
\]
The short-factor matrix for the four ordered monomials is
\[
 \begin{pmatrix}
 1&A&A&AD\\
 C&1&AB&A\\
 C&1&AB&A\\
 CF&E^{-1}&ABC&1
 \end{pmatrix}.
\]
We first cancel common factors in $AB=J(x)J(q^{-2}x)$, where
$x=ht/q$, and then set $h=q^2$. At this value $A=0$ identically.
As $q\to\mathrm i$ with $t$ generic, $C$ and $E^{-1}$ tend to
zero, while $D$ and $F$ have finite limits. The canceled product
$AB$ satisfies
\[
 \frac{(1-q^2t^2)(1-q^{-2})}
      {(1-q^{-2}t^2)(1-q^2)} \longrightarrow 1 .
\]
Only the four diagonal pairs and the two ordered middle pairs
survive, all with scalar one. The short factors cancel in each
middle pair and form a full orbit or its inverse in each
diagonal pair. Substitution of
$q=\mathrm i$, $z_0=q^{-1}R=\mathrm i\,t^{-1}X$, gives the six
terms of Proposition~\ref{cycl-prop:btwo}. With the orbit signs
of \cite[(2), Section~3.4]{lim-FH} these terms agree individually
with the twisted $t$-character. The short pair thus specializes
to $+\mathcal C_2(z)$. The long-pair coefficient contains the
additional factor $c_1(q)$. Since $c_1(q)/(1-q^{-4})\to-1$,
the divided coefficient in Proposition~\ref{cycl-prop:btwo}
specializes to $-\mathcal C_2(z)$.
\end{proof}

\section{Compatibility of spectral arguments for length-one exchanges on the \texorpdfstring{$t=1$}{t=1} branch}
\label{spec:sec:marks}

In this appendix we ask whether each color and spectral index
can be assigned a single argument that works in every length-one
exchange on the $t=1$ branch. The compatibility equations answer
this question and determine the first-order change forced by a
multiple bond.

Throughout this appendix $k$ is a spectral index. Its presentation
label in Section~\ref{atlas:sec:depth} is $-k$, so the corresponding
weight variable is $Y_{i,-k}$. In a length-one quantum $T$-system
the two inputs of color $i$ have indices $p-d_i,p+d_i$.
The root monomial centered at $p$ specifies the neighboring
indices in the highest monomial of the lower exchange term.
We use the relations of \cite[Theorem~6.8]{FHOO} for consecutive
indices on the chosen chain of color $i$, with
\[
 q_i=q^{d_i},\qquad p_i=q_i/t,\qquad
 M_{ji}=\{-c_{ji}-1,-c_{ji}-3,\ldots,1+c_{ji}\}
 \quad (j\sim i).
\]
Thus the highest monomial of the lower term is the product of
$Y_{j,-(p+\mu)}$ over $j\sim i$ and $\mu\in M_{ji}$. The same
description of the highest monomial applies when a neighboring
factor is the quantum character of a Kirillov--Reshetikhin
module of greater length.

The fundamental operator product in Proposition~\ref{ord:primitive-test}
has inputs \(T_i(A),T_i(B)\), pole \(B=p_i^2A\), and
highest monomial of the lower term
\begin{equation}\label{spec:eq:physical-highest}
       \prod_{j\sim i}\prod_{\mu\in M_{ji}}
                 Y_j(q^\mu p_i A).
\end{equation}
In the normalization determined by the highest input monomials the scalar coefficient
of the lower monomial is
\((q_i^2-1)(t^2-1)/(q_i^2-t^2)\), in the coordinate
$1-B/(p_i^2A)$. The neighboring product is jointly regular at
the indicated arguments. The scalar is nonzero at generic
parameters but vanishes at $t=1$. We therefore compare the
arguments in the rational identity before specialization. The
resulting equations constrain the lifts of the classical arguments.

\subsection{Compatibility of the spectral arguments}

In this subsection we derive the equations for the assigned
arguments from the position of the input pole and the highest
monomial of the lower term. In simply laced type the equations
determine a common spectral grid. On a multiple bond the equations
for the two root lengths impose different ratios.

To each pair $(i,k)$ we assign an argument $Z_{i,k}$ reducing at
$t=1$ to a common multiple of $q^kz$. We call the assignment
\emph{compatible} if every length-one exchange realizes its
input pole and the highest monomial \eqref{spec:eq:physical-highest}
using these same arguments. A regular change of normalization may
multiply this monomial by a nonzero scalar. It still records
each argument with its multiplicity.

\begin{theorem}[Compatibility for the full family of length-one exchanges]\label{spec:thm:marks}
On one connected component of the spectral quiver of an
irreducible finite root system, we require a single argument
$Z_{i,k}$ for each $(i,k)$, both in the inputs and in the highest
monomials of the neighboring products on the $t=1$ branch.

In simply laced type the compatible assignments are precisely
\[
 Z_{i,k}=C\,\bigl(q/t\bigr)^k z ,
\]
where $C$ is a scalar unit at $t=1$, independent of $i,k$
on the chosen component.

In nonsimply laced type no compatible assignment exists at
generic $t$. Two exchanges on a multiple bond already require
the two ratios $q^2$ and $q^2t^{-2}$ for the same pair of
short-root arguments.
\end{theorem}

\begin{proof}
The input pole and the product of highest monomials
\eqref{spec:eq:physical-highest} require
\begin{equation}\label{spec:eq:marks}
 \begin{aligned}
 Z_{i,p+d_i}&=p_i^2 Z_{i,p-d_i},\\
 Z_{j,p+\mu}&=q^\mu p_i Z_{i,p-d_i},
             && j\sim i,\quad \mu\in M_{ji}.
 \end{aligned}
\end{equation}
To see why the second equation holds for each index, we use the fact that the creation-mode exponents of a normally ordered
exponential determine the power sums of its arguments in
each color. This follows from invertibility of the generic
Heisenberg matrix. The Vandermonde pairing then determines
the finite multiset of arguments. The reductions
\(q^{p+\mu}z\), up to the common dilation, distinguish the
indices in the formal neighborhood of $t=1$. Consequently the
unordered product determines the spectral argument at each index,
even for arbitrary unit lifts.

In simply laced type \(M_{ji}=\{0\}\) and \(p_i=q/t\).
The first equation makes $Z_{i,k}/((q/t)^kz)$ constant along each
chain of color $i$. The second identifies these constants on
neighboring chains. Conversely these arguments satisfy
\eqref{spec:eq:marks}, and the formula for the coefficient of the operator product at the pole gives
every specified product of highest monomials on this grid.

On a multiple bond, $L,S$ denote the long and short colors and $r\in\{2,3\}$ is the edge multiplicity.
Then \(d_L=r,d_S=1\), and \(M_{SL}\) contains two
consecutive shifts \(\mu,\mu+2\). The equations at the first pole for the long root give
\begin{equation}\label{spec:eq:long}
        Z_{S,p+\mu+2}/Z_{S,p+\mu}=q^2 .
\end{equation}
The first pole for the short root at these two indices gives
\begin{equation}\label{spec:eq:short}
        Z_{S,p+\mu+2}/Z_{S,p+\mu}=q^2t^{-2}.
\end{equation}
Both indices belong to the chosen short-root chain. Their
difference $2=2d_S$ is the short-root spectral step, so the
full family includes this short-root exchange.
The equations \eqref{spec:eq:long} and \eqref{spec:eq:short}
contradict each other at generic \(t\).
\end{proof}

\subsection{Finite families and first-order changes of arguments}

In this subsection we test whether the pole identities used in
a chart have a common assignment of spectral arguments. The
prescribed quotients are compatible exactly when their products
around all cycles are one. On a multiple bond, the cycle for
two incompatible identities measures the first-order change of
the shared short-root field through its logarithmic derivative.

We form a graph with one vertex for each pair $(i,k)$ in the
prescribed family. Each edge carries the quotient from
\eqref{spec:eq:marks}, and the reverse edge carries its inverse.
In each component we choose a vertex $(i,k)$ and an argument
reducing at $t=1$ to $c q^kz$, with the same dilation factor $c$
for all components. A spanning tree then determines the other
arguments in that component. An extra edge is consistent precisely
when the product of quotients around the cycle it closes is
one. This tests every finite subfamily of an infinite spectral
component.

For the short-root pair in \eqref{spec:eq:long}, the long
exchange gives a two-edge path through the common long input.
The quotient along this path is $q^2$. The short exchange
\eqref{spec:eq:short} supplies the direct edge of quotient
$q^2t^{-2}$. Traversing the path and returning along the direct
edge gives $t^2$.

For $t=\exp(\eta/2)$ we keep the first short-root argument
$Z_1$ fixed. The long-root identity supplies $Z_2=q^2Z_1$
as the second argument, while the short-root identity requires
$t^{-2}Z_2$. We differentiate with respect to the independent
second argument using $D_{Z_2}=Z_2\partial_{Z_2}$ before setting
$Z_2=q^2Z_1$. Since $t^{-2}=e^{-\eta}$, the change is
\begin{equation}\label{spec:eq:retiming}
 \nn{Y_S(Z_1)Y_S(t^{-2}Z_2)}
 -\nn{Y_S(Z_1)Y_S(Z_2)}
 =-\eta\,\nn{Y_S(Z_1)D_{Z_2}Y_S(Z_2)}
     +O(\eta^2).
\end{equation}
The coefficient of $\eta$ is a nonzero derivative of a normally ordered field, linearly
independent of the undifferentiated product of highest monomials at
the two distinct \(q\)-shifted arguments. Thus a scalar change of
normalization cannot absorb this difference.

The obstruction concerns a single assignment shared by both
exchanges. If each chart uses its own arguments,
\eqref{spec:eq:retiming} measures the first-order change in
the shared highest product. For an insertion at an independent
argument the Taylor expansion also differentiates the contractions
with the moving weight factor. As in Lemma~\ref{ex:normal-cov},
this expansion precedes restriction in the common normalization
determined by the highest monomials. Comparisons in more general
charts of universal $q$-Wronskians on the $t=1$ branch must
likewise include changes of argument and normalization.

\section{Expansion of polar coefficients in screened fields in type \texorpdfstring{$E_8$}{E8}}
\label{app:higher-e8}

In this appendix we express the polar coefficients of products
of the prescribed $E_8$ fundamental fields in a fixed family of
screened fields. We construct these fields by taking coefficients
of \emph{nonnegative} powers in the Laurent expansions of other
normalized products. They lift the highest monomials and their
derivatives. The choice of lifts determines the expansion, as
in the three-field calculation of Lemma~\ref{oe:282-integral-lift}
and Proposition~\ref{oe:282-incoming-component}.

We first bound the poles. Theorem~\ref{atlas:thm:operator}
then reconstructs the rational products with independent arguments.
Varying the arguments and subtracting the chosen lifts in
decreasing order of height gives the unique expansion of
Theorem~\ref{e8:thm:triangular}. Finally,
Proposition~\ref{e8:prop:res-integral} gives the divisibility
of each polar coefficient at $q=1$.

For the expansion at $q=1$, screening means the $Q_i^-$ equations
for all $i$. We retain both families when comparing the two
specializations of a polar coefficient.

The vertices are numbered \(1,\ldots,7\) along the chain, with \(8\)
attached to \(3\). With \(s=q/t\), the input
ordered pair \(T_i(A),T_j(s^d A x)\) has local coordinate \(u=1-x\).
We retain the normalizations determined by the contractions of highest monomials of
Section~\ref{ex:higher-ordinary}.

\subsection{The poles of fundamental-field products}
\label{e8:sec:poles}

In this subsection we use adjoint fusion to identify the root
factors that can produce a pole at a dominant normally ordered
monomial. This bounds the pole locations and orders of products
of fundamental fields and determines where the resulting products
are regular.
The inverse Cartan coefficients give candidate multiplicities.
For a bound on the pole order of the full product we also
account for derivatives in the summands. Cancellations among
summands can lower the actual order.

\begin{lemma}\label{e8:lem:pure}
For the prescribed fundamental fields of type $E_8$, the product
$\mathcal N[T_i(A),T_j(B)]$ can have a pole at a finite nonzero
ratio $B/A$ only if $B/A=s^d$ with $d\in\mathbb Z\setminus\{0\}$. A finite
normalized product at independent arguments can have spectral
poles only on the corresponding pair divisors.
\end{lemma}

\begin{proof}
The fundamental fields of Appendix~\ref{sec:fundamental} use
only root arguments at powers of \(s\) times their highest
argument. The relative kernel and its logarithmic derivatives
therefore have binomial divisors at ratios \(q^\alpha s^d\).
If a polar coefficient at such a ratio is nonzero, it is
screened by Lemma~\ref{qsc:principal}. Its maximal-height
normally ordered monomials are dominant on the lattice of the $q=1$ branch by
Lemma~\ref{ord:two-axes}. At \(d=0\), the endpoint argument
of Lemma~\ref{ord:endpoints} leaves only the highest product,
whose normalized coefficient has no pole.

For \(d>0\), \(A\) precedes \(B\) in the spectral
order on the $q=1$ branch, so the endpoint argument forces the earlier field
\(T_i(A)\) to contribute its highest term.
By Lemma~\ref{fund:inverse-root-derivatives}, we can expand
\(T_j(B)\) in inverse roots and their derivatives. An inverse
root at $w$ contracts with the earlier weight at $A$ by
$J(w/A)$ in the matching color and by one otherwise.
Differentiating an inverse root differentiates its full contraction.
For one derivative the product rule gives $D_wJ(w/A)$ times the
normally ordered factor and $J(w/A)$ times its derivative.
In particular $J\,D\log J=DJ$ is regular at a zero of $J$.
The same product rule at every order gives factors $D_w^bJ(w/A)$
with possible poles only at $w/A=s^{\pm1}$.
Since every root argument differs from \(B\) by a power of $s$,
the dominant monomials have no pole at $q^\alpha s^d$ with
$\alpha\ne0$. Taylor expansion preserves their exponentials
at the selected arguments. Thus a nonzero maximal-height
component of a polar coefficient at such a ratio is impossible.
Reversing the two independent inputs inverts the ratio
and treats \(d<0\), by the rational reciprocity of
\eqref{quant:relprod}. Proposition~\ref{p:wick} gives pair
divisors for a longer product. Lemma~\ref{ex:context-regular}
cancels the excluded divisors with the remaining arguments
independent.
\end{proof}

For the order estimate we reverse the orientation of
Appendix~\ref{oe:triangle}. At $B_0=s^{-N}A$ with $N>0$, the
right input is earlier in spectral order. We count lowering
indices from $A$, so an inverse root with lowering index $k$
has center $s^{-k}A$. We write $m_i$ for the largest derivative
order on a single inverse-root factor in the expansion of $T_i$
in Lemma~\ref{fund:inverse-root-derivatives}, taking $m_i=0$
in the absence of derivatives.

\begin{lemma}[The singular factor at a dominant normally ordered monomial]
\label{e8:lem:active-root}
For an input ordered pair $T_i(A),T_j(B)$ of type $E_8$, the
candidate ratio is \(B_0/A=s^{-N}\), with \(N>0\).
In a dominant nonhighest normally ordered monomial at \(B=B_0\), the right
input contributes its highest term. The only inverse-root
factor that can have a singular contraction with it is the
unique root in the left input of color $j$ at $w=sB_0$.
In the local coordinate $u=1-B/B_0$ its simple-pole scalar is
\[
 \gamma=[u^{-1}]J(s^{-1}(1-u))=-c,\qquad
 c=\frac{(q^2-1)(t^2-1)}{q^2-t^2}.
\]
If that inverse-root factor occurs as \(D_w^a(A_j(w)^{-1})\),
where \(D_w=w\partial_w\),
the singular contraction has pole order at most $a+1$.
When all $a$ derivatives act on the contraction its top
scalar is $(-1)^a a!\gamma$.
Consequently the full pair has pole order at most $m_i+1$ at
$B/A=s^{-N}$ and at most $m_j+1$ at $B/A=s^N$.
\end{lemma}

\begin{proof}
The argument $s^{-k}A$ has lowering index $k$.
The two highest weight factors have indices $0$ and $N$,
respectively. At index $k$ an inverse root has negative
weight factors of its own color at $k-1$ and $k+1$, and its
positive neighbors have index \(k\). The root multiplicities
at the arguments \(s^{-k}A\) are nonnegative because these
arguments remain distinct at \(t=1\).
By Proposition~\ref{qsc:primitives}, each
center from the left input has index at least $1$, and each
center from the right has index at least $N+1$. At the greatest
endpoint of a nonempty root array all contributions from roots
are negative. Only the input at $N$ can cancel them, so this
endpoint must be $N$. This excludes every root from the right
input. Since the right highest term supplies just one weight
factor of color $j$ at $N$, exactly one root reaches $N$.
It has color $j$ and center $N-1$.

In the product normalized by the contractions of highest monomials, reciprocity writes the
contraction of a left inverse root of color $j$ with the
right highest as $J(B/w)$. Other colors contribute one.
For $w=s^{-k}A$ the ratio at the pole is $s^{k-N}$,
which can equal $s^{\pm1}$ only at $k=N-1$ among the
allowed centers. Lemma~\ref{fund:inverse-root-derivatives}
permits derivatives on the individual inverse-root factors.
For differentiation in $w$ at fixed $B$ we first use
$\widetilde u=1-sB/w$. This becomes $u$ when $w=sB_0$.
On the singular scalar factor we have
\[
 D_w=(1-\widetilde u)\partial_{\widetilde u},\qquad
 D_w^a\bigl(\gamma\widetilde u^{-1}+O(1)\bigr)
 =(-1)^a a!\gamma\widetilde u^{-a-1}+O(\widetilde u^{-a}).
\]
All terms with fewer derivatives on this scalar have
smaller pole order. Differentiations of the normally ordered fields
preserve their normally ordered monomials at the pole.
A pole of order greater than $m_i+1$ would give a polar
coefficient with a dominant maximal-height term by
Lemma~\ref{ord:two-axes}, contrary to this estimate.
Reversing the pair and changing the coordinate by reciprocity
gives the bound at positive separation.
\end{proof}

The pole in the adjoint product at $B/A=s^{-12}$ in
Appendix~\ref{sec:fundamental} illustrates the index in this
rule. In the Bourbaki numbering used in that appendix, the left
normally ordered monomial $Y_1(s^{-6}A)/Y_8(s^{-12}A)$ meets the right highest weight factor
$Y_8(s^{-12}A)$, and the left roots of color eight have centers
at lowering indices $1$ and $11$. For $r=B/A$ their factors
are $S(r)$ and $S(s^{10}r)$, where $S(r)=J(sr)$. At
$r=s^{-12}(1-u)$ the first factor is regular and the second
is $J(s^{-1}(1-u))$. Thus the singular factor has center
$s^{-11}A=sB_0$ and coefficient
$\gamma=-(1-q^2)(1-t^{-2})/(1-s^2)$ in $u^{-1}$.

To compute an individual coefficient, we use the finite scalar
recursion of Appendix~\ref{app:fundamental-residues} with the
root factor responsible for the pole and the derivative signs just determined. We sum all
contributions to each dominant exponential before comparing its
logarithmic derivative polynomial. The projection onto dominant terms in Lemma~\ref{qsc:dominant} then determines the complete screened
coefficient without a prescribed list of resulting fields.

\subsection{Finite expansion in the chosen screened lifts}
\label{e8:sec:triangular}

In this subsection we construct the finite rational expansion in
the prescribed fields on the exact \(s\)-lattice. Taylor
coefficients at independent spectral arguments recover the operator germ.
Laurent coefficients along a specified one-parameter variation of
the arguments then lift the highest symbols at
the lattice arguments. Subtracting these lifts lowers the integral
height of the finite weight at each step, so the procedure
terminates.

Near $q=1$ we keep \(s\) fixed and write \(q=e^{\hbar/2}\),
\(t=e^{\hbar/2}/s\). The inverse change of variables
\(s=q/t\) preserves the uniformizer \(q-1\) in the formal
ring of Section~\ref{sec:reconstruction}. Consequently
the positions \(s^k A\) remain distinct on the special fiber.
We use this lattice for the normalized fundamental fields
and vary their arguments independently.

\subsubsection{Regular configurations and rational reconstruction}
\label{e8:sec:height}

In this subsubsection we separate the spectral indices of a finite
list of fields to find a regular configuration. Its Taylor data
recover the rational scalar tests and the operator germ. Only then
do we restrict the arguments to the desired lattice positions, which
may lie on a pole.

For a list of fields with color and spectral-index labels \((i_a,k_a)\), the arguments are
\begin{equation}\label{e8:eq:height}
 Z_a=s^{k_a}A\,x^{k_a}y_a e^{b_a v_0},\qquad x=q^{-2}
 \quad\text{at the regular spectral configuration}.
\end{equation}
In Section~\ref{ex:higher-ordinary} the powers $x^{a-1}$ separate
the occurrences. Here we can use $x^{k_a}$ because equal indices
already give a regular ratio. The $y_a$ vary independently near
one, even at repeated indices. The variable $v_0$ specifies
the final variation along a direction with generic distinct
entries $b_a$. Polynomial dependence on these entries will
separate the derivatives at the individual arguments.
At \(y_a=1\)
and \(v_0=0\) the ratio of arguments at distinct spectral indices carries a
nontrivial power of \(q^2\). It avoids all ratios that are powers of \(s\)
because \(q^2,s\) are algebraically independent. Arguments at equal
spectral indices give ratio one, which is regular by
Lemma~\ref{e8:lem:pure}. By Lemma~\ref{ex:context-regular} the
full product is jointly regular at this configuration over
$\mathbb C(q,s)$. At $q=1$ the reconstruction point $x=q^{-2}$
becomes $x=1$. Integrality of the lifts will follow separately
by clearing the actual pair divisors with $s$ fixed.

For finite reconstruction, the coefficient field of the original product
contains \(A,q,s\), the independent argument variables
\(y_a\), the direction parameters \(b_a\), and all additional
input scales \(\boldsymbol Z_{\rm ext}\). The auxiliary test roots have
fresh scales \(\boldsymbol Z_{\rm test}\) algebraically
independent over this field and the varying input
coordinates. For the union of the candidate supports and
derivative lists, Theorem~\ref{marked:thm:probes} gives $N(J+1)$
scalar tests, where $N$ bounds the number of monomials and $J$
the total polynomial degree in the derivative variables.
With the $y_a$ independent, Proposition~\ref{marked:prop:interp}
gives a common clearing polynomial and a degree bound $M$ in $x$
for the cleared tests. Taylor coefficients through degree $M$
at $x=q^{-2}$ recover each cleared polynomial. Division by the
clearing polynomial recovers the rational test.

Over the function field of the original product,
Theorem~\ref{marked:thm:probes} recovers the full normal
symbol with the arguments still independent. We sum the terms
over a common denominator before restricting. We then put $x=1$
and $y_a=1$ for all $a$, retaining $e^{b_av_0}$ in each argument.
The prescribed direction now gives a Laurent expansion in $v_0$,
even at an intersection of pole divisors. For a pole
bound \(m\), the coefficient \([v_0^j]\) is zero for \(j<-m\).
For \(j\ge-m\) it requires Taylor coefficients only through
order \(m+j\) after clearing the pole.
Lemma~\ref{marked:lem:physical-coefficients} identifies its
tests with the same coefficient operations on the reconstructed
tests. The auxiliary test roots stay independent of the chosen
direction. Coincident input arguments are combined only in the
target normal symbol, as in Lemma~\ref{marked:lem:physical-base}.

Reconstruction of the normal symbol before restriction preserves the root
derivatives, all
rational scalar factors, and the highest-weight derivative
components expressed through Bell polynomials. It determines each polar
coefficient, including those receiving contributions from
several exponent arrays, and it retains all prescribed
insertions and the normalization of the original product.

\subsubsection{Lifts of highest symbols and triangular subtraction}

In this subsubsection directional derivatives distinguish the highest
symbols of products with repeated labels. Their lifts can be
subtracted in decreasing finite-weight height. We also check
integrality, which allows the same finite procedure over the
local coefficient ring for the $q=1$ branch.

\textbf{Highest symbols from Bell polynomials.} The lifts and
polarization choices are those fixed before
Proposition~\ref{ex:high-equality}. The height of a finite weight
is measured by an integral positive multiple of its pairing with
$\rho^\vee$. A dominant exponent array $H$ with $\ell$
occurrences $(i_a,k_a)$ determines the highest monomial
$Y_H=\prod_{a=1}^{\ell}Y_{i_a}(s^{k_a}A)$. At a label $(i,k)$
of multiplicity $m_{i,k}$ the allowed symbols are products of
at most $m_{i,k}$ Bell polynomials $D^rY/Y$, $r>0$, including
the empty product. Here $Y=Y_i(s^k A)$ and the positive
derivative orders form an unordered list. Products over distinct
labels span the space $\mathcal B_H$ of highest derivative
symbols. We read off their coefficients after dividing the
component at $H$ by $Y_H$.

The normalized product for $H$ along a direction $\boldsymbol b$ is
\begin{equation}\label{e8:eq:directional-product}
 \mathcal N_{H,\boldsymbol b}(v_0)
 =\mathcal N\bigl[T_{i_1}(s^{k_1}Ae^{b_1v_0}),\ldots,
                  T_{i_\ell}(s^{k_\ell}Ae^{b_\ell v_0})\bigr].
\end{equation}
The entries of $\boldsymbol b$ are generic and distinct.
The highest component of the product
is regular at $v_0=0$, whereas lower components can have poles.
The notation $[v_0^j]\mathcal N_{H,\boldsymbol b}$ therefore
means a Laurent coefficient of the entire product, with the
contractions between its highest monomials retained in the normalization.

\begin{lemma}[Lifting highest symbols by Laurent coefficients along one-parameter variations]
\label{e8:lem:polarized-lifts}
Each basis symbol in $\mathcal B_H$ has a lift that is a finite
linear combination of coefficients
$[v_0^j]\mathcal N_{H,\boldsymbol b}$ with $j\geq0$
and fixed generic rational directions $\boldsymbol b$.
Its highest component is the specified symbol times $Y_H$.
All other normally ordered components have strictly smaller
finite weight. These highest components are linearly independent.
\end{lemma}
\begin{proof}
The regular highest component of
\eqref{e8:eq:directional-product} is
$:\!\prod_aY_{i_a}(s^{k_a}Ae^{b_av_0})\!:$.
Its coefficient of $v_0^j$ is
\[
 \frac{1}{j!}\left(\sum_ab_aD_a\right)^jY_H.
\]
This homogeneous polynomial in the direction parameters has
as its coefficients the individual argument derivatives of
total order $j$, up to nonzero factorials. Evaluation at generic
distinct directions spans these coefficients. Indeed, a linear
functional vanishing on all such evaluations annihilates a
polynomial on a Zariski dense set and hence annihilates every
coefficient. The same argument works with rational directions,
and finite dimensionality gives a finite choice.

At a label repeated $m$ times, the derivatives give precisely
the products of at most $m$ Bell polynomials. Each $D^rY/Y$
equals $D^r\log Y$ plus a polynomial in logarithmic derivatives
of smaller order. This triangular substitution has diagonal
one, so the products indexed by unordered lists of positive
derivative orders are linearly independent.

The finite scalar combination producing a chosen highest symbol
is now applied to the full Laurent coefficients in
\eqref{e8:eq:directional-product}. A pole of order at most $M$
requires numerator derivatives only through order $j+M$ to
compute its coefficient of $v_0^j$. The uniform finite pole
bound therefore makes every resulting lift a finite normal
expression. Every nonhighest term contains a nonempty
collection of inverse roots, so its finite weight is strictly
smaller than that of $Y_H$. Differentiation and extraction of Laurent coefficients preserve that finite weight. The chosen combination
has the stated highest component, and these components
distinguish every finite linear combination of the lifts.
\end{proof}

For example, for two occurrences of the same $Y$ at one argument
the second Taylor coefficient of the highest product is
\[
 \frac{b_1^2+b_2^2}{2}\nn{Y D^2Y}+b_1b_2\nn{(DY)^2}.
\]
The directions $(1,2)$ and $(1,3)$ give a coefficient matrix of
determinant $-5/2$. Thus we can isolate either highest symbol.
Applying the same linear combinations to the Laurent coefficients
of the full products supplies the corresponding lifts.
\Needspace{6\baselineskip}
\begin{lemma}[Integral screened lifts]
\label{e8:lem:integral-lifts}
The lifts in Lemma~\ref{e8:lem:polarized-lifts} can be chosen
integral at $q=1$. They intertwine all $Q_i^-$ and reduce
to the differential monomials obtained by varying the arguments independently in the classical
fundamental fields.
\end{lemma}

\begin{proof}
The arguments of the prescribed fundamental fields remain independent while the
finite pair divisors are cleared from their normalized product, with
the orders supplied by its finite Wick denominators.
Lemma~\ref{e8:lem:pure} places these divisors at ratios that are powers of
$s$. A divisor canceled in a pair of prescribed fundamental fields stays
canceled with independent insertions, by
Lemma~\ref{ex:context-regular}. With $s$ fixed, the clearing
factor is independent of the uniformizer for the $q=1$ branch.
In simply laced type the change $(q,t)\mapsto(t^{-1},q^{-1})$
fixes $s$ and preserves the prescribed constructions, as in the
proof of Proposition~\ref{mq:raw}. Thus the original $T_i$ are
regular at $q=1$ with the required classical reductions. With
arguments independent, Proposition~\ref{p:wick} gives the product
of these reductions.

On our variation, a normalized divisor meeting the target becomes
\[
 1-\exp((b_a-b_b)v_0)=-(b_a-b_b)v_0+O(v_0^2).
\]
Its linear coefficient is a unit independent of the uniformizer.
Divisors missing the target are already units. We choose the
distinct rational directions and the polarization coefficients
independently of the uniformizer. Extraction of Laurent coefficients and finite linear combinations
with these polarization coefficients therefore preserve integrality.
The classical product at independent spectral arguments is regular in the
argument-variation variables, so reduction gives the asserted
differential monomial obtained by varying the arguments independently. Finally the extraction
is performed on the entire screened product. The
finite-energy coefficient argument of
Lemma~\ref{atlas:lem:extract} proves that its result is
screened.
\end{proof}

\begin{lemma}[Rationality of the leading subtraction]
\label{e8:lem:rational-leading}
We consider a nonzero $Q^-$-screened finite normally ordered
expression \(U\) with rational coefficients and logarithmic
derivatives. All spectral arguments in \(U\) have the form
\(s^kA\), \(k\in\Z\), with \(s=q/t\).
The number $h_0$ denotes the largest height among its finite weights. Its height-$h_0$ component is a finite
rational linear combination of the highest symbols in
the spaces $Y_H\mathcal B_H$. If $U$ is integral at
$q=1$, the coefficients of this combination
are integral there.
\end{lemma}

\begin{proof}
Multiplication by a scalar power of the uniformizer makes
$U$ integral. Lemma~\ref{mq:faithjets} expresses its
reduction as a finite differential polynomial in the classical
fundamental fields. If the greatest height of its monomials
exceeded $h_0$, independence of the highest-weight derivative symbols expressed through Bell polynomials
would produce a nonzero component of that height in the
reduction. Thus every monomial has height at most $h_0$.
Subtracting the corresponding integral lifts leaves a multiple
of the uniformizer. The quotient is again screened, uses only
arguments \(s^kA\) and has height at most \(h_0\).

We repeat this subtraction at successive parameter orders.
A zero reduction requires no lift at that step.
Only finitely many products of Bell polynomials enter at height
$h_0$. Indeed, each lift of this height contributes only its
specified highest symbol there. For the finitely many exponentials
in the original component, the inverse triangular substitution
expresses the logarithmic derivatives as polynomials in Bell
symbols of at most the same order.

In the resulting finite-dimensional space we pass to the
quotient by the span of the allowed highest symbols
$Y_H\mathcal B_H$ occurring in this calculation. Their expressions
in logarithmic derivatives are independent of the uniformizer.
Every Taylor coefficient in the quotient vanishes by the
successive subtractions. Injectivity of rational expansion
forces the quotient class to be zero. The change to Bell
polynomials has constant coefficients and diagonal one, so the
resulting rational coefficients are integral whenever the
original component is integral.
\end{proof}

\Needspace{12\baselineskip}
\begin{theorem}[Expansion in prescribed screened fields]\label{e8:thm:triangular}
In type $E_8$ we consider a finite rational normally ordered
expression $U$ in Miura weights at $s^k A$, $k\in\mathbb Z$,
and their logarithmic derivatives, with $s=q/t$. We assume
that $U$ intertwines all $Q_i^-$. For every dominant array $H$
and each Bell basis symbol $B\in\mathcal B_H$, we choose one
integral lift $W_{H,B}$ of $Y_HB$ as in
Lemmas~\ref{e8:lem:polarized-lifts} and~\ref{e8:lem:integral-lifts}.
\begin{enumerate}
\item \textbf{Expansion in the chosen lifts.}
There is a unique finite expansion
\[
 U=\sum_{H,B}a_{H,B}W_{H,B}.
\]
Its coefficients are rational and are integral at $q=1$ whenever
$U$ is integral there. Each lift is a finite linear combination of
coefficients $[v_0^n]\mathcal N_{H,\boldsymbol b}(v_0)$ in
\eqref{e8:eq:directional-product}, with $n\ge0$ and fixed
generic rational directions $\boldsymbol b$.

\item \textbf{Recovery of a lift.}
For each prescribed lift, finite Taylor data at the regular
configuration \eqref{e8:eq:height} determine the rational
product with independent arguments. Restricting along the
chosen directions at the target and extracting the indicated
Laurent coefficients recovers the lift.

\item \textbf{Application to poles.}
For products of the prescribed fundamental currents on the
$E_8$ lattice, this procedure determines all polar coefficients
at each pole from regular operator germs. At an intersection
of divisors we use the specified variation. With insertions at
independent spectral arguments the computation includes the
cross contractions in the normalization of the original product.
\end{enumerate}
\end{theorem}

\begin{proof}
By Lemma~\ref{e8:lem:rational-leading}, the largest-height
component of $U$ is a finite rational combination of
the prescribed highest symbols. Subtraction of the
corresponding lifts from
Lemmas~\ref{e8:lem:polarized-lifts} and
\ref{e8:lem:integral-lifts} gives an expression that is
screened and has strictly smaller largest height. The support at
lower heights may increase, but each subtraction is finite.
A nonzero screened remainder supported entirely at negative heights
is impossible, since its first nonzero classical coefficient would
have a dominant highest component. Since the height is integral, the
successive subtractions terminate. The independence of the Bell
monomials at each height gives uniqueness of the coefficients
$a_{H,B}$ for the chosen lifts. Integrality at each step follows
from Lemmas~\ref{e8:lem:integral-lifts} and~\ref{e8:lem:rational-leading}.

Different combinations of Laurent coefficients can represent
the same lift. For instance, replacing $\boldsymbol b$ by
$2\boldsymbol b$ in \eqref{e8:eq:directional-product} multiplies
the coefficient of $v_0^n$ by $2^n$.

The spectral arguments in \eqref{e8:eq:height} are jointly regular.
Theorem~\ref{atlas:thm:operator} reconstructs the rational germ
with all arguments independent from finite Taylor data at that
configuration. Restriction to the specified generic direction
at the target then gives each chosen Laurent coefficient.
In the principal-part coefficients of the prescribed fundamental
fields all spectral arguments have the form \(s^kA\), \(k\in\Z\),
already before specialization. Indeed, the shifts in these fields
and the ratios at their possible poles are powers of \(s\).
For insertions at independent spectral arguments, \eqref{frm:eq:mixed-transport}
uses the contractions of the actual input and output symbols. The product rule
\eqref{marked:eq:change} differentiates the complete germ,
including the contractions with those insertions, before the
specified Laurent coefficient is extracted. This proves the
application to every pole in the retained normalization of the original product.
\end{proof}

\subsection{Divisibility of individual pole coefficients at \texorpdfstring{$q=1$}{q=1}}
\label{e8:sec:integral}

In this subsection we compare the individual coefficients of a
multiple pole in the scaled coordinate for the $q=1$ branch before specializing
to \(q=1\). Each coefficient has the divisibility by the
uniformizer needed to recover the normally ordered derivative
terms over the integral ring.

\Needspace{6\baselineskip}
\begin{proposition}\label{e8:prop:res-integral}
Near a generic point of \(q=1\), \(s=q/t\) is fixed and
\(q=e^{\hbar/2}\), \(t=e^{\hbar/2}/s\).
At a pole \(B/A=s^d\) of the normalized product
\(\mathcal N[T_i(A),T_j(B)]\) of the prescribed \(E_8\)
fundamental fields, we use the coordinates \(x=B/(s^d A)\) and
\(u=1-x\). For every \(r\ge1\) the coefficient \(P_r\)
of \(u^{-r}\) is divisible by \(\hbar^r\) in the
integral completion of the normal-symbol space of
Definition~\ref{qsc:fieldclass}. The same divisibility holds
with integral insertions at independent spectral arguments if
their normalized cross contractions are regular in $u$ and
integral at $q=1$. The highest monomials of all inputs determine
the normalization throughout.
\end{proposition}

\begin{proof}
We keep \(s\) fixed and set \(x=e^{\hbar \xi}\). At each fixed
relative index we count the vanishing factors in the numerator
and denominator of the scalar contraction after removing the
highest-monomial contraction. The two counts agree, with
multiplicities. For a root--weight factor this follows from
\[
   \frac{(1-q^2s^{k-1}x)(1-q^{-2}s^{k+1}x)}
        {(1-s^{k-1}x)(1-s^{k+1}x)}.
\]
At \(k=1\) the first numerator and denominator factors vanish
to first order, and at \(k=-1\) the second factors do so.
For the other indices all four factors are units. The same
count applies to root--root contractions after expanding the
second root as a weight monomial. Thus the relative contractions
are integral in the scaled coordinate over the coefficient ring for the $q=1$ branch
with affine poles in \(\xi\) allowed.

By Lemma~\ref{ex:ordinary-derivative-weights}, a product of
logarithmic root derivatives of total order $J$ has coefficient
in $\hbar^J R_-$. The prescribed inputs are therefore integral
polynomials in the scaled derivatives $\hbar^bD^b\log A_l$.
Holding $s$ fixed preserves the estimate, since $t=q/s$ gives
an invertible change of parameter at the generic divisor.
On a moving contraction $\hbar D$ acts as $\partial_\xi$,
and Taylor differentiation of a moving normally ordered
exponential in $\xi$ contributes $\hbar D$. These operations
preserve integrality.

The normalized pair thus has integral Laurent coefficients at
$\xi=0$. Regular integral cross contractions with independent
insertions preserve this property. Since
\[
            u=-\hbar\xi\,\frac{e^{\hbar\xi}-1}{\hbar\xi},
\]
the coordinate change on the full list of polar coefficients is
triangular in pole order. Its diagonal at order $r$ is
$(-1)^r\hbar^{-r}$. For example, if $W$ denotes the product
in the scaled coordinate at a pole of order two, then
\[
 [\xi^{-2}]W=\hbar^{-2}P_2,\qquad
 [\xi^{-1}]W=-\hbar^{-1}P_1-\hbar^{-1}P_2 .
\]
Integrality first gives $\hbar^2\mid P_2$, then $\hbar\mid P_1$.
In general each contribution from order $j>r$ is a constant
multiple of $\hbar^{j-r}(\hbar^{-j}P_j)$. Descending from the
maximal order proves integrality of $\hbar^{-r}P_r$.
\end{proof}

\section{The 52 adjoint tuples for the fifth-order pole in type \texorpdfstring{$E_8$}{E8}}
\label{app:e8-exact-data}

In this appendix we list the $52$ adjoint tuples of internal
pole order eight. They are the only candidates for the fifth-order
coefficient in Theorem~\ref{oe:gap-ten-exact-order}.
The tables give the monomials and the rational weights used
in Lemma~\ref{oe:gap-ten-certificate}. We keep its numbering.
The adjoint terms are from
node \(7\) and the branching node is \(3\), corresponding to
\(8\) and \(4\) in Section~\ref{gen:sec:fundamental-generation}.

As in Appendix~\ref{oe:triangle}, we set \(s=q/t\) and use
\(Y_{i,r}=Y_i(s^rZ)\), \(J_r=J(s^r)\), and
\(c=(q^2-1)(t^2-1)/(q^2-t^2)\). An entry \(Y_{i,-r}\), with
\(r\ge0\), has nonnegative lowering index \(r\) relative
to \(Z\). The monomial
\(m_j(z)\) is obtained from its displayed value \(m_j(Z)\)
by replacing \(Z\) by \(z\). A tuple
\((j_0,\ldots,j_4)\) refers to the five adjoint terms
\[
 m_{j_a}(z_a),\qquad
 z_a=s^{14-2a}xZ(1+\epsilon)^a,\qquad 0\le a\le4,
\]
in the fusion curve of \eqref{oe:five-adjoint-limit}.
The column \(a\) identifies the term containing the inverse root
that produces the pole. The column \(w\) is its rational leading factor in
\eqref{oe:finite-leading-weight}.
The internal order eight refers to the pole of an individual
tuple in \(\epsilon\). The clearing factor \(\epsilon^4\) leaves
four Taylor degrees, which can raise the external simple pole
to order five in $u$. A tuple with position $a$ and weight $w$
contributes $wa^4$ to the final sum. The two tuples at $a=0$
belong in the enumeration although they contribute zero to this
fourth moment.

\begin{lemma}[The leading adjoint tuples]
\label{oe:expanded-leading-certificate}
The $52$ tuples use exactly $30$ adjoint monomials. Their
counts and sums of weights by position are
\[
\begin{array}{c|ccccc}
 a&0&1&2&3&4\\ \hline
 \text{number of tuples}&2&10&12&15&13\\
 \sum w&1/24&-1/6&1/4&-1/6&1/24
\end{array}
\]
The first table lists the monomials relative to a single argument.
\begingroup\small\renewcommand{\arraystretch}{1.45}
\begin{longtable}{c l @{\qquad} c l}
$j$ & $m_j(Z)$ & $j$ & $m_j(Z)$\\ \hline
\endhead
1 & $\frac{Y_{6,-1}}{Y_{7,-2}}$ & 2 & $\frac{Y_{5,-2}}{Y_{6,-3}}$\\
3 & $\frac{Y_{4,-3}}{Y_{5,-4}}$ & 4 & $\frac{Y_{3,-4}}{Y_{4,-5}}$\\
5 & $\frac{Y_{2,-5}Y_{8,-5}}{Y_{3,-6}}$ & 6 & $\frac{Y_{1,-6}Y_{8,-5}}{Y_{2,-7}}$\\
7 & $\frac{Y_{2,-5}}{Y_{8,-7}}$ & 8 & $\frac{Y_{8,-5}}{Y_{1,-8}}$\\
9 & $\frac{Y_{1,-6}Y_{3,-6}}{Y_{2,-7}Y_{8,-7}}$ & 10 & $\frac{Y_{3,-6}}{Y_{1,-8}Y_{8,-7}}$\\
11 & $\frac{Y_{1,-6}Y_{4,-7}}{Y_{3,-8}}$ & 12 & $\frac{Y_{2,-7}Y_{4,-7}}{Y_{1,-8}Y_{3,-8}}$\\
13 & $\frac{Y_{4,-7}}{Y_{2,-9}}$ & 14 & $\frac{Y_{2,-7}Y_{5,-8}}{Y_{1,-8}Y_{4,-9}}$\\
15 & $\frac{Y_{3,-8}Y_{5,-8}}{Y_{2,-9}Y_{4,-9}}$ & 16 & $\frac{Y_{5,-8}Y_{8,-9}}{Y_{3,-10}}$\\
17 & $\frac{Y_{3,-8}Y_{6,-9}}{Y_{2,-9}Y_{5,-10}}$ & 18 & $\frac{Y_{4,-9}Y_{6,-9}Y_{8,-9}}{Y_{3,-10}Y_{5,-10}}$\\
19 & $\frac{Y_{5,-8}}{Y_{8,-11}}$ & 20 & $\frac{Y_{6,-9}Y_{8,-9}}{Y_{4,-11}}$\\
21 & $\frac{Y_{4,-9}Y_{7,-10}Y_{8,-9}}{Y_{3,-10}Y_{6,-11}}$ & 22 & $\frac{Y_{4,-9}Y_{6,-9}}{Y_{5,-10}Y_{8,-11}}$\\
23 & $\frac{Y_{5,-10}Y_{7,-10}Y_{8,-9}}{Y_{4,-11}Y_{6,-11}}$ & 24 & $\frac{Y_{4,-9}Y_{7,-10}}{Y_{6,-11}Y_{8,-11}}$\\
25 & $\frac{Y_{7,-10}Y_{8,-9}}{Y_{5,-12}}$ & 26 & $\frac{Y_{2,-11}Y_{6,-9}}{Y_{3,-12}}$\\
27 & $\frac{Y_{1,-12}Y_{6,-9}}{Y_{2,-13}}$ & 28 & $\frac{Y_{1,-12}Y_{5,-10}Y_{7,-10}}{Y_{2,-13}Y_{6,-11}}$\\
29 & $\frac{Y_{2,-11}Y_{7,-10}}{Y_{4,-13}}$ & 30 & $\frac{Y_{1,-12}Y_{7,-10}Y_{8,-13}}{Y_{3,-14}}$\\
\end{longtable}
\endgroup
The second table gives the tuples in order of starting indices
$14,12,10,8,6$, with their positions and rational weights.
\begingroup\small\renewcommand{\arraystretch}{1.4}
\begin{longtable}{c c r @{\qquad} c c r}
$(j_0,j_1,j_2,j_3,j_4)$ & $a$ & $w$ & $(j_0,j_1,j_2,j_3,j_4)$ & $a$ & $w$\\ \hline
\endhead
$(28,26,8,3,1)$ & 1 & $-\frac{1}{24}$ & $(30,19,8,3,1)$ & 0 & $\frac{1}{16}$\\
$(27,26,8,3,2)$ & 1 & $-\frac{1}{72}$ & $(27,19,8,3,5)$ & 4 & $-\frac{1}{144}$\\
$(24,26,8,6,1)$ & 1 & $-\frac{1}{48}$ & $(22,26,8,6,2)$ & 1 & $-\frac{1}{144}$\\
$(22,19,8,6,5)$ & 4 & $\frac{1}{36}$ & $(30,13,8,7,1)$ & 0 & $-\frac{1}{48}$\\
$(27,13,8,7,5)$ & 4 & $\frac{1}{48}$ & $(22,16,8,9,5)$ & 4 & $-\frac{1}{4}$\\
$(26,13,8,9,5)$ & 4 & $\frac{1}{6}$ & $(24,20,8,11,1)$ & 3 & $\frac{1}{16}$\\
$(29,13,8,11,1)$ & 3 & $-\frac{1}{24}$ & $(22,20,8,11,2)$ & 3 & $\frac{1}{48}$\\
$(22,16,8,11,4)$ & 3 & $\frac{1}{6}$ & $(26,13,8,11,4)$ & 3 & $-\frac{1}{8}$\\
$(21,26,10,6,1)$ & 1 & $\frac{1}{16}$ & $(18,26,10,6,2)$ & 1 & $\frac{1}{48}$\\
$(18,19,10,6,5)$ & 4 & $-\frac{1}{12}$ & $(18,16,10,9,5)$ & 4 & $-\frac{1}{4}$\\
$(21,20,10,11,1)$ & 3 & $\frac{1}{16}$ & $(18,20,10,11,2)$ & 3 & $\frac{1}{48}$\\
$(18,16,10,11,4)$ & 3 & $\frac{1}{6}$ & $(18,15,12,9,5)$ & 4 & $1$\\
$(20,13,12,9,5)$ & 4 & $-\frac{1}{2}$ & $(18,15,12,11,4)$ & 3 & $-\frac{1}{2}$\\
$(20,13,12,11,4)$ & 3 & $\frac{1}{4}$ & $(23,26,13,3,1)$ & 1 & $-\frac{1}{24}$\\
$(20,26,13,3,2)$ & 1 & $-\frac{1}{72}$ & $(20,19,13,3,5)$ & 4 & $\frac{1}{72}$\\
$(21,26,13,4,1)$ & 1 & $-\frac{1}{12}$ & $(18,26,13,4,2)$ & 1 & $-\frac{1}{36}$\\
$(18,19,13,4,5)$ & 4 & $\frac{1}{36}$ & $(18,15,13,7,5)$ & 4 & $-\frac{1}{4}$\\
$(20,13,13,7,5)$ & 4 & $\frac{1}{8}$ & $(21,17,14,11,1)$ & 3 & $-\frac{1}{4}$\\
$(25,13,14,11,1)$ & 3 & $\frac{1}{8}$ & $(18,17,14,11,2)$ & 3 & $-\frac{1}{12}$\\
$(18,15,14,11,3)$ & 3 & $-\frac{1}{6}$ & $(20,13,14,11,3)$ & 3 & $\frac{1}{8}$\\
$(23,22,16,3,1)$ & 2 & $\frac{1}{12}$ & $(25,19,16,3,1)$ & 2 & $-\frac{1}{16}$\\
$(20,22,16,3,2)$ & 2 & $\frac{1}{36}$ & $(20,19,16,3,3)$ & 2 & $-\frac{1}{144}$\\
$(21,22,16,4,1)$ & 2 & $\frac{1}{24}$ & $(18,22,16,4,2)$ & 2 & $\frac{1}{72}$\\
$(18,19,16,4,3)$ & 2 & $\frac{1}{36}$ & $(21,17,16,7,1)$ & 2 & $\frac{1}{8}$\\
$(25,13,16,7,1)$ & 2 & $-\frac{1}{16}$ & $(18,17,16,7,2)$ & 2 & $\frac{1}{24}$\\
$(18,15,16,7,3)$ & 2 & $\frac{1}{12}$ & $(20,13,16,7,3)$ & 2 & $-\frac{1}{16}$\\
\end{longtable}
\endgroup
Each tuple has the common regular factor
\(c^8J_3^5J_5^2J_7\) and total external root counts
\((1,2,3,2,1)\) at spectral exponents \((1,3,5,7,9)\).
\end{lemma}
\begin{proof}
Substitution of the displayed adjoint monomials in
\eqref{fund:lower-array} recovers their inverse-root counts.
For each tuple the ten pair calculations of
\eqref{oe:finite-J-exponents} give the powers of the rational
contractions. Only \(k=\pm1\) enters the weight
\eqref{oe:finite-leading-weight}.

For example, in the first tuple \((28,26,8,3,1)\) the root
that produces the pole lies in position \(a=1\). The pair of positions \((0,1)\)
contributes twice at \(k=-1\). The pairs \((1,2),(2,3),(3,4)\)
each contribute once at \(k=-1\), and
\((0,2),(0,3),(0,4)\) each contribute once at \(k=1\).
Thus the order is eight. The five contributions at \(k=-1\)
all have separation one, while the other three give
\(w=(-1/2)(-1/3)(-1/4)=-1/24\).

The remaining powers give \(J_3^5J_5^2J_7\) in every row.
Summing the weights at each position \(a\) gives
\eqref{oe:fourth-difference-weights}. The matching recursion of
Lemma~\ref{oe:gap-ten-inventory} proves completeness of the list.
\end{proof}

\section{Minimal generating families and optimal word lengths by Lie type}
\label{app:minimal-generation}

In this appendix we prove the finite-type results used in
Theorem~\ref{gen:fundamental-generation}. Each row of our tables
specifies two input families and a third family to be recovered.
We check that only two dominant monomials are possible and that
the lower one actually occurs in the classical character product.

For modes we apply Corollary~\ref{gen:cor:mode-channel} to the
$t=1$ data. For products in the discrete algebra we use the
normalized commutator below on each branch. Finally we prove
lower bounds for the number of fundamental families needed for
generation and for the word degree of each target family.

\subsection{Two dominant monomials and a normalized commutator}

In this subsection we give a criterion for recovering one
fundamental element from products of two others. For the pairs
we select, nonnegative root lowering permits only the highest
monomial and one further dominant monomial. We show that positive
multiplicity of the latter in the classical product makes its
coefficient in the normalized commutator nonzero at generic $v$.

The node labels are those of Theorem~\ref{gen:fundamental-generation}.
The matrices of root exponents on the two branches are
\[
 A_+(X)_{ii}=X^{d_i}+X^{-d_i},\qquad
 A_+(X)_{ij}=[c_{ij}]_X\quad(i\ne j),\qquad
 A_-(X)=C+(X+X^{-1}-2)I,
\]
where \(C=(c_{ij})\), \(d_i\) are the relatively prime positive
symmetrizers, and
\([m]_X=(X^m-X^{-m})/(X-X^{-1})\).
Thus \(A_+(X)=C_q(X)\). The endpoint lengths and pairing factors are
\[
 (\ell_i,\nu_i)=
 \begin{cases}(d_i,1),&t=1\text{ branch},\\
               (1,d_i),&q=1\text{ branch}.
 \end{cases}
\]
In this appendix $r$ is the spectral index, so $Y_{i,r}$ here
corresponds to the weight variable $Y_{i,-r}$ in Section~\ref{atlas:sec:depth}.
We write $e_{i,r}=X^re_i$ for its exponent and
$\mathbf a_{i,r}=X^rA_\pm(X)e_i$ for the root exponent at center $r$.
Its two positive endpoints have degrees \(r-\ell_i,r+\ell_i\).
All negative entries lie strictly between them. We use the orientation of \eqref{atlas:eq:Omega} and restrict
the indices to a permitted spectral component.

For \(H=e_{i,0}+e_{j,a}\), \(a>0\), the possible dominant arrays form the set
\[
 \mathcal D_\pm(H)=
 \{H-A_\pm(X)n\ge0:
             n\in\mathbb Z_{\ge0}[X^{\pm1}]^I\}.
\]
Here an inequality between Laurent arrays is coefficientwise.
The fundamental character at a permitted index is
$\chi_{i,r}=F_v([e_{i,r}])|_{v^{1/2}=1}$.
On the $q=1$ branch we use the fixed-group comparison of
Section~\ref{app:classical-miura-kernel}. In the ambient
simply laced character we identify the weight variables at the
same spectral index in each orbit. Coefficients of monomials
that become equal under this restriction add.

A row $(i,j;a;k,c)$ means that the inputs $(i,0),(j,a)$
recover the output $(k,c)$. Each row asserts that only two dominant arrays are possible
and that the lower one occurs in the classical product.
\begin{equation}\label{gen:two-dominants}
 \mathcal D_\pm(H)=\{H,e_{k,c}\},\qquad
 [Y_{k,c}]\,\chi_{i,0}\chi_{j,a}=m>0.
\end{equation}
Here \([Y_{k,c}](\chi_{i,0}\chi_{j,a})\) denotes the coefficient
of \(Y_{k,c}\) in the commutative character product. The integer
$m$ is its multiplicity. In $F_v([e_{i,r}])$
the brackets specify a based monomial.
The indices in a row are relative. Translating all of them
gives the identity at any allowed position of the component.

For a set of colors $S\subseteq I$, the space $\mathcal K_{S,\le d}$
of Section~\ref{gen:sec:fundamental-generation} is the algebraic
span over $\mathbb C(v^{1/2})$ of words of length at most $d$
in the allowed translates of the families in $S$. Adding the
two input lengths gives an upper bound for the output. To prove
sharpness we also need an obstruction to shorter expressions.

\begin{lemma}[Recovery in the generic discrete algebra]\label{gen:based-recovery}
Under \eqref{gen:two-dominants} we write
$U=F_v([e_{i,0}])$, $V=F_v([e_{j,a}])$ and
$b=\Omega(e_{i,0},e_{j,a})$. Then
\[
 v^{-b/2}U\star V-v^{b/2}V\star U=c(v)F_v([e_{k,c}]),
 \qquad c'(1)=-2\nu_i m\ne0 .
\]
Thus over $\mathbb C(v^{1/2})$ the output is a linear combination
of the two ordered products.
In particular, if the two inputs belong to
\(\mathcal K_{S,\le d}\) and \(\mathcal K_{S,\le e}\),
respectively, then
\(F_v([e_{k,c}])\in\mathcal K_{S,\le d+e}\).
\end{lemma}
\begin{proof}
By
Proposition~\ref{atlas:prop:source-bases}, every monomial of either
factor is obtained from its highest monomial by nonnegative root
lowering. Hence the only possible dominant monomials of the
normalized commutator are those in \eqref{gen:two-dominants}.
The coefficient of the highest monomial cancels by the
normalization. By uniqueness in
Proposition~\ref{atlas:prop:source-bases}, the difference
is $c(v)F_v([e_{k,c}])$ for a Laurent polynomial
\(c(v)\in\mathbb Z[v^{\pm1/2}]\).

To show that \(c(v)\ne0\) we compute its derivative at \(v=1\).
In a nonempty lowering of \(H\) to a dominant monomial, only
the two input weights can supply the extreme endpoints of the
inverse roots. Every root interval therefore lies in \([0,a]\).
At \(v=1\), each lower term of the earlier fundamental character
contains a root interval ending at or before zero, by
Propositions~\ref{qsc:primitives} and \ref{atlas:prop:fund}
after spectral projection. Its left endpoint would be negative.
Thus the earlier factor in a dominant product must be
\(Y_{i,0}\). Exactly one inverse root factor cancels \(Y_{i,0}\).
It has color \(i\), center \(\ell_i\) and multiplicity one.
Formula~\eqref{atlas:eq:Omega} gives, for the later exponent
\(e_{j,a}-A_\pm n\),
\[
 \Omega(e_{i,0},e_{j,a}-A_\pm n)-b=-2\nu_i.
\]
For any pair of input monomials the corresponding scalar in the
commutator is
\[
 a(v)\bigl(v^{\Delta/2}-v^{-\Delta/2}\bigr),
\]
where $a(v)$ is the product of the input coefficients and
$\Delta$ is the pairing of the two exponents minus $b$. Its
derivative at $1$ is $a(1)\Delta$. Thus pairs with $a(1)=0$
drop out. For the surviving contributions to $Y_{k,c}$,
the calculation above gives $\Delta=-2\nu_i$, and the
multiplicities $a(1)$ sum to $m$. Consequently
\[
                         c'(1)=-2\nu_i m\ne0 .
\]
Over the generic field we can divide by this nonzero Laurent
polynomial. In either order, concatenating the input words gives
words of length at most \(d+e\). Their linear combination lies
in the same filtered space. The inequality can be strict. For
example, if \(S=I\), the recovered fundamental element itself
has degree one, although the two input words each have length
one. Sharpness for a smaller generating set requires a separate argument
excluding shorter expressions.
\end{proof}

\subsection{Intervals and shortest paths}
\label{gen:classical-intervals}

The endpoint argument in Lemma~\ref{gen:based-recovery} also
gives $0<c<a$. In this subsection we determine which output
colors are possible by bounding the distance of each lowering
root from the two input colors. A root of color $l$ centered
at \(r\) has endpoints \(r-\ell_l,r+\ell_l\), where
\(\ell_l=d_l\) on the $t=1$ branch and \(\ell_l=1\) on the
$q=1$ branch. The contributions of neighboring colors lie
strictly inside this interval. On the $t=1$ branch this follows
from \(-c_{hl}-1<d_l\) when \(c_{hl}<0\). On the $q=1$ branch
all neighboring contributions occur at the center.

\begin{lemma}[Endpoints and distances]\label{gen:interval-distance}
We assume that
\[
 P=e_{i,0}+e_{j,a}-A_\pm(X)n\ge0,\qquad
 0\ne n\in\mathbb Z_{\ge0}[X^{\pm1}]^I,\qquad a>0.
\]
Every root interval in \(n\) lies in \([0,a]\).  Exactly one root
starts at \(0\), of color \(i\) and multiplicity one, and exactly
one ends at \(a\), of color \(j\) and multiplicity one.  The
output $P$ has no weight factor at either endpoint. Moreover a
root of color \(l\) with interval \([b,b+2\ell_l]\) satisfies
\begin{equation}\label{gen:interval-distances}
 b\ge\operatorname{dist}(i,l),\qquad
 a-b-2\ell_l\ge\operatorname{dist}(l,j),
\end{equation}
where distance is taken in the underlying Dynkin tree.
\end{lemma}
\begin{proof}
At the least left endpoint, a contribution from a neighboring
color would require a root starting still earlier. Thus only an input weight
can cancel a negative exponent at this endpoint. The same
argument applies to the greatest right endpoint. These two
endpoints are distinct, since each interval has positive
length. They must therefore be \(0,a\). At \(0\) the single
input weight of color \(i\) forces one root of that color,
of multiplicity one. The argument at \(a\) is identical,
so both input weights cancel.

If a root interval begins at \(b>0\), a root of a neighboring
color must supply the weight that cancels the negative exponent
at \(b\), since the only other input is at \(a>b\). The interval
of this neighboring root begins at an integer at most \(b-1\).
Iteration gives a chain of adjacent colors ending at
the input at \(0\).  Its length is at least
\(\operatorname{dist}(i,l)\), while the left endpoints increase
by at least one along the chain.  This proves the first inequality.
Tracing right endpoints toward \(a\) proves the second.  The
traces terminate because their endpoints move strictly within
a finite integer interval.
\end{proof}

\begin{lemma}[A path with one outgoing edge]\label{gen:path-channel}
In a simply laced diagram, \(i=i_0,i_1,\ldots,i_L=j\) denotes
the path between the inputs, and \(a=L+2\). If exactly one edge leaves this path, from
\(i_r\) to \(k\), then
\[
 \mathcal D_\pm(e_i+X^{L+2}e_j)
   =\{e_i+X^{L+2}e_j,\ X^{r+1}e_k\}.
\]
Here $h$ is the Coxeter number. If $L+2<h$, the tuple
$(i,j;L+2;k,r+1)$ satisfies both conditions in
\eqref{gen:two-dominants}.

In $C_n$ the path $j,j-1,\ldots,1$, $1\le j<n$, gives the
following support assertion on either branch.
\[
 \mathcal D_\pm(e_j+X^{j+1}e_1)=
 \{e_j+X^{j+1}e_1,\ Xe_{j+1}\}.
\]
\end{lemma}
\begin{proof}
For any root of color \(l\) in a nonempty lowering,
\eqref{gen:interval-distances} gives
\[
 L+2\ge
 \operatorname{dist}(i,l)+2\ell_l+\operatorname{dist}(l,j)
 \ge L+2.
\]
Both inequalities are therefore equalities. In particular,
\(\ell_l=1\) and \(l\) lies on the unique path between the
inputs. The only possible root at \(i_s\) is centered at \(s+1\).
For its multiplicity \(t_s\), the endpoint lemma gives
\(t_0=t_L=1\). At the left endpoint of the root at \(i_s\),
\(s>0\), only the root at \(i_{s-1}\) can supply the required
weight. Hence \(t_s\le t_{s-1}\). Since both endpoint values
are one, every multiplicity is one. The unique nonempty array is
\[
 n=\sum_{s=0}^L X^{s+1}e_{i_s}.
\]
Its factors along the path cancel, leaving one weight for each
edge leaving it, at the center of the incident path vertex.
This proves the support statement in simply laced type.
Proposition~\ref{qsc:ade} gives occurrence for \(L+2<h\).

For \(C_n\) we use the convention
\[
 d_1=\cdots=d_{n-1}=1,\quad d_n=2,\qquad
 c_{n-1,n}=-2,\quad c_{n,n-1}=-1.
\]
All columns on the indicated path are short, and all its
internal bonds are simple.  The preceding distance and
multiplicity proof therefore applies on both branches.  Even
when \(j=n-1\), the outgoing contribution is one weight of
color \(n\), because the entry in row \(n\), column \(n-1\)
is \(-1\).  Explicitly,
\begin{equation}\label{gen:AC-root-array}
 \mathbf n^{(j)}=\sum_{l=1}^jX^{j-l+1}e_l,\qquad
 A_\pm(X)\mathbf n^{(j)}=e_j+X^{j+1}e_1-Xe_{j+1}.
\end{equation}
Only the short-root columns of $A_\pm(X)$ occur in this
identity. The entry $-2$ in column $n$ therefore does not enter.
\end{proof}

\begin{lemma}[Vector products]\label{gen:AC-channels}
For \(A_n\) and \(C_n\), on either branch, the tuples
\[
 (j,1;j+1;j+1,1),\qquad 1\le j<n,
\]
satisfy \eqref{gen:two-dominants}.
\end{lemma}
\begin{proof}
Lemma~\ref{gen:path-channel} proves the support assertion.
For \(A_n\), occurrence follows from
Proposition~\ref{qsc:ade}, since \(j+1\le n<h=n+1\).
The initial coefficient-one terms of the \(C_n\)
vector string on the $t=1$ branch include
\begin{equation}\label{gen:C-vector-term}
 \frac{Y_{j+1,-j}}{Y_{j,-j-1}}\quad\hbox{in }\chi_{1,0}.
\end{equation}
Indeed, starting from \(Y_{1,0}\), the successive rank-one
lowerings of colors \(1,\ldots,j\), centered at
\(-1,\ldots,-j\), telescope to this expression.  Before
each step the required positive factor is present. These are
the first $j$ unbarred steps of the vector alphabet in
Section~\ref{cycl:app:vector-c}, before specialization at a
root of unity. At $t=1$ their centers are
$q^{-1}z,\ldots,q^{-j}z$. On the $q=1$ branch the same terms
occur with positive coefficients by restriction of the
$A_{2n-1}$ vector string under $l\leftrightarrow 2n-l$.
Translating
\eqref{gen:C-vector-term} by \(j+1\) and multiplying by
\(Y_{j,0}\) gives \(Y_{j+1,1}\), as required.
\end{proof}

\subsection{Spinor products in types \texorpdfstring{\(B\) and \(D\)}{B and D}}
\label{gen:spinor-channels}

In this subsection we determine which spinor products recover the
nonspinor fundamental families in types \(B\) and \(D\).
We evaluate the root-exponent equation twice. At $X=1$ it
restricts the possible finite weights. At a suitable root of
unity $\xi$ a left null vector eliminates the root contribution.
The phase of the remaining expression determines the output
index and its absolute value determines the color. Only the
formal shift variable $X$ is specialized in this argument.

\begin{lemma}[Possible finite weights]\label{gen:spinor-weights}
For a nonempty nonnegative root lowering of
\(e_n+X^ae_n\) in \(B_n\), every dominant output is either
zero or \(X^ce_l\) for \(l<n\).  For a nonempty such lowering of
\(e_b+X^ae_n\) in \(D_n\), where \(b=n-1\) or \(n\), every
dominant output is either zero or \(X^ce_l\) for \(l\le n-2\).
In both cases a nonzero output satisfies \(0<c<a\).
These statements hold on both branches.
\end{lemma}
\begin{proof}
Evaluation at \(X=1\) gives a dominant finite output
weight \(\lambda\) satisfying
\[
 \lambda_{\rm in}-\lambda\in Q_+\setminus\{0\}.
\]
The difference is nonzero because the root array is
nonempty and nonnegative.

In \(B_n\) our conventions are
\[
 \alpha_l=\varepsilon_l-\varepsilon_{l+1}\ (l<n),\quad
 \alpha_n=\varepsilon_n,\qquad
 \omega_n=\tfrac12\sum_{l=1}^n\varepsilon_l.
\]
The input is \(2\omega_n=(1,\ldots,1)\).  Its difference
from \(\lambda=(x_1,\ldots,x_n)\) is in
\(Q=\mathbb Z^n\), so the \(x_l\) are integers.
Dominance gives \(x_1\ge\cdots\ge x_n\ge0\), and the
coefficient of \(\alpha_1\) in the difference is
\(1-x_1\ge0\).  Thus \(\lambda\) is a column of ones
followed by zeros.  The full column is the input itself and
is excluded.  The remaining weights are \(0,\omega_1,\ldots,
\omega_{n-1}\).

In \(D_n\) we keep the same chain roots through \(n-1\) and
use \(\alpha_n=\varepsilon_{n-1}+\varepsilon_n\).
The inputs \(2\omega_n\) and \(\omega_{n-1}+\omega_n\)
are \((1,\ldots,1,1)\) and \((1,\ldots,1,0)\).
The coordinates of \(\lambda\) are again integral.
Dominance gives
\(x_1\ge\cdots\ge x_{n-1}\ge|x_n|\), and
\(1-x_1\ge0\).  Besides columns of length at most \(n-2\),
the only possibilities are
\((1,\ldots,1,\epsilon)\), \(\epsilon=-1,0,1\).
A change of one in the last coordinate is outside the root
lattice, since the parity of the sum of coordinates changes.
The remaining comparison has difference
\[
 2\varepsilon_n=\alpha_n-\alpha_{n-1},
\]
which is not in \(Q_+\).  The identical input is excluded
as before.  Hence only \(0,\omega_1,\ldots,\omega_{n-2}\)
remain.

For a nonnegative spectral weight array, finite weight
\(\omega_l\) is a single variable \(X^ce_l\), because the
fundamental weights are a basis and their multiplicities
are nonnegative.  Finite weight zero is the zero array.
Lemma~\ref{gen:interval-distance} puts \(c\) strictly
between the two input indices.
\end{proof}

\begin{lemma}[Positive left null vectors of the root matrices]\label{gen:spinor-kernel}
For each row in the table we put $\theta=\pi/R$ and
$\xi=e^{\mathrm i\theta}$. The displayed positive row vector
$g$ satisfies $gA_\pm(\xi)=0$ on the indicated branch.
\[
\begin{array}{c|c|c|c}
 &R&\text{nonspinor entries}&\text{spinor entries}\\ \hline
 D_n,\ \text{either branch}&2n-2&
       g_l=\sin(l\theta)\ (l\le n-2)&g_{n-1}=g_n=\tfrac12\\
 B_n,\ t=1\text{ branch}&4n-2&
       g_l=\sin(2l\theta)\ (l<n)&g_n=\tfrac12\\
 B_n,\ q=1\text{ branch}&2n&
       g_l=\sin(l\theta)\ (l<n)&g_n=\tfrac12 .
\end{array}
\]
In each row the nonspinor entries are strictly increasing
with the node index.
\end{lemma}
\begin{proof}
The interior chain equations are the sine recurrence
\(\sin((l-1)\phi)+\sin((l+1)\phi)
=2\cos\phi\sin(l\phi)\), with \(\phi=\theta\) or
\(2\theta\).  In \(D_n\), \(g_{n-2}=\cos\theta\).
Each spinor column gives
\(2\cos\theta(1/2)-\cos\theta=0\), and the fork column
gives
\(-\cos2\theta+2\cos^2\theta-1=0\).
In \(B_n\) on the $t=1$ branch, \(g_{n-1}=\cos\theta\).
The last column has diagonal \(2\cos\theta\) and
neighboring entry \(-1\), while the preceding column has
entry \(-2\cos\theta\) at the short row.  Its remaining
equation is
\[
 -\cos3\theta+2\cos2\theta\cos\theta-\cos\theta=0.
\]
In \(B_n\) on the $q=1$ branch, the preceding column has entry \(-2\)
at the short row and its equation is
\(-\cos2\theta+2\cos^2\theta-1=0\).
These verify every column.  All sine arguments lie strictly
between \(0\) and \(\pi/2\), proving positivity and strict
increase.
\end{proof}

\begin{proposition}[Spinor products]\label{gen:BD-channels}
For each nonspinor node $k$ the two spinor inputs at indices
$0,2s$ have just one lower dominant monomial $Y_{k,s}$, at
the midpoint. It occurs with positive coefficient. The positive
integer $s$ and the input colors are as follows.
In \(D_n\), for \(1\le k\le n-2\), we use \(s=n-1-k\) and
\[
 b=\begin{cases}n,&s\ \text{odd},\\ n-1,&s\ \text{even}.\end{cases}
\]
Then \((b,n;2s;k,s)\) satisfies \eqref{gen:two-dominants} on either branch.
In \(B_n\), for \(1\le k<n\), we use
\[
 s=\begin{cases}
 2(n-k)-1,&t=1\text{ branch},\\
 n-k,&q=1\text{ branch}.
 \end{cases}
\]
Then \((n,n;2s;k,s)\) satisfies \eqref{gen:two-dominants} on the indicated branch.
\end{proposition}
\begin{proof}
In each case \(0<2s<R\), with \(R\) as in
Lemma~\ref{gen:spinor-kernel}.  By
Lemma~\ref{gen:spinor-weights}, a nonhighest dominant
output $P(X)=H(X)-A_\pm(X)n(X)$ is zero or $X^ce_l$,
where $l$ is nonspinor and $0<c<2s$. Since $gA_\pm(\xi)=0$,
\begin{equation}\label{gen:spinor-triangle}
 gP(\xi)=gH(\xi)=\tfrac12(1+\xi^{2s})
       =\cos(s\theta)\xi^s.
\end{equation}
Since \(\cos(s\theta)>0\), the output cannot be zero.
If \(g_l\xi^c\) equals \eqref{gen:spinor-triangle}, both
arguments lie in \((0,\pi)\), so \(c=s\). Comparing absolute
values now gives \(g_l=\cos(s\theta)\). The identity
\(\cos(s\theta)=g_k\) in the three respective cases reads
\[
 \cos((n-1-k)\theta)=\sin(k\theta),\quad
 \cos((2(n-k)-1)\theta)=\sin(2k\theta),\quad
 \cos((n-k)\theta)=\sin(k\theta).
\]
Strict increase gives \(l=k\).  This excludes every
other feasible dominant output.

In \(D_n\) the required lower term comes from the monomial
\[
 Y_{k,-s}/Y_{b,-2s}\quad\hbox{in }\chi_{n,0}.
\]
After reflection of the spectral index, this is exactly
the coefficient-one term of Lemma~\ref{dn:lem:selected}.
Translation by \(2s\) and multiplication by the earlier
highest term cancel the denominator, proving occurrence.

For \(B_n\) on the $t=1$ branch, the subset \(S=\{k+1,\ldots,n\}\)
in \eqref{loc:eq:Bn-spinor} has \(u_k=0\),
\(u_{n-1}=n-k-1\), and \(\varepsilon_n=\mathbf1_{n\in S}=1\).  At \(t=1\) its
monomial is
\[
 \frac{Y_k(q^{2k-2n+1}z)}
      {Y_n(q^{-4(n-k-1)-2}z)}
 =\frac{Y_k(q^{-s}z)}{Y_n(q^{-2s}z)},
\]
again with coefficient one.

On the $q=1$ branch for $n\ge3$, the two spinor vertices of
$D_{n+1}$ fold to the short vertex $n$ of $B_n$. In the
type-$D$ formula above, $s=n-k$ and either denominator color
maps to $n$, giving the required positive coefficient.
For $B_2$ the only case is $k=s=1$. The first lowering at
the short color gives $Y_{1,-1}/Y_{2,-2}$ in $\chi_{2,0}$.
Translation by two and multiplication by $Y_{2,0}$ give
$Y_{1,1}$, as required.
\end{proof}

\subsection{Generating families in the classical types}
\label{gen:classical-degrees}

In this subsection we iterate the preceding products to obtain
generating families and word-degree upper bounds in the classical
types. The finite-weight obstruction gives matching lower bounds.
In even type \(D\) at least two fundamental families are needed,
and the two spinor families suffice.

\begin{proposition}[Upper bounds in the classical types]
\label{gen:classical-upper}
For the sets $S$ below, the indicated word degrees suffice for
every mode under composition and for every allowed translate
under $\star$ on either branch, in the respective settings of
Theorem~\ref{gen:fundamental-generation}. Each selected generator
has degree one.
\[
\begin{array}{c|c|l}
 \text{type}&S&\text{upper bound for the family at node }j\\\hline
 A_n,\ C_n&\{1\}& j\\
 B_n&\{n\}&2\text{ for }j<n\\
 D_n,\ n\text{ even}&\{n-1,n\}&2\text{ for }j\le n-2\\
 D_n,\ n\text{ odd}&\{n\}&2\text{ for odd }j\le n-2,\quad
                          4\text{ for even }j\le n-2\\
 &&3\text{ for }j=n-1
\end{array}
\]
\end{proposition}
\begin{proof}
In \(A_n,C_n\), Lemma~\ref{gen:AC-channels} constructs
family \(j+1\) from families \(j,1\), so family \(j\)
has degree at most \(j\).
In \(B_n\), Proposition~\ref{gen:BD-channels} constructs
every nonspinor from two occurrences of the short spinor.

In \(D_n\), the two spinors give every nonspinor in degree
two. For either parity of \(n\), the path from \(1\) to \(n\)
has length \(n-2\), and its only outgoing edge leads from
the fork to \(n-1\). Since \(n<2n-2=h\),
Lemma~\ref{gen:path-channel} gives the row
\[
 (1,n;n;n-1,n-2).
\]
Thus the vector family and the spinor at \(n\) also recover the
spinor at \(n-1\). When \(n\) is odd, \(s=n-1-k\) is odd
precisely for odd \(k\). The spinor at \(n\) alone therefore
gives all odd nonspinor families, including the vector family,
in degree two. The displayed row then gives \(n-1\) in degree
at most three, and the mixed spinor products give the even
nonspinors in degree at most four.

For example, in $D_5$ two copies of family $5$ give families
$1$ and $3$. Families $1$ and $5$ then give $4$, and $4$ and
$5$ give $2$. In node order the bounds are $(2,4,2,3,1)$.
Each displayed row respects the chosen spectral
component.  In \(B_n\) on the $t=1$ branch the output shift \(s\)
is odd, which is the parity difference between a long
color and the short spinor.  The remaining cases use
the bipartite parity, and their gaps have the parity
of the input distance.  Translating the two-current identities therefore
recovers every allowed spectral shift of each fundamental family obtained
above. Lemma~\ref{gen:based-recovery} for discrete elements and
Corollary~\ref{gen:cor:mode-channel} for modes give the successive
bounds by adding the input degrees.
\end{proof}

\begin{proposition}[Sharpness and minimality in classical types]
\label{gen:classical-lower}
For the selected families, all degree bounds of
Proposition~\ref{gen:classical-upper} are optimal.
The minimum number of fundamental families is one
in \(A_n,B_n,C_n,D_{2m+1}\), and two in \(D_{2m}\).
\end{proposition}
\begin{proof}
Here $P$ denotes the weight lattice and $Q$ the root lattice.
For a target $j$ of degree at most $d$, \eqref{gen:degree-obstruction}
requires nonnegative integers $a_i$ with
\[
 \sum_{i\in S}a_i\le d,\qquad
 \sum_{i\in S}a_i\omega_i-\omega_j\in Q_+,
 \qquad Q_+=\sum_i\mathbb Z_{\ge0}\alpha_i .
\]
The root systems below use orthonormal coordinates
$\varepsilon_1,\ldots,\varepsilon_n$.

In \(A_n\),
\[
 P/Q=\mathbb Z/(n+1),\qquad
 [\omega_j]=j[\omega_1].
\]
An expression in \(d\) occurrences of family \(1\)
can carry \(\omega_j\) only if
\(d\equiv j\pmod{n+1}\).  For \(1\le j\le n\)
the least nonnegative possibility is \(j\).

In \(C_n\), with
\(\omega_j=\varepsilon_1+\cdots+\varepsilon_j\),
the coordinate sum is zero on
\(\alpha_i=\varepsilon_i-\varepsilon_{i+1}\), \(i<n\),
and two on \(\alpha_n=2\varepsilon_n\).
Applying it to \(d\omega_1-\omega_j\in Q_+\)
gives \(d-j\ge0\).  This includes the long node.

In \(B_n\), \(Q=\mathbb Z^n\), every nonspinor
\(\omega_j\) is integral, and the spinor \(\omega_n\)
is half-integral.  One spinor occurrence therefore
cannot produce a nonspinor.  Degree zero cannot carry
a nonzero fundamental highest weight, so degree two
is minimal for every \(j<n\).

In odd \(D_n\),
\[
 P/Q=\mathbb Z/4,\qquad
 [\omega_n]=1,\quad [\omega_{n-1}]=-1,\quad
 [\omega_k]=2k\pmod4\quad(k\le n-2).
\]
The least possible degrees are two for odd
nonspinors, three for \(n-1\), and one for \(n\).
An even nonspinor requires degree divisible by four.
Since degree zero has no nonzero fundamental highest
weight, its least possible degree is four.

In even \(D_n\), \(P/Q=(\mathbb Z/2)^2\). The two spinor
classes are distinct nonzero generators. Each nonspinor
has class zero or the sum of the two spinor classes.
Consequently neither selected spinor can produce a nonspinor
in degree one, so degree two is minimal.

All terms of a single fundamental family have one class in $P/Q$.
Every finite discrete word in that family has class in the cyclic
subgroup it generates. The same restriction persists in the mode
closure by the momentum-support argument in the proof of
Theorem~\ref{gen:fundamental-generation}. In even type $D$ this
subgroup has at most two elements, whereas the screened mode
algebra and the generic discrete algebra each contain weights
in all four classes. Thus two families are necessary and the two
spinor families suffice.

In the other classical types the established
single-family generation is minimal because an
empty set generates only scalars.  This proves
both assertions.
\end{proof}

\subsection{Exceptional products and their sharp degrees}
\label{gen:exceptional}

In this subsection we prove the product identities and sharp word
degrees in the exceptional types. For each product we check the
possible dominant monomials by root lowering and verify that the
lower one occurs in the character product. The inverse Cartan
matrices then give the degree lower bounds.

We use the chain $1-3-4-5-\cdots-n$ in $E_n$, with $2$ attached
to $4$.  In $F_4$ the chain is $1-2-3-4$, with $1,2$ long, and
in $G_2$ node $1$ is long and node $2$ short.  Thus the two
nonsimply laced Cartan matrices and their symmetrizers are
\[
 C_{F_4}=\begin{pmatrix}
 2&-1&0&0\\-1&2&-1&0\\0&-2&2&-1\\0&0&-1&2
 \end{pmatrix},\qquad d=(2,2,1,1),\qquad
 C_{G_2}=\begin{pmatrix}2&-1\\-3&2\end{pmatrix},\qquad d=(3,1).
\]
Each row $(i,j;a;k,c)$ starts with the highest exponent
$e_{i,0}+e_{j,a}$ and has lower dominant exponent $e_{k,c}$.
In each mixed row the second input is the indicated end node.
A variable at relative index $r$ in this field occurs at index
$a+r$ in the product.

For example, the first $E_8$ row uses two copies of the adjoint
family at indices zero and two. The unique nonempty lowering
removes both endpoint factors and leaves the weight at the
neighboring node $7$ at index one. The first lowering of the
right adjoint term supplies precisely this contribution.
The support and occurrence arguments below verify these two
properties for every row. In the second test the brackets
\([Y_{k,c}]\) extract a coefficient as in \eqref{gen:two-dominants}.

\Needspace{22\baselineskip}
\begin{lemma}[Exceptional products with two dominant monomials]
\label{gen:exceptional-channels}
The following rows satisfy
\[
 \mathcal D_\pm(e_{i,0}+e_{j,a})
   =\{e_{i,0}+e_{j,a},e_{k,c}\},
 \qquad [Y_{k,c}]\chi_{i,0}\chi_{j,a}>0.
\]
Unless a branch is specified, the same row holds on both branches.
We use the numbering of Theorem~\ref{gen:fundamental-generation}.
In $E_8$ the adjoint and branching nodes are $8,4$, respectively,
corresponding to $7,3$ in Appendices~\ref{app:ordinary-proofs},
\ref{app:higher-e8} and~\ref{app:e8-exact-data}.
In $F_4$ and $G_2$ we start at the long end of the chain.
The $F_4$ rows at separations $8$ and $6$ apply only on the
$t=1$ and $q=1$ branches, respectively.
\[
\begin{array}{c|l}
 \text{type}&(i,j;a;k,c)\\ \hline
 E_6&(1,1;2;3,1),\quad(1,1;8;6,4),\quad(3,1;3;4,1)\\
    &(6,1;6;2,3),\quad(6,6;2;5,1)\\[2pt]
 E_7&(7,7;2;6,1),\quad(7,7;10;1,5),\quad(6,7;3;5,1)\\
    &(5,7;4;4,1),\quad(1,7;7;2,3),\quad(1,1;2;3,1)\\[2pt]
 E_8&(8,8;2;7,1),\quad(8,8;12;1,6),\quad(7,8;3;6,1)\\
    &(6,8;4;5,1),\quad(5,8;5;4,1),\quad(1,8;8;2,3)\\
    &(1,1;2;3,1)\\[2pt]
 F_4&(4,4;2;3,1),\quad(3,4;3;2,1)\\
 F_4,\ t=1\text{ branch}&(4,4;8;1,4)\\
 F_4,\ q=1\text{ branch}&(4,4;6;1,3)\\[2pt]
 G_2&(2,2;2;1,1).
\end{array}
\]
\end{lemma}

\begin{proof}
\noindent\textbf{Possible dominant arrays.}
We first determine $\mathcal D_\pm$. This calculation uses only
the endpoint conditions, independently of which monomials occur
in the characters. In a nonempty lowering the input exponents
supply both extreme endpoints, so every root interval lies in
$[0,a]$.

In a simply laced diagram, $N=2I-C$ is the adjacency matrix and
$n_r$ denotes the vector of root multiplicities at center $r$.
The endpoint conditions and the interior inequalities are
\begin{equation}\label{gen:exceptional-mesh}
 n_0=n_a=0,\qquad n_1\le e_i,\qquad n_{a-1}\le e_j,
 \qquad n_{r-1}+n_{r+1}\le Nn_r\quad(1\le r<a).
\end{equation}
If any interior layer were zero, the last inequality would force
its two neighbors to be zero, and hence all layers to be zero.
Thus in a nonzero solution $n_1=e_i$, $n_{a-1}=e_j$, and every
interior layer is nonzero.

For a path of length $L$ with $a=L+2$, exactly one edge
leaves the path in each simply laced row of the table.
Lemma~\ref{gen:path-channel} thus gives the listed output.
This includes a path consisting of a single leaf when $a=2$.

For each of the three products in types $E_6,E_7,E_8$ with both
inputs from the same fundamental family and spectral separation
greater than two, $i=p_0,p_1,\ldots,p_L=4$ denotes the path from
the chosen leaf to the trivalent vertex. Here
\[
 (E_6,i,L)=(E_6,1,2),\quad
 (E_7,i,L)=(E_7,7,3),\quad
 (E_8,i,L)=(E_8,8,4),\qquad a=2L+4.
\]
From the left, the inequality $n_{r+1}\le Nn_r-n_{r-1}$
forces $n_r=e_{p_{r-1}}$ for $1\le r\le L+1$.
Indeed, the initial vertex is a leaf. At each subsequent
step, subtracting $n_{r-1}$ cancels the contribution of the
preceding vertex in $Nn_r$,
leaving only the next vertex on the path, and a zero layer is
impossible by \eqref{gen:exceptional-mesh}. Starting from the
right gives $n_{a-r}=e_{p_{r-1}}$ over the same range.
If $u,v$ are the two neighbors of $4$ off this path, the sole
undetermined layer satisfies
\[
 n_{L+2}\le e_u+e_v,\qquad
 2e_4=n_{L+1}+n_{L+3}\le Nn_{L+2}.
\]
Both $u$ and $v$ contribute just one to the fourth coordinate,
so these inequalities force $n_{L+2}=e_u+e_v$.  One of the
remaining arms has length one and the other length two.  If $k$
is the final vertex of the latter, then
$N(e_u+e_v)-2e_4=e_k$.  Thus the output is $e_{k,L+2}$, namely
$e_{6,4}$ in $E_6$, $e_{1,5}$ in $E_7$, and $e_{1,6}$ in
$E_8$. All other output layers vanish, so the output is unique
in each of these three products.

For $F_4$, the short root of color $4$ has interval length two
and produces one weight of color $3$ at its center.  This gives
$(4,4;2;3,1)$.  In the mixed row the only possible first root is
$(3,1)$, and the negative color-$3$ exponent at index two forces
the root $(4,2)$.  The remaining exponent is $e_{2,1}$.
No additional color-$2$ root can be used: on the $t=1$ branch
its interval would extend past index three, and on the $q=1$
branch it would consume color $2$ at the final endpoint, where
the input has only color $4$.

For the product of two currents from family $4$ at spectral separation
six on the $q=1$ branch, we use \eqref{gen:exceptional-mesh}
with the nonnegative, now nonsymmetric, matrix $N=2I-C_{F_4}$.
The two ends force
\[
 n_1=n_5=e_4,\qquad n_2=n_4=e_3,\qquad n_3\le e_2.
\]
The middle inequality $2e_3\le Nn_3$ forces $n_3=e_2$.
Since $Ne_2=e_1+2e_3$, the only output is $e_{1,3}$.

For the product of two currents from family $4$ at spectral separation
eight on the $t=1$ branch, we examine the intervals in increasing
order of their left endpoints $b$. At $b$ each inverse root
factor cancels an existing weight of its own color. All the
weights it contributes occur at higher indices.
The first row gives the net weight at $b$ after subtracting
the roots with smaller left endpoint. The second gives the
root, if any, starting at $b$.
\[
\begin{array}{c|ccccccccc}
 b&0&1&2&3&4&5&6&7&8\\ \hline
 \text{available}&e_4&e_3&e_2&0&e_1&e_3&e_4&0&0\\
 (\text{color},\text{center})
 &(4,1)&(3,2)&(2,4)&-&-&(3,6)&(4,7)&-&-
\end{array}
\]
The first root is forced by nonzeroness.  Omitting any of the
roots beginning at $b=1,2,5,6$ leaves an uncanceled negative
coefficient at the next index.  The only apparent optional root
begins at $b=4$, has color $1$ and center $6$, and would end at
index eight in color $1$.  It is forbidden by the right endpoint,
which contains only color $4$. Thus $e_1$ at $b=4$ remains,
whereas the right input $e_4$ at $b=8$ has already canceled
against the root $(4,7)$. The output is exactly $e_{1,4}$.

In $G_2$ a short root at center one is the sole possible root
between endpoints zero and two, on either branch.  It produces
one long weight at index one.  This proves the final support row.

\medskip
\noindent\textbf{Occurrence in the characters.}
We now verify that the lower monomials occur. All the simply
laced gaps are smaller than the Coxeter number, so the support
calculations and Proposition~\ref{qsc:ade} show that
the indicated lower monomials have positive coefficients in the
character products. We can also exhibit the contributing monomials
directly in the minuscule or adjoint field. For a path row,
the lowering follows the path from the right input back to
the left. For the three products in types $E_6,E_7,E_8$ at the
larger spectral separations, the lowering words are
\[
\begin{array}{c|l|l}
 &\text{lowering word}&\text{resulting monomial}\\ \hline
 E_6&1,3,4,2,5,4,3,1&Y_{6,-4}/Y_{1,-8}\\
 E_7&7,6,5,4,2,3,4,5,6,7&Y_{1,-5}/Y_{7,-10}\\
 E_8&8,7,6,5,4,2,3,4,5,6,7,8&Y_{1,-6}/Y_{8,-12}.
\end{array}
\]
At each step the indicated color row contains one positive
weight variable and no negative one, so its coroot pairing is one.
The corresponding two-term rank-one character therefore supplies the
next term with coefficient one. These are minuscule terms in the
first two cases and nonzero-weight adjoint terms in the third.
Multiplication by the earlier highest term, after translating
the later field by $a$, gives the displayed output.

For $F_4$, after reversing the node numbers in
\cite[Appendix~A.2, monomials~2, 3 and~8]{Assakaf}, the short
endpoint field $T_4(z)$ contains, each with coefficient one,
\[
 \frac{Y_3(q^{-1}tz)}{Y_4(q^{-2}t^2z)},\qquad
 \frac{Y_2(q^{-2}t^2z)}{Y_3(q^{-3}t^3z)},\qquad
 \frac{Y_1(q^{-4}t^3z)}{Y_4(q^{-8}t^6z)}.
\]
At $t=1$ these are precisely the three monomials required for
the $F_4$ rows on that branch.

On the $q=1$ branch we can see the occurrences directly in
the folded $E_6$ fundamental character. In the numbering with
the long nodes of $F_4$ first, the orbits
$\{1,6\},\{3,5\},\{4\},\{2\}$ have colors $4,3,2,1$,
respectively. Starting at the minuscule node $1$ of $E_6$,
the successive lowerings $1,3,4,5,6$ give, after one, two
and five steps,
\[
 \frac{Y_{3,-1}}{Y_{1,-2}},\qquad
 \frac{Y_{4,-2}}{Y_{3,-3}},\qquad
 \frac{Y_{2,-3}}{Y_{6,-6}} .
\]
Restriction to the orbits therefore gives
\[
 \frac{Y_{3,-1}}{Y_{4,-2}},\qquad
 \frac{Y_{2,-2}}{Y_{3,-3}},\qquad
 \frac{Y_{1,-3}}{Y_{4,-6}},
\]
each with positive coefficient. After translation the last term
gives the row $(4,4;6;1,3)$. With first argument $z$, the
generic second and output arguments for this product are
$q^8t^{-6}z$ and $q^4t^{-3}z$. Thus $(a,c)=(8,4)$ on the
$t=1$ branch and $(a,c)=(6,3)$ on the $q=1$ branch.

In $G_2$ the first simple-root lowering of the short
fundamental field gives the listed long weight.
\end{proof}

\begin{lemma}[Sharp exceptional degrees]
\label{gen:exceptional-degrees}
For the generating nodes $s=1,7,8,4,2$ in types
$E_6,E_7,E_8,F_4,G_2$, respectively, the least degree of the
family at node $j$ in both settings of
Theorem~\ref{gen:fundamental-generation} is
\[
 d_{\{s\}}(j)=\min\{d\in\mathbb Z_{>0}:d\omega_s-\omega_j\in Q_+\}.
\]
The products in Lemma~\ref{gen:exceptional-channels} attain
these bounds. In increasing node order the degrees are
\[
\begin{array}{c|l}
 E_6&(1,3,2,3,4,2)\\
 E_7&(2,3,4,4,3,2,1)\\
 E_8&(2,3,4,5,4,3,2,1)\\
 F_4&(2,3,2,1)\\
 G_2&(2,1).
\end{array}
\]
\end{lemma}

\begin{proof}
The chosen generating family has degree one. The product of two
currents from this family at spectral separation two gives the adjacent
node in degree at most two. Where the table also contains a product of
two currents from this family at a larger spectral separation, that
product gives the more distant leaf in degree at most two.
Adding the input degree bounds in the
remaining rows gives the asserted upper bounds.

For the lower bounds, we use $B=C^{-1}$.  Since
\[
 d\omega_s-\omega_j
    =\sum_l(dB_{ls}-B_{lj})\alpha_l,
\]
membership in $Q_+$ is equivalent to the simultaneous
nonnegativity and integrality of these coefficients.
Every entry in the $s$th column is positive.  Nonnegativity is
therefore equivalent to
$d\ge r_j:=\max_l B_{lj}/B_{ls}$.  Exact inversion of the
Cartan matrices in the stated numbering gives
\[
\begin{array}{c|l|l}
 & (r_j)_j&\text{integrality condition for target }j\\ \hline
 E_6&(1,2,2,3,5/2,2)&
      d\equiv(1,0,2,0,1,2)\pmod3\\
 E_7&(2,7/3,3,4,3,2,1)&
      d\equiv(0,1,0,0,1,0,1)\pmod2\\
 E_8&(2,8/3,7/2,5,4,3,2,1)&\text{no congruence restriction}\\
 F_4&(2,3,2,1)&\text{no congruence restriction}\\
 G_2&(2,1)&\text{no congruence restriction}.
\end{array}
\]
For example,
\[
 C_{F_4}^{-1}=\begin{pmatrix}
 2&3&2&1\\3&6&4&2\\4&8&6&3\\2&4&3&2
 \end{pmatrix},\qquad
 C_{G_2}^{-1}=\begin{pmatrix}2&1\\3&2\end{pmatrix}.
\]
The columns with denominator three in $E_6$ determine the
residues modulo three, and those with denominator two in $E_7$
determine the parities. The other three Cartan determinants
are one. For each node the least positive integer satisfying
both conditions gives the stated degree. Integrality strengthens
the rounded-up ratio bound at nodes $2,5$ in $E_6$ and at
node $3$ in $E_7$.

For example, in $E_6$ the ratio bound at node $5$ is $5/2$.
Nonnegativity gives $d\ge3$ and integrality requires
$d\equiv1\pmod3$, so the least admissible degree is four.

In $E_8$ the coefficient of $\alpha_4$ is six
in $\omega_8$ and thirty in $\omega_4$. Four adjoint inputs
supply at most twenty-four, so they cannot produce momentum
weight $\omega_4$. The products with input pairs
$(8,8),(7,8),(6,8),(5,8)$ recover nodes $7,6,5,4$ in degrees
$2,3,4,5$. These explicit products attain the lower bound five.
Thus the rows of Lemma~\ref{gen:exceptional-channels} attain
the bounds imposed by \eqref{gen:degree-obstruction} for both
modes and discrete elements. Together with
Propositions~\ref{gen:classical-upper} and~\ref{gen:classical-lower}
this completes the finite-type calculations for
Theorem~\ref{gen:fundamental-generation}.
\end{proof}

\section{Reconstruction from one screened quantum cluster seed}
\label{qva:app}
\begingroup
\def\pt#1{\par\medskip\noindent\textbf{#1.}\enspace}
\def\K{\mathbb M}
\def\LL{\mathcal L}
\def\one{\mathbf1}
\def\Db{\mathcal D}
\def\HH{\mathcal H}
\def\Ev{\operatorname{Ev}}
\def\pv{\operatorname{po}}
\def\ha{\mathrm{ht}}
\def\ie{\mathrm i}

Proposition~\ref{qva:basis-prop} gives a generating family
consisting of one fundamental current of each color, together
with the vacuum. A seed need not contain all these currents.
Moreover, the highest monomial of a representative records
neither its lower terms nor the sites of their derivatives.
We will recover the fundamental currents from the representatives
using only spectral shifts, linear combinations and local
coefficients of products.

Throughout this appendix $\W=\mathcal W^{\rm fin}$ and
$\HH=\mathcal H^{\rm fin}$ are the spaces of Section~\ref{qva:finite}.
We retain the field $\mathbb M$ there, adjoining $v^{1/2}$ for
the torus on the chosen branch when necessary. The operations are
the shifts $\tau_c$ for $c\in\Gamma=q^\Z t^\Z$ and the coefficients
$[x^n]\mathcal Y(A,x)B$ of the full product.

\begin{theorem}[Reconstruction from a single seed]\label{qva:one}
On the $t=1$ branch we start with the seed of an adapted
reduced word for the longest element of the Weyl group of
$\widetilde G$, including the frozen variables, as in
Section~\ref{atlas:sec:reduced-charts}.
On the $q=1$ branch we start with the full infinite interval
seed of \eqref{atlas:eq:ordinary-interval}. Here $\Sigma$ denotes
the chosen seed or any seed obtained from it by finitely many
mutations.
For each variable $X$ in $\Sigma$ we use the representative
$\sigma_{\boldsymbol b}(X)$ of Section~\ref{atlas:sec:atlas}
with the arguments specified in Section~\ref{qva:grid} below.

In every finite simple type, on either meromorphic domain of
Section~\ref{qva:finite}, the smallest $\mathbb M$-subspace
$U$ containing $1$ and these representatives and closed under
the stated operations satisfies
\[
                         U=\mathcal W^{\rm fin}.
\]
\end{theorem}

Mutation thus preserves the subspace generated in this
realization. We do not assert that a vertex automorphism takes
each representative to its mutated partner. The map
$\sigma_{\boldsymbol b}$ specifies only the initial fields.
In particular we need neither stability of $U$ under the
braiding nor closure under the product $\star_{\boldsymbol b}$
of Theorem~\ref{intro:section}.

\pt{Outline of the argument}
We first show how a scalar pole cancels two fundamental
currents of dual colors at a specific ratio of their arguments.
If the representatives were simply normalized products at
the prescribed arguments, this cancellation and an integral
change of basis would recover every fundamental current.
The main difficulty is to separate those normalized products
from the other terms of a representative.

We separate the terms by inserting fields between two fixed
lists. Exchanging a list across an insertion multiplies each
exponential by a meromorphic function of the relative argument.
Sections~\ref{qva:middle} and~\ref{qva:iteration} use the pole
orders and values of these functions to isolate the required
terms. The operations must act on the whole expression, since
membership of a product in $U$ tells us nothing about membership
of its individual factors. Section~\ref{qva:outside} then moves
the insertions to one side and removes the remaining field by
induction on height.

\subsection{The spectral grid and the highest arrays}\label{qva:grid}
As in Section~\ref{qva:finite}, $h,h^\vee$ are the Coxeter and
dual Coxeter numbers and $H=(\max_i d_i)h^\vee$. The longest
element defines the opposition involution by
$w_0\omega_i=-\omega_{i^*}$, and we write $Je_i=e_{i^*}$.
We use the following spectral parameters.
\[
\begin{array}{@{}ll@{}}
 \Gamma=q^\Z t^\Z,\quad g=qt & \text{site group and grid generator}\\
 P=q^Ht^{-h},\quad \delta=P^{-1} & \text{dual shifts}\\
 Q=P^{2\nu},\quad \nu\in\{1,-1\} & \text{period chosen so that }|Q|<1
\end{array}
\]
The domain fixes $\nu$ independently of the branch sign $\epsilon$
below. We call the set $g^\Z$ of argument multipliers the
\emph{spectral grid}. A site records the full multiplier
$q^at^{-b}$ before specialization. Its discrete index $n$ is
$a$ on the $t=1$ branch and $b$ on the $q=1$ branch. The
corresponding torus label is $-n$ in either case.
For the right inverse $\sigma_{\boldsymbol b}$ we choose the
following arguments. On the grid the exponent of $g$ is
$s=\epsilon n$.
\[
\begin{array}{c|c|c|c|c}
 \text{branch}&\epsilon&v&\text{remaining argument } b_j&
       \text{exact site }g^{\epsilon n}\\ \hline
 t=1&1&t^{-1}&v^{-n}& q^nt^n\\
 q=1&-1&q&v^{-n}& q^{-n}t^{-n}
\end{array}
\]
The entries are relative to the common argument $z$. In particular
$b_j=v^{-n}$ is allowed in Lemma~\ref{atlas:lem:extract}.
We call one occurrence of a weight $Y_i(\gamma z)$ a
\emph{letter} of color $i$ at the site $\gamma$.
On both branches we use the same $T_i$ by
Theorem~\ref{loc:fundamental-existence}(2). In the ordered basis
of Proposition~\ref{atlas:prop:source-bases} we list the factors
in decreasing index, breaking ties by a fixed order of the colors.
We apply \eqref{atlas:eq:widehat-word}, extract in this order and undo
the change of normal symbols as in \eqref{atlas:eq:right-inverse}.

\pt{Discrete input}
For arrays of discrete exponents we write $b\preceq m$ if
$m-b$ is a nonnegative sum of discrete root columns.
Each such column has two positive endpoints of its own color,
with all other entries strictly between them. Nonnegativity here
concerns the projected root counts. Exact two-parameter root
arrays can have negative entries.

Every seed variable has a highest array $m_j\ge0$, and all its
other arrays are strictly below $m_j$. To see this for an adapted
reduced word $i_1\cdots i_\ell$ for the longest element, extend it
to an infinite adapted sequence by $i_{u+\ell}=i_u^*$ as in
\cite[Example~5.5]{FHOOcluster}. Here $*$ acts on the simply laced
covering diagram of Definition~\ref{loc:height-datum}. Each
block contains every vertex, since the longest element lies
in no proper standard parabolic subgroup. Thus every vertex
occurs infinitely often.

In the finite prefix we freeze the last occurrence of each vertex.
Every mutable position has its successor in the prefix, so the
rows beyond the prefix vanish in its exchange column. These
entries remain zero under mutation at the mutable positions
of the prefix. Thus \cite[Theorem~6.6]{FHOOcluster} identifies
the resulting variables with canonical basis elements. For
intervals the same conclusion follows from
Proposition~\ref{ex:ordinary-cluster-basis}. In both cases
Proposition~\ref{atlas:prop:source-bases} gives a finite
unitriangular expansion in the ordered basis. Its leading
array is $m_j$ and all other arrays are obtained by root
lowerings.

The greatest-height term of the representative is a nonzero
scalar times the corresponding monomial on the grid. Indeed
the highest term of the changed product has no relative
contraction. Its matrix entries are Laurent polynomials, so
extraction simply evaluates it. Undoing the symbol change
multiplies it by a unit. Every lowering reduces the finite
weight by a nonzero sum of simple roots. Throughout the proof
we use $\ha(\lambda)=2\langle\lambda,\rho^\vee\rangle$.

To compare two arrays we read from the largest index downwards,
using a fixed color order at a tie. Every root column is positive
in this lexicographic order. The highest array of a seed variable
is consequently also its largest array in this order.

\begin{lemma}[An integral basis of highest arrays]\label{qva:cal1}
We write $\Lambda$ for the set of pairs consisting of a color and a
label occurring in the highest arrays of the initial seed.
For any of the seeds under consideration, the highest exponent
arrays $m_j$ of its variables form a $\Z$-basis of
$\bigoplus_{\lambda\in\Lambda}\Z e_\lambda$.
\end{lemma}
\begin{proof}
In the word seed we subtract from each prefix array the preceding
one for the same vertex, using zero at the first occurrence.
This gives the single weight label at that position. Repeated
occurrences of a vertex of color $i$ have labels spaced by $2d_i$.
Distinct vertices of that color have different residues modulo
$2d_i$. Indeed, next to a singleton orbit this follows from
Definition~\ref{loc:height-datum}. Along adjacent orbits of the
same size it follows successively since $d_i$ and $-d_i$ agree
modulo $2d_i$. In the interval seed every chain starts with a
singleton and each larger interval adds one new label. In both
cases the differences give precisely the coordinate vectors on
$\Lambda$, each once.
Even for an infinite chain, expressing a given interval or one
of its labels uses only finitely many terms.

Suppose the assertion holds before a mutation at $k$.
We write $M$ for the matrix with columns $m_j$ and
$b_k=b_k^+-b_k^-$ for the decomposition of the exchange column
into its positive and negative parts, both nonnegative.
In \eqref{ex:based} the two products on the right have largest
arrays $M b_k^+$ and
$M b_k^-$, since the order is invariant under addition. They
are distinct by independence and the nonzero exchange column,
so the larger term cannot cancel. The new array is therefore
$\max(M b_k^+,M b_k^-)-m_k$. Neither $b_k^+$ nor $b_k^-$ uses
coordinate $k$. This is a unimodular column replacement with
finite support, proving the induction step.
\end{proof}

Grid translation by $g^{\epsilon n}$ realizes every index
translation. Since every color occurs, Lemma~\ref{qva:cal1}
implies that the translates of the $m_j$ span the full grid
lattice over $\Z$. We also need an interval of each color, with
one letter at every index of its arithmetic progression. For
a word we choose a vertex of the required color and use the
frozen variable at the last occurrence of that \emph{vertex}.
Its indices have step $2d_i$ for color $i$. For the infinite
seed the step is two. A finite sequence of mutations leaves
arbitrarily long initial intervals unchanged.

\subsection{Dual poles and simultaneous cancellation}\label{qva:poles}
To remove a factor of color $i$ at $g^s z$, we pair it with
a factor of color $i^*$ at $\delta g^s z$. We first locate
the poles of the scalar Wick factors. We retain the contraction
matrix $\Phi=(t-t^{-1})H(q,t)$ of Section~\ref{qva:finite}
and the functions $G_{ij}$ of \eqref{qva:product}. The involution
$J$ commutes with $\Phi$. In the formula for $C^{-1}$ in
\cite[Theorem~3.13, formula~(3.14)]{fujitam} the numerator is
a Laurent matrix times $I-PJ$. Multiplication by $I+PJ$ cancels
the denominator $1-P^2$. Since the diagonal factor in $\Phi$
commutes with $J$, the matrix $L=(I+PJ)\Phi$ has integral
Laurent polynomial entries.
For a Laurent monomial $a$ we denote its coefficient in
$L_{ij}$ by $[a]L_{ij}$.

\Needspace{5\baselineskip}
\begin{lemma}[Orders on the two sets of sites]\label{qva:cal3}
Counting zeros positively, the order of $G_{ij}$ at $g^s$ is
one if $s=0$ and $i=j$, and zero otherwise. The order is zero
at both $\delta g^s$ and $P g^s$. Moreover the rational function
\begin{equation}\label{qva:c4}
\big(G_{ij}(u)G_{i^*j}(Pu)\big)^{-1}=\prod_a(1-au)^{[a]L_{ij}}
\end{equation}
has simple poles on $g^\Z\cup\delta g^\Z$ precisely at $1$ if $j=i$ and at
$\delta$ if $j=i^*$, and is a unit at the other points of these sets.
\end{lemma}
\begin{proof}
We grade $q^at^{-b}$ by $\ell=a+b$. At the lowest degree $\Phi$
starts with $-I$. Indeed, in column $i$ of $C$ the unique
lowest term is $p_i^{-1}e_i$ for $p_i=q^{d_i}/t$.
Factoring these terms gives a matrix with constant term $I$
and all other terms of positive degree. Inverting both parameters
gives the same leading value for $\Phi$ at the high end. Thus
$L$ is supported in degrees $0,\ldots,H+h$ with extreme parts
$-I,-PJ$. Taking logarithms gives \eqref{qva:c4}.
For $|P|<1$ the numerator $(I-PJ)L=(1-P^2)\Phi$ has extreme
parts $-I,P^2I$, and its terms of degree $H+h$ cancel.
In \eqref{qva:product} the terms giving a divisor at $g^s$
must have degree zero after multiplication by $Q^j$, $j\ge0$.
Only the constant term qualifies. The same count gives no
divisor at $\delta g^s$ or $Pg^s$. Inversion of both parameters
gives the other domain.
\end{proof}

For a list of fundamental currents we denote by $\N$ their
product divided by all pairwise highest contractions. With
independent arguments it is a rational normal symbol.
By the reciprocity following \eqref{quant:relprod}, reversing
two neighboring factors leaves this normalized symbol unchanged,
including the contributions of derivatives. Hence
a pole at ratio $u$ can also be studied at $u^{-1}$ in the
opposite order.

\begin{lemma}[Location and order of the dual pole]\label{qva:cal4}
For the ratio $u$ of the second argument to the first, every
pole of $\N(T_i,T_j)$ has the form $q^at^{-b}$. After reversing
the pair if necessary,
\[
             0<a\le H,\qquad 0<b\le h.
\]
Equality in either upper bound forces equality in both and
$j=i^*$. The dual pair has a simple pole with nonzero scalar
coefficient at $\delta$, and likewise at $P$ in the reverse order.
In particular the normalized product is regular at all $g^s$
and at all $\delta g^s$ except that dual pole.
\end{lemma}
\begin{proof}
\textit{Location.}
Propositions~\ref{p:wick} and~\ref{ord:sheet-bounds} give the
monomial form and the strict common sign. By
Lemma~\ref{qsc:principal} a nonzero polar coefficient is screened.
Its greatest-height part is polynomial in ordinary jets by
Lemma~\ref{mq:finite-height}, so each exponent in this part
is nonnegative at the exact sites. By
Proposition~\ref{qsc:primitives} both projections are lowerings
of the two input letters. They are nontrivial since the highest
pair has no pole and both projections have the same total root
counts. Lemma~\ref{st:large-gap} gives $a\le H$.

For the other bound, we denote the positive left Perron vector
of the finite adjacency matrix by $w$, with eigenvalue
$2\cos(\pi/h)$ as in Lemma~\ref{bin:terminal-dual}.
If $b>h$, the two input letters at $0,b$ pair to zero with
$w f(r)$, where
\[
 f(r)=\begin{cases}
 \sin(\pi(r-1)/h),&1\le r\le h+1,\\
 0,&\text{otherwise}.
 \end{cases}
\]
A root column of color $j$ at $r$ pairs to
$w_j(f(r-1)+f(r+1)-2\cos(\pi/h)f(r))\ge0$.
The leftmost root interval must start at $0$, so its center
is $1$. There the pairing is strictly positive. This contradicts
nonnegativity of the output.

If $b=h$, the pairing with $w\sin(\pi r/h)$ vanishes on
every root column between the endpoints. The extreme root
endpoints must be $0,h$, since each needs an input letter.
Both letters are thus canceled, and the sine is positive in the
interior. Hence the projected output vanishes. Its exact
exponent is nonnegative and so vanishes as well. Evaluating
its root equation at $q=e^{\pi\ie/H},t=1$ and pairing with
the positive row of
Lemma~\ref{bin:lem:positive-row} gives
$w'_i+e^{\pi\ie a/H}w'_j=0$. Thus $a=H$. Conversely, at
$a=H$ Lemmas~\ref{bin:dual-balance} and~\ref{bin:terminal-dual}
give the dual colors, $b=h$ and scalarity, after reversing the
pair. At $g^s$ the projected differences are $s,-s$.
At $\delta g^s$ one bound fails unless $s=0$.

\smallskip
\noindent\textit{Simplicity.}
Proposition~\ref{bin:boson}(1) supplies a nonzero logarithmic
residue. By Lemma~\ref{bin:terminal-dual} every coefficient of
the principal part at $u=\delta$ is scalar. This remains true
in the coordinate $x=\log(u/\delta)$, since each negative
Laurent coefficient in $x$ is a finite scalar linear combination
of the original polar coefficients. Keeping the first argument
fixed, we put $u=\delta e^x$ and collect the pairs whose
exponential becomes $1$ at $x=0$.
By Lemma~\ref{bin:lem:scalar-principal}, each uses the highest
term of the second current. Thus the first exponential is
$Y_{i^*}(\delta z)^{-1}$. The contribution of these pairs is
\[
  A(x)\exp\left(\sum_{j\ge1}x^j D^j\log Y_{i^*}(\delta z)/j!\right),
\]
where the coefficients of $A$ involve only the root derivatives
$D^j\log A_i(az)$, $j\ge1$, of Definition~\ref{qsc:fieldclass}.
A single weight exponent lies outside
the span of the shifted root columns. Indeed any nonzero
finite linear combination of these
columns has two distinct extreme $q$-indices. At either extreme
only endpoints can contribute. For a given color and exact
endpoint the center of the column is uniquely determined.
Thus $D\log Y_{i^*}(\delta z)$ is independent of the root derivatives.
If the pole had order $k\ge2$, the coefficient of $x^{-k+1}$
would still be polar. It would contain this jet times the nonzero
leading scalar. The remaining contribution at that order comes
from $A$ alone and cannot cancel it, contradicting scalarity.
\end{proof}

\subsubsection{Cancellation with repeated factors}
\label{qva:grid-states}
For a finitely supported array $m=(m_{i,s})\ge0$ on the grid,
$V_m$ denotes the value of $\N$ on $m_{i,s}$ copies of
$T_i(g^s z)$, with $V_0=\one$. The argument below proves
regularity at these simultaneous values. The resulting field
is screened and its term of greatest height is
\[
             Y^m=\prod_{i,s}Y_i(g^s z)^{m_{i,s}}
\]
in normal symbols. We write $m^*=Jm$, leaving the sites
unchanged. Here $m\ge n$ means $m_{i,s}\ge n_{i,s}$ for every
$i,s$.

\begin{lemma}[Cancellation]\label{qva:cal5}
The first list is on $g^\Z$ with array $m$, the second on
$\delta g^\Z$ with array $n^*$. Every occurrence has an
independent logarithmic displacement $x_a$. For each matching
label $(i,s)$ of $m,n$ we multiply $\N$ by $x_a-x_b$ for
every pair of occurrences there, $a$ in the first list and
$b$ in the second. The result is regular at the joint origin.
If $m\ge n$ its value there is
\begin{equation}\label{qva:c5}
c\,V_{m-n},\qquad c\in\K^\times.
\end{equation}
In particular $m=n$ gives a nonzero multiple of the vacuum. All
$m_{i,s}n_{i,s}$ factors at a matching label must be included.
\end{lemma}
\begin{proof}
At independent sites the Wick formula permits only pair
divisors. At a generic point of one of them all other arguments
are independent. We may put the pair first by symmetry of
$\N$. With its ratio written as the pole location times $e^x$,
contraction with the other inputs is a linear operation regular
in $x$, followed by division by the remaining highest contractions.
Indeed the ratios involving any other input are generic, and the
Taylor rule following \eqref{qva:wick} differentiates their
contractions along with the pair. Thus a bound on the order of
the \emph{sum} for the pair holds in the full product. The
different linear factors in the displacements are nonassociate
primes in the local power series ring. Clearing their individual
orders clears the denominator at intersections as well. This also
proves regularity in the definition of $V_m$.

We restrict one matched pair to its diagonal. It gives a
nonzero scalar by Lemma~\ref{qva:cal4}. Its full interactions
with a remaining input cancel, leaving the inverse of the two
highest contractions. For an input of color $j$ at relative
argument $u$ this is \eqref{qva:c4}, in the order with the
pair first. For an input matching a deleted slot there is
one simple pole, canceled by the remaining difference with
the opposite slot. At every other input the factor is a unit.
Passing from multiplicative to logarithmic differences changes
only these units.

We have obtained a regular unit times the shorter list with
exactly its own differences cleared. Induction gives
\eqref{qva:c5}, even when some surviving letters share the
center of a deleted letter.
\end{proof}

\begin{example}[Two copies at the same site]\label{qva:repeated}
In rank one the first repeated label occurs for $m=2$ and $n=1$
at a single site. With $P=(q/t)^2$, $\delta=P^{-1}$ and $S,\kappa$
as in Example~\ref{mq:ex:vir-mode-exchange}, we have
\[
 \left.(x_1-y)(x_2-y)\,
 \N\big(T(e^{x_1}z),T(e^{x_2}z),T(\delta e^yz)\big)
 \right|_{x_1=x_2=y=0}=\kappa^2 T(z).
\]
Indeed the first difference gives $-\kappa$ at $x_1=y$.
The inverse product of the two highest contractions with
the surviving current is $S(e^{x_2-y})$ by \eqref{qva:c4}.
Multiplication by $x_2-y$ gives another $-\kappa$ at $x_2=y$.
Identifying the two copies at the outset would hide this
second factor.
\end{example}

\subsubsection{The leading simultaneous coefficient}
The separate displacements in Example~\ref{qva:repeated} also
let us cancel several pairs at once. We place a finite ordered
list of states $V_{a_j}$ on $g^\Z$, followed by another list on
$\delta g^\Z$. After absorbing the grid translations in the
arrays, the signed arrays and their sum are
\[
 v_j=a_j\quad\text{on the first set},\qquad
 v_j=-a_j^*\quad\text{on the second},\qquad
 e=\sum_j v_j .
\]
Each input has a separate logarithmic displacement $x_j$.
By total order in the displacements we mean the lowest power
of $\lambda$ after replacing all $x_j$ by $\lambda x_j$
with the $x_j$ independent. We use the usual dot product on
arrays, so $\|a\|^2=\sum_{i,s}a_{i,s}^2$.

\begin{lemma}[Simultaneous coefficient]\label{qva:cal8}
With every $x_j$ of degree one, the total order of the product
on the vacuum is at least
\begin{equation}\label{qva:c8}
b(v)=\sum_{j<k}v_j\cdot v_k=
        \tfrac12\left(\|e\|^2-\sum_j\|v_j\|^2\right).
\end{equation}
When $e$ is a single positive coordinate vector or $e=0$,
the degree-$b(v)$ part is
\begin{equation}\label{qva:c9}
c\,R_v(\boldsymbol x)V_e,\qquad
     R_v(\boldsymbol x)=\prod_{j<k}(x_j-x_k)^{v_j\cdot v_k},
                       \qquad c\in\K^\times.
\end{equation}
\end{lemma}
\begin{proof}
The full product of normalized lists equals the normalized
product of their concatenation times the highest contractions
between distinct lists. We use this identity at independent
arguments before identifying displacements within each list.
On the same grid Lemma~\ref{qva:cal3} gives a simple zero for
each common label. Across the two grids the highest contraction
is a unit and Lemma~\ref{qva:cal4} gives at most a simple pole
for each matched occurrence. These are the exponents in
\eqref{qva:c9}. After division by $R_v$ the result is regular.
For a single surviving coordinate its value at zero is a nonzero
multiple of $V_e$ by Lemma~\ref{qva:cal5}. The same calculation
for $e=0$ gives a nonzero scalar. All differences were cleared
at independent occurrences before any identification.
\end{proof}

The passage from Lemma~\ref{qva:cal8} to a field in $U$ uses only
Laurent coefficients. The product is a rational homogeneous factor
times a joint power series in the displacements, and expansion in
$|x_1|>\cdots>|x_N|$ preserves total degree. If all the inputs
belong to $U$, each Laurent coefficient belongs to $U$. In
\eqref{qva:c9}, any nonzero coefficient of the scalar factor
therefore recovers $V_e$ up to a nonzero multiple.
\begin{example}[Cancellation in rank one]\label{qva:rank-one}
For a single color we denote by $e_s$ the letter at $g^s$.
The two arrays $e_0+e_2$ and $e_2$ on the first and second
grids give $v_1=e_0+e_2$ and $v_2=-e_2$. Formula~\eqref{qva:c9}
gives the leading term $c(x_1-x_2)^{-1}T_1(z)$, $c\ne0$.
The coefficient of $x_1^{-1}x_2^0$ in the order $|x_1|>|x_2|$
therefore recovers $T_1(z)$ up to a nonzero scalar.
\end{example}
\subsection{Support of ordered representatives}
Example~\ref{qva:rank-one} starts with two normalized products.
For a seed variable the corresponding product may be only one
summand of the ordered representative. We first describe which
other terms can occur, and then distinguish them by their
exchange factors.

\subsubsection{Exact classes and projected bounds}\label{qva:classes-bounds}
We extend the notation $Y^a$ from the grid to all of $\Gamma$.
For $a\in\LL^I$, $\LL=\Z[q^{\pm1},t^{\pm1}]$, the coefficient
of $\gamma$ in $a_i$ is the exponent of $Y_i(\gamma z)$ in
$Y^a$. The involution $\vee$ replaces
each site by its inverse. With $p_i=q^{d_i}/t$ the root and
contraction matrices are
\[
 C_{ii}=p_i+p_i^{-1},\quad C_{ij}=-[-c_{ij}]_q\ (i\ne j),\qquad
 \Phi=(t-t^{-1})\operatorname{diag}(q^{d_i}-q^{-d_i})C^{-1}.
\]
The columns of $C$ represent the roots. We call the image of
$a$ in $\LL^I/C\LL^I$ its \emph{exact class}. Thus two
exponents have the same class if their difference is an
integral combination of shifted root columns before either
specialization. After projection to one branch we compare
the arrays by $\preceq$ as in Section~\ref{qva:grid}.

\begin{lemma}[Support of the basis expansion]\label{qva:classes}
Each basis field $B_M$ of Proposition~\ref{qva:basis-prop} belongs to the
exact class of its list of weights. Its exponents in either
projection are below or equal to that of the list. Consequently
each exact class component of a screened state is screened.
If every exponent of a screened state is bounded above by $m$ in one
projected root order, the same is true of every list occurring
in its basis expansion.
\end{lemma}
\begin{proof}
Every term in a fundamental current differs from its highest
term by exact roots, and Taylor expansion at an assigned site
adds jets without changing the exponent there. The projected
bounds follow from Proposition~\ref{qsc:primitives}.
At greatest height the ordinary jet monomial determines its
exponent, including the weight underlying each derivative.
Subtracting the corresponding $B_M$ preserves the bound.
Induction on height gives the assertion, since each $B_M$
belongs to a single class.
\end{proof}

We will use this lemma also for the dual pair. Its scalar
coefficient in Lemma~\ref{qva:cal4} has exponent zero.
All terms in the pair have the same class at the dual ratio,
so $e_i+\delta e_{i^*}\in C\LL^I$. This is why the second
list in Lemma~\ref{qva:cal8} contributes with a minus sign.
\subsubsection{The two directions in the spectral lattice}\label{qva:scalar-orders}
The scalar for changing the order of two exponentials will
separate the terms of a seed variable. Here $u$ is the ratio
of the second argument to the first. We use multiplicative
arguments for the kernels, so $u=e^{-x}$ in \eqref{qva:wick}.
The contraction and the quotient of the two orders are
\[
 K_{a,b}(u)=\exp\sum_{n\ge1}(a^{\vee T}\Phi b)(q^n,t^n)u^n/n,\qquad
 R_{a,b}(u)=K_{a,b}(u)/K_{b,a}(1/u).
\]
Thus $R_{a,b}$ multiplies the reversed product to give the
original one. For $u=e^{-x}$ the scalar of $\mathcal S(x)$ on
the original tensor in \eqref{qva:wick} is $R_{a,b}(u)^{-1}$.
We write $\Db$ for the image of the Laurent matrix $(1-Q)\Phi$
in $\LL/(P^2-1)$. In this quotient $[\gamma]$ collects the
coefficients of all sites in $\gamma Q^\Z$.

\begin{lemma}[Orders of the exchange factors]\label{qva:exchange-orders}
The function $R_{a,b}$ is $Q$-periodic. Write
$\pv_{u=\gamma}f=-\operatorname{ord}_{u=\gamma}f$, where $\operatorname{ord}$
counts zeros positively as in Lemma~\ref{qva:cal3}. Thus a pole
has positive signed pole order, and
\begin{equation}\label{qva:l1}
\pv_{u=\gamma} R_{a,b}(u)
                  =[\gamma^{-1}]a^{\vee T}\Db b .
\end{equation}
\end{lemma}
\begin{proof}
For a pair of colors we write $(1-Q)\Phi_{ij}=\sum_\alpha c_\alpha\alpha$
and $D_0(u)=\prod_\alpha(1-\alpha u)^{c_\alpha}$.
Equation~\eqref{qva:product} gives
$G_{ij}(Qu)=D_0(u)G_{ij}(u)$. Invariance of $\Phi$ under inversion
of both parameters gives $c_{Q/\alpha}=-c_\alpha$.
The sum of the $c_\alpha$ and their first moments in the two
exponents vanish. Indeed $C(1,1)$ is invertible and the two
scalar differences in $\Phi$ vanish at $(1,1)$. Thus
$D_0(1/(Qu))=D_0(u)^{-1}$, including the constant multiplier.
By symmetry of $\Phi$ the quotient of the two contractions is
periodic. This extends to all exponentials by multiplication.

To compute the order at $\gamma$ we replace $\gamma$ by
$\gamma Q^{-N}$ for $N$ large. The reversed contraction is a
unit there. Each term in the Laurent numerator of the forward
contraction with label in $\gamma^{-1}Q^\Z$ contributes exactly
once in \eqref{qva:product}. The other terms contribute zero.
This proves \eqref{qva:l1}.
\end{proof}

Two consequences will be used repeatedly. First, multiplying
a center by powers of $Q$ preserves the exchange factor and
allows the contraction in one specified order to be a unit.
More precisely, we order fixed centers $q^at^{-b}$ by increasing
$\nu a$. For any finite collection of offsets the contractions
in this order are units when consecutive centers are sufficiently
far apart, by \eqref{qva:product}. We call this the reference
order. Second, the following identities hold in the quotient.
\begin{equation}\label{qva:period-relations}
   \Db^\vee=-\Db,\quad P\Db=-J\Db,\quad \Db C=0,\quad C^T\Db=0 .
\end{equation}
They follow from symmetry of $\Phi$, $\Phi^\vee=\Phi$ and Laurent
polynomiality of $(I+PJ)\Phi$. In fact $R$ is identically one
against roots by the reciprocal relative factors, including for
independently displaced roots.

We next distinguish grid indices using a degree that is constant
on each class of sites modulo $Q^\Z$. With the sign $\epsilon$
of Section~\ref{qva:grid} we set
\begin{equation}\label{qva:site-degree}
 d(q^at^{-b})=-\epsilon(ha-Hb)/\gcd(h,H),\qquad
 \Delta=(h+H)/\gcd(h,H).
\end{equation}
Thus $d(Q)=0$ and $d(g^{-\epsilon n})=\Delta n$.
For a Laurent sum modulo periods, $d$ is the largest degree of
a class with nonzero coefficient, and $d(0)=-\infty$.
We will need one row that detects the largest degree in the
whole vector $\Db b$. In nonsimply laced type we use the
following color $i$, with numbering specified by the symmetrizers.
\[
 \begin{array}{c|cccc}
 \text{type}& B_l&C_l&F_4&G_2\\
 (d_1,\ldots,d_l)&(2,\ldots,2,1)&(1,\ldots,1,2)&(2,2,1,1)&(3,1)\\
 i& l-1&l&2&1
 \end{array}
\]
\begin{lemma}[Detection of the largest degree in one row]\label{qva:row-degree}
In each of the four types in the table, every vector $x=\Db b$,
$b\in\LL^I$, satisfies $d(x_j)\le d(x_i)$ for all $j$.
\end{lemma}
\begin{proof}
By \eqref{qva:period-relations}, $C^Tx=0$. Reading from either
end of the chain toward $i$ gives
\[
       x_{\rm next}=(p_j+p_j^{-1})x_j-x_{\rm prev},
\]
with zero outside the chain. The coefficient toward $i$ in
column $j$ is $-1$. Since $hd_j\ne H$ in the table, one of
$p_j,p_j^{-1}$ has strictly positive degree and is a unit.
If the first entry on an arm vanishes, the relation forces
each successive entry up to $i$ to vanish. Otherwise, the term
of positive degree gives a unique largest degree at the next
step, since its coefficient is a unit and the preceding entry
has smaller degree. Induction gives strict increase along each
nonzero arm.
\end{proof}

\begin{remark}[Effect of jets on exchange factors]\label{qva:jet-rule}
The rule following \eqref{qva:wick} applies to $R$ as well
as to the contraction. A jet of order $r$ contributes a
logarithmic derivative of order $r$, and a pair of jets contributes
one of their combined order. Such a derivative adds at most its
order to the pole order and adds nothing at a regular unit.
Root derivatives make no contribution to an exchange, since the
corresponding quotient is identically one.
\end{remark}

\subsubsection{Spectral support after ordered extraction}\label{qva:attachments}
In nonsimply laced type we choose the color $i$ in
Lemma~\ref{qva:row-degree}. In simply laced type we may use
any color. We choose an interval representative $F$ of color
$i$ with index set $I_0$, grid array $m$ and largest index
$N=\max I_0$. We also choose an interval representative $G$
of color $i^*$ with index set $I_1$. Both exist by
Section~\ref{qva:grid}. We rescale each
to have highest coefficient one. The normalized grid product
$V_m$ has class $m$ and only root derivatives. Indeed the common
highest exponential can be factored out before taking the
regular value. We compare $F$ with this entire product.

\begin{lemma}[The first missing index]\label{qva:missing}
There is a finite decomposition of $F$ with the following
properties. The contribution of the highest ordered word at
the assigned values is $V_m$. In each other summand we can
represent its exact class by a list of weight letters.
Reading $I_0$ from the largest index down, we encounter a first
missing letter at some $n\in I_0$. All letters above $n$
are unchanged. Every other letter in the list, at a site
$a$, satisfies $d(a^{-1})<\Delta n$ with $d,\Delta$ as
in \eqref{qva:site-degree}.

In each summand we may express the jet polynomial in root
derivatives and weight derivatives so that every weight
derivative has site $a$ with $d(a^{-1})<\Delta N$.
This holds even when the letter at $N$ is unchanged. The same
statements apply to $G$ and to grid translates, with their own
index sets.
\end{lemma}
\begin{proof}
In the expansion in ordered products, a word other than the
highest one has a dominant array $m'\prec m$. The two extreme
endpoints of the nonzero sum of lowering columns $m-m'$ must
both be covered by letters of $m$. Indeed, only positive
endpoints contribute there and $m'\ge0$. At the upper extreme
$m$ has just one letter, so $m'$ has none there. All new
letters lie strictly below it and all indices stay in the
original range. We must also account for changes in the sites
of the letters of a fixed word, including the highest word.

\smallskip
\noindent\textit{A common list of poles.}
For a word of length $s$ we write $n_1\ge\cdots\ge n_s$ for
its indices. The full arguments, relative to $z$, are
$q^{n_j}x_j$ on the $t=1$ branch and $t^{-n_j}x_j$ on the
$q=1$ branch. In both cases $b_j=v^{-n_j}$. For $j<k$ let
$\mathcal P_{jk}$ be the finite set of integers $c$ for which the
original normalized pair can have a pole at $x_j=v^c x_k$.
Lemma~\ref{qva:cal4} gives
\[
               c\in \mathcal P_{jk}\quad\Longrightarrow\quad
               n_j>n_k,\qquad c>0 .
\]
Here $x_j/x_k$ has exponent $c$ in the other projection.
The two projected gaps have the same strict sign at a pole.

We claim that just before extracting in $x_j$, the denominator
of each matrix entry of the \emph{sum}, apart from Laurent
monomials, divides a product of powers of
\[
       x_r-v^c x_k,\qquad j\le r<k\le s,\quad c\in \mathcal P_{rk}.
\]
For the finite words used here, \eqref{atlas:eq:neutral-change}
and the Taylor rule of Section~\ref{atlas:sec:integral-symbols}
involve only rational functions of the remaining arguments over
$\mathbb C(q,t)$, adjoining $v^{1/2}$ when needed. Indeed, the
multipliers in \eqref{atlas:eq:gauges} are rational and the
differential operators on each jet polynomial act by finite
sums. The identities therefore hold over $\mathbb M$ with $q,t$
independent, without any extension of the completed coefficient
field to $\mathbb M$.

For $j=1$ the calculation following \eqref{atlas:eq:widehat-word}
restricts the possible ratios to $v^\Z$ with uniformly bounded
orders. At $x_r=v^c x_k$ the regular quotients are units by
the calculation following \eqref{atlas:eq:J0}. Indeed the
uncanceled binomials involve a nonzero power of the parameter
independent of $v$. Coincident sites have the same discrete
index. With these indices fixed, the change of symbols and its
inverse commute with local Laurent coefficients at the generic
point of the divisor, by the Taylor rule. The highest scalar
normalization is a unit there. We can thus apply the pair
argument of Lemma~\ref{qva:cal5} to the combined normal symbol,
with all other arguments independent, to exclude ratios outside
the indicated sets. This uses no commutation with the global
extraction $L_{x_j}$.

For the induction step, the two endpoint
expansions in the proof of Lemma~\ref{mq:projection} replace
every factor involving $x_j$ by Laurent monomials in the
remaining scales, coefficient by coefficient. Evaluation of the
extracted polynomial at $b_j$ creates no denominator.

Consequently, if $f$ is the sum at this step, then
\[
 (L_{x_j} f)(b_j)=
 \sum_{a\in S_j}\Res_{x_j=a}\frac{f\,dx_j}{x_j-b_j},\qquad
 S_j=\{b_j\}\cup\{v^c x_k:k>j,\ c\in \mathcal P_{jk}\}.
\]
This is \eqref{e:allpoles}, possibly with some zero residues.
We now distribute the right hand side over the summands,
using the \emph{same} $S_j$ for each of them. Additional
principal parts in separate summands cancel in the sum.
Even if a summand has a pole at $b_j$, the single residue there
takes its constant Laurent coefficient in $x_j-b_j$.

For example, the Laurent-polynomial part in $w$ of
$w^2/((w-a)(w-b))$ is $1$. For an assigned value $c$ the
residue at $a$ in \eqref{e:allpoles} is
$a^2/((a-b)(a-c))$ for distinct $a,b,c$. Its apparent pole
at $a=b$ cancels with the residue at $b$. If $a,b$ are the
same power of $v$ times two free scales of equal index, using
this pole in a later step would introduce a substitution between
tied indices.

\smallskip
\noindent\textit{Following the sites.}
In each sequence of residue choices, an index $j$ either
receives $b_j$ or points to a later $k$ by the substitution
$x_j=v^c x_k$. Every such chain ends at an assigned value.
A substitution applies also to all earlier scales already
expressed in terms of $x_j$. Writing the final value as
$x_j=v^{r_j}$ gives
\[
 r_j+n_j=
 \begin{cases}
  0,&x_j=b_j,\\
  (n_j-n_k+c)+(r_k+n_k),&x_j=v^c x_k.
 \end{cases}
\]
Thus every step along a nonempty chain contributes a strictly
positive integer. At the resulting site $a_j$ the discrete
index is still $n_j$, and \eqref{qva:site-degree} gives
\[
 d(a_j^{-1})=\Delta n_j-\frac{r_j+n_j}{\gcd(h,H)}
       \begin{cases}H,&t=1,\\h,&q=1.\end{cases}
\]
In particular the degree drops strictly whenever the letter
moves. The branch names specify the projection throughout,
with $q,t$ still independent.

Before extraction each current is its highest weight letter
times a sum involving only root monomials and root derivatives
in normal symbols. At each chosen point only a finite Taylor
expansion is needed, since the scalar factors are rational of
bounded pole order and the normal factors are regular there.
Taylor expansion differentiates a root into root derivatives.
Differentiation of a weight produces jets at its own site,
which follow the same substitutions as the weight. At a fixed
exponent, the symbol change and its inverse act by a scalar
and constant-coefficient differentiations. These preserve the
polynomial algebra in the indicated linear forms. Hence the
list of sites $a_j$ represents the exact class of every term
so obtained, even at a multiple pole.

If a letter at $N$ is present in the word, it is the unique
first input. At its assigned value all other scales are still
independent, so this evaluation is regular. If the letter stays
there, its site is constant at every later step and no weight
derivative is taken there. If it moves, the strict degree drop
applies to its derivatives as well. This proves the jet bound.

For a lower word we mark the upper endpoint lost on passing
from $m$ to $m'$. In every word we also mark the original
indices of all letters that move. The largest mark, if any,
belongs to $I_0$, since new letters of a lower word lie below
its lost endpoint. Above that mark all letters are unchanged.
At the mark the unique original letter is absent or has moved,
so all remaining letters satisfy the strict bound.

Only the highest word with all values assigned has no mark.
For this choice we keep the word together. Its joint regularity
at the grid follows from Lemma~\ref{qva:cal5} and the local
Taylor rule for the symbol change. The successive constant
coefficients thus give the joint value. On undoing the change
of symbols we obtain $V_m$ divided by the highest scalar
$\SymbolChange(E(\boldsymbol b))$ in
\eqref{atlas:eq:widehat-word}. No other choice contributes
the top term, since on that term extraction is evaluation of
a Laurent polynomial. Normalizing $F$ gives precisely $V_m$.
The decomposition describes support. We have used no screening
condition on the individual residues.
\end{proof}

\subsection{Products with two positions for insertions}\label{qva:middle}
A comparison of exponents by itself gives no way to separate
summands in $U$. We will surround a product by copies of $F$
and $G$ and take coefficients of the entire product. To keep
track of which further insertions are allowed, we work with
tensors before evaluating their Wick contractions.

\subsubsection{Coefficients with independent insertions}\label{qva:positions}
For independent logarithmic variables $S$ we set
\[
  k_S=\Fr\K[[S]],\qquad
  V\{S\}=(\K[[S]]\setminus\{0\})^{-1} V[[S]]
\]
for an $\mathbb M$-vector space $V$. A tensor over $k_S$ is a
finite sum of simple tensors, whereas a series in $V\{S\}$ may
involve infinitely many linearly independent coefficients.
For a subspace $U\subset V$, a fraction belongs to $U\{S\}$
exactly when its image in $(V/U)\{S\}$ vanishes. Indeed, a
nonzero scalar series acts injectively on vector-valued series,
as one sees by applying linear functionals. Clearing a denominator
therefore reduces the assertion to the coefficients. We may
multiply by scalar fractions, choose any iterated Laurent
expansion and restrict to a diagonal whenever the final
denominator is nonzero there. None of these steps requires a
topological closure of $U$.

We call each position in a tensor product a slot. To specify
where further fields may be inserted, we arrange the slots of
a finite tensor of ambient symbols in three lists
\[
                               L\mid Z\mid R'.
\]
The bars mark the two positions for insertions. The fixed
slots have finite, mutually disjoint sets of possible sites at
large separations in the reference order. We also allow
additional slots in $Z$ whose displacements $S$ remain
independent during coefficient extraction. We call these
slots \emph{spectators}.

The map $\Ev$ evaluates the tensor. We translate the normal factors and
multiply their pairwise Wick contractions. Fixed pairs use the
reference order of Section~\ref{qva:scalar-orders}. Every pair involving
a spectator or a new insertion uses the written order. These
pairwise choices make sense because the scalars commute before
we take auxiliary coefficients for jets.

\begin{definition}[Admissible tensors]\label{qva:admissible}
A tensor is admissible if inserting any two finite ordered lists
of fields of $U$ at the two bars, with independent displacements
$T$, gives an evaluation in $U\{S,T\}$. Either list may be empty.
\end{definition}

An inserted list can be included in $Z$ as spectators at the
corresponding end. Admissibility persists by concatenation.
We may also place $U$-inputs on the outside by taking vertex
products. For an input $B$ at displacement $y$ on the right
the required operation on an evaluated state $A$ is
$e^{yD}\mathcal Y(A,-y)B$. Translation is available since
$\mathcal Y(A,y)1=e^{yD}A$.

\begin{lemma}[Faithfulness of evaluation]\label{qva:faithful}
On tensors of the specified supports $\Ev$ is injective over $k_S$.
\end{lemma}
\begin{proof}
At fixed exponents a contraction either multiplies the jet
polynomial by a nonzero scalar or differentiates it, lowering
its polynomial degree. Thus the contraction operator is triangular
with nonzero diagonal on the finite span of partial derivatives
of the jet polynomials. For the remaining
normal product we clear order-zero denominators. At each exact
site the ordinary jets occur at distinct displacements, since at
most one fixed slot uses that site at zero. Truncation and Hermite
interpolation as in Theorem~\ref{qva:thm} give independent ordinary
variables over $k_S$. More explicitly, after the denominators
are cleared we can set all sufficiently high ordinary jets to
zero at each site. The remaining linear forms are evaluations
of a polynomial and its prescribed derivatives at distinct
points. Taking the degree at least the sum of the required
multiplicities minus one makes this linear map surjective.
Thus no polynomial relation among the translated jets is
possible, even for overlapping spectator supports.
\end{proof}

For actual ordered products of $U$-inputs all coefficients in
the original nested expansion lie in $U$. After clearing a
common denominator their images in the quotient by $U$ vanish.
The iterated Laurent expansion is injective on these fractions,
so the same conclusion holds before choosing the expansion.

The next observation allows us to retain the full evaluated
product when several consecutive factors are replaced by a
single coefficient.

\begin{lemma}[Taking a coefficient of a block]\label{qva:block}
Suppose each outside factor lies on the same side of every
member of a given block in the pairwise contractions. With the
outside displacements independent, we expand first in the block
variables. Taking a coefficient of the full product in these
variables gives the outside product with the corresponding
coefficient of the block.
\end{lemma}
\begin{proof}
We write the displacements in the block as $x+u_j$, where
$x$ is the common displacement. Over the field of outside
variables, every outside contraction has a Taylor expansion in
the $u_j$ at zero. On an exponential, taking the Taylor series
of the translated normal factor and then contracting it with
an outside factor gives precisely this series by the rule
following \eqref{qva:wick}. This uses the same order against
that factor for every member of the block. Taking auxiliary
coefficients proves the assertion for jets, including the
derivatives of outside scalars. We can do this after clearing
the internal denominator, since it depends only on differences
$u_j-u_k$. Restoring it in the chosen iterated Laurent order
uses only finitely many terms at each coefficient.
\end{proof}

In particular, adding exterior $U$-inputs preserves membership
in $U\{S,T\}$ with the new variables included. This follows
coefficient by coefficient from the exterior operations above
and then by passage to the quotient. This argument uses no
operation on the separate factors of an evaluated block.

\subsubsection{Separating exponents by exchange factors}\label{qva:selection}
We use two features of the exchange factors. Their pole orders
will first select exponents with a prescribed sign. Later their
dependence on an independent argument will distinguish the
terms of a representative that give its normalized grid product.

\begin{lemma}[A test for proportional exchange factors]\label{qva:positive}
There is a point $\zeta=(e^{\ie\theta},e^{-\ie\theta})$ and
a positive left null row $w$ of $C(\zeta)$ with $wC_{\rm fin}>0$,
where $C_{\rm fin}=C(1,1)$. For a nonzero nonnegative grid
array $M$, if $R_{M,a}/R_{M,b}$ is constant in its argument, then
\[
                        w(a-b)(\zeta)=0.
\]
\end{lemma}
\begin{proof}
We increase $\theta$ from zero to the first singularity of $C$.
The diagonal entries are $2\cos((d_j+1)\theta)$, so the smallest
eigenvalue reaches zero at or before $\pi/(2(1+\max_j d_j))$.
Indeed the symmetrizers $[d_j]_q$ remain positive in this range.
The symmetric conjugate has nonpositive off-diagonal entries
and connected diagram. Its lowest eigenvalue is simple with
a strictly positive eigenvector. At the first zero we obtain
positive left and right null vectors $w,v_0$.

For $m=-c_{ij}>0$ we have $m\le d_j$, so
$m/[m]_q\le d_j/[d_j]_q$ by monotonicity of $\sin x/x$.
Also $\cos((d_j+1)\theta)<[d_j]_q/d_j$ by averaging cosines.
Consequently the null equation in column $j$ gives
\[
 \sum_{i\ne j}w_i(-c_{ij})
 \le \frac{d_j}{[d_j]_q}\,2w_j\cos((d_j+1)\theta)<2w_j .
\]
This is the asserted strict positivity.

By \eqref{qva:l1} constancy forces every coefficient of
$M^{\vee T}\Db(a-b)$ to vanish modulo $P^2-1$.
Thus the Laurent polynomial $(1-Q)M^{\vee T}\Phi(a-b)$ is
divisible by $1-Q$, since $1-Q$ and $P^2-1$ are associates.
In particular $M^{\vee T}\Phi(a-b)$ is itself Laurent.
After multiplication by $\det C$ we may evaluate at $\zeta$.
The adjugate is a nonzero multiple of $v_0w$. The left factor
\[
 M^{\vee T}(\zeta)\operatorname{diag}
       (2\ie\sin(d_j\theta))v_0
\]
is nonzero since $g(\zeta)=1$ and $M$ is nonnegative and
nonzero. Also $t-t^{-1}\ne0$ there. This proves the assertion
using only Laurent polynomials at $\zeta$.
\end{proof}

We now apply these exchange factors to the interval
representatives $F,G$ fixed in Section~\ref{qva:attachments}.
We will place copies of $F$ in the middle list $Z$.
In one such copy we collect terms with equal exponents $b$,
retaining those with nonzero jet polynomial. Among them is
the grid exponent $m$.
We set $D_*=\max_{b,j}d((\Db b)_j)$.

\begin{lemma}[A positive pole order]\label{qva:positive-order}
There is a class $\alpha\in\Gamma/Q^\Z$ of degree $D_*$ for
which the coefficient in row $i$ satisfies
\begin{equation}\label{qva:f-order}
         f(b)=[\alpha](\Db b)_i,\qquad
         f_{\max}=\max_b f(b)>0.
\end{equation}
\end{lemma}
\begin{proof}
In nonsimply laced type Lemma~\ref{qva:row-degree} puts the
largest degree in row $i$.
The vector $\Db m$ is nonzero. Indeed if $\Db e_i=0$,
the divisibility argument of Lemma~\ref{qva:positive} with
$M=a=e_i$, $b=0$ would give $w_i=0$. Distinct grid translates
of $\Db e_i$ have different largest degrees, so their sum
$\Db m$ is nonzero. Finally $J=1$ in these types. By
\eqref{qva:period-relations}, multiplication of a site by $P$
reverses the sign of its coefficient without changing its degree.

In simply laced type every normalized pair pole is a power of
$p=q/t$. Otherwise the two letters, separated by $q^at^{-b}$
with $a,b>0$ and $a\ne b$, would lie in distinct cosets of
$p^\Z$ in $\Gamma$. Each root column lies in a single coset.
For a nonnegative exponent of greatest height in a polar
coefficient, the endpoint argument in Lemma~\ref{qva:cal4}
places all its first projected indices strictly between $0$
and $a\le h$. We restrict the exact root equation to the
coset containing the first letter, taken at $1$. Evaluating
at $p=e^{\pi\ie/h}$ and pairing with the positive null row
annihilates every root column. The first letter gives a positive
real number, whereas the output is zero or has positive imaginary
part. This is impossible.

Thus along a chain of substitutions the initial site has
the same degree as the terminal grid site, since $d(p)=0$.
By the endpoint argument in
Lemma~\ref{qva:missing} every such terminal index is at least
$\min I_0$. Now $\Phi=(g+g^{-1}-p-p^{-1})C^{-1}$.
The extreme terms of $(1-p^{2h})C^{-1}$ are $pI$ and
$-p^{2h-1}I$, by expansion at zero and infinity. Its entries
have degree zero for $d$. The term $g^{-\epsilon}$ in the
scalar factor has degree $\Delta$, and the two extreme powers
of $p$ remain distinct modulo $p^{2h}-1$. Thus the least index
of $m$ gives both signs in row $i$ at degree
$\Delta(1-\min I_0)$. No other summand can have larger degree.
Changing the meromorphic domain negates the numerator modulo
$P^2-1$, so a positive coefficient occurs on either domain.
\end{proof}

We use the class $\alpha$ from Lemma~\ref{qva:positive-order}
to read off $f(b)$ in \eqref{qva:f-order} by exchanging a second
interval with the middle copy of $F$.

\begin{lemma}[Exchange with a second interval]\label{qva:interval-test}
Suppose the middle copy has center $s$ and exponent $b$.
An auxiliary copy with center $l$ is placed on the left or the
right according to the following table, where $N'=\max I_1$.
\[
 \begin{array}{c|c|c|c}
 &\text{auxiliary field}&l/s\pmod{Q^\Z}&\text{largest index}\\ \hline
 \text{left}& F&g^{-\epsilon N}\alpha&N\\
 \text{right}&G&g^{-\epsilon N'}P\alpha&N'
 \end{array}
\]
We take $b$ from the collected exponents used to define $D_*$.
For the auxiliary field we use the decomposition of
Lemma~\ref{qva:missing}. The signed pole order of the exchange
is $f(b)$ if the list representing the auxiliary class retains
the letter at the largest index in the table, and zero otherwise.
Logarithmic derivatives involving only auxiliary jets against
the middle exponential are regular.
\end{lemma}
\begin{proof}
On the left, for auxiliary exponent $a$ the order is
$[l/s]a^{\vee T}\Db b$ by \eqref{qva:l1}. If $a^0$ is the
sum of the letters in the chosen list, then $a-a^0\in C\LL^I$.
Since $C^\vee=C$ and $C^T\Db=0$, we can replace $a$ by
$a^0$ in this expression. A letter at a site $\gamma$ with
$d(\gamma^{-1})<\Delta N$ cannot contribute in degree
$D_*+\Delta N$.
Its exchange with the middle exponential is a unit at this ratio.
By Lemma~\ref{qva:missing} only the letter at $N$ can contribute,
and its contribution is $f(b)$.
Even when this letter remains, the strict degree bound applies
to every weight direction needed in the auxiliary jet polynomial.
Its logarithmic derivatives against the middle exponential
are therefore regular. Root directions contribute zero. These
claims hold on the span of the indicated jet directions, so
collecting auxiliary terms with equal exponents preserves them.

On the right, reversing the order gives
$-[l/s]a^{\vee T}\Db b$. The same degree comparison leaves only
the letter at $N'$. Since $P\Db=-J\Db$ by
\eqref{qva:period-relations}, its color $i^*$ gives $f(b)$
again. The argument applies for either sign of $f(b)$ and
also for $f(b)=0$.
\end{proof}

\subsubsection{Two lists with matching highest arrays}\label{qva:matched-lists}
We will insert a list on each side of the middle slots.
On the left it consists of $F$ translated by $g^{\epsilon j}$
for $j\in I_1$. On the right it consists of $G$ translated by
$\delta g^{\epsilon j}$ for $j\in I_0$. Before the common factor
$\delta$ on the right the highest arrays are $M$ and $JM$, where
\[
                M=\sum_{a\in I_0,\, b\in I_1}g^{\epsilon(a+b)}e_i.
\]
The intervals can have different lengths, and $M$ can have
repeated sites. We write $I_2=\{a+b:a\in I_0,\ b\in I_1\}$.
For each $n\in I_2$ we form one group on each side. The middle
copies of $F$ in this group have distinct centers in the class
$s_n$ given by $1/s_n=g^{-\epsilon n}\alpha$ modulo $Q^\Z$.
We place the auxiliary copies as in Lemma~\ref{qva:interval-test}.
The following quantities control the comparison of pole orders.
\begin{center}
\small
\begin{tabular}{@{}l@{\hspace{1.5em}}p{.76\linewidth}@{}}
\toprule
$c_n$ & Multiplicity determined by the finite supports, so the
first missing letter outweighs all changes at lower indices.\\[2pt]
$A c_n$ & Number of middle copies per group. The common factor
$A$ makes the loss in scalar pole order at least $A$.\\[2pt]
$B_0$ & Number of auxiliary copies per group, chosen to exceed
the possible gain from differentiation.\\[2pt]
$C$ & Bound on the change in scalar pole order per occupied
reserved center.\\[2pt]
$C'$ & Constant in the jet estimate of Lemma~\ref{qva:jet-bound},
obtained from $C$ by allowing for the inserted jets and Taylor
coefficients.\\
\bottomrule
\end{tabular}
\end{center}
We first choose the $c_n$. The bounds $C,C'$ are independent
of $A$ and $B_0$, so we can choose $A$ next and then $B_0$.

The reference order determines the contractions of the fixed
slots. On the left each group consists of its
middle copies followed by its auxiliaries. The groups are
ordered by increasing $d(s_n)$. On the right the auxiliaries
precede their middle copies and the groups are ordered by
decreasing $d(s_n)$. We leave room between the two sides for
further fixed centers. Multiplying individual centers by powers
of $Q$ realizes this order with arbitrarily large separations.

In written order the left auxiliaries form $L$, all middle
copies form $Z$, and the right auxiliaries form $R'$. Each of
these three lists retains its reference order. Besides the
exchanges within a group this creates some exchanges between
groups. For a left auxiliary $l_j$ crossing an earlier middle
center $s_k$ we have
\[
              l_j/s_k=(l_j/s_j)(s_j/s_k),\qquad d(s_j/s_k)>0 .
\]
The degree of $l_j/s_k$ then exceeds $D_*+\Delta N$, so the
crossing has order zero. On the right a middle
center $s_j$ crossing an earlier auxiliary $l_k$ has
$d(s_k/s_j)>0$. The tested degree in $-[l_k/s_j]a^{\vee T}\Db b$
is again too high. Thus neither crossing contributes a scalar
pole or zero.

\subsubsection{A nonzero tensor with positive orders}\label{qva:positive-orders}
We call the sum of the orders of the logarithmic jets in a
monomial, counted with multiplicity, its \emph{jet weight}.
This differs from its polynomial degree in the jets. For
example, a single second derivative of a logarithm has jet
weight two and polynomial degree one.
\begin{lemma}[Selecting positive orders]\label{qva:prepared}
For fixed $c_n$ and $A$, and sufficiently large $B_0$, there
is a nonzero admissible tensor in which every middle exponent
$b$ satisfies $f(b)>0$. The sum of the logarithmic jet orders
in its middle slots is at most $AJ_0$, where $J_0$ is independent
of $A,B_0$.
\end{lemma}
\begin{proof}
We give the fixed slots displacements $\lambda_j\tau$ with
distinct constants $\lambda_j$. On the undisplaced tensor $v_0$
of their inputs, let $\mathcal R(\tau)$ multiply the exchange
factors for exactly the fixed pairs reversed in written order,
with the jet rule. We leave all translations of the normal factors
in the reference evaluation $\Ev_\tau$. Thus the written product
is $\Ev_\tau(\mathcal R(\tau)v_0)$, also with arbitrary independent
insertions at the two bars. This identity follows by multiplying
the pairwise scalar identities before taking jet coefficients.

For fixed exponents the scalar pole order is the sum of the
orders of the reversed pairs. Crossings between different groups
have order zero. By Lemma~\ref{qva:interval-test}, each middle
exponent $b$ contributes at most $B_0\max(f(b),0)$ within its
group. The largest scalar order is consequently
\[
         p_0=B_0 f_{\max} N_{\rm mid},\qquad
         N_{\rm mid}=2A\sum_{n\in I_2}c_n .
\]
It is attained by choosing the highest auxiliary exponent at
every auxiliary slot and a maximizing exponent at each middle
slot. For this tuple the component of highest polynomial degree
in the jets is a tensor product of nonzero homogeneous
polynomials, one in each slot. Multiplication by the leading
scalar preserves its nonvanishing since the slopes are distinct.
Every differentiated contraction lowers this degree. Different
exponent tuples are independent before evaluation, so the
actual pole order $p$ of $\mathcal R(\tau)v_0$ is at least $p_0$.

A tuple with $f(b)\le0$ at even one middle slot loses at least
$B_0$ in scalar order. Derivatives involving only auxiliary
jets cannot restore any of this loss, by
Lemma~\ref{qva:interval-test} and the strict degree inequality
for crossings between groups. By Remark~\ref{qva:jet-rule},
each remaining differentiated factor uses a middle jet of
order $r\ge1$ and raises the pole order by at most $r+j_0$,
where $j_0$ is the largest individual jet order in $F,G$
(zero if there are no jets). Each occurrence can be used
only once. If $j_F$ is the maximum jet weight in $F$,
the total increase is at most $(1+j_0)AJ_0$, where
$J_0=2j_F\sum_n c_n$. We choose $B_0$ larger than this bound.

It follows that $v=[\tau^{-p}]\mathcal R(\tau)v_0$ is nonzero
and has the stated support. Differentiation in the jet variables
can only decrease the sum of the middle jet orders.

It remains to check that $v$ is admissible. We keep the insertion
variables independent.
Reference contractions between fixed slots are units, and all
interactions with the insertions are regular in $\tau$ over
their fraction field. Hence
\[
 [\tau^{-p}]\Ev_\tau(\mathcal R(\tau)v_0)=\Ev_0(v).
\]
The written product on the left has coefficients in $U$ by
Section~\ref{qva:positions}. Its restriction to the chosen line
is permitted since the slopes are distinct. The equality for
every pair of insertion lists proves admissibility.
\end{proof}

The positivity obtained in Lemma~\ref{qva:prepared} holds for
any positive multiplicities $c_n$. We now choose them so that
a loss at the first missing letter outweighs all possible gains
at smaller indices. For this comparison we place the inserted
lists at their prescribed grid translates of a common center
$u\in Q^\Z$. The contribution of a left member
of exponent $a$ against a middle copy at $s_n$ is
$[1/s_n]a^{\vee T}\Db b$. For a right member it is
\[
 [s_n/\delta] b^{\vee T}\Db a=-[\delta/s_n]a^{\vee T}\Db b
                          =[1/s_n](Ja)^{\vee T}\Db b.
\]
For each member of either list we use as reference the entire
normalized product for its highest array, translated as in
Section~\ref{qva:matched-lists}. The choice of these products
for every member will be called the \emph{grid contribution}.
It includes all their lower root terms.

\begin{lemma}[Strict comparison of scalar pole orders]\label{qva:strict}
The positive integers $c_n$ can be chosen independently of $A$
and $B_0$ so that, against the original middle slots of
Lemma~\ref{qva:prepared}, changing any one member from its grid
contribution to another summand of Lemma~\ref{qva:missing}
lowers the total scalar pole order by at least $A$.
\end{lemma}
\begin{proof}
By Lemma~\ref{qva:missing}, a changed member first differs at some
$n\in I_2$. On the corresponding side its orders at higher
indices agree with those of the grid contribution. At $n$ all
unchanged higher letters still cancel in the comparison.
The missing letter decreases the pole order by $f(b)\ge1$
at each copy there. By the strict bound on $d(a^{-1})$
in Lemma~\ref{qva:missing}, a replacement letter at $a$
cannot contribute to this coefficient. More explicitly, a
contribution at $n$ would require a term of $\Db b$ of degree
$D_*+\Delta n-d(a^{-1})>D_*$. The calculation on the right
is identical after applying $J$. At each index $j$ let $\beta_j$
bound the absolute difference per middle copy for either list.
These bounds use only the finite supports and are independent
of all multiplicities.
Starting at the least index, we choose
\[
                 c_n=1+\sum_{j<n}c_j \beta_j .
\]
The loss at $n$ is at least $Ac_n$, while the gain at smaller
indices is at most $A\sum_{j<n}c_j \beta_j$. The difference is at
least $A$, and the comparisons add over changed members.
\end{proof}

Thus we can choose the $c_n$ first, then $A$, then $B_0$ and
finally the representatives of the centers modulo periods. We
next identify the coefficient to be extracted from the two lists.

We write $M_n$ for the multiplicity of index $n$ in the common
array $M$ of Section~\ref{qva:matched-lists}. Thus
\begin{equation}\label{qva:pair-count}
 M=\sum_{n\in I_2} M_n g^{\epsilon n} e_i,\qquad
 k=\sum_n M_n=|I_0||I_1|.
\end{equation}

\begin{lemma}[Cancellation of the two lists]\label{qva:cancel-lists}
At the prescribed sites the members of the two lists have common
center $u$ and logarithmic displacements $x+\lambda_a y$, with
the $\lambda_a$ distinct. With $x$ independent, the internal
product of the grid contributions has a pole of order $k$ in
$y$. Its coefficient of $y^{-k}$ is $c\one$ for some $c\ne0$.
\end{lemma}
\begin{proof}
There are $\sum_n M_n^2$ matching differences across the lists.
Each member contains each of its letters only once. The same-side
zeros therefore number $2\sum_n\binom{M_n}{2}$ in the two lists
together. The difference of these counts is $k$ by
\eqref{qva:pair-count}. Equivalently, the signed sum in
Lemma~\ref{qva:cal8} is zero and $b(v)=-k$. Every difference
between distinct members is a nonzero multiple of $y$,
so \eqref{qva:c9} gives a nonzero multiple of the vacuum.
\end{proof}

\begin{example}[Counting multiplicities in the two lists]\label{qva:count-example}
For $I_0=\{0,2,4\}$ and $I_1=\{0,2\}$ the multiplicities in
$M$ are $1,2,2,1$. There are ten matching differences across
the two lists and four same-side zeros, leaving a pole of
order six, as predicted by Lemma~\ref{qva:cancel-lists}.
\end{example}

\subsection{Iteration and separation}\label{qva:iteration}
Example~\ref{qva:count-example} illustrates how the internal pole
order of the grid contribution is computed. The comparison in
Lemma~\ref{qva:strict} bounds only the scalar factors. A
contraction with a jet in the middle can raise the pole order,
but consumes that jet. We now bound the jet weight left after
extraction. A comparison at two centers will then allow us to
repeat the operation without leaving an additional field at
either center.

\subsubsection{Taking a coefficient before evaluation}\label{qva:extraction}
For $A\ge8$ we reserve $2AJ_0+4$ mutually distant centers
$u\in Q^\Z$ between the left and right groups. For the two
inserted lists we take the union of all sites occurring in
their exponents or their jet polynomials before multiplication
by $u$. We include exponent sites because differentiating a
translated exponential can produce a jet there. Contractions
and Taylor coefficients use only sites in this finite set.
The separations are chosen so that its translates by the
reserved centers and the old fixed supports are pairwise
disjoint, with unit contractions in reference order.

For a given tensor $v$ and an unused center $u$ we now
define $\mathcal I_u(x,y)v$. We keep the factors $u,\delta u$
and the grid translations of the two lists. Their common
logarithmic translation is $x$, and their relative displacements
are $\lambda_a y$. We use the following two operations.
\begin{enumerate}
\item For each fixed middle slot preceding $u$, and for each
spectator, we exchange the left list across that slot by
$R_{\rm left,slot}$. For a fixed middle slot following $u$
we use $R_{\rm slot,right}$ instead. For jets we use
Remark~\ref{qva:jet-rule}. No exterior slot is crossed.
\item We form the internal Wick product of the two lists in
written order with displacements $\lambda_a y$, translate by
$e^{xD}$, and place this single slot at $u$ at the end of $Z$.
\end{enumerate}

\begin{lemma}[Compatibility with further insertions]\label{qva:tensor}

We write $\mathcal E_T$ for evaluation with further lists
$T_L,T_R$ at independent variables $T$ in the two gaps. Then
\begin{equation}\label{qva:l2}
\mathcal E_T^{\,\rm new}(\mathcal I_u(x,y)v)
      =\mathcal E^{\,\rm old}_{\,T_L,\,{\rm left}\mid{\rm right},\,T_R}(v).
\end{equation}
The right side places $T_L$ before the left list and $T_R$
after the right list. Each coefficient on the right, taken
first in $y$ and then in $x$ over $k_{S,T}$, is the evaluation
of a finite tensor over $k_S$ independent of $T$. If $v$ is
admissible, so is each such tensor.
\end{lemma}
\begin{proof}
For each old middle slot $b$ the two new lists initially
surround it. Suppressing arguments, we write $a,a'$ for the
two lists and $K$ for products of pair contractions. There are
two factorizations of the same scalar,
\[
 K_{a,b}K_{b,a'}
   = R_{a,b}K_{b,a}K_{b,a'}
   = R_{b,a'}K_{a,b}K_{a',b}.
\]
The first places $b$ before both lists and the second places it
after both. For a fixed slot we choose according to the reference
order at $u$. For a spectator we use the first, since the new
slot is appended to $Z$. The exterior slots and the further
lists $T_L,T_R$ are already on one side of both lists. This
accounts for every pair in \eqref{qva:l2}. The identities hold
with independent auxiliary displacements, so differentiation
also gives the identities on jets.

After these exchanges the remaining interactions with the
combined slot are regular in $x,y$ over $k_{S,T}$. This uses
the separation of the fixed supports and independence of the
other variables. By Lemma~\ref{qva:block}, evaluation of the new
slot includes the Taylor derivatives of all these interactions.
In particular, the derivatives also act on the scalar factors.

For finiteness we expand in $y$ over $k_S((x))$. The internal
product has finite pole order in $y$ and is independent of $x$
before common translation. The exchange factors are Taylor
series in $y$ over this field. Only finitely many of their
coefficients enter any fixed $y$ coefficient. Each has finite
pole order in $x$, so at the next step only finitely many terms
of $e^{xD}$ occur. The resulting tensor is defined over $k_S$,
independently of $T$. Its evaluation is the indicated coefficient
on the right of \eqref{qva:l2}. Admissibility follows by applying
the quotient test of Section~\ref{qva:positions} with the further
lists still arbitrary.
\end{proof}

\subsubsection{Controlling derivatives at the fixed sites}\label{qva:bounds}
For each tensor monomial we write $j$ for the total jet
weight in the fixed slots of $Z$, including the slots at the
reserved centers.
The number $l$ counts the reserved centers with a nonidentity
factor in this monomial. We measure both the jet weight and the
number of such centers by
\begin{equation}\label{qva:cost}
 E=j+\lfloor A/4\rfloor l,\qquad e(v)=\max_{\text{terms of }v} E .
\end{equation}
We consider nonzero admissible tensors with $e(v)\le AJ_0$
and the following support restrictions.
\begin{enumerate}
\item At each original fixed slot the possible exponents and jet
sites stay in their original finite sets. At each original middle
slot the exponent $b$ satisfies $f(b)>0$.
\item At a reserved center the exponent is zero or a sum of
exponents from the two inserted lists, and jets may occur
anywhere in the translated set of sites specified in
Section~\ref{qva:extraction}. A nonconstant jet monomial
occupies its center even if its exponent is zero. Jet orders
are subject to the bound on $e(v)$. The union of occupied
centers over all terms of $v$ has size at most $2(AJ_0-e(v))$.
\item There may be arbitrarily many independently displaced
spectators, each with finite support. Neither their jets nor
those in $L,R'$ contribute to $j$.
\end{enumerate}
The collection is nonempty by Lemma~\ref{qva:prepared}. We
choose $v$ minimizing $e(v)$ over this whole collection and
call it a \emph{minimal tensor}. The minimum includes every
finite spectator list, every position of the spectators in $Z$
and the corresponding scalar fields $k_S$. This will allow
further insertions without changing the minimum.

The bound in part~(2) leaves at least four unused centers,
and a drop of one in $e(v)$ allows two further centers. Also
$l\le8J_0$ in each monomial since $A\ge8$.

We now compute how the coefficient in Lemma~\ref{qva:cancel-lists}
acts on the middle slots. Here $z$ denotes a tuple of middle
exponents. We first take $[y^{-k}]$ in the grid contribution
and denote the signed pole order of its scalar factor at $x=0$
by $\omega(z)$.
To make the scalar explicit we include the actual
centers and displacements in $Z$. By $R_{M,Z}(v')$ we mean the
product of $R_{M,b}(v's)$ over the middle exponents $b$ at
their displaced centers $s$, with the jet rule when appropriate.
The grid contribution leaves the identity at $u$ and acts by
\begin{equation}\label{qva:l3}
c\,R_{M,Z}((ue^x)^{-1}).
\end{equation}
Indeed all exchange factors involving the grid products depend
only on their classes. Their root derivatives do not enter the ratios.
By Lemma~\ref{qva:cancel-lists} the internal pole has order $k$,
so only the values of the ratios at $y=0$ enter. The two
possible orders against a fixed middle slot give the same factor.
Indeed $M+\delta JM\in C\LL^I$, so its exchange against any
exponent is one. This identity also holds after differentiation
in the middle argument. Spectators have order zero in $x$ over
their field of independent variables. Periodicity now makes
\eqref{qva:l3} independent of $u$, including on the old jets.

For any integer $\omega_*\ge\max_z\omega(z)$ we define
\begin{equation}\label{qva:coeff-op}
       D_{u,r}v=[x^{-\omega_*-r}][y^{-k}]\mathcal I_u(x,y)v,\qquad r\ge0 .
\end{equation}
The next estimate relates the loss in scalar pole order to the
jet weight in \eqref{qva:cost}.

\begin{lemma}[Jet weight after coefficient extraction]\label{qva:jet-bound}
For an input monomial with $l$ occupied reserved centers,
each term of \eqref{qva:coeff-op} in which at least one inserted
member differs from its grid contribution satisfies
\begin{equation}\label{qva:l4}
j_{\rm out}\le j_{\rm in}-A+C'(1+l)-r.
\end{equation}
Here $j_{\rm in}$ and $j_{\rm out}$ count the jet weight in the
fixed middle slots before and after extraction, including the
new slot in the output. The constant $C'$ is independent of
$A,B_0$, the reserved centers, the spectators and $r$.
\end{lemma}
\begin{proof}
Before differentiation, the $x$-pole order of the scalar exchange
at $y=0$ is at most $\omega_*-A+C l$. Indeed, each changed
member loses at least $A$ on its side by Lemma~\ref{qva:strict}.
For each occupied reserved center, $C$ bounds the absolute change
in the whole scalar order there. Periodicity and the finite list
of possible exponents at one center give a uniform bound.
Spectators contribute zero order in $x$.
To obtain a uniform constant we use two bounds. We denote by
$J_{\rm ins}$ an upper bound on the total jet weight in the two
inserted lists and by $p_{\rm int}\ge k$ an upper bound on the
internal $y$-pole orders of their individual terms,
including the terms obtained by partial differentiation of
their jet polynomials. For the latter bound there are only
finitely many derivatives and pairs of sites to consider.
Distinct slopes make every nonconstant pair difference a
nonzero multiple of $y$, and the common center cancels in
each ratio. Neither bound depends on $A,B_0$ or on how many
old slots there are. For the grid contribution we sum first
as in \eqref{qva:l3}. For the present estimate we can work
term by term.

The exchange is regular in $y$ over $k_S((x))$. At most $p_{\rm int}-k$
Taylor orders can be used to obtain $[y^{-k}]$, including the
Taylor orders of the internal normal factors. We write
$J_2=J_{\rm ins}+p_{\rm int}-k$. The inserted jets and the $y$ derivatives
can raise the exchange pole order in $x$ by at most $J_2$.
They also leave at most $J_2$ jet weight in the new slot before
common translation. These are separate upper bounds. An old
fixed jet of order $r'$ used in a mixed derivative adds at most
$r'$ more. A derivative of any order against a spectator costs
nothing in $x$, since its displacement is independent.

If the consumed old fixed jets have total weight $b$, and the
common translation contributes $x^a$, the requested $x$ power
therefore requires
\[
 \omega_*+r+a\le \omega_*-A+C l+b+J_2,\qquad
 j_{\rm out}\le j_{\rm in}-b+J_2+a .
\]
Eliminating $a,b$ proves \eqref{qva:l4} with $C'=C+2J_2$.
\end{proof}

Once the $c_n$ are fixed, so is $J_0=2j_F\sum_n c_n$.
Choose $A\ge8$ with $C'(1+8J_0)<A/2$, then
$B_0>(1+j_0)AJ_0$ as in Lemma~\ref{qva:prepared}, and finally
the separated centers. All minimal tensors below refer to these
choices.
Since $l\le8J_0$, Lemma~\ref{qva:jet-bound} gives a loss of
more than $A/2$ in jet weight for every contribution other than
the grid contribution. Occupying one new center adds only
$\lfloor A/4\rfloor$ to \eqref{qva:cost}, so $E$ decreases strictly.
For the grid contribution, \eqref{qva:l3} leaves the identity
at the new center. When $r>0$, at least $r$ orders of old fixed
jets must be consumed to reach the requested pole order.
For $r=0$, $E$ cannot increase.

\subsubsection{Comparison at two centers and iteration}\label{qva:comparison}
\begin{lemma}[Removing the additional slot]\label{qva:two}
For a minimal tensor $v$, an upper bound $\omega_*$ as in
\eqref{qva:coeff-op} and any unused center $u$,
\[
 D_{u,r}v=0\quad(r>0),\qquad
 D_{u,0}v=\one_u\otimes \mathsf{T}v,
\]
where $\mathsf{T}v$ is independent of $u$ and is either zero or minimal.
\end{lemma}
\begin{proof}
Each coefficient is admissible by Lemma~\ref{qva:tensor}.
For $r>0$ a nonzero output would have smaller $e$ and use at
most one additional center, contradicting minimality.

For $r=0$ we compare two unused centers $u,u'$. We put both
outputs in the same space by appending the two slots in the
order $u,u'$ at the end of $Z$, filling the unused slot with
the identity. This insertion changes no contraction or order
relative to any spectator. Both outputs are admissible over
the same $k_S$, hence so is their difference. The grid terms cancel by
\eqref{qva:l3}. All remaining terms strictly decrease the
maximum and use at most two new centers. The bound on the
union of occupied centers therefore still holds for the
difference. This is the point of allowing two centers for a
unit decrease. We need no such bound for the two outputs
separately before subtracting. Minimality forces equality.

The common tensor has the identity in both new slots. Indeed,
extending the identity to a basis in each slot shows that the
intersection of the two subspaces is
$\K\one_u\otimes\K\one_{u'}$ in those slots, after scalar
extension to $k_S$. Deleting both identities preserves every
evaluation. The resulting tensor $\mathsf{T}v$ uses only old
centers and has $e(\mathsf{T}v)\le e(v)$ if nonzero. It therefore
satisfies the support restrictions and is minimal.
\end{proof}

To iterate this construction we keep
$\omega_*=\max_z\omega(z)$ for one minimal tensor $v$.
We denote by $v_X$ the tensor obtained by inserting finite ordered
lists $X$ of shifted seed representatives at either or both bars
as spectators, with independent displacements $s$.

We extend $\mathsf{T}$ to a linear operator on the ambient tensor space
with these slots. For one unused center $u$, $\mathsf{T}$ takes the
coordinate of $D_{u,0}$ at the identity of the new slot in the
normal monomial basis. By Lemma~\ref{qva:two}, this agrees on
minimal tensors with deletion of the entire new identity slot.

\begin{corollary}[Iteration with independent insertions]\label{qva:iterate}
For every $a\ge0$, $\mathsf{T}^a v_X$ is admissible and is either zero
or minimal. With the same $u$ and $\omega_*$ at every step,
\[
 D_{u,r}\mathsf{T}^a v_X=0\ (r>0),\qquad D_{u,0}\mathsf{T}^a v_X=\one_u\otimes \mathsf{T}^{a+1}v_X .
\]
\end{corollary}
\begin{proof}
Concatenation gives admissibility over $k_{S,s}$. Tensoring with
the nonzero inputs does not change $e$ or the occupied centers.
Indeed $k_S$ embeds in $k_{S,s}$, and a nonzero component
of maximal $E$ stays nonzero after tensoring. The independent
variables of the new slots contribute zero $x$-order.
Thus $v_X$ is still minimal and has the same $\omega_*$.
Here we use minimization over all finite spectator lists.

The operator $\mathsf{T}$ preserves each old exponent and acts
on the old jet polynomials by constant-coefficient partial
derivatives, including the identity. Indeed, all translations
act on the new slot, and the old slots enter only through the
exchange factors. The old supports can only shrink,
and $\omega_*$ remains an upper bound. Lemma~\ref{qva:two}
applies inductively. Each step leaves the new slot equal to
the identity, freeing the center for the next step.
\end{proof}

\subsubsection{Polynomial interpolation for the coefficient operator}\label{qva:interpolation}
Corollary~\ref{qva:iterate} allows us to apply a polynomial in
$\mathsf{T}$ while retaining admissibility. To choose the polynomial we
compute the diagonal entries on a finite-dimensional invariant space.

\begin{proposition}[Diagonal entries of the coefficient operator]\label{qva:diagonal}
For each exponent tuple of $v_X$ we take the span of the partial
derivatives of its jet polynomial, including the polynomial itself.
The sum of these spaces is finite dimensional over $k_{S,s}$ and
stable under $\mathsf{T}$. On each tuple $\mathsf{T}$ is triangular in polynomial
degree in the jets, with diagonal value
\begin{equation}\label{qva:l5}
\lambda_z\prod_j R_{M,a_j}(\gamma_j e^{s_j}),
\end{equation}
where $a_j$ are the exponents in the inserted $X_j$ and
$\gamma_j$ are their prescribed shifts. For the old tuple $z$,
$\lambda_z\in k_S$ is the leading scalar of \eqref{qva:l3}
if $\omega(z)=\omega_*$ and zero otherwise.
\end{proposition}
\begin{proof}
The derivative spans are finite dimensional and stable because
$\mathsf{T}$ acts by constant-coefficient partial derivatives on each
tuple. By Lemma~\ref{qva:jet-bound} and the choice of $A$, every
contribution other than the grid contribution to the identity
coordinate consumes an old fixed jet and introduces none.
For the grid contribution any derivative acting on an old jet
polynomial likewise lowers its degree. Only the undifferentiated
scalar remains on the diagonal. By \eqref{qva:l3} and the
$Q$-periodicity of the exchange factors, its coefficient at
$x^{-\omega_*}$ is exactly \eqref{qva:l5}.
\end{proof}

The diagonal entries distinguish exchange factors up to
proportionality. The following lemma identifies the sum of the
terms that this test leaves together.

\begin{lemma}[Terms with the exchange factor of the highest monomial]\label{qva:highest-factor}
Suppose $X$ is a seed representative with highest term
$c_XY^{m_X}$ and $M$ is any nonzero nonnegative grid array.
We sum the terms of $X$ with exponential $Y^a$ for which
$R_{M,a}$ is proportional to $R_{M,m_X}$ as a function of
its argument. This sum is exactly $c_XV_{m_X}$. A common
shift of the sites is absorbed in the argument.
\end{lemma}
\begin{proof}
By Lemma~\ref{qva:classes} each exact class component of $X$
is screened. The exchange factor is constant on that class,
so the selected sum is screened. We subtract $c_XV_{m_X}$,
which has the same greatest-height term and the required
exchange factor throughout. If the remainder were nonzero,
Lemma~\ref{mq:finite-height} would give a nonnegative exact
exponent $a$ in its greatest height. Every term below the top
in either $X$ or $V_{m_X}$ comes from a nonempty lowering in
the projected root order. Summing over sites gives
$|m_X|_I-|a|_I=C_{\rm fin}r$ with $r\ge0$ and $r\ne0$.
Here $|a|_I$ denotes the vector of sums over sites for each
color. Since $w C_{\rm fin}>0$ by Lemma~\ref{qva:positive},
we obtain
\[
    |w a(\zeta)|\le w|a|_I < w|m_X|_I = w m_X(\zeta).
\]
This contradicts $w(a-m_X)(\zeta)=0$ in
Lemma~\ref{qva:positive}. The remainder must therefore vanish.
\end{proof}

\subsubsection{Arbitrary insertions between the fixed lists}\label{qva:inside}
For the minimal tensor $v$ used in Corollary~\ref{qva:iterate}
we denote by $v_*$ the sum of its terms with $\omega(z)=\omega_*$.
This tensor is nonzero, since the maximum is attained and we
have collected terms with equal exponents. It is chosen before
any insertion list $X$.

\begin{proposition}[Insertion of arbitrary screened fields]\label{qva:insert}
For the same $v_*$, any two finite ordered lists of fields in
$\W$ may be inserted at the two bars of $L\mid Z\mid R'$.
With independent displacements $T$ for the inserted fields,
the evaluation belongs to $U\{S,T\}$. Either list may be empty.
\end{proposition}
\begin{proof}
We first use the lists $X$ of shifted seed representatives.
By Proposition~\ref{qva:diagonal}, the relevant diagonal values
are given by \eqref{qva:l5}. Two nonzero values can agree only if the
corresponding ratios in each $s_j$ are constant. Indeed a
logarithmic derivative in $s_j$ kills the old coefficients and
every other factor, leaving the logarithmic derivative of this
one ratio. Constancy of the Laurent germ implies constancy of
the meromorphic function on the connected argument domain.
We retain the nonzero values for which each inserted exponent
has exchange factor proportional to that of its highest monomial.
By the independence of the displacements, no retained value
can equal a discarded one.

Suppose the space spanned by the jet polynomials and their
partial derivatives has dimension $d_0$. The Chinese remainder
theorem gives a polynomial over $k_{S,s}$ in a variable $Z'$
congruent to one modulo $(Z'-\lambda)^{d_0}$ at each retained
value and to zero modulo the same power at every other value,
including zero. On the subspace with a fixed tuple of exponents
and diagonal value $\lambda$, the operator $\mathsf{T}-\lambda$
is nilpotent of index at most $d_0$. The polynomial in
$\mathsf{T}$ therefore acts as the identity or zero on this
whole subspace, including the derivatives. By
Lemma~\ref{qva:highest-factor},
applying the polynomial to $v_X$ gives exactly
\[
                  v_* \quad\text{with the list}\quad
                     (c_{X_j}V_{m_{X_j}})_j
\]
at the two bars, with the prescribed shifts. Indeed, on the
retained tuples the old diagonal entry is nonzero exactly
when $\omega(z)=\omega_*$. Thus the polynomial can depend on
$X$ but the old tensor $v_*$ is the same for every $X$,
including the empty list. Every power in the polynomial acts
on the entire tensor by Corollary~\ref{qva:iterate}. Linearity
over $k_{S,s}$ gives admissibility, even with further independent
insertions in both positions.

\smallskip
\noindent\textit{Recovering the individual colors.}
By Lemma~\ref{qva:cal1} and translation, every grid coordinate
$e_i$ at index zero is a difference $A_+-A_-$ of two elements
of the monoid $\mathcal M$ generated by the grid translates of
the highest seed arrays. The second list in Lemma~\ref{qva:cal8}
requires opposite colors. To obtain it from the same monoid, for
each $j$ we use an interval of color $j$ shifted to contain the
origin. Its array is $f_j e_j$, where $f_j$ is a sum of grid
translations including the identity. With $f=\prod_j f_j$, we
have $f e_j\in\mathcal M$ for all $j$. Hence $fJA_-\in\mathcal M$
even if $JA_-$ itself does not belong to the monoid. Since $J$
commutes with grid translations, the identity
\begin{equation}\label{qva:signed-lists}
 e_i=\big(A_++(f-1)A_-\big)-J(fJA_-)
\end{equation}
supplies two nonnegative lists from the same seed.
Shifting the second list by $\delta$ gives net signed array
$e_i$. With both lists consecutive at the desired bar,
Lemma~\ref{qva:cal8} gives a nonzero scalar times $T_i$.
All the terms in its leading homogeneous part are scalar
multiples of this same field, so a single nonzero Laurent
coefficient in that degree suffices.

For each desired insertion we give its members a common
displacement and independent relative displacements. Extracting
first in the latter variables, while all other inputs remain
independent, gives precisely the interactions of the resulting
field by Lemma~\ref{qva:block}. Repeating this procedure with
distinct variables for different insertions gives lists of shifted
fundamental currents. By Proposition~\ref{qva:basis-prop}, the
same coefficient extraction and scalar division within each
block give arbitrary $\W$ lists at both bars of the same $v_*$.
\end{proof}

\subsection{Exterior insertions and descent}\label{qva:outside}
Proposition~\ref{qva:insert} gives the desired fields inside a
product with $v_*$. To remove this tensor, we first obtain the
same insertion property on the far left for $\nu=1$ and on the
far right for $\nu=-1$. This choice ensures that the highest
contractions used below are units.

\subsubsection{A test at the outermost index}\label{qva:probe}
We place a copy of $F$ on the chosen exterior side with
an independent logarithmic displacement $\xi$. For each letter
of $m$ at $a=g^{\epsilon n}$ we insert a fundamental current
of color $i^*$ with argument $Pae^{\xi+y_n}z$ in the nearer
gap. We call these currents probes. Starting at the end of the
gap nearest $F$, we arrange them in decreasing order of $n$.
Thus the probe for the largest index is on the left of the
other probes for $\nu=1$ and on their right for $\nu=-1$.
In this same decreasing order we take $[y_n^{-1}]$, keeping
the displacements of all later probes independent.

\begin{lemma}[Exchange across the intervening factors]\label{qva:outer-test}
The successive coefficients give a nonzero scalar times the
exchange of $V_m$ across all factors between $F$ and the
probes, with the reciprocal exchange for the opposite order.
This remains true with derivatives in the interval representative.
\end{lemma}
\begin{proof}
Proposition~\ref{qva:basis-prop} allows any fixed order for each
ordinary monomial. We expand $F$ anew, taking the coefficients
at larger projected indices first. Thus the variables at those
indices are innermost in the iterated Laurent expansion.
We take all the internal coefficients defining $F$ before any
probe residue. With the displacements still independent,
we move the list across the intervening factors in the Wick
formula. This introduces the exchange multiplier, or its
reciprocal for the reverse order, before any coefficient is taken.
It is regular in the internal displacements over the field
containing the independent $\xi$ and the other outside variables.
The coefficients thus differentiate this multiplier too. Symmetry
of the normalized list allows us to orient its pair factors
without changing the chosen Laurent expansion.

Each substitution in Lemma~\ref{qva:missing} changes only the
remaining scale. It preserves the discrete index of every
weight and every factor of a root monomial. Taylor expansion
at the new sites also preserves the projected exponent.
By Proposition~\ref{qsc:primitives}, all projected exponents
are therefore $\preceq m$, and the same holds for the basis
lists by Lemma~\ref{qva:classes}.
Only the top list has projection $m$, because equality would
give the same finite height and the only ordinary monomial
there is $Y^m$. Its basis field is $V_m$.
For every lower list the endpoint argument of
Lemma~\ref{qva:missing} gives a first missing index when read
from the largest index downwards. Each preceding index occurs
once. The exact site and jet order at such an index can vary.

\smallskip
\noindent\textit{Removing a matched letter.}
At the test for $n$ we denote the probe displacement by $y$.
Its index is $n+H$ on the $t=1$ branch and $n+h$ on the
$q=1$ branch. A remaining letter of index less than $n$ is
therefore beyond the corresponding pole bound. At index $n$
only the exact matching letter can have a normalized
pole by Lemma~\ref{qva:cal4}. There is at most one such letter.
The highest contractions with this probe are units, as are the
internal highest contractions of a matched letter with the
remaining letters. Indeed for $\nu=1$ we place that letter
after the remaining letters and before its probe, and for
$\nu=-1$ we use the opposite order. In the first case the ratio
of second to first argument has strictly positive projected
index, and in the second case strictly negative projected index.
For $\nu=1$ the expansion of $\Phi$ uses
only nonnegative powers of both $q$ and $t^{-1}$.
To see this, $C\operatorname{diag}(p_i)$ has constant term $I$
and every other entry of its difference from $I$ has positive
degree in both projections. Also
$(t-t^{-1})(q^{d_i}-q^{-d_i})p_i$ has nonnegative degrees.
Inversion of the parameters gives the corresponding assertion
for $\nu=-1$. Equation~\eqref{qva:product} now gives the units.

We now justify removing the letter even in the presence of
internal poles. Let $x$ be its internal displacement and
$\mathbf z$ the other remaining internal displacements. Since
larger indices have already been removed, $x$ is innermost.
All later probes remain independent. A divisor $x-z_j$ may
be expanded in nonnegative powers of $x$ over the iterated
Laurent field of $\mathbf z$. More importantly, after clearing
the pair divisors of the normalized product as in
Lemma~\ref{qva:cal5}, no divisor of the form $y-z_j$ remains.
Such a divisor would require another possible match. The only
possible probe denominator at this step is the simple factor
$y-x$. Thus after multiplication by $y-x$ the numerator $A$ is a
power series in $x,y$ with coefficients in the corresponding
space of iterated Laurent series. For $j\ge0$ we have
\[
 [y^{-1}][x^j]\frac{A(x,y,\mathbf z)}{y-x}
       =[x^j]A(x,x,\mathbf z).
\]
Indeed $1/(y-x)=\sum_{r\ge0}x^r y^{-r-1}$ in this order, and
only numerator terms $x^a y^b$ with $a+b=j$ contribute.
For fixed $j$ the negative powers of $y$ start no lower than
$-j-1$, independently of the powers of $\mathbf z$. The
displayed finite sum thus holds with any prescribed coefficients
in $\mathbf z$ taken before the probe residue, as required by
the definition of $F$. Reversing the order in $x,y$ would give
zero residue for $1/(y-x)$. If there is no match, the product
is regular in $y$ in the required order, and the residue vanishes.

On the diagonal the full dual pair gives a nonzero scalar.
After the exchange, the deleted letter and its probe can be
placed next to one another. Every later probe then lies on
the same side of both, so its two full interactions cancel.
The internal normalization leaves the inverse highest
contractions of the deleted letter with the shorter list,
which are units by the preceding calculation. The exchange
multiplier across the intervening factors remains. Taking
$[x^j]$ can differentiate these regular factors, but the
shorter normalized list is independent of $x$. The same
calculation therefore applies at the next index, with no new
probe denominator. It kills every lower list at or before
its first missing index. In $V_m$ each required letter occurs
once without differentiation. All the scalar values are nonzero,
and the exchange factor that remains is the one for $m$,
since the root factors have trivial exchange by
\eqref{qva:period-relations}.
\end{proof}

\Needspace{7\baselineskip}
\subsubsection{Iterating the exterior test}\label{qva:outside-powers}
\begin{proposition}[Insertion on the exterior side]\label{qva:exterior}
For the tensor $v_*$ of Proposition~\ref{qva:insert}, the
evaluation with any finite ordered list of fields of $\W$ on
the far left if $\nu=1$, or on the far right if $\nu=-1$,
belongs to $U\{S,T\}$. Here $T$ denotes the independent
displacements of that list.
\end{proposition}
\begin{proof}
An arbitrary list $X$ of shifted seed representatives with independent
variables can be placed between the exterior interval and $L$
or $R'$. Writing $\mathcal P_a$ for the probes of test $a$, the orders
on the two sides are respectively
\[
\begin{aligned}
  &F_p\cdots F_1\,X\,L\,\mathcal P_1\cdots\mathcal P_p\,Z\,R',\\
  &L\,Z\,\mathcal P_p\cdots\mathcal P_1\,R'\,X\,F_1\cdots F_p .
\end{aligned}
\]
In both lines the order of the old slots is unchanged. These
products are available by Proposition~\ref{qva:insert} and the
exterior operations following Lemma~\ref{qva:block}. We process
test $1$ first. Each remaining interval lies outside this test,
and its probes lie beyond the probes of test $1$ on the other
side. Each such factor thus has the same order against both
members of every pair deleted in test $1$. Their displacements
remain independent. By Lemma~\ref{qva:outer-test} the
deletion acts only on $X$ and the intervening fixed group.

Repeating the calculation gives the product of $p$ triangular
exchange operators in independent variables $\xi_1,\ldots,\xi_p$.
Their scalar normalizations are nonzero and may be divided out.
No divisor involving $\xi_a-\xi_b$ remains, since the interactions
with later tests have canceled. Each remaining denominator
involving a test variable depends only on that variable and
the intervening slots, and so remains nonzero on
$\xi_1=\cdots=\xi_p=\xi$. Section~\ref{qva:positions} permits
this restriction. For each $p$ it gives the evaluation of the
$p$th power acting on the original tensor. The case $p=0$
is just the exterior insertion of $X$. We have obtained the
evaluations of all powers by nested products, without assuming
that $U$ is stable under the exchange operator.

Each diagonal value is a nonzero old factor times the product
of the exchange functions on $X$, or of their reciprocals.
The old factor is independent of the variables of $X$. As in
Proposition~\ref{qva:insert}, these variables separate the
proportionality classes, and Lemma~\ref{qva:highest-factor}
with $M=m$ identifies the required class for each input.
On the finite span of jet derivatives the difference from the
diagonal scalar lowers polynomial degree on each exponent tuple.
The same polynomial interpolation, now over the field including
$\xi$, therefore retains every original exponent tuple for the
desired choices of $X$. Linearity of evaluation lets us take
this combination of powers after evaluation. The result is
independent of $\xi$, so its membership in $U$ with the other
variables still free follows by the quotient test of
Section~\ref{qva:positions}.
The signed decomposition \eqref{qva:signed-lists}, followed by
Lemma~\ref{qva:cal8} and the block extraction in the proof of
Proposition~\ref{qva:insert}, gives arbitrary exterior $\W$ lists
on the chosen side of $v_*$.
\end{proof}

\subsubsection{Removing a nonzero field}\label{qva:removal}
By Lemma~\ref{qva:faithful} the evaluation of $v_*$ is nonzero.
We choose a nonzero coefficient in its spectator variables and
denote it by $A\in U$. In Proposition~\ref{qva:exterior} we
expand the spectator variables first over the independent exterior
variables. Every exterior field is on the same side of every
factor of $v_*$. Lemma~\ref{qva:block} therefore gives the
exterior product with the very same coefficient $A$. This is
the hypothesis needed for the final descent.

\begin{lemma}[Descent on height]\label{qva:remove}
Suppose that $0\ne A\in U$ and all coefficients of products
with arbitrary lists of shifted fundamental currents on the
chosen side of $A$ lie in $U$. Then the same assertion holds
with $A$ replaced by the vacuum.
\end{lemma}
\begin{proof}
At greatest height zero the assertion follows since the only
basis field of that height is the vacuum. At positive greatest
height we choose a new basis as in Lemma~\ref{qva:outer-test},
this time ordering the sites $q^at^{-b}$ by increasing
$\ell=a+b$, with ties broken first by exact site and color
and then by derivative order. We call a site together with
its color a label, irrespective of derivative order. Here the
probes approach from below, so we take the coefficients at the
\emph{least} labels first. We expand $A$ in this basis and
collect equal ordinary monomials.

We choose the least label $(i,\alpha)$ among the nonempty
lists with nonzero coefficient. For each list in the expansion
let $k'$ count the copies of this label and let $s'$ be the
sum of their ordinary derivative orders. Both numbers are zero
if the label is absent. Among the pairs $(k',s')$ that occur
we choose $(k,s)$ maximizing $s+k^2/2$. Since some list contains
the chosen label, $k>0$.
On the permitted side we place $k$ probes of color $i^*$ at
$\delta\alpha$ with independent displacements $y_j$ and divide
by the mutual highest contractions of the probes. This is a
scalar Laurent operation as in \eqref{qva:basis}.

\smallskip
\noindent\textit{The most singular degree.}
Only the selected label can have a normalized pole with a probe.
Indeed the gap in $\ell$ is at least $H+h$ and equality at a
pole requires both maximal gaps and the dual color, by
Lemma~\ref{qva:cal4}. In the chosen order the highest contractions
against the probes are units. In fact for $\nu=1$ every
probe-to-original pair in written order has strictly positive
$\ell$-gap and for $\nu=-1$ the reversed pair has strictly
negative gap. The expansion in Lemma~\ref{qva:cal3} gives
the assertion. We may orient the normalized list with the
selected copies nearest the probes.

We keep the probe variables outside all original variables
so that taking the original coefficients gives exactly the
product with $A$. The selected variables $x_a$ are innermost.
Over the iterated Laurent field of the other original variables
the product becomes a power series in the $x_a,y_b$ after
multiplication by
\[
                    \prod_{a=1}^{k'}\prod_{b=1}^{k}(x_a-y_b).
\]
Indeed these are all possible probe poles, each simple along its
divisor. The mutual highest contractions of the probes have
been divided out, and there are no normalized poles among
equal copies. Any other internal divisor involving $x_a$ has
invertible constant term in that field. This proves regularity
in the indicated variables without requiring joint regularity
in all the original variables.

In this order the product of inverse differences expands as
\[
 (-1)^{kk'}\prod_{b=1}^k y_b^{-k'}
     \prod_{a=1}^{k'}\prod_{b=1}^k
           \sum_{r\ge0}(x_a/y_b)^r .
\]
Each power of an $x_a$ costs one additional negative power of
a probe variable. At most $s'$ such powers can be used. The
numerator has nonnegative probe degree and no remaining
denominator couples a probe to another original variable.
Taking those other coefficients therefore preserves the total
probe pole order bound
\[
              kk'+s'\le k^2+s-\tfrac12(k-k')^2 .
\]
The inequality is exactly the choice of $(k,s)$. For $k=k'$
and $s'<s$ the first bound is already strict relative to
$k^2+s$. Thus degree $-k^2-s$ requires $k'=k$, $s'=s$,
and the constant term of the cleared numerator in all $x_a,y_b$.

\smallskip
\noindent\textit{Nonvanishing at that degree.}
We compute this constant term by restricting one matched
pair at a time, keeping the remaining variables independent.
For each remaining selected copy or probe, the unused difference
with the opposite member of the deleted pair cancels a simple
pole, exactly as in Lemma~\ref{qva:cal5}. The cross highest
contractions of probes with selected letters are units.
Thus no same-side differences need to be inserted.

For a remaining original letter of color $j$ at site $\gamma$
we write $r=\gamma/\alpha$, including its displacement. For probes on the left the contribution from the
two deleted letters to the normalized list is the reciprocal
of $G_{ij}(r)G_{i^*j}(Pr)$. Restoring the cross contraction
$G_{i^*j}(Pr)$ leaves $G_{ij}(r)^{-1}$. For probes on the
right, putting the pair last leaves $G_{ji}(r^{-1})^{-1}$
by the same cancellation. These identities hold at independent
arguments. Both residual factors are units in their respective
domains for a remaining letter of larger $\ell$. At equal
$\ell$ the undisplaced ratio is a grid power, and
Lemma~\ref{qva:cal3} excludes a nonunit since all copies of
the selected label have been removed. The result is therefore
a nonzero scalar times the shorter normalized list times a
power series unit in its remaining displacements.

For selected orders $a_1,\ldots,a_k$ the coefficient in the Cauchy product
is, up to a common signed monomial and nonzero factorials,
\[
                   \prod_{i=1}^k h_{a_i}(y_1^{-1},\ldots,y_k^{-1}),
\]
where $h_a$ is the complete symmetric polynomial and $h_0=1$.
These products are linearly independent as the multiset of the
$a_i$ varies with sum $s$. Indeed, with
$y^{-1}=(y_1^{-1},\ldots,y_k^{-1})$, the Cauchy identity gives
\[
 \prod_{i,j=1}^k(1-x_i/y_j)^{-1}
   =\sum_{\ell(\lambda)\le k} m_\lambda(x)h_\lambda(y^{-1})
   =\sum_{\ell(\lambda)\le k} s_\lambda(x)s_\lambda(y^{-1}).
\]
Here $m_\lambda$ and $s_\lambda$ are monomial and Schur
polynomials, $h_\lambda=\prod_i h_{\lambda_i}$ and
$\ell(\lambda)$ denotes length. At degree $s$ the change from
Schur to monomial polynomials in $x$ is unitriangular in
dominance order, proving the claim even for repeated orders.

For a fixed multiset of selected orders occurring in the sum,
we consider the remaining lists of greatest height, and among
those the greatest sum of remaining derivative orders. At this
height only their highest ordinary products contribute. These
are Taylor series with no internal poles, so a positive order
taken from an analytic unit would lower the sum of the
derivative orders on the remaining letters. At the chosen
sum only the nonzero constant terms of the units contribute.
Two equal remaining monomials with the same deleted multiset
would have come from the same original monomial, already
collected in $A$. The coefficient of this multiset is therefore
nonzero. Independence of the symmetric polynomials gives a
nonzero probe coefficient of degree $-k^2-s$.

\smallskip
\noindent\textit{The induction.}
For every contributing list the greatest possible height has
decreased by $k\ha(\omega_i)>0$. Scalar factors do not change
this bound. The nonzero coefficient just obtained therefore
belongs to $U$ and has strictly smaller greatest height than $A$.
We keep any further exterior inputs beyond the probes, with
independent arguments. Every such input is on one side of
the entire block. By Lemma~\ref{qva:block}, taking the block
coefficient, including the scalar division by the mutual highest
contractions, gives its product with exactly the smaller field
just selected. All these coefficients belong
to $U$ by the original insertion hypothesis. The smaller field
therefore has the same property, completing the induction.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{qva:one}]
By Proposition~\ref{qva:exterior}, the nonzero coefficient $A$
of the evaluation of $v_*$ satisfies the hypothesis of
Lemma~\ref{qva:remove}. Hence the coefficients of arbitrary lists
of shifted fundamental currents on the vacuum belong to $U$.
By Proposition~\ref{qva:basis-prop} they span $\W$. Conversely,
the ordered representatives are screened, and $\W$ is closed
under the shifts and vertex coefficients by Theorem~\ref{qva:thm}.
Thus $U=\W$ for every seed in the statement.
\end{proof}
\endgroup
\Needspace{18\baselineskip}
\section*{Index of notation}\label{index:notation}

The table lists symbols used in several constructions and points
to their definitions. Symbols introduced for a single calculation
are defined where that calculation begins.

\begingroup\small
\setlength{\tabcolsep}{3.5pt}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.20\textwidth}
 >{\raggedright\arraybackslash}p{0.575\textwidth}
 >{\raggedright\arraybackslash}p{0.18\textwidth}@{}}
\toprule
Notation&Meaning&Definition\\
\midrule
\endfirsthead
\toprule
Notation&Meaning&Definition\\
\midrule
\endhead
\bottomrule
\endfoot
$W_j$, $\vartheta_{i,j}$&Group elements of the universal
$q$-Wronskian and the independent coefficients of its normalized
connection.&Section~\ref{sec:torus}\\[5pt]
$\mathcal Z_j$, $\Xi_j$, $g_m$&Accumulated twist
$\mathcal Z_{j+1}=Z\varsigma(\mathcal Z_j)$ with $\mathcal Z_0=1$,
solution $\Xi_j=W_j^{-1}\mathcal Z_j$ and reversed indexing $g_m=\Xi_{-m}$.&
Section~\ref{sec:torus}\\[5pt]
$Q_{i,m}$, $\widehat Q_{i,s}$&Principal minor of $g_m^{-1}$ at
site $m$ and the same minor at spectral label $s=-2m+o_i+\ell_i$.
The ratio $Y_{i,r}=Q_{i,m+\ell_i}/Q_{i,m}$ has label $r=-2m+o_i$.&
Section~\ref{sec:minor-kernels}\\[5pt]
$o_i$, $\xi_j$, $\xi_i^{(s)}$&Origin of the spectral labels
of color $i$, height at vertex $j$ of $\Delta$, and largest
allowed label of color $i$ at most $s$ on the $q=1$ branch,
respectively.&Section~\ref{sec:minor-kernels},
Definition~\ref{loc:height-datum}, \eqref{atlas:eq:ordinary-interval}\\[5pt]
$\mathfrak{q}$&Multiplicative shift $z\mapsto\mathfrak{q}z$
in the difference equation $s(\mathfrak{q}z)=A(z)s(z)$.&Section~\ref{sec:torus}\\[5pt]
$\eta$ ($t=1$ completion)&Logarithmic deformation parameter
$\eta=2\log t$, so $t=e^{\eta/2}$.&Section~\ref{sec:exchange}\\[5pt]
$\varsigma$&Automorphism denoted by $\sigma$ in Paper~I. It acts
on $W_j$ in $W_{j+1}^{-1}Z\varsigma(W_j)$.
On the $t=1$ branch it is the prescribed
pinning-preserving automorphism of $\widetilde G$. On the
$q=1$ branch $\varsigma=\id_G$ even when $G$ is realized as a
connected fixed-point subgroup. The Cartan twist $Z$ is retained.&Sections~\ref{sec:torus}, \ref{atlas:sec:source-charts}\\[5pt]
$\nu$, $\tau$&The principal-minor torus of Section~\ref{sec:invariants}
uses $\nu$. The weight-torus parameter is $v=\tau=\nu^{-2}=t^{-1}$
on the $t=1$ branch and $v=q$ on the $q=1$ branch. In fusion on the $q=1$ branch, $\tau=t^{-2}$ is the
argument ratio. In the quantum dilogarithm $\tau=\hbar d_k$.&
Sections~\ref{sec:invariants}, \ref{ex:sec:folded-fusion}, \ref{sec:lim-dual}\\[5pt]
$h$&In the introduction and the mode calculation, $2\log t$
on the $t=1$ branch and $2\log q$ on the $q=1$ branch.
The parameters $t-1$ and $q-1$ used for integral representatives
give the same respective filtrations.&
\eqref{intro:rank-one-poisson}, Sections~\ref{atlas:sec:depth}, \ref{sec:reconstruction}\\[5pt]
$R_+$, $R_-$, $F$&The completed coefficient rings on the
$t=1$ and $q=1$ branches and the fraction field of the chosen
ring $R$.&Sections~\ref{atlas:sec:depth}, \ref{sec:screened-section}\\[5pt]
$\hbar$&In formal expansions near $q=1$, \(q=e^{\hbar/2}\), so
\(\hbar=2\log q\). The ratio \(s=q/t\) is held fixed where
specified. In the paired quantum-dilogarithm formulas, \(\hbar\)
is a numerical coupling.&Section~\ref{ex:higher-ordinary},
Appendix~\ref{e8:sec:triangular}; Theorem~\ref{ope-thm:modular}\\[5pt]
$h$, $h^\vee$ (root system)&Coxeter and dual Coxeter numbers of the
finite root system, respectively.&Section~\ref{qsc:fusions}\\[5pt]
$W_n$, $R_n$, $Q_n$, $T_n$&In rank one we remove the powers
of $Z$ from the first column of $W_n$ to get $(Q_n,-R_n)^T$.
The coefficient is $T_n=\vartheta_{1,n-1}$. At site $m=-n$,
Paper~I writes $(P_m,Q_m)$ for $(R_n,Q_n)$ and $\theta_m$ for $T_n$.&
\eqref{intro:rank-one-geometric}--\eqref{intro:rank-one-classical}\\[5pt]
$Q_n$, $Y_{2n+1}$&For $o_1=-1$, $Q_n=\widehat Q_{1,2n}=Q_{1,-n}$.
The ratio $Y_{2n+1}=Q_n/Q_{n+1}$ has the smaller label in
the numerator. Its quantum version is $X(e_n-e_{n+1})$.&
\eqref{intro:rank-one-miura},
Section~\ref{sec:minor-kernels}\\[5pt]
$i\in I$ (\emph{color})&Simple-root index of a vertex $(i,r)$,
a weight variable $Y_{i,s}$, a weight field $Y_i(z)$ or a
fundamental current $T_i(z)$. In the folded diagram the colors
correspond to $\varsigma$-orbits of vertices of $\Delta$.&
Section~\ref{atlas:sec:depth}, Definition~\ref{loc:height-datum}\\[5pt]
$C=(c_{ij})$, $d_i$&Cartan matrix and relatively prime positive
symmetrizers, with $d_ic_{ij}=d_jc_{ji}$.&Section~\ref{sec:torus}\\[5pt]
$q,t$, $q_i$, $p_i$&Independent deformation parameters;
$q_i=q^{d_i}$ and $p_i=q_i/t$. In rank one, $p=q/t$ and $P=p^2$.&
Sections~\ref{sec:currents}, \ref{frm:sec:rank-one-contact}\\[5pt]
$v$, $\ell_i$, $\nu_i$&The torus parameter is $v=t^{-1}$ on the $t=1$ branch
and $v=q$ on the $q=1$ branch.
The pair $(\ell_i,\nu_i)$ is $(d_i,1)$ or $(1,d_i)$, respectively.
Locally in the pole calculation $v=w/z$ is the ratio of arguments.&
Sections~\ref{atlas:sec:depth}, \ref{qsc:fusions}\\[5pt]
$u_i$, $\rho_i$&Parameters $u_i=v^{\nu_i}$ and
$\rho_i=u_i^2$.&Section~\ref{atlas:sec:depth}\\[5pt]
$v_{\mathrm{sp}}$&Parameter left unspecialized: $q$ at $t=1$
and $t$ at $q=1$. Paper~I denotes it by $v$.&
Section~\ref{sec:reconstruction}\\[5pt]
$\Sigma=(X,\widetilde B)$&Quantum seed with based monomials $X(a)$
and extended exchange matrix $\widetilde B$.&
Section~\ref{sec:quantum-seeds}\\[5pt]
$J$, $J_{\rm m}$, $b_k$&All indices, mutable indices and the
exchange column at $k$, including frozen rows.&
Section~\ref{sec:quantum-seeds}\\[5pt]
$\mu_k$, $E$&Mutation at $k$ and the change of basis used for
the commutation form.&
\eqref{quant:mutation}--\eqref{quant:exchange-form}\\[5pt]
$\mathcal T_\Sigma$, $\mathcal A$, $\mathcal U$&Quantum Laurent
torus of a seed, quantum cluster algebra and upper quantum
cluster algebra.&Section~\ref{sec:quantum-seeds}\\[5pt]
$\mathcal U_i$&Intersection of the initial torus with all
one-step tori obtained by mutation at a vertex of color $i$.&
Lemma~\ref{quant:onecolor-inclusion}\\[5pt]
$X(a)$, $\lambda$&Based monomial with exponent $a$ and the
compatible skew form governing its multiplication.&
\eqref{quant:compat}--\eqref{quant:based}\\[5pt]
$\mathcal A_{\rm pol}$&Algebra generated by the cluster variables
and frozen variables before adjoining inverses.&
Section~\ref{atlas:sec:source-charts}\\[5pt]
$\Omega_{ij}(a)$&The coefficient
\(\{Y_{i,r},Y_{j,s}\}/(Y_{i,r}Y_{j,s})\) in the geometric
Poisson bracket at separation \(a=s-r\).&
\eqref{quant:half}, Proposition~\ref{loc:chamber-bracket}\\[5pt]
$\Omega$, $\Delta$&The skew form for Miura monomials and
the map expressing their exponents as differences of exponents of principal minors.&
Section~\ref{sec:invariants}\\[5pt]
$[Y^a]$, $[m]$&Based monomial in the weight torus corresponding to $Y^a$ or $m$. In \eqref{gen:two-dominants} brackets in front of a character
product extract a coefficient.&
Section~\ref{sec:invariants}, Appendix~\ref{app:minimal-generation}\\[5pt]
$A_{i,r}$, $a_{i,r}$, $\mathbf a_{i,k}$&Root monomials
at label $r$ on the $t=1$ and $q=1$ branches, respectively,
and the exponent array on the chosen branch at spectral
index $k=-r$.&Sections~\ref{atlas:sec:depth},
\ref{sec:invariants}, \ref{sec:discrete-screening-algebras}\\[5pt]
$\Phi$, $\Phi_n$&Miura map into the principal-minor torus, and
scalar test using $n$ copies of a list of root fields, respectively.&
Sections~\ref{sec:invariants}, \ref{marked:sec:probes}\\[5pt]
$K_{i,v}$, $K_{i,k}(z)$&Rank-one screening subalgebra at node
$i$ (written $K_{i,\tau}$ with $\tau=v$ in Section~\ref{sec:invariants})
and fused current of length $k$ at that node, respectively.&
Sections~\ref{sec:invariants}, \ref{ex:sec:folded-fusion}\\[5pt]
$Y_i(z)$, $A_i(z)$&Weight and root fields, with their specified
zero-mode normalization.&Section~\ref{sec:screenings}\\[5pt]
$Y_{i,r}$ (local indexing)&In the weight torus the label
is $r=-k$ for spectral index $k$. In Appendix~\ref{app:minimal-generation}
the subscript is the spectral index itself. In the adjoint and spinor calculations
of Appendices~\ref{sec:fundamental}--\ref{app:fundamental-residues}
and~\ref{app:standard-local}, \(Y_{i,r}=Y_i(p^{-r}z)\).
In the \(E_8\) calculations on the $q=1$ branch, \(Y_{i,r}=Y_i(s^rZ)\).
These directions are opposite when \(p=s=q/t\); the convention is
local to each calculation.&Appendices~\ref{app:ordinary-proofs},
\ref{app:higher-e8}, \ref{app:e8-exact-data}\\[5pt]
$R_i(z)$&Root field normalized to vacuum value one.&
\eqref{qsc:root}\\[5pt]
$S_i^+(z)$, $S_i^-(z)$&Charged screening fields with the input and
translated momentum sectors specified.&
\eqref{qsc:Splus}--\eqref{qsc:Sminus}\\[5pt]
$Q_i^+$, $Q_i^-$&Residues of $S_i^+$ and $S_i^-$. A $Q^+$-screened
field intertwines all $Q_i^+$, a $Q^-$-screened field all $Q_i^-$,
and a doubly screened field both families. The regular family
is $Q^+$ at $t=1$ and $Q^-$ at $q=1$.&
Definition~\ref{qsc:fieldclass}\\[5pt]
$S_i(u)$, $\kappa_i$&Finite rational scalar contraction and its
logarithmic residue at $u=P_i^{-1}$, with $P_i=p_i^2$; distinct from
$S_i^\pm$ and the momentum character $\varkappa_i$.&Appendix~\ref{sec:fundamental}\\[5pt]
$s$, $J(x)$, $J_r$, $c$ (simply laced, $q=1$ branch)&Here \(s=q/t\),
\(J_r=J(s^r)\), and \(J\) is the relative root--weight contraction.
The elementary pole coefficient is
\(c=[u^{-1}]J(s(1-u))=(q^2-1)(t^2-1)/(q^2-t^2)\);
it is distinct from the complement projection also denoted \(c\).&
Appendix~\ref{oe:triangle},
Lemma~\ref{e8:lem:five-adjoint-normalization}\\[5pt]
$\varkappa_i$&Multiplicative Heisenberg momentum character of a weight
field; it is independent of the scalar coefficients of residues.&
Section~\ref{sec:currents}\\[5pt]
$T_i(z)$, $U_i(z)$, $\widetilde U_i(z)$&
On both branches $U_i=T_i$ are the original doubly screened
currents. The doubly screened $\widetilde U_i$ have the prescribed
reductions $\chi_i$. At $t=1$ all three coincide. At $q=1$ the
corrections, if needed, have lower weight.&
Theorems~\ref{loc:fundamental-existence} and~\ref{intro:pbw}\\[5pt]
$\mathcal K_{v,R}$, $\mathcal K_{v,F}$&Scalar extensions of the
intersection of the screening subalgebras to $R$ and $F$.&
Section~\ref{sec:screened-section}\\[5pt]
$\mathscr S_F$, $\mathscr S_F^0$, $\mathscr S_R$&Neutral screened
fields admitting finite normally ordered expressions over $F$
at scale $x$, with remaining arguments in $xv^{\mathbb Z}$. The superscript $0$
records dilation invariance of the coefficients, automatic for
one input. The subscript $R$ denotes the integral submodule.&
Section~\ref{sec:screened-section}\\[5pt]
$\mathcal N$&Product at independent arguments divided by the contraction of
its chosen reference monomials.&Section~\ref{qsc:normalized-products}\\[5pt]
$c$&Projection along the subgroup generated by root exponents
onto the complement $0\le k<2\ell_i$ in color $i$, retaining
the spectral arguments and extending to logarithmic derivatives.&
Lemma~\ref{atlas:lem:split}, \eqref{atlas:eq:complement-projection}\\[5pt]
$K^\circ$, $\diamond$&Modified Wick contraction and multiplication
on complete normal symbols, including logarithmic derivatives.&
\eqref{atlas:eq:modified-wick}\\[5pt]
$\mathcal N^\circ$&Modified product at independent arguments divided by the
pairwise modified contractions of its reference monomials.&
\eqref{atlas:eq:modified-word}\\[5pt]
$\mu_{\boldsymbol b}^{E,F}$&Regularized product on two root
cosets. The remaining arguments of each input and its reference
($E$ or $F$) lie in $x_jv^{\mathbb Z}$. The scales $x_1,x_2$
are independent before extraction, with evaluations
$b_j\in bv^{\mathbb Z}$. Integrality holds for inputs integral
in each root coset separately.&
\eqref{atlas:eq:regularized-product}\\[5pt]
$L_s$&Laurent-polynomial extraction: negative powers at zero
and nonnegative powers at infinity.&
Definition~\ref{def:laurent-extraction}\\[5pt]
$B$ (discrete pairing)&Symmetric form on discrete exponent arrays
used in the change of normal symbols.&\eqref{atlas:eq:B}\\[5pt]
$\mathfrak D$&Invertible linear change of normal symbols,
extended to logarithmic derivatives and Laurent coefficients.&
\eqref{atlas:eq:gauges}\\[5pt]
$\rho$, $\pi$&$\rho$ sends $\nn{m}$ to $[\bar m]$ and kills
positive-order logarithmic field derivatives. The discrete projection
$\pi=\rho\mathfrak D$ first changes the normal symbols.&
Theorem~\ref{atlas:thm:main}\\[5pt]
$\mathsf s_{i,k}$&Generator in the screening module with simple-root index $i$ and
spectral index $k$.&\eqref{atlas:eq:based-step}\\[5pt]
$\mathsf d_i$&Normalized discrete screening derivation from the
weight torus to the screening module for color $i$.&
\eqref{atlas:eq:based-screening}\\[5pt]
$\sigma_{\boldsymbol b}$&Section of $\pi$ for the chosen arguments.
This $R$-linear map assigns to $f$ a screened field satisfying
$\pi(\sigma_{\boldsymbol b}(f))=f$.&
\eqref{atlas:eq:right-inverse}\\[5pt]
$\star$, $\star_{\boldsymbol b}$&Product in the weight torus and its subalgebra
$\mathcal K_v$, and the product transported to the image of
$\sigma_{\boldsymbol b}$, respectively.&
Section~\ref{sec:screened-section}, \eqref{atlas:eq:product}\\[5pt]
$M_\Delta$, $\Gamma$, $E_\gamma$&The selected Miura ratios generate
the exponent sublattice $M_\Delta\subset L$. The auxiliary degree
lies in $\Gamma=L/M_\Delta$, and $E_\gamma$ shifts it by $\gamma$.&
Sections~\ref{frm:sec:bridge}, \ref{frm:sec:fields}\\[5pt]
$N(a)$, $Q_i^{\mathrm d}(z)$&Normally ordered field associated with a
generalized-minor monomial, and field representing a principal minor.&
\eqref{frm:eq:normal}, \eqref{frm:eq:dressed}\\[5pt]
$\odot_\Sigma$&Product of generalized-minor fields in chart
$\Sigma$. It replaces the cross contraction by the scalar
$v^{\lambda(a,b)/2}$ on $N(a),N(b)$.&
\eqref{frm:eq:whole-gauge}--\eqref{frm:eq:based-word}\\[5pt]
$\mathscr E_J$, $\iota_J$&Evaluation of a screened block by
$N_\Sigma\iota_J\pi$. The map $\iota_J$ substitutes ratios
of principal minors with endpoints in $J$.&
\eqref{frm:eq:miura-inclusion}, Section~\ref{frm:sec:exchange}\\[5pt]
$N^Q_J$, $\mathscr N^Q_J$&Realization of the quantum torus on
the principal intervals $J$ and its image. The intervals grow
with fixed base vertices and fields.&Section~\ref{frm:sec:finite-mutation}\\[5pt]
$\mathcal C_{rs}$&Wick contraction operator on the polynomial factors in logarithmic
derivatives of two fixed normally ordered exponentials.&
\eqref{frm:eq:jet-wick}\\[5pt]
$P$, $\mathcal H_0$&The space of ordered symbols and the space
of Heisenberg normal symbols over $k$, denoted by $P_k$ and
$\mathcal H_k$ in the introduction.&Section~\ref{sec:reconstruction}\\[5pt]
$\mathcal H_h$, $\mathcal B$&$\mathcal H_h$ is the space of normal
symbols with independent momentum characters, completed in $h$ and
annihilation weight. The modes of $U_i$ generate the closed algebra
$\mathcal B$.&
Section~\ref{sec:reconstruction}\\[5pt]
$\mathscr F_K$, $\mathscr F_R$&On the chosen component,
$\mathscr F_K$ consists of fields admitting finite normally
ordered expressions over $K=\mathbb C(q,t)$. In $\mathscr F_R$
we require such an expression over $k$ at each order in $h$.&
Sections~\ref{mq:sec:fields} and~\ref{mq:sec:generic}\\[5pt]
$\mathcal H_K$, $\mathcal B_K$&Normal symbols over $K$ completed
by annihilation weight, with independent momentum characters.
The modes of the doubly screened fields in $\mathscr F_K$
generate $\mathcal B_K$ topologically.&Section~\ref{mq:sec:generic}\\[5pt]
$\Gamma$, $\mathbb M$&Spectral shifts $q^\Z t^\Z$ and field
of meromorphic functions on either of the domains
$|q^{r h^\vee}t^{-h}|<1$ and $|q^{r h^\vee}t^{-h}|>1$.&
Section~\ref{qva:finite}\\[5pt]
$\mathcal W^{\rm fin}$, $\mathcal Y$, $\mathcal S$&Doubly screened
fields admitting finite normally ordered expressions over
$\mathbb M$ with shifts in $\Gamma$, their vertex product
and their braiding.&
Theorem~\ref{qva:thm}, \eqref{qva:wick}\\[5pt]
$B_M$, $V_m$&Basis field with leading jet monomial $M$ and
normalized product on the spectral grid with multiplicities $m$.&
Proposition~\ref{qva:basis-prop}, Section~\ref{qva:grid-states}\\[5pt]
$L$, $V$&The algebraic Fock module at generic momentum is
$V=L[x_{i,r}:i\in I,\ r>0]$ over $L=K(\boldsymbol\varkappa)$.
It is the direct sum of its energy subspaces for $\deg x_{i,r}=r$.&
Proposition~\ref{quant:rationalmodes}\\[5pt]
$\mathcal V_R$&The $h$-adically completed Fock module
$A[x_{i,n}:i\in I,\ n>0][[h]]$ over $A[[h]]$, where
$A=k[\varkappa_i^{\pm1}:i\in I]$.&
Proposition~\ref{mq:faithfock}\\[5pt]
$\mathcal B_{S,\le d}$&Closed span of products of at most $d$ modes, under usual operator
composition, from the fundamental families indexed by $S$.&
\eqref{gen:eq:word-filtration}\\[5pt]
$\mathcal K_{\mathrm{gen}}$, $\mathcal K_{S,\le d}$&Scalar extension of $\mathcal K_v$ to $\mathbb C(v^{1/2})$
and its word degree spaces for the selected families.&
Section~\ref{gen:sec:fundamental-generation}\\[5pt]
$d_S(j)$&Least word degree needed to recover fundamental family $j$ from $S$.&
Theorem~\ref{gen:fundamental-generation}\\[5pt]
$\mathsf D$&Euler differentiation $z\partial_z$ in the
conformal formulas.&Section~\ref{sec:limits}\\
\end{longtable}
\endgroup

\end{document}